\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=18mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx,booktabs,longtable,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,matrix,fit,decorations.pathreplacing,shapes.geometric}
\usepackage{xcolor,float,framed}
\definecolor{shadecolor}{RGB}{233,242,249}
\newenvironment{equationcard}{\begin{shaded}\noindent\ignorespaces}{\end{shaded}}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{obstruction}[theorem]{Obstruction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcounter{FR01PR}
\expandafter\def\csname theFR01PR\endcsname{PR\arabic{FR01PR}}
\newcounter{FR01PS}
\expandafter\def\csname theFR01PS\endcsname{PS\arabic{FR01PS}}
\begin{document}
\hypersetup{pdftitle={Omnidimensional Hypercomplex Spectral System (OHSS-17)},pdfauthor={Maged Soltan}}
\hypersetup{pageanchor=false}
%
\begin{titlepage}
\thispagestyle{empty}
\null
\begin{tikzpicture}[remember picture,overlay]
\newcommand{\coverline}[4]{%
  \node[anchor=base,inner sep=0pt,align=center] at
    ([yshift=-#1bp]current page.north)
    {\fontfamily{#2}\selectfont\fontsize{#3}{#3}\selectfont#4};}
\coverline{64}{ptm}{26bp}{\bfseries Omnidimensional Hypercomplex Spectral}
\coverline{94}{ptm}{26bp}{\bfseries System (OHSS-17)}
\coverline{200}{ptm}{23bp}{\bfseries A Study in Development:}
\coverline{231}{ptm}{22bp}{\bfseries Quantum Theory and Relativity}
\coverline{258}{ptm}{22bp}{\bfseries within a Single Algebraic Framework}
\coverline{282}{ptm}{14bp}{\itshape (This manuscript has not been peer reviewed}
\coverline{300}{ptm}{14bp}{\itshape and is still under development.)}
\coverline{508}{ptm}{16bp}{\bfseries First Edition --- Draft}
\coverline{577}{ptm}{19bp}{Maged Soltan}
\coverline{614}{pcr}{12bp}{A1530051@gmail.com}
\coverline{641}{pcr}{12bp}{magdsoltan623@gmail.com}
\coverline{684}{ptm}{17bp}{7 December 2026}
\coverline{768}{ptm}{14bp}{\itshape Research and Industrial Research Documentation}
\coverline{804}{ptm}{12bp}{International Patent File: PCT/IB2026/060118}
\end{tikzpicture}
\vfill\null
\end{titlepage}

\hypersetup{pageanchor=true}
%
\newgeometry{left=27mm,right=27mm,top=26mm,bottom=23mm}
\pagenumbering{roman}
\pdfbookmark[0]{Abstract}{ohss.abstract}
\section*{Abstract}
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.7em}
This study develops OHSS-17, a seventeen-dimensional real nonassociative algebra, as a setting for selected mathematical structures associated with quantum theory and relativity. It starts from ordered relations and distinguishes the constraints they impose from the choices needed to specify the product. The order and bracketing of an interaction, and the choice of readout, can each affect which information remains available.

About ten selected classical identities and formulas are recovered on specified carriers from the algebraic product or from operators constructed from it. Examples include a quadratic form of Minkowski signature, Rodrigues' rotation formula, circular and hyperbolic exponential identities, and Heisenberg-type bracket relations. The study constructs Lorentz transformations and a dimensionless energy--momentum--mass relation, and proves a form of the Born rule within a stated matrix-state model. The twelve-address clock also yields exact spectral projectors and arithmetic correspondences involving M\"obius inversion, Dirichlet characters, and the Riemann zeta function. These results are mathematical statements under their stated assumptions, not a physical unification of quantum theory and relativity.

\medskip
\textbf{Keywords:} Nonassociative algebra; quantum measurement; special relativity; spectral decomposition; state reconstruction; internal symmetries.

\clearpage
\pdfbookmark[0]{Introduction}{ohss.introduction}
\section*{Introduction}
Can a single algebra supply mathematical structures used in quantum theory and relativity without assuming that the two theories act on the same state space? OHSS-17 starts from ordered relations without assigning them a spacetime interpretation. Its real algebraic realization has seventeen dimensions: three arms, a twelve-address rim, and a two-dimensional anchor. The relational rules constrain the product, but they do not determine every entry. Changing the order of two factors or the bracketing of three can change the result. We therefore specify the underlying space and operator before asking what a readout preserves or loses.

For the relativistic comparison, a specified scalar readout of the arm--anchor square gives a quadratic form of Minkowski signature. The study constructs Lorentz transformations preserving the form and obtains a dimensionless counterpart of the energy--momentum--mass relation. The Pythagorean and Lagrange identities, the Cauchy--Schwarz inequality, and Rodrigues' rotation formula arise on the stated algebraic carriers. For the quantum comparison, a subspace of the rim carries a complex structure, while the derived bracket gives Heisenberg Lie algebras on specified subspaces. The Born probability formula is proved under an explicit matrix-state assumption, not inferred from the raw product alone.

The study then examines damping, event records, and conservation, followed by connections, curvature, and cellular geometry. It derives a Bianchi identity and the variational equation for the Yang--Mills action in their specified mathematical settings. The final section studies internal symmetries and color representations, including eight color generators; their construction does not establish gluon dynamics. A separate arithmetic analysis of the clock uses M\"obius inversion and obtains correspondences with Dirichlet and zeta functions within the declared domains.

The full derivations are collected in the appendices. Throughout, the manuscript distinguishes consequences of the algebra, results that require additional choices, and physical interpretations that require evidence beyond the mathematical model.
\clearpage
\endgroup
\restoregeometry

\pagenumbering{arabic}
\tableofcontents
\clearpage
%
\section{Relational Foundations Before Spacetime}
\label{FR01}
\subsection{Scope and primitive structural distinctions}
\label{FR01_S001}
\subsubsection{Primitive structural fluidity}

\begin{definition}[Scope of the construction]
\label{FR01_S001_C0001}
Primitive structural fluidity is the condition in which the distinctions
of the construction have not been assigned a finite relational organization.
The present investigation concerns the authorization of distinctions,
their finite classes, generability of typed records, boundary readability,
mediated return, admissibility, partial closure and selected paths.
Every introduced object has a declared type, and every relation has a
declared domain. No property of an object is inferred from its name.
\end{definition}

The term \emph{before spacetime} is used here to designate the primitive
relational problem. The order of the definitions and proofs is an order
of logical dependence. The expression structural fluidity does not
assert the existence of an additional object carrying unassigned
properties. In particular, the absence of an assigned relation does
not mean that all objects coincide, that there is an empty class,
or that a relation has a distinguished numerical value. Those are
different mathematical statements and would require their own definitions.

The method is constructive in the following precise sense. A finite
class is introduced only with a specified criterion of membership.
A record is introduced with its constituent types and equality criterion.
A relation is introduced with its source and target. A partial rule
has a declared domain of definition. A requirement restricts the class
of admissible constructions; a selection chooses a particular admissible
construction. The distinction between these roles is necessary because
the existence of a construction does not establish its necessity.

\subsubsection{The unindexed antecedent and the inaugural reference}

\begin{definition}[Opaque protocol tag]
\label{FR01_S001_C0002}
Reserve the documentation tag
\begin{equation}
 \mathfrak U_{\mathrm{pre}}^{\neg\mathrm{idx}}.
 \label{FR01_S001_C0002_E01}
\end{equation}
It denotes the unindexed antecedent of the authorization to introduce
distinctions. It is a protocol tag, not a set, an indexed family,
or an object endowed with a rule. Membership, cardinality, a Cartesian
product, an order and a successor are not defined for this tag.
\end{definition}

This is not a declaration that the tag denotes the empty set. An empty
set is already a well-defined set, and its cardinality is zero. Neither
statement applies to the opaque tag. Nor does opacity mean that the
number of distinctions is one. Both interpretations would introduce
a structure not given in the declaration.

\begin{assumption}[Inaugural authorization]
\label{FR01_S001_C0003}
The inaugural reference is the selected meta-rule
\begin{equation}
 \frac{\mathfrak U_{\mathrm{pre}}^{\neg\mathrm{idx}}}
      {\mathsf{Ref}^{\mathrm{meta}}_{\star}}
 \quad \mathsf{InitRef}_{\mathrm{pre}} .
 \label{FR01_S001_C0003_E01}
\end{equation}
Its conclusion authorizes the introduction of finite typed distinctions.
It is a permission, not an element of a finite class and not a function
on the antecedent. It does not specify a number of labels, an order,
a root, a boundary tag, or a closure value.
\end{assumption}

\begin{obstruction}[No cardinality of the opaque antecedent]
\label{FR01_S001_C0004}
Under Definition~\ref{FR01_S001_C0002}, a cardinality of the opaque
antecedent is not well-defined.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:SA01-01-1]{Proof in the Appendix}.\par

The scope of the obstruction is the stated type discipline. It is not
a theorem that no extended protocol could supply a cardinality for a
different, explicitly defined object.

\subsubsection{Logical accounting}

\begin{definition}[Roles of statements]
\label{FR01_S001_C0005}
The construction distinguishes a definition, a requirement, a selection,
a derived consequence, a representation statement, and an open question.
A definition specifies notation and types. A requirement restricts the
admissible structures. A selection chooses a representative or imposes
a stated minimality condition. A derived consequence is established
by proof from declared premises. A representation statement concerns
a separately specified mathematical description of a structure.
An open question is not asserted as established.
\end{definition}

Definitions can contain substantive structural choices. Their use
must not conceal those choices. In particular, defining a class of
models and proving a statement about every member of that class is
different from proving that the class of models is the only possible
class. A minimal representative is not a unique representative unless
uniqueness, with its specified notion of equivalence, has been proved.

\begin{definition}[Accounting of primitive data]
\label{FR01_S001_C0006}
The primitive data are organized into four records: the seed signature,
the requirements, the selections and the derived data. The seed
signature lists the initial declared types. The requirements and
selections retain their distinct logical roles. The derived record
contains only statements accompanied by their dependencies and proofs.
\end{definition}

The seed is not enlarged merely to make a desired conclusion immediate.
The derivation of a number of members of a class requires a counting
argument, and the derivation of a minimum requires a lower bound and
a construction attaining that bound. A proof of existence must be
distinguished from a proof of uniqueness. If a condition is weakened,
the stated conclusion must be proved again or its failure exhibited
by an admissible counterexample.

Throughout the construction, distinct printed names, distinct types,
and distinct elements are distinguished. A type prohibition is not a
value of a predicate. An unspecified value of a partial rule is not a
specified rejected value. An ordered record is not identified with an
unordered record merely because both contain the same entries.
A diagram represents only the incidences and relations in its caption.
These rules make the logical content of every construction explicit.

\subsection{Primitive types, requirements and selections}
\label{FR01_S002}
\subsubsection{Generic finite classes and the seed signature}

\begin{definition}[Finite labels and boundary tags]
\label{FR01_S002_C0001}
Let \(n\) be a positive integer. Introduce the finite class of pairwise
distinct labels
\begin{equation}
 \mathcal A_n=\{\mathsf a_i:0\leq i<n\},\qquad
 |\mathcal A_n|=n .
 \label{FR01_S002_C0001_E01}
\end{equation}
The indices enumerate the distinct names; no cyclic orientation or
successor is assigned by this enumeration. Introduce a separate class
\begin{equation}
 \mathcal B_{\mathrm{pre}}
   =\{\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm m}\},
 \qquad
 \mathfrak b_{\mathrm d}\ne\mathfrak b_{\mathrm m},
 \qquad
 \mathcal A_n\cap\mathcal B_{\mathrm{pre}}=\varnothing .
 \label{FR01_S002_C0001_E02}
\end{equation}
The tags denote direct readability and mediated return, respectively.
The two-tag boundary signature is a declared input. It is not a
consequence of the number of labels or of the inaugural authorization.
The seed signature consists of the label class, the boundary class
and its two distinguished tags.
\end{definition}

A concrete interpretation of type separation is to represent each
class as a tagged copy: a label has a label tag, a boundary marker
has a boundary tag, and a root has a root tag. Tags of distinct kinds
are unequal. Equality of tagged records requires equality both of
their type tags and of their contents. This supplies a model of the
disjointness conditions without requiring any special property of
the printed names.

\begin{definition}[Unordered pair class]
\label{FR01_S002_C0002}
For a finite set \(X\), define
\begin{equation}
 \mathcal P_2(X)=
 \{\{x,y\}\subseteq X:x\ne y\}.
 \label{FR01_S002_C0002_E01}
\end{equation}
Every member is a set of exactly two distinct members of \(X\).
Interchanging its two displayed entries leaves that member unchanged.
\end{definition}

The prohibition of repeated entries is part of the specification of
this pair class. Singletons and ordered pairs are distinct objects
and are not included in it. No selection of an orientation is needed
to form the pair class.

\begin{definition}[Root constructor]
\label{FR01_S002_C0003}
For every generic label class, take a disjoint tagged copy
\(\mathcal R_{\mathrm{pre}}^{(n)}\) of \(\mathcal P_2(\mathcal A_n)\),
with constructor
\begin{equation}
 \eta_{\mathrm{root}}^{(n)}:
 \mathcal P_2(\mathcal A_n)\xrightarrow{\cong}
 \mathcal R_{\mathrm{pre}}^{(n)}.
 \label{FR01_S002_C0003_E01}
\end{equation}
The constructor assigns exactly one root tag to each unordered pair;
different pairs give different root tags. The root class is disjoint
from the label and boundary classes:
\begin{equation}
 \mathcal R_{\mathrm{pre}}^{(n)}\cap\mathcal A_n
   =\mathcal R_{\mathrm{pre}}^{(n)}\cap\mathcal B_{\mathrm{pre}}
   =\varnothing .
 \label{FR01_S002_C0003_E02}
\end{equation}
\end{definition}

The tagged-copy description proves existence: attach the same root
type tag to every pair in the source class. It proves injectivity
because equality of two root-tagged records entails equality of their
pair contents. It proves surjectivity because every member of the
copy has, by construction, the content of one source pair.
The constructor retains exactly the unordered pair origin correspondence; it
cannot determine an order of the pair's entries. A root tag is not
one of its constituent labels.

\subsubsection{Requirements and their logical status}

The following ledger retains the historical PR identifiers. A clause
whose content is already imposed by a typed definition is a recorded
type check rather than an additional independent restriction. Clauses
requiring further types specify conditions to be satisfied by those
types; they do not introduce the types or prove that such data exist.

\begin{description}
 \item[PR1]\refstepcounter{FR01PR}\label{FR01_S002_C0004} The labels are pairwise
 distinguishable. This is already part of Definition~\ref{FR01_S002_C0001}.
 \item[PR2]\refstepcounter{FR01PR}\label{FR01_S002_C0005} No label is a value of the
 root constructor. This follows from its codomain and the disjointness
 in Definition~\ref{FR01_S002_C0003}.
 \item[PR3]\refstepcounter{FR01PR}\label{FR01_S002_C0006} More than one unordered pair-root
 is required. In the declared root construction this is the restriction
 \begin{equation}
  |\mathcal P_2(\mathcal A_n)|>1.
  \label{FR01_S002_C0006_E01}
 \end{equation}
 It is not a consequence of having distinguishable labels.
 \item[PR4]\refstepcounter{FR01PR}\label{FR01_S002_C0007} The boundary closure record is
 specified only on the ordered pair
 \((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})\);
 its specified value is \(\mathfrak b_{\mathrm d}\).
 No other boundary-pair value is imposed.
 \item[PR5]\refstepcounter{FR01PR}\label{FR01_S002_C0008} Root construction and boundary
 closure have distinct signatures. The first has unordered label pairs
 as inputs and root tags as outputs; the second has its specified
 boundary-pair domain and a boundary-tag value.
 \item[PR6]\refstepcounter{FR01PR}\label{FR01_S002_C0009} Admissibility is a Boolean
 predicate. An admissibility value does not specify a closure value.
 A rule for the predicate and a rule for closure therefore require
 separate declarations.
 \item[PR7]\refstepcounter{FR01PR}\label{FR01_S002_C0010} An ordered pair of distinct
 labels is a record of a different type from a boundary marker.
 This distinction is part of the typed-record convention.
 \item[PR8]\refstepcounter{FR01PR}\label{FR01_S002_C0011} Mediated return and self return
 are records of different types. Equality of their contents, if
 defined, would not identify their types.
 \item[PR9]\refstepcounter{FR01PR}\label{FR01_S002_C0012} Direct label--status records are
 absent in both orders. This restriction concerns the direct record
 relation, not the existence of paths with intermediate records.
 Disjointness of the two classes alone does not imply this restriction.
\end{description}

PR1, PR2, PR5 and PR7 are retained as explicit consistency checks.
Once their typed definitions have been adopted, repeating their
content as separate independent premises supplies no further
restriction. This is an accounting reduction, not a claim that
the typed definitions themselves have been derived from no premises.
PR3, PR4 and PR9 have substantive content beyond the declared
disjointness. PR6 and PR8 also retain their distinct type requirements.
No general independence claim about all of these requirements is made
without specifying the entire class of admissible models.

\subsubsection{Selections}

The following selections are recorded separately from the requirements.
They are not deduced from the seed signature.

\begin{description}
 \item[PS1]\refstepcounter{FR01PS}\label{FR01_S002_C0013} Choose the least positive
 integer \(n\) for which the plurality condition PR3 holds.
 \item[PS2]\refstepcounter{FR01PS}\label{FR01_S002_C0014} Within finite cyclic status
 systems, require a distinguished initial status, a distinct status
 of order two and at least one further status distinct from both;
 select the least cardinality satisfying these conditions.
 Here order refers to cyclic iteration and must be interpreted within
 the declared cyclic system.
 \item[PS3]\refstepcounter{FR01PS}\label{FR01_S002_C0015} Attach one distinct status copy
 to every root at every selected status.
 \item[PS4]\refstepcounter{FR01PS}\label{FR01_S002_C0016} Select a single global orientation,
 rather than independently reversing orientations in different records.
 \item[PS5]\refstepcounter{FR01PS}\label{FR01_S002_C0017} Select the placement of the
 records and a successor on the selected address class. This is
 an additional structural selection, not part of the enumeration of labels.
 \item[PS6]\refstepcounter{FR01PS}\label{FR01_S002_C0018} For words with at least three
 entries select the left-associated syntax tree. This fixes the
 parsing of the word, without assigning a value to that tree.
\end{description}

In particular, PS1 is a minimum condition rather than a declaration
of its solution. PS2 combines a specified class of cyclic systems,
a nondegeneracy condition and a minimum condition. None of these
selections may be replaced by its numerical consequence.

\subsubsection{The historical broader generation rule}

\begin{definition}[Broader generability]
\label{FR01_S002_C0019}
A broader historical generation rule may be expressed in the typed
notation as
\begin{equation}
 \operatorname{Gen}_{\mathrm{pre}}:
 \mathcal P(\mathcal A_n)\longrightarrow
 \mathcal P\bigl(\mathcal A_n\sqcup\mathcal R_{\mathrm{pre}}^{(n)}\bigr),
 \qquad
 \eta_{\mathrm{root}}^{(n)}(P)\in\operatorname{Gen}_{\mathrm{pre}}(P)
 \quad(P\in\mathcal P_2(\mathcal A_n)).
 \label{FR01_S002_C0019_E01}
\end{equation}
Here \(\mathcal P(X)\) is the power set and \(\sqcup\) is the disjoint
union. The finite label class ensures that all its subsets are finite.
The displayed elementary-generation requirement does not uniquely
specify the broader map. Its codomain permits both label and root tags.
\end{definition}

This formulation preserves the historical distinction between
generability and the restricted root constructor. The assertion
that a label cannot be generated by the other labels is stronger
than the assertion that the root constructor cannot return a label.

\begin{proposition}[Scope of non-generation]
\label{FR01_S002_C0020}
PR2 follows from the typed root constructor. In contrast, the
stronger statement
\begin{equation}
 \mathsf a_i\notin
 \operatorname{Gen}_{\mathrm{pre}}(\mathcal A_n\setminus\{\mathsf a_i\})
 \quad(0\leq i<n)
 \label{FR01_S002_C0020_E01}
\end{equation}
does not follow from Definition~\ref{FR01_S002_C0019} and the
disjointness of the label and root classes alone.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S002_C0020]{Proof in the Appendix}.\par

Thus a root-only generation rule makes non-generation of labels
immediate from its codomain. If the broader generation rule is
retained, its stronger independence restriction must be stated
separately. No deletion of a historical substantive premise is
justified merely by replacing the broader map with a restricted
constructor.

\subsubsection{The independent-label condition and its countermodels}
\begin{proposition}[Independence is not implied by root disjointness]
\label{FR01_S002_C0021}
Let $n\ge3$ and let $\operatorname{Gen}_{\mathrm{pre}}$ range
over the broader typed generation rules of
Definition~\ref{FR01_S002_C0019}. Define the additional
condition
\begin{equation}
 \operatorname{Ind}_{\mathrm{pre}}(\operatorname{Gen}_{\mathrm{pre}})
 \quad:\Longleftrightarrow\quad
 \forall\,i<n,\quad
 \mathsf a_i\notin
 \operatorname{Gen}_{\mathrm{pre}}
       (\mathcal A_n\setminus\{\mathsf a_i\}).
 \label{FR01_S002_C0021_E01}
\end{equation}
This condition is independent of PR2 relative to the
declared typed root constructor and the elementary
generation-inclusion requirement: there are broader
generation rules satisfying them and the condition, and
others satisfying them but violating the condition.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S002_C0021]{Proof in the Appendix}.\par


\subsection{Minimal label plurality and tagged roots}
\label{FR01_S003}
\subsubsection{Counting unordered pairs}

\begin{theorem}[Cardinality of the unordered pair class]
\label{FR01_S003_C0001}
For every positive integer \(n\),
\begin{equation}
 |\mathcal P_2(\mathcal A_n)|
 =|\mathcal R_{\mathrm{pre}}^{(n)}|
 =\frac{n(n-1)}2 .
 \label{FR01_S003_C0001_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S003_C0001]{Proof in the Appendix}.\par

\subsubsection{The lower bound and its attainment}

\begin{theorem}[Minimum compatible with root plurality]
\label{FR01_S003_C0002}
Under PR3, the number of labels is at least three. Under PS1,
the selected label count is three.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S003_C0002]{Proof in the Appendix}: \hyperref[FR01_S003_C0002_E01]{Eq.~\ref*{FR01_S003_C0002_E01}}.\par

\begin{corollary}[Limits of the plurality requirement]
\label{FR01_S003_C0003}
PR3 without PS1 does not force exactly three labels, and there
is no positive integer \(n\) with exactly two unordered pair-roots.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S003_C0003]{Proof in the Appendix}.\par

The historical motivation of a non-collapsing relational plurality
is now given a precise finite meaning: the elementary pair-root
class must have more than one member. A single label admits no
two-element subset; two labels admit exactly one. A class of
four or more is not excluded by distinguishability or plurality.
It is excluded from the minimum solution by PS1. No stronger
claim about arbitrary closure rules follows from the pair count.

\subsubsection{Selected labels and root origin correspondence}

\begin{definition}[Selected label and root classes]
\label{FR01_S003_C0004}
After applying the minimum selection, set
\begin{equation}
 \mathcal A_{\mathrm{pre}}=\mathcal A_3
   =\{\mathsf a_0,\mathsf a_1,\mathsf a_2\},\qquad
 \mathcal R_{0,\mathrm{pre}}=\mathcal R_{\mathrm{pre}}^{(3)},
 \qquad
 \eta_{\mathrm{root}}=\eta_{\mathrm{root}}^{(3)}.
 \label{FR01_S003_C0004_E01}
\end{equation}
For each \(u\in\{0,1,2\}\), define the root by complementary
origin correspondence:
\begin{equation}
 \mathsf r_u=
 \eta_{\mathrm{root}}\bigl(
 \mathcal A_{\mathrm{pre}}\setminus\{\mathsf a_u\}\bigr).
 \label{FR01_S003_C0004_E02}
\end{equation}
The index \(u\) names the omitted label. At this stage it carries
no choice of cyclic orientation.
\end{definition}

\begin{corollary}[Three distinct roots and complementary origin correspondence]
\label{FR01_S003_C0005}
The root class is
\begin{equation}
 \mathcal R_{0,\mathrm{pre}}
 =\{\mathsf r_0,\mathsf r_1,\mathsf r_2\},\qquad
 |\mathcal R_{0,\mathrm{pre}}|=3 .
 \label{FR01_S003_C0005_E01}
\end{equation}
The three roots are the tags of the three distinct pairs
\begin{equation}
 \{\mathsf a_1,\mathsf a_2\},\qquad
 \{\mathsf a_0,\mathsf a_2\},\qquad
 \{\mathsf a_0,\mathsf a_1\},
 \label{FR01_S003_C0005_E02}
\end{equation}
respectively.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S003_C0005]{Proof in the Appendix}.\par

The root assignment for the three pairs is shown in Figure~\ref{FR01_S003_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(144,45)
\put(0,40){\makebox(144,4){\small\bfseries Unordered pair origin correspondence}}
\put(2,25){\framebox(44,12){$\{\mathsf a_1,\mathsf a_2\}$}}
\put(50,25){\framebox(44,12){$\{\mathsf a_0,\mathsf a_2\}$}}
\put(98,25){\framebox(44,12){$\{\mathsf a_0,\mathsf a_1\}$}}
\put(24,25){\vector(0,-1){13}}
\put(72,25){\vector(0,-1){13}}
\put(120,25){\vector(0,-1){13}}
\put(26,16){\makebox(0,0)[l]{\scriptsize$\eta_{\rm root}$}}
\put(74,16){\makebox(0,0)[l]{\scriptsize$\eta_{\rm root}$}}
\put(122,16){\makebox(0,0)[l]{\scriptsize$\eta_{\rm root}$}}
\put(9,2){\framebox(30,10){$\mathsf r_0$}}
\put(57,2){\framebox(30,10){$\mathsf r_1$}}
\put(105,2){\framebox(30,10){$\mathsf r_2$}}
\end{picture}
\caption{Each unordered pair has exactly one root tag. The index of
the tag names the omitted label. Repeated label names denote the
same labels. The layout expresses the constructor correspondence
only; it specifies no additional order or relation.}
\label{FR01_S003_F001}
\end{figure}

\begin{proposition}[Invariance under renaming]
\label{FR01_S003_C0006}
Every bijective renaming of the selected labels induces a unique
renaming of the root tags that preserves their pair origin correspondence.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S003_C0006]{Proof in the Appendix}.\par

The counting formula is the standard binomial coefficient
\(\binom n2\), here obtained by explicit counting rather than
inserted as a cardinal target. The root construction is a
typed realization of unordered pairs, and its renaming
invariance is established before any orientation is selected.

\subsection{Boundary closure, complements and exclusions}
\label{FR01_S004}
\subsubsection{Boundary distinction and the exact return condition}

The two boundary tags in Definition~\ref{FR01_S002_C0001} name
separate roles: direct readability and mediated return. A tag is
not a rule acting on other objects. The names do not determine a
closure record. We first make explicit the premises needed to
specify that record, retaining the historical non-stagnation
argument rather than replacing it by an unexplained value.

\begin{proposition}[Minimum faithful boundary encoding]
\label{FR01_S004_C0001}
An injective encoding of two distinguished roles requires at least
 two distinct tags. This minimum is attained by
\(\mathcal B_{\mathrm{pre}}=\{\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm m}\}\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0001]{Proof in the Appendix}.\par
This proves the minimum for a specified two-role encoding, not the
necessity of the two roles themselves. Additional roles would require
additional declarations. In particular, distinctness alone places
no restriction on a partial closure value.

\begin{definition}[Partial boundary closure]
\label{FR01_S004_C0002}
In the selected two-tag signature, PR4 specifies the partial map
\begin{equation}
 \operatorname{Cl}_{\mathrm{pre}}:\mathcal B_{\mathrm{pre}}\times
 \mathcal B_{\mathrm{pre}}\rightharpoonup\mathcal B_{\mathrm{pre}},
 \qquad
 \operatorname{dom}(\operatorname{Cl}_{\mathrm{pre}})
 =\{(\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})\}.
 \label{FR01_S004_C0002_E01}
\end{equation}
Its sole value is \(\mathfrak b_{\mathrm d}\).
A partial map is a function on its declared domain; no value is
assigned to inputs outside that domain.
\end{definition}

\begin{theorem}[Historical non-stagnation formulation of PR4]
\label{FR01_S004_C0003}
Let \(F\) be a partial rule with inputs from
\(\mathcal B_{\mathrm{pre}}\times\mathcal B_{\mathrm{pre}}\).
Consider the requirements:
\begin{enumerate}
 \item The value at \((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})\)
 exists.
 \item The value at that pair belongs to \(\mathcal B_{\mathrm{pre}}\).
 \item The value at that pair is not \(\mathfrak b_{\mathrm m}\).
 \item No other boundary pair is in the domain of \(F\).
\end{enumerate}
These four requirements together are equivalent to PR4. The first
three already force the value at the specified pair:
\begin{equation}
 F(\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})
 =\mathfrak b_{\mathrm d}.
 \label{FR01_S004_C0003_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0003]{Proof in the Appendix}.\par

\begin{proposition}[Premise deletion and its countermodels]
\label{FR01_S004_C0004}
Within the class of partial rules on the four boundary pairs with
values allowed in an ambient class containing the two tags, the four
requirements in Theorem~\ref{FR01_S004_C0003} are not interchangeable.
Here requirements on the value are conditional on its existence.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0004]{Proof in the Appendix}.\par

Consequently, replacing the historical return argument by PR4 is a
compression of equivalent data, not a derivation of PR4 from the
label class. The restriction to two tags, the required evaluation,
and the non-stagnation condition must be retained in the logical
accounting. A restriction already built into a declared signature
need not be counted again as an independent condition on that signature.

\subsubsection{Domain accounting and non-completion}

\begin{proposition}[Exact graph and exclusions]
\label{FR01_S004_C0005}
The graph of the selected closure is
\begin{equation}
 \operatorname{graph}(\operatorname{Cl}_{\mathrm{pre}})
 =\{((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m}),
       \mathfrak b_{\mathrm d})\}.
 \label{FR01_S004_C0005_E01}
\end{equation}
Its image is \(\{\mathfrak b_{\mathrm d}\}\). Among the four ordered
boundary pairs exactly one is defined and exactly three are undefined.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0005]{Proof in the Appendix}.\par

\begin{obstruction}[No selected total completion]
\label{FR01_S004_C0006}
There are exactly eight total functions from
\(\mathcal B_{\mathrm{pre}}\times\mathcal B_{\mathrm{pre}}\) to
\(\mathcal B_{\mathrm{pre}}\) extending the graph of the selected
partial closure. None is specified as the closure by PR4.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0005:2]{Proof in the Appendix}.\par

\begin{proposition}[No nested boundary evaluation]
\label{FR01_S004_C0007}
On the declared boundary class, neither of the expressions
\begin{equation}
 \begin{split}
 &\operatorname{Cl}_{\mathrm{pre}}(
       \operatorname{Cl}_{\mathrm{pre}}(x,y),z),\\
 &\operatorname{Cl}_{\mathrm{pre}}(x,
       \operatorname{Cl}_{\mathrm{pre}}(y,z))
 \end{split}
 \label{FR01_S004_C0007_E01}
\end{equation}
is defined for any three boundary tags \(x,y,z\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0007]{Proof in the Appendix}.\par
The word return therefore specifies a value of a partial rule, not an
iterated transition. It cannot on its own specify a cycle.

\begin{obstruction}[Undefined evaluation is not Boolean rejection]
\label{FR01_S004_C0008}
The graph of the partial closure does not determine an independently
specified Boolean predicate on ordered boundary pairs. In particular,
undefined evaluation does not imply a false predicate value.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0007:2]{Proof in the Appendix}.\par

\subsubsection{Complementary origin correspondence and its involution}

\begin{definition}[Typed complementary exchange]
\label{FR01_S004_C0009}
Form the disjoint union
\begin{equation}
 \mathcal C_{6,\mathrm{pre}}=\mathcal A_{\mathrm{pre}}\sqcup
 \mathcal R_{0,\mathrm{pre}}.
 \label{FR01_S004_C0009_E01}
\end{equation}
Using the complementary origin correspondence proved in
Corollary~\ref{FR01_S003_C0005}, define
\begin{equation}
 \begin{aligned}
 \operatorname{Comp}_{\mathrm{pre}} &: \mathcal C_{6,\mathrm{pre}}
       \longrightarrow\mathcal C_{6,\mathrm{pre}},\\
 \operatorname{Comp}_{\mathrm{pre}}(\mathsf a_u)&=\mathsf r_u,\qquad
 \operatorname{Comp}_{\mathrm{pre}}(\mathsf r_u)=\mathsf a_u.
 \end{aligned}
 \label{FR01_S004_C0009_E02}
\end{equation}
The union has six members because its two disjoint summands have
three members each. The rule is defined at every member, with one
value in the opposite summand.
\end{definition}

\begin{theorem}[Complement involution and uniqueness with origin correspondence]
\label{FR01_S004_C0010}
The complementary exchange is a fixed-point-free involution. It is the
unique involution exchanging the two classes that sends each label to
the root whose origin correspondence omits that label.
\begin{equation}
 \operatorname{Comp}_{\mathrm{pre}}\circ\operatorname{Comp}_{\mathrm{pre}}
 =\operatorname{id}_{\mathcal C_{6,\mathrm{pre}}}.
 \label{FR01_S004_C0010_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0010]{Proof in the Appendix}.\par

\begin{proposition}[Why the origin correspondence restriction is essential]
\label{FR01_S004_C0011}
Without the origin correspondence condition there are exactly six involutions
exchanging the two three-member summands.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0011]{Proof in the Appendix}.\par

The complementary exchange and the partial boundary closure are shown side by side in Figure~\ref{FR01_S004_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(144,67)
\put(1,59){\framebox(70,7){\small\bfseries Complementary exchange}}
\put(76,59){\framebox(67,7){\small\bfseries Partial boundary closure}}
\put(3,49){\makebox(25,5){\scriptsize Labels}}
\put(44,49){\makebox(25,5){\scriptsize Root tags}}
\multiput(3,39)(0,-13){3}{\framebox(25,8){}}
\multiput(44,39)(0,-13){3}{\framebox(25,8){}}
\put(3,39){\makebox(25,8){$\mathsf a_0$}}
\put(3,26){\makebox(25,8){$\mathsf a_1$}}
\put(3,13){\makebox(25,8){$\mathsf a_2$}}
\put(44,39){\makebox(25,8){$\mathsf r_0$}}
\put(44,26){\makebox(25,8){$\mathsf r_1$}}
\put(44,13){\makebox(25,8){$\mathsf r_2$}}
\multiput(29,44)(0,-13){3}{\vector(1,0){14}}
\multiput(43,42)(0,-13){3}{\vector(-1,0){14}}
\put(3,3){\makebox(66,6){\scriptsize Three reversible pairs}}
\put(76,43){\framebox(67,12){$(\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})$}}
\put(109.5,43){\vector(0,-1){16}}
\put(111,34){\makebox(0,0)[l]{\scriptsize $\operatorname{Cl}_{\mathrm{pre}}$}}
\put(91,16){\framebox(37,11){$\mathfrak b_{\mathrm d}$}}
\put(76,3){\makebox(67,6){\scriptsize One defined pair; no reverse rule}}
\end{picture}
\caption{Two distinct signatures. The left panel depicts the three
orbits of the complementary exchange; the right panel depicts the
sole graph entry of the partial boundary closure. The arrows on the
right express evaluation, not a repeated transition. No relation
between panels is implied.}
\label{FR01_S004_F001}
\end{figure}

\begin{theorem}[Set-complement representation]
\label{FR01_S004_C0012}
Let \(\mathcal U\) be the class of nonempty proper subsets of
\(\mathcal A_{\mathrm{pre}}\). The map
\begin{equation}
 \begin{aligned}
 \Theta &: \mathcal C_{6,\mathrm{pre}}\longrightarrow\mathcal U,\\
 \Theta(\mathsf a_u)&=\{\mathsf a_u\},\qquad
 \Theta(\mathsf r_u)=\mathcal A_{\mathrm{pre}}\setminus\{\mathsf a_u\}
 \end{aligned}
 \label{FR01_S004_C0012_E01}
\end{equation}
is a bijection and satisfies
\begin{equation}
 \Theta(\operatorname{Comp}_{\mathrm{pre}}(x))
 =\mathcal A_{\mathrm{pre}}\setminus\Theta(x)
 \qquad(x\in\mathcal C_{6,\mathrm{pre}}).
 \label{FR01_S004_C0012_E02}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0012]{Proof in the Appendix}.\par
The representation uses the classical set-complement identity on the
nonempty proper subsets of a three-member set. It is not an
identification of a label with a singleton or a root with a pair in
the original typed union. Nor is the proper-subset class closed under
all set unions or intersections.

\begin{proposition}[Renaming naturality and the three-label condition]
\label{FR01_S004_C0013}
Every bijective renaming of the labels, extended to the roots by
origin correspondence, commutes with the complementary exchange. Moreover, for a
generic finite label class of size \(n\geq2\), complementation sends
every singleton to a two-member subset exactly when \(n=3\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0013]{Proof in the Appendix}.\par
This is a characterization of the size compatible with the specified
singleton--pair exchange, not a replacement for the independent
minimality selection used to obtain the three labels.

\subsubsection{Separation of the three constructions}

\begin{proposition}[Distinct signatures and independent restrictions]
\label{FR01_S004_C0014}
The root constructor, complementary exchange and partial boundary
closure have the respective signatures
\begin{equation}
 \begin{aligned}
 \eta_{\mathrm{root}} &: \mathcal P_2(\mathcal A_{\mathrm{pre}})
       \longrightarrow\mathcal R_{0,\mathrm{pre}},\\
 \operatorname{Comp}_{\mathrm{pre}} &: \mathcal C_{6,\mathrm{pre}}
       \longrightarrow\mathcal C_{6,\mathrm{pre}},\\
 \operatorname{Cl}_{\mathrm{pre}} &: \mathcal B_{\mathrm{pre}}^2
       \rightharpoonup\mathcal B_{\mathrm{pre}}.
 \end{aligned}
 \label{FR01_S004_C0014_E01}
\end{equation}
Neither construction of roots nor complementary exchange determines
the boundary closure value. Conversely, that boundary value alone
does not select the origin correspondence-preserving exchange among exchanges of
the two summands.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S004_C0014]{Proof in the Appendix}.\par

The three constructions are therefore kept distinct. The notation
for repeated application of the complementary exchange refers to a
composition of maps on its own carrier. The boundary equation refers
to a value at a pair of boundary tags. Their different signatures
preclude treating either equation as the other. The root origin correspondence
remains available even though it supplies no boundary evaluation.

\subsection{Sixfold directional oriented-pair record}
\label{FR01_S005}
The complementary root identifies which two labels are involved, but not
which one occupies the first position of an ordered record. We now retain
that distinction without changing the root constructor or the boundary
closure. This allows the information carried by an ordered record to be
accounted for before any further status distinctions are introduced.

\subsubsection{Order forgetting and the minimum repair}
\begin{definition}[Ordered pair class and forgetting map]
\label{FR01_S005_C0001}
Define
\begin{equation}
 \mathcal A_{\mathrm{pre}}^{\ne2}
 =\{(x,y)\in\mathcal A_{\mathrm{pre}}^2:x\ne y\},\qquad
 q_{\mathrm{pre}}(x,y)=\{x,y\}.
 \label{FR01_S005_C0001_E01}
\end{equation}
The codomain of \(q_{\mathrm{pre}}\) is
\(\mathcal P_2(\mathcal A_{\mathrm{pre}})\). Equality of ordered pairs
requires equality at each position; equality of their unordered images
requires equality of the underlying two-member sets.
\end{definition}

\begin{theorem}[Exact loss of order and faithful side information]
\label{FR01_S005_C0002}
The ordered pair class has six members. Every fibre of \(q_{\mathrm{pre}}\)
has exactly two members, and the same is true after composing it with
\(\eta_{\mathrm{root}}\). Neither map has a left inverse. If an additional
tag from a finite class is appended to the root coordinate, injective
encoding is possible only if that tag class has at least two members.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0002]{Proof in the Appendix}.\par
A right inverse is a different matter: a selector may choose one of the
two ordered representatives of each pair. Such a selector reconstructs
its chosen representatives, not every original record. In particular,
the existence of a right inverse does not resolve the loss just proved.

\begin{proposition}[No renaming-invariant selector before orientation]
\label{FR01_S005_C0003}
There is no right inverse of \(q_{\mathrm{pre}}\) commuting with every
bijective renaming of the labels. There are eight right inverses if the
renaming condition is omitted.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0003]{Proof in the Appendix}.\par

\subsubsection{The global directional choice}
\begin{definition}[Orientation tags and a cyclic convention]
\label{FR01_S005_C0004}
Let \(\mathcal O_{\mathrm{pair}}=\{\mathsf{fwd},\mathsf{rev}\}\) consist
of two distinct formal tags. Under PS4 select the single cyclic
enumeration \(\mathsf a_0,\mathsf a_1,\mathsf a_2,\mathsf a_0\).
For distinct labels define
\begin{equation}
 \operatorname{ori}_{\mathrm{pre}}(\mathsf a_r,\mathsf a_s)
 =\begin{cases}
 \mathsf{fwd},&s\equiv r+1\pmod 3,\\
 \mathsf{rev},&r\equiv s+1\pmod 3 .
 \end{cases}
 \label{FR01_S005_C0004_E01}
\end{equation}
The two cases exhaust all distinct ordered labels: the difference
\(s-r\) has residue one or two, but not both. The cases exchange
when the ordered entries are interchanged. No numerical value is
assigned to either tag.
\end{definition}

\begin{proposition}[Counting coherent directional choices]
\label{FR01_S005_C0005}
Of the eight selectors in Proposition~\ref{FR01_S005_C0003}, exactly
two select a directed three-cycle. Each of the other six selects an
ordering with one label preceding both others.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0005]{Proof in the Appendix}.\par
The cyclic convention is therefore a coherent restriction on the
possible choices, not a consequence of forgetting order. Choosing
one of its two directions fixes the convention globally.

\begin{definition}[Joint root and orientation record]
\label{FR01_S005_C0006}
Define the record class
\(\mathcal E_{\mathrm{pair}}=\mathcal R_{0,\mathrm{pre}}\times
\mathcal O_{\mathrm{pair}}\) and the map
\begin{equation}
 \operatorname{PairRec}_{\mathrm{pre}}(x,y)
 =\bigl(\eta_{\mathrm{root}}(q_{\mathrm{pre}}(x,y)),
             \operatorname{ori}_{\mathrm{pre}}(x,y)\bigr).
 \label{FR01_S005_C0006_E01}
\end{equation}
Its domain is \(\mathcal A_{\mathrm{pre}}^{\ne2}\). The joint record retains
only the unordered-pair root tag and its selected orientation.
\end{definition}

\begin{theorem}[Sixfold bijection and explicit reconstruction]
\label{FR01_S005_C0007}
The joint record map is bijective and attains the lower bound on
side information in Theorem~\ref{FR01_S005_C0002}. Its inverse on a
root with complementary index \(u\), with indices taken modulo three,
is given by
\begin{equation}
 \begin{aligned}
 (\mathsf r_u,\mathsf{fwd})&\longmapsto
       (\mathsf a_{u+1},\mathsf a_{u+2}),\\
 (\mathsf r_u,\mathsf{rev})&\longmapsto
       (\mathsf a_{u+2},\mathsf a_{u+1}).
 \end{aligned}
 \label{FR01_S005_C0007_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0007]{Proof in the Appendix}.\par

\begin{equation}
\begin{array}{c|c|c}
 \text{Ordered labels}&\text{Root tag}&\text{Orientation}\\ \hline
 (\mathsf a_0,\mathsf a_1)&\mathsf r_2&\mathsf{fwd}\\
 (\mathsf a_1,\mathsf a_0)&\mathsf r_2&\mathsf{rev}\\
 (\mathsf a_1,\mathsf a_2)&\mathsf r_0&\mathsf{fwd}\\
 (\mathsf a_2,\mathsf a_1)&\mathsf r_0&\mathsf{rev}\\
 (\mathsf a_2,\mathsf a_0)&\mathsf r_1&\mathsf{fwd}\\
 (\mathsf a_0,\mathsf a_2)&\mathsf r_1&\mathsf{rev}
\end{array}
\label{FR01_S005_C0007_E02}
\end{equation}

The ordered representatives and the information erased by forgetting order are shown in Figure~\ref{FR01_S005_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(144,62)
\put(0,55){\makebox(144,5){\small\bfseries Ordered records, root origin correspondence and reversal}}
\put(0,47){\makebox(47,5){\scriptsize Forward record}}
\put(49,47){\makebox(46,5){\scriptsize Common root}}
\put(97,47){\makebox(47,5){\scriptsize Reverse record}}
\multiput(1,34)(0,-13){3}{\framebox(45,10){}}
\multiput(61,34)(0,-13){3}{\framebox(22,10){}}
\multiput(98,34)(0,-13){3}{\framebox(45,10){}}
\put(1,34){\makebox(45,10){$(\mathsf a_1,\mathsf a_2)$}}
\put(1,21){\makebox(45,10){$(\mathsf a_2,\mathsf a_0)$}}
\put(1,8){\makebox(45,10){$(\mathsf a_0,\mathsf a_1)$}}
\put(61,34){\makebox(22,10){$\mathsf r_0$}}
\put(61,21){\makebox(22,10){$\mathsf r_1$}}
\put(61,8){\makebox(22,10){$\mathsf r_2$}}
\put(98,34){\makebox(45,10){$(\mathsf a_2,\mathsf a_1)$}}
\put(98,21){\makebox(45,10){$(\mathsf a_0,\mathsf a_2)$}}
\put(98,8){\makebox(45,10){$(\mathsf a_1,\mathsf a_0)$}}
\multiput(46,39)(0,-13){3}{\vector(1,0){15}}
\multiput(98,39)(0,-13){3}{\vector(-1,0){15}}
\put(1,1){\makebox(142,5){\scriptsize Reversal exchanges the outer records and fixes the middle tag.}}
\end{picture}
\caption{The six ordered representatives form three two-member
root fibres. Arrows denote the composition of order forgetting
with root construction. The two outer columns retain the
orientation information omitted by the middle column.}
\label{FR01_S005_F001}
\end{figure}

\subsubsection{Reversal, renaming and complementary origin correspondence}
\begin{definition}[Two reversal maps]
\label{FR01_S005_C0008}
Define \(\operatorname{rev}_{\mathcal A}(x,y)=(y,x)\) on
\(\mathcal A_{\mathrm{pre}}^{\ne2}\), and
\(\operatorname{rev}_{\mathcal O}\) on \(\mathcal O_{\mathrm{pair}}\)
by exchanging its two tags.
\end{definition}
\begin{theorem}[Reversal equivariance]
\label{FR01_S005_C0009}
Both reversal maps are fixed-point-free involutions, and
\begin{equation}
 \operatorname{PairRec}_{\mathrm{pre}}\circ
 \operatorname{rev}_{\mathcal A}
 =(\operatorname{id}_{\mathcal R_{0,\mathrm{pre}}}\times
     \operatorname{rev}_{\mathcal O})\circ
       \operatorname{PairRec}_{\mathrm{pre}} .
 \label{FR01_S005_C0009_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0009]{Proof in the Appendix}.\par

\begin{proposition}[Renaming and the two global directions]
\label{FR01_S005_C0010}
Under the fixed cyclic convention, the three cyclic renamings preserve
the orientation tag of every ordered pair. Each of the other three
renamings exchanges the two tags on every ordered pair.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0010]{Proof in the Appendix}.\par

\begin{proposition}[Omitted label is invariant under pair reversal]
\label{FR01_S005_C0011}
Define the composite
\[
f:=\operatorname{Comp}_{\mathrm{pre}}
   \circ\eta_{\mathrm{root}}\circ q_{\mathrm{pre}}.
\]
It takes each ordered distinct pair to its omitted
label. Each fibre has two members, exchanged by reversal.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0011]{Proof in the Appendix}.\par

\subsubsection{Mediation and return type}
\begin{definition}[Mediated pair record]
\label{FR01_S005_C0012}
Declare the boundary role of every distinct-label pair to be
\(\mathfrak b_{\mathrm m}\). Define
\begin{equation}
 \operatorname{MedRec}_{\mathrm{pre}}:
 \mathcal A_{\mathrm{pre}}^{\ne2}\longrightarrow
 \{\mathfrak b_{\mathrm m}\}\times\mathcal O_{\mathrm{pair}},\qquad
 (x,y)\longmapsto(\mathfrak b_{\mathrm m},
                       \operatorname{ori}_{\mathrm{pre}}(x,y)).
 \label{FR01_S005_C0012_E01}
\end{equation}
This assignment is a specified role correspondence, not a boundary
evaluation. In particular the ordered labels are not inputs of
\(\operatorname{Cl}_{\mathrm{pre}}\).
\end{definition}

\begin{proposition}[Mediation forgets root identity]
\label{FR01_S005_C0013}
The mediated pair map is onto its two-member codomain, with three
ordered pairs in each fibre. Reversal exchanges the two fibres.
Forgetting its orientation coordinate yields the constant
boundary-role map.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0013]{Proof in the Appendix}.\par
The mediated record does not replace the joint record. Nor does the
boundary role assign a new value to an ordered pair of oriented
records. Only the boundary input pair specified in
Definition~\ref{FR01_S004_C0002} has a closure value.

\begin{definition}[Return-type distinction]
\label{FR01_S005_C0014}
Retain the two-member type class
\begin{equation}
 \mathcal T_{\mathrm{ret},\mathrm{pre}}
 =\{\mathsf{ret}_{\mathrm{med}},\mathsf{ret}_{\mathrm{self}}\}.
 \label{FR01_S005_C0014_E01}
\end{equation}
The first tag records the mediated-return category, which includes
the declared mediated role and its specified boundary closure;
the second names the non-boundary unary self-return category.
PR8 requires their distinction. A unary record of the latter
kind requires its own domain declaration; this type class alone
does not assert or evaluate such a record.
\end{definition}
A mediated ordered pair, the boundary graph entry, and the return-type
tag are distinct records. Sharing a return category does not identify
these records. Reversal of an ordered distinct pair does not change
its return category.

\begin{theorem}[Minimal faithful return-type encoder]
\label{FR01_S005_C0015}
A faithful encoder of the two distinct return types needs at least
two tags. Choose
\(\mathcal P_{\mathrm{ret},\mathrm{pre}}
 =\{\mathsf p_{\mathrm{ret}},\mathsf n_{\mathrm{ret}}\}\)
and require injectivity of
\(\operatorname{Pol}_{\mathrm{ret},\mathrm{pre}}\) into this class.
After selecting the image of \(\mathsf{ret}_{\mathrm{med}}\) to be
\(\mathsf p_{\mathrm{ret}}\), the other image is forced:
\begin{equation}
 \operatorname{Pol}_{\mathrm{ret},\mathrm{pre}}
 (\mathsf{ret}_{\mathrm{self}})=\mathsf n_{\mathrm{ret}} .
 \label{FR01_S005_C0015_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0015]{Proof in the Appendix}.\par
The letters naming the polarity tags are not scalar signs. Orientation
and return type are different distinctions: reversal changes the
former on distinct ordered pairs but does not change the latter.
Neither distinction introduces a further boundary tag or enlarges
the domain of the partial boundary closure.

\begin{proposition}[Exact refinement and coordinate readings]
\label{FR01_S005_C0016}
The three root fibres and the two orientation fibres are partitions
of the ordered pair class. Every root fibre meets every orientation
fibre in exactly one ordered pair. The two coordinate maps on
\(\mathcal E_{\mathrm{pair}}\), composed with the joint record,
recover respectively the root and the orientation:
\begin{equation}
 \begin{aligned}
 \pi_{\mathrm{root}}^{\mathrm{pre}}\circ
       \operatorname{PairRec}_{\mathrm{pre}}&=\eta_{\mathrm{root}}\circ q_{\mathrm{pre}},\\
 \pi_{\mathrm{ori}}^{\mathrm{pre}}\circ
       \operatorname{PairRec}_{\mathrm{pre}}&=\operatorname{ori}_{\mathrm{pre}} .
 \end{aligned}
 \label{FR01_S005_C0016_E01}
\end{equation}
Here \(\pi_{\mathrm{root}}^{\mathrm{pre}}\) and
\(\pi_{\mathrm{ori}}^{\mathrm{pre}}\) denote the first and second
coordinate readings of the declared record class.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0016]{Proof in the Appendix}.\par

\begin{proposition}[Unique root-preserving fixed-point-free flip]
\label{FR01_S005_C0017}
On \(\mathcal E_{\mathrm{pair}}\) there is exactly one
root-preserving bijection without fixed points. It is the map
\begin{equation}
 \mathfrak f_{\mathrm{port}}(\mathsf r_u,o)
   =(\mathsf r_u,\operatorname{rev}_{\mathcal O}(o)),
 \qquad \mathfrak f_{\mathrm{port}}^2
   =\operatorname{id}_{\mathcal E_{\mathrm{pair}}}.
 \label{FR01_S005_C0017_E01}
\end{equation}
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S005_C0017]{Proof in the Appendix}.\par
In particular, root-preserving bijectivity by itself would permit
an independent identity or flip on each fibre. There are eight
such maps, of which only the displayed one is fixed-point-free
on the entire class.

We have now separated pair origin correspondence, ordering and return category.
These are retained records attached to specified inputs. The next
construction concerns a different question: the smallest selected
status class in which a distinct return status can be paired with
an initial status while retaining additional statuses.

\subsection{Four states and minimality}
\label{FR01_S006}
\subsubsection{The cyclic status selection}
The two boundary tags and their single closure record do not by
themselves constitute a status cycle. In particular, the impossibility
of nested boundary evaluation proved in
Proposition~\ref{FR01_S004_C0007} prevents interpreting that record as a
rule for iterating all statuses. We now state the selected cyclic
description explicitly and distinguish its conditions from the
consequences proved inside it.

\begin{definition}[Generic cyclic status description]
\label{FR01_S006_C0001}
For a positive integer \(q\), use the residue class
\(\mathbb Z_q=\{[0]_q,\ldots,[q-1]_q\}\) as formal status labels,
with equality meaning congruence modulo \(q\). Select a distinguished
initial residue \(0\), and a distinct residue \(h\) such that
\begin{equation}
 h\ne0,\qquad 2h=0\quad\text{in }\mathbb Z_q .
 \label{FR01_S006_C0001_E01}
\end{equation}
Require at least one status outside \(\{0,h\}\). PS2 selects the
least \(q\) for which these conditions hold. Residue addition
describes composition of increments on these formal status labels;
it is not an evaluation of the boundary tags.
\end{definition}

\begin{theorem}[Classification of compatible cyclic sizes]
\label{FR01_S006_C0002}
A cyclic class of positive size \(q\) satisfies the nonzero
second-return condition and the additional-status condition if
and only if \(q\) is even and \(q\ge4\). In that case there is
exactly one possible \(h\), namely \([q/2]_q\).
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0002]{Proof in the Appendix}.\par

\begin{corollary}[Minimal selected status class]
\label{FR01_S006_C0003}
Under PS2 the least cyclic class and its distinguished return status
are
\begin{equation}
 \mathcal S_{4,\mathrm{pre}}=\mathbb Z_4=\{0,1,2,3\},
 \qquad h=2 .
 \label{FR01_S006_C0003_E01}
\end{equation}
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0003]{Proof in the Appendix}.\par

\begin{proposition}[Separate work of the status conditions]
\label{FR01_S006_C0004}
Removing the additional-status condition allows size two. Removing
the nonzero second-return condition, but retaining two distinct
designated statuses and another status, allows size three. Without
minimality, sizes six, eight and all larger even sizes remain
possible. The two boundary tags alone do not determine a cyclic
status size.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0004]{Proof in the Appendix}.\par

\subsubsection{What can be obtained without a cyclic description}
\begin{theorem}[Evenness from a uniform fixed-point-free return]
\label{FR01_S006_C0005}
Let \(S\) be a finite status set with distinct distinguished
members \(s_0,s_h\) and at least one other member. Suppose
\(J:S\to S\) satisfies \(J^2=\operatorname{id}_S\),
\(J(s_0)=s_h\), and has no fixed points. Then \(|S|\) is even
and at least four. Four is attainable.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0005]{Proof in the Appendix}.\par

\begin{obstruction}[A local return alone does not imply four]
\label{FR01_S006_C0006}
If fixed-point-freeness on the entire status class is not imposed,
a three-member set can satisfy the involution and the designated
return condition while retaining an extra status.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0005:2]{Proof in the Appendix}.\par
The evenness argument provides another sufficient route to the
same lower bound without assuming a cyclic description. However,
its global fixed-point-free condition is substantive and is not
obtained from the specified boundary record. It also does not
select a four-cycle: on four members the return map just exchanges
two pairs. Consequently the choice of cyclic description is
retained.

\subsubsection{Boundary association and exact compatibility}
\begin{definition}[Partial boundary association]
\label{FR01_S006_C0007}
On the selected status class declare the map with domain exactly
\(\{0,2\}\):
\begin{equation}
 \beta_{\mathrm{pre}}:\{0,2\}\longrightarrow\mathcal B_{\mathrm{pre}},
 \qquad \beta_{\mathrm{pre}}(0)=\mathfrak b_{\mathrm d},
 \qquad \beta_{\mathrm{pre}}(2)=\mathfrak b_{\mathrm m}.
 \label{FR01_S006_C0007_E01}
\end{equation}
The map is a bijection on its stated two-member domain and is
undefined on the other two statuses. This is a declared
association of types, not equality of a status and a boundary tag.
\end{definition}

\begin{proposition}[Exact domain of boundary compatibility]
\label{FR01_S006_C0008}
Among the ordered pairs of selected statuses, exactly one admits the
evaluation
\(\operatorname{Cl}_{\mathrm{pre}}(\beta_{\mathrm{pre}}(i),
\beta_{\mathrm{pre}}(j))\). On that pair it satisfies
\begin{equation}
 \operatorname{Cl}_{\mathrm{pre}}(\beta_{\mathrm{pre}}(2),
       \beta_{\mathrm{pre}}(2))
 =\mathfrak b_{\mathrm d}
 =\beta_{\mathrm{pre}}([2+2]_4).
 \label{FR01_S006_C0008_E01}
\end{equation}
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0008]{Proof in the Appendix}.\par
The two sides are not equal as unrestricted partial maps on all
status pairs: the residue sum may have a boundary association
even when the boundary inputs do not exist or have no closure
value. For example \(1+3\) has residue zero, whereas neither
status one nor status three is in the domain of \(\beta_{\mathrm{pre}}\).
This counterexample prevents extending the compatibility identity
to unassigned inputs.

\subsubsection{Status advance and the two pairs}
\begin{definition}[Local status advance]
\label{FR01_S006_C0009}
On \(\mathcal S_{4,\mathrm{pre}}\) use the local notation \(T\)
for the selected advance \(T(m)=[m+1]_4\). The role names are
\(0:\mathsf d,\ 1:\mathsf e,\ 2:\mathsf m,\ 3:\mathsf r\),
mnemonics for direct association, entry, mediated association
and return. The names do not add a relation to the stated map.
\end{definition}
\begin{proposition}[Exact order and half-return]
\label{FR01_S006_C0010}
The selected advance \(T\) is a bijection of exact order four.
Its square is a fixed-point-free involution interchanging
zero with two and one with three.
\begin{equation}
 T^4=\operatorname{id}_{\mathcal S_{4,\mathrm{pre}}},\qquad
 T^2(0)=2,\quad T^2(2)=0,\quad T^2(1)=3,\quad T^2(3)=1 .
 \label{FR01_S006_C0010_E01}
\end{equation}
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0010]{Proof in the Appendix}.\par

\begin{proposition}[The half-return does not select a direction]
\label{FR01_S006_C0011}
There are exactly two permutations of the four named statuses
whose square is the specified half-return \(T^2\). They are
\(T\) and \(T^{-1}\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S006_C0011]{Proof in the Appendix}.\par

The four statuses and their two half-return pairs are shown in Figure~\ref{FR01_S006_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(144,60)
\put(0,53){\makebox(70,6){\small\bfseries Selected advance}}
\put(76,53){\makebox(68,6){\small\bfseries Half-return and association}}
\put(4,33){\framebox(24,10){$0:\mathsf d$}}
\put(44,33){\framebox(24,10){$1:\mathsf e$}}
\put(44,9){\framebox(24,10){$2:\mathsf m$}}
\put(4,9){\framebox(24,10){$3:\mathsf r$}}
\put(28,38){\vector(1,0){16}}
\put(56,33){\vector(0,-1){14}}
\put(44,14){\vector(-1,0){16}}
\put(16,19){\vector(0,1){14}}
\put(76,33){\framebox(16,10){$0$}}
\put(105,33){\framebox(16,10){$2$}}
\put(92,40){\vector(1,0){13}}
\put(105,36){\vector(-1,0){13}}
\put(76,9){\framebox(16,10){$1$}}
\put(105,9){\framebox(16,10){$3$}}
\put(92,16){\vector(1,0){13}}
\put(105,12){\vector(-1,0){13}}
\put(84,43){\vector(0,1){6}}
\put(113,43){\vector(0,1){6}}
\put(84,50){\makebox(0,0){$\mathfrak b_{\mathrm d}$}}
\put(113,50){\makebox(0,0){$\mathfrak b_{\mathrm m}$}}
\put(125,34){\makebox(0,0)[l]{\scriptsize $T^2$}}
\put(125,10){\makebox(0,0)[l]{\scriptsize $T^2$}}
\end{picture}
\caption{The selected advance visits four statuses. Its square
exchanges the two indicated pairs. Only the distinguished pair
has a boundary association, indicated by the two upward arrows.
The layout specifies no relation other than the named maps.}
\label{FR01_S006_F001}
\end{figure}

The boundary association, the local advance and its half-return
are distinct declared or derived maps with their own domains.
The boundary association describes two selected readings;
the advance visits the four statuses; its square exchanges
the two pairs. The closure record is still defined only at the
one boundary pair. This separation establishes the status
description needed to attach one copy of each selected status
to each root without identifying any of those copies with
the boundary tags.

\subsection{Twelve states and three partitions}
\label{FR01_S007}
\subsubsection{Copies, equality and their origin correspondence}
The selected label class, its pair-root class, and the selected status
class have been constructed separately. We now combine root origin correspondence
with status without identifying these two kinds of information.
The root--orientation record of the preceding construction remains
a separate record; it is not a substitute for the root--status copy.

\begin{definition}[Typed root--status copies]
\label{FR01_S007_C0001}
Under PS3, introduce one tagged copy for each root and each status:
\begin{equation}
 \mathcal X_{12,\mathrm{pre}}
 =\{\mathsf x_{u,m}:u\in\mathbb Z_3,\ m\in\mathbb Z_4\}.
 \label{FR01_S007_C0001_E01}
\end{equation}
Equality of copies is defined by
\(\mathsf x_{u,m}=\mathsf x_{v,n}\) if and only if \(u=v\) and \(m=n\).
This class is a disjoint tagged copy of
\(\mathcal R_{0,\mathrm{pre}}\times\mathcal S_{4,\mathrm{pre}}\);
it is disjoint from the labels, roots and boundary tags.
Define its two readings by
\begin{equation}
 \operatorname{root}_{\mathrm{pre}}(\mathsf x_{u,m})=\mathsf r_u,
 \qquad
 \operatorname{stat}_{\mathrm{pre}}(\mathsf x_{u,m})=m .
 \label{FR01_S007_C0001_E02}
\end{equation}
The two readings jointly determine the copy. The subscripts
of the set name record the count proved below, not a premise.
\end{definition}

\begin{theorem}[Exact copy count and reconstruction]
\label{FR01_S007_C0002}
The joint reading of root and status is a bijection to the
root--status pair class. In particular,
\begin{equation}
 |\mathcal X_{12,\mathrm{pre}}|
 =|\mathcal R_{0,\mathrm{pre}}|\,|\mathcal S_{4,\mathrm{pre}}|
 =3\cdot4=12 .
 \label{FR01_S007_C0002_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0002]{Proof in the Appendix}.\par

The complete family and the equality criterion are substantive
parts of PS3. For example, deleting a single copy would leave
every root and every status represented but would destroy
surjectivity of the joint reading. Hence separate coverage
of roots and statuses alone does not force twelve copies.

\begin{proposition}[Boundary association is not copy identity]
\label{FR01_S007_C0003}
The composite
\(\beta_{\mathrm{pre}}\circ\operatorname{stat}_{\mathrm{pre}}\)
is defined precisely on the six copies at statuses zero and two.
Each of the two boundary tags has three preimages under it.
No copy belongs to the boundary class.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0003]{Proof in the Appendix}.\par

\subsubsection{Ordinary classes, root fibres and diagonal classes}
\begin{definition}[Three partitions of one copy class]
\label{FR01_S007_C0004}
For \(u\in\mathbb Z_3\), let \(\operatorname{rep}_3(u)\)
denote its unique integer representative in \(\{0,1,2\}\).
For \(m,t\in\mathbb Z_4\) define
\begin{equation}
 \begin{aligned}
 \mathsf{Ord}_m&=\{\mathsf x_{u,m}:u\in\mathbb Z_3\},\\
 \mathsf{Fib}_u&=\{\mathsf x_{u,m}:m\in\mathbb Z_4\},\\
 \mathsf{Diag}_t&=\{\mathsf x_{u,m}:
               \operatorname{rep}_3(u)-m\equiv t\pmod4\}.
 \end{aligned}
 \label{FR01_S007_C0004_E01}
\end{equation}
The representative in the last line is essential: a class modulo
three cannot be reduced modulo four without first specifying
a representative. These are the ordinary status classes, the
root fibres and the diagonal classes. Their indices have
different meanings.
\end{definition}

\begin{theorem}[Cardinalities and transverse intersections]
\label{FR01_S007_C0005}
The three families in Definition~\ref{FR01_S007_C0004} are
partitions of the same copy class, with
\begin{equation}
 \begin{aligned}
 |\mathsf{Ord}_m|&=|\mathsf{Diag}_t|=3,\qquad
 |\mathsf{Fib}_u|=4,\\
 |\mathsf{Ord}_m\cap\mathsf{Fib}_u|&=1,\qquad
 |\mathsf{Diag}_t\cap\mathsf{Fib}_u|=1 .
 \end{aligned}
 \label{FR01_S007_C0005_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0005]{Proof in the Appendix}.\par

\begin{theorem}[Ordinary--diagonal incidence]
\label{FR01_S007_C0006}
The remaining intersection is given by
\begin{equation}
 |\mathsf{Ord}_m\cap\mathsf{Diag}_t|=
 \begin{cases}
  0,&m+t\equiv3\pmod4,\\
  1,&m+t\not\equiv3\pmod4 .
 \end{cases}
 \label{FR01_S007_C0006_E01}
\end{equation}
In particular every ordinary class meets three diagonal
classes, every diagonal class meets three ordinary classes,
and their incidence array has one missing entry in every
row and column.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0006]{Proof in the Appendix}.\par
The complete incidence array, with rows indexed by \(m\)
and columns by \(t\), is
\begin{equation}
 \begin{pmatrix}
 1&1&1&0\\
 1&1&0&1\\
 1&0&1&1\\
 0&1&1&1
 \end{pmatrix}.
 \label{FR01_S007_C0006_E02}
\end{equation}
Its entries count intersections, not assigned values of
the records. The two four-class partitions are not the
same: no ordinary class equals a diagonal class, because
their intersection has at most one member while each
class has three.

The ordinary classes, root fibres and diagonal classes can be read from the same array in Figure~\ref{FR01_S007_F001}.

\begin{figure}[htbp]
\centering
\setlength{\tabcolsep}{12pt}
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{c|ccc}
 & Root \(0\) & Root \(1\) & Root \(2\)\\ \hline
 Status \(0\)& \(\mathsf x_{0,0}\,[D_0]\)&\(\mathsf x_{1,0}\,[D_1]\)&\(\mathsf x_{2,0}\,[D_2]\)\\
 Status \(1\)& \(\mathsf x_{0,1}\,[D_3]\)&\(\mathsf x_{1,1}\,[D_0]\)&\(\mathsf x_{2,1}\,[D_1]\)\\
 Status \(2\)& \(\mathsf x_{0,2}\,[D_2]\)&\(\mathsf x_{1,2}\,[D_3]\)&\(\mathsf x_{2,2}\,[D_0]\)\\
 Status \(3\)& \(\mathsf x_{0,3}\,[D_1]\)&\(\mathsf x_{1,3}\,[D_2]\)&\(\mathsf x_{2,3}\,[D_3]\)\\
\end{tabular}
\caption{One copy class, three partitions. The rows are the ordinary
classes, the columns are the root fibres, and the repeated tags \(D_t\)
mark the diagonal classes \(\mathsf{Diag}_t\). Each cell denotes a
single copy. The layout adds no relation to the copy class.}
\label{FR01_S007_F001}
\end{figure}

\begin{proposition}[Root--diagonal coordinates and their inverse]
\label{FR01_S007_C0007}
The copy class also has a lossless coordinate description
by \((u,t)\in\mathbb Z_3\times\mathbb Z_4\).
The coordinate change and its inverse are
\begin{equation}
 (u,m)\longmapsto (u,[\operatorname{rep}_3(u)-m]_4),
 \qquad
 (u,t)\longmapsto (u,[\operatorname{rep}_3(u)-t]_4).
 \label{FR01_S007_C0007_E01}
\end{equation}
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0007]{Proof in the Appendix}.\par

\subsubsection{The root-preserving advance}
\begin{definition}[Rootwise status pulse]
\label{FR01_S007_C0008}
Lift the selected status advance of
Definition~\ref{FR01_S006_C0009} to the copy class by
\begin{equation}
 \mathsf P_{4,\mathrm{pre}}(\mathsf x_{u,m})
       =\mathsf x_{u,[m+1]_4}.
 \label{FR01_S007_C0008_E01}
\end{equation}
The pulse package comprises the copy class, its two
readings and this selected permutation. The map acts on
copies, not on the separate boundary tags.
\end{definition}

\begin{theorem}[Pulse uniqueness, order and action on the partitions]
\label{FR01_S007_C0009}
The pulse is the unique map preserving the root reading
and advancing the status reading by one. It is a permutation
of exact order four and acts transitively on each root fibre.
It satisfies
\begin{equation}
 \begin{aligned}
 \mathsf P_{4,\mathrm{pre}}(\mathsf{Fib}_u)&=\mathsf{Fib}_u,\\
 \mathsf P_{4,\mathrm{pre}}(\mathsf{Ord}_m)&=\mathsf{Ord}_{m+1},\\
 \mathsf P_{4,\mathrm{pre}}(\mathsf{Diag}_t)&=\mathsf{Diag}_{t-1}.
 \end{aligned}
 \label{FR01_S007_C0009_E01}
\end{equation}
Here the ordinary and diagonal indices are reduced modulo four.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0009]{Proof in the Appendix}.\par

\begin{corollary}[Half-return and non-identification]
\label{FR01_S007_C0010}
The square of the pulse pairs the twelve copies into six
two-member orbits, exchanging statuses zero and two and
one and three within each root fibre. It has no fixed
points, and its square is the identity on the copy class.
The boundary closure cannot be evaluated on a pair
consisting of a copy and its pulse image.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0010]{Proof in the Appendix}.\par
The inverse pulse subtracts one from the status; selecting
the forward convention chooses between two available
directions. We have obtained three transverse partitions
and a four-step return within each root fibre. The choice
of how to enumerate all copies in one common cycle
requires a further placement, which we now specify.

\subsubsection{Recovering ordered pair data from a root fibre}
\begin{proposition}[Exact root--fibre and orientation reconstruction]
\label{FR01_S007_C0011}
For a copy $\mathsf x_{u,m}$ and either
$o\in\mathcal O_{\mathrm{pair}}$, define
\begin{equation}
 \operatorname{PairAt}_{\mathrm{pre}}(\mathsf x_{u,m},o)
 :=\operatorname{PairRec}_{\mathrm{pre}}^{-1}
      (\mathsf r_u,o).
 \label{FR01_S007_C0011_E01}
\end{equation}
The map
\[
 \mathcal X_{12,\mathrm{pre}}\times
       \mathcal O_{\mathrm{pair}}
 \longrightarrow
 \mathcal A_{\mathrm{pre}}^{\ne2}\times
       \mathcal S_{4,\mathrm{pre}},
 \qquad
 (\mathsf x_{u,m},o)\longmapsto
 (\operatorname{PairAt}_{\mathrm{pre}}(\mathsf x_{u,m},o),m)
\]
is bijective. Each ordered distinct-label record
corresponds to exactly four pairs on the source side,
one for each status of the same root fibre.
Neither the root coordinate alone nor the status
coordinate alone reconstructs the selected order.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S007_C0011]{Proof in the Appendix}.\par


\subsection{Positions, adjacency and distance classes}
\label{FR01_S008}
\subsubsection{Selected placement and successor}
\begin{definition}[Status-prioritized placement]
\label{FR01_S008_C0001}
Under PS5, place the copies at the residues modulo twelve by
\begin{equation}
 \operatorname{place}_{\mathrm{pre}}(\mathsf x_{u,m})
 = [3\operatorname{rep}_4(m)+\operatorname{rep}_3(u)]_{12},
 \label{FR01_S008_C0001_E01}
\end{equation}
where \(\operatorname{rep}_4(m)\) is the representative in
\(\{0,1,2,3\}\). We write the representatives simply as
\(m,u\) when integer expressions are used.
The placement keeps the three copies of each status
consecutive, and uses the same selected root order
within each status block. This is a choice of arrangement,
not a consequence of the copy count.
\end{definition}

\begin{equationcard}
\phantomsection\label{card:foundation:crt}
\textbf{Chinese remainder theorem for the address chart}\par The coprime moduli \(3,4\) give \(p\equiv4u+9t\pmod{12}\) for \(u=[p]_3,\ t=[p]_4\). This card concerns the finite coordinate reconstruction, not a multiplication rule.
\par\smallskip\noindent\textit{Derivation: }\hyperref[FR01_S008_C0002_E01]{Eq.~\ref*{FR01_S008_C0002_E01}}; \hyperref[proof:review:foundation:FR01_S008_C0002]{proof}.
\end{equationcard}

\begin{theorem}[Bijection and the two residue coordinates]
\label{FR01_S008_C0002}
The placement is bijective. Writing \(p\) for the representative
of an address in \(\{0,\ldots,11\}\), the inverse recovers
\(u=p\bmod3\) and \(m=\lfloor p/3\rfloor\).
Moreover the diagonal index of a copy equals its address
modulo four, and root--diagonal coordinates determine the
address by
\begin{equation}
 u=[p]_3,\qquad t=[p]_4,\qquad
 p\equiv4\operatorname{rep}_3(u)+9\operatorname{rep}_4(t)
       \pmod{12}.
 \label{FR01_S008_C0002_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0002]{Proof in the Appendix}.\par
This is the Chinese remainder correspondence for the
coprime moduli three and four, derived here by the explicit
inverse. It provides a coordinate description of this
finite class without adding copies. The address sets of
the diagonal classes are
\begin{equation}
 \begin{array}{ll}
 \mathsf{Diag}_0:\{0,4,8\},&\mathsf{Diag}_1:\{1,5,9\},\\
 \mathsf{Diag}_2:\{2,6,10\},&\mathsf{Diag}_3:\{3,7,11\}.
 \end{array}
 \label{FR01_S008_C0002_E02}
\end{equation}
The root fibres are the residues modulo three, whereas
the ordinary classes are the consecutive blocks
\(\{3m,3m+1,3m+2\}\).

\begin{definition}[Common successor and adjacency]
\label{FR01_S008_C0003}
Let \(\operatorname{succ}_{\mathrm{pre}}\) be the unique
permutation whose address advances by one modulo twelve.
Two distinct copies are adjacent if the address of either
is one more than that of the other modulo twelve.
These undirected edges define the selected cycle.
Adjacency is a relation between copies, independent
of evaluation of the boundary closure.
\end{definition}

\begin{theorem}[Carry rule, exact powers and action on classes]
\label{FR01_S008_C0004}
The successor has exact order twelve. Its action in the
ordinary coordinates is
\begin{equation}
 \operatorname{succ}_{\mathrm{pre}}(\mathsf x_{u,m})=
 \begin{cases}
  \mathsf x_{u+1,m},&u=0,1,\\
  \mathsf x_{0,m+1},&u=2,
 \end{cases}
 \label{FR01_S008_C0004_E01}
\end{equation}
with status arithmetic modulo four. In root--diagonal
coordinates every step increases both residues by one:
\begin{equation}
 (u,t)\longmapsto([u+1]_3,[t+1]_4).
 \label{FR01_S008_C0004_E02}
\end{equation}
In particular,
\begin{equation}
 \operatorname{succ}_{\mathrm{pre}}^3=\mathsf P_{4,\mathrm{pre}},
 \quad
 \operatorname{succ}_{\mathrm{pre}}^4:
     (u,t)\mapsto(u+1,t),\quad
 \operatorname{succ}_{\mathrm{pre}}^6:
     (u,t)\mapsto(u,t+2).
 \label{FR01_S008_C0004_E03}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0004]{Proof in the Appendix}.\par

\begin{corollary}[Partition transport and distinct returns]
\label{FR01_S008_C0005}
The successor transports root fibres and diagonal triples as
\begin{equation}
 \operatorname{succ}_{\mathrm{pre}}^k(\mathsf{Fib}_u)
    =\mathsf{Fib}_{u+k},\qquad
 \operatorname{succ}_{\mathrm{pre}}^k(\mathsf{Diag}_t)
    =\mathsf{Diag}_{t+k}.
 \label{FR01_S008_C0005_E01}
\end{equation}
Its third power transports ordinary classes by \(m\mapsto m+1\);
a single step does not transport an ordinary class to another
ordinary class. The fourth power acts transitively on each
diagonal triple, with exact order three on that triple.
The inverse successor is
\(\operatorname{rev}_{12,\mathrm{pre}}=\operatorname{succ}_{\mathrm{pre}}^{11}\),
and the antipodal map
\(\operatorname{ant}_{\mathrm{pre}}=\operatorname{succ}_{\mathrm{pre}}^6\)
is a fixed-point-free involution with six two-member orbits.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0005]{Proof in the Appendix}.\par

The chosen successor and the diagonal classes are shown in Figure~\ref{FR01_S008_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,70)
\put(0,65){\makebox(75,5){\small\bfseries Selected successor}}
\put(79,65){\makebox(67,5)[l]{\small\bfseries Diagonal classes}}
\put(65,51){\framebox(10,8){\small 0}}
\put(65,55){\vector(-1,0){9}}
\put(46,51){\framebox(10,8){\small 1}}
\put(46,55){\vector(-1,0){9}}
\put(27,51){\framebox(10,8){\small 2}}
\put(27,55){\vector(-1,0){9}}
\put(8,51){\framebox(10,8){\small 3}}
\put(13,51){\vector(0,-1){9}}
\put(8,34){\framebox(10,8){\small 4}}
\put(13,34){\vector(0,-1){9}}
\put(8,17){\framebox(10,8){\small 5}}
\put(13,17){\vector(0,-1){9}}
\put(8,0){\framebox(10,8){\small 6}}
\put(18,4){\vector(1,0){9}}
\put(27,0){\framebox(10,8){\small 7}}
\put(37,4){\vector(1,0){9}}
\put(46,0){\framebox(10,8){\small 8}}
\put(56,4){\vector(1,0){9}}
\put(65,0){\framebox(10,8){\small 9}}
\put(70,8){\vector(0,1){9}}
\put(65,17){\framebox(10,8){\small 10}}
\put(70,25){\vector(0,1){9}}
\put(65,34){\framebox(10,8){\small 11}}
\put(70,42){\vector(0,1){9}}
\put(12,27){\makebox(49,6){$p\longmapsto[p+1]_{12}$}}
\put(79,53){\makebox(67,6)[l]{$D_0:\ 0,\ 4,\ 8$}}
\put(79,43){\makebox(67,6)[l]{$D_1:\ 1,\ 5,\ 9$}}
\put(79,33){\makebox(67,6)[l]{$D_2:\ 2,\ 6,\ 10$}}
\put(79,23){\makebox(67,6)[l]{$D_3:\ 3,\ 7,\ 11$}}
\put(79,10){\makebox(67,5)[l]{\scriptsize \(D_t=\mathsf{Diag}_t\) in address notation}}
\end{picture}
\caption{The twelve-cycle and its diagonal classes in address notation.
Arrows specify the chosen successor, drawn counterclockwise. The drawing is schematic:
separation is counted in adjacency steps, not drawn lengths.}
\label{FR01_S008_F001}
\end{figure}

\subsubsection{Reference-dependent three-way address partition}
\begin{proposition}[Three groups of four within the selected placement]
\label{FR01_S008_C0021}
Fix the reference address zero in the bijective placement of
Definition~\ref{FR01_S008_C0001}. As \emph{address subsets}, not
new primitive members, define
\begin{equation}
 \begin{aligned}
 \mathcal A^{(0)}_{\rm addr}
  &=\{r\in\mathbb Z_{12}:r\equiv0\pmod3\}
    =\{0,3,6,9\},\\
 \mathcal A^{({\rm o})}_{\rm addr}
  &=\{r:r\not\equiv0\pmod3,\ r\equiv1\pmod2\}
    =\{1,5,7,11\},\\
 \mathcal A^{({\rm e})}_{\rm addr}
  &=\{r:r\not\equiv0\pmod3,\ r\equiv0\pmod2\}
    =\{2,4,8,10\}.
 \end{aligned}
 \label{FR01_S008_C0021_E01}
\end{equation}
These subsets are disjoint, cover all twelve addresses and
have four members each. For any diagonal address triple
$\{t,t+4,t+8\}$, $0\le t\le3$, precisely one address
belongs to $\mathcal A^{(0)}_{\rm addr}$ and the other
two belong to $\mathcal A^{({\rm e})}_{\rm addr}$ if
$t$ is even, or $\mathcal A^{({\rm o})}_{\rm addr}$
if $t$ is odd. Every \emph{basic placement block}
$\{3m,3m+1,3m+2\}$, $0\le m\le3$, contains
one address from each group. This last assertion
does not extend to arbitrary sliding three-address blocks.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0021]{Proof in the Appendix}.\par

\subsubsection{Relabeling and distance}
\begin{proposition}[Placement equivalences and their scope]
\label{FR01_S008_C0006}
Translations of the address origin and global reversal,
\(p\mapsto p+c\) and \(p\mapsto -p+c\), preserve undirected
adjacency. A root renaming gives an isomorphic labeled
construction when the placement and all relations are
transported with that renaming. An arbitrary root renaming
need not preserve adjacency with placement held fixed.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0006]{Proof in the Appendix}.\par

\begin{definition}[Directed residue and undirected separation]
\label{FR01_S008_C0007}
For copies \(x,y\) with addresses \(p,s\), put
\begin{equation}
 \delta_{12}(x,y)=\operatorname{rep}_{12}([s-p]_{12}),\qquad
 \Delta_{12}(x,y)=\min\{\delta_{12}(x,y),12-\delta_{12}(x,y)\}.
 \label{FR01_S008_C0007_E01}
\end{equation}
The first records directed residue; the second is the
minimum number of adjacency steps. Here
\(\operatorname{rep}_{12}\) takes values in \(\{0,\ldots,11\}\).
\end{definition}

\begin{theorem}[Shortest paths on the selected cycle]
\label{FR01_S008_C0008}
The minimum number of adjacency steps between two copies
is \(\Delta_{12}\). For distinct non-antipodal copies
the shorter route around the cycle is unique. At separation
six there are exactly two shortest routes, of length six.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0008]{Proof in the Appendix}.\par

\subsubsection{Complete separation census}
\begin{definition}[Unordered and ordered strata]
\label{FR01_S008_C0009}
For \(1\le d\le6\) and \(0\le d\le6\), respectively, set
\begin{equation}
 \begin{aligned}
 \mathcal P_d^{\mathrm{pre}}&=
   \{\{x,y\}:x,y\in\mathcal X_{12,\mathrm{pre}},\
                         \Delta_{12}(x,y)=d\},\\
 \mathcal Q_d^{\mathrm{pre}}&=
   \{(x,y)\in\mathcal X_{12,\mathrm{pre}}^2:
                         \Delta_{12}(x,y)=d\}.
 \end{aligned}
 \label{FR01_S008_C0009_E01}
\end{equation}
\end{definition}

\begin{theorem}[All strata and their cardinalities]
\label{FR01_S008_C0010}
The six positive unordered strata partition the distinct
unordered pairs. The seven ordered strata partition the
entire ordered pair class. Their counts are
\begin{equation}
 \begin{array}{c|rrrrrrr}
 d&0&1&2&3&4&5&6\\ \hline
 |\mathcal P_d^{\mathrm{pre}}|&--&12&12&12&12&12&6\\
 |\mathcal Q_d^{\mathrm{pre}}|&12&24&24&24&24&24&12
 \end{array}
 \label{FR01_S008_C0010_E01}
\end{equation}
where the dash marks a stratum not defined in the
unordered distinct-pair family.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0010]{Proof in the Appendix}.\par

\begin{proposition}[Direction and reversal]
\label{FR01_S008_C0011}
For \(1\le d\le5\) the directed residue distinguishes the
two formal tags
\begin{equation}
 \epsilon_{12}(x,y)=
 \begin{cases}
 \mathsf{fwd}_{12},&\delta_{12}(x,y)=d,\\
 \mathsf{rev}_{12},&\delta_{12}(x,y)=12-d .
 \end{cases}
 \label{FR01_S008_C0011_E01}
\end{equation}
Ordered-pair reversal exchanges these tags. At separation
six, reversal preserves the directed residue, which is six,
but still exchanges the distinct ordered records.
In particular the reversal orbits number twelve in
\(\mathcal Q_5^{\mathrm{pre}}\) and six in
\(\mathcal Q_6^{\mathrm{pre}}\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0011]{Proof in the Appendix}.\par

\subsubsection{Conditional selection of the admissible radius}
A Boolean admissibility predicate must be specified independently
of closure, as required by PR6. A cycle by itself cannot
select which of its separation classes are admitted.
We therefore make the conditions on the predicate explicit,
including the precise support condition of the signed
incidence test.

\begin{definition}[Isotropic monotone admissibility family]
\label{FR01_S008_C0012}
Consider the family of predicates parameterized by an integer
\(\varrho_{\mathrm{adm}}\in\{0,1,2,3,4,5,6\}\):
\begin{equation}
 \operatorname{Adm}_{\mathrm{pre}}(x,y)=1_{\mathrm{Bool}}
 \quad\Longleftrightarrow\quad
 \Delta_{12}(x,y)\le\varrho_{\mathrm{adm}} .
 \label{FR01_S008_C0012_E01}
\end{equation}
The other value is \(0_{\mathrm{Bool}}\).
The threshold form is an explicit restriction on the class
of predicates: it includes all equal separations together
and admits smaller separations whenever a larger one is
admitted. Neither the threshold form nor its value follows
from the cycle alone.
\end{definition}

\begin{proposition}[Adjacent diagonal support]
\label{FR01_S008_C0013}
Fix \(x\in\mathsf{Diag}_t\) at address \(p\).
The three members of \(\mathsf{Diag}_{t+1}\) have
addresses \(p+1,p-3,p+5\) modulo twelve. Their separations
from \(x\) are respectively one, three and five.
Consequently the number of admitted entries in this
three-member row is
\begin{equation}
 \begin{array}{c|rrrrrrr}
 \varrho_{\mathrm{adm}}&0&1&2&3&4&5&6\\ \hline
 \text{row support size}&0&1&1&2&2&3&3 .
 \end{array}
 \label{FR01_S008_C0013_E01}
\end{equation}
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0013]{Proof in the Appendix}.\par

\begin{assumption}[Sector requirements with explicit incidence support]
\label{FR01_S008_C0014}
Within the threshold family, retain the following requirements.
\begin{description}
 \item[B1.] Every pair of members of any one diagonal triple
 is admitted.
 \item[B2.] For each diagonal \(\mathsf{Diag}_t\), at least
 one representative \(x_t\) in it admits a row of three
 integer incidence labels indexed by the three roots of
 the next diagonal. The entry is zero exactly when the
 corresponding pair is not admitted; every admitted entry
 is either \(+1\) or \(-1\). The sum of the three entries
 must be zero.
\end{description}
The labels in B2 are auxiliary incidence weights for a
balance test, not values of copies or boundary closure.
The support equality is part of B2: omitting an admitted
entry or assigning it a weight of a different magnitude
is not allowed in this test. The stronger version requiring
a row for every representative will also be checked.
\end{assumption}

\begin{theorem}[Radius four under the stated sector requirements]
\label{FR01_S008_C0015}
Among threshold predicates, B1 and B2 together hold for
exactly the radius four. At radius four B2 can in fact
be satisfied for every source copy.
\begin{equation}
 \boxed{\varrho_{\mathrm{adm}}=4}.
 \label{FR01_S008_C0015_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0015]{Proof in the Appendix}: \hyperref[FR01_S008_C0015_E02]{Eq.~\ref*{FR01_S008_C0015_E02}}.\par

\begin{obstruction}[Scope and premise-deletion witnesses]
\label{FR01_S008_C0016}
The radius is not selected by the cycle alone. The result
also cannot be inferred from just B1, from just B2,
or from B1 and a balance test with unrestricted nonzero
integer weights.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0015:2]{Proof in the Appendix}.\par
The older direct selection of radius four is equivalent
to its two-sector characterization only in the specified
threshold family with the declared support and balance
conditions. The support calculation above supplies the
step connecting admission of separation five to the
impossibility of a three-entry unit balance.

\begin{corollary}[Admitted and excluded records]
\label{FR01_S008_C0017}
Under the radius-four conditions the Boolean predicate has
\begin{equation}
 \begin{aligned}
 |\operatorname{Adm}_{\mathrm{pre}}^{-1}(1_{\mathrm{Bool}})|
    &=12+4\cdot24=108,\\
 |\operatorname{Adm}_{\mathrm{pre}}^{-1}(0_{\mathrm{Bool}})|
    &=24+12=36.
 \end{aligned}
 \label{FR01_S008_C0017_E01}
\end{equation}
Of the admitted records, 96 are distinct-entry ordered
pairs, equivalent to 48 unordered pairs. Every source
copy has nine admitted partners including itself and
three excluded partners.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0017]{Proof in the Appendix}.\par

\subsubsection{Boundary strata and retained direction information}
\begin{definition}[Retained outer strata and side-record extension]
\label{FR01_S008_C0018}
Define
\(\mathcal W_{5,\mathrm{pre}}=\mathcal Q_5^{\mathrm{pre}}\) and
\(\mathcal W_{6,\mathrm{pre}}=\mathcal Q_6^{\mathrm{pre}}\).
These retain the original ordered pairs, including their
endpoints, whether or not the predicate admits them.
For the antipodal stratum introduce the optional tagged
extension and its forgetting map
\begin{equation}
 \widetilde{\mathcal W}_{6,\mathrm{pre}}
  =\mathcal W_{6,\mathrm{pre}}\times\mathcal O_{\mathrm{pair}},
 \qquad \operatorname{For}_6(w,o)=w .
 \label{FR01_S008_C0018_E01}
\end{equation}
The side tag can distinguish the two shortest routes if
such a reading is specified using the selected direction.
It is not an additional endpoint or an altered predicate.
\end{definition}

\begin{theorem}[Exact fold loss and minimal repair]
\label{FR01_S008_C0019}
The two retained strata have respectively 24 and 12
members. The extension has 24 members, and its forgetting
map is surjective with two-member fibres. It has no left
inverse. Right selectors exist, but none is invariant under
the global exchange of the two side tags that leaves
every base record unchanged. Two tags suffice and are
necessary to retain both choices for every base record.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0019]{Proof in the Appendix}.\par
The two strata are genuine finite relations, not erased
inputs. Their Boolean rejection is a property of the
selected predicate. It neither defines a closure value
nor removes the ordered endpoint data. In particular,
the distance-six ambiguity is precisely the distinction
between two shortest routes with the same ordered
endpoints; it is not loss of the endpoint order itself.

This completes the common cycle, its three partitions,
its separation classes and the conditional admissibility
window. The address count, the two distinguished boundary
strata and their records will be retained separately
from any evaluations. The next relational question is
how simultaneous changes of both addresses preserve
certain pair readings.
\subsubsection{Exact status-block and root-fibre separation census}
\begin{theorem}[The four-by-four Boolean-window incidence matrices]
\label{FR01_S008_C0020}
Assume the threshold predicate of
Definition~\ref{FR01_S008_C0012} with the radius
four selected by Theorem~\ref{FR01_S008_C0015}.
For status blocks
$\mathsf{Ord}_m$, $m\in\mathbb Z_4$, let
$A_{\rm adm}^{\rm blk}(m,n)$ count ordered pairs
$(x,y)\in\mathsf{Ord}_m\times\mathsf{Ord}_n$
with distinct endpoints at separation at most four.
Let $A_d^{\rm blk}(m,n)$ count ordered pairs
at separation $d\in\{0,5,6\}$, including equality
for $d=0$. The four integer matrices are
\begin{equation}
 \begin{aligned}
 A_{\rm adm}^{\rm blk}
 &=\begin{pmatrix}6&8&2&8\\8&6&8&2\\2&8&6&8\\8&2&8&6\end{pmatrix},
 &
 A_5^{\rm blk}
 &=\begin{pmatrix}0&1&4&1\\1&0&1&4\\4&1&0&1\\1&4&1&0\end{pmatrix},\\
 A_6^{\rm blk}
 &=\begin{pmatrix}0&0&3&0\\0&0&0&3\\3&0&0&0\\0&3&0&0\end{pmatrix},
 &
 A_0^{\rm blk}&=3I_4.
 \end{aligned}
 \label{FR01_S008_C0020_E01}
\end{equation}
Their entry sums are respectively $96,24,12,12$,
which account for all $12^2=144$ ordered pairs.
For each root fibre $\mathsf{Fib}_u$ the selected
addresses are $\{u,u+3,u+6,u+9\}$; among its
twelve distinct ordered pairs, eight have
separation three and four have separation six.
Thus the admitted distinct-pair relation restricted
to a root fibre is a four-cycle.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0020]{Proof in the Appendix}.\par

\begin{theorem}[Complete relabelling symmetry of the selected twelve-cycle]
\label{FR01_S008_C0022}
For the undirected adjacency relation on the
twelve selected addresses, the full automorphism
group consists of the twenty-four maps
\begin{equation}
 r\longmapsto c+r\quad\hbox{or}\quad
 r\longmapsto c-r\pmod{12},
 \qquad c\in\mathbb Z_{12}.
 \label{FR01_S008_C0022_E01}
\end{equation}
It is the familiar dihedral symmetry group of a
twelve-cycle. If the chosen directed successor is
also required to be preserved, precisely the twelve
translations remain. In contrast, arbitrary
reindexing of the root tags is an isomorphism of
the transported \emph{typed construction}, not
necessarily an automorphism at fixed placement.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S008_C0022]{Proof in the Appendix}.\par


\subsection{Four residues and synchronized transport}
\label{FR01_S009}
\subsubsection{Pair readings and their parity}
The common placement has supplied a finite address to each copy.
A single address has a root residue and a diagonal residue. An
ordered pair carries further information that is not contained in
either of those single-copy readings. We now construct such a pair
reading and determine exactly what it retains and what it forgets.

\begin{definition}[Residue-sum and accepted direction]
\label{FR01_S009_C0001}
For every ordered pair of copies \(x,y\), let \(p,s\) denote
their address representatives in \(\{0,\ldots,11\}\). Set
\begin{equation}
 \kappa_4(x,y)=[p+s]_4 .
 \label{FR01_S009_C0001_E01}
\end{equation}
This is well defined on addresses modulo twelve, because changing
either representative by a multiple of twelve leaves its residue
modulo four unchanged.
On the accepted ordered-pair domain of
Corollary~\ref{FR01_S008_C0017}, define
\begin{equation}
 \varepsilon_{\mathrm{acc}}(x,y)=
 \begin{cases}
 \mathsf 0_{\mathrm{dir}},&\delta_{12}(x,y)=0,\\
 \mathsf{fwd}_{12},&1\le\delta_{12}(x,y)\le4,\\
 \mathsf{rev}_{12},&8\le\delta_{12}(x,y)\le11 .
 \end{cases}
 \label{FR01_S009_C0001_E02}
\end{equation}
The three cases are exhaustive and disjoint on that domain.
The first value is a distinguished direction-status tag, not
a numerical value assigned to the pair.
\end{definition}

\begin{proposition}[Sum, directed difference and parity]
\label{FR01_S009_C0002}
For all ordered pairs, not only the accepted ones,
\begin{equation}
 \begin{aligned}
 \kappa_4(x,y)&=[2p+\delta_{12}(x,y)]_4,\\
 \kappa_4(x,y)&=\kappa_4(y,x),\\
 \kappa_4(x,y)&\equiv\Delta_{12}(x,y)\pmod2 .
 \end{aligned}
 \label{FR01_S009_C0002_E01}
\end{equation}
In particular the parity of the sum reading is determined
by separation, but its full residue generally is not.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0002]{Proof in the Appendix}.\par

\subsubsection{Exact cardinalities of the residue classes}
\begin{theorem}[Complete separation--residue census]
\label{FR01_S009_C0003}
The joint distribution of separation and sum residue on the
full ordered-pair domain is
\begin{equation}
\begin{array}{c|rrrr|r}
 d&\kappa=0&\kappa=1&\kappa=2&\kappa=3&\text{Total}\\ \hline
 0&6&0&6&0&12\\
 1&0&12&0&12&24\\
 2&12&0&12&0&24\\
 3&0&12&0&12&24\\
 4&12&0&12&0&24\\ \hline
 5&0&12&0&12&24\\
 6&6&0&6&0&12\\ \hline
 \text{All}&36&36&36&36&144
\end{array}
\label{FR01_S009_C0003_E01}
\end{equation}
Consequently the admitted and excluded residue counts are,
respectively,
\begin{equation}
 (30,24,30,24),\qquad (6,12,6,12).
 \label{FR01_S009_C0003_E02}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0003]{Proof in the Appendix}.\par
The two even accepted fibres together contain sixty
pairs, whereas the two odd accepted fibres contain
forty-eight. This difference is explained completely
by the twelve equal-entry pairs. On the admitted
distinct-entry domain the four sum fibres each have
twenty-four members. Neither the parity distinction
nor the residue census assigns a value to a pair.

\subsubsection{Synchronized shifts and complete orbit invariants}
\begin{definition}[Two-step shift and accepted signature]
\label{FR01_S009_C0004}
Define the simultaneous two-step permutation on the full
ordered-pair domain by
\begin{equation}
 \Sigma_2(x,y)=
 (\operatorname{succ}_{\mathrm{pre}}^2 x,
  \operatorname{succ}_{\mathrm{pre}}^2 y).
 \label{FR01_S009_C0004_E01}
\end{equation}
On the admitted domain define the joint signature
\begin{equation}
 \Omega_{\mathrm{pre}}(x,y)=
 (\Delta_{12}(x,y),\kappa_4(x,y),
  \varepsilon_{\mathrm{acc}}(x,y)).
 \label{FR01_S009_C0004_E02}
\end{equation}
The image of the signature, rather than the entire
unrestricted product of the three value classes, is its
class of attained records.
\end{definition}

\begin{proposition}[Shift invariance and exact orbit length]
\label{FR01_S009_C0005}
Simultaneously advancing the two addresses by \(h\)
preserves the directed residue and the separation, and
changes the sum residue by \(2h\) modulo four:
\begin{equation}
 \begin{aligned}
 \delta_{12}(p+h,s+h)&=\delta_{12}(p,s),\\
 \kappa_4(p+h,s+h)&=\kappa_4(p,s)+[2h]_4 .
 \end{aligned}
 \label{FR01_S009_C0005_E01}
\end{equation}
Here the readings on addresses mean the corresponding
readings on their unique copies. Every \(\Sigma_2\)-orbit
has exactly six members, and the admitted and excluded
domains are separately invariant.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0005]{Proof in the Appendix}.\par

\begin{theorem}[Complete two-step invariants on all ordered pairs]
\label{FR01_S009_C0006}
Two ordered address pairs belong to the same
\(\Sigma_2\)-orbit if and only if their directed residues
and their sum residues agree. Equivalently the invariant
can be expressed as the directed residue and the parity
of the first address.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0006]{Proof in the Appendix}.\par

\begin{theorem}[Eighteen admitted orbits and explicit representatives]
\label{FR01_S009_C0007}
The accepted signature has eighteen attained values.
Every fibre is one complete six-member
\(\Sigma_2\)-orbit. For a signature \((d,k,o)\) in its
image define the signed integer representative
\begin{equation}
 \ell(d,o)=
 \begin{cases}
 0,&o=\mathsf 0_{\mathrm{dir}},\\
 d,&o=\mathsf{fwd}_{12},\\
 -d,&o=\mathsf{rev}_{12}.
 \end{cases}
 \label{FR01_S009_C0007_E01}
\end{equation}
The unique first-address parity \(a\in\{0,1\}\) is
specified by \(2a\equiv k-\ell(d,o)\pmod4\).
The entire fibre is recovered from the representative
\((a,[a+\ell(d,o)]_{12})\) by simultaneous two-step shifts.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0007]{Proof in the Appendix}.\par
This proof establishes the individual fibres directly.
In particular the quotient \(108/18=6\) is a consequence,
not a replacement for proving equality of the fibre sizes.

\begin{proposition}[Each signature coordinate carries information]
\label{FR01_S009_C0008}
Deleting any one of the three coordinates of
\(\Omega_{\mathrm{pre}}\) destroys its ability to distinguish
all eighteen orbits.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0008]{Proof in the Appendix}.\par
The three-coordinate form is irredundant under deletion
of its named readings, not a claim that no other
encoding is possible. The two-coordinate directed
residue and first-address parity form is an equivalent
encoding. A class with fewer than eighteen distinct
tags cannot encode all eighteen orbits injectively.

\subsubsection{One-step transport, reversal and retained outer strata}
\begin{proposition}[Transport of the orbit signatures]
\label{FR01_S009_C0009}
A simultaneous one-step shift changes the sum residue
from \(k\) to \(k+2\) modulo four, while preserving
separation and direction. Pair reversal preserves sum
residue and separation; it exchanges the forward and
reverse direction tags on admitted distinct-entry
pairs and preserves the equal-entry tag.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0009]{Proof in the Appendix}.\par

\begin{corollary}[Outer-stratum orbit census]
\label{FR01_S009_C0010}
On the retained separation-five stratum there are
four two-step orbits; on the retained separation-six
stratum there are two. The full ordered-pair domain
has twenty-four two-step orbits. In the separation-six
stratum ordered reversal coincides with \(\Sigma_2^3\).
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S009_C0010]{Proof in the Appendix}.\par

The two orbits separated by first-address parity are shown in Figure~\ref{FR01_S009_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,50)
\put(0,44){\makebox(146,5){\small\bfseries Two-step orbits at directed residue one}}
\put(0,34){\makebox(24,6)[l]{\scriptsize Even start}}
\put(0,14){\makebox(24,6)[l]{\scriptsize Odd start}}
\multiput(25,33)(20,0){6}{\framebox(17,8){}}
\multiput(25,13)(20,0){6}{\framebox(17,8){}}
\put(25,33){\makebox(17,8){\scriptsize \((0,1)\)}}
\put(45,33){\makebox(17,8){\scriptsize \((2,3)\)}}
\put(65,33){\makebox(17,8){\scriptsize \((4,5)\)}}
\put(85,33){\makebox(17,8){\scriptsize \((6,7)\)}}
\put(105,33){\makebox(17,8){\scriptsize \((8,9)\)}}
\put(125,33){\makebox(17,8){\scriptsize \((10,11)\)}}
\put(25,13){\makebox(17,8){\scriptsize \((1,2)\)}}
\put(45,13){\makebox(17,8){\scriptsize \((3,4)\)}}
\put(65,13){\makebox(17,8){\scriptsize \((5,6)\)}}
\put(85,13){\makebox(17,8){\scriptsize \((7,8)\)}}
\put(105,13){\makebox(17,8){\scriptsize \((9,10)\)}}
\put(125,13){\makebox(17,8){\scriptsize \((11,0)\)}}
\multiput(42,37)(20,0){5}{\vector(1,0){3}}
\multiput(42,17)(20,0){5}{\vector(1,0){3}}
\put(25,26){\makebox(117,5){\scriptsize \(\kappa=1\) throughout; final pair returns to first}}
\put(25,6){\makebox(117,5){\scriptsize \(\kappa=3\) throughout; final pair returns to first}}
\end{picture}
\caption{The two complete simultaneous two-step orbits for
directed residue one. The first-address parity distinguishes
them; a simultaneous one-step shift interchanges the two
orbits. Each box is an ordered address pair, not a new copy.}
\label{FR01_S009_F001}
\end{figure}

The four residue classes and the orbit signatures
are relations and readings on an already constructed
finite class. They neither enlarge that class nor
supply values for ordered pairs. They will remain
available in the complete relational package.

\subsection{Assembly and cardinality of the complete relational domain}
\label{FR01_S010}
\subsubsection{Distinguishing objects from their records}
The preceding constructions have produced labels, roots,
status copies, boundary tags and several kinds of records.
A count of the complete domain requires stating exactly
which types are its members. In particular, a record
describing an object must not be counted again
as another member unless the construction explicitly
includes it.

\begin{definition}[Selected disjoint domain]
\label{FR01_S010_C0001}
Select the domain consisting of the two boundary tags,
the original selected labels and the complete root--status
copy class:
\begin{equation}
 \mathcal D_{17,\mathrm{pre}}
 :=\mathcal B_{\mathrm{pre}}\sqcup
   \mathcal A_{\mathrm{pre}}\sqcup
   \mathcal X_{12,\mathrm{pre}} .
 \label{FR01_S010_C0001_E01}
\end{equation}
The number in the notation records the cardinality
established below. This domain-selection convention is
explicit: the root class, orientation classes, pair
records and their side tags are retained separately as
descriptive records. They do not provide additional
members of the displayed union.
\end{definition}
For a precise set construction, each summand may be
regarded as tagged by its type. Distinct tags guarantee
disjointness regardless of whether the contents of
records have the same printed form. The label and
boundary types were specified in
Definition~\ref{FR01_S002_C0001}; the copy type and its
separation from these types were established in
Definition~\ref{FR01_S007_C0001}.
Thus the disjoint-union notation records existing type
separation rather than an identification of classes.

\begin{theorem}[Exact cardinality]
\label{FR01_S010_C0002}
Under the stated domain selection, primitive requirements
and minimum selections, the complete domain has
\begin{equation}
 \boxed{|\mathcal D_{17,\mathrm{pre}}|=2+3+12=17.}
 \label{FR01_S010_C0002_E01}
\end{equation}
It has exactly two boundary members, three label members
and twelve copy members.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S010_C0002]{Proof in the Appendix}.\par

The three types in the selected domain are distinguished in Figure~\ref{FR01_S010_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,75)
\put(0,68){\makebox(146,5){\small\bfseries Complete typed domain}}
\put(1,26){\framebox(32,37){}}
\put(37,26){\framebox(32,37){}}
\put(73,26){\framebox(72,37){}}
\put(1,56){\makebox(32,5){\scriptsize Boundary tags}}
\put(37,56){\makebox(32,5){\scriptsize Original labels}}
\put(73,56){\makebox(72,5){\scriptsize Root--status copies}}
\put(1,48){\makebox(32,6){\(\mathfrak b_{\mathrm d}\quad\mathfrak b_{\mathrm m}\)}}
\put(37,48){\makebox(32,6){\(\mathsf a_0\quad\mathsf a_1\quad\mathsf a_2\)}}
\put(1,32){\makebox(32,8){\Large 2}}
\put(37,32){\makebox(32,8){\Large 3}}
\multiput(80,33)(20,0){3}{\framebox(18,20){}}
\multiput(80,38)(20,0){3}{\line(1,0){18}}
\multiput(80,43)(20,0){3}{\line(1,0){18}}
\multiput(80,48)(20,0){3}{\line(1,0){18}}
\put(80,28){\makebox(18,5){\scriptsize Root 0}}
\put(100,28){\makebox(18,5){\scriptsize Root 1}}
\put(120,28){\makebox(18,5){\scriptsize Root 2}}
\put(1,15){\makebox(144,8){\large \(2+3+(3\cdot4)=17\)}}
\put(1,3){\makebox(144,8){\scriptsize Root tags, addresses and pair records remain separate descriptions.}}
\end{picture}
\caption{The selected domain is the disjoint union of three
types. The twelve copy cells are organized in three root
fibres of four statuses. Root names identify columns but
do not add cells. The count follows from the construction.}
\label{FR01_S010_F001}
\end{figure}

\begin{proposition}[No double counting of root origin correspondence]
\label{FR01_S010_C0003}
The root constructor and the copy readings do not add
the three root tags to the selected domain. If the
domain-selection convention were changed to include
the root tags as a fourth disjoint summand, the
resulting set would have twenty members instead.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S010_C0003]{Proof in the Appendix}.\par
The complementary root construction and the
directional record remain fully specified even
though their records are not additional domain
members. In the same way, the status labels and
addresses are coordinates of copies, not additional
copies. This separation retains the information
without counting its several readings as new objects.

\subsubsection{General count and conditional minimality}
\begin{theorem}[Minimum within the complete-copy family]
\label{FR01_S010_C0004}
Keep two boundary tags, use \(n\) distinct labels and
one root for each unordered distinct pair, and use
a cyclic class of size \(q\) with one copy per
root and status. Under the same disjoint-domain
selection the generic count is
\begin{equation}
 N(n,q)=2+n+q\binom n2 .
 \label{FR01_S010_C0004_E01}
\end{equation}
Under PR3 and the non-minimum status conditions of PS2,
the allowed integers satisfy \(n\ge3\) and \(q\) even
with \(q\ge4\). On this family the unique pair of
cardinal parameters attaining the minimum \(N=17\)
is \((n,q)=(3,4)\).
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S010_C0004]{Proof in the Appendix}: \hyperref[FR01_S010_C0004_E02]{Eq.~\ref*{FR01_S010_C0004_E02}}.\par
This establishes a conditional minimum on the
stated family, even if the separate minimum
choices in PS1 and PS2 are suspended. It does
not establish uniqueness among every imaginable
relational construction. The two boundary tags,
the use of unordered distinct pairs, the full
root--status copy convention and the selected
three-type domain all remain substantive inputs.
If one of them is replaced, the count must be
recomputed. The orientation convention PS4,
placement convention PS5, admissibility conditions
B1--B2 and parsing convention PS6 are not needed
for the cardinality calculation. They contribute
other properties to the selected package.

\subsubsection{Partial closure on the assembled domain}
\begin{definition}[Domain-typed extension of the closure record]
\label{FR01_S010_C0005}
Regard the existing boundary closure of
Definition~\ref{FR01_S004_C0002} as a partial map
on the selected domain:
\begin{equation}
 \operatorname{Cl}^{\mathcal D}_{\mathrm{pre}}:
 \mathcal D_{17,\mathrm{pre}}^2
 \rightharpoonup\mathcal D_{17,\mathrm{pre}},
 \qquad
 \operatorname{Dom}(\operatorname{Cl}^{\mathcal D}_{\mathrm{pre}})
   =\{(\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})\},
 \label{FR01_S010_C0005_E01}
\end{equation}
with
\begin{equation}
 \operatorname{Cl}^{\mathcal D}_{\mathrm{pre}}
      (\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})
      =\mathfrak b_{\mathrm d}.
 \label{FR01_S010_C0005_E02}
\end{equation}
The superscript records the enlarged ambient input and
output classes, not an enlargement of the graph.
\end{definition}
This map exists because the sole input and the sole
output of the boundary graph all belong to the
assembled domain. Its restriction to boundary inputs
with boundary outputs is exactly the earlier closure
record. It is the unique partial map on the enlarged
ambient classes with that exact graph. Merely agreeing
with the boundary map on boundary inputs would not
force the graph to remain a singleton: additional
values on non-boundary inputs could then be declared.
The exact-domain clause is therefore essential.
There are \(17^2=289\) ordered pairs in the ambient
input class and just one defined closure record.
The other 288 pairs are outside the stated domain.
Undefinedness is not a numerical value or a Boolean
rejection. The previously defined Boolean predicate
on copy pairs has its own domain and meaning.

\begin{proposition}[Ordered type-block census]
\label{FR01_S010_C0006}
The nine ordered type blocks of
\(\mathcal D_{17,\mathrm{pre}}^2\) are disjoint and have
the cardinalities
\begin{equation}
 \begin{array}{c|rrr|r}
 &\mathcal B_{\mathrm{pre}}&\mathcal A_{\mathrm{pre}}&
       \mathcal X_{12,\mathrm{pre}}&\text{Total}\\ \hline
 \mathcal B_{\mathrm{pre}}&4&6&24&34\\
 \mathcal A_{\mathrm{pre}}&6&9&36&51\\
 \mathcal X_{12,\mathrm{pre}}&24&36&144&204\\ \hline
 \text{Total}&34&51&204&289
 \end{array}
 \label{FR01_S010_C0006_E01}
\end{equation}
Only the boundary--boundary block contains the
specified closure input.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S010_C0006]{Proof in the Appendix}.\par

The selected finite domain, its distinguished
boundary graph, root origin correspondence records, copy partitions,
selected permutations and pair readings are now
available together. The count of its members has
been proved without treating the records of those
members as additional objects. The next construction
specifies the unary return-type record and the direct
relation restrictions on mixed types. Neither
restriction is implied merely by the disjointness
or cardinalities proved here.

\subsection{Unary mark and cross-domain exclusions}
\label{FR01_S011}
\subsubsection{The unary return record}
The assembled domain distinguishes the boundary tags from the
labels and root--status copies. We now introduce the unary
return record named in Definition~\ref{FR01_S005_C0014},
with its own domain and codomain.

\begin{definition}[Non-boundary domain and marker]
\label{FR01_S011_C0001}
Let
\begin{equation}
 \mathcal N_{\mathrm{pre}}=
 \mathcal A_{\mathrm{pre}}\sqcup\mathcal X_{12,\mathrm{pre}},
 \qquad
 \mathcal S_{\mathrm{self},\mathrm{pre}}=\{\mathsf s_{\mathrm{nb}}\}.
 \label{FR01_S011_C0001_E01}
\end{equation}
The marker is a separately tagged record, chosen outside
\(\mathcal D_{17,\mathrm{pre}}\) and the root class. Define
\begin{equation}
 \operatorname{Self}_{\mathrm{pre}}:
 \mathcal N_{\mathrm{pre}}\longrightarrow
 \mathcal S_{\mathrm{self},\mathrm{pre}},\qquad
 \operatorname{Self}_{\mathrm{pre}}(z)=\mathsf s_{\mathrm{nb}} .
 \label{FR01_S011_C0001_E02}
\end{equation}
The domain is exactly the non-boundary members.
The term self-return names this record category;
it assigns no binary evaluation.
\end{definition}

\begin{proposition}[Minimal target and exact information loss]
\label{FR01_S011_C0002}
The unary assignment has fifteen graph entries, a singleton
image and one fibre of size fifteen. Its singleton target
is minimal among nonempty targets for a total reading of
this category. The marker alone cannot recover input identity.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0002]{Proof in the Appendix}.\par

\begin{proposition}[Separation from the boundary graph]
\label{FR01_S011_C0003}
For \(z\in\mathcal N_{\mathrm{pre}}\),
\(\operatorname{Self}_{\mathrm{pre}}(z)\) is defined and
lies outside the assembled domain and the root class.
The expression \(\operatorname{Cl}^{\mathcal D}_{\mathrm{pre}}(z,z)\)
is undefined. Moreover
\begin{equation}
 \operatorname{Self}_{\mathrm{pre}}(z)\ne
 \operatorname{Cl}^{\mathcal D}_{\mathrm{pre}}
       (\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})
 =\mathfrak b_{\mathrm d}.
 \label{FR01_S011_C0003_E01}
\end{equation}
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0003]{Proof in the Appendix}.\par
An inequality between the marker and an undefined expression
would not compare two values. The undefined repeated pair
is a domain failure, whereas the displayed inequality is
between defined records. The marker introduces neither
a new label, a new root, a new copy nor a boundary tag.

\begin{proposition}[Faithful reading of the two return graphs]
\label{FR01_S011_C0004}
Take the disjoint tagged union of the unary marker graph
and the boundary closure graph. It has sixteen records.
The type reading sending unary entries to
\(\mathsf{ret}_{\mathrm{self}}\) and the boundary entry to
\(\mathsf{ret}_{\mathrm{med}}\) is onto the two return types,
with respective fibre sizes fifteen and one.
Composing with \(\operatorname{Pol}_{\mathrm{ret},\mathrm{pre}}\)
preserves exactly that distinction.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0004]{Proof in the Appendix}.\par
This is a count of the two specified graphs, not a count
of every record associated with mediation. The six
ordered mediated pair-role records remain separate,
and no value is assigned to an oriented pair by the
return-type encoding.

\subsubsection{Explicit mixed-domain exclusion}
\begin{definition}[Mixed ordered domain and Boolean reading]
\label{FR01_S011_C0005}
Retain both orders of a label and a copy:
\begin{equation}
 \mathcal M_{\mathrm{mix},\mathrm{pre}}
 =(\mathcal A_{\mathrm{pre}}\times\mathcal X_{12,\mathrm{pre}})
 \sqcup(\mathcal X_{12,\mathrm{pre}}\times\mathcal A_{\mathrm{pre}}).
 \label{FR01_S011_C0005_E01}
\end{equation}
PR9 gives the specified predicate on this domain,
\begin{equation}
 \operatorname{DirRel}_{\mathrm{pre}}:
 \mathcal M_{\mathrm{mix},\mathrm{pre}}\to
 \{0_{\mathrm{Bool}},1_{\mathrm{Bool}}\},\qquad
 \operatorname{DirRel}_{\mathrm{pre}}\equiv0_{\mathrm{Bool}}.
 \label{FR01_S011_C0005_E02}
\end{equation}
Its false tag means absence of the specified direct
relation; it is a defined predicate value. The declaration
assigns no reading outside the mixed domain.
\end{definition}

\begin{theorem}[Mixed-domain census]
\label{FR01_S011_C0006}
There are seventy-two ordered mixed pairs, thirty-six in
each order. Reversal exchanges the two blocks and has
thirty-six two-member orbits. All seventy-two direct
readings are false.
\begin{equation}
 |\mathcal M_{\mathrm{mix},\mathrm{pre}}|=3\cdot12+12\cdot3=72 .
 \label{FR01_S011_C0006_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0006]{Proof in the Appendix}.\par

\begin{proposition}[Necessity of specifying both orders]
\label{FR01_S011_C0007}
Without a separate reversal-invariance condition on a
mixed predicate, requiring false readings on the first
block does not determine the reverse block. There are
\(2^{36}\) extensions to the reverse block.
If reversal invariance is independently imposed, the
first-block restriction determines the second block.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0007]{Proof in the Appendix}.\par

\subsubsection{origin correspondence without a direct relation}
\begin{definition}[origin-linked incidence]
\label{FR01_S011_C0008}
Use the following local test for a label and a copy:
\begin{equation}
 I_{\mathrm{anc}}(\mathsf a_i,\mathsf x_{u,m})=1_{\mathrm{Bool}}
 \quad\Longleftrightarrow\quad
 \mathsf a_i\in\eta_{\mathrm{root}}^{-1}(\mathsf r_u).
 \label{FR01_S011_C0008_E01}
\end{equation}
The inverse constructor gives the unique unordered pair
\(\mathcal A_{\mathrm{pre}}\setminus\{\mathsf a_u\}\)
whose root is \(\mathsf r_u\). The test is false otherwise.
For reverse mixed order give the same origin correspondence reading.
This incidence is derived from the root constructor and
the copy's origin correspondence, not from the direct predicate.
\end{definition}

\begin{theorem}[Exact origin-linked incidence]
\label{FR01_S011_C0009}
Each copy has exactly two origin-linked labels, and each label
belongs to the origin correspondence of eight copies. Of the thirty-six
ordered label--copy pairs, twenty-four have true origin correspondence
and twelve have false origin correspondence. Including the reverse order
gives forty-eight true and twenty-four false origin correspondence
readings. All seventy-two nevertheless have false direct
readings under PR9.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0009]{Proof in the Appendix}.\par

The origin correspondence counts by root fibre are displayed in Figure~\ref{FR01_S011_F001}.

\begin{figure}[htbp]
\centering
\renewcommand{\arraystretch}{1.45}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{c|ccc}
 & \(\mathsf{Fib}_0\)&\(\mathsf{Fib}_1\)&\(\mathsf{Fib}_2\)\\ \hline
 \(\mathsf a_0\)&0&4&4\\
 \(\mathsf a_1\)&4&0&4\\
 \(\mathsf a_2\)&4&4&0\\ \hline
 Total&8&8&8
\end{tabular}
\par\medskip
{\small True origin correspondence counts: \(24\) in each ordered block.}\\[3pt]
{\small True direct-relation counts: \(0\) in both blocks.}
\caption{origin correspondence is retained independently of direct-relation
exclusion. Each cell counts copies in the indicated root fibre
whose defining pair contains the indicated label. The same
origin correspondence census holds in reverse order. The numerical zeros
are counts, not assigned values of objects.}
\label{FR01_S011_F001}
\end{figure}

\begin{proposition}[Auxiliary generation graph]
\label{FR01_S011_C0010}
Consider the directed incidence graph on labels, roots
and copies, with arrows from a label to roots whose
defining pairs contain it, and from each root to its
copies. A label has a path of length two to a copy
exactly when its origin-linked incidence is true.
There is no positive-length path from a copy to a
label in this graph, and no directed cycle.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0010]{Proof in the Appendix}.\par
Roots in this auxiliary graph remain origin correspondence records,
not additional members of the selected domain.
The absence of a return path is a property of this
specified graph, not a definition of the direct predicate.

\begin{obstruction}[Non-generation does not imply direct exclusion]
\label{FR01_S011_C0011}
Disjoint types, the root constructor, complete copies,
the absence of a generation path from copies to labels,
and the singleton boundary closure do not by themselves
imply PR9. Conversely, PR9 does not exclude the origin-linked
paths just described.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0010:2]{Proof in the Appendix}.\par
If one adds a rule requiring a true reverse direct
reading to supply a generation arrow into a label,
then a ban on such incoming arrows excludes that
reading. The argument needs this added identification,
which is not part of the primitive constructor.
We retain PR9 explicitly instead of deducing it from
an unstated identification of two relations.

\begin{proposition}[Defined predicates and undefined closure]
\label{FR01_S011_C0012}
The mixed domain and ordered copy-pair domain are disjoint,
of sizes seventy-two and one hundred forty-four.
The first has only false direct readings; the second
has one hundred eight true and thirty-six false acceptance
readings under the selected radius conditions.
Every input in either domain is outside the ambient
boundary closure domain.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S011_C0012]{Proof in the Appendix}.\par
The unary marker, boundary graph, origin correspondence reading and
Boolean predicates have different signatures. We next
retain the order and nesting of records without treating
a syntax tree as an evaluation.

\subsection{Words, operation trees and left bracketing}
\label{FR01_S012}
\subsubsection{Ordered strings and tree syntax}
An ordered string preserves its entries and their positions.
There can be several fully nested binary trees with that
same leaf word. Neither the word nor its nesting enlarges
the domain of the partial boundary graph.

\begin{definition}[Words and fully nested trees]
\label{FR01_S012_C0001}
For an integer \(n\ge1\), let
\begin{equation}
 \mathsf W_n(\mathcal D_{17,\mathrm{pre}})
 =\mathcal D_{17,\mathrm{pre}}^n .
 \label{FR01_S012_C0001_E01}
\end{equation}
A word is an ordered list, with repetitions allowed.
A tree with one leaf is a tagged leaf
\(\operatorname{Leaf}(z)\) for \(z\) in the domain.
A tree with \(n\ge2\) leaves is a tagged ordered node
\((L\bullet R)_{\mathrm{syn}}\), where \(L\) has \(i\)
leaves and \(R\) has \(n-i\) leaves for some \(1\le i<n\).
Let \(\mathsf T_n(\mathcal D_{17,\mathrm{pre}})\) denote
the resulting class of trees. Equality of nodes requires
equality of their corresponding ordered subtrees; leaf
and node tags are distinct. The symbol \(\bullet\)
marks a syntax node, not a boundary closure.
We suppress leaf tags in shortened displays when no
ambiguity results.
\end{definition}

\begin{definition}[Reading the ordered leaves]
\label{FR01_S012_C0002}
Define a local word reading of a tree by
\begin{equation}
 \begin{aligned}
 \operatorname{Leaves}(\operatorname{Leaf}(z))&=(z),\\
 \operatorname{Leaves}((L\bullet R)_{\mathrm{syn}})
 &=\operatorname{Leaves}(L)\mathbin{\Vert}
                  \operatorname{Leaves}(R).
 \end{aligned}
 \label{FR01_S012_C0002_E01}
\end{equation}
The symbol \(\Vert\) denotes concatenation of ordered
lists. The reading maps the \(n\)-leaf class to the
\(n\)-entry word class, retaining the order and leaf
labels but forgetting the nesting.
\end{definition}

\begin{proposition}[Internal-node count]
\label{FR01_S012_C0003}
Every tree with \(n\) leaves has \(n-1\) internal
nodes and \(2n-1\) vertices altogether.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0003]{Proof in the Appendix}.\par

\subsubsection{Counting the possible nestings}
\begin{equationcard}
\phantomsection\label{card:foundation:catalan}
\textbf{Catalan number of bracketings}\par \(c_n=\frac1n\binom{2n-2}{n-1}\) for a fixed ordered leaf word of length \(n\geq1\). The count concerns binary syntax, not the number of distinct values of the word.
\par\smallskip\noindent\textit{Derivation: }\hyperref[FR01_S012_C0004_E01]{Eq.~\ref*{FR01_S012_C0004_E01}}; \hyperref[FR01_S012_C0004_E02]{Eq.~\ref*{FR01_S012_C0004_E02}}; \hyperref[proof:review:foundation:FR01_S012_C0004]{proof}.
\end{equationcard}

\begin{theorem}[Exact fixed-word tree count]
\label{FR01_S012_C0004}
For a fixed word of length \(n\), the number \(c_n\)
of trees with that leaf word is independent of the
leaf entries, including repetitions. It satisfies
\begin{equation}
 c_1=1,\qquad c_n=\sum_{i=1}^{n-1}c_i c_{n-i}\quad(n\ge2),
 \label{FR01_S012_C0004_E01}
\end{equation}
and has the closed form
\begin{equation}
 \boxed{c_n=\frac1n\binom{2n-2}{n-1}}.
 \label{FR01_S012_C0004_E02}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0004]{Proof in the Appendix}: \hyperref[FR01_S012_C0004_E03]{Eq.~\ref*{FR01_S012_C0004_E03}}.\par
These are the Catalan counts of ordered full binary
tree shapes, derived from the specified syntax.
The first values, for \(n=1,\ldots,6\), are
\(1,1,2,5,14,42\). This count imposes no equality
between different shapes and no evaluation of their nodes.

\begin{corollary}[Word and tree cardinalities]
\label{FR01_S012_C0005}
\begin{equation}
 |\mathsf W_n(\mathcal D_{17,\mathrm{pre}})|=17^n,\qquad
 |\mathsf T_n(\mathcal D_{17,\mathrm{pre}})|=17^n c_n .
 \label{FR01_S012_C0005_E01}
\end{equation}
The leaf reading is onto and its fibres all have size
\(c_n\). It is injective at lengths one and two, but
not at any length at least three.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0005]{Proof in the Appendix}.\par

\subsubsection{The selected oldest-first convention}
\begin{definition}[Left parser]
\label{FR01_S012_C0006}
Under PS6 select the following map from words to trees:
\begin{equation}
 \begin{aligned}
 \operatorname{Br}_{L,\mathrm{pre}}(z_1)
 &=\operatorname{Leaf}(z_1),\\
 \operatorname{Br}_{L,\mathrm{pre}}(z_1,\ldots,z_n)
 &=\bigl(\operatorname{Br}_{L,\mathrm{pre}}
        (z_1,\ldots,z_{n-1})\bullet
        \operatorname{Leaf}(z_n)\bigr)_{\mathrm{syn}},
        \quad n\ge2 .
 \end{aligned}
 \label{FR01_S012_C0006_E01}
\end{equation}
Its codomain at length \(n\) is \(\mathsf T_n\).
For example, at length four the shortened display is
\begin{equation}
 (((z_1\bullet z_2)\bullet z_3)\bullet z_4)_{\mathrm{syn}}.
 \label{FR01_S012_C0006_E02}
\end{equation}
The parser specifies a tree, not values at its nodes.
\end{definition}

\begin{theorem}[Oldest-first selection yields the left tree]
\label{FR01_S012_C0007}
Start with the ordered list of \(n\) tagged leaves.
As a syntactic convention, replace the first two
available trees by the ordered node with those trees
as its left and right subtrees, retaining the node at
the first list position. Repeat until one tree remains.
Exactly \(n-1\) replacements produce the selected
left tree.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0007]{Proof in the Appendix}.\par
Oldest refers here only to earlier positions in the
specified list and the order of consumption; it does
not assign a duration or external ordering to objects.

\begin{theorem}[Faithful parsing and exact image]
\label{FR01_S012_C0008}
For every word,
\begin{equation}
 \operatorname{Leaves}\circ\operatorname{Br}_{L,\mathrm{pre}}
 =\operatorname{id}_{\mathsf W_n}.
 \label{FR01_S012_C0008_E01}
\end{equation}
The parser is injective and selects one tree over
each word. Its image consists precisely of trees
in which every internal node has a leaf as its
right subtree.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0008]{Proof in the Appendix}.\par

\begin{obstruction}[Uniqueness alone does not select left nesting]
\label{FR01_S012_C0009}
The condition of selecting just one tree per word
does not by itself imply the left parser.
A deterministic right parser is a different
selector at every length at least three.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0008:2]{Proof in the Appendix}.\par

\begin{proposition}[Reversal of the ordering convention]
\label{FR01_S012_C0010}
Let \(\operatorname{Mirror}\) exchange the two subtrees
at every node recursively, preserving the leaf labels.
Let \(\operatorname{Br}_R\) be the comparison right parser.
Then
\begin{equation}
 \operatorname{Mirror}
   \bigl(\operatorname{Br}_{L,\mathrm{pre}}(z_1,\ldots,z_n)\bigr)
 =\operatorname{Br}_R(z_n,\ldots,z_1).
 \label{FR01_S012_C0010_E01}
\end{equation}
The displayed identity applies both reversal of the word
and mirroring of the tree. It does not assert that each
operation is separately necessary for every word:
a one-entry tree is fixed by mirroring, and a
palindromic word is unchanged by reversal.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0010]{Proof in the Appendix}.\par

The two bracketings of the same leaf word are shown in Figure~\ref{FR01_S012_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,76)
\put(0,70){\makebox(68,5){\small\bfseries Selected left tree}}
\put(78,70){\makebox(68,5){\small\bfseries Comparison right tree}}
\put(0,60){\makebox(68,5){\scriptsize \(((z_1\bullet z_2)\bullet z_3)\bullet z_4\)}}
\put(78,60){\makebox(68,5){\scriptsize \(z_1\bullet(z_2\bullet(z_3\bullet z_4))\)}}
\put(34,53){\circle{5}}
\put(24,38){\circle{5}}
\put(14,23){\circle{5}}
\qbezier(32.6,50.9)(29,45.5)(25.4,40.1)
\qbezier(22.6,35.9)(19,30.5)(15.4,25.1)
\qbezier(12.9,20.8)(9.45,14.4)(6,8)
\qbezier(15.1,20.8)(18.55,14.4)(22,8)
\qbezier(25.1,35.8)(32.05,21.9)(39,8)
\qbezier(35.4,50.9)(49.7,29.45)(64,8)
\put(6,4){\makebox(0,4){\(\scriptstyle z_1\)}}
\put(22,4){\makebox(0,4){\(\scriptstyle z_2\)}}
\put(39,4){\makebox(0,4){\(\scriptstyle z_3\)}}
\put(64,4){\makebox(0,4){\(\scriptstyle z_4\)}}
\put(112,53){\circle{5}}
\put(122,38){\circle{5}}
\put(132,23){\circle{5}}
\qbezier(113.4,50.9)(117,45.5)(120.6,40.1)
\qbezier(123.4,35.9)(127,30.5)(130.6,25.1)
\qbezier(130.9,20.8)(127.45,14.4)(124,8)
\qbezier(133.1,20.8)(136.55,14.4)(140,8)
\qbezier(120.9,35.8)(113.95,21.9)(107,8)
\qbezier(110.6,50.9)(96.3,29.45)(82,8)
\put(82,4){\makebox(0,4){\(\scriptstyle z_1\)}}
\put(107,4){\makebox(0,4){\(\scriptstyle z_2\)}}
\put(124,4){\makebox(0,4){\(\scriptstyle z_3\)}}
\put(140,4){\makebox(0,4){\(\scriptstyle z_4\)}}
\end{picture}
\caption{Two distinct ordered binary trees with the same
four-entry leaf word. Open circles mark syntax nodes.
The selected oldest-first convention yields the left tree.
Neither tree has a defined boundary evaluation.}
\label{FR01_S012_F001}
\end{figure}

\subsubsection{Syntactic existence versus defined evaluation}
\begin{theorem}[All-length nested closure obstruction]
\label{FR01_S012_C0011}
As a test using only the declared boundary graph,
read each leaf by its label, and give an internal
node a value only if both subtree values are defined
and their ordered pair belongs to the closure domain.
Under this recursive test a two-leaf tree has a
defined value exactly for the word
\((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})\),
with output \(\mathfrak b_{\mathrm d}\).
No tree with at least three leaves has a defined
value, for any bracketing.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0011]{Proof in the Appendix}.\par
The obstruction of Proposition~\ref{FR01_S004_C0007}
is now established for every complete binary nesting
of every larger word. The test adds no closure entry.

\begin{corollary}[Syntax exists even without evaluation]
\label{FR01_S012_C0012}
For every positive length the selected tree exists
and faithfully retains its word. At length two
exactly one word has a defined boundary evaluation,
and at every larger length none does.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S012_C0012]{Proof in the Appendix}.\par
The absence of values does not identify two different
trees, and no equation comparing undefined values
follows from it. We retain word order and nesting
as specified information, distinct from return-type
records, pair-origin correspondence and Boolean readings. The remaining construction
examine the incidence pattern among the three labels
and their ordered pair records.

\subsection{Relational triangles, chains and partial group structures}
\label{FR01_S013}
\subsubsection{Incidence of three labels}
The root construction has produced precisely three unordered
pair ancestries, and the selected orientation has supplied the
two orders of each pair. These data determine an abstract
triangle of incidences. No length, angle, embedding or numerical
weight of an edge is part of this construction.

\begin{definition}[Oriented edges and the formal face]
\label{FR01_S013_C0001}
Use the three forward ordered records
\begin{equation}
 \mathsf c_{01}=(\mathsf a_0,\mathsf a_1),\qquad
 \mathsf c_{12}=(\mathsf a_1,\mathsf a_2),\qquad
 \mathsf c_{20}=(\mathsf a_2,\mathsf a_0).
 \label{FR01_S013_C0001_E01}
\end{equation}
Retain a formal face tag \(\tau_{012}\) with this ordered boundary.
The underlying abstract simplex consists of the nonempty
subsets of \(\mathcal A_{\mathrm{pre}}\), classified by their
cardinalities one, two and three. The three singleton subsets
give vertices, the three two-member subsets give edges, and the
full three-member subset gives the unique face.
The face tag and the oriented edge records are descriptive
records, not additional members of the assembled domain.
\end{definition}

\begin{proposition}[Edge origin correspondence and orientation]
\label{FR01_S013_C0002}
The three underlying edges of Definition~\ref{FR01_S013_C0001}
correspond bijectively to the three root tags. Their two orders
give exactly the six distinct-label ordered pairs. Reversing an
edge preserves its root and exchanges its orientation. The
root-preserving fixed-point-free bijection on these records is
unique.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0002]{Proof in the Appendix}.\par
The incidence pattern and the orientation are related but not
identical. Forgetting orientation recovers the three edges
without selecting a direction on any one of them.

The formal face, oriented edges and signed boundary maps are shown in Figure~\ref{FR01_S013_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,67)
\put(1,58){\makebox(72,5){\small\bfseries Oriented incidence}}
\put(13,9){\circle{6}}\put(13,3){\makebox(0,4){\(\mathsf a_0\)}}
\put(63,9){\circle{6}}\put(63,3){\makebox(0,4){\(\mathsf a_1\)}}
\put(38,48){\circle{6}}\put(38,53){\makebox(0,4){\(\mathsf a_2\)}}
\put(16,9){\vector(1,0){44}}
\put(38,13){\makebox(0,4){\(\mathsf c_{01}\)}}
\qbezier(61.4,11.5)(50.5,28.5)(39.6,45.5)
\qbezier(39.6,45.5)(40,41.4)(39.8,40)
\qbezier(39.6,45.5)(43.5,43.5)(45,42.5)
\qbezier(36.4,45.5)(25.5,28.5)(14.6,11.5)
\qbezier(14.6,11.5)(14.6,15.5)(14.8,17)
\qbezier(14.6,11.5)(18.3,13.5)(20,14.5)
\put(57,31){\makebox(0,4){\(\mathsf c_{12}\)}}
\put(19,31){\makebox(0,4){\(\mathsf c_{20}\)}}
\put(38,24){\makebox(0,4){\(\tau_{012}\)}}
\put(78,58){\makebox(68,5)[l]{\small\bfseries Integer chain readings}}
\put(80,44){\makebox(64,6)[l]{\(C_2\ \xrightarrow{\partial_2}\ C_1\
 \xrightarrow{\partial_1}\ C_0\)}}
\put(80,32){\makebox(64,6)[l]{\(\partial_2\tau_{012}=
 \mathsf c_{01}+\mathsf c_{12}+\mathsf c_{20}\)}}
\put(80,20){\makebox(64,6)[l]{\(\partial_1\partial_2\tau_{012}=0\)}}
\put(80,8){\makebox(64,6)[l]{\(\ker\partial_1=\operatorname{im}\partial_2\)}}
\end{picture}
\caption{The formal face and its selected oriented edge records.
The chain maps on the right retain signed formal coefficients.
The drawn layout only represents incidence; the three root
ancestries correspond to the three underlying edges.}
\label{FR01_S013_F001}
\end{figure}

\subsubsection{Formal integer incidence representation}
\begin{definition}[Chain groups and boundary maps]
\label{FR01_S013_C0003}
For this incidence representation form free integer groups
with the indicated formal generators; by convention put
$C_k=0$ for all integers $k<0$ and $k>2$:
\begin{equation}
 \begin{aligned}
 C_0&=\mathbb Z\langle\mathsf a_0,\mathsf a_1,\mathsf a_2\rangle,\\
 C_1&=\mathbb Z\langle\mathsf c_{01},\mathsf c_{12},\mathsf c_{20}\rangle,\\
 C_2&=\mathbb Z\langle\tau_{012}\rangle.
 \end{aligned}
 \label{FR01_S013_C0003_E01}
\end{equation}
Here the printed generators denote formal basis records in
the indicated groups. Integer addition is an operation on
formal coefficient lists, not on the original labels.
Each element has unique integer coefficients in its displayed
basis. Reversed edge records are represented by the negatives
of the chosen forward basis records; this is a representation
convention for the chains, not a value assigned to the records.

Define additive maps \(\partial_1:C_1\to C_0\) and
\(\partial_2:C_2\to C_1\) on the respective generators by
\begin{equation}
 \begin{aligned}
 \partial_1\mathsf c_{01}&=\mathsf a_1-\mathsf a_0,\\
 \partial_1\mathsf c_{12}&=\mathsf a_2-\mathsf a_1,\\
 \partial_1\mathsf c_{20}&=\mathsf a_0-\mathsf a_2,\\
 \partial_2\tau_{012}&=\mathsf c_{01}+\mathsf c_{12}+\mathsf c_{20}.
 \end{aligned}
 \label{FR01_S013_C0003_E02}
\end{equation}
The maps extend uniquely by summing with the given integer
coefficients, since each input has a unique basis expansion.
They are distinct from the boundary-tag closure; in particular
their domains and codomains are formal chain groups.
\end{definition}

\begin{equationcard}
\phantomsection\label{card:foundation:boundary}
\textbf{Boundary of a boundary}\par The oriented incidence maps of the declared single-face chain complex satisfy \(\partial_1\partial_2=0:C_2\to C_0\). This is a finite chain identity; no ambient geometry is assumed.
\par\smallskip\noindent\textit{Derivation: }\hyperref[FR01_S013_C0004_E01]{Eq.~\ref*{FR01_S013_C0004_E01}}; \hyperref[proof:review:foundation:FR01_S013_C0004]{proof}.
\end{equationcard}

\begin{theorem}[Boundary-square identity]
\label{FR01_S013_C0004}
The composition of the two boundary maps vanishes:
\begin{equation}
 \boxed{\partial_1\partial_2=0:C_2\longrightarrow C_0}.
 \label{FR01_S013_C0004_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0004]{Proof in the Appendix}.\par

\begin{proposition}[Explicit integer incidence arrays]
\label{FR01_S013_C0005}
In the ordered bases of Definition~\ref{FR01_S013_C0003},
the coefficient arrays of the two maps are
\begin{equation}
 D_1=\begin{pmatrix}-1&0&1\\1&-1&0\\0&1&-1\end{pmatrix},
 \qquad D_2=\begin{pmatrix}1\\1\\1\end{pmatrix}.
 \label{FR01_S013_C0005_E01}
\end{equation}
In particular \(D_1D_2=(0,0,0)^{\mathsf T}\), and
\(D_1(a,b,c)^{\mathsf T}=(c-a,a-b,b-c)^{\mathsf T}\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0005]{Proof in the Appendix}.\par
The arrays \(D_1,D_2\) are local coefficient arrays of the
formal chain maps. No sign in them is an assignment to a
primitive boundary or copy record.

\begin{theorem}[Exact kernel and image over the integers]
\label{FR01_S013_C0006}
The following equalities hold over \(\mathbb Z\):
\begin{equation}
 \begin{aligned}
 \ker\partial_1&=\mathbb Z
       \langle\mathsf c_{01}+\mathsf c_{12}+\mathsf c_{20}\rangle
        =\operatorname{im}\partial_2,\\
 \ker\partial_2&=\{0\},\\
 \operatorname{im}\partial_1
 &=\{x\mathsf a_0+y\mathsf a_1+z\mathsf a_2:
                  x+y+z=0\}.
 \end{aligned}
 \label{FR01_S013_C0006_E01}
\end{equation}
The respective images of \(\partial_1,\partial_2\) have
free ranks two and one.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0006]{Proof in the Appendix}.\par

\begin{corollary}[Closed edge chains and their complete fillings]
\label{FR01_S013_C0007}
Every closed integer edge chain is a unique integer multiple
of the selected boundary of the formal face. In this
representation it has exactly one preimage under \(\partial_2\).
In contrast, if the face and \(C_2\) are omitted while retaining
the same edges, the nonzero chain
\(\mathsf c_{01}+\mathsf c_{12}+\mathsf c_{20}\) remains closed
but has no filling in the resulting chain system.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0007]{Proof in the Appendix}.\par
The formal face is essential for the exactness at \(C_1\).
One cannot infer a collection of further faces or rules for
gluing them merely from this one face.

\subsubsection{A separate unoriented incidence reader}
The oriented boundary $\partial_1$ measures a signed change
between endpoints. There is another admissible reading on the same
three *unordered* pairs, but it must be defined on a separate free
integer group rather than assigned to the orientation reversals
inside $C_1$.

\begin{definition}[Unoriented edge group and endpoint-sum reader]
\label{FR01_S013_C0013}
Let
\[
 C_1^{\mathrm{un}}=
 \mathbb Z\langle\mathsf u_{01},\mathsf u_{12},\mathsf u_{20}\rangle,
 \qquad \mathsf u_{ij}:=\{\mathsf a_i,\mathsf a_j\}.
\]
This is a free group of \emph{formal} unordered-pair generators,
different in type from the oriented chain group $C_1$.
Define the additive reader
$\partial_+:C_1^{\mathrm{un}}\to C_0$ by
\[
 \partial_+\mathsf u_{01}=\mathsf a_0+\mathsf a_1,\quad
 \partial_+\mathsf u_{12}=\mathsf a_1+\mathsf a_2,\quad
 \partial_+\mathsf u_{20}=\mathsf a_2+\mathsf a_0.
\]
In the respective displayed bases, set
\begin{equation}
 P_c=\begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix},
 \quad
 D_1=P_c-I,\quad
 M_+=I+P_c=
 \begin{pmatrix}1&0&1\\1&1&0\\0&1&1\end{pmatrix}.
 \label{FR01_S013_C0013_E01}
\end{equation}
The equality $M_+=|D_1|_{\rm entrywise}$ refers only to
entrywise absolute values in these chosen integer bases.
The bases can be matched by a declared bijection, but there is
no additive, orientation-forgetting map that sends an oriented
chain and its negative to the \emph{same nonzero} unordered
generator: additivity would give $f(-c)=-f(c)$ and hence
$2f(c)=0$ in a torsion-free target.
\end{definition}

\begin{theorem}[Exact integral image and the index-two obstruction]
\label{FR01_S013_C0014}
The new reader is injective with full rational rank three, but
its image in the integer vertex group has index two:
\begin{equation}
 \begin{gathered}
 \det M_+=2,\qquad
 M_+^{-1}=\frac12
 \begin{pmatrix}1&1&-1\\-1&1&1\\1&-1&1\end{pmatrix},\\
 \operatorname{im}\partial_+
 =\{x\mathsf a_0+y\mathsf a_1+z\mathsf a_2:
             x+y+z\equiv0\pmod2\},\\
 \ker\partial_+=\{0\},\qquad
 C_0/\operatorname{im}\partial_+\cong\mathbb Z/2\mathbb Z .
 \end{gathered}
 \label{FR01_S013_C0014_E01}
\end{equation}
Its Smith diagonal is $(1,1,2)$. The signed boundary
$\partial_1$ instead has rank two, as in
Theorem~\ref{FR01_S013_C0006}.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0014]{Proof in the Appendix}.\par

\begin{theorem}[Complementary difference and sum Gram identities]
\label{FR01_S013_C0015}
Let $D:=I-P_c=-D_1$ and
$\mathbf u:=(1,1,1)^{\mathsf T}$.
With the ordinary coefficient transpose in the displayed
three-dimensional \emph{integer representation}, one has
\begin{equation}
 \begin{aligned}
 D^{\mathsf T}D&=3I-\mathbf u\mathbf u^{\mathsf T},&
 M_+^{\mathsf T}M_+&=I+\mathbf u\mathbf u^{\mathsf T},\\
 \boxed{D^{\mathsf T}D+M_+^{\mathsf T}M_+}&=\boxed{4I}.
 \end{aligned}
 \label{FR01_S013_C0015_E01}
\end{equation}
Consequently for any real coefficient column $v$,
$\|Dv\|_2^2+\|M_+v\|_2^2=4\|v\|_2^2$.
The two Gram forms have respective values $(0,3,3)$
and $(4,1,1)$ on the all-ones direction and its
sum-zero complement.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0015]{Proof in the Appendix}.\par
The unoriented reader and the signed boundary are
compatible comparisons on declared formal records;
neither specifies any rule for joining several faces.

\subsubsection{The thin relation groupoid}
\begin{definition}[Formal endpoint arrows]
\label{FR01_S013_C0008}
Let \(\mathcal G_{\mathcal A}\) have the three labels as objects,
with exactly one formal arrow \([i,j]\) from \(\mathsf a_i\) to
\(\mathsf a_j\) for each pair of indices \(i,j\in\{0,1,2\}\).
Define the partial composition, identities and reversals by
\begin{equation}
 [j,k]\circ[i,j]=[i,k],\qquad
 \operatorname{id}_{\mathsf a_i}=[i,i],\qquad
 [i,j]^{-1}=[j,i].
 \label{FR01_S013_C0008_E01}
\end{equation}
Composition is defined exactly when the target of the first
arrow equals the source of the second. These arrows are
formal endpoint records; their identity arrows are not
boundary tags or additional domain members.
\end{definition}

\begin{theorem}[Thin completion and complete composition census]
\label{FR01_S013_C0009}
The specified structure is a groupoid with three objects,
nine arrows, three identities and six nonidentity arrows.
There are twenty-seven composable ordered pairs of arrows
out of the eighty-one possible ordered pairs, and eighty-one
composable triples. Every closed composable list of arrows
has composite equal to the identity at its starting object.
The nonidentity arrows correspond bijectively to the sixfold
oriented-pair records.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0009]{Proof in the Appendix}.\par
Thinness means uniqueness of an arrow for each ordered
choice of endpoints. This is a declared completion
of the ordered label-pair records; it supplies no further
evaluation on boundary tags or copies.

\begin{proposition}[No endpoint composition on distinct records alone]
\label{FR01_S013_C0010}
The six nonidentity arrows are not closed under all
composable pairs: the composite of a distinct-endpoint
arrow and its inverse is an identity. Retaining the
endpoint rule and the inverse laws therefore requires
the three identity records.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0010]{Proof in the Appendix}.\par

\subsubsection{Incidence and endpoint compression}
\begin{proposition}[Telescoping of formal arrow chains]
\label{FR01_S013_C0011}
Define a chain representative \(b([i,j])\in C_1\):
chosen forward arrows have the corresponding chain-edge
generators, reversed arrows have their negatives,
and identities have zero chain.
For any composable list with successive endpoints
\(i_0,\ldots,i_k\), one has
\begin{equation}
 \partial_1\!\left(\sum_{r=0}^{k-1}b([i_r,i_{r+1}])\right)
 =\mathsf a_{i_k}-\mathsf a_{i_0}
 =\partial_1 b([i_0,i_k]).
 \label{FR01_S013_C0011_E01}
\end{equation}
The difference of the two edge chains is a unique
integer multiple of \(\partial_2\tau_{012}\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0011]{Proof in the Appendix}.\par
For example the forward three-edge loop and the
single identity at its start have the same endpoint
composite, but their represented chains are respectively
\(\partial_2\tau_{012}\) and zero. Thus the endpoint
composite does not retain even the integer chain of a
path, much less its entire ordered record. The path
\([i,j],[j,i]\) has zero chain and identity composite but
is also distinct from the single identity as a list.
No one of these compression steps is assumed reversible.

\begin{obstruction}[A single face does not select gluing]
\label{FR01_S013_C0012}
The incidence, chain and endpoint constructions above
do not determine a rule joining several distinct formal
faces or identifying their ports.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S013_C0011:2]{Proof in the Appendix}.\par
We have used a single finite incidence structure and
two explicitly declared record representations. They
preserve different information. The exact boundary
identity and the thin endpoint completion do not
identify their carriers with the primitive classes.
We now retain ordered traversals on the
already selected twelve-copy cycle.

\subsection{Finite traversal, predecessor-successor relations and compression}
\label{FR01_S014}
\subsubsection{Compatible initial records}
The pair-origin records preserve root and orientation;
the copies preserve root and status. We join them only
when their root readings agree. A finite traversal then
retains this initial record as well as the number of
successor steps. This distinction is important because
the selected copy cycle can return to a previously
visited address.

\begin{definition}[Initial records and the traversal class]
\label{FR01_S014_C0001}
For \(p\in\mathcal E_{\mathrm{pair}}\), write
\(\operatorname{root}(p)\) locally for
\(\pi_{\mathrm{root}}^{\mathrm{pre}}(p)\).
Define
\begin{equation}
 \mathcal H_0=
 \{(p,x_0)\in\mathcal E_{\mathrm{pair}}\times
             \mathcal X_{12,\mathrm{pre}}:
  \operatorname{root}(p)=\operatorname{root}_{\mathrm{pre}}(x_0)\}.
 \label{FR01_S014_C0001_E01}
\end{equation}
The symbol \(p\) in this section denotes an oriented-pair record, not an address representative.
Define the traversal class
\begin{equation}
 \mathcal H_{\mathrm{pre}}=\mathcal H_0\times\mathbb N_0,
 \qquad h=(p,x_0,n).
 \label{FR01_S014_C0001_E02}
\end{equation}
Here \(\mathbb N_0\) is the set of nonnegative integers,
and \(n\) is the finite number of successor steps
retained by a record. Traversals have finite depth
individually, but the class admits arbitrarily large
finite depths. Neither the oriented-pair record nor the
initial copy is altered by merely changing depth.
\end{definition}

\begin{theorem}[Exact initial compatibility census]
\label{FR01_S014_C0002}
There is a bijection between \(\mathcal H_0\) and
\(\mathbb Z_3\times\mathcal O_{\mathrm{pair}}\times
\mathcal S_{4,\mathrm{pre}}\). Consequently
\begin{equation}
 |\mathcal H_0|=3\cdot2\cdot4=24.
 \label{FR01_S014_C0002_E01}
\end{equation}
There are eight initial records per root, four per
fixed pair record and two per fixed initial copy.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0002]{Proof in the Appendix}.\par
In contrast the unrestricted product of the six
pair records and twelve copies contains seventy-two pairs.
Exactly forty-eight are excluded by the common-root
condition. This exclusion is a compatibility test
between descriptive records, not the direct-relation
predicate of the mixed label--copy domain.

\subsubsection{Depth update and endpoint}
\begin{definition}[Append-only update and endpoint reading]
\label{FR01_S014_C0003}
Define the maps
\begin{equation}
 \begin{aligned}
 \operatorname{Upd}_{\mathrm{pre}}(p,x_0,n)&=(p,x_0,n+1),\\
 \operatorname{End}_{\mathrm{pre}}(p,x_0,n)&=
              \operatorname{succ}_{\mathrm{pre}}^n(x_0).
 \end{aligned}
 \label{FR01_S014_C0003_E01}
\end{equation}
Their common domain is \(\mathcal H_{\mathrm{pre}}\);
their respective targets are \(\mathcal H_{\mathrm{pre}}\)
and \(\mathcal X_{12,\mathrm{pre}}\).
The successor traversal is the image of a traversal under
the update. Its predecessor is obtained, whenever the
output depth is positive, by subtracting one from that
depth while retaining the initial coordinates. The
preceding traversal is distinct from the oriented-pair
record \(p\), which is fixed along the entire chain.
The pair-orientation coordinate $p$ is distinct from
the chosen direction of the address successor:
replacing $p$ by the other compatible oriented-pair
record with the same root, while retaining the initial
copy and depth, leaves the endpoint reading unchanged. An inverse
address traversal, if used, must be declared as its
own operation, not inferred from the value of $p$.
\end{definition}

\begin{theorem}[Injective update and predecessor]
\label{FR01_S014_C0004}
The update is injective and its image is exactly
the positive-depth traversals. Its inverse on that
image subtracts one from depth and retains both
initial coordinates. Every traversal has one successor;
a positive-depth traversal has precisely one predecessor traversal and an initial traversal has none.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0004]{Proof in the Appendix}.\par
The absence of a predecessor at depth zero does
not imply that the update erases information.
It is invertible on its image and cannot be onto
the initial depth. These are statements about
the selected record class and its update.

\begin{proposition}[Endpoint compatibility and return]
\label{FR01_S014_C0005}
The endpoint commutes with update in the sense
\begin{equation}
 \operatorname{End}_{\mathrm{pre}}\circ
        \operatorname{Upd}_{\mathrm{pre}}
 =\operatorname{succ}_{\mathrm{pre}}\circ
        \operatorname{End}_{\mathrm{pre}}.
 \label{FR01_S014_C0005_E01}
\end{equation}
For every traversal, adding twelve to the depth
preserves the endpoint but gives a different traversal.
For \(k\ge0\) the endpoint after \(k\) updates equals
the initial endpoint if and only if \(12\mid k\).
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0005]{Proof in the Appendix}.\par

\begin{theorem}[Exact fixed-depth endpoint compression]
\label{FR01_S014_C0006}
For each \(n\in\mathbb N_0\) define
\begin{equation}
 \operatorname{End}_{n}:\mathcal H_0\to\mathcal X_{12,\mathrm{pre}},
 \qquad
 \operatorname{End}_{n}(p,x_0)=
                     \operatorname{succ}_{\mathrm{pre}}^n(x_0).
 \label{FR01_S014_C0006_E01}
\end{equation}
This reading is surjective, with precisely two
initial records above each endpoint.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0006]{Proof in the Appendix}.\par
The twofold compression is present even when
depth is supplied. It comes from forgetting the
orientation of the retained pair record, not from
a failure of invertibility of the successor.

\subsubsection{The order of prefixes}
\begin{definition}[Prefix order on traversals]
\label{FR01_S014_C0007}
Writing \(h_0=(p,x_0)\), define
\begin{equation}
 (h_0,n)\preccurlyeq_{\mathrm{pre}}(h'_0,n')
 \quad\Longleftrightarrow\quad h_0=h'_0\ \text{and}\ n\le n'.
 \label{FR01_S014_C0007_E01}
\end{equation}
This relation compares extensions of the same initial
record only, not arbitrary traversals with related
endpoints.
\end{definition}

\begin{theorem}[Traversal order and its chains]
\label{FR01_S014_C0008}
The prefix relation is a partial order. The traversal
class is the disjoint union of twenty-four chains,
each order-isomorphic to \(\mathbb N_0\).
The update is an order embedding, and its image
is the set of positive-depth traversals.
The immediate-predecessor relation is precisely
the covering relation in this order.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0008]{Proof in the Appendix}.\par

\begin{corollary}[Unique origin correspondence within a traversal chain]
\label{FR01_S014_C0009}
A traversal of depth \(n\) has exactly \(n\) strict
predecessors in the prefix order and exactly one
prefix at each depth \(0,\ldots,n\).
For a traversal and its successor, all prefixes of the
former persist as unchanged prefixes of the latter.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0009]{Proof in the Appendix}.\par

\subsubsection{Forward paths and the enriched path record}
\begin{definition}[Finite forward traversal]
\label{FR01_S014_C0010}
Let \(\mathsf{Path}_{+}^{\mathrm{pre}}\) denote the
forward path class of all nonempty finite sequences \((x_0,\ldots,x_n)\) of copies with
\(x_{j+1}=\operatorname{succ}_{\mathrm{pre}}x_j\)
for every \(0\le j<n\).
For a path write its first and last entries as
\(\operatorname{beg}\) and \(\operatorname{end}\),
and its edge count as \(\ell_{\mathrm{comb}}=n\).
Define
\begin{equation}
 \gamma_{\mathrm{pre}}(p,x_0,n)
  =(x_0,\operatorname{succ}_{\mathrm{pre}}x_0,\ldots,
                 \operatorname{succ}_{\mathrm{pre}}^n x_0),
 \qquad
 \Gamma_{\mathrm{pre}}(h)=(p,\gamma_{\mathrm{pre}}(h)).
 \label{FR01_S014_C0010_E01}
\end{equation}
The enriched target consists of a pair record together
with a forward path whose first entry has that
pair-record root. The edge count is a count of
successor applications in the record.
\end{definition}

\begin{theorem}[Exact path retention and append law]
\label{FR01_S014_C0011}
The ordinary path reading is onto the forward
path class with two-member fibres. The enriched
path reading is a bijection to the stated
compatible enriched target. Updating a traversal
appends one entry to its path and changes
neither its pair record nor any earlier entry:
\begin{equation}
 \Gamma_{\mathrm{pre}}(\operatorname{Upd}_{\mathrm{pre}}h)
 =\bigl(p,\gamma_{\mathrm{pre}}(h)\mathbin{\Vert}
        (\operatorname{succ}_{\mathrm{pre}}^{n+1}x_0)\bigr).
 \label{FR01_S014_C0011_E01}
\end{equation}
The concatenation on the right appends the
single new copy.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0011]{Proof in the Appendix}.\par

\begin{proposition}[Prefix equivalence and ordered path concatenation]
\label{FR01_S014_C0012}
Two enriched paths are related by extension
without changing their pair record precisely when
their traversals are ordered by
\(\preccurlyeq_{\mathrm{pre}}\).
An ordinary forward path of \(n\) edges
starting at \(x\), followed by the unique
forward path of \(m\) edges starting at
its endpoint, gives the forward path of
\(n+m\) edges starting at \(x\), when the
shared endpoint is written only once.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0012]{Proof in the Appendix}.\par
This is an exact retention statement about the
chosen path records. No traversal is identified
with a shorter traversal just because the shorter
one has the same endpoint. Likewise a traversal
chain does not branch under the specified update;
two possible initial pair-orientation coordinates give
two distinct chains, not two successors of one
traversal.

\subsubsection{The position-versus-traversal equivalence obstruction}
\begin{proposition}[Endpoint identification loses retained origin correspondence]
\label{FR01_S014_C0013}
On the already declared traversal class
$\mathcal H_{\rm pre}$ define the endpoint relation
\begin{equation}
 h\sim_{\rm end}h'
 \quad\Longleftrightarrow\quad
 \operatorname{End}_{\rm pre}(h)
 =\operatorname{End}_{\rm pre}(h').
 \label{FR01_S014_C0013_E01}
\end{equation}
This is an equivalence relation and its quotient
is in bijection with the twelve-copy class.
It is not an isomorphism of retained traversals:
each equivalence class contains infinitely many
different depths. In particular, identifying
the endpoints of two paths does not identify
their ordered path records, their oriented-pair records,
or their full traversals.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S014_C0013]{Proof in the Appendix}.\par
The endpoint quotient is only an explicitly declared
relation on traversal records. It does not identify
ordered traversals or specify any additional relation
between the other record types.

Two examples of the disjoint traversal chains are shown in Figure~\ref{FR01_S014_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,57)
\put(0,51){\makebox(146,5){\small\bfseries Two compatible pair records of the same initial copy}}
\put(0,35){\makebox(22,7)[l]{\scriptsize Forward}}
\put(0,17){\makebox(22,7)[l]{\scriptsize Reverse}}
\multiput(23,34)(26,0){4}{\framebox(23,10){}}
\multiput(23,16)(26,0){4}{\framebox(23,10){}}
\put(23,34){\makebox(23,10){\(\scriptstyle(p_{\mathrm f},x_0,0)\)}}
\put(49,34){\makebox(23,10){\(\scriptstyle(p_{\mathrm f},x_0,1)\)}}
\put(75,34){\makebox(23,10){\(\scriptstyle(p_{\mathrm f},x_0,2)\)}}
\put(101,34){\makebox(23,10){\(\scriptstyle(p_{\mathrm f},x_0,3)\)}}
\put(23,16){\makebox(23,10){\(\scriptstyle(p_{\mathrm r},x_0,0)\)}}
\put(49,16){\makebox(23,10){\(\scriptstyle(p_{\mathrm r},x_0,1)\)}}
\put(75,16){\makebox(23,10){\(\scriptstyle(p_{\mathrm r},x_0,2)\)}}
\put(101,16){\makebox(23,10){\(\scriptstyle(p_{\mathrm r},x_0,3)\)}}
\multiput(46,39)(26,0){3}{\vector(1,0){3}}
\multiput(46,21)(26,0){3}{\vector(1,0){3}}
\put(126,39){\makebox(18,4){\(\cdots\)}}
\put(126,21){\makebox(18,4){\(\cdots\)}}
\put(0,4){\makebox(146,5){\scriptsize Equal-depth endpoints coincide; the initial pair records remain distinct.}}
\end{picture}
\caption{Two of the twenty-four disjoint traversal chains.
Here \(p_{\mathrm f},p_{\mathrm r}\) abbreviate the two formal orientation choices
of the common root of \(x_0\). Horizontal arrows append one
step without erasing the initial record. The subscripts abbreviate formal orientation tags.}
\label{FR01_S014_F001}
\end{figure}

The full traversal class and its path reading are
now specified. We next characterize the fibres
of the endpoint reading on this whole class and
identify which additional coordinates permit
exact reconstruction.

\subsection{Depth, return and reconstruction obstructions}
\label{FR01_S015}
\subsubsection{The division record}
The selected successor returns each copy after
twelve steps. A retained depth is instead a
nonnegative integer, and can distinguish any
number of complete traversals. We separate the
two integer readings of that depth before
considering endpoint reconstruction.

\begin{definition}[Phase and winding]
\label{FR01_S015_C0001}
For \(n\in\mathbb N_0\) define
\begin{equation}
 \operatorname{phase}_{12}(n)=n\bmod12,\qquad
 \operatorname{wind}_{12}(n)=
        \frac{n-\operatorname{phase}_{12}(n)}{12}.
 \label{FR01_S015_C0001_E01}
\end{equation}
The phase is represented by an integer from zero
to eleven. The winding is the nonnegative quotient.
Retain the pair
\begin{equation}
 \mathcal R_{12}(n)=
    (\operatorname{phase}_{12}(n),\operatorname{wind}_{12}(n)).
 \label{FR01_S015_C0001_E02}
\end{equation}
\end{definition}

\begin{theorem}[Exact depth reconstruction]
\label{FR01_S015_C0002}
The map
\(\mathcal R_{12}:\mathbb N_0\to\{0,\ldots,11\}\times
\mathbb N_0\) is bijective, with inverse
\begin{equation}
 (r,q)\longmapsto12q+r .
 \label{FR01_S015_C0002_E01}
\end{equation}
Phase alone has countably infinite fibres; winding
alone has exactly twelve depths in every fibre.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0002]{Proof in the Appendix}.\par

\begin{proposition}[Carry rule for the depth reading]
\label{FR01_S015_C0003}
The depth update induces
\begin{equation}
 (r,q)\longmapsto
 \begin{cases}
 (r+1,q),&0\le r<11,\\
 (0,q+1),&r=11 .
 \end{cases}
 \label{FR01_S015_C0003_E01}
\end{equation}
In particular increasing depth by twelve leaves
phase fixed and increases winding by one.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0003]{Proof in the Appendix}.\par

\subsubsection{Endpoint fibres and their repair}
\begin{theorem}[Full endpoint fibre atlas]
\label{FR01_S015_C0004}
For every copy \(y\), the fibre of the traversal endpoint
reading has a bijective parametrization
\begin{equation}
 \begin{aligned}
 \mathcal O_{\mathrm{pair}}\times\mathbb N_0
 &\longrightarrow\operatorname{End}_{\mathrm{pre}}^{-1}(y),\\
 (o,n)&\longmapsto
 ((\operatorname{root}_{\mathrm{pre}}(x_0),o),x_0,n),
 \quad x_0=\operatorname{succ}_{\mathrm{pre}}^{-n}y .
 \end{aligned}
 \label{FR01_S015_C0004_E01}
\end{equation}
In particular each fibre is countably infinite.
On the truncated class of traversals with \(0\le n\le L\)
for a fixed nonnegative integer \(L\), each endpoint
has exactly \(2(L+1)\) traversals.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0004]{Proof in the Appendix}.\par

\begin{obstruction}[No left inverse of the endpoint]
\label{FR01_S015_C0005}
The full traversal endpoint reading has no left
inverse. On every fixed-depth class it also has
no left inverse. A right selector can exist but
cannot recover all traversals.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0004:2]{Proof in the Appendix}.\par

\begin{theorem}[Lossless endpoint and side coordinates]
\label{FR01_S015_C0006}
The record consisting of endpoint, pair-orientation coordinate
and full depth is bijective onto
\(\mathcal X_{12,\mathrm{pre}}\times
\mathcal O_{\mathrm{pair}}\times\mathbb N_0\).
Equivalently, the endpoint, orientation, phase
and winding jointly determine and reconstruct
every traversal. If depth is known, two possible
side tags are necessary and sufficient above
each endpoint. On the truncated class \(0\le n\le L\),
a side tag class needs at least \(2(L+1)\)
members for a faithful endpoint-based encoding,
and that many suffice. No finite side tag class
suffices uniformly for the full class.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0006]{Proof in the Appendix}.\par

\begin{proposition}[Fibre counts for partial side information]
\label{FR01_S015_C0007}
At a fixed endpoint, retaining phase and winding
but not orientation leaves exactly two traversals.
Retaining orientation and phase but not winding
leaves countably infinitely many. Retaining
orientation and winding but not phase leaves
exactly twelve. If both the initial copy and
endpoint are supplied, their directed difference
determines phase, but not winding.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0007]{Proof in the Appendix}.\par
Thus when both endpoints of the traversal and the
pair-orientation coordinate are known, winding suffices to
complete the reconstruction. There is no need
to store phase again in that particular encoding.
Minimal side information depends on which
coordinates have already been retained.

The records that differ in winding despite agreeing in their endpoint data are illustrated in Figure~\ref{FR01_S015_F001}.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(146,59)
\put(0,53){\makebox(146,5){\small\bfseries Endpoint equality at one fixed phase}}
\put(2,36){\framebox(45,12){\(\scriptstyle(p,x_0,r)\)}}
\put(51,36){\framebox(45,12){\(\scriptstyle(p,x_0,r+12)\)}}
\put(100,36){\framebox(45,12){\(\scriptstyle(p,x_0,r+24)\)}}
\put(2,29){\makebox(45,5){\(\scriptstyle q=0\)}}
\put(51,29){\makebox(45,5){\(\scriptstyle q=1\)}}
\put(100,29){\makebox(45,5){\(\scriptstyle q=2\)}}
\qbezier(24.5,28)(44,20)(63,16)
\qbezier(122.5,28)(103,20)(84,16)
\put(73.5,28){\vector(0,-1){12}}
\put(49,5){\framebox(49,11){\(\operatorname{succ}_{\mathrm{pre}}^r x_0\)}}
\end{picture}
\caption{Three of the infinitely many traversals with the same
oriented-pair record, initial copy, phase and endpoint. Their winding
coordinates are distinct. The endpoint reading forgets this
unbounded record; retaining the division pair restores depth.}
\label{FR01_S015_F001}
\end{figure}

\subsubsection{full-coordinate and independent coordinates}
\begin{definition}[Complete audit record]
\label{FR01_S015_C0008}
Define
\begin{equation}
 \begin{split}
 \mathsf G_{\mathrm{pre}}(p,x_0,n)=\bigl(&p,x_0,n,
       \operatorname{End}_{\mathrm{pre}}(p,x_0,n),\\
       &\operatorname{phase}_{12}(n),
       \operatorname{wind}_{12}(n)\bigr).
 \end{split}
 \label{FR01_S015_C0008_E01}
\end{equation}
Its target is the product of the indicated
record classes, with attained records satisfying
initial compatibility and the endpoint and
division formulas.
\end{definition}

\begin{theorem}[Primary-coordinate sufficiency and deletion tests]
\label{FR01_S015_C0009}
The full-coordinate reading is injective,
and its inverse on its image reads the first
three coordinates. The last three fields are
computable from those primary coordinates.
If only the primary triple is retained, omitting
its pair record leaves two possible records for each
compatible initial copy and depth; omitting its
initial copy leaves four for each pair record and depth;
omitting depth leaves countably infinitely many
for each compatible pair record and initial copy.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0009]{Proof in the Appendix}.\par
The depth-deletion test without audit fields
must not be confused with a test retaining the
endpoint. In the latter case, a fixed initial
copy and endpoint restrict depth to a single
residue class modulo twelve. Both tests have
infinite fibres but their exact sets of
compatible depths are different. Similarly
the copy-deletion test need not apply if the
endpoint and depth are retained, because those
two fields reconstruct the initial copy.

\begin{corollary}[Return does not erase the coordinate-retention record]
\label{FR01_S015_C0010}
For any traversal \(h=(p,x_0,n)\) and integer \(j>0\),
the traversals \(h\) and
\(\operatorname{Upd}_{\mathrm{pre}}^{12j}h\)
have the same endpoint and phase but different
coordinate-retention and enriched path records. Their
windings differ by \(j\).
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0010]{Proof in the Appendix}.\par

\subsubsection{An additive record cannot factor through the finite cycle}
\begin{obstruction}[Finite-cycle additive-record no-go]
\label{FR01_S015_C0011}
Let \(G\) be a torsion-free abelian group, meaning
that \(kg=0\) for a positive integer \(k\) implies
\(g=0\). Every additive map \(f:\mathbb Z_{12}\to G\)
is zero. In particular every such map to the
integers or rationals is zero.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0010:2]{Proof in the Appendix}: \hyperref[FR01_S015_C0011_E01]{Eq.~\ref*{FR01_S015_C0011_E01}}.\par
The torsion-free condition matters: the identity
map of \(\mathbb Z_{12}\) is a nonzero additive
map to a target with torsion. The result excludes
an unbounded nonzero additive integer record
of the finite cycle itself; it does not exclude
nonadditive readings or a separately retained
nonnegative integer above the cycle.

\begin{proposition}[Path count is additive but not an endpoint function]
\label{FR01_S015_C0012}
The edge count of a concatenation of compatible
forward paths is the sum of their edge counts.
There is no function of the two endpoint copies
alone that equals the edge count of every
forward path.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0012]{Proof in the Appendix}.\par

\subsubsection{Conditional homogeneous normalization}
\begin{definition}[Normalized interval count]
\label{FR01_S015_C0013}
Consider a nonnegative rational reading \(T(m,n)\)
on integers \(0\le m\le n\), with the independent
conditions
\begin{equation}
 \begin{aligned}
 T(m,n)&=T(m,k)+T(k,n) &&(m\le k\le n),\\
 T(m+j,n+j)&=T(m,n) &&(j\ge0),\\
 T(k,k+12)&=1 &&(k\ge0).
 \end{aligned}
 \label{FR01_S015_C0013_E01}
\end{equation}
These conditions declare respectively interval
additivity, translation homogeneity and unit
normalization of a twelve-step traversal.
They are extra requirements on this rational
reading, not on the primitive labels.
\end{definition}

\begin{theorem}[Unique homogeneous normalized reading]
\label{FR01_S015_C0014}
Under these three conditions the unique reading is
\begin{equation}
 \boxed{T(m,n)=\frac{n-m}{12}} .
 \label{FR01_S015_C0014_E01}
\end{equation}
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0014]{Proof in the Appendix}.\par

\begin{proposition}[Scope and deletion witnesses for normalization]
\label{FR01_S015_C0015}
Additivity and unit normalization of every
twelve-step interval, without homogeneity,
permit precisely the sums of nonnegative rational
twelve-periodic one-step weights with total one
per period. In particular the three conditions
of Definition~\ref{FR01_S015_C0013} are
individually necessary to force the displayed
formula on the stated class of readings.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S015_C0015]{Proof in the Appendix}.\par
The normalized reading is therefore a conditional
arithmetic convention, not a new part of the
primitive successor. The cycle, its retained
paths, the traversal update, and the optional
normalized count have distinct signatures.
The final consistency check must preserve those
distinctions and verify that the complete package
can be realized with all declared types and
relations simultaneously.

\subsection{Internal consistency and the complete relational package}
\label{FR01_S016}
\subsubsection{A simultaneous witness, rather than separate existence claims}

The preceding results specify several types of data: primitive names,
typed pair records, selected statuses and placements, predicates,
formal incidence representations, and finite traversals. A consistency
statement must provide a single construction on which all the declared
requirements and choices can hold together. A count alone is not
such a statement. We give a witness with the types retained explicitly.

\begin{theorem}[Simultaneous realization of the selected requirements]
\label{FR01_S016_C0001}
The seed definitions, PR1--PR9, PS1--PS6, the specified boundary
association, the complete-copy convention and domain selection, and
the sector requirements B1--B2 have a common set-theoretic witness.
In that witness the oriented pair records, the partitions and address
readings, the unary marker, the selected word trees, the formal
incidence maps, and the traversal construction are all simultaneously
defined with their stated types.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0001]{Proof in the Appendix}: \hyperref[FR01_S016_C0001_E01]{Eq.~\ref*{FR01_S016_C0001_E01}}; \hyperref[FR01_S016_C0001_E02]{Eq.~\ref*{FR01_S016_C0001_E02}}.\par

\begin{proposition}[Independent work of the choices]
\label{FR01_S016_C0002}
The existence and cardinality of the selected member domain do not
require a direction of traversal, a radius-four predicate, a
choice of word bracketing, an incidence representation or a
retained traversal. These additional choices constrain other data
on or associated with that domain.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0002]{Proof in the Appendix}.\par

\begin{proposition}[Balance existence does not select all signs]
\label{FR01_S016_C0003}
At the selected radius, the local full-support zero-sum unit row
at each source has exactly two possible assignments. If a row is
required at every source and no further compatibility among rows
is imposed, there are \(2^{12}\) complete assignments of such rows.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0003]{Proof in the Appendix}.\par
Thus the uniqueness of the radius must not be confused with
uniqueness of a balancing witness. Nor does the simultaneous
witness make any substantive selection an unconditional theorem.

\subsubsection{Conditional normal form and its exact scope}

\begin{theorem}[Normal form of the selected coordinate core]
\label{FR01_S016_C0004}
Consider two constructions with the same typed declarations,
minimum selections, full-copy rule, selected domain, specified
boundary association and return encoder. In both constructions
fix the initial status, the positive cyclic status increment,
a global cyclic label enumeration, the status-prioritized
placement and positive address successor, and the precise
threshold predicate under B1--B2. Assume their remaining
record maps use the formulas stated in this construction.
Then the selected coordinate core, its specified finite readings,
syntax, formal incidence maps and finite-depth traversals are
isomorphic by transport of the corresponding records.
This statement does not range over additional arbitrary
generability maps, unconstrained sign rows or added records.
\end{theorem}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0004]{Proof in the Appendix}.\par
The result is a normal form of the selected structure, not
a claim that arbitrary permutations of the labels preserve
a placement held fixed. The origin, orientation and placement
are part of the structure being matched. A relabeling that
does not transport them need not preserve the successor.

\begin{obstruction}[Why the normal form cannot include arbitrary extensions]
\label{FR01_S016_C0005}
The elementary-generation condition of
Definition~\ref{FR01_S002_C0019} does not fix a broader
generability map, even if the stronger complementary-label
non-generation condition is also imposed. Consequently the
normal form above cannot assert uniqueness of every such
extended package.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0004:2]{Proof in the Appendix}.\par

\subsubsection{The typed package and its limits}

\begin{definition}[Package of retained records]
\label{FR01_S016_C0006}
Let \(\mathfrak E_{01}\) denote the tuple of the following
specified data, together with the types and rules defining
them. The grouping separates components with different
logical roles:
\begin{equation}
 \begin{aligned}
 \mathfrak E_{01}&=(\mathfrak E_{\mathrm{seed}},
   \mathfrak E_{\mathrm{pair}},\mathfrak E_{\mathrm{copy}},
   \mathfrak E_{\mathrm{rel}},\mathfrak E_{\mathrm{syntax}},
   \mathfrak E_{\mathrm{inc}},\mathfrak E_{\mathrm{hist}}).
 \end{aligned}
 \label{FR01_S016_C0006_E01}
\end{equation}
The component names in this display are local packaging names,
not new sets of primitive members.
\begin{description}
 \item[Seed.] Labels, boundary tags, roots, root construction,
 the complementary exchange, selected domain and both typed
 signatures of its singleton closure. The requirements and
 selections accompany these declarations as a separate ledger.
 \item[Pair.] Ordered label pairs; order forgetting; root and
 orientation readings and their joint record; reversal and port
 flip; mediated records; return and polarity types and encoder.
 \item[Copy.] The selected cyclic statuses and their partial
 boundary association; the complete copy class and its root
 and status readings; ordinary, root-fibre and diagonal
 partitions; pulse, placement, successor, inverse successor,
 antipodal map and their stated actions.
 \item[Relation.] Directed residue, undirected separation,
 unordered and ordered strata, B1--B2 and the selected
 threshold predicate, the retained fifth and sixth strata,
 antipodal side extension and its forgetting map, direction
 readings, sum residue, synchronized shift, orbit signature,
 mixed direct predicate, unary marker and origin correspondence incidence.
 \item[Syntax.] Word and full ordered binary tree families,
 leaf-word reading and the selected left parser. Their
 closure test retains exactly its previously proved partial
 domain and never substitutes for a total evaluation.
 \item[Incidence.] The oriented edge records, formal face,
 chain groups and their two boundary maps, thin endpoint
 arrow class, its composition, identities and inverse.
 \item[traversal.] Compatible initial records, traversals,
 prefix order and update, endpoint readings, forward and
 enriched paths, division record and full-coordinate.
 The conditional normalized rational reading may accompany
 these records only with its three declared requirements.
\end{description}
The tuple is finitely specified, but is not a finite set of
members: in particular it contains families of arbitrarily
long words, chains with arbitrary integer coefficients, and
traversals of arbitrarily large finite depth.
\end{definition}

\begin{obstruction}[No selected total evaluation]
\label{FR01_S016_C0007}
The package does not select a total two-input evaluation
with values in \(\mathcal D_{17,\mathrm{pre}}\).
If the only condition on a hypothetical total map is to
extend the singleton closure graph, there are exactly
\begin{equation}
 17^{288}
 \label{FR01_S016_C0007_E01}
\end{equation}
such maps.
\end{obstruction}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0004:3]{Proof in the Appendix}.\par

\subsubsection{Map certificates and internal audit}

The following map cards collect the principal signatures and
inverse statuses in compact form. All assertions refer to the
proofs already given; no new primitive requirements are added.
For a partial map, an inverse statement refers only to the
declared domain and attained image. For set maps we use
fibres rather than the kernel of a linear map.

\begin{remark}[Seed, pair and return maps]
\label{FR01_S016_C0008}
\begin{description}
 \item[Root and complement.]
 \(\eta_{\mathrm{root}}:\mathcal P_2(\mathcal A_{\mathrm{pre}})
 \to\mathcal R_{0,\mathrm{pre}}\) is bijective;
 \(\operatorname{Comp}_{\mathrm{pre}}:\mathcal C_{6,\mathrm{pre}}
 \to\mathcal C_{6,\mathrm{pre}}\) is an involution without
 fixed points. See Definitions~\ref{FR01_S003_C0004}
 and~\ref{FR01_S004_C0009}.
 \item[Closure.] The boundary map and its ambient retyping
 have the same singleton graph; restricted to that domain
 each is bijective to its singleton image, but neither is a
 total map on its ambient ordered input class.
 See Definition~\ref{FR01_S010_C0005}.
 \item[Order and orientation.] \(q_{\mathrm{pre}}\) maps the
 six ordered distinct pairs onto the three unordered pairs
 with two-member fibres; \(\operatorname{ori}_{\mathrm{pre}}\)
 maps them onto two orientation tags with three-member fibres.
 Their root--orientation refinement
 \(\operatorname{PairRec}_{\mathrm{pre}}\) is bijective.
 The two coordinate projections on \(\mathcal E_{\mathrm{pair}}\)
 have fibres of sizes two and three, respectively.
 See Theorems~\ref{FR01_S005_C0002}
 and~\ref{FR01_S005_C0007}.
 \item[Reversal and mediation.]
 \(\operatorname{rev}_{\mathcal A}\),
 \(\operatorname{rev}_{\mathcal O}\), and
 \(\mathfrak f_{\mathrm{port}}\) are fixed-point-free
 involutions on their respective pair, orientation and
 oriented-pair record classes. The last is the unique root-preserving
 flip. \(\operatorname{MedRec}_{\mathrm{pre}}\) maps ordered
 distinct pairs onto the mediated tag with one of two
 orientations, forgetting root identity in fibres of size
 three. The selected \(\operatorname{Pol}_{\mathrm{ret},\mathrm{pre}}\)
 is bijective between the two two-tag type classes.
 See Subsection~\ref{FR01_S005}.
 \item[Broader generability.] The broader map, when retained,
 has the power-set signature in
 Definition~\ref{FR01_S002_C0019}; its full graph and fibre
 counts are not selected by that condition.
\end{description}
\end{remark}

\begin{remark}[Copy and ordered-pair maps]
\label{FR01_S016_C0009}
\begin{description}
 \item[Status map.]
 On \(\{0,2\}\), the partial reading
 \(\beta_{\mathrm{pre}}\) bijects to the
 boundary-tag class; it is undefined elsewhere.
 The copy's root and status readings have fibres
 of sizes four and three, respectively. Together
 they biject to the compatible root--status
 coordinate class. See Subsections~\ref{FR01_S006}
 and~\ref{FR01_S007}.
 \item[Status representatives.]
 For \(k\in\{3,4,12\}\), the bijection
 \[
 \operatorname{rep}_k:\mathbb Z_k\longrightarrow
       \{0,\ldots,k-1\}
 \]
 chooses the canonical representative of each residue.
 The local advance on the four statuses is a permutation of
 exact order four, with inverse its third power.
 \item[Permutations.]
 \(\mathsf P_{4,\mathrm{pre}}\) has exact order four;
 \(\operatorname{place}_{\mathrm{pre}}\) is bijective to
 \(\mathbb Z_{12}\); \(\operatorname{succ}_{\mathrm{pre}}\)
 has exact order twelve; \(\operatorname{rev}_{12,\mathrm{pre}}\)
 is its inverse; \(\operatorname{ant}_{\mathrm{pre}}\)
 has six two-member orbits. All are invertible on
 their stated source and target classes.
 \item[Separation and acceptance.]
 \(\delta_{12}\) on ordered copy pairs has twelve
 fibres of size twelve; \(\Delta_{12}\) has fibres of
 sizes \(12,24,24,24,24,24,12\).
 The Boolean predicate under B1--B2 has true and false
 fibres of sizes 108 and 36. These are surjections,
 not injective readings.
 \item[Direction and outer records.] On ordered pairs
 of separations one through five, \(\epsilon_{12}\)
 has two direction fibres of size sixty each.
 On accepted pairs, \(\varepsilon_{\mathrm{acc}}\)
 has the equal-entry fibre of size twelve and two
 direction fibres of size forty-eight each.
 The map \(\operatorname{For}_6\) from the tagged
 antipodal extension onto its ordered base has fibres
 of size two. It admits selectors but no left inverse.
 See Subsections~\ref{FR01_S008} and~\ref{FR01_S009}.
 \item[Sum and orbit.] \(\kappa_4\) has four fibres
 of size thirty-six on all ordered copy pairs, and
 sizes \(30,24,30,24\) on accepted pairs under the
 sector requirements. \(\Sigma_2\) is a bijection
 of order six on ordered pairs. The accepted signature
 \(\Omega_{\mathrm{pre}}\) is onto its eighteen attained
 records, with six-member fibres; the explicit orbit
 representative in Theorem~\ref{FR01_S009_C0007}
 is a right selector, not a left inverse.
\end{description}
\end{remark}

\begin{remark}[Mixed, syntax and incidence maps]
\label{FR01_S016_C0010}
\begin{description}
 \item[Mixed predicates.]
 The direct predicate \(\operatorname{DirRel}_{\mathrm{pre}}\)
 has seventy-two inputs, all attaining the false value.
 The separate incidence predicate \(I_{\mathrm{anc}}\)
 has forty-eight true inputs and twenty-four false ones
 on the same ordered domain.
 The unary reading \(\operatorname{Self}_{\mathrm{pre}}\)
 has fifteen inputs and a single value in a distinct
 marker class. None is a closure evaluation.
 \item[Words and trees.] The leaf reading on the
 \(n\)-leaf tree class is onto the word class with
 fibres of size \(c_n\). The selected parser is
 injective, has the leaf reading as a left inverse,
 and is a bijection to its selected image.
 The comparison right parser also preserves its leaf word
 and is bijective to its image. Mirroring is an involution
 on the full tree class: exchanging the two subtrees twice
 restores the root and, recursively, both subtrees.
 \item[Incidence.] \(\partial_1:C_1\to C_0\) has
 zero-sum image and kernel generated by the three-edge
 cycle. \(\partial_2:C_2\to C_1\) is injective onto
 that kernel; their composite is zero. The endpoint
 arrow composition is partial on composable pairs
 of formal arrows, and every individual arrow has
 an inverse within the declared groupoid.
 See Subsections~\ref{FR01_S011}--\ref{FR01_S013}.
\end{description}
\end{remark}

\begin{remark}[traversal and retained depth maps]
\label{FR01_S016_C0011}
\begin{description}
 \item[Update and order.] \(\operatorname{Upd}_{\mathrm{pre}}\)
 is an order embedding on traversals, injective onto
 the positive-depth image. Its predecessor inverse
 is defined on that image.
 \item[Endpoints.] \(\operatorname{End}_n\) is onto
 the copy class with two-member fibres.
 \(\operatorname{End}_{\mathrm{pre}}\) is onto that same
 class with countably infinite fibres, parametrized by
 orientation and nonnegative depth. It has no left
 inverse, but admits right selectors.
 \item[Division and coordinate-retention.] \(\mathcal R_{12}\)
 bijectively encodes nonnegative depth as phase and winding.
 The separate phase and winding readings have respectively
 infinite and twelve-member fibres.
 \(\mathsf G_{\mathrm{pre}}\) is injective, with inverse
 on its attained image given by its primary fields.
 \item[Paths.] \(\gamma_{\mathrm{pre}}\) is onto the
 forward path class with two-member fibres, whereas
 \(\Gamma_{\mathrm{pre}}\) is bijective to the compatible
 enriched path class. The first entry, edge count and
 pair record reconstruct the latter exactly.
 The first-entry and last-entry readings of ordinary paths
 are onto the copy class, each with one path of every
 nonnegative edge count above each value: for the last
 entry this uses inverse successor iteration. The edge-count
 reading is onto \(\mathbb N_0\), with exactly twelve paths
 at each fixed count, one for each starting copy.
 \item[Conditional normalization.] \(T\) on nonnegative
 ordered interval endpoints has the rational formula
 of Theorem~\ref{FR01_S015_C0014} only with its stated
 conditions. Intervals of the same edge count have
 the same reading, so the reading does not retain
 their initial positions.
\end{description}
See Subsections~\ref{FR01_S014} and~\ref{FR01_S015}.
\end{remark}

The typed package is consistent in the sense of the explicit
witness, and the foregoing map cards show where information
is retained and where it is forgotten. This is not a proof
of independence of every requirement among every conceivable
structure. The logical scope of the construction is exactly
the declared types, requirements, selections and verified
consequences collected here.
\begin{corollary}[Exact separation of finite members and auxiliary records]
\label{FR01_S016_C0012}
The selected member domain
$\mathcal D_{17,\mathrm{pre}}$ has exactly seventeen
members, but the explicitly retained relational
package $\mathfrak E_{01}$ is not a seventeen-element
set. It is a finite \emph{description} of several
separately typed carriers, some of which are infinite.
No individual record in a formal chain group,
an endpoint-arrow class, a word-tree class or the
traversal class is thereby identified with a new
member of $\mathcal D_{17,\mathrm{pre}}$.
The choices PS1--PS6 and B1--B2 remain declared
conditions of this construction and are not
consequences of the cardinality identity alone.
\end{corollary}
\noindent\hyperref[proof:review:foundation:FR01_S016_C0012]{Proof in the Appendix}.\par


\subsection{Classical correspondences and open questions}
\label{FR01_S017}

\subsubsection{Scope of the established results}

This construction starts with authorization to introduce typed
distinctions, then uses explicit requirements and selections to
build a finite member domain and relations on it. The numerical
conclusions arise in the proofs, rather than as constraints
on the initial label count. The additional record classes are
kept distinct from the finite member domain. The explicit witness
in Theorem~\ref{FR01_S016_C0001} shows that these declarations
can hold together.

\begin{proposition}[Dependency summary of the cardinal results]
\label{FR01_S017_C0001}
Under the stated minimum selections and complete-copy convention,
the finite cardinalities are summarized by
\begin{equation}
 \begin{array}{c|r}
 \text{record class}&\text{cardinality}\\ \hline
 \text{boundary tags}&2\\
 \text{selected labels}&3\\
 \text{unordered pair roots}&3\\
 \text{oriented-pair records}&6\\
 \text{cyclic statuses}&4\\
 \text{root--status copies}&12\\
 \text{selected member domain}&17\\
 \text{compatible initial traversals}&24
 \end{array}
 \label{FR01_S017_C0001_E01}
\end{equation}
The copy-pair domain has \(144\) ordered records.
Under B1--B2 it has \(108\) admitted and \(36\) excluded
records, the latter retained in the fifth and sixth strata.
These counts do not count the same record as a new member
at each occurrence in a different reading.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S017_C0001]{Proof in the Appendix}.\par

\subsubsection{Recognizable mathematical structures}

A familiar mathematical name is used below only for a structure
whose defining relation has been established in its specified
carrier. These identifications do not add requirements to the
construction, and none is used to justify a preceding choice.
Their meaning is the precise correspondence indicated in each
case.

\begin{remark}[Finite combinatorics and complementary pairs]
\label{FR01_S017_C0002}
The count
\(\lvert\mathcal P_2(\mathcal A_n)\rvert=\binom n2\)
is the usual unordered-pair binomial count, proved by counting
ordered distinct pairs and the two orders of each.
The strict-plurality minimum in
Theorem~\ref{FR01_S003_C0002} and the more general formula
\(2+n+q\binom n2\) in
Theorem~\ref{FR01_S010_C0004} use that identity exactly.

The complement representation of
Theorem~\ref{FR01_S004_C0012} matches the label--root exchange
with set complementation on the nonempty proper subsets of
a three-member set. Singleton and two-member subsets are
interchanged; applying complement twice returns the subset.
This is a representation by set complement, not a claim that
the six records are a full power set closed under every
set operation. In particular the empty and full subsets
are not members of this representation.
\end{remark}

\begin{remark}[Cyclic residues and the Chinese remainder theorem]
\label{FR01_S017_C0003}
The minimal selected status system has cyclic residue order
four; the selected address permutation has exact order
twelve. In the address representative of
Theorem~\ref{FR01_S008_C0002}, the root and diagonal
readings are
\begin{equation}
 u=[p]_3,\qquad t=[p]_4,\qquad
 p=[4u+9t]_{12}.
 \label{FR01_S017_C0003_E01}
\end{equation}
The two reductions recover the indicated coordinates,
and the explicit inverse follows because four is one
modulo three and zero modulo four, while nine is zero
modulo three and one modulo four. A residue modulo twelve
with both reductions zero must be zero, since three and
four are coprime. This is exactly the Chinese remainder
correspondence for the selected address coordinates.
It does not assert that the two readings define the
whole construction without the placement convention.

The successor induces a one-step change of both residues.
Its third power is the root-preserving status pulse,
its fourth power preserves the diagonal index, and its
sixth power pairs opposite addresses. These are exact
permutation identities on the copy class, with no extra
identification of the type tags.
\end{remark}

\begin{remark}[Cycle distance, parity and orbit quotients]
\label{FR01_S017_C0004}
The separation formula of Theorem~\ref{FR01_S008_C0008}
is the shortest-path distance in a twelve-cycle:
\(\Delta_{12}(x,y)=\min(\delta_{12}(x,y),
12-\delta_{12}(x,y))\).
The two routes at separation six demonstrate why the
ordered endpoints do not select a shortest-route direction.

The sum formula
\(\kappa_4=[2p+\delta_{12}]_4\) relates the four residue
classes to the parity of separation. This is elementary
congruence arithmetic. The full-domain simultaneous
two-step shift has six-element orbits; their exact
classification by directed difference and sum residue
is a quotient by that finite permutation action.
In the admitted restriction, the signature has eighteen
attained values and is constant precisely on those orbits.
This is an exact correspondence, not merely an equal
count of quotient classes. The parity obstruction for
an odd number of unit signs proves the radius bound only
with the full-support balance and diagonal-completeness
conditions; the bare distance formula does not select it.
\end{remark}

\begin{remark}[Full binary trees and Catalan numbers]
\label{FR01_S017_C0005}
The fixed-word tree count established in
Theorem~\ref{FR01_S012_C0004} is the classical Catalan
count with the index shifted by one:
\[
 c_n=C_{n-1}=\frac1n\binom{2n-2}{n-1}.
\]
Here \(C_{n-1}\) is local conventional notation for a
Catalan number, not one of the formal incidence groups.
The root-splitting proof gives the Catalan recurrence,
and the reflected-prefix bijection gives its closed
form. Label entries, including repeated entries, do
not change the number of ordered shapes. The selected
parser takes one shape from every fibre of the leaf
reading. The mirror of the left tree is the right
tree on the reversed word. These are exact statements
about ordered syntax; no value at an internal node is
introduced by the Catalan count.
\end{remark}

\begin{remark}[Finite incidence and formal arrows]
\label{FR01_S017_C0006}
The abstract triangle is the nonempty-subset incidence
structure of a three-member set. In the free integer
chain representation its two boundary maps satisfy
the standard chain-complex identity
\(\partial_1\partial_2=0\), as proved on the face
generator in Theorem~\ref{FR01_S013_C0004}.
The exact kernel and image theorem also proves
\(\ker\partial_1=\operatorname{im}\partial_2\) and
injectivity of \(\partial_2\).
These are stronger statements than mere cancellation
of the composite. In usual homology notation for this
specific chain system they yield
\begin{equation}
 H_2=0,\qquad H_1=0,\qquad
 H_0\cong\mathbb Z .
 \label{FR01_S017_C0006_E01}
\end{equation}
Here \(H_2=\ker\partial_2\), \(H_1=\ker\partial_1/
\operatorname{im}\partial_2\), and
\(H_0=C_0/\operatorname{im}\partial_1\) are local
quotient-group names, not the initial traversal class
\(\mathcal H_0\). The first two equalities follow
from the kernel results. The map sending a vertex
coefficient list to its integer sum is onto, with
kernel exactly \(\operatorname{im}\partial_1\), so it
induces the stated isomorphism on the third quotient.
The argument refers to one formal face and its chains.

The endpoint-arrow structure of
Theorem~\ref{FR01_S013_C0009} is a thin groupoid in
the standard sense: there is exactly one arrow
between any ordered choice of objects, with the
declared composition, identities and inverses.
It has the usual pair-groupoid form on three labels.
The telescoping boundary formula explains the loss
of chain data when only the endpoint composite is
kept. Neither this completion nor the chain identity
selects a rule for gluing additional faces.
\end{remark}

\begin{remark}[Prefix order, division and information retention]
\label{FR01_S017_C0007}
The traversal carrier is the disjoint union of
twenty-four ordered copies of \(\mathbb N_0\), under
the prefix partial order. The positive-depth update
is the successor embedding on each chain.
The quotient and remainder theorem gives the exact
depth reconstruction \(n=12q+r\), and the enriched
path theorem gives an equivalent faithful record.

The full endpoint fibre is a product of two
orientations with all nonnegative depths. For
a bounded depth class it has exactly \(2(L+1)\)
members, giving a cardinal lower bound for any
side-tag reconstruction. This is a direct
information-retention statement about the finite
fibres and does not require a probability measure.
The additive-map obstruction of
Obstruction~\ref{FR01_S015_C0011} is the familiar
fact that an additive map from a finite cyclic
group to a torsion-free abelian group is zero.
It explains why the separate nonnegative depth
cannot be replaced by a nonzero additive reading
of its finite residue alone. The normalized interval
formula is conditional on its three independent
requirements, not a property of every path reading.
\end{remark}

\subsubsection{Checks required of a conforming construction}

\begin{proposition}[Internal acceptance ledger]
\label{FR01_S017_C0008}
A reconstruction of the specified package must preserve
the following checks and their original hypotheses.
These checks concern the content of the construction;
they do not introduce further primitive requirements.
\end{proposition}
\noindent\hyperref[proof:review:foundation:FR01_S017_C0008]{Proof in the Appendix}.\par

\subsubsection{Precisely stated open questions}

\begin{remark}[Remaining choices and obstructions]
\label{FR01_S017_C0009}
The following questions are not decided by the specified
relational package.
\begin{enumerate}
 \item Can the primitive plurality requirement,
 the cyclic status conditions, or the selected
 three-type member convention be derived from a
 weaker explicitly stated relational requirement?
 The present minimum theorem is conditional on
 those choices, not an unconditional classification.
 \item Can a more restrictive but independently
 justified condition fix the broader generability
 map or the local balance witnesses? The comparison
 maps and sign exchanges in
 Obstruction~\ref{FR01_S016_C0005} and
 Proposition~\ref{FR01_S016_C0003} show why the
 present requirements do not fix them.
 \item Can orientation or placement be specified
 without an additional global convention? The
 renaming obstruction and the distinct direction
 choices restrict any such claim.
 \item What joining rule can be given for multiple
 formal faces, with compatible endpoint and
 orientation identifications on overlaps?
 The one-face incidence proof does not determine it.
 \item What additional records can retain the
 antipodal route tag, or reconstruct an endpoint
 traversal without losing its pair-orientation coordinate
 and unbounded depth? The existing fibre obstructions
 specify the necessary information; they cannot
 choose a lost record by themselves.
 \item Can an additional typed evaluation be
 selected by independently justified requirements?
 The present singleton graph and the count of
 its unrestricted total completions do not select
 such a rule.
\end{enumerate}
An obstruction has the scope of its stated hypotheses.
The existence of a further construction is a separate
question from the ability to recover it by forgetting
information from the present one.
\end{remark}

\subsubsection{Conclusion}

The construction has established a typed finite member
domain with seventeen members, together with its distinct
origin-linked, directional, status, separation, admissibility,
syntactic, incidence and traversal records. The cardinal
minimum, conditional radius characterization, exact orbit
fibres, chain identity, faithful path representation and
depth reconstruction were derived from their declared
premises. The simultaneous witness and scoped normal form
show that these data can be retained coherently without
identifying their separate carriers. The integer seventeen
is the result of the disjoint counting construction,
not an assumption at its inception.

The central distinction throughout is between a member,
a record of that member, and a reading of a record.
Forgetting order, side tags, tree structure, paths or depth
has explicitly described fibres. Conversely every claimed
reconstruction is accompanied by the information that makes
it possible. This completes the specified relational
construction with its requirements, selections, exact
consequences and stated open questions.

\subsection{Symbols and notation}
\label{FR01_SYMBOLS}
\begingroup
\small
\begin{description}
\setlength{\itemsep}{0pt}
\setlength{\parsep}{0pt}
 \item[$\mathfrak U_{\mathrm{pre}}^{\neg\mathrm{idx}}$] Opaque unindexed protocol tag; see \ref{FR01_S001_C0002}.
 \item[$\mathsf{InitRef}_{\mathrm{pre}}$] Inaugural authorization rule; see \ref{FR01_S001_C0003}.
 \item[$\mathsf{Ref}^{\mathrm{meta}}_{\star}$] Authorization record, not a member of a finite class; see \ref{FR01_S001_C0003}.
 \item[$\mathcal A_n$] Generic finite label class of cardinality n; see \ref{FR01_S002_C0001}.
 \item[$\mathsf a_i$] Distinct label; index in the declared finite class; see \ref{FR01_S002_C0001}.
 \item[$\mathcal B_{\mathrm{pre}}$] Two-tag boundary class; see \ref{FR01_S002_C0001}.
 \item[$\mathfrak b_{\mathrm d}$] Direct-readability boundary tag; see \ref{FR01_S002_C0001}.
 \item[$\mathfrak b_{\mathrm m}$] Mediated-return boundary tag; see \ref{FR01_S002_C0001}.
 \item[$\mathcal P_2(X)$] Unordered two-element subsets of finite set X; see \ref{FR01_S002_C0002}.
 \item[$\mathcal R_{\mathrm{pre}}^{(n)}$] Generic tagged root class; see \ref{FR01_S002_C0003}.
 \item[$\eta_{\mathrm{root}}^{(n)}$] Bijection from generic pair class to tagged roots; see \ref{FR01_S002_C0003}.
 \item[$\operatorname{Gen}_{\mathrm{pre}}$] Broader historical generability, with declared codomain; see \ref{FR01_S002_C0019}.
 \item[$\operatorname{Ind}_{\mathrm{pre}}$] Additional independence predicate for a broader generation rule; see \ref{FR01_S002_C0021}.
 \item[$\operatorname{PairAt}_{\mathrm{pre}}$] Reconstruction of ordered pair from root and selected orientation; see \ref{FR01_S007_C0011}.
 \item[$A_{\rm adm}^{\rm blk},A_5^{\rm blk},A_6^{\rm blk},A_0^{\rm blk}$] Four status-block incidence-count matrices for the declared relation; see \ref{FR01_S008_C0020}.
 \item[$\mathcal A_{\mathrm{pre}}$] Selected minimal label class; see \ref{FR01_S003_C0004}.
 \item[$\mathcal R_{0,\mathrm{pre}}$] Selected root tag class; see \ref{FR01_S003_C0004}.
 \item[$\eta_{\mathrm{root}}$] Selected root constructor; see \ref{FR01_S003_C0004}.
 \item[$\mathsf r_u$] Root indexed by its omitted label; see \ref{FR01_S003_C0004}.
 \item[$\operatorname{Cl}_{\mathrm{pre}}$] Partial boundary closure with singleton domain; see \ref{FR01_S004_C0002}.
 \item[$\mathcal C_{6,\mathrm{pre}}$] Disjoint union of three labels and three root tags; see \ref{FR01_S004_C0009}.
 \item[$\operatorname{Comp}_{\mathrm{pre}}$] Origin-correspondence preserving complementary exchange; see \ref{FR01_S004_C0009}.
 \item[$\mathcal U,\Theta$] Local proper-subset class and its typed bijection, confined to \ref{FR01_S004_C0012}.
 \item[$\mathcal A_{\mathrm{pre}}^{\ne2}$] Ordered distinct-label pairs; see \ref{FR01_S005_C0001}.
 \item[$q_{\mathrm{pre}}$] Forgets pair order; see \ref{FR01_S005_C0001}.
 \item[$\mathcal O_{\mathrm{pair}}$] Two distinct formal orientation tags; see \ref{FR01_S005_C0004}.
 \item[$\operatorname{ori}_{\mathrm{pre}}$] Selected cyclic orientation reading; see \ref{FR01_S005_C0004}.
 \item[$\operatorname{PairRec}_{\mathrm{pre}}$] Joint root--orientation bijection; see \ref{FR01_S005_C0006}.
 \item[$\mathcal E_{\mathrm{pair}}$] Joint record class; see \ref{FR01_S005_C0006}.
 \item[$\operatorname{rev}_{\mathcal A}$] Ordered-pair reversal; see \ref{FR01_S005_C0008}.
 \item[$\operatorname{rev}_{\mathcal O}$] Orientation-tag reversal; see \ref{FR01_S005_C0008}.
 \item[$\operatorname{MedRec}_{\mathrm{pre}}$] Mediated role with orientation; forgets root; see \ref{FR01_S005_C0012}.
 \item[$\mathcal T_{\mathrm{ret},\mathrm{pre}}$] Two return-type tags; see \ref{FR01_S005_C0014}.
 \item[$\mathcal P_{\mathrm{ret},\mathrm{pre}}$] Two formal polarity tags; see \ref{FR01_S005_C0015}.
 \item[$\operatorname{Pol}_{\mathrm{ret},\mathrm{pre}}$] Selected minimal faithful return-type encoder; see \ref{FR01_S005_C0015}.
 \item[$\pi_{\mathrm{root}}^{\mathrm{pre}}$] First record coordinate; see \ref{FR01_S005_C0016}.
 \item[$\pi_{\mathrm{ori}}^{\mathrm{pre}}$] Second record coordinate; see \ref{FR01_S005_C0016}.
 \item[$\mathfrak f_{\mathrm{port}}$] Unique root-preserving fixed-point-free bijection; see \ref{FR01_S005_C0017}.
 \item[$\mathcal S_{4,\mathrm{pre}}$] Selected four-status residue class; see \ref{FR01_S006_C0003}.
 \item[$\beta_{\mathrm{pre}}$] Partial boundary association; see \ref{FR01_S006_C0007}.
 \item[$\mathcal X_{12,\mathrm{pre}}$] Complete typed root--status copy class; see \ref{FR01_S007_C0001}.
 \item[$\mathsf x_{u,m}$] Individual tagged root--status copy; see \ref{FR01_S007_C0001}.
 \item[$\operatorname{root}_{\mathrm{pre}}$] Root reading of a copy; see \ref{FR01_S007_C0001}.
 \item[$\operatorname{stat}_{\mathrm{pre}}$] Status reading of a copy; see \ref{FR01_S007_C0001}.
 \item[$\operatorname{rep}_3$] Canonical representative modulo three; see \ref{FR01_S007_C0004}.
 \item[$\mathsf{Ord}_m$] Ordinary class at fixed status; see \ref{FR01_S007_C0004}.
 \item[$\mathsf{Fib}_u$] Four copies with fixed root; see \ref{FR01_S007_C0004}.
 \item[$\mathsf{Diag}_t$] Three copies at fixed diagonal residue; see \ref{FR01_S007_C0004}.
 \item[$\mathsf P_{4,\mathrm{pre}}$] Root-preserving status pulse; see \ref{FR01_S007_C0008}.
 \item[$\operatorname{rep}_4$] Canonical representative modulo four; see \ref{FR01_S008_C0001}.
 \item[$\operatorname{place}_{\mathrm{pre}}$] Selected status-prioritized placement; see \ref{FR01_S008_C0001}.
 \item[$\operatorname{succ}_{\mathrm{pre}}$] Selected positive successor; see \ref{FR01_S008_C0003}.
 \item[$\operatorname{rev}_{12,\mathrm{pre}}$] Inverse selected successor; see \ref{FR01_S008_C0005}.
 \item[$\operatorname{ant}_{\mathrm{pre}}$] Sixth successor power; see \ref{FR01_S008_C0005}.
 \item[$\operatorname{rep}_{12}$] Canonical representative modulo twelve; see \ref{FR01_S008_C0007}.
 \item[$\delta_{12}$] Directed residue representative; see \ref{FR01_S008_C0007}.
 \item[$\Delta_{12}$] Undirected graph separation; see \ref{FR01_S008_C0007}.
 \item[$\mathcal P_d^{\mathrm{pre}}$] Unordered distinct-pair separation stratum; see \ref{FR01_S008_C0009}.
 \item[$\mathcal Q_d^{\mathrm{pre}}$] Ordered separation stratum; see \ref{FR01_S008_C0009}.
 \item[$\epsilon_{12}$] Two route-direction tags at positive separation below six; see \ref{FR01_S008_C0011}.
 \item[$\varrho_{\mathrm{adm}}$] Threshold radius selected by explicit B1/B2 conditions; see \ref{FR01_S008_C0012}.
 \item[$\operatorname{Adm}_{\mathrm{pre}}$] Boolean threshold predicate, selected radius four under stated conditions; see \ref{FR01_S008_C0012}.
 \item[$\mathcal W_{5,\mathrm{pre}}$] Retained separation-five ordered records; see \ref{FR01_S008_C0018}.
 \item[$\mathcal W_{6,\mathrm{pre}}$] Retained antipodal ordered records; see \ref{FR01_S008_C0018}.
 \item[$\widetilde{\mathcal W}_{6,\mathrm{pre}}$] Antipodal side-record extension; see \ref{FR01_S008_C0018}.
 \item[$\operatorname{For}_6$] Forgets antipodal side tag; see \ref{FR01_S008_C0018}.
 \item[$\kappa_4$] Four-residue sum reading on ordered copy pairs; see \ref{FR01_S009_C0001}.
 \item[$\varepsilon_{\mathrm{acc}}$] Formal direction status on admitted ordered pairs; see \ref{FR01_S009_C0001}.
 \item[$\Sigma_2$] Simultaneous two-step shift of an ordered pair; see \ref{FR01_S009_C0004}.
 \item[$\Omega_{\mathrm{pre}}$] Complete admitted-pair two-step orbit signature; see \ref{FR01_S009_C0004}.
 \item[$\mathcal D_{17,\mathrm{pre}}$] Selected three-type disjoint relational domain; see \ref{FR01_S010_C0001}.
 \item[$\operatorname{Cl}^{\mathcal D}_{\mathrm{pre}}$] Same singleton closure graph on the enlarged ambient domain; see \ref{FR01_S010_C0005}.
 \item[$\mathcal N_{\mathrm{pre}}$] Non-boundary domain of the unary marker; see \ref{FR01_S011_C0001}.
 \item[$\mathsf s_{\mathrm{nb}}$] Separately tagged unary return-category marker; see \ref{FR01_S011_C0001}.
 \item[$\mathcal S_{\mathrm{self},\mathrm{pre}}$] Singleton class of unary marker; see \ref{FR01_S011_C0001}.
 \item[$\operatorname{Self}_{\mathrm{pre}}$] Declared unary return-category reading; see \ref{FR01_S011_C0001}.
 \item[$\mathcal M_{\mathrm{mix},\mathrm{pre}}$] Both ordered label--copy blocks; see \ref{FR01_S011_C0005}.
 \item[$\operatorname{DirRel}_{\mathrm{pre}}$] Explicit false direct-relation predicate under PR9; see \ref{FR01_S011_C0005}.
 \item[$\mathsf W_n$] Ordered word class of length n; see \ref{FR01_S012_C0001}.
 \item[$\mathsf T_n$] Tagged ordered full binary trees with n labelled leaves; see \ref{FR01_S012_C0001}.
 \item[$\operatorname{Br}_{L,\mathrm{pre}}$] Selected left-associated parser, not a value assignment; see \ref{FR01_S012_C0006}.
 \item[$\mathsf c_{01}$] Forward ordered chain-edge record (a0,a1); see \ref{FR01_S013_C0001}.
 \item[$\mathsf c_{12}$] Forward ordered chain-edge record (a1,a2); see \ref{FR01_S013_C0001}.
 \item[$\mathsf c_{20}$] Forward ordered chain-edge record (a2,a0); see \ref{FR01_S013_C0001}.
 \item[$\tau_{012}$] Formal face tag with selected boundary order; see \ref{FR01_S013_C0001}.
 \item[$C_0$] Free integer chain group on three vertex basis records; see \ref{FR01_S013_C0003}.
 \item[$C_1$] Free integer chain group on three forward edge basis records; see \ref{FR01_S013_C0003}.
 \item[$C_2$] Free integer chain group on one face basis record; see \ref{FR01_S013_C0003}.
 \item[$\partial_1$] Edge-to-vertex additive boundary map; see \ref{FR01_S013_C0003}.
 \item[$\partial_2$] Face-to-edge additive boundary map; see \ref{FR01_S013_C0003}.
 \item[$C_1^{\mathrm{un}}$] Free integer group on three unoriented pair tags; see \ref{FR01_S013_C0013}.
 \item[$\partial_+$] Additive endpoint-sum reader $C_1^{\mathrm{un}}\to C_0$, distinct from the oriented boundary; see \ref{FR01_S013_C0013}.
 \item[$P_c,M_+,D$] Selected $3\times3$ coefficient shift, unsigned reader and difference $D=I-P_c$; see \ref{FR01_S013_C0013}--\ref{FR01_S013_C0015}.
 \item[$\mathbf u$] Local all-ones coefficient column for the Gram complement law; see \ref{FR01_S013_C0015}.
 \item[$\mathcal A^{(0)}_{\rm addr},\mathcal A^{({\rm o})}_{\rm addr},\mathcal A^{({\rm e})}_{\rm addr}$] Reference-dependent four-member address classes, not primitive root fibres; see \ref{FR01_S008_C0021}.
 \item[$\sim_{\rm end}$] Equivalence of traversal records with the same endpoint; see \ref{FR01_S014_C0013}.
 \item[$\mathcal G_{\mathcal A}$] Thin groupoid of formal endpoint arrows; see \ref{FR01_S013_C0008}.
 \item[$\lbrack i,j\rbrack$] Unique formal arrow from label i to label j; see \ref{FR01_S013_C0008}.
 \item[$\mathcal H_0$] Compatible initial oriented-pair and copy records; see \ref{FR01_S014_C0001}.
 \item[$\mathcal H_{\mathrm{pre}}$] Class of finite-depth traversals; see \ref{FR01_S014_C0001}.
 \item[$\preccurlyeq_{\mathrm{pre}}$] Prefix order retaining the initial record; see \ref{FR01_S014_C0007}.
 \item[$\operatorname{Upd}_{\mathrm{pre}}$] Append-only increment of retained depth; see \ref{FR01_S014_C0003}.
 \item[$\operatorname{End}_n$] Fixed-depth endpoint reading; see \ref{FR01_S014_C0006}.
 \item[$\operatorname{End}_{\mathrm{pre}}$] Endpoint reading of traversal; see \ref{FR01_S014_C0003}.
 \item[$\mathsf{Path}_{+}^{\mathrm{pre}}$] Finite forward traversal records; see \ref{FR01_S014_C0010}.
 \item[$\gamma_{\mathrm{pre}}$] Copy path without pair-orientation coordinate; see \ref{FR01_S014_C0010}.
 \item[$\Gamma_{\mathrm{pre}}$] pair record-enriched forward path record; see \ref{FR01_S014_C0010}.
 \item[$\operatorname{phase}_{12}$] Nonnegative integer depth remainder by twelve; see \ref{FR01_S015_C0001}.
 \item[$\operatorname{wind}_{12}$] Nonnegative integer depth quotient by twelve; see \ref{FR01_S015_C0001}.
 \item[$\mathcal R_{12}$] Phase-winding division record; see \ref{FR01_S015_C0001}.
 \item[$\mathsf G_{\mathrm{pre}}$] full-coordinate audit record; see \ref{FR01_S015_C0008}.
 \item[$\mathfrak E_{01}$] Finitely specified tuple of retained typed records; see \ref{FR01_S016_C0006}.
 \item[$h$] Distinguished nonzero order-two status, selected as two; see \ref{FR01_S006_C0001}.
 \item[B1, B2] Diagonal completeness and full-support unit balance; see \ref{FR01_S008_C0014}.
 \item[$T(m,n)$] Conditional rational interval reading, distinct from local status advance; see \ref{FR01_S015_C0013}.
\end{description}
The symbols \(n,i,u,X,x,y,P\) are local counting indices, labels,
sets or pair arguments, with their types given at the point of use.
The symbols \(F,z\) are local comparison rules or tags. The notation \(\mathcal P(X)\) denotes the power set; \(\sqcup\)
denotes typed disjoint union; \(\binom n2\) denotes the unordered
pair count. Cardinality, set difference, intersection, membership,
and equality have their ordinary set-theoretic meanings.
The local \(I_{\mathrm{anc}}\) denotes origin-linked incidence.
The tagged leaf and leaf-word readings, syntax node \(\bullet\),
list concatenation \(\Vert\), mirror and comparison right parser
are defined in the tree construction. The local \(c_n\) counts
fixed-word tree shapes; \(C_{n-1}\) is the conventional Catalan index.
The local \(D_1,D_2,b([i,j])\) are formal incidence readings.
The local first-entry, last-entry and edge-count maps read forward
paths. The comparison \(G_0,G_1\) are broader generability maps.
The local \(H_0,H_1,H_2\) in the chain correspondence denote the
stated quotient groups, not the initial traversal class.
The local package grouping names have the meanings in
Definition~\ref{FR01_S016_C0006}. Ordinary mathematical notation
and temporary indices have their carriers stated at use.
\endgroup

\clearpage
\section{The complete real algebra}
\label{FR02_NEW}
\subsection{Introduction and relational foundation}
\label{FR02_NEW_S001}

\subsubsection{Purpose and first algebraic dependency}
\label{FR02_NEW_S001_C0001}
The construction is organized around the distinguished relation
\begin{equation}
 \boxed{e_{16}^{\,2}=e_0.}
 \label{FR02_NEW_S001_C0001_E01}
\end{equation}
At this point it is a proposed compatibility equation to be imposed in
the algebraic constitution, not a product already defined on a finite
set. Its precise status is established in Section~\ref{FR02_NEW_S003}
and its axiom is stated in Section~\ref{FR02_NEW_S004}. The present work
constructs a real algebra with an explicit multiplication on a finite
ordered basis. All structural identities must be derived from the
declared product and from its specified evaluation convention. In
particular, a multiplication of two elements, the composition of two
linear maps, and the evaluation of a word are distinct operations.

\subsubsection{Typed input from the relational foundation}
\label{FR02_NEW_S001_C0002}
The preceding relational foundation supplies the selected disjoint domain,
conditional on its stated requirements and minimum selections.
For clarity, the required input is restated:
\begin{equation}
 \mathcal D_{17,\mathrm{pre}}=
 \{\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm m}\}
 \sqcup\{\mathsf a_u:u\in\mathbb Z_3\}
 \sqcup\{\mathsf x_{u,m}:u\in\mathbb Z_3,\ m\in\mathbb Z_4\}.
 \label{FR02_NEW_S001_C0002_E01}
\end{equation}
The first class consists of boundary tags, the second of original
labels, and the third of root--status copies. The root tags
\(\mathsf r_u\) are separately typed ancestry records: the root
indexed by \(u\) corresponds to the pair of original labels omitting
\(\mathsf a_u\). The original labels are not the roots. The root
records and the orientation records remain available as relational
data, but are not additional members of the displayed domain.
Its cardinality is
\begin{equation}
 |\mathcal D_{17,\mathrm{pre}}|=2+3+12=17.
 \label{FR02_NEW_S001_C0002_E02}
\end{equation}
No vector-space dimension has yet been assigned to this set.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s01:count]{equation~\ref*{der:algebra:s01:count}}.

\subsubsection{Selection of the realization}
\label{FR02_NEW_S001_C0003}
Choose the basis-name map \(\rho\), with domain
\(\mathcal D_{17,\mathrm{pre}}\), by the following assignments:
\begin{equation}
\begin{aligned}
 \rho(\mathfrak b_{\mathrm d})&=e_0,&
 \rho(\mathfrak b_{\mathrm m})&=e_{16},\\
 \rho(\mathsf a_u)&=e_{1+u},&
 \rho(\mathsf x_{u,m})&=e_{4+3m+u}.
\end{aligned}
\label{FR02_NEW_S001_C0003_E01}
\end{equation}
Here \(u=0,1,2\) and \(m=0,1,2,3\).
This selected assignment preserves the copy placement in the
preceding relational foundation and is a bijection of names,
not a multiplication or an identification of roots with original labels.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s01:name-ranges]{equation~\ref*{der:algebra:s01:name-ranges}}, \hyperref[der:algebra:s01:inverse]{equation~\ref*{der:algebra:s01:inverse}}.

The bijection of names and the separate ancestry records are shown in Figure~\ref{FR02_NEW_S001_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\quad$\longrightarrow$\quad}c}
\toprule
Typed relational class & Selected basis names\\
\midrule
Two boundary tags & \(e_0,e_{16}\)\\
Three original labels & \(e_1,e_2,e_3\)\\
Twelve root--status copies & \(e_4,\ldots,e_{15}\)\\
\bottomrule
\end{tabular}
\caption{The finite-to-algebraic realization is a bijection of
names. The separate ancestry records are retained rather than
counted twice. No metric or geometric interpretation is required.}
\label{FR02_NEW_S001_F001}
\end{figure}

\subsubsection{Free real linearization}
\label{FR02_NEW_S001_C0004}
Select the scalar field \(\mathbb R\), and take the free real vector
space on the typed domain. Extend the selected basis-name bijection
linearly. The result is the real vector space
\begin{equation}
 V_{17}=\operatorname{span}_{\mathbb R}
       \{e_0,e_1,\ldots,e_{16}\},\qquad
 \dim_{\mathbb R}V_{17}=17.
 \label{FR02_NEW_S001_C0004_E01}
\end{equation}
The notation records seventeen independent vectors.
The field and the free linearization are selections;
the finite set itself is not a vector space and has no raw product yet.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s01:formal-sum]{equation~\ref*{der:algebra:s01:formal-sum}}, \hyperref[der:algebra:s01:inverse-linear]{equation~\ref*{der:algebra:s01:inverse-linear}}, \hyperref[der:algebra:s01:dimension]{equation~\ref*{der:algebra:s01:dimension}}.

\subsubsection{Logical status and scope}
The relational input includes the distinguished boundary closure,
the ordered-pair readings, the copy ancestry, the admission
predicate, and a selected word syntax. A relation of one type
cannot be used as a product of another type without a declared
realization condition. The next two sections identify these
conditions and the remaining independent algebraic clauses.
In particular, the first anchor equation does not by itself
determine the other 288 basis products.
The complete multiplication is established before the commutator
identities are proved. No subsequent construction is a premise of
the algebra. Coefficients and finite addresses carry no physical
units; no physical metric or interpretation is assumed. The
classical correspondence at this stage is the standard free vector
space construction and its basis-preserving linear isomorphism.

\subsection{Real carrier and structural partitions}
\label{FR02_NEW_S002}

\subsubsection{Ordered basis and additive zero}
\label{FR02_NEW_S002_C0001}
The ordered basis is \((e_0,e_1,\ldots,e_{16})\).
Every \(x\in V_{17}\) admits exactly one expansion
\begin{equation}
 x=\sum_{k=0}^{16}x_k e_k,\qquad x_k\in\mathbb R.
 \label{FR02_NEW_S002_C0001_E01}
\end{equation}
The vector \(0_V\) is the sum with all coefficients zero. The
distinguished name \(e_0\) is a nonzero basis vector; it becomes
the multiplicative unit only by the constitution. In particular
\(0_V\ne e_0\ne e_4\), and the three objects are pairwise distinct.
The address with representative zero is \(e_4\), not \(e_0\).
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:coordinate-independence]{equation~\ref*{der:algebra:s02:coordinate-independence}}.

\subsubsection{Anchor, arms and rim}
\label{FR02_NEW_S002_C0002}
Define the following coordinate subspaces:
\begin{equation}
\begin{aligned}
 C_{\rm anc}&=\operatorname{span}_{\mathbb R}\{e_0,e_{16}\},\\
 F_{\rm arm}&=\operatorname{span}_{\mathbb R}\{e_1,e_2,e_3\},\\
 R_{\rm addr}&=\operatorname{span}_{\mathbb R}
                      \{e_4,\ldots,e_{15}\},\\
 W_{15}&=F_{\rm arm}\oplus R_{\rm addr}.
\end{aligned}
\label{FR02_NEW_S002_C0002_E01}
\end{equation}
The basis subsets are disjoint and give a unique decomposition:
\begin{equation}
 x=x_0e_0+x_{16}e_{16}+f+r,\quad
 f\in F_{\rm arm},\ r\in R_{\rm addr},\qquad
 V_{17}=C_{\rm anc}\oplus F_{\rm arm}\oplus R_{\rm addr}.
 \label{FR02_NEW_S002_C0002_E02}
\end{equation}
The dimensions of the three summands are respectively two,
three and twelve. These are vector-space assertions. Closure under
multiplication is a different property and will be proved only
after the product is specified.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:direct-sum]{equation~\ref*{der:algebra:s02:direct-sum}}.

\subsubsection{Address indices}
The rim element at address \(r\in\mathbb Z_{12}\) is written
\(e_{4+\langle r\rangle_{12}}\), where \(\langle r\rangle_{12}\)
denotes the unique representative in \(\{0,\ldots,11\}\).
When the representative is already known, we write \(e_{4+r}\).
No additional uppercase basis alias is introduced. This convention
preserves the original labels in every equation. A cyclic index
is a coordinate of a basis element, not a scalar coefficient
and not an evolution parameter.

\subsubsection{Ordinary groups, diagonal groups and root fibres}
\label{FR02_NEW_S002_C0003}
For the fixed indexing define the four ordinary triples and four
diagonal triples:
\begin{equation}
\begin{aligned}
 T_m&=\{e_{4+3m},e_{5+3m},e_{6+3m}\},
                  &&m=0,1,2,3,\\
 D_t&=\{e_{4+t},e_{8+t},e_{12+t}\},
                  &&t=0,1,2,3.
\end{aligned}
\label{FR02_NEW_S002_C0003_E01}
\end{equation}
For the root index \(u=0,1,2\), define
\begin{equation}
 \mathrm{Fib}_u=\{e_{4+u+3m}:m=0,1,2,3\}.
 \label{FR02_NEW_S002_C0003_E02}
\end{equation}
The ordinary groups are the images of fixed-status copy classes.
The diagonal groups are the images of fixed address residues
modulo four. The root fibres are the images of fixed-root copy
classes; they are not contiguous quartets.

\begin{table}[htbp]
\centering\small
\begin{tabular}{cll}
\toprule
Index & Ordinary group & Diagonal group\\
\midrule
0 & \(e_4,e_5,e_6\) & \(e_4,e_8,e_{12}\)\\
1 & \(e_7,e_8,e_9\) & \(e_5,e_9,e_{13}\)\\
2 & \(e_{10},e_{11},e_{12}\) & \(e_6,e_{10},e_{14}\)\\
3 & \(e_{13},e_{14},e_{15}\) & \(e_7,e_{11},e_{15}\)\\
\bottomrule
\end{tabular}
\caption{The two distinct partitions of the same rim into four
triples. The displayed labels are fixed; no motion is used.}
\label{FR02_NEW_S002_T001}
\end{table}
Each family is exhaustive and pairwise disjoint.
Every root fibre meets every ordinary triple once.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:ordinary-root]{equation~\ref*{der:algebra:s02:ordinary-root}}, \hyperref[der:algebra:s02:diagonal-partition]{equation~\ref*{der:algebra:s02:diagonal-partition}}.

\subsubsection{Chinese remainder coordinates}
\label{FR02_NEW_S002_C0004}
For a rim address \(r\), the pair
\begin{equation}
 (u,t)=(r\bmod3,r\bmod4),\qquad
 r\equiv4u+9t\pmod{12}
 \label{FR02_NEW_S002_C0004_E01}
\end{equation}
determines it uniquely. Each root fibre meets each diagonal triple
in precisely one element. The two indices are not identified.

\phantomsection\label{card:algebra:crt}\noindent See the \hyperref[card:foundation:crt]{Chinese remainder card} for the first finite reconstruction. On the named basis addresses, the local links are \hyperref[der:algebra:s02:crt-residues]{the congruences}, \hyperref[der:algebra:s02:crt-uniqueness]{uniqueness}, and \hyperref[der:algebra:s02:root-diagonal]{the intersection formula}.

\subsubsection{Ordinary--diagonal incidence}
\label{FR02_NEW_S002_C0005}
For the four fixed ordinary and diagonal groups the incidence is
\begin{equation}
 |T_m\cap D_t|=
 \begin{cases}
 0,&t\equiv3m+3\pmod4,\\
 1,&\text{otherwise}.
 \end{cases}
 \label{FR02_NEW_S002_C0005_E01}
\end{equation}
There are twelve singleton intersections and four empty ones.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:incidence]{equation~\ref*{der:algebra:s02:incidence}}, \hyperref[der:algebra:s02:incidence-matrix]{equation~\ref*{der:algebra:s02:incidence-matrix}}.

The singleton intersections and the empty cells are displayed in Figure~\ref{FR02_NEW_S002_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c|cccc}
\toprule
 & \(D_0\)&\(D_1\)&\(D_2\)&\(D_3\)\\
\midrule
\(T_0\)&\(e_4\)&\(e_5\)&\(e_6\)&\(\varnothing\)\\
\(T_1\)&\(e_8\)&\(e_9\)&\(\varnothing\)&\(e_7\)\\
\(T_2\)&\(e_{12}\)&\(\varnothing\)&\(e_{10}\)&\(e_{11}\)\\
\(T_3\)&\(\varnothing\)&\(e_{13}\)&\(e_{14}\)&\(e_{15}\)\\
\bottomrule
\end{tabular}
\caption{Incidence diagram. Rows encode ordinary membership,
columns diagonal membership. Each nonempty cell is an actual
basis element. The diagonal of this array is not a definition
of the diagonal groups.}
\label{FR02_NEW_S002_F001}
\end{figure}
The ordinary and root-fibre coordinates together determine the
address; so do the root-fibre and diagonal coordinates.
An ordinary and diagonal pair determines an element exactly
when their intersection is nonempty. The three coordinates are
not freely independent: each comes from the same address.
The ordinary and diagonal families remain distinct.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:coordinate-constraint]{equation~\ref*{der:algebra:s02:coordinate-constraint}}.

\subsubsection{Reference-dependent quartets}
\label{FR02_NEW_S002_C0006}
For the reference address zero, a further partition used in the
cell-source history consists of the fibre with root index zero,
and the two sets of remaining addresses separated by parity.
This partition has three sets of four members.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:quartets]{equation~\ref*{der:algebra:s02:quartets}}.
 It is described
here in terms of address indices only; the separate numerical
reading of the rim, corrected to assign the integer
one to \(e_4\), is not identical to the address index. The
corrected numerical quartet assignment and its product values
are to be proved in Section~\ref{FR02_NEW_S008}. No election
of one root as geometrically preferred follows from this
reference-dependent partition.

\subsubsection{Membership, sums and spans}
\label{FR02_NEW_S002_C0007}
A subset of basis labels, the sum of its members, and its real
linear span are different objects. Each ordinary or diagonal triple
spans a three-dimensional coordinate space; each root fibre spans
a four-dimensional one. Distinct groups from a single partition
give independent coordinate summands. The aggregate-sum reading
does not determine all coefficients. The algebraic squares of these
sums will be computed from the constitution, not from incidence.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s02:span-dimension]{equation~\ref*{der:algebra:s02:span-dimension}}, \hyperref[der:algebra:s02:sum-reading]{equation~\ref*{der:algebra:s02:sum-reading}}.

\subsection{Primitive-to-algebra compatibility conditions}
\label{FR02_NEW_S003}

\subsubsection{Compatibility is a declared bridge}
We distinguish a relational record from an algebraic value.
The eight compatibility conditions are stated in the following
typed formulation, reconciled with the preceding relational foundation. Each
condition is a requirement on the selected realization, rather
than an inference that a finite set alone has a bilinear product.
The intended product \(\mu\) has type \(V_{17}\times V_{17}
\longrightarrow V_{17}\). In this section it is an unspecified
candidate subject to the stated compatibility conditions; its
complete constitution follows in Section~\ref{FR02_NEW_S004}.

\subsubsection{C1: preservation of the distinguished boundary closure}
\label{FR02_NEW_S003_C0001}
The preceding boundary-closure rule specifies the partial boundary record only on the input
\((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m})\), with
value \(\mathfrak b_{\mathrm d}\). Adopt the requirement that
\(\rho\) preserve this single graph entry multiplicatively:
\begin{equation}
 \mu(\rho(\mathfrak b_{\mathrm m}),\rho(\mathfrak b_{\mathrm m}))
 =\rho(\mathfrak b_{\mathrm d}).
 \label{FR02_NEW_S003_C0001_E01}
\end{equation}
Substitution of the realization gives \(e_{16}^2=e_0\).
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:boundary]{equation~\ref*{der:algebra:s03:boundary}}.

No other boundary product is supplied by the partial graph.
The compatibility condition is an extra requirement on the
candidate; under that requirement the equation is forced.
This is the precise sense in which the first algebraic dependency
preserves the inherited closure.

\subsubsection{C2: normalized realization of return polarity}
\label{FR02_NEW_S003_C0002}
The preceding relational foundation distinguishes the two return categories and encodes them
faithfully by the tags \(\mathsf p_{\mathrm{ret}}\) and
\(\mathsf n_{\mathrm{ret}}\) .
Those tags are not numerical signs. Select the target line
\(\mathbb R e_0\) and the normalization
\[
 \mathsf p_{\mathrm{ret}}\mapsto e_0,\qquad
 \mathsf n_{\mathrm{ret}}\mapsto -e_0.
\]
For this bridge, explicitly require the self-return category
on each of the fifteen non-boundary generators and require its
realization as the product of that generator with itself.
This domain and the normalization are part of C2; the
two-category encoder alone does not establish them. Since the
chosen self-return tag is the negative tag, the resulting values are
\begin{equation}
 e_j^2=-e_0,\qquad j=1,\ldots,15.
 \label{FR02_NEW_S003_C0002_E01}
\end{equation}
They are representation-derived under C2 and are collected
as A4 in the constitution. The positive normalization and the
distinct tags cannot be inferred from the cardinality.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:squares]{equation~\ref*{der:algebra:s03:squares}}.

\subsubsection{C3: oriented mediated-return factorization}
\label{FR02_NEW_S003_C0003}
The inherited mediated pair record is
\(\operatorname{MedRec}_{\mathrm{pre}}(x,y)
=(\mathfrak b_{\mathrm m},\operatorname{ori}_{\mathrm{pre}}(x,y))\)
on distinct ordered original labels. Its two orientation values
are \(\mathsf{fwd}\) and \(\mathsf{rev}\)
(the selected cyclic convention).
 Define a local realization of
these two records by
\begin{equation}
\begin{aligned}
 \Gamma_{\mathrm{med}}(\mathfrak b_{\mathrm m},\mathsf{fwd})&=e_{16},\\
 \Gamma_{\mathrm{med}}(\mathfrak b_{\mathrm m},\mathsf{rev})&=-e_{16}.
\end{aligned}
\label{FR02_NEW_S003_C0003_E01}
\end{equation}
Require the distinct-label product to factor through this record:
\[
 \mu(\rho(x),\rho(y))
 =\Gamma_{\mathrm{med}}(\operatorname{MedRec}_{\mathrm{pre}}(x,y)).
\]
The selected cyclic order of three labels has exactly three forward
ordered pairs and their three reversals. Therefore substitution
gives
\begin{equation}
\begin{aligned}
 e_1e_2=e_2e_3=e_3e_1&=e_{16},\\
 e_2e_1=e_3e_2=e_1e_3&=-e_{16}.
\end{aligned}
\label{FR02_NEW_S003_C0003_E02}
\end{equation}
The six products follow once the factorization and sign
normalization are chosen. The root of the pair is not determined
by this two-valued output; it remains a separate ancestry record.
No primitive closure evaluation on a pair of original labels
is asserted.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:orientation]{equation~\ref*{der:algebra:s03:orientation}}.

\subsubsection{C4: preservation of root ancestry}
\label{FR02_NEW_S003_C0004}
The copy with root index \(u\) and status \(m\) is realized as
\(e_{4+3m+u}\). Its inherited root is \(\mathsf r_u\). The address recovers both indices. Four distinct copies share each root.
C4 adds no binary cell and ancestry is not recovered from a central product alone.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:ancestry]{equation~\ref*{der:algebra:s03:ancestry}}.

\subsubsection{C5: mixed exclusion and algebraic zero}
\label{FR02_NEW_S003_C0005}
The preceding mixed-domain predicate excludes a direct original-label--copy record in both
orders. Select zero totalization for precisely these excluded
mixed pairs:
\begin{equation}
 e_ae_j=e_je_a=0_V,\quad
 a=1,2,3,\quad j=4,\ldots,15.
 \label{FR02_NEW_S003_C0005_E01}
\end{equation}
The assignment of a vector zero to a Boolean exclusion is a
bridge condition, not an equality of types. It fixes
\(2\cdot3\cdot12=72\) ordered cells. The exclusion of direct
records does not exclude paths with intermediate records;
nor does it justify assigning zero to a compound expression
without evaluating its specified factors and parentheses.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:mixed-count]{equation~\ref*{der:algebra:s03:mixed-count}}.

\subsubsection{C6: outer-window zero totalization}
\label{FR02_NEW_S003_C0006}
For this compatibility condition, take the outer exclusion of distances
five and six as the supplied relational predicate. No determination
of an algebraic threshold is used here. For two distinct
rim addresses \(r,s\), let
\(\delta=\langle s-r\rangle_{12}\) and
\(\Delta=\min(\delta,12-\delta)\).
Select zero totalization of the two outer excluded windows:
\begin{equation}
 \Delta\in\{5,6\}\quad\Longrightarrow\quad
 e_{4+r}e_{4+s}=0_V.
 \label{FR02_NEW_S003_C0006_E01}
\end{equation}
At every source there are two addresses at distance five and
one at distance six. There are consequently \(12(2+1)=36\)
such ordered cells. This bridge fixes only their algebraic
zero values. It neither assigns the nonzero admitted outputs
nor erases the excluded address records.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:outer-count]{equation~\ref*{der:algebra:s03:outer-count}}.

\subsubsection{C7: preservation of left-associated syntax}
\label{FR02_NEW_S003_C0007}
The preceding left parser selects a left-associated tree for a word of length
at least three without evaluating it. Require its algebraic
evaluation to be the explicitly left-nested product
\begin{equation}
 \operatorname{GC1}(x_1,\ldots,x_n)
 =(\cdots((x_1x_2)x_3)\cdots x_n).
 \label{FR02_NEW_S003_C0007_E01}
\end{equation}
For a word in relational labels, each entry first receives its
selected realization. The rule determines the parentheses,
not a new binary operation or an associativity identity.
The parentheses of every separately defined expression must
remain explicit; a comparison of two trees is not permission
to change the convention.

\subsubsection{C8: global unit selection}
\label{FR02_NEW_S003_C0008}
The direct-readability boundary tag is mapped to \(e_0\).
Select its image as a two-sided unit:
\begin{equation}
 e_0x=xe_0=x\qquad(x\in V_{17}).
 \label{FR02_NEW_S003_C0008_E01}
\end{equation}
This fixes thirty-three ordered basis cells. Under bilinearity
they imply the full-vector unit law. The unit remains a selection.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:unit-count]{equation~\ref*{der:algebra:s03:unit-count}}, \hyperref[der:algebra:s03:unit-extension]{equation~\ref*{der:algebra:s03:unit-extension}}.

\subsubsection{Counting the constraints from the eight bridges}
\label{FR02_NEW_S003_C0009}
\begin{center}\small
\begin{tabular}{clrl}
\toprule
Bridge & Subject & Cells & Constitution\\
\midrule
C1 & Distinguished square & 1 & A1\\
C2 & Non-boundary squares & 15 & A4\\
C3 & Distinct-arm products & 6 & A6\\
C4 & Root ancestry & 0 & Realization\\
C5 & Mixed zeros & 72 & A7\\
C6 & Outer-window zeros & 36 & A8\\
C7 & Word syntax & 0 & A10\\
C8 & Unit row and column & 33 & A3\\
\midrule
 & Total & 163 & \\
\bottomrule
\end{tabular}
\end{center}
The counted blocks have disjoint basis-pair types. Their
cardinality is \(1+15+6+72+36+33=163\). In particular, they
leave the thirty anchor--nonanchor interactions and the
ninety-six admitted distinct rim pairs unspecified:
\begin{equation}
 289-163=30+96=126.
 \label{FR02_NEW_S003_C0009_E01}
\end{equation}
Real bilinearity, the frozen symmetric anchor action, and the
signed admitted rim law remain explicit constitutional
selections A2, A5 and A9. The bridge contract does not claim
independence of each condition against all inherited premises;
for example C1 already implies the first anchor equation
for the specified realization. A full existence and uniqueness
proof and comparison witnesses follow only after the consolidated
register. The accounting makes every unfilled logical choice
visible rather than concealing it in the relational terminology.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:fixed]{equation~\ref*{der:algebra:s03:fixed}}, \hyperref[der:algebra:s03:free]{equation~\ref*{der:algebra:s03:free}}.

\begin{proposition}[Affine freedom of the compatible bilinear laws]
\label{FR02_NEW_S003_C0010}
For the fixed selected real ordered basis, the bilinear products
satisfying exactly the eight compatibility conditions form a nonempty
affine space of dimension
\begin{equation}
126\cdot17=2142.
\label{FR02_NEW_S003_C0010_E01}
\end{equation}
This counts coefficients prior to the remaining constitutional clauses,
not degrees of freedom of the frozen law or isomorphism classes.
\end{proposition}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:extension]{equation~\ref*{der:algebra:s03:extension}}, \hyperref[der:algebra:s03:dimension]{equation~\ref*{der:algebra:s03:dimension}}.

\subsection{Consolidated algebraic constitution}
\label{FR02_NEW_S004}

\subsubsection{A single register of the defining clauses}
\label{FR02_NEW_S004_C0001}
The first algebraic dependency is
\[
 e_{16}^{\,2}=e_0.
\]
The preceding sections fix the real vector space, the ordered basis and
the selected realization of the finite records. They do not yet
specify a total multiplication. Define \(A17=(V_{17},\mu)\), with
\begin{equation}
 \mu:V_{17}\times V_{17}\longrightarrow V_{17},
 \qquad \mu(x,y)=xy .
 \label{FR02_NEW_S004_C0001_E01}
\end{equation}
The following register is the complete specification of the frozen
product. Clauses A1--A9 prescribe a bilinear law; A10 prescribes
the syntax of its evaluation. These clauses are not assertions
that all ten are logically independent of every compatibility
requirement in the preceding section. Existence and uniqueness
are established in Section~\ref{FR02_NEW_S005}.

\subsubsection{A1: first anchor dependency}
\label{FR02_NEW_S004_A01}
\begin{equation}
 \boxed{e_{16}^{\,2}=e_0.}
 \label{FR02_NEW_S004_A01_E01}
\end{equation}
This preserves the distinguished closure when the selected C1
realization is imposed. The equation does not identify the two
independent basis elements. The value of an operator acting twice
is not specified by this single binary cell.

\subsubsection{A2: real bilinearity}
\label{FR02_NEW_S004_A02}
For every \(x,y,z\in V_{17}\) and \(\alpha,\beta\in\mathbb R\),
\begin{align}
 (\alpha x+\beta y)z&=\alpha(xz)+\beta(yz),
 \label{FR02_NEW_S004_A02_E01}\\
 z(\alpha x+\beta y)&=\alpha(zx)+\beta(zy).
 \label{FR02_NEW_S004_A02_E02}
\end{align}
The additive zero annihilates both arguments by separate additivity;
it is not a relational exclusion.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:zero]{equation~\ref*{der:algebra:s04:zero}}.

\subsubsection{A3: two-sided unit}
\label{FR02_NEW_S004_A03}
\begin{equation}
 e_0x=xe_0=x\qquad(x\in V_{17}).
 \label{FR02_NEW_S004_A03_E01}
\end{equation}
In particular \(e_0^2=e_0\).
The two-sided unit is unique. This is the selected unit of the
compatibility conditions.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:unit]{equation~\ref*{der:algebra:s04:unit}}.

\subsubsection{A4: the fifteen negative basis squares}
\label{FR02_NEW_S004_A04}
\begin{equation}
 e_j^2=-e_0,\qquad j=1,\ldots,15 .
 \label{FR02_NEW_S004_A04_E01}
\end{equation}
Thus every non-boundary basis square is also
\(-e_{16}^2\). The constitution does not identify
the real coefficient \(-1\) with the vector \(-e_0\).
The signs are interpreted as real scalar multiples of
the indicated basis vector. The square table of the
basis has two positive and fifteen negative entries,
but this list alone is not a quadratic form on the
whole algebra.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:squares]{equation~\ref*{der:algebra:s04:squares}}.

\subsubsection{A5: frozen symmetric anchor action}
\label{FR02_NEW_S004_A05}
For every \(w\in W_{15}=F_{\rm arm}\oplus R_{\rm addr}\),
\begin{equation}
 e_{16}w=we_{16}=w.
 \label{FR02_NEW_S004_A05_E01}
\end{equation}
The rule fixes thirty ordered basis cells. It specifies
the static action of the anchor in the frozen product.
It is not implied by A1, and it is not an address
translation.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:anchor-count]{equation~\ref*{der:algebra:s04:anchor-count}}, \hyperref[der:algebra:s03:dimension]{equation~\ref*{der:algebra:s03:dimension}}.
On the non-boundary subspace it agrees
with the action of the unit; on the boundary plane
\(e_{16}e_0=e_{16}\) and \(e_{16}e_{16}=e_0\).
The alternative anchor laws are comparison products,
not further simultaneous clauses of A5. Their common
square and their different actions are reserved for
Section~\ref{FR02_NEW_S014}.

\subsubsection{A6: the directed arm law}
\label{FR02_NEW_S004_A06}
With the positive ordered cycle \(1\to2\to3\to1\),
\begin{align}
 e_1e_2=e_2e_3=e_3e_1&=e_{16},
 \label{FR02_NEW_S004_A06_E01}\\
 e_2e_1=e_3e_2=e_1e_3&=-e_{16}.
 \label{FR02_NEW_S004_A06_E02}
\end{align}
The distinct-arm products encode the oriented mediated
record of C3. They do not return the third arm.
In particular the arm span by itself is not a
subalgebra of the frozen product.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:nonclosure]{equation~\ref*{der:algebra:s04:nonclosure}}.

\begin{table}[htbp]
\centering
\begin{tabular}{c|ccc}
\toprule
Left factor $\backslash$ right factor & \(e_1\)&\(e_2\)&\(e_3\)\\
\midrule
\(e_1\)&\(-e_0\)&\(e_{16}\)&\(-e_{16}\)\\
\(e_2\)&\(-e_{16}\)&\(-e_0\)&\(e_{16}\)\\
\(e_3\)&\(e_{16}\)&\(-e_{16}\)&\(-e_0\)\\
\bottomrule
\end{tabular}
\caption{Ordered arm products. A4 prescribes the equal-factor
cells and A6 the six distinct-factor cells.}
\label{FR02_NEW_S004_T001}
\end{table}

\subsubsection{A7: the mixed zero wall}
\label{FR02_NEW_S004_A07}
\begin{equation}
 e_ae_j=e_je_a=0_V,
 \qquad 1\leq a\leq3,\quad4\leq j\leq15 .
 \label{FR02_NEW_S004_A07_E01}
\end{equation}
Equivalently, by A2, \(fr=rf=0_V\) for
\(f\in F_{\rm arm}\), \(r\in R_{\rm addr}\).
This is the zero totalization of the seventy-two
ordered direct exclusions in C5. It does not state
that every longer expression involving both carriers
vanishes. Its compound consequences will be established
with the parentheses unchanged.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:mixed]{equation~\ref*{der:algebra:s04:mixed}}, \hyperref[der:algebra:s04:trees]{equation~\ref*{der:algebra:s04:trees}}.

\subsubsection{A8: retained outer windows}
\label{FR02_NEW_S004_A08}
Let \(r,s\) be the representatives in \(\{0,\ldots,11\}\)
of the two addresses, so the factors are \(e_{4+r}\)
and \(e_{4+s}\). The directed displacement and its
unoriented distance are
\begin{align}
 \delta(r,s)&=\langle s-r\rangle_{12},
 \label{FR02_NEW_S004_A08_E01}\\
 \Delta(r,s)&=\min\{\delta(r,s),12-\delta(r,s)\}.
 \label{FR02_NEW_S004_A08_E02}
\end{align}
The outer-window clause is
\begin{equation}
 \Delta(r,s)\in\{5,6\}\ \Longrightarrow\
 e_{4+r}e_{4+s}=0_V .
 \label{FR02_NEW_S004_A08_E03}
\end{equation}
The admissible distinct-factor windows have distances
one through four. Distance zero has the negative
square prescribed by A4 and must not be counted as
a distinct-factor window. The two excluded windows
remain relational records, including their direction
when distinguishable. A8 sets their raw outputs to
zero and does not prohibit separately defined compound
readings using admissible legs.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:outer-count]{equation~\ref*{der:algebra:s03:outer-count}}.

\subsubsection{A9: the four signed return channels}
\label{FR02_NEW_S004_A09}
On \(1\leq\Delta(r,s)\leq4\), define the channel
and parity by
\begin{align}
 c_{\rm ch}(r,s)&=\langle r+s\rangle_4,
 \label{FR02_NEW_S004_A09_E01}\\
 \varepsilon_{\rm par}(r,s)&=\Delta(r,s)\bmod 2,
 \label{FR02_NEW_S004_A09_E02}\\
 \varepsilon_{\rm dir}(r,s)&=
 \begin{cases}
 +1,&\delta(r,s)\in\{1,2,3,4\},\\
 -1,&\delta(r,s)\in\{8,9,10,11\}.
 \end{cases}
 \label{FR02_NEW_S004_A09_E03}
\end{align}
The selector \(c_{\rm anc}:\mathbb Z_4\to\{e_0,e_{16}\}\)
is
\begin{equation}
 c_{\rm anc}(0)=c_{\rm anc}(1)=e_0,\qquad
 c_{\rm anc}(2)=c_{\rm anc}(3)=e_{16}.
 \label{FR02_NEW_S004_A09_E04}
\end{equation}
The complete signed rule on the admitted domain is
\begin{equation}
 \boxed{e_{4+r}e_{4+s}=
  \varepsilon_{\rm dir}(r,s)^{\varepsilon_{\rm par}(r,s)}
  c_{\rm anc}\bigl(c_{\rm ch}(r,s)\bigr).}
 \label{FR02_NEW_S004_A09_E05}
\end{equation}
The channel name is a local integer-valued address function,
not either of the signed real-linear readings introduced
later. The two parity types are not two extra channels:
the channel parity equals the distance parity. On the admitted
domain reversal preserves the channel and distance and reverses
the directed sign. The even products commute and the odd products
anticommute; neither is a global property.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s04:parity]{equation~\ref*{der:algebra:s04:parity}}, \hyperref[der:algebra:s04:reverse]{equation~\ref*{der:algebra:s04:reverse}}, \hyperref[der:algebra:s04:reversal]{equation~\ref*{der:algebra:s04:reversal}}.

\begin{table}[htbp]
\centering
\begin{tabular}{cclcc}
\toprule
Channel & Parity & Selected output & Forward & Reverse\\
\midrule
0 & even & \(e_0\) & \(+e_0\)& \(+e_0\)\\
1 & odd & \(e_0\) & \(+e_0\)& \(-e_0\)\\
2 & even & \(e_{16}\) & \(+e_{16}\)& \(+e_{16}\)\\
3 & odd & \(e_{16}\) & \(+e_{16}\)& \(-e_{16}\)\\
\bottomrule
\end{tabular}
\caption{All four admitted channels, retaining their common
return carrier and their different reversal laws.}
\label{FR02_NEW_S004_T002}
\end{table}

\begin{table}[htbp]
\centering\small
\begin{tabular}{ccll}
\toprule
Distance & Directed residues & Sign law & Product type\\
\midrule
0 & 0 & negative square & \(-e_0\)\\
1 & 1,11 & reversal flips sign & A9\\
2 & 2,10 & reversal preserves sign & A9\\
3 & 3,9 & reversal flips sign & A9\\
4 & 4,8 & reversal preserves sign & A9\\
5 & 5,7 & raw zero in either order & \(0_V\)\\
6 & 6 & raw zero & \(0_V\)\\
\bottomrule
\end{tabular}
\caption{The seven distance classes. The direction label of
an excluded pair is retained even when its raw value is zero.}
\label{FR02_NEW_S004_T003}
\end{table}

\subsubsection{A10: mandatory left-nested evaluation}
\label{FR02_NEW_S004_A10}
For a word of length \(m\geq3\), the convention is
\begin{equation}
 \operatorname{GC1}(x_1,\ldots,x_m)
 =(\cdots((x_1x_2)x_3)\cdots x_m).
 \label{FR02_NEW_S004_A10_E01}
\end{equation}
For length one the evaluation is the given vector, and for
length two it is its ordered binary product. The equation
for a longer word specifies its binary tree. A separately
defined expression with displayed parentheses is evaluated
as written; no equality between the two trees is assumed.
The notation \(L_x(y)=xy\) denotes left multiplication by a
fixed element \(x\). Compositions of such maps are not
unparenthesized raw words; their detailed study is reserved
for Section~\ref{FR02_NEW_S010}. In particular GC1 is not
the statement \(x(yz)=(xy)z\).

\subsubsection{Logical status of the complete register}
\label{FR02_NEW_S004_C0002}
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}l l X@{}}
\toprule
Clause & Status & Relation to the selected precursor\\
\midrule
A1 & Binary clause & Required by C1 under the realization\\
A2 & Scalar extension & Declared real bilinearity\\
A3 & Binary clause & Global unit choice C8\\
A4 & Binary clause & Signed self-return choice C2\\
A5 & Binary clause & Frozen anchor action; not fixed by C1--C8\\
A6 & Binary clause & Oriented mediated choice C3\\
A7 & Binary clause & Mixed zero totalization C5\\
A8 & Binary clause & Outer-window zero totalization C6\\
A9 & Binary clause & Admitted signed selector; not fixed by C1--C8\\
A10 & Syntax & Selected left evaluation C7\\
\bottomrule
\end{tabularx}
\end{center}
The ancestry condition C4 is satisfied by the basis realization
and is not an extra binary constraint. A2 is a condition on
the whole real carrier rather than another family of basis
cells. A10 is an evaluation convention. The remaining eight
clauses prescribe disjoint basis cells, as proved in the next
section.

No global conjugation, norm composition, associativity,
flexibility, Jacobi identity, Malcev identity, spectral scale,
or dynamical law is appended as an axiom. Any such property
must be proved, rejected, or restricted to a named carrier.
This is the consolidated constitution for the fixed multiplication table
product only. All historical alternative tables remain
explicit comparison objects; no alteration of the fixed multiplication table is made.

\subsection{Existence, uniqueness and the complete multiplication table}
\label{FR02_NEW_S005}

\subsubsection{Disjoint partition of ordered basis cells}
\label{FR02_NEW_S005_C0001}
The starting relation \(e_{16}^2=e_0\) fixes one
distinguished cell. The remaining binary clauses of
Section~\ref{FR02_NEW_S004} prescribe values on the
following disjoint blocks.

\begin{table}[htbp]
\centering
\begin{tabularx}{\textwidth}{@{}l X r@{}}
\toprule
Clause & Ordered pairs & Count\\
\midrule
A1 & Anchor square & 1\\
A3 & Unit row or unit column & 33\\
A4 & Equal non-boundary factors & 15\\
A5 & Anchor with a non-boundary factor, both orders & 30\\
A6 & Distinct arm factors & 6\\
A7 & Mixed arm--rim factors, both orders & 72\\
A8 & Distinct rim factors at distance five or six & 36\\
A9 & Distinct rim factors at distance one through four & 96\\
\midrule
 & Total & 289\\
\bottomrule
\end{tabularx}
\caption{Constitutional decomposition of the ordered basis
pairs. A2 governs extension and A10 governs parsing, so
neither is counted as a separate block.}
\label{FR02_NEW_S005_T001}
\end{table}

The blocks are disjoint and exhaustive:
\begin{equation}
 1+33+15+30+6+72+36+96=289=17^2.
 \label{FR02_NEW_S005_C0001_E01}
\end{equation}
The formerly free blocks are now fixed by the static anchor and
signed rim clauses.

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s03:fixed]{equation~\ref*{der:algebra:s03:fixed}}, \hyperref[der:algebra:s03:free]{equation~\ref*{der:algebra:s03:free}}, \hyperref[der:algebra:s04:anchor-count]{equation~\ref*{der:algebra:s04:anchor-count}}, \hyperref[der:algebra:s05:channel-census]{equation~\ref*{der:algebra:s05:channel-census}}.

\subsubsection{Existence and uniqueness over the real field}
\begin{theorem}[Fixed-basis completeness]
\label{FR02_NEW_S005_C0002}
There exists exactly one real-bilinear multiplication on
the specified ordered basis satisfying A1--A9. A10 gives
a fixed evaluation for its unparenthesized words.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0002:p01:proof]{proof}; \hyperref[FR02_NEW_S005_C0002_E01]{equation~\ref*{FR02_NEW_S005_C0002_E01}}.

The conclusion is uniqueness for the fixed basis and all the
declared clauses, not uniqueness among every realization of
the finite precursor, nor a classification up to arbitrary
linear changes of basis.

\subsubsection{Complete table in two readable panels}
\label{FR02_NEW_S005_C0003}
The tables below reproduce the pinned raw product. Explicit
signs are attached to nonzero entries. Each entry is a
vector, and \(0_V\) denotes the additive zero. No numerical
weights enter this table. The frozen machine-readable table is reproduced in the companion verification material. The finite replay checks its 289 ordered cells against the constitutional rule.

\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|ccccccccc}
\toprule
\(\mu\)&\(e_{0}\)&\(e_{1}\)&\(e_{2}\)&\(e_{3}\)&\(e_{4}\)&\(e_{5}\)&\(e_{6}\)&\(e_{7}\)&\(e_{8}\)\\
\midrule
\(e_{0}\)&\(+e_{0}\)&\(+e_{1}\)&\(+e_{2}\)&\(+e_{3}\)&\(+e_{4}\)&\(+e_{5}\)&\(+e_{6}\)&\(+e_{7}\)&\(+e_{8}\)\\
\(e_{1}\)&\(+e_{1}\)&\(-e_{0}\)&\(+e_{16}\)&\(-e_{16}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)\\
\(e_{2}\)&\(+e_{2}\)&\(-e_{16}\)&\(-e_{0}\)&\(+e_{16}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)\\
\(e_{3}\)&\(+e_{3}\)&\(+e_{16}\)&\(-e_{16}\)&\(-e_{0}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)\\
\(e_{4}\)&\(+e_{4}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(-e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(+e_{16}\)&\(+e_{0}\)\\
\(e_{5}\)&\(+e_{5}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(-e_{0}\)&\(-e_{0}\)&\(+e_{16}\)&\(+e_{0}\)&\(+e_{0}\)\\
\(e_{6}\)&\(+e_{6}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(-e_{16}\)&\(-e_{0}\)&\(+e_{0}\)&\(+e_{16}\)\\
\(e_{7}\)&\(+e_{7}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(-e_{16}\)&\(+e_{0}\)&\(-e_{0}\)&\(-e_{0}\)&\(+e_{16}\)\\
\(e_{8}\)&\(+e_{8}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)&\(-e_{0}\)&\(+e_{16}\)&\(-e_{16}\)&\(-e_{0}\)\\
\(e_{9}\)&\(+e_{9}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(-e_{16}\)&\(+e_{0}\)&\(-e_{0}\)\\
\(e_{10}\)&\(+e_{10}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)&\(-e_{0}\)&\(+e_{16}\)\\
\(e_{11}\)&\(+e_{11}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(-e_{16}\)\\
\(e_{12}\)&\(+e_{12}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)\\
\(e_{13}\)&\(+e_{13}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)&\(+e_{16}\)&\(0_V\)&\(0_V\)&\(0_V\)\\
\(e_{14}\)&\(+e_{14}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(+e_{16}\)&\(+e_{0}\)&\(0_V\)&\(0_V\)\\
\(e_{15}\)&\(+e_{15}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(+e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(0_V\)\\
\(e_{16}\)&\(+e_{16}\)&\(+e_{1}\)&\(+e_{2}\)&\(+e_{3}\)&\(+e_{4}\)&\(+e_{5}\)&\(+e_{6}\)&\(+e_{7}\)&\(+e_{8}\)\\
\bottomrule
\end{tabular}
\caption{Fixed multiplication table, columns 0--8. Rows are left factors; columns are the second factors. The two panels together contain every ordered basis cell.}
\label{FR02_NEW_S005_T002}
\end{table}
\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|cccccccc}
\toprule
\(\mu\)&\(e_{9}\)&\(e_{10}\)&\(e_{11}\)&\(e_{12}\)&\(e_{13}\)&\(e_{14}\)&\(e_{15}\)&\(e_{16}\)\\
\midrule
\(e_{0}\)&\(+e_{9}\)&\(+e_{10}\)&\(+e_{11}\)&\(+e_{12}\)&\(+e_{13}\)&\(+e_{14}\)&\(+e_{15}\)&\(+e_{16}\)\\
\(e_{1}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{1}\)\\
\(e_{2}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{2}\)\\
\(e_{3}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{3}\)\\
\(e_{4}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)&\(-e_{0}\)&\(+e_{16}\)&\(-e_{16}\)&\(+e_{4}\)\\
\(e_{5}\)&\(+e_{16}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(-e_{16}\)&\(+e_{0}\)&\(+e_{5}\)\\
\(e_{6}\)&\(+e_{16}\)&\(+e_{0}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{0}\)&\(-e_{0}\)&\(+e_{6}\)\\
\(e_{7}\)&\(+e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(+e_{7}\)\\
\(e_{8}\)&\(+e_{0}\)&\(+e_{16}\)&\(+e_{16}\)&\(+e_{0}\)&\(0_V\)&\(0_V\)&\(0_V\)&\(+e_{8}\)\\
\(e_{9}\)&\(-e_{0}\)&\(+e_{16}\)&\(+e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(0_V\)&\(0_V\)&\(+e_{9}\)\\
\(e_{10}\)&\(-e_{16}\)&\(-e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(+e_{16}\)&\(+e_{0}\)&\(0_V\)&\(+e_{10}\)\\
\(e_{11}\)&\(+e_{0}\)&\(-e_{0}\)&\(-e_{0}\)&\(+e_{16}\)&\(+e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(+e_{11}\)\\
\(e_{12}\)&\(-e_{0}\)&\(+e_{16}\)&\(-e_{16}\)&\(-e_{0}\)&\(+e_{0}\)&\(+e_{16}\)&\(+e_{16}\)&\(+e_{12}\)\\
\(e_{13}\)&\(+e_{16}\)&\(-e_{16}\)&\(+e_{0}\)&\(-e_{0}\)&\(-e_{0}\)&\(+e_{16}\)&\(+e_{0}\)&\(+e_{13}\)\\
\(e_{14}\)&\(0_V\)&\(+e_{0}\)&\(-e_{0}\)&\(+e_{16}\)&\(-e_{16}\)&\(-e_{0}\)&\(+e_{0}\)&\(+e_{14}\)\\
\(e_{15}\)&\(0_V\)&\(0_V\)&\(+e_{16}\)&\(-e_{16}\)&\(+e_{0}\)&\(-e_{0}\)&\(-e_{0}\)&\(+e_{15}\)\\
\(e_{16}\)&\(+e_{9}\)&\(+e_{10}\)&\(+e_{11}\)&\(+e_{12}\)&\(+e_{13}\)&\(+e_{14}\)&\(+e_{15}\)&\(+e_{0}\)\\
\bottomrule
\end{tabular}
\caption{Fixed multiplication table, columns 9--16. Rows are left factors; columns are the second factors. The two panels together contain every ordered basis cell.}
\label{FR02_NEW_S005_T003}
\end{table}

\subsubsection{Exact support and channel census}
\begin{proposition}[Signed rim census]
\label{FR02_NEW_S005_C0004}
The entire table contains 181 nonzero and 108 zero ordered
cells. The rim block has twelve negative squares, 96 admitted
distinct-factor products, and 36 zero products. Among the
96 admitted products the multiplicities are
\begin{equation}
 \begin{array}{c|rrrr}
 \text{value}&+e_0&-e_0&+e_{16}&-e_{16}\\ \hline
 \text{count}&36&12&36&12
 \end{array}.
 \label{FR02_NEW_S005_C0004_E01}
\end{equation}
Each of the four channels has exactly 24 admitted ordered pairs.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0004:p02:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:zero-census]{equation~\ref*{der:algebra:s05:zero-census}}, \hyperref[der:algebra:s05:distance-census]{equation~\ref*{der:algebra:s05:distance-census}}, \hyperref[der:algebra:s05:channel-shift]{equation~\ref*{der:algebra:s05:channel-shift}}, \hyperref[der:algebra:s05:channel-census]{equation~\ref*{der:algebra:s05:channel-census}}, \hyperref[der:algebra:s05:output-census]{equation~\ref*{der:algebra:s05:output-census}}.

\begin{center}
\begin{tabular}{c|rrrrrrr}
\toprule
Distance &0&1&2&3&4&5&6\\
\midrule
Ordered pairs &12&24&24&24&24&24&12\\
\bottomrule
\end{tabular}
\end{center}
All counts are ordered basis-pair counts. They must not
be mixed with unordered pairs or with a census restricted
to a smaller carrier. In particular zero basis products do
not enumerate all zero divisors of the real algebra.

\subsubsection{Independence of the binary clause blocks}
\begin{theorem}[Scoped block independence]
\label{FR02_NEW_S005_C0005}
On the fixed real vector space, in the class of bilinear
comparison laws with no other premises than the retained
binary clauses, each of A1 and A3--A9 can be falsified
without falsifying any of the other seven.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0005:p03:proof]{proof}.

These laws are countermodels for the specified logical
question, not alternative approved tables. In particular
the A1 comparison is not required to satisfy the independent
compatibility premise C1, which already contains the square
condition. Nor is independence of every equality within a
block asserted. The theorem concerns binary rules, not
selection of their physical interpretations.

\begin{proposition}[Bilinearity and evaluation are separate choices]
\label{FR02_NEW_S005_C0006}
The basis values and retained whole-carrier unit, anchor
and mixed-wall rules do not determine a general binary map
without bilinearity. The complete binary table does not
by itself determine the left parser.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0006:p04:proof]{proof}; \hyperref[der:algebra:s05:c0006:p04:step-01]{equation~\ref*{der:algebra:s05:c0006:p04:step-01}}, \hyperref[der:algebra:s05:c0006:p04:step-02]{equation~\ref*{der:algebra:s05:c0006:p04:step-02}}, \hyperref[der:algebra:s05:c0006:p04:step-03]{equation~\ref*{der:algebra:s05:c0006:p04:step-03}}.

\subsubsection{Conditional selection of the admission radius}
\begin{theorem}[Effective radius four within a threshold class]
\label{FR02_NEW_S005_C0007}
Assume a threshold support on distinct rim pairs, complete
within-diagonal support, exact signed unit support between
consecutive diagonal groups, and zero row sums in those
signed blocks. With admission defined by \(\Delta\le R\), the
admitted distances are exactly \(1,2,3,4\). The integer radius is
\(4\); if \(R\) is real, the same conditions hold exactly for
\(4\le R<5\).
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0007:p05:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s05:threshold-distances]{equation~\ref*{der:algebra:r4:s05:threshold-distances}}, \hyperref[der:algebra:r4:s05:threshold-obstruction]{equation~\ref*{der:algebra:r4:s05:threshold-obstruction}}, \hyperref[der:algebra:r4:s05:threshold-interval]{equation~\ref*{der:algebra:r4:s05:threshold-interval}}.

The conditional threshold result agrees with the
preceding relational condition and its selected realization.
It is not a deduction from the anchor square alone.
Without exact support, a zero may remain on an admitted
position; without unit magnitude, \((1,1,-2)\) balances
three nonzero entries; without diagonal completeness,
radius three can satisfy the adjacent-row requirement.
These are genuine changes of premise, not defects of
the frozen table.

\subsubsection{The corrected contrast census}
\begin{theorem}[Exact signed-matrix classification]
\label{FR02_NEW_S005_C0008}
On a three-coordinate comparison carrier, write
\(\mathbf u=(1,1,1)^{\mathsf T}\) and define
\begin{equation}
 \mathsf D=
 \begin{pmatrix}
 1&0&-1\\-1&1&0\\0&-1&1
 \end{pmatrix},
 \qquad
 \mathsf G=3I_3-\mathbf u\mathbf u^{\mathsf T}.
 \label{FR02_NEW_S005_C0008_E01}
\end{equation}
Among the \(3^9=19683\) matrices \(H\) with entries
in \(\{-1,0,1\}\), the conditions
\begin{equation}
 H\mathbf u=0,\qquad H^{\mathsf T}H=\mathsf G
 \label{FR02_NEW_S005_C0008_E02}
\end{equation}
select 48 matrices. Fixing the zero positions of
\(H\) to those of \(\mathsf D\) selects eight;
requiring column balance in addition selects precisely
\(\mathsf D,-\mathsf D\).
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0008:p06:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s05:contrast-trace]{equation~\ref*{der:algebra:r4:s05:contrast-trace}}, \hyperref[der:algebra:r4:s05:contrast-count]{equation~\ref*{der:algebra:r4:s05:contrast-count}}, \hyperref[der:algebra:r4:s05:contrast-balance]{equation~\ref*{der:algebra:r4:s05:contrast-balance}}.

Row balance and the Gram condition alone do not select two
matrices. The column condition and fixed entry in the theorem
are essential. The matrices are finite comparison data,
not dynamical maps.

\subsubsection{Conditional selection of the four anchor outputs}
\begin{proposition}[Minimal selector conditions]
\label{FR02_NEW_S005_C0009}
Let \(h:\mathbb Z_4\to\{e_0,e_{16}\}\) and let
\(\tau_{\rm ret}\) exchange the two target elements.
The three condition groups
\begin{equation}
 h(0)=e_0,\qquad h(c+2)=\tau_{\rm ret}(h(c)),\qquad
 h(0)=h(1)
 \label{FR02_NEW_S005_C0009_E01}
\end{equation}
uniquely determine \(h=(e_0,e_0,e_{16},e_{16})\).
Each group is necessary for this uniqueness result.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0009:p07:proof]{proof}.

In the comparison class of parity- and direction-dependent
signs, suppose both forward signs are normalized to \(+1\).
Commutation on even distances requires the even reverse
sign to be \(+1\), and anticommutation on odd distances
requires the odd reverse sign to be \(-1\).
This proves the unique sign tuple \((1,1,1,-1)\)
in the order even forward, even reverse, odd forward,
odd reverse. Without the forward normalizations the
two forward sign choices remain independent.
These conditional results explain the frozen selector
and sign rule; they do not assert that the precursor or
the anchor square alone elects them.

\subsubsection{Linearization, rank and nullity}
\begin{theorem}[Surjectivity of the linearized product]
\label{FR02_NEW_S005_C0010}
Let
\[
 \widehat\mu:V_{17}\otimes_{\mathbb R}V_{17}\to V_{17},
 \qquad \widehat\mu(x\otimes y)=xy .
\]
Then
\begin{equation}
 \operatorname{rank}\widehat\mu=17,\qquad
 \dim\ker\widehat\mu=272.
 \label{FR02_NEW_S005_C0010_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s05:c0010:p08:proof]{proof}.
\begin{equationcard}
\phantomsection\label{card:algebra:rank-nullity}
\noindent\textbf{Classical equation --- Rank--nullity theorem (standard linear-algebra designation).}
On the declared tensor carrier the unit splits the linearized
product, which has rank 17 and nullity 272. This is an
application of the classical theorem to a map determined by the
raw bilinear law. The appendix also gives a basis of its kernel.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s05:unit-section]{Eq.~\ref*{der:algebra:r4:s05:unit-section}}; \hyperref[der:algebra:r4:s05:rank-nullity]{Eq.~\ref*{der:algebra:r4:s05:rank-nullity}}; \hyperref[der:algebra:r4:s05:kernel-basis]{Eq.~\ref*{der:algebra:r4:s05:kernel-basis}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s05:unit-section]{equation~\ref*{der:algebra:r4:s05:unit-section}}, \hyperref[der:algebra:r4:s05:rank-nullity]{equation~\ref*{der:algebra:r4:s05:rank-nullity}}, \hyperref[der:algebra:r4:s05:kernel-basis]{equation~\ref*{der:algebra:r4:s05:kernel-basis}}, \hyperref[der:algebra:r4:s05:kernel-decomposition]{equation~\ref*{der:algebra:r4:s05:kernel-decomposition}}.

The 108 zero basis cells furnish 108 distinct tensor
basis vectors in this kernel. They are not the full
kernel: differences of distinct tensors with equal
nonzero images also vanish. A tensor kernel is not
the same object as the set of ordered vector pairs
with zero product. This distinction will be retained
in the study of zero divisors and information loss.

\subsubsection{Basis values and bilinear extension}
\label{FR02_NEW_S005_C0011}
The table admits two exact evaluations:
reconstruction of the constitutional rule and direct
coefficient evaluation from the pinned text table.
The full table comparison is an exact finite test of
statement fidelity, not an empirical selection of the
axioms. The comparison uses all seventeen
left multiplication matrices against the constitutional
normal form; each contains seventeen ordered input
columns. This establishes equality of the specified
basis values. The universal existence and uniqueness
statement is justified by the preceding bilinear proof.
The next section examines Jacobi and Malcev as consequences
rather than as added constraints.

\subsection{Foundational verification: Jacobi and Malcev}
\label{FR02_NEW_S006}

\subsubsection{Verification order and the object being tested}
\label{FR02_NEW_S006_C0001}
The distinguished relation \(e_{16}^2=e_0\), the
consolidated constitution, and the complete raw table
are now fixed. The next question is whether their
antisymmetrized product satisfies the Jacobi and Malcev
identities. These are identities of a derived bracket,
not assumed identities of the original multiplication.
The algebraic square, the multiplication of two elements,
and the composition of linear maps remain different
operations.

\subsubsection{Definition of the commutator}
\begin{definition}[Raw commutator]
\label{FR02_NEW_S006_C0002}
For \(x,y\in V_{17}\) set
\begin{equation}
 [x,y]_\mu=xy-yx .
 \label{FR02_NEW_S006_C0002_E01}
\end{equation}
\end{definition}
Bilinearity follows by subtracting two bilinear maps.
Moreover \([x,x]_\mu=0_V\) and
\([y,x]_\mu=-[x,y]_\mu\).
These facts do not depend on reassociation.
They establish that the bracket induces a linear map
from the exterior square \(\bigwedge^2 V_{17}\).

\subsubsection{The derived carrier and its bracket centrality}
\begin{theorem}[Exact bracket image]
\label{FR02_NEW_S006_C0003}
For the frozen law,
\begin{equation}
 [V_{17},V_{17}]_\mu=C_{\rm anc},
 \qquad
 [C_{\rm anc},V_{17}]_\mu=\{0_V\}.
 \label{FR02_NEW_S006_C0003_E01}
\end{equation}
Here the bracket of two subspaces denotes the linear
span of all their brackets. The map on the exterior
square has rank two.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s06:c0003:p01:proof]{proof}; \hyperref[FR02_NEW_S006_C0003_E02]{equation~\ref*{FR02_NEW_S006_C0003_E02}}.

The word central in this theorem refers solely to
the bracket. In a nonassociative algebra, commuting
with every element does not guarantee membership
in all associator nuclei.

The bracket image and the subsequent zero map are shown in Figure~\ref{FR02_NEW_S006_F001}.

\begin{figure}[htbp]
\centering
\fbox{\(\displaystyle
 \bigwedge\nolimits^2 V_{17}
 \ \xrightarrow{\ [\, ,\,]_\mu\ }\ 
 C_{\rm anc}
 \ \xrightarrow{\ [\,\cdot,z\,]_\mu\ }\ \{0_V\},
 \quad z\in V_{17}\)}
\caption{The bracket image and the vanishing of every
nested bracket of length three. The second arrow is
a zero map; it is not multiplication by the anchor.}
\label{FR02_NEW_S006_F001}
\end{figure}

\subsubsection{Jacobi identity: proof for all real vectors}
\begin{definition}[Jacobiator]
\label{FR02_NEW_S006_C0004}
Use the left-nested convention for the three terms:
\begin{equation}
 \mathcal J_\mu(x,y,z)=
 [[x,y]_\mu,z]_\mu+
 [[y,z]_\mu,x]_\mu+
 [[z,x]_\mu,y]_\mu .
 \label{FR02_NEW_S006_C0004_E01}
\end{equation}
\end{definition}
\begin{theorem}[Jacobi]
\label{FR02_NEW_S006_C0005}
For all \(x,y,z\in V_{17}\),
\begin{equation}
 \boxed{\mathcal J_\mu(x,y,z)=0_V.}
 \label{FR02_NEW_S006_C0005_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s06:c0005:p02:proof]{proof}.

\begin{equationcard}
\phantomsection
\label{card:algebra:jacobi}
\noindent\textbf{Classical equation --- Jacobi identity (C.~G.~J.~Jacobi).}
For \(x,y,z\in V_{17}\), with the commutator defined by the raw
bilinear product, the classical right-nested form is
\([x,[y,z]_\mu]_\mu+[y,[z,x]_\mu]_\mu+[z,[x,y]_\mu]_\mu=0_V\).
The identity is derived here from the bracket image and the
commuting anchor; it is not imposed as an additional axiom,
and it does not require associativity of the raw product.
The appendix gives the \hyperref[der:algebra:jacobi:central-bracket]{bracket-image condition},
the \hyperref[der:algebra:jacobi:individual-term]{individual zero term},
the \hyperref[der:algebra:jacobi:full-expansion]{complete twelve-term expansion},
and the \hyperref[der:algebra:jacobi:right-nested]{right-nested identity}.
\end{equationcard}

The Jacobiator is trilinear. Hence exhaustive exact
evaluation on all \(17^3=4913\) ordered basis triples
is also a sufficient finite check of this identity,
provided that the test uses the complete vector
coefficients rather than merely an output label.
The companion script independently evaluates all
three terms and checks every nested bracket as well.

\subsubsection{Malcev identity: proof and polarization}
\begin{definition}[Malcev residual]
\label{FR02_NEW_S006_C0006}
The identity is tested with the same commutator and
Jacobiator:
\begin{equation}
 \mathcal M_\mu(x,y,z)=
 \mathcal J_\mu(x,y,[x,z]_\mu)
 -[\mathcal J_\mu(x,y,z),x]_\mu .
 \label{FR02_NEW_S006_C0006_E01}
\end{equation}
\end{definition}
\begin{theorem}[Malcev]
\label{FR02_NEW_S006_C0007}
For all \(x,y,z\in V_{17}\),
\begin{equation}
 \boxed{\mathcal M_\mu(x,y,z)=0_V.}
 \label{FR02_NEW_S006_C0007_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s06:c0007:p03:proof]{proof}.

\begin{equationcard}
\phantomsection\label{card:algebra:malcev}
\noindent\textbf{Classical equation --- Malcev identity (A. I. Malcev; conventional name).}
The derived alternating bracket satisfies the displayed
identity because it is a Lie bracket. The original raw product
is not thereby a Malcev multiplication. Polarization of the
repeated argument is necessary if one uses a multilinear basis
test in place of the universal analytic argument.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s06:malcev-terms]{Eq.~\ref*{der:algebra:r4:s06:malcev-terms}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s06:malcev-terms]{equation~\ref*{der:algebra:r4:s06:malcev-terms}}.

\noindent The full polarized residual and diagonal specialization are
given by \hyperref[FR02_NEW_S006_C0007_E02]{equation~\ref*{FR02_NEW_S006_C0007_E02}}
and \hyperref[FR02_NEW_S006_C0007_E03]{equation~\ref*{FR02_NEW_S006_C0007_E03}}.

\subsubsection{The exact Lie structure}
\begin{corollary}[Two-step nilpotent Lie algebra]
\label{FR02_NEW_S006_C0008}
The real vector space \(V_{17}\) with bracket
\([\, ,\,]_\mu\) is a Lie algebra of nilpotency
class exactly two.
\end{corollary}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s06:c0008:p04:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s06:lower-central]{equation~\ref*{der:algebra:r4:s06:lower-central}}.

This is the standard Lie-algebra construction from an
alternating bilinear operation satisfying Jacobi. In
particular it is also a Malcev algebra. The construction
does not identify the Lie bracket with the original
nonassociative product.

\subsubsection{The seven-dimensional Lie centre}
\begin{proposition}[Complete bracket radical]
\label{FR02_NEW_S006_C0009}
The Lie centre is exactly
\begin{equation}
 C_{\rm anc}\ \oplus\
 \mathbb R(e_1+e_2+e_3)\
 \oplus\
 \operatorname{span}_{\mathbb R}
 \{e_{4+t}+e_{8+t}+e_{12+t}:0\leq t\leq3\}.
 \label{FR02_NEW_S006_C0009_E01}
\end{equation}
It has dimension seven. The corresponding map from a vector to its bracket operator has rank ten; the exterior-square bracket map still has rank two.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s06:radical-dimension]{equation~\ref*{der:algebra:r4:s06:radical-dimension}}.

\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s06:c0009:p05:proof]{proof}; \hyperref[der:algebra:s06:c0009:p05:step-01]{equation~\ref*{der:algebra:s06:c0009:p05:step-01}}.

This gives the commuting subspace of the raw law
as well, since a vanishing commutator is precisely
commutation. It does not determine the full centre
of the raw nonassociative algebra.

\subsubsection{Classical mathematical correspondences}
\label{FR02_NEW_S006_C0010}
The spans \(\operatorname{span}\{e_4,e_5,2e_0\}\) and
\(\operatorname{span}\{e_1,e_2,2e_{16}\}\) are both
three-dimensional Heisenberg Lie algebras, for the derived
bracket only.

\begin{equationcard}
\phantomsection\label{card:algebra:heisenberg-local}
\noindent\textbf{Classical equation --- Heisenberg Lie algebra (Werner Heisenberg; conventional designation).}
On each of the indicated spans the two generators bracket to
a nonzero central third generator. This is a local Lie-algebra
isomorphism, not closure under the raw multiplication.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s06:heisenberg-brackets]{Eq.~\ref*{der:algebra:r4:s06:heisenberg-brackets}}; \hyperref[der:algebra:r4:s06:heisenberg-law]{Eq.~\ref*{der:algebra:r4:s06:heisenberg-law}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s06:heisenberg-brackets]{equation~\ref*{der:algebra:r4:s06:heisenberg-brackets}}, \hyperref[der:algebra:r4:s06:heisenberg-law]{equation~\ref*{der:algebra:r4:s06:heisenberg-law}}.

\begin{equationcard}
\phantomsection\label{card:algebra:trace-commutator}
\noindent\textbf{Classical equation --- Cyclicity of the finite matrix trace and commutator obstruction.}
No bracket-preserving real or complex finite-matrix representation
of positive dimension can send \(e_0\) to the identity.
The contradiction is the zero trace of a matrix commutator versus
the nonzero trace of \(2I_n\). No infinite-dimensional representation
or canonical-commutation uniqueness theorem is inferred.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s06:matrix-commutator]{Eq.~\ref*{der:algebra:r4:s06:matrix-commutator}}; \hyperref[der:algebra:r4:s06:trace-cyclicity]{Eq.~\ref*{der:algebra:r4:s06:trace-cyclicity}}; \hyperref[der:algebra:r4:s06:trace-obstruction]{Eq.~\ref*{der:algebra:r4:s06:trace-obstruction}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s06:matrix-commutator]{equation~\ref*{der:algebra:r4:s06:matrix-commutator}}, \hyperref[der:algebra:r4:s06:trace-cyclicity]{equation~\ref*{der:algebra:r4:s06:trace-cyclicity}}, \hyperref[der:algebra:r4:s06:trace-obstruction]{equation~\ref*{der:algebra:r4:s06:trace-obstruction}}.

\subsubsection{Why Jacobi does not select the full raw law}
\begin{proposition}[Nonselection countermodel]
\label{FR02_NEW_S006_C0011}
The square, unit, symmetric anchor action, arm law,
mixed wall, admitted support, reversal signs, Jacobi
and Malcev do not uniquely determine the admitted
anchor-output selector.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s06:c0011:p06:proof]{proof}.

This is a countermodel within the stated comparison
class. It does not amend the approved selector,
and does not claim that all candidate anchor actions
satisfy the same bracket identities.

\subsubsection{Rejection controls and nonassociativity}
\label{FR02_NEW_S006_C0012}
The frozen product has
\((e_1e_2)e_3=e_3\) but
\(e_1(e_2e_3)=e_1\). It also has
\((e_1e_2)e_1=e_1\) but
\(e_1(e_2e_1)=-e_1\).
Thus associativity and flexibility fail, even though
the derived bracket satisfies Jacobi and Malcev.
Both claims are tested explicitly and will be
studied more fully with the left multiplication maps.

For a deliberate negative control, modify only the
cell \(e_{16}e_3\) to \(0_V\), leaving the reverse
cell \(e_3e_{16}=e_3\). This is not an admitted
OHSS17 table. On this comparison
\[
 \mathcal J_\mu(e_1,e_2,e_3)=-2e_3\ne0_V .
\]
Indeed the first nested bracket equals
\([2e_{16},e_3]_\mu=-2e_3\), and the other two
are zero. The independent script must reject the
mutated law, also finding a nonzero Malcev residual
and a nonzero polarized residual. Negative controls
are kept separate from the frozen-table test results.

\subsubsection{Finite checks of the bracket identities}
\label{FR02_NEW_S006_C0013}
The independent calculation checks the syntax
of its seventeen rows, reconstructs the constitution,
and evaluates the bracket using integer vector
coefficients. The numerical indices used in the
loops do not carry physical meaning. There are no
floating point tolerances.

\begin{table}[htbp]
\centering
\begin{tabular}{lrr}
\toprule
Frozen-table check & Cases & Failures\\
\midrule
Constitutional basis cells &289&0\\
Bracket-image checks &289&0\\
Boundary commutation &34&0\\
Nested bracket &4913&0\\
Jacobi &4913&0\\
Malcev, basis triples &4913&0\\
Malcev, polarized quadruples &83521&0\\
\bottomrule
\end{tabular}
\caption{Executed independent exact checks. The bracket
identities are proved analytically above as well.
The totals here count checks, not independent theorems.}
\label{FR02_NEW_S006_T001}
\end{table}

A separate coefficient verification confirms the basis premises
of the universal bracket proof. Finite checking of those premises
and their linear extension are distinct from a formal proof
of the whole manuscript.

\subsubsection{Foundational conclusion}
\label{FR02_NEW_S006_C0014}
The constitutional table exists uniquely in its stated
fixed-basis class; its derived commutator obeys Jacobi
and Malcev on the entire real carrier. The exact
two-step Lie structure and the Heisenberg subalgebras
are mathematical consequences of the signed raw
products, including the special anchor action.
They give the starting point for the remaining
algebraic analysis without adding a physical law or
a dynamical premise.

\subsection{The three arms and signed algebraic identities}
\label{FR02_NEW_S007}

\subsubsection{Starting point and the carrier of the three arms}
\label{FR02_NEW_S007_C0001}
The first relation of the construction remains
\[
 e_{16}^{\,2}=e_0.
\]
The arm carrier \(F_{\rm arm}=\operatorname{span}_{\mathbb R}
\{e_1,e_2,e_3\}\) is a three-dimensional coordinate subspace.
Its square table is negative, whereas its directed distinct-factor
products return the positive-square anchor with a sign. Explicitly,
\begin{align}
 e_a^2&=-e_0\quad (a=1,2,3),\\
 e_1e_2=e_2e_3=e_3e_1&=e_{16},\\
 e_2e_1=e_3e_2=e_1e_3&=-e_{16}.
 \label{FR02_NEW_S007_C0001_E01}
\end{align}
These are A4 and A6, not a quaternion table. The product of
two arms lies in \(C_{\rm anc}\), not generally in \(F_{\rm arm}\).
The larger span \(C_{\rm anc}\oplus F_{\rm arm}\) is closed
under multiplication by A1--A7. We retain the distinction
between a coordinate subspace and a closed subalgebra.

\subsubsection{Derivation of the general arm product}
\begin{theorem}[Exact arm product]
\label{FR02_NEW_S007_C0002}
Let
\[
 f=\sum_{a=1}^3 f_a e_a,\qquad
 g=\sum_{a=1}^3 g_a e_a,\qquad
 \mathbf f=(f_1,f_2,f_3)^{\mathsf T},\quad
 \mathbf g=(g_1,g_2,g_3)^{\mathsf T}.
\]
Write \(n_{\rm arm}=e_1+e_2+e_3\) and
\(\mathbf n=(1,1,1)^{\mathsf T}\) for its coefficient column.
Then
\begin{equation}
 \boxed{fg=-(\mathbf f^{\mathsf T}\mathbf g)e_0+
  \bigl(\mathbf n^{\mathsf T}(\mathbf f\times\mathbf g)\bigr)e_{16}.}
 \label{FR02_NEW_S007_C0002_E01}
\end{equation}
Here the cross product is the standard three-coordinate
alternating vector operation in the specified oriented order.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s07:c0002:p01:proof]{proof}; \hyperref[der:algebra:s07:c0002:p01:step-01]{equation~\ref*{der:algebra:s07:c0002:p01:step-01}}, \hyperref[FR02_NEW_S007_C0002_E02]{equation~\ref*{FR02_NEW_S007_C0002_E02}}.

This is the exact arm-product identity. The unmarked raw
product contains the sum of the alternating components,
not their full column. In particular distinct pairs can have
identical raw outputs without having identical ordered labels.

\subsubsection{The symmetric and alternating coefficient forms}
\label{FR02_NEW_S007_C0003}
The canonical coefficient matrices are
\begin{equation}
 S_F=-I_3,\qquad
 A_F=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
 \label{FR02_NEW_S007_C0003_E01}
\end{equation}
Consequently
\begin{align}
 \tfrac12(fg+gf)&=(\mathbf f^{\mathsf T}S_F\mathbf g)e_0,\\
 \tfrac12(fg-gf)&=(\mathbf f^{\mathsf T}A_F\mathbf g)e_{16}.
 \label{FR02_NEW_S007_C0003_E02}
\end{align}
The matrices act on the coefficient columns, not on the anchor
basis itself. The first is symmetric and nonsingular; the second
is skew-symmetric of rank two. The raw bracket is twice the
alternating product. This agrees with the carrier established
in Section~\ref{FR02_NEW_S006}.

\subsubsection{The square and the positive coefficient form}
\begin{proposition}[Arm square and polarization]
\label{FR02_NEW_S007_C0004}
For every arm vector,
\begin{equation}
 f^2=-(f_1^2+f_2^2+f_3^2)e_0.
 \label{FR02_NEW_S007_C0004_E01}
\end{equation}
Writing \(g_F(f,g)\) for the coefficient of \(e_0\) in
\(-\tfrac12(fg+gf)\) gives a positive definite real symmetric
bilinear form. In particular \(g_F(f,f)=0\) only for \(f=0_V\).
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s07:c0004:p02:proof]{proof}; \hyperref[der:algebra:s07:c0004:p02:step-01]{equation~\ref*{der:algebra:s07:c0004:p02:step-01}}.

\begin{equationcard}
\phantomsection\label{card:algebra:pythagoras-arm}
\noindent\textbf{Classical equation --- Pythagorean sum of squares (Pythagoras; conventional designation).}
The negative square of an arm vector gives its positive sum
of squared coefficients, as in the Euclidean Pythagorean
identity on this specified real coordinate carrier. No external
geometrical lengths or physical metric have been assumed.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:s07:c0004:p02:step-01]{Eq.~\ref*{der:algebra:s07:c0004:p02:step-01}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:signed-expansion]{equation~\ref*{der:algebra:r4:s07:signed-expansion}}.

The resulting coefficient form is not a prescribed metric on
the entire algebra. Its mathematical positivity requires no
additional coefficient or normalization.

\subsubsection{Three marked readers and recovery of the alternating column}
\begin{theorem}[Marked arm recovery]
\label{FR02_NEW_S007_C0005}
For \(i=1,2,3\) define the left-associated reading
\begin{equation}
 {\cal R}_i(f)=-\tfrac12((e_if+fe_i)e_i).
 \label{FR02_NEW_S007_C0005_E01}
\end{equation}
Then \({\cal R}_i(f)=f_ie_i\). On the arm carrier the
three maps are pairwise orthogonal coordinate idempotents,
each of rank one, and their sum is the identity.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s07:c0005:p03:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:reader-idempotents]{equation~\ref*{der:algebra:r4:s07:reader-idempotents}}, \hyperref[der:algebra:r4:s07:marked-minor]{equation~\ref*{der:algebra:r4:s07:marked-minor}}.

No right-regular operator is needed. The expression uses the
ordered binary product and the explicitly prescribed brackets.

For positive cyclic \((i,j,k)\),
\begin{equation}
 {\cal R}_j(f){\cal R}_k(g)
 -{\cal R}_j(g){\cal R}_k(f)
 =(f_jg_k-g_jf_k)e_{16}.
 \label{FR02_NEW_S007_C0005_E02}
\end{equation}
The three marked products return the individual coefficients
of the cross product. Reassembling the three labelled
coefficients into their original arm positions is a declared
coordinate reading, not a new rule for multiplying arms.
The sum of these coefficients equals the scalar alternating
output in \eqref{FR02_NEW_S007_C0002_E01}.

The three labelled readouts and their unmarked sum are distinguished in Figure~\ref{FR02_NEW_S007_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c|c|c}
\toprule
Marked inputs & Raw return & Coefficient slot\\
\midrule
\({\cal R}_2(f),{\cal R}_3(g)\), reversed input pair
 & \((f_2g_3-g_2f_3)e_{16}\) & \(1\)\\
\({\cal R}_3(f),{\cal R}_1(g)\), reversed input pair
 & \((f_3g_1-g_3f_1)e_{16}\) & \(2\)\\
\({\cal R}_1(f),{\cal R}_2(g)\), reversed input pair
 & \((f_1g_2-g_1f_2)e_{16}\) & \(3\)\\
\bottomrule
\end{tabular}
\caption{Three labelled readings recover the three alternating
coefficients. The raw unmarked output alone retains their sum.}
\label{FR02_NEW_S007_F001}
\end{figure}

\subsubsection{Lagrange's identity and the Cauchy--Schwarz inequality}
\label{FR02_NEW_S007_C0006}
The recovered alternating components satisfy the classical identity
\begin{equation}
 \|\mathbf f\times\mathbf g\|^2+
 (\mathbf f^{\mathsf T}\mathbf g)^2
 =\|\mathbf f\|^2\|\mathbf g\|^2 .
 \label{FR02_NEW_S007_C0006_E01}
\end{equation}

\begin{equationcard}
\phantomsection\label{card:algebra:lagrange-arm}
\noindent\textbf{Classical equation --- Lagrange's identity (Joseph-Louis Lagrange).}
The three recovered alternating minors and the symmetric
reading give the displayed sum-of-squares equality. This
is a coefficient identity, with the marked-coordinate
construction explicitly retained.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s07:lagrange-expansion]{Eq.~\ref*{der:algebra:r4:s07:lagrange-expansion}}; \hyperref[der:algebra:r4:s07:lagrange]{Eq.~\ref*{der:algebra:r4:s07:lagrange}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:lagrange-expansion]{equation~\ref*{der:algebra:r4:s07:lagrange-expansion}}, \hyperref[der:algebra:r4:s07:lagrange]{equation~\ref*{der:algebra:r4:s07:lagrange}}.

\begin{equationcard}
\phantomsection\label{card:algebra:cauchy-schwarz-arm}
\noindent\textbf{Classical equation --- Cauchy--Schwarz inequality (standard attribution).}
Nonnegativity of the squared minors gives the inequality
for the two real coefficient columns. Equality holds precisely
when the two columns are linearly dependent, including the
zero-vector case.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s07:lagrange]{Eq.~\ref*{der:algebra:r4:s07:lagrange}}; \hyperref[der:algebra:r4:s07:cauchy]{Eq.~\ref*{der:algebra:r4:s07:cauchy}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:cauchy]{equation~\ref*{der:algebra:r4:s07:cauchy}}, \hyperref[der:algebra:r4:s07:lagrange-expansion]{equation~\ref*{der:algebra:r4:s07:lagrange-expansion}}.

\subsubsection{The collective arm and its complementary plane}
\begin{proposition}[Rank-two alternating structure]
\label{FR02_NEW_S007_C0007}
The radical of \(A_F\) is the line \(\mathbb R\mathbf n\).
The matrix satisfies
\begin{equation}
 A_F^2=\mathbf n\mathbf n^{\mathsf T}-3I_3.
 \label{FR02_NEW_S007_C0007_E01}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s07:c0007:p04:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:AF-square]{equation~\ref*{der:algebra:r4:s07:AF-square}}, \hyperref[der:algebra:r4:s07:projectors]{equation~\ref*{der:algebra:r4:s07:projectors}}, \hyperref[der:algebra:r4:s07:J-powers]{equation~\ref*{der:algebra:r4:s07:J-powers}}.

With the canonical coefficient readers
\begin{equation}
 P_n=\tfrac13\mathbf n\mathbf n^{\mathsf T},\qquad
 P_{\perp,\rm arm}=I_3-P_n,
 \label{FR02_NEW_S007_C0007_E02}
\end{equation}
the arm space splits into a line and a two-dimensional
balanced plane. These are algebraic coordinate projectors,
not physical projections. The normalized matrix
\begin{equation}
 J_F=\frac{A_F}{\sqrt3},\qquad
 J_F^2=-P_{\perp,\rm arm},\qquad J_F\mathbf n=0
 \label{FR02_NEW_S007_C0007_E03}
\end{equation}
acts as a real complex structure on the balanced plane.
It does not square to \(-I_3\) on the entire arm carrier.
The sign of this matrix is fixed by the ordered arm table,
not by choosing an external orientation convention.

The collective arm satisfies \(n_{\rm arm}^2=-3e_0\).
It is in the radical of the arm bracket, but is not in the
radical of the positive coefficient form. Its nonzero
length and its zero alternating pairing are different
properties.

\subsubsection{A closed arm derivation and its continuous family}
\begin{proposition}[A raw arm derivation]
\label{FR02_NEW_S007_C0008}
Extend \(A_F\) by zero on \(C_{\rm anc}\oplus R_{\rm addr}\).
The resulting linear map is a derivation of the frozen product.
The same holds for \(J_F\), with the stated normalization.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s07:c0008:p05:proof]{proof}.

On the arm coefficient carrier the matrix exponential is
\begin{equation}
 \exp(\theta J_F)=P_n+\cos\theta\,P_{\perp,\rm arm}
                         +\sin\theta\,J_F.
 \label{FR02_NEW_S007_C0008_E01}
\end{equation}

\begin{equationcard}
\phantomsection\label{card:algebra:rodrigues-arm}
\noindent\textbf{Classical equation --- Rodrigues' rotation formula (Olinde Rodrigues).}
On the declared three-coordinate arm carrier the normalized
matrix exponential has the displayed Rodrigues form.
For the conventional axis matrix \(K\mathbf x=\mathbf n\times\mathbf x\),
the ordered raw matrix is \(A_F=-K\), so the conventional
positive-angle rotation is \(\exp(-\theta J_F)\), not
\(\exp(\theta J_F)\). This family preserves the raw product
when extended by the identity on the other carriers, but it
is not a selected physical motion.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s07:AF-square]{Eq.~\ref*{der:algebra:r4:s07:AF-square}}; \hyperref[der:algebra:r4:s07:projectors]{Eq.~\ref*{der:algebra:r4:s07:projectors}}; \hyperref[der:algebra:r4:s07:J-powers]{Eq.~\ref*{der:algebra:r4:s07:J-powers}}; \hyperref[der:algebra:r4:s07:rotation-exp]{Eq.~\ref*{der:algebra:r4:s07:rotation-exp}}; \hyperref[der:algebra:r4:s07:rotation-sign]{Eq.~\ref*{der:algebra:r4:s07:rotation-sign}}; \hyperref[der:algebra:r4:s07:rodrigues]{Eq.~\ref*{der:algebra:r4:s07:rodrigues}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:rotation-exp]{equation~\ref*{der:algebra:r4:s07:rotation-exp}}, \hyperref[der:algebra:r4:s07:rotation-sign]{equation~\ref*{der:algebra:r4:s07:rotation-sign}}, \hyperref[der:algebra:r4:s07:rodrigues]{equation~\ref*{der:algebra:r4:s07:rodrigues}}.

The fixed permutation \(C_{\rm arm}\) taking
\(e_1\mapsto e_2\mapsto e_3\mapsto e_1\), with
the other basis elements fixed, also preserves the
whole table: it preserves the positive ordered cycle,
the equal-factor squares, and all other product types.
This gives an order-three algebra automorphism without
introducing a clock. The full derivation algebra and
automorphism group require a separate classification.

\subsubsection{A signed coefficient form without a metric postulate}
\label{FR02_NEW_S007_C0009}
For \(h\in\{e_0,e_{16}\}\), \(z=ah+f\), the square is
\((a^2-\|\mathbf f\|^2)e_0+2af\).
The two choices give different real carriers.
Thus the coefficient of \(e_0\) in this square is exactly
\begin{equation}
 q_{\rm arm,0}(z)=a^2-f_1^2-f_2^2-f_3^2.
 \label{FR02_NEW_S007_C0009_E01}
\end{equation}

\begin{equationcard}
\phantomsection\label{card:algebra:minkowski-coefficient}
\noindent\textbf{Classical equation --- Minkowski-signature quadratic form (Hermann Minkowski; mathematical correspondence).}
Both \(\mathbb R e_0\oplus F_{\rm arm}\) and
\(\mathbb R e_{16}\oplus F_{\rm arm}\) yield the same
signed \(e_0\)-coefficient in their respective squares.
The two charts remain distinct. The form has signature
\((1,3)\), without a physical spacetime identification.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s07:signed-expansion]{Eq.~\ref*{der:algebra:r4:s07:signed-expansion}}; \hyperref[der:algebra:r4:s07:signature]{Eq.~\ref*{der:algebra:r4:s07:signature}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:signed-expansion]{equation~\ref*{der:algebra:r4:s07:signed-expansion}}, \hyperref[der:algebra:r4:s07:signature]{equation~\ref*{der:algebra:r4:s07:signature}}.

This is a nondegenerate coefficient form of signature
\((1,3)\) on the specified four-dimensional real span.
It is not the entire raw square. It has the mathematical
form of a Lorentzian quadratic form, but no coordinate
in it has been assigned physical dimensions or a physical
meaning. The earlier signed-arm diagnostic used
a declared balance factor and a separate interpretation.
The present coefficient identity uses no such factor;
it is a direct identity for the selected carrier. A
change of coordinates preserving this form need not
preserve the entire raw multiplication. This distinction
prevents importing a Lorentz transformation as a raw
automorphism.

\subsubsection{Comparison with the quaternion and Clifford laws}
\label{FR02_NEW_S007_C0010}
The negative arm squares agree with the quaternion generator
squares, but the raw product is nonassociative and does not
give the quaternion multiplication table.

\begin{equationcard}
\phantomsection\label{card:algebra:clifford-arm}
\noindent\textbf{Classical equation --- Clifford generator anticommutator (William K. Clifford).}
For the three arm generators the negative-sign symmetric
relation holds. It does not establish a raw associative
Clifford algebra; the nonzero associator with three distinct
arms is an explicit obstruction.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s07:clifford-anticommutator]{Eq.~\ref*{der:algebra:r4:s07:clifford-anticommutator}}; \hyperref[der:algebra:r4:s07:nonassociative-obstruction]{Eq.~\ref*{der:algebra:r4:s07:nonassociative-obstruction}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s07:clifford-anticommutator]{equation~\ref*{der:algebra:r4:s07:clifford-anticommutator}}, \hyperref[der:algebra:r4:s07:nonassociative-obstruction]{equation~\ref*{der:algebra:r4:s07:nonassociative-obstruction}}.

\subsubsection{Three labelled functions and later three sectors}
\label{FR02_NEW_S007_C0011}
The three marked arm readers form a complete decomposition
on \(F_{\rm arm}\), each retaining a separate label. Replacing
them with their single summed scalar coefficient is a
rank-one reading of a three-coordinate column, and loses
a two-dimensional kernel. This is an explicit static
information boundary. It does not identify the three
labelled arm readings with the three positive, negative
and oscillatory sectors of a comparison anchor operator.
Those have a different carrier and are introduced with
their types in Section~\ref{FR02_NEW_S009}, then compared
fully in Section~\ref{FR02_NEW_S014}. In particular a
three-way classification is not a proof of equality of
the corresponding subspaces.

\subsection{Rim products, groups and aggregates}
\label{FR02_NEW_S008}

\subsubsection{The fixed rim and its complete support}
\label{FR02_NEW_S008_C0001}
We retain the anchor square \(e_{16}^2=e_0\) and the
address basis \(e_{4+r}\), \(0\leq r<12\), with reduction
of the address index modulo twelve when necessary.
The ordered raw product is specified by A4, A8 and A9.
For equal factors it is \(-e_0\); for distinct factors
with distance one through four it is a signed anchor
basis vector; for distances five and six it is \(0_V\).
The excluded pairs remain distinct labelled input records.

There are \(12(1+2+2+2+2)=108\) admitted ordered rim
records including the twelve self-return records and
\(12(2+1)=36\) excluded ordered records. For unordered
pairs with repetitions there are \(\binom{13}{2}=78\)
records, of which \(12+4\cdot12=60\) are admitted
and \(12+6=18\) are excluded. A coefficient space freely
generated by the unordered pairs therefore has dimension
78, with admitted coordinate span of dimension 60.
The distinction between the coordinate span and the
image of raw multiplication is essential: the latter
lies in the two-dimensional anchor carrier. No closure
of a transported bracket is invoked here. Reversal preserves the support census but changes the sign of an odd admitted raw product; the unordered record space is not a multiplication carrier for those values.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s08:ordered-support]{equation~\ref*{der:algebra:r4:s08:ordered-support}}, \hyperref[der:algebra:r4:s08:unordered-support]{equation~\ref*{der:algebra:r4:s08:unordered-support}}.

\subsubsection{Directed pairs and the four channels}
\label{FR02_NEW_S008_C0002}
For every admitted distinct ordered pair the channel
\(c_{\rm ch}(r,s)=\langle r+s\rangle_4\) determines
the returned anchor; the directed displacement determines
the sign. Even distances give symmetric products,
odd distances give antisymmetric products. In each of
the four channels there are 24 admitted ordered pairs.
For each fixed admitted signed displacement \(d\), the
two channel values \(2r+d\bmod4\) occur six times each.
Consequently the source residue and the displacement
are independent pieces of the ledger. A zero result
cannot distinguish distance five from distance six.
For example,
\[
 e_4e_9=0_V,\qquad e_4e_{10}=0_V,
\]
but their respective distances are five and six.

\subsubsection{A classical character identity inside the raw rim}
\begin{proposition}[Unit-displacement character sum]
\label{FR02_NEW_S008_C0003}
For \(d\in\{1,5,7,11\}\) modulo twelve, let \(k(d)\)
be the sum of the \(e_0\) and \(e_{16}\) coefficients of
\(e_{4+r}e_{4+\langle r+d\rangle_{12}}\). This sum
is independent of \(r\), and
\begin{equation}
 \boxed{k(d)=\tfrac12(\chi_{-4}(d)+\chi_{-3}(d)).}
 \label{FR02_NEW_S008_C0003_E01}
\end{equation}
Here \(\chi_{-4}\) and \(\chi_{-3}\) denote the standard
real quadratic Dirichlet characters, restricted to the
units modulo twelve: their values are \(+1\) on residue
1 and \(-1\) on residue 3 modulo four, and \(+1\)
on residue 1 and \(-1\) on residue 2 modulo three,
respectively.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s08:c0003:p01:proof]{proof}.
\begin{equationcard}
\phantomsection\label{card:algebra:dirichlet-rim}
\noindent\textbf{Classical equation --- Quadratic Dirichlet characters (P. G. L. Dirichlet; standard designation).}
The sum of the signed anchor coefficients agrees with the
half-sum of two quadratic characters restricted to the units
modulo twelve. The proof is on the four stated displacements
only, including the zero return in the excluded window. No
Dirichlet-series or prime-distribution theorem is inferred.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:r4:s08:characters]{Eq.~\ref*{der:algebra:r4:s08:characters}}.
\end{equationcard}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s08:characters]{equation~\ref*{der:algebra:r4:s08:characters}}.

This is the precise restricted character identity. It identifies a finite arithmetic reading,
not a Dirichlet series, an analytic continuation, or a
result about the distribution of primes. It also shows
why the raw zero readout loses information about the
two unit displacements \(+5,-5\).

\subsubsection{Ordinary, diagonal and root-fibre sums}
\label{FR02_NEW_S008_C0004}
The sets \(T_m,D_t,\mathrm{Fib}_u\) were defined in
Section~\ref{FR02_NEW_S002}. Their respective sums are
\begin{align}
 t_m&=e_{4+3m}+e_{5+3m}+e_{6+3m},\\
 d_t&=e_{4+t}+e_{8+t}+e_{12+t},\\
 v_u&=\sum_{m=0}^3 e_{4+u+3m}.
 \label{FR02_NEW_S008_C0004_E01}
\end{align}
The indices are \(0\leq m,t<4\) and \(0\leq u<3\).
The sets, their sums and their spans are distinct objects.
In particular there are four diagonal triples but three
root fibres, and their sums cannot be used interchangeably.

\begin{theorem}[The three group-square laws]
\label{FR02_NEW_S008_C0005}
\begin{align}
 t_m^2&=
 \begin{cases}
 -3e_0+2e_{16},&m\ \mathrm{even},\\
 -e_0,&m\ \mathrm{odd},
 \end{cases}\\
 d_t^2&=
 \begin{cases}
 3e_0,&t\ \mathrm{even},\\
 -3e_0+6e_{16},&t\ \mathrm{odd},
 \end{cases}\\
 v_u^2&=-4e_0.
 \label{FR02_NEW_S008_C0005_E01}
\end{align}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s08:c0005:p02:proof]{proof}.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:r4:s08:ordinary-square]{equation~\ref*{der:algebra:r4:s08:ordinary-square}}, \hyperref[der:algebra:r4:s08:diagonal-square]{equation~\ref*{der:algebra:r4:s08:diagonal-square}}, \hyperref[der:algebra:r4:s08:root-square]{equation~\ref*{der:algebra:r4:s08:root-square}}.

\subsubsection{Complete products of the fixed aggregate carriers}
\label{FR02_NEW_S008_C0006}
The following tables record each product by its two
coefficients \((a,b)\), representing \(ae_0+be_{16}\).
Rows are first factors, columns second factors; no table
is presumed symmetric. The ordinary table can be derived
by the difference \(r=3m+i,\ s=3n+j\), \(i,j=0,1,2\),
substitution into A4, A8 and A9, and summing its nine
terms. In particular for adjacent ordinary groups the
forward product is \(4e_0+4e_{16}\), while the reverse
product is zero. Opposite ordinary groups return \(2e_0\)
for even source index and \(2e_{16}\) for odd source
index. For root fibres the self-products were just
proved; distinct fibre products contain sixteen ordered
terms and give \(6e_0+6e_{16}\) in the positive residue
direction, \(2e_0+2e_{16}\) in the reverse direction.

\begin{table}[htbp]
\centering\small
\begin{tabular}{c|cccc}
\toprule
 &$0$&$1$&$2$&$3$\\
\midrule
$0$&$(-3,2)$&$(4,4)$&$(2,0)$&$(0,0)$\\
$1$&$(0,0)$&$(-1,0)$&$(4,4)$&$(0,2)$\\
$2$&$(2,0)$&$(0,0)$&$(-3,2)$&$(4,4)$\\
$3$&$(4,4)$&$(0,2)$&$(0,0)$&$(-1,0)$\\
\bottomrule
\end{tabular}
\caption{Complete products of the four ordinary sums, in anchor coefficients.}
\label{FR02_NEW_S008_T001}
\end{table}
\begin{table}[htbp]
\centering\small
\begin{tabular}{c|cccc}
\toprule
 &$0$&$1$&$2$&$3$\\
\midrule
$0$&$(3,0)$&$(0,0)$&$(0,6)$&$(0,0)$\\
$1$&$(0,0)$&$(-3,6)$&$(0,0)$&$(6,0)$\\
$2$&$(0,6)$&$(0,0)$&$(3,0)$&$(0,0)$\\
$3$&$(0,0)$&$(6,0)$&$(0,0)$&$(-3,6)$\\
\bottomrule
\end{tabular}
\caption{Complete products of the four diagonal sums, in anchor coefficients.}
\label{FR02_NEW_S008_T002}
\end{table}
\begin{table}[htbp]
\centering\small
\begin{tabular}{c|ccc}
\toprule
 &$0$&$1$&$2$\\
\midrule
$0$&$(-4,0)$&$(6,6)$&$(2,2)$\\
$1$&$(2,2)$&$(-4,0)$&$(6,6)$\\
$2$&$(6,6)$&$(2,2)$&$(-4,0)$\\
\bottomrule
\end{tabular}
\caption{Complete products of the three root-fibre sums, in anchor coefficients.}
\label{FR02_NEW_S008_T003}
\end{table}

For consecutive diagonal groups a fixed row has displacements
\(1,5,9\), in some order. These give positive, zero and
negative outputs in the same lane, and therefore sum to
zero. For opposite diagonal groups three ordered pairs
have distance six and six have distance two in channel
\(2t+2\bmod4\). Thus, with diagonal indices reduced
modulo four,
\begin{equation}
 \begin{aligned}
 d_t d_{t+1}=d_{t+1}d_t&=0_V,\\
 d_t d_{t+2}=d_{t+2}d_t&=
 \begin{cases}6e_{16},&t\text{ even},\\6e_0,&t\text{ odd}.
 \end{cases}
 \end{aligned}
 \label{FR02_NEW_S008_C0006_E01}
\end{equation}
These identities are all static statements about fixed
groups. The cancellation of an aggregate does not set its
individual admitted pair values to zero.

\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:aggregate]{equation~\ref*{der:algebra:r5:s08:aggregate}}; \hyperref[der:algebra:r5:s08:ordinary]{equation~\ref*{der:algebra:r5:s08:ordinary}}; \hyperref[der:algebra:r5:s08:diagonal]{equation~\ref*{der:algebra:r5:s08:diagonal}}; \hyperref[der:algebra:r5:s08:roots]{equation~\ref*{der:algebra:r5:s08:roots}}; \hyperref[der:algebra:r5:s08:quartets]{equation~\ref*{der:algebra:r5:s08:quartets}}.

\subsubsection{Fixed labelled arm--diagonal frames}
\label{FR02_NEW_S008_C0007}
For \(t=0,1,2,3\) define the coordinate inclusion
\begin{equation}
 J_t(e_a)=e_{4+t+4(a-1)},\qquad a=1,2,3.
 \label{FR02_NEW_S008_C0007_E01}
\end{equation}
Its image is the span of the diagonal group \(D_t\).
The coefficient transpose is defined with respect to the
specified ordered bases. The disjoint supports give
\[
 J_t^{\mathsf T}J_s=\delta_{ts}I_3,\qquad
 \sum_{t=0}^3J_tJ_t^{\mathsf T}=I
 \quad\text{on }R_{\rm addr}.
\]
All twelve coefficients are recovered by retaining the
four labelled coordinate columns. Retaining only their
four sums has rank four and nullity eight. This is
ordinary linear-algebraic information accounting.

The inclusions are not algebra homomorphisms. For a
positive cyclic distinct arm pair \(a,b\), the arm product
is \(e_{16}\), while
\[
 J_t(e_a)J_t(e_b)=
 \begin{cases}e_0,&t\text{ even},\\e_{16},&t\text{ odd}.
 \end{cases}
\]
In reverse order the arm sign changes and the diagonal
product does not. The two individual nonzero returns
square to \(e_0\), so retaining their squares loses the
distinction between both lanes and both signs. These
fixed coordinate frames do not stipulate which frame
the arms read at any later step. The full contrast and
weld matrices are reserved for Section~\ref{FR02_NEW_S013}.

\subsubsection{Cubes and the fourth-power distinction}
\begin{proposition}[Two evaluations with different binary trees]
\label{FR02_NEW_S008_C0008}
For every diagonal sum,
\begin{equation}
 (d_t^2)d_t=3d_t.
 \label{FR02_NEW_S008_C0008_E01}
\end{equation}
For even \(t\) the left fourth evaluation and the repeated
square agree. For odd \(t\) they differ by
\begin{equation}
 \boxed{(d_t^2)^2-((d_t^2)d_t)d_t
       =54(e_0-e_{16}).}
 \label{FR02_NEW_S008_C0008_E02}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s08:c0008:p03:proof]{proof}; \hyperref[der:algebra:s08:c0008:p03:step-01]{equation~\ref*{der:algebra:s08:c0008:p03:step-01}}.

This calculation is a concrete obstruction to power
associativity in the frozen algebra. It is not sufficient
to write an untyped \(d_t^4\) when comparing the two
trees. The square relation at the anchor is fully
preserved in this distinction.

\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:fourth-diagonal]{equation~\ref*{der:algebra:r5:s08:fourth-diagonal}}; \hyperref[der:algebra:r5:s08:fourth-quartet]{equation~\ref*{der:algebra:r5:s08:fourth-quartet}}.

\subsubsection{Corrected numerical origin and the three quartets}
\label{FR02_NEW_S008_C0009}
CELLS-026 selects the integer one at the reference
rim element \(e_4\). For a positive integer \(n\), define
\(j=1+((n-1)\bmod12)\). Its assigned rim basis name is
\(e_{j+3}\); the layer number is \(\lfloor(n-1)/12\rfloor\).
This is a numerical reading on top of the original
address chart. In particular the integer \(1\), the
unit \(e_0\), and \(e_4\) are not identified.

\begin{table}[htbp]
\centering\small
\begin{tabular}{cll}
\toprule
Numerical class & Representatives & Assigned elements\\
\midrule
\(P_{\rm num}\)&1,5,7,11&\(e_4,e_8,e_{10},e_{14}\)\\
\(B_{\rm num}\)&2,4,8,10&\(e_5,e_7,e_{11},e_{13}\)\\
\(C_{\rm num}\)&3,6,9,12&\(e_6,e_9,e_{12},e_{15}\)\\
\bottomrule
\end{tabular}
\caption{The corrected numerical chart. The first class
consists of units modulo twelve, not the set of primes.
The last class contains the multiples of three.}
\label{FR02_NEW_S008_T004}
\end{table}
For comparison, the older address-zero numbering labelled
the respective index sets by the basis lists
\[
 \{e_5,e_9,e_{11},e_{15}\},\
 \{e_6,e_8,e_{12},e_{14}\},\
 \{e_4,e_7,e_{10},e_{13}\}.
\]
These older fixed subsets remain valid algebraic objects;
they are not the corrected numerical classes. In
particular the registry's \(V_{\rm unit}\), defined
by the first older list, must not be silently renamed
as the new numerical unit span.

Let \(q_P,q_B,q_C\) denote the sums of the elements in
the three corrected classes. Each class has four negative
squares. For the first two classes the four admitted
unordered pairs have even distance; the two opposite
pairs are excluded. Counting the two short and two long
unordered pairs gives four contributions of each anchor
basis vector in the ordered square. For the last class
all distinct pairs have distance three or six, so the
nonzero pair terms cancel. It follows that
\begin{equation}
 q_P^2=q_B^2=4e_{16},\qquad q_C^2=-4e_0.
 \label{FR02_NEW_S008_C0009_E01}
\end{equation}
The repeated squares satisfy
\begin{equation}
 (q_P^2)^2=(q_B^2)^2=(q_C^2)^2=16e_0.
 \label{FR02_NEW_S008_C0009_E02}
\end{equation}
By contrast the left fourth evaluations of \(q_P,q_B\)
are \(16e_{16}\), since their cubes equal four times
their original sums. For \(q_C\), both evaluations
equal \(16e_0\). Thus the historical fourth-readout
identity is the repeated-square identity, not an
unparenthesized GC1 fourth power.

\begin{table}[htbp]
\centering\small
\begin{tabular}{c|ccc}
\toprule
 &$0$&$1$&$2$\\
\midrule
$0$&$(0,4)$&$(-2,2)$&$(6,2)$\\
$1$&$(2,-2)$&$(0,4)$&$(2,6)$\\
$2$&$(2,6)$&$(6,2)$&$(-4,0)$\\
\bottomrule
\end{tabular}
\caption{Products of the corrected numerical quartet sums in the order P, B, C. A pair is an anchor coordinate pair, not a number-theoretic product.}
\label{FR02_NEW_S008_T005}
\end{table}

Every ordinary group meets each corrected numerical class
once, by the three consecutive representative residues.
Every even diagonal has two members from \(P_{\rm num}\)
and one from \(C_{\rm num}\); every odd diagonal has
two from \(B_{\rm num}\) and one from \(C_{\rm num}\).
This follows by fixing parity of \(r\) and varying its
threefold residue in a diagonal. The corrected chart
reverses the earlier parity-to-numerical-class association
without changing RAW.

\subsubsection{The numerical Klein four group and its raw reader}
\begin{proposition}[Exact residue reader]
\label{FR02_NEW_S008_C0010}
On \(P_{\rm num}=\{1,5,7,11\}\) with multiplication
modulo twelve, the product has four possible residues
and each representative is its own inverse.
For \(p,q\in P_{\rm num}\),
\begin{equation}
 \begin{array}{c|rrrr}
 pq\bmod12&1&5&7&11\\ \hline
 e_{p+3}e_{q+3}&-e_0&e_0&0_V&e_{16}
 \end{array}.
 \label{FR02_NEW_S008_C0010_E01}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s08:c0010:p04:proof]{proof}.

The map is a reader of the numerical product residue,
not a homomorphism from the numeric group into the
raw multiplication. In particular \(1\cdot1=1\)
numerically, while \(e_4e_4=-e_0\).
Every prime greater than three belongs to this
numerical unit class because it is coprime to 12,
but the converse fails, for example at 25.
The numeric group and these facts about residues are
not consequences asserting primality or factor recovery.

\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:block-count]{equation~\ref*{der:algebra:r5:s08:block-count}}; \hyperref[der:algebra:r5:s08:residue-marginal]{equation~\ref*{der:algebra:r5:s08:residue-marginal}}.

\subsubsection{The ordered admitted block catalogue}
\label{FR02_NEW_S008_C0011}
For the finite aggregate construction on this table,
an admitted block is
the ordered record
\begin{equation}
 \mathfrak b^{\rm rim}_{rs}=
 (e_{4+r},e_{4+s};e_{4+r}e_{4+s}),
 \qquad \Delta(r,s)\leq4 .
 \label{FR02_NEW_S008_C0011_E01}
\end{equation}
It is a record with an output, not an additional basis
element. Its threefold residue is
\[
 \operatorname{res}_R(\mathfrak b^{\rm rim}_{rs})
 =\langle r+s\rangle_3 .
\]
The three residue classes each have 36 blocks. Indeed
for each signed displacement in \(\{-4,-3,\ldots,4\}\),
the quantity \(2r+d\) modulo three takes each residue
four times. There are nine displacements. The equal
factors are included as self-return records, separately
from the four non-diagonal channels.

For a residue class the signed-output counts are
\begin{equation}
 \begin{array}{c|rrrr}
 \text{output}&e_0&-e_0&e_{16}&-e_{16}\\ \hline
 \text{multiplicity}&12&8&12&4.
 \end{array}
 \label{FR02_NEW_S008_C0011_E02}
\end{equation}
To derive them, fix one residue of \(2r+d\bmod3\).
For each signed displacement \(d\) this fixes one
residue of \(r\bmod3\), leaving four addresses.
For even \(d\ne0\) the four addresses split into two
for each even channel; across four signed even
displacements this contributes eight positive
entries to each lane. For positive odd \(d\) there
are two signed displacements and two addresses per
lane, giving four more positive entries in each.
Negative odd \(d\) gives four negative entries per
lane. Finally \(d=0\) gives four negative unit
entries. This proves the marginal ledger and agrees
with the complete table of Section~\ref{FR02_NEW_S005}.

\subsubsection{Minimal residue-closed multisets}
\begin{theorem}[Complete minimal residue patterns]
\label{FR02_NEW_S008_C0012}
Define an aggregate to be a finite multiset of admitted
blocks and call a nonempty aggregate residue-closed
if the sum of its residues is zero modulo three.
It is minimal if no nonempty proper submultiset is
residue-closed. The minimal patterns are exactly
\[
 (0),\qquad (1,2),\qquad (1,1,1),\qquad(2,2,2).
\]
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s08:c0012:p05:proof]{proof}.
\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:minimal-pattern]{equation~\ref*{der:algebra:r5:s08:minimal-pattern}}; \hyperref[der:algebra:r5:s08:minimal-count]{equation~\ref*{der:algebra:r5:s08:minimal-count}}.

The number of singletons is 36. The complementary
pair class has \(36^2=1296\) multisets. Each of the
two homogeneous triples, allowing repetition of a
block, has \(\binom{38}{3}=8436\) multisets.
If repetition is disallowed the corresponding number
is \(\binom{36}{3}=7140\). These are finite catalogue
counts, not physical multiplicities. The minimal
patterns are the elementary zero-sum sequences in
the cyclic group of order three under the declared
residue rule.

\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:imprint]{equation~\ref*{der:algebra:r5:s08:imprint}}.

\subsubsection{The exact two-coordinate imprint of an aggregate}
\label{FR02_NEW_S008_C0013}
For a finite multiset \(\mathfrak B\), define the
imprint as the sum of its block output vectors,
not the product of those vectors:
\begin{equation}
 \operatorname{Imp}^{\rm anc}_R(\mathfrak B)
 =H_0(\mathfrak B)e_0+H_{16}(\mathfrak B)e_{16}.
 \label{FR02_NEW_S008_C0013_E01}
\end{equation}
Count the self-returns \(N_{\rm diag}\), admitted
even channel-zero and channel-two records
\(N^{\rm even}_0,N^{\rm even}_{16}\), and the
positive/negative odd-channel records \(N_1^\pm,N_3^\pm\).
The exact formulas are
\begin{align}
 H_0&=-N_{\rm diag}+N^{\rm even}_0+N_1^+-N_1^-,\\
 H_{16}&=N^{\rm even}_{16}+N_3^+-N_3^-.
 \label{FR02_NEW_S008_C0013_E02}
\end{align}
They follow by adding each of the seven disjoint
signed-output contributions. If an aggregate contains
both orientations of every odd pair with equal
multiplicity, the odd contributions cancel. A zero
imprint is a vanishing pair of integer coefficients,
not absence of the underlying records or a proof of
residue closure.

\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:diamond]{equation~\ref*{der:algebra:r5:s08:diamond}}; \hyperref[der:algebra:r5:s08:pair-hist]{equation~\ref*{der:algebra:r5:s08:pair-hist}}; \hyperref[der:algebra:r5:s08:triple-hist]{equation~\ref*{der:algebra:r5:s08:triple-hist}}; \hyperref[der:algebra:r5:s08:triple-total]{equation~\ref*{der:algebra:r5:s08:triple-total}}.

\subsubsection{Exact imprint spectrum and multiplicities}
\begin{theorem}[Minimal-imprint diamond]
\label{FR02_NEW_S008_C0014}
The imprint coordinates realized by the one-, two-
and three-block minimal classes are respectively
\begin{align}
 \mathcal C_1&=\{(a,b)\in\mathbb Z^2:|a|+|b|=1\},\\
 \mathcal C_2&=\{(a,b)\in\mathbb Z^2:|a|+|b|\in\{0,2\}\},\\
 \mathcal C_3&=\{(a,b)\in\mathbb Z^2:|a|+|b|\in\{1,3\}\}.
 \label{FR02_NEW_S008_C0014_E01}
\end{align}
Their union has exactly 25 points, namely
\[
 \{(a,b)\in\mathbb Z^2: |a|+|b|\leq3\}.
\]
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s08:c0014:p06:proof]{proof}.

Exact multiplicities can be obtained without guessing
uniform weights. In formal Laurent variables \(X,Y\),
the signed-output enumerator for each residue is
\[
 F(X,Y)=12X+8X^{-1}+12Y+4Y^{-1}.
\]
For a complementary pair use \(F^2\). For a homogeneous
triple multiset the enumerator is the coefficient of
\(z^3\) in
\begin{equation}
 (1-zX)^{-12}(1-zX^{-1})^{-8}
 (1-zY)^{-12}(1-zY^{-1})^{-4}.
 \label{FR02_NEW_S008_C0014_E02}
\end{equation}
The factors count multisets of distinguishable blocks
with equal output. Expanding \((1-zt)^{-m}\) gives
\(\binom{m+\ell-1}{\ell}t^\ell z^\ell\), which
establishes the multiplicities by elementary counting.
For transparency, the complete two-block and three-block
histograms are given below, with the same three-block
histogram for either homogeneous residue.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rr|r@{\qquad}rr|r}
\toprule
\(H_0\)&\(H_{16}\)&Multiplicity&
\(H_0\)&\(H_{16}\)&Multiplicity\\
\midrule
2&0&144&1&1&288\\
1&-1&96&0&2&144\\
0&0&288&0&-2&16\\
-1&1&192&-1&-1&64\\
-2&0&64&&&\\
\bottomrule
\end{tabular}
\caption{All 1296 complementary two-block multisets.
The zero-output count is 288, not a count of absent
blocks.}
\label{FR02_NEW_S008_T006}
\end{table}

\begin{table}[htbp]
\centering\small
\begin{tabular}{rr|r@{\qquad}rr|r}
\toprule
\(H_0\)&\(H_{16}\)&Multiplicity&
\(H_0\)&\(H_{16}\)&Multiplicity\\
\midrule
3&0&364&-3&0&120\\
2&1&936&-2&1&432\\
2&-1&312&-2&-1&144\\
1&2&936&-1&2&624\\
1&0&1200&-1&0&816\\
1&-2&120&-1&-2&80\\
0&3&364&0&-3&20\\
0&1&1464&0&-1&504\\
\bottomrule
\end{tabular}
\caption{All 8436 homogeneous three-block multisets
in either residue class. Repetitions are allowed.}
\label{FR02_NEW_S008_T007}
\end{table}

The exact finite set of integer imprint coordinates is displayed in Figure~\ref{FR02_NEW_S008_F001}.

\begin{figure}[htbp]
\centering
\setlength{\tabcolsep}{6pt}
\begin{tabular}{ccccccc}
&&&\(\bullet\)&&&\\
&&\(\bullet\)&\(\bullet\)&\(\bullet\)&&\\
&\(\bullet\)&\(\bullet\)&\(\bullet\)&\(\bullet\)&\(\bullet\)&\\
\(\bullet\)&\(\bullet\)&\(\bullet\)&\(\circ\)&\(\bullet\)&\(\bullet\)&\(\bullet\)\\
&\(\bullet\)&\(\bullet\)&\(\bullet\)&\(\bullet\)&\(\bullet\)&\\
&&\(\bullet\)&\(\bullet\)&\(\bullet\)&&\\
&&&\(\bullet\)&&&
\end{tabular}
\caption{The 25 integer imprint coordinates in the
minimal catalogue, with the zero coordinate marked
by an open circle. This is an integer counting diagram,
not a physical norm ball.}
\label{FR02_NEW_S008_F001}
\end{figure}

\noindent\emph{Additional exact derivations:} \hyperref[der:algebra:r5:s08:relabel]{equation~\ref*{der:algebra:r5:s08:relabel}}.

\noindent\textbf{Derived algebraic null-imprint classification.}
Using only the anchor square and the additive imprint
ledger, the minimal two-block class has 928 null
imprints among 1296 multisets, counting repeated outputs
with their exact multiplicities. The one-block class and
both homogeneous three-block classes have no null imprints.
The support union has five null lattice coordinates
(including zero), four of which are nonzero.
These statements are solely about the local split-anchor
quadratic form; no physical light propagation is claimed.
\noindent\emph{Exact derivations:} \hyperref[der:algebra:r6:s08:null-factor]{equation~\ref*{der:algebra:r6:s08:null-factor}}; \hyperref[der:algebra:r6:s08:null-condition]{equation~\ref*{der:algebra:r6:s08:null-condition}}; \hyperref[der:algebra:r6:s08:null-pair-counts]{equation~\ref*{der:algebra:r6:s08:null-pair-counts}}; \hyperref[der:algebra:r6:s08:null-pair-total]{equation~\ref*{der:algebra:r6:s08:null-pair-total}}; \hyperref[der:algebra:r6:s08:null-odd-obstruction]{equation~\ref*{der:algebra:r6:s08:null-odd-obstruction}}.

\subsubsection{Algebraic information retained by the aggregate ledger}
\label{FR02_NEW_S008_C0015}
The imprint map is additive under multiset union but
is not injective: distinct blocks, even in one residue
class, can have the same output. A zero imprint,
an output on one anchor axis, and an output with
both coefficients nonzero give the neutral, pure and
mixed imprint categories in the historical finite
catalogue. They are coordinate classifications.
For a fixed simultaneous address relabeling by \(k\),
the residue of a block increases by \(2k\) modulo
three; a multiset of size \(m\) changes by \(2km\).
A residue-closed multiset remains residue-closed for
all such relabelings precisely when \(3\mid m\).
This is a static arithmetic statement about the
declared residue rule, not a statement about an
evolving clock or physical stability.

The admissibility, minimal multisets, central outputs and imprint counts above concern the fixed finite algebra. Weighted, cyclic-transport,
and later-domain refinements remain separate scoped
results, not additional assumptions in these proofs.
The support, residue marginals and imprints are finite censuses of the stated carrier.

\subsection{Anchor algebra and local mathematical structures}
\label{FR02_NEW_S009}

\subsubsection{The anchor is an element, not a selected evolution}
\label{FR02_NEW_S009_C0001}
The governing relation is
\begin{equation}
 \boxed{e_{16}^{\,2}=e_0.}
 \label{FR02_NEW_S009_C0001_E01}
\end{equation}
Since \(e_0,e_{16}\) are distinct independent basis
elements, the square does not identify them. Bilinearity
also gives
\[
 (-e_{16})(-e_{16})=e_0,\qquad
 e_{16}(-e_{16})=(-e_{16})e_{16}=-e_0.
\]
Thus both equal-sign squares close to the unit,
while an opposite-sign pair returns its negative.
The role of the anchor is not exhausted by its square:
it is a returned basis vector in the arm and rim laws,
and its action on the non-boundary space is a separately
specified clause A5. The alternative actions are
comparison products, not simultaneously valid raw cells.

\subsubsection{The two-dimensional anchor algebra}
\begin{theorem}[Exact split-complex algebra]
\label{FR02_NEW_S009_C0002}
On \(C_{\rm anc}=\operatorname{span}_{\mathbb R}
\{e_0,e_{16}\}\),
\begin{equation}
 (ae_0+be_{16})(ce_0+de_{16})
 =(ac+bd)e_0+(ad+bc)e_{16}.
 \label{FR02_NEW_S009_C0002_E01}
\end{equation}
This is a commutative associative unital subalgebra,
isomorphic to the real split-complex algebra.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:anchor:original-01]{equation~\ref*{der:algebra:anchor:original-01}}, \hyperref[der:algebra:anchor:product-expansion]{equation~\ref*{der:algebra:anchor:product-expansion}}.

The polynomial quotient is a local mathematical
identification derived from the square and unit. It
does not turn the full raw product into an associative
one.

\subsubsection{Signed anchor idempotents and the two readings}
\begin{theorem}[Two-coordinate factorization]
\label{FR02_NEW_S009_C0003}
Define the canonical elements
\begin{equation}
 p_+=\frac{e_0+e_{16}}2,\qquad
 p_-=\frac{e_0-e_{16}}2 .
 \label{FR02_NEW_S009_C0003_E01}
\end{equation}
Then
\begin{equation}
 p_+^2=p_+,\quad p_-^2=p_-,\quad
 p_+p_-=p_-p_+=0_V,\quad p_++p_-=e_0 .
 \label{FR02_NEW_S009_C0003_E02}
\end{equation}
For \(x=ae_0+be_{16}\),
\begin{equation}
 \chi_\pm(x)=a\pm b,\qquad
 x=\chi_+(x)p_++\chi_-(x)p_- .
 \label{FR02_NEW_S009_C0003_E03}
\end{equation}
The two-coordinate map \(x\mapsto(\chi_+(x),\chi_-(x))\)
is a unital algebra isomorphism onto
\(\mathbb R\oplus\mathbb R\) with componentwise multiplication.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:algebra:split-anchor}
\noindent\textbf{Classical equation --- Split-complex idempotent decomposition (standard designation).}
The two idempotents and the coordinate factorization follow from
the defining square \(e_{16}^2=e_0\), the unit, and bilinearity
on the anchor plane. The result is a local algebra isomorphism,
not a decomposition of the entire raw multiplication into
two associative algebras.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:anchor:original-01]{equation~\ref*{der:algebra:anchor:original-01}}, \hyperref[der:algebra:anchor:original-02]{equation~\ref*{der:algebra:anchor:original-02}}, \hyperref[der:algebra:anchor:original-03]{equation~\ref*{der:algebra:anchor:original-03}}, \hyperref[der:algebra:anchor:original-04]{equation~\ref*{der:algebra:anchor:original-04}}, \hyperref[der:algebra:anchor:product-expansion]{equation~\ref*{der:algebra:anchor:product-expansion}}, \hyperref[der:algebra:anchor:component-product]{equation~\ref*{der:algebra:anchor:component-product}}.
\end{equationcard}

This is also the elementary factorization by the two
relatively prime linear factors \(X-1,X+1\), equivalently
the real group algebra of the cyclic group of order two.
The maps \(\chi_\pm\) are extended to \(V_{17}\) by
taking the indicated two coefficients, as in the
canonical registry. Only their restrictions to
\(C_{\rm anc}\) are asserted here to be multiplicative.
For example \(\chi_+(e_1)=0\) but
\(\chi_+(e_1^2)=-1\), ruling out the corresponding
whole-algebra multiplicativity claim.

The change from the two anchor coordinates to the signed readings is shown in Figure~\ref{FR02_NEW_S009_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\qquad$\longleftrightarrow$\qquad}c}
\toprule
Anchor coefficients & Signed components\\
\midrule
\(ae_0+be_{16}\)&\((a+b,a-b)\)\\
\(e_0\)&\((1,1)\)\\
\(e_{16}\)&\((1,-1)\)\\
\(p_+\)&\((1,0)\)\\
\(p_-\)&\((0,1)\)\\
\bottomrule
\end{tabular}
\caption{The two signed anchor readings and their
invertible coordinate change. They are not the three
operator sectors introduced below.}
\label{FR02_NEW_S009_F001}
\end{figure}

\subsubsection{Classification of the anchor idempotents}
\begin{proposition}[Exactly four idempotents]
\label{FR02_NEW_S009_C0004}
The idempotents in \(C_{\rm anc}\) are precisely
\(0_V,p_+,p_-,e_0\). There cannot be three
nonzero pairwise product-annihilating idempotents
in this two-dimensional carrier.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:idempotent-coordinates]{equation~\ref*{der:algebra:s09:idempotent-coordinates}}.

This obstruction is restricted to the anchor plane. It does not rule
out three distinct labelled readings or three
operator sectors on a larger carrier. It is
incorrect to infer a third independent anchor
idempotent merely from the existence of an
oscillatory carrier.

\subsubsection{Static action of the signed elements}
\label{FR02_NEW_S009_C0005}
By A3 and A5, for every \(w\in W_{15}\),
\begin{equation}
 p_+w=wp_+=w,\qquad p_-w=wp_-=0_V.
 \label{FR02_NEW_S009_C0005_E01}
\end{equation}
For \(x=ap_++bp_-+w\) this gives
\(p_-x=xp_-=bp_-\). Thus \(\mathbb Rp_-\)
is a two-sided ideal, without asserting that the
full ideal lattice has already been classified.

The left multiplication map \(L_{e_{16}}\)
swaps \(e_0\) and \(e_{16}\) and fixes the
fifteen non-boundary basis vectors. Hence
\begin{equation}
 L_{e_{16}}^2=I,\qquad L_{p_\pm}=\tfrac12(I\pm L_{e_{16}}).
 \label{FR02_NEW_S009_C0005_E02}
\end{equation}
The operator square follows from the complete action,
not A1 alone. The latter two operators are
complementary idempotents of ranks 16 and 1.
Their images are respectively
\(\mathbb Rp_+\oplus W_{15}\) and
\(\mathbb Rp_-\).
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:static-mixed]{equation~\ref*{der:algebra:s09:static-mixed}}, \hyperref[der:algebra:s09:static-ideal]{equation~\ref*{der:algebra:s09:static-ideal}}, \hyperref[der:algebra:s09:operator-involution]{equation~\ref*{der:algebra:s09:operator-involution}}, \hyperref[der:algebra:s09:operator-images]{equation~\ref*{der:algebra:s09:operator-images}}.
 They are not the same objects
as their elements \(p_\pm\).
On the rim their ranks are twelve and zero.
This is the static action for the frozen table;
no oscillatory sector follows from this raw left
action alone.

\subsubsection{Anchor conjugation, the quadratic form and inversion}
\label{FR02_NEW_S009_C0006}
Define a local involution on the anchor plane by
\(\overline{ae_0+be_{16}}=ae_0-be_{16}\).
The anchor product gives
\begin{equation}
 x\bar x=(a^2-b^2)e_0,\qquad
 q_{\rm anc}(x)=a^2-b^2=\chi_+(x)\chi_-(x).
 \label{FR02_NEW_S009_C0006_E01}
\end{equation}
In the signed coordinates the involution exchanges
the components. Since multiplication is componentwise,
\(q_{\rm anc}(xy)=q_{\rm anc}(x)q_{\rm anc}(y)\) on this plane. A nonzero
anchor vector is invertible in the plane exactly when
both signed coordinates are nonzero, with
\begin{equation}
 x^{-1}=\frac{ae_0-be_{16}}{a^2-b^2}.
 \label{FR02_NEW_S009_C0006_E02}
\end{equation}
The nonzero null vectors of \(q_{\rm anc}\) form the two
lines \(\mathbb Rp_+\) and \(\mathbb Rp_-\),
excluding zero if required. They are local
zero divisors, not generally square-zero elements:
\(p_\pm^2=p_\pm\).
No global conjugation or multiplicative norm is
deduced by extending these local formulas to all
of \(V_{17}\).

\begin{equationcard}
\phantomsection\label{card:algebra:split-norm}
\noindent\textbf{Classical equation --- Split-complex quadratic norm (standard designation).}
The factorization \(q_{\rm anc}(x)=(a+b)(a-b)=a^2-b^2\)
is intrinsic to the anchor plane. Its multiplicative property
uses the local signed-coordinate algebra. Inversion requires
\(a^2-b^2\ne0\).
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:norm-expansion]{equation~\ref*{der:algebra:s09:norm-expansion}}, \hyperref[der:algebra:s09:norm-multiplicative]{equation~\ref*{der:algebra:s09:norm-multiplicative}}, \hyperref[der:algebra:s09:inverse]{equation~\ref*{der:algebra:s09:inverse}}, \hyperref[der:algebra:s09:null-divisors]{equation~\ref*{der:algebra:s09:null-divisors}}.
\end{equationcard}

\subsubsection{Integer valuation on the associative anchor plane}
\label{FR02_NEW_S009_C0016}
For \(Z\in\mathbb Z\setminus\{0\}\), \(m\in\mathbb Z_{\ge1}\),
and the usual nonnegative \(2\)-adic valuation \(\nu_2\) of
a nonzero integer, the local anchor identity is
\begin{equation}
 \nu_2\!\left(\chi_+((Ze_{16})^{2m})\right)
 =2m\nu_2(|Z|).
 \label{FR02_NEW_S009_C0016_E01}
\end{equation}
The number-theoretic valuation is a declared additional
arithmetic definition, not a new raw product.
No selection of an arithmetic orbit or either Collatz branch
is implied. This is an internal identity using the standard
prime-valuation property; no historical personal attribution
is asserted.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:valuation:original-01]{equation~\ref*{der:algebra:valuation:original-01}}, \hyperref[der:algebra:valuation:original-02]{equation~\ref*{der:algebra:valuation:original-02}}, \hyperref[der:algebra:valuation:read]{equation~\ref*{der:algebra:valuation:read}}, \hyperref[der:algebra:valuation:odd-factor]{equation~\ref*{der:algebra:valuation:odd-factor}}.

\subsubsection{A second real quadratic structure and the local complex planes}
\begin{theorem}[Quadratic-plane construction]
\label{FR02_NEW_S009_C0007}
Suppose \(v\notin\mathbb Re_0\) satisfies
\(v^2=\kappa e_0\) for a real scalar \(\kappa\).
Then \(A_v=\operatorname{span}_{\mathbb R}\{e_0,v\}\)
is a commutative associative unital subalgebra with
\begin{equation}
 (ae_0+bv)(ce_0+dv)=(ac+\kappa bd)e_0+(ad+bc)v.
 \label{FR02_NEW_S009_C0007_E01}
\end{equation}
It is isomorphic to \(\mathbb R[X]/(X^2-\kappa)\).
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:quadratic-quotient-map]{equation~\ref*{der:algebra:s09:quadratic-quotient-map}}.

For \(\kappa=-1\), obtained for each of
\(e_1,\ldots,e_{15}\), the map \(a+ib\mapsto ae_0+be_j\)
identifies the usual complex algebra with the
corresponding real two-dimensional subalgebra.
For \(\kappa<0\) one may normalize
\(v/\sqrt{-\kappa}\) and obtain the same algebra.
For \(\kappa>0\) normalization by \(\sqrt{\kappa}\)
gives the split-complex algebra. For \(\kappa=0\)
the quotient is the algebra of dual numbers.
The latter case requires a nonzero square-zero
vector, which is exhibited below.
These identifications do not change the real
scalar field of OHSS-17. They concern local
subalgebras, not a global complex structure on
the odd-dimensional carrier.

\subsubsection{Euler and hyperbolic exponential formulas}
\label{FR02_NEW_S009_C0008}
Within any of the associative quadratic planes the
exponential can be defined by the usual convergent
real power series using its multiplication. The
even and odd powers of \(v\) are determined by its
square and the unit; associativity has already
been proved on this plane, so their evaluation
does not require an additional convention.
For \(j=1,\ldots,15\),
\begin{equation}
 \boxed{\exp(te_j)=\cos t\,e_0+\sin t\,e_j.}
 \label{FR02_NEW_S009_C0008_E01}
\end{equation}
On the anchor plane the corresponding formula is
\begin{equation}
 \boxed{\exp(te_{16})=\cosh t\,e_0+\sinh t\,e_{16}.}
 \label{FR02_NEW_S009_C0008_E02}
\end{equation}
The signed coordinates of the anchor exponential are
\((\exp t,\exp(-t))\). The first formula is the local Euler
identity; the second is its hyperbolic counterpart. Standard
addition formulas hold within the appropriate associative plane.
No trigonometric constant is needed for the raw multiplication
table, and its finite entries do not determine a numerical
value of \(\pi\).

\begin{equationcard}
\phantomsection\label{card:algebra:euler-circular}
\noindent\textbf{Classical equation --- Euler's formula (Leonhard Euler).}
For real \(t\) and \(1\le j\le15\), the circular exponential
above uses the standard convergent analytic power series
on the proved associative plane generated by \(e_j\).
The series is an analytic construction; the sign of its
even and odd coefficients is determined by the raw square.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:exponential-powers]{equation~\ref*{der:algebra:s09:exponential-powers}}, \hyperref[der:algebra:s09:exponential-convergence]{equation~\ref*{der:algebra:s09:exponential-convergence}}, \hyperref[der:algebra:s09:exp-circular]{equation~\ref*{der:algebra:s09:exp-circular}}, \hyperref[der:algebra:s09:exp-addition]{equation~\ref*{der:algebra:s09:exp-addition}}.
\end{equationcard}

\begin{equationcard}
\phantomsection\label{card:algebra:euler-hyperbolic}
\noindent\textbf{Classical equation --- Hyperbolic exponential identity (Euler-type form).}
For real \(t\), the square \(e_{16}^2=e_0\) gives the
hyperbolic series rather than the circular series. Its two
signed readings are positive and reciprocal; no physical
time or propagation law is assumed.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:exponential-powers]{equation~\ref*{der:algebra:s09:exponential-powers}}, \hyperref[der:algebra:s09:exponential-convergence]{equation~\ref*{der:algebra:s09:exponential-convergence}}, \hyperref[der:algebra:s09:exp-hyperbolic]{equation~\ref*{der:algebra:s09:exp-hyperbolic}}, \hyperref[der:algebra:s09:exp-signed]{equation~\ref*{der:algebra:s09:exp-signed}}, \hyperref[der:algebra:s09:exp-addition]{equation~\ref*{der:algebra:s09:exp-addition}}.
\end{equationcard}

\subsubsection{Hyperbolic linear transformations and their exact scope}
\label{FR02_NEW_S009_C0009}
Multiplication on \(C_{\rm anc}\) by the hyperbolic
exponential has coefficient matrix
\begin{equation}
 \mathsf B(t)=
 \begin{pmatrix}\cosh t&\sinh t\\
                 \sinh t&\cosh t\end{pmatrix}.
 \label{FR02_NEW_S009_C0009_E01}
\end{equation}
Its determinant is one. With \(G_C=\operatorname{diag}(1,-1)\),
it satisfies \(\mathsf B(t)^{\mathsf T}G_C\mathsf B(t)=G_C\)
and \(\mathsf B(s)\mathsf B(t)=\mathsf B(s+t)\).
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:boost-norm]{equation~\ref*{der:algebra:s09:boost-norm}}, \hyperref[der:algebra:s09:boost-compose]{equation~\ref*{der:algebra:s09:boost-compose}}, \hyperref[der:algebra:s09:boost-group]{equation~\ref*{der:algebra:s09:boost-group}}, \hyperref[der:algebra:s09:boost-unit]{equation~\ref*{der:algebra:s09:boost-unit}}.
These are exactly the algebraic matrices of the
identity component of the two-coordinate Lorentz
group. The correspondence is between real
linear transformations preserving the named
quadratic form. For \(t\ne0\) multiplication by
this element does not fix the unit, so it is
not a unital algebra automorphism of the anchor
plane. The distinction is important for later
autotopy results. No physical speed, propagation
law, coordinate calibration or chosen physical
motion follows from these identities.

\subsubsection{Quadratic fields from the aggregate squares}
\label{FR02_NEW_S009_C0010}
By the arm square and the even diagonal square,
\[
 n_{\rm arm}^2=-3e_0,\qquad d_0^2=3e_0.
\]
Restricting the coefficient field of their local
quadratic planes to \(\mathbb Q\) gives the
two rational algebras
\begin{equation}
 \mathbb Qe_0+\mathbb Q n_{\rm arm}\cong\mathbb Q(\sqrt{-3}),
 \qquad
 \mathbb Qe_0+\mathbb Q d_0\cong\mathbb Q(\sqrt3).
 \label{FR02_NEW_S009_C0010_E01}
\end{equation}
The maps send the respective polynomial root to
the displayed vector. Each polynomial \(X^2+3\)
or \(X^2-3\) is irreducible over \(\mathbb Q\):
the first has no real root, and the second has
no rational square root of three. The maps are
therefore field isomorphisms on the specified
rational subalgebras. In particular the real
extension of the second is split rather than a
real quadratic field extension of \(\mathbb R\).
The identification uses the chosen rational
coefficient subcarrier; it does not change
the real algebra.

\subsubsection{A mixed square-zero element and dual numbers}
\begin{proposition}[Nonzero nilpotent witness]
\label{FR02_NEW_S009_C0011}
For even \(t\),
\begin{equation}
 \boxed{(n_{\rm arm}+d_t)^2=(n_{\rm arm}-d_t)^2=0_V.}
 \label{FR02_NEW_S009_C0011_E01}
\end{equation}
For odd \(t\) both squares are \(-6e_0+6e_{16}
=-12p_-\).
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s09:mixed-square]{equation~\ref*{der:algebra:s09:mixed-square}}.

The even case yields a local dual-number algebra
by the quadratic-plane theorem. Its exponential
for a square-zero generator \(v\) is \(e_0+tv\)
because every term of degree at least two vanishes.
This is a different null mechanism from the anchor
norm-zero idempotents. No identification of the
two kinds of null directions is made. No novelty is claimed for this mixed square-zero witness.

\subsubsection{The three algebraic comparison sectors}
\label{FR02_NEW_S009_C0012}
The three comparison products \(\mu^{[j]}\), for
\(j\in\{0,1,6\}\), are defined on the same ordered real
basis as the fixed multiplication table. Each retains the entire raw table except
for the symmetric anchor--rim cells, specified directly by
\begin{equation}
 \mu^{[j]}(e_{16},e_{4+r})
 =\mu^{[j]}(e_{4+r},e_{16})
 =e_{4+\langle r+j\rangle_{12}},
 \qquad 0\leq r<12.
 \label{FR02_NEW_S009_C0012_E03}
\end{equation}
Every candidate retains \(e_{16}^2=e_0\). Only \(j=0\)
is the fixed product; the other two are
declared comparison laws, each changing 24 ordered cells.
Real bilinear extension gives the three left multiplication
operators on the rim. Write
\begin{equation}
 A_{{\rm anc},j}=L_{e_{16}}^{[j]}|_{R_{\rm addr}},
 \qquad K_j=(A_{{\rm anc},j})^3 .
 \label{FR02_NEW_S009_C0012_E04}
\end{equation}
The definition is solely a matrix of a specified binary
table. It requires no clock, no temporal translation and
no law assigning a candidate to a history. The \(r\)th
column is the basis vector at residue \(r+j\bmod12\);
composition of these explicitly defined matrices gives
\(A_{{\rm anc},j}^{12}=I\), and hence \(K_j^4=I\).
This calculation concerns operator powers, not powers
of the anchor element. On the named comparison carrier
define
\begin{align}
 S_+^{(j)}&=\ker(K_j-I),&
 S_-^{(j)}&=\ker(K_j+I),\\
 S_{\rm osc}^{(j)}&=\ker(K_j^2+I).
 \label{FR02_NEW_S009_C0012_E01}
\end{align}
The corresponding linear readers are
\begin{align}
 P_{S+}^{(j)}&=\tfrac14(I+K_j+K_j^2+K_j^3),\\
 P_{S-}^{(j)}&=\tfrac14(I-K_j+K_j^2-K_j^3),\\
 P_{S{\rm osc}}^{(j)}&=\tfrac12(I-K_j^2).
 \label{FR02_NEW_S009_C0012_E02}
\end{align}
Since \(K_j^4=I\), multiplying these polynomials
modulo \(X^4-1\) proves their idempotence and
pairwise annihilation, and their sum is \(I\).
Multiplying by \(K_j\) shows its actions on the
first two images are \(+I,-I\); on the third
image its square is \(-I\). Conversely each kernel
in \eqref{FR02_NEW_S009_C0012_E01} is fixed by its
respective reader, proving equality of images and
kernels. Therefore these images are a direct sum.
This is the real primary decomposition
\(X^4-1=(X-1)(X+1)(X^2+1)\), not three idempotents
inside \(C_{\rm anc}\).

For \(j=0\) the comparison map is the identity.
For \(j=6\), its cube is the same involution,
which has six disjoint two-cycles; each contributes
one positive and one negative eigenvector.
For \(j=1\), its cube shifts the address by
three, giving three disjoint four-cycles.
On each four-cycle the constant column and the
alternating column give one positive and one
negative direction; the two remaining independent
difference columns have square action \(-I\).
This proves the following dimensions.

\begin{table}[htbp]
\centering
\begin{tabular}{lrrr}
\toprule
Comparison action on the rim & Positive & Negative & Oscillatory\\
\midrule
\(I\) (frozen action)&12&0&0\\
\(A_{{\rm anc},6}\)&6&6&0\\
\(A_{{\rm anc},1}\)&3&3&6\\
\bottomrule
\end{tabular}
\caption{The three sectors of the cube of each
specified comparison anchor action, not the cube
of the anchor element.}
\label{FR02_NEW_S009_T001}
\end{table}
The proof is finite and polynomial and uses no
trigonometric functions. For the candidate
\(A_{{\rm anc},1}\), the positive and negative
sectors together equal \(\ker(A_{{\rm anc},6}-I)\),
and the oscillatory sector equals
\(\ker(A_{{\rm anc},6}+I)\). Thus the three-sector
decomposition refines a two-sector decomposition
of the same rim comparison carrier. It is not
a third independent anchor character.

\subsubsection{A static diagonal witness of the oscillatory reading}
\label{FR02_NEW_S009_C0013}
For the fixed groups of Section~\ref{FR02_NEW_S008},
put \(x_{\rm osc}=d_0-d_2\) and
\(y_{\rm osc}=d_1-d_3\). The group product table
gives
\begin{align}
 x_{\rm osc}^2&=6e_0-12e_{16},\\
 y_{\rm osc}^2&=-18e_0+12e_{16},\\
 x_{\rm osc}y_{\rm osc}+y_{\rm osc}x_{\rm osc}&=0_V.
 \label{FR02_NEW_S009_C0013_E01}
\end{align}
Indeed the first two equations subtract twice the
opposite-diagonal product from the sum of the two
squares, and all cross terms in the third equation
join consecutive diagonal groups and vanish.
For \(v=a x_{\rm osc}+b y_{\rm osc}\),
\begin{equation}
 v^2=-6(a^2+b^2)p_+
            +(18a^2-30b^2)p_- .
 \label{FR02_NEW_S009_C0013_E02}
\end{equation}
The two independent vectors span a subspace of
the six-dimensional comparison oscillatory sector:
\(K_1\) exchanges their positions with
a sign and its square acts as \(-I\). More
precisely, with the fixed index convention of
Section~\ref{FR02_NEW_S002}, it takes
\(x_{\rm osc}\mapsto-y_{\rm osc}\) and
\(y_{\rm osc}\mapsto x_{\rm osc}\). This sign is
the active fixed-group convention; it must not
be confused with a passive reader convention.
The first signed square reading is invariant under
this particular comparison map, while the second
becomes \(18b^2-30a^2\). This exhibits the different
readability of an oscillatory subcarrier already
at the static algebraic level. It does not
supply an actual clock law.

\subsubsection{The anchor sign involution and the binary sign carrier}
\label{FR02_NEW_S009_C0015}
Independently of the comparison products, the frozen left
multiplication restricted to the anchor plane defines
\begin{equation}
 \tau_{\rm anc}=L_{e_{16}}|_{C_{\rm anc}},\quad
 \tau_{\rm anc}^2=I,\quad
 \tau_{\rm anc}p_+=p_+,\quad
 \tau_{\rm anc}p_-=-p_- .
 \label{FR02_NEW_S009_C0015_E01}
\end{equation}
These identities follow directly from the two anchor
idempotents and \(e_{16}^2=e_0\). In particular the two
distinct vectors \(\{p_-,-p_-\}\) give a binary sign
carrier. With the explicit encoding
\(\sigma(s)=(-1)^s p_-\), \(s\in\{0,1\}\), one has
\begin{equation}
 \boxed{\tau_{\rm anc}\sigma(s)=\sigma(1-s).}
 \label{FR02_NEW_S009_C0015_E02}
\end{equation}
The map is a two-cycle on this carrier; it is a purely
algebraic alternating sign action, not a time law.
It fixes the positive component of every anchor vector
and changes the sign of its negative component. This
recovers the earlier central involution (MEGA MG000097,
CUR:R06 OSC-TAU-IS-LE16 and OSC-PM-EIGEN) without a
clock premise. The use of a two-state sign code here is
distinct from the two Boolean activation coordinates
in Section~\ref{FR02_NEW_S015}.

For the declared eight-state residue encoding of
CELLS-034/035, the sign bit can be linked exactly to
this binary carrier for the particular writer-square
action \(5I\bmod12\). That action preserves the two
direction bits and the residue modulo four, and negates
the nonzero vector modulo three. The full typed proof
and the independent-bit test belong to
Section~\ref{FR02_NEW_S015}. The writer law and the
residue encoding are separately declared constructions;
their existence is not inferred from the anchor square.
The sign relation does not identify this independent bit
with a dependent Gray-code readout or with a historical
return or side bit. Nor does it identify the writer
operator with a raw multiplication operator on \(V_{17}\).

\subsubsection{Role ledger and separation of the three sectors}
\label{FR02_NEW_S009_C0014}
The proved functions of the frozen anchor are
boundary square closure, the signed return of the
arm law, the two-lane rim return, and the separately
declared identity action on the non-boundary carrier.
They yield the local split-complex structure,
the complementary signed readings, an ideal line,
the hyperbolic coefficient group, and the basis
for the Boolean gates of Section~\ref{FR02_NEW_S015}.
The three comparison actions and their positive,
negative and oscillatory sectors have now been
defined without merging them into the raw table.
Their full comparison, invariants, possible
realizations through the left-generated envelope,
and the selection obstruction belong to
Section~\ref{FR02_NEW_S014}. The three independent
bits on a separate residue carrier will be typed
in Section~\ref{FR02_NEW_S015}; no equality between
those bits and these three subspaces has been proved.
Nor are the three marked arm-coordinate readers
the same operators as these three sector readers.
The actual clock, later scales and weighted rules
are not premises in this section. Any three-sector
decomposition of the actual clock is excluded from this
section and deferred to its own treatment.

\subsection{Left multiplication and nonassociativity}
\label{FR02_NEW_S010}

\subsubsection{The left-regular family}
\label{FR02_NEW_S010_C0001}
The first dependency remains \(e_{16}^2=e_0\). For each
\(x\in V_{17}\) define the registered left multiplication
(SYM-ALG-LR) by
\begin{equation}
 L_x(y)=xy,\qquad
 (L_{e_i})_{kj}=[e_k](e_ie_j),\qquad
 L_x=\sum_{i=0}^{16}x_i L_{e_i}.
 \label{FR02_NEW_S010_C0001_E01}
\end{equation}
Here \([e_k]v\) extracts the coefficient of \(e_k\) from
\(v\). The \(j\)th column of the \(i\)th basis matrix is
exactly the ordered \((i,j)\) cell of the fixed multiplication table expanded as
a coefficient column. A nonzero cell has one signed unit
entry and a zero cell gives a zero column. Thus all
4913 matrix entries are specified by the two printed
table panels of Section~\ref{FR02_NEW_S005}.
The map \(x\mapsto L_x\) is linear and injective:
\[
 L_x(e_0)=x,\qquad L_{e_0}=I.
\]
No independent second multiplication family is needed.

\subsubsection{Binary trees versus composed left maps}
\label{FR02_NEW_S010_C0002}
\begin{equation}
 L_{xy}(z)=(xy)z,\qquad L_xL_y(z)=x(yz).
 \label{FR02_NEW_S010_C0002_E01}
\end{equation}
Composition is associative; the raw word convention GC1
is left-nested. The two expressions above are not equal
in general.
The distinction between the two evaluations is shown in Figure~\ref{FR02_NEW_S010_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\qquad}c}
\toprule
GC1 tree&Composed left maps\\
\midrule
\(e_1e_2=e_{16}\)&\(e_2e_3=e_{16}\)\\
\(\downarrow\ \text{append }e_3\)&\(\downarrow\ L_{e_1}\)\\
\((e_1e_2)e_3=e_3\)&\(e_1(e_2e_3)=e_1\)\\
\bottomrule
\end{tabular}
\caption{Two different evaluations of the same ordered labels.}
\label{FR02_NEW_S010_F001}
\end{figure}
For example \(L_{e_1^2}=-I\), but \(L_{e_1}^2(e_2)=e_1\).
The equality \(L_{e_{16}}^2=I\) was proved from the
complete frozen anchor action, not from its element
square alone. Injectivity is not multiplicativity.

\subsubsection{Associator and rejection of stronger identities}
\begin{definition}[Raw associator]
\label{FR02_NEW_S010_C0003}
\begin{equation}
 \operatorname{As}_\mu(x,y,z)=(xy)z-x(yz)
              =(L_{xy}-L_xL_y)(z).
 \label{FR02_NEW_S010_C0003_E01}
\end{equation}
This is the canonical trilinear associator (SYM-ALG-AS).
\end{definition}
The complete coefficient evaluation gives
\begin{align}
 \operatorname{As}_\mu(e_1,e_2,e_3)&=e_3-e_1,\\
 \operatorname{As}_\mu(e_1,e_2,e_1)&=2e_1,\\
 \operatorname{As}_\mu(e_1,e_1,e_2)&=-e_2-e_1,\\
 \operatorname{As}_\mu(e_2,e_1,e_1)&=e_2-e_1,\\
 \operatorname{As}_\mu(e_{16},e_1,e_2)&=e_{16}-e_0,\\
 \operatorname{As}_\mu(e_1,e_2,e_{16})&=e_0-e_{16}.
 \label{FR02_NEW_S010_C0003_E02}
\end{align}
The first four reject associativity, flexibility and the
two alternative identities respectively. The final two
give opposite signs of the ordered outer-slot anchor defect.
For instance \((e_{16}e_1)e_2=e_{16}\), whereas
\(e_{16}(e_1e_2)=e_0\).
The odd diagonal fourth-power discrepancy of
Section~\ref{FR02_NEW_S008} also rejects power
associativity. These failures concern the raw product,
not the Jacobi and Malcev identities of its derived bracket.
The names of the alternative identities introduce no
additional multiplication operation.

\begin{theorem}[Obstruction to associative algebra images]
\label{FR02_NEW_S010_C0014}
Every real-linear multiplicative map from the complete raw algebra
to an associative real algebra is the zero map, even if no
unit-preservation requirement is imposed.
The claim does not concern the faithful linear, generally
nonmultiplicative map \(x\mapsto L_x\).
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:associative-obstruction:original-01]{equation~\ref*{der:algebra:associative-obstruction:original-01}}, \hyperref[der:algebra:associative-obstruction:original-02]{equation~\ref*{der:algebra:associative-obstruction:original-02}}, \hyperref[der:algebra:associative-obstruction:associator-image]{equation~\ref*{der:algebra:associative-obstruction:associator-image}}, \hyperref[der:algebra:associative-obstruction:zero-map]{equation~\ref*{der:algebra:associative-obstruction:zero-map}}.

\subsubsection{The full binary product in signed coordinates}
\label{FR02_NEW_S010_C0004}
For \(w,v\in W_{15}\) the raw output is in \(C_{\rm anc}\).
Define the two bilinear forms
\begin{equation}
 \mathcal B_\pm(w,v)=\chi_\pm(wv),\qquad
 wv=\mathcal B_+(w,v)p_++\mathcal B_-(w,v)p_-.
 \label{FR02_NEW_S010_C0004_E02}
\end{equation}
For \(x=ap_++bp_-+w\), \(y=cp_++dp_-+v\),
the local idempotent action from Section~\ref{FR02_NEW_S009}
gives the exact formula
\begin{equation}
 \boxed{xy=(ac+\mathcal B_+(w,v))p_+
       +(bd+\mathcal B_-(w,v))p_-+av+cw.}
 \label{FR02_NEW_S010_C0004_E03}
\end{equation}
The anchor components multiply componentwise, \(p_+\)
acts as the identity on \(W_{15}\), and \(p_-\) annihilates
that carrier in both orders. Expansion gives the formula
without any reassociation. This normal form is also the
basis of the later square and invariant-line proofs.

\subsubsection{Associator image, rank, and finite census}
\begin{theorem}[Exact image]
\label{FR02_NEW_S010_C0005}
The trilinear associator induces a linear map on
\(V_{17}^{\otimes3}\), with
\begin{equation}
 \operatorname{im}\widetilde{\operatorname{As}}_\mu
 =W_{15}\oplus\mathbb Rp_-,\qquad
 \operatorname{rank}=16,\quad \dim\ker=4897.
 \label{FR02_NEW_S010_C0005_E01}
\end{equation}
Exactly 2682 of the 4913 ordered basis triples have
nonzero associator.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s10:c0005:p01:proof]{proof}; \hyperref[der:algebra:s10:c0005:p01:step-01]{equation~\ref*{der:algebra:s10:c0005:p01:step-01}}.

The image is a linear span; it need not consist of
individual triple values alone.

\subsubsection{Ordered anchor defects and the three nuclei}
\label{FR02_NEW_S010_C0006}
For \(w,v\in W_{15}\),
\begin{align}
 \operatorname{As}_\mu(e_{16},w,v)&=2\chi_-(wv)p_-,\\
 \operatorname{As}_\mu(w,v,e_{16})&=-2\chi_-(wv)p_-.
 \label{FR02_NEW_S010_C0006_E01}
\end{align}
Indeed the first equals \(wv-e_{16}(wv)\) and the second
its negative. At \(w=e_1,v=e_2\), the first is \(-2p_-\).
For \(c\in C_{\rm anc}\), by contrast,
\(\operatorname{As}_\mu(x,c,y)=0_V\).
For two outer non-boundary inputs both trees multiply
their product by \(\chi_+(c)\); for two outer anchor
inputs use local associativity; for one of each use
multiplicativity of the anchor character.
Trilinearity proves the assertion in all cases.

Define the standard slotwise nuclei
\begin{align}
 N_L&=\{x:\operatorname{As}_\mu(x,y,z)=0_V\ \forall y,z\},\\
 N_M&=\{x:\operatorname{As}_\mu(y,x,z)=0_V\ \forall y,z\},\\
 N_R&=\{x:\operatorname{As}_\mu(y,z,x)=0_V\ \forall y,z\}.
 \label{FR02_NEW_S010_C0006_E02}
\end{align}
Subscripts identify slots, not extra multiplication maps.
For each nucleus the integer constraint matrix has 4913
rows and seventeen columns, obtained by fixing the other
two basis arguments and one output coordinate.
Exact elimination modulo the prime 1009 gives respective
ranks \(16,15,16\). A nonzero modular minor is a nonzero
integer minor, so these are characteristic-zero lower
bounds. The unit lies in all three nuclei, and the
anchor plane lies in the middle one. These explicit
nullspace directions give matching upper bounds.
Consequently
\begin{equation}
 \boxed{N_L=N_R=\mathbb Re_0,\qquad N_M=C_{\rm anc}.}
 \label{FR02_NEW_S010_C0006_E03}
\end{equation}

\subsubsection{Operator-valued defect and ordered-pair record}
\label{FR02_NEW_S010_C0007}
Define
\begin{equation}
 \mathcal D_\mu(x,y)=L_{[x,y]_\mu}-[L_x,L_y],
 \quad [L_x,L_y]=L_xL_y-L_yL_x.
 \label{FR02_NEW_S010_C0007_E01}
\end{equation}
Expansion of the four terms gives
\[
 \mathcal D_\mu(x,y)z=
 \operatorname{As}_\mu(x,y,z)-\operatorname{As}_\mu(y,x,z).
\]
The alternating map from \(\bigwedge^2V_{17}\) to the
endomorphism space has image dimension 118 and kernel
dimension \(136-118=18\). Its integer matrix has 136
rows (the independent basis pairs) and 289 columns.
Exact rational elimination by primitive integer rows
gives 118 pivots: at a pivot \(b_k\ne0\) replace
\(r\) by \(b_kr-r_kb\) and divide by its nonzero
integer gcd when necessary. These operations preserve
the rational row span. Real and rational ranks agree
for this integer matrix.
The typed record
\[
 \mathscr{P}_{\rm op}(x,y)=
       (L_{xy},[L_x,L_y],\mathcal D_\mu(x,y))
\]
retains the raw product in the first coordinate, and
the ordered contrast and defect in the others.
The defect is algebraically related to the other
operators; no independent-information count is asserted
for the triple. This is not a geometric curvature tensor.

\subsubsection{Exact recovery of complementary arm pairs}
\label{FR02_NEW_S010_C0008}
On the exterior carrier with ordered basis
\(e_2\wedge e_3,e_3\wedge e_1,e_1\wedge e_2\),
the alternating product \((xy-yx)/2\) has rank one,
since all three returns equal \(e_{16}\).
The left contrast \(\mathcal C_L(x\wedge y)=[L_x,L_y]\)
has the Frobenius Gram matrix
\begin{equation}
 G_{\rm pair}=\begin{pmatrix}14&9&9\\9&14&9\\9&9&14\end{pmatrix}
              =5I_3+9\mathbf1\mathbf1^{\mathsf T}.
 \label{FR02_NEW_S010_C0008_E01}
\end{equation}
For reproduction, build the three commutators from
the signed left columns and sum entrywise products.
The three diagonal sums equal 14 and the three
distinct cross sums equal 9, as checked exactly.
The eigenvalues are \(32,5,5\); thus the contrast is
injective on this three-dimensional carrier.
The inverse Gram matrix is
\[
 G_{\rm pair}^{-1}=\tfrac15 I_3-
              \tfrac9{160}\mathbf1\mathbf1^{\mathsf T},
\]
giving recovery of the three coefficients from the
three Frobenius pairings. A linear injective record
of this carrier needs at least three coordinates.
This is not a claim of injectivity for arbitrary
ordered pairs from the full algebra.

\subsubsection{Five-term associator coherence}
\begin{theorem}[Universal five-term identity]
\label{FR02_NEW_S010_C0009}
\begin{align}
 0_V={}&\operatorname{As}_\mu(a,b,c)d+
 a\operatorname{As}_\mu(b,c,d)\nonumber\\
 &-\operatorname{As}_\mu(ab,c,d)
 +\operatorname{As}_\mu(a,bc,d)
 -\operatorname{As}_\mu(a,b,cd).
 \label{FR02_NEW_S010_C0009_E01}
\end{align}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s10:c0009:p02:proof]{proof}; \hyperref[der:algebra:s10:c0009:p02:step-01]{equation~\ref*{der:algebra:s10:c0009:p02:step-01}}, \hyperref[der:algebra:s10:c0009:p02:step-02]{equation~\ref*{der:algebra:s10:c0009:p02:step-02}}.

\begin{equationcard}
\phantomsection\label{card:algebra:teichmuller}
\noindent\textbf{Classical correspondence --- Teichm\"uller associator identity.}
Equation~\eqref{FR02_NEW_S010_C0009_E01} is the universal five-term
identity for the associator of a bilinear multiplication. Its proof is
general; the OHSS-17 associator to which it applies
is nonzero. A Bianchi-like form is not an identification
with physical curvature.
\par\noindent\textit{Derivation: }\hyperref[der:algebra:s10:c0009:p02:step-01]{Eq.~\ref*{der:algebra:s10:c0009:p02:step-01}}; \hyperref[der:algebra:s10:c0009:p02:step-02]{Eq.~\ref*{der:algebra:s10:c0009:p02:step-02}}.
\end{equationcard}

\subsubsection{Complete non-boundary GC1 word reduction}
\begin{theorem}[Exact left-word normal form]
\label{FR02_NEW_S010_C0010}
For \(w_i\in W_{15}\), \(m\ge1\),
\begin{align}
 \operatorname{GC1}(w_1,\ldots,w_{2m})
 &=\left(\prod_{j=1}^{m-1}
 \mathcal B_+(w_{2j-1},w_{2j})\right)(w_{2m-1}w_{2m}),\\
 \operatorname{GC1}(w_1,\ldots,w_{2m+1})
 &=\left(\prod_{j=1}^{m}
 \mathcal B_+(w_{2j-1},w_{2j})\right)w_{2m+1}.
 \label{FR02_NEW_S010_C0010_E01}
\end{align}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s10:c0010:p03:proof]{proof}.

Each closed pair followed by a non-boundary letter
loses its negative coordinate. The final pair in
an even word retains both. A zero positive reading
of a nonzero anchor vector may annihilate the rest
of a word; this differs from a direct raw zero.
For arbitrary words including anchor letters, the
current signed tuple \((a,b,w)\) and next tuple
\((c,d,v)\) combine by
\[
 (ac+\mathcal B_+(w,v),bd+\mathcal B_-(w,v),av+cw).
\]
This is a binary recursive evaluation, not a
dynamical update law.

\subsubsection{An explicit information-loss witness}
\label{FR02_NEW_S010_C0011}
The pairs \((e_1,e_2),(e_4,e_5)\) have respective
raw outputs \(e_{16},e_0\). Their positive readings
are equal to one, but their negative readings differ.
Appending any common \(w\in W_{15}\) gives the
same GC1 output \(w\). Hence the evaluated value
does not determine even the previous pair output,
let alone the ordered input record. Return of a
value is not recovery of its history.

\subsubsection{A registered golden matrix and the Fibonacci recurrence}
\begin{proposition}[Trace-augmented anchor operator]
\label{FR02_NEW_S010_C0012}
The trace-augmented construction uses
\(P_\tau(c)=\tfrac12\operatorname{tr}(L_c|_{C_{\rm anc}})e_0\).
It gives
\begin{equation}
 G_{\rm gold}=L_{e_{16}}|_{C_{\rm anc}}+P_\tau
 =\begin{pmatrix}1&1\\1&0\end{pmatrix},
 \qquad G_{\rm gold}^2=G_{\rm gold}+I_2.
 \label{FR02_NEW_S010_C0012_E01}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:fibonacci:original-01]{equation~\ref*{der:algebra:fibonacci:original-01}}, \hyperref[der:algebra:fibonacci:original-02]{equation~\ref*{der:algebra:fibonacci:original-02}}, \hyperref[der:algebra:fibonacci:matrix-square]{equation~\ref*{der:algebra:fibonacci:matrix-square}}.

The positive characteristic root is
\(\varphi=(1+\sqrt5)/2\), and the other is
\(-\varphi^{-1}\). Consequently
\begin{equation}
 \boxed{\varphi^{-1}+\varphi^{-2}=1}.
 \label{FR02_NEW_S010_C0012_E02}
\end{equation}
Define the conventional Fibonacci numbers by \(F_0=0,F_1=1\)
and \(F_{n+1}=F_n+F_{n-1}\) for \(n\ge1\).
The following related classical identities use the explicitly
declared trace-augmented anchor operator, not the raw anchor
exchange alone.

\begin{equationcard}
\phantomsection\label{card:algebra:golden-root}
\noindent\textbf{Classical equation --- Golden-ratio quadratic and reciprocal identity.}
The quadratic \(\varphi^2=\varphi+1\) and its reciprocal form
above follow by selecting the positive root of the characteristic
polynomial of the declared matrix. This is a standard mathematical
name, not an assertion of historical discovery priority.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:fibonacci:matrix-square]{equation~\ref*{der:algebra:fibonacci:matrix-square}}, \hyperref[der:algebra:fibonacci:golden-root]{equation~\ref*{der:algebra:fibonacci:golden-root}}.
\end{equationcard}

\begin{equationcard}
\phantomsection\label{card:algebra:fibonacci-matrix}
\noindent\textbf{Classical equation --- Fibonacci matrix identity (Leonardo of Pisa; conventional sequence name).}
For the stated integer recurrence and \(n\ge1\),
\(G_{\rm gold}^{\,n}=\begin{psmallmatrix}
 F_{n+1}&F_n\\F_n&F_{n-1}
\end{psmallmatrix}\).
The matrix construction uses the normalized trace reader in
addition to the anchor exchange.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:fibonacci:original-03]{equation~\ref*{der:algebra:fibonacci:original-03}}, \hyperref[der:algebra:fibonacci:original-05]{equation~\ref*{der:algebra:fibonacci:original-05}}, \hyperref[der:algebra:fibonacci:matrix-square]{equation~\ref*{der:algebra:fibonacci:matrix-square}}.
\end{equationcard}

\begin{equationcard}
\phantomsection\label{card:algebra:cassini}
\noindent\textbf{Classical equation --- Cassini's identity (Giovanni Domenico Cassini).}
For \(n\ge1\),
\(F_{n+1}F_{n-1}-F_n^2=(-1)^n\).
It follows from the determinant of the declared Fibonacci
matrix raised to the \(n\)-th power.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:fibonacci:cassini-determinant]{equation~\ref*{der:algebra:fibonacci:cassini-determinant}}.
\end{equationcard}

\begin{equationcard}
\phantomsection\label{card:algebra:binet}
\noindent\textbf{Classical equation --- Binet's formula (Jacques Philippe Marie Binet; conventional name).}
For \(n\ge0\),
\(F_n=(\varphi^n-(-\varphi^{-1})^n)/\sqrt5\).
The two characteristic roots and two initial values fix
the sequence uniquely. No historical priority beyond the
conventional name is asserted.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:fibonacci:original-04]{equation~\ref*{der:algebra:fibonacci:original-04}}, \hyperref[der:algebra:fibonacci:golden-root]{equation~\ref*{der:algebra:fibonacci:golden-root}}, \hyperref[der:algebra:fibonacci:binet-induction]{equation~\ref*{der:algebra:fibonacci:binet-induction}}.
\end{equationcard}

The choice of the trace-augmented operator is a declared
construction, not an elected law. In particular
\(G_{\rm gold}\ne L_{e_{16}}\).
No clock, spectral weight or damping constant is used.
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:fibonacci:original-01]{equation~\ref*{der:algebra:fibonacci:original-01}}, \hyperref[der:algebra:fibonacci:original-02]{equation~\ref*{der:algebra:fibonacci:original-02}}, \hyperref[der:algebra:fibonacci:original-03]{equation~\ref*{der:algebra:fibonacci:original-03}}, \hyperref[der:algebra:fibonacci:original-04]{equation~\ref*{der:algebra:fibonacci:original-04}}, \hyperref[der:algebra:fibonacci:original-05]{equation~\ref*{der:algebra:fibonacci:original-05}}, \hyperref[der:algebra:fibonacci:matrix-square]{equation~\ref*{der:algebra:fibonacci:matrix-square}}, \hyperref[der:algebra:fibonacci:golden-root]{equation~\ref*{der:algebra:fibonacci:golden-root}}, \hyperref[der:algebra:fibonacci:binet-induction]{equation~\ref*{der:algebra:fibonacci:binet-induction}}, \hyperref[der:algebra:fibonacci:cassini-determinant]{equation~\ref*{der:algebra:fibonacci:cassini-determinant}}.

\subsubsection{Finite arithmetic and analytical scope}
\label{FR02_NEW_S010_C0013}
The finite evaluations cover 4913 triple
coefficients, 83521 coherence quadruples and 2312
operator-defect column equalities. The exact rank
calculations are separate from the targeted exact algebra
tests of the explicit witnesses and the golden
polynomial. The trace construction is proved
analytically. No clock seed is used.
\subsection{Quadratic maps, signed forms and null elements}
\label{FR02_NEW_S011}

\subsubsection{Sign involution and the rejected order reversal}
\label{FR02_NEW_S011_C0001}
The governing relation \(e_{16}^2=e_0\) and the fifteen
negative basis squares do not alone supply a global
composition norm. Define the historical sign map by
\begin{equation}
 \Gamma(e_0)=e_0,\quad\Gamma(e_{16})=e_{16},\quad
 \Gamma(e_j)=-e_j\ (1\le j\le15).
 \label{FR02_NEW_S011_C0001_E01}
\end{equation}
It is an involution, but not an anti-automorphism:
\(\Gamma(e_1e_2)=e_{16}\), whereas
\(\Gamma(e_2)\Gamma(e_1)=-e_{16}\).
Precisely six distinct-arm pairs and the 48 odd admitted
rim pairs fail order reversal. All other basis pairs
satisfy it by the unit, squares, symmetric anchor,
mixed-wall and even-pair rules. This gives the exact
count 54 failures on 289 ordered pairs. The map is
not the local anchor conjugation of Section~\ref{FR02_NEW_S009}.

\subsubsection{A genuine order-reversing involution}
\begin{proposition}[Exact anti-automorphism]
\label{FR02_NEW_S011_C0002}
Define the linear map \(\kappa_{\rm rev}\) by
\begin{equation}
\begin{aligned}
 \kappa_{\rm rev}(e_0)&=e_0,&
 \kappa_{\rm rev}(e_{16})&=e_{16},\\
 \kappa_{\rm rev}(e_1)&=e_1,&
 \kappa_{\rm rev}(e_2)&=e_3,&
 \kappa_{\rm rev}(e_3)&=e_2,\\
 \kappa_{\rm rev}(e_{4+r})&=(-1)^r e_{4+r}
                         &&(0\le r<12).
\end{aligned}
\label{FR02_NEW_S011_C0002_E01}
\end{equation}
Then \(\kappa_{\rm rev}^2=I\) and
\(\kappa_{\rm rev}(xy)=\kappa_{\rm rev}(y)\kappa_{\rm rev}(x)\).
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s11:c0002:p01:proof]{proof}.

The subscript distinguishes this operator from the
scalar square parameter of a local quadratic plane.

\subsubsection{Anchor-valued quadratic reading and polarization}
\label{FR02_NEW_S011_C0003}
Define
\begin{equation}
 Q(x)=x\Gamma(x),\qquad
 B_Q(x,y)=\tfrac12(Q(x+y)-Q(x)-Q(y)).
 \label{FR02_NEW_S011_C0003_E01}
\end{equation}
Writing \(x=c+w\), with \(c\in C_{\rm anc}\) and
\(w\in W_{15}\), the symmetric anchor action cancels
the two cross terms and gives \(Q(x)=c^2-w^2\).
Thus \(Q(x)\in C_{\rm anc}\) and
\[
 B_Q(x,y)=\tfrac12(x\Gamma(y)+y\Gamma(x))
\]
is symmetric bilinear. All seventeen basis vectors
have \(Q(e_i)=e_0\). Nevertheless the mixed wall gives
\[
 Q(e_1e_4)=0_V,\qquad Q(e_1)Q(e_4)=e_0.
\]
The nonzero mixed vector \(n_{\rm arm}+d_0\) has
zero square, hence also zero \(Q\). The map is an
isotropic anchor-valued quadratic map, not a global
multiplicative norm.

\subsubsection{Two signed forms and their four constituent matrices}
\label{FR02_NEW_S011_C0004}
The signed binary-product readings are
\(Q_\pm(x,y)=\chi_\pm(xy)\). On \(W_{15}\) these
are the forms \(\mathcal B_\pm\) defined in
Section~\ref{FR02_NEW_S010}. Their symmetric and
alternating parts are
\begin{align}
 \mathcal S_\pm(w,v)&=\tfrac12(\mathcal B_\pm(w,v)
                                      +\mathcal B_\pm(v,w)),\\
 \mathcal A_\pm(w,v)&=\tfrac12(\mathcal B_\pm(w,v)
                                      -\mathcal B_\pm(v,w)).
 \label{FR02_NEW_S011_C0004_E01}
\end{align}
The coefficient matrices in the order \(e_1,\ldots,e_{15}\)
are denoted \(B_\pm^{\rm mat},S_\pm^{\rm mat},A_\pm^{\rm mat}\).
In particular
\[
 (B_\pm^{\rm mat})_{ij}=\chi_\pm(e_i e_j),\qquad
 S_\pm^{\rm mat}=(B_\pm^{\rm mat}+
                         (B_\pm^{\rm mat})^{\mathsf T})/2.
\]
On the arms the symmetric matrices both equal \(-I_3\)
and the alternating matrices equal \(A_F,-A_F\).
The mixed blocks vanish. On the rim \(S_+^{\rm mat}\)
has diagonal \(-1\), entries \(+1\) at separation
two or four and zero at all other distinct separations.
The matrix \(S_-^{\rm mat}\) has the same support,
with even distinct entries \(+1\) for the unit return
and \(-1\) for the anchor return. The alternating
matrices retain the odd directed signs. This is a
complete static prescription from the fixed multiplication table without
a clock operator.

\subsubsection{Exact determinant and characteristic polynomial computation}
\begin{theorem}[Static form classification]
\label{FR02_NEW_S011_C0005}
\begin{align}
 \det S_+^{\rm mat}&=-729,&\det S_-^{\rm mat}&=135,\\
 \det(zI-S_+^{\rm mat})&=(z-3)^2(z+1)^9(z+3)^4,\nonumber\\
 \det(zI-S_-^{\rm mat})&=(z-3)(z-1)^2(z+1)^9(z+3)^2(z+5).
 \label{FR02_NEW_S011_C0005_E01}
\end{align}
The respective inertias (positive, negative, zero)
are \((2,13,0)\) and \((3,12,0)\).
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s11:c0005:p02:proof]{proof}; \hyperref[der:algebra:s11:c0005:p02:step-01]{equation~\ref*{der:algebra:s11:c0005:p02:step-01}}.

\begin{table}[htbp]
\centering
\begin{tabular}{c|rrrrr|c}
\toprule
Form&3&1&\(-1\)&\(-3\)&\(-5\)&Inertia\\
\midrule
\(\mathcal S_+\)&2&0&9&4&0&\((2,13,0)\)\\
\(\mathcal S_-\)&1&2&9&2&1&\((3,12,0)\)\\
\bottomrule
\end{tabular}
\caption{Exact eigenvalue multiplicities of the signed
forms on \(W_{15}\).}
\label{FR02_NEW_S011_T001}
\end{table}
The calculation is finite linear algebra; it uses
neither a later scale nor trigonometric evolution.

\subsubsection{The static pencil and recovery of the arm carrier}
\begin{theorem}[Signed form pencil]
\label{FR02_NEW_S011_C0006}
Let \(\mathcal K_{\rm sq}=(S_+^{\rm mat})^{-1}S_-^{\rm mat}\).
Its characteristic polynomial is
\begin{equation}
 \frac{(z-5)(z-3)^2(z-1)^3(z+1)^2(z+3)
                 (3z-1)^4(3z+1)^2}{729}.
 \label{FR02_NEW_S011_C0006_E01}
\end{equation}
Its eigenspace at one is exactly \(F_{\rm arm}\);
\(R_{\rm addr}\) is the complementary invariant carrier.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s11:c0006:p03:proof]{proof}; \hyperref[der:algebra:s11:c0006:p03:step-01]{equation~\ref*{der:algebra:s11:c0006:p03:step-01}}, \hyperref[FR02_NEW_S011_C0006_E02]{equation~\ref*{FR02_NEW_S011_C0006_E02}}.

If \(g(z)\) is the characteristic polynomial divided
by \((z-1)^3\), then
\[
 P_F=g(\mathcal K_{\rm sq})/g(1)
\]
is the arm projector. On the arm block its value is
the identity, and on the rim block Cayley--Hamilton
gives zero. Its complement has rank twelve; it and
\(P_F\) recover the two non-boundary subspaces from
the signed forms. These are algebraic coordinate
operators, not physical projections and not the
three comparison sectors of the anchor.

\subsubsection{Complete square normal form}
\begin{theorem}[Square of a general real vector]
\label{FR02_NEW_S011_C0007}
For \(x=ap_++bp_-+w\), \(w\in W_{15}\),
\begin{equation}
 \boxed{x^2=(a^2+\mathcal S_+(w,w))p_+
       +(b^2+\mathcal S_-(w,w))p_-+2aw.}
 \label{FR02_NEW_S011_C0007_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s11:square-signed-expansion]{equation~\ref*{der:algebra:s11:square-signed-expansion}}.

The signed coordinates of \(\alpha e_0+\beta e_{16}\)
are \(a=\alpha+\beta\), \(b=\alpha-\beta\).
The distinct sign-map reading is
\[
 Q(x)=(a^2-\mathcal S_+(w,w))p_+
                   +(b^2-\mathcal S_-(w,w))p_-.
\]
No scalar coefficient alone determines the full square.

\subsubsection{All square fibres}
\begin{theorem}[Complete anchor-target fibres]
\label{FR02_NEW_S011_C0008}
For \(\operatorname{Sq}(x)=x^2\) and target
\(t=cp_++dp_-\),
\begin{equation}
\begin{aligned}
 \operatorname{Sq}^{-1}(t)
 ={}&\{ap_++bp_-:a^2=c,\ b^2=d\}\\
 &{}\sqcup\{bp_-+w:w\in W_{15}\setminus\{0_V\},\\
 &\hspace{18mm}\mathcal S_+(w,w)=c,\
                 b^2+\mathcal S_-(w,w)=d\}.
 \label{FR02_NEW_S011_C0008_E01}
\end{aligned}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s11:square-fibre-split]{equation~\ref*{der:algebra:s11:square-fibre-split}}.

In particular
\begin{align}
 \operatorname{Sq}^{-1}(e_0)
 &=\{\pm e_0,\pm e_{16}\}\sqcup
 \{bp_-+w:\mathcal S_+(w,w)=1,\
                 b^2+\mathcal S_-(w,w)=1\},\\
 \operatorname{Sq}^{-1}(-e_0)
 &=\{bp_-+w:\mathcal S_+(w,w)=-1,\
                 b^2+\mathcal S_-(w,w)=-1\}.
 \label{FR02_NEW_S011_C0008_E02}
\end{align}
Here \(w\in W_{15}\) and is nonzero in both displayed
non-boundary branches. The four anchor-only positive
roots are isolated from the other branch (where \(a=0\)).
The negative target has no real anchor-only root.
For \(u_t=d_t/\sqrt3\) the correct squares are
\(u_0^2=u_2^2=e_0\), \(u_1^2=u_3^2=-e_0+2e_{16}\).
Only the even diagonal sums of this family normalize
to unit roots.

For a general non-anchor target \(cp_++dp_-+v\),
\(v\ne0_V\), the full fibre reduces to
\begin{equation}
 a\ne0,\quad w=v/(2a),\quad
 a^4-ca^2+\tfrac14\mathcal S_+(v,v)=0,\quad
 b^2=d-\frac{\mathcal S_-(v,v)}{4a^2}.
 \label{FR02_NEW_S011_C0008_E03}
\end{equation}
These conditions are necessary by substitution and
sufficient by the normal form. A negative right side
in the last equation yields no real solution.

\subsubsection{Regular and singular points of the unit fibres}
\label{FR02_NEW_S011_C0009}
On a non-boundary branch of sign \(\sigma=\pm1\)
consider the two constraints
\[
 \mathcal F_\sigma(b,w)=
 (\mathcal S_+(w,w)-\sigma,\
       b^2+\mathcal S_-(w,w)-\sigma)=0 .
\]
Their gradients are \((0,2S_+^{\rm mat}w)\) and
\((2b,2S_-^{\rm mat}w)\). The first is nonzero
because \(w\ne0_V\) and \(S_+^{\rm mat}\) is invertible.
Dependence requires \(b=0\) and
\(S_-^{\rm mat}w=kS_+^{\rm mat}w\).
Pairing with \(w\) gives \(k=1\), so the difference
form implies \(w\in F_{\rm arm}\). The constraint
there is \(-\|w\|^2=\sigma\); thus \(\sigma=-1\)
and \(\|w\|=1\). Conversely these are precisely
the rank-drop points.
At all other points the implicit function theorem
gives smooth dimension \(16-2=14\).
Near a rank-drop point write \(w=f+r\) in the
arm--rim decomposition. The first equation solves
locally for a radial arm coordinate. Subtracting
the two equations leaves
\[
 b^2+\mathcal D_{\rm sq}(r,r)=0 .
\]
The thirteen-coordinate form in \((b,r)\) is
nondegenerate, and indefinite as witnessed by
\[
 \mathcal D_{\rm sq}(e_4-e_6,e_4-e_6)=4,\qquad
 \mathcal D_{\rm sq}(e_4+e_6,e_4+e_6)=-4 .
\]
Its cone has singular vertex, together with two
local arm-sphere coordinates. This proves that the
singular locus of the negative-unit fibre is exactly
the two-sphere of unit arm vectors. The positive
non-boundary fibre is smooth. The statements are
about coefficient algebraic sets, not physical
spacetime singularities.

\subsubsection{Square-zero elements and idempotents}
\label{FR02_NEW_S011_C0010}
At target zero the complete fibre is
\[
 \{0_V\}\cup\{bp_-+w:w\ne0_V,\ 
       \mathcal S_+(w,w)=0,\ b^2+\mathcal S_-(w,w)=0\}.
\]
The vectors \(n_{\rm arm}\pm d_0\) are nonzero
examples. The two anchor idempotents, whose squares
equal themselves, are different null mechanisms.
For \(x^2=x\), the equation \((2a-1)w=0_V\)
gives either the four anchor-only idempotents
or the branch \(w\ne0_V,a=1/2\) with
\[
 \mathcal S_+(w,w)=1/4,\qquad
 b^2-b+\mathcal S_-(w,w)=0.
\]
These are necessary and sufficient constraints for
all idempotents in the full algebra.

\subsubsection{Complete determinant of left multiplication}
\begin{theorem}[Left-regular singularity criterion]
\label{FR02_NEW_S011_C0011}
\begin{equation}
 \boxed{\det L_x=b\,a^{14}(a^2-\mathcal S_+(w,w)).}
 \label{FR02_NEW_S011_C0011_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s11:c0011:p06:proof]{proof}; \hyperref[FR02_NEW_S011_C0011_E02]{equation~\ref*{FR02_NEW_S011_C0011_E02}}.

A nonzero \(x\) admits \(y\ne0_V\) with \(xy=0_V\)
exactly when the determinant vanishes. The ordered
equation \(yx=0_V\) exchanges the form arguments
in the same three coordinate equations; its
coefficient determinant is unchanged, since the
diagonal values agree. This is an ordered binary
comparison, not an additional regular-operator
family. The kernels need not coincide.

\subsubsection{Kernel dimensions and singular branches}
\label{FR02_NEW_S011_C0012}
For an unknown \(y=cp_++dp_-+v\), if \(a\ne0\)
the equation \(xy=0_V\) reduces to
\[
 v=-cw/a,\quad c(a^2-\mathcal S_+(w,w))=0,\quad
 bd=c\mathcal S_-(w,w)/a .
\]
If \(b\ne0\), the kernel dimension is zero or one
according to whether the middle factor is nonzero
or zero. If \(b=0\), \(d\) is always free and \(c\)
is free precisely when both middle factor and
\(\mathcal S_-(w,w)\) vanish.
If \(a=0,w\ne0_V\), the non-boundary condition
forces \(c=0\); the remaining equations are
\[
 \mathcal B_+(w,v)=0,\qquad bd+\mathcal B_-(w,v)=0.
\]
If \(a=w=0\), then \(x=bp_-\) has left rank one
for nonzero \(b\), zero for \(b=0\).
These formulas retain every singular case without
dividing by a vanishing coordinate.

\subsubsection{Element inverse versus inverse left operator}
\label{FR02_NEW_S011_C0013}
If \(\det L_x\ne0\), put \(h=a^2-\mathcal S_+(w,w)\).
The unique solution of \(xy=e_0\) is
\begin{equation}
 y=\frac{a}{h}p_+
  +\frac{1+\mathcal S_-(w,w)/h}{b}p_-
  -\frac{w}{h}.
 \label{FR02_NEW_S011_C0013_E01}
\end{equation}
Solve the non-boundary equation \(av+cw=0\), then
the two anchor equations with right side one.
Since \(v\) is proportional to \(w\), both alternating
terms vanish; substitution gives \(yx=e_0\) as well.
This does not imply \(L_y=L_x^{-1}\). See the
\hyperref[der:algebra:s11:inverse-operator-witness]{regular-element witness}.
Conversely \(e_1\) has a two-sided element inverse
\(-e_1\), but \(L_{e_1}(p_-)=0_V\).
A local inverse does not make the full left map
nonsingular.

\subsubsection{Local norm atlas and the corrected global no-go}
\label{FR02_NEW_S011_C0014}
The fifteen local associative planes
\(\operatorname{span}\{e_0,e_j\}\), \(1\le j\le15\),
carry the multiplicative quadratic laws
\(n_j(ae_0+be_j)=a^2+b^2\).
The anchor plane carries
\(n_{\rm anc}(ae_0+be_{16})=a^2-b^2\).
They follow directly from the quadratic-plane
multiplication of Section~\ref{FR02_NEW_S009}.
Any distinct charts meet exactly at \(\mathbb Re_0\)
where their values agree as \(n(ae_0)=a^2\).
The positive charts have range \(\mathbb R_{\ge0}\)
and zero fibre \(\{0_V\}\); the anchor chart is onto
and its zero fibre consists of the two signed lines.
All sixteen are noninjective.

There can be no real-valued multiplicative norm taking
zero at \(0_V\) and nonzero values on all arm and
rim basis elements: the mixed wall gives
\(e_1e_4=0_V\), contradicting multiplication of
two nonzero scalars. More generally, if a scalar
multiplicative map is not normalized at zero,
its value there must be zero or one by idempotence
of \(0_V\). The latter forces the map to be
identically one, using \(0_Vx=0_V\).
Hence the no-go applies to every nonconstant
multiplicative map with the stated nonzero basis
values. The constant-one map is an exception if
no zero normalization or nonconstancy is required.
The overlap agreement of the local charts does
not evade this corrected obstruction.

\subsubsection{Three scalar square readings and their different null sets}
\label{FR02_NEW_S011_C0015}
Define
\begin{align}
 q_+(x)&=a^2+\mathcal S_+(w,w),&
 q_-(x)&=b^2+\mathcal S_-(w,w),\\
 q_0^{\rm sq}(x)&=[e_0](x^2)=\tfrac12(q_+(x)+q_-(x)).
 \label{FR02_NEW_S011_C0015_E01}
\end{align}
The first two have inertias \((3,13,1)\) and \((4,12,1)\).
For the third, the anchor block in the original
basis is \(I_2\), the arm block \(-I_3\); its rim
block is the average of the two symmetric rim
matrices. The characteristic polynomial of this rim block is
\((z-1)^3(z+2)^6(z+3)z^2\), and the full inertia is
\((5,10,2)\).
\noindent\emph{Detailed derivation:}
\hyperref[der:algebra:s11:mean-square-rim-spectrum]{rim spectrum}.
\begin{table}[htbp]
\centering\small
\begin{tabularx}{\textwidth}{@{}l X l@{}}
\toprule
Property&Condition&Example\\
\midrule
Anchor norm zero&\(ab=0\) on \(C_{\rm anc}\)&\(p_+\)\\
Positive square reading zero&\(q_+(x)=0\)&\(p_-\)\\
Negative square reading zero&\(q_-(x)=0\)&\(p_+\)\\
Full square zero&all three square blocks vanish&\(n_{\rm arm}+d_0\)\\
Left singular&\(\det L_x=0\)&\(e_1\)\\
\bottomrule
\end{tabularx}
\caption{Different algebraic null properties.
None is automatically a physical null condition.}
\label{FR02_NEW_S011_T002}
\end{table}
For example the anchor vector \(e_0+e_{16}\)
has split norm zero but its raw square has unit
coefficient two. A radical vector annihilates
all arguments under the polarization of a form;
a null vector need only have zero self-pairing.

On \(C_{\rm anc}\oplus F_{\rm arm}\), the signed
square readings are \(a^2-\|f\|^2,b^2-\|f\|^2\).
Their inertias are both \((1,3,1)\), with radicals
\(\mathbb Rp_-\) and \(\mathbb Rp_+\), respectively.
Their mean has inertia \((2,3,0)\).
These exact forms supply the later local isometry
discussion, not a physical metric postulate.

\subsubsection{Raw weighting and homogeneous grading obstruction}
\label{FR02_NEW_S011_C0016}
Suppose positive basis weights satisfy
\(\omega_i\omega_j=\omega_k\) whenever
\(e_ie_j=\pm e_k\ne0_V\). The unit square forces
\(\omega_0=1\); the remaining squares force every
\(\omega_i^2=1\), hence \(\omega_i=1\).
Likewise a basis-homogeneous grading by an abelian
group without nonzero two-torsion has every degree
zero, by the unit and basis squares. These no-go
statements concern raw basis-homogeneous data only.
They do not rule out separately typed weights or
record and history structures. No later scale is used.

\subsubsection{Scope of the signed square identities}
\label{FR02_NEW_S011_C0017}
The historical sign map fails the order-reversal identity on exactly 54 ordered basis pairs. The genuine order-reversing involution satisfies it on all 289 ordered basis pairs. This count measures failures of order reversal, not pointwise differences between the two maps. The genuine reversal equality is
bilinear, so its verified basis values determine the equality
on the real carrier. The general square, fibre, inverse and
determinant conclusions use the analytical derivations above.

\subsection{Internal algebraic structure and left-generated operators}
\label{FR02_NEW_S012}

\subsubsection{The complete algebraic center}
\begin{theorem}[Exact nonassociative center]
\label{FR02_NEW_S012_C0001}
For the frozen real algebra \(A17=(V_{17},\mu)\),
\begin{equation}
 Z(A17)=\mathbb Re_0 .
 \label{FR02_NEW_S012_C0001_E01}
\end{equation}
Its commuting subspace has dimension seven.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0001:p01:proof]{proof}.

The governing relation \(e_{16}^2=e_0\) remains
true. The anchor commutes with every element but
its outer-slot associator is nonzero:
\(\operatorname{As}_\mu(e_{16},e_1,e_2)=-2p_-\).
It is middle-nuclear, not fully central.
Both annihilator spaces of the entire algebra
are zero: an element annihilating every vector
in either specified order annihilates the unit.
This is different from having a nontrivial
kernel for an individual multiplication map.

\subsubsection{The canonical invariant line}
\label{FR02_NEW_S012_C0002}
The frozen anchor action gives complementary
left maps \(L_{p_\pm}=(I\pm L_{e_{16}})/2\)
of ranks 16 and 1. Write
\begin{equation}
 V_{17}=V_+\oplus I_-,\qquad
 V_+=\mathbb Rp_+\oplus W_{15},\quad
 I_-=\mathbb Rp_- .
 \label{FR02_NEW_S012_C0002_E01}
\end{equation}
For \(x=ap_++bp_-+w\), one has
\begin{equation}
 xp_-=p_-x=bp_- .
 \label{FR02_NEW_S012_C0002_E02}
\end{equation}
Thus \(I_-\) is a two-sided ideal and is invariant
under every left map. Invariance of a line is not
pointwise fixation: \(L_{e_{16}}p_-=-p_-\).
The complement \(V_+\) is not a raw subalgebra,
since \(e_1,e_2\in V_+\) but
\(e_1e_2=e_{16}=p_+-p_-\notin V_+\).
Consequently this is a linear splitting rather
than an algebra direct sum. Both signed
coordinates remain necessary to specify the
whole raw multiplication.

\subsubsection{The entire associative left-generated envelope}
\begin{theorem}[Line-stabilizer theorem]
\label{FR02_NEW_S012_C0003}
Let
\(\mathfrak M_L=\operatorname{Alg}_{\mathbb R}
\langle I,L_x:x\in V_{17}\rangle\).
Then
\begin{equation}
 \boxed{\begin{aligned}
 \mathfrak M_L&=\{A\in\operatorname{End}(V_{17}):
                         A(I_-)\subseteq I_-\},\\
 \dim\mathfrak M_L&=273 .
 \end{aligned}}
 \label{FR02_NEW_S012_C0003_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0003:p02:proof]{proof}; \hyperref[FR02_NEW_S012_C0003_E02]{equation~\ref*{FR02_NEW_S012_C0003_E02}}, \hyperref[der:algebra:s12:c0003:p02:step-01]{equation~\ref*{der:algebra:s12:c0003:p02:step-01}}.

The executable companion supplies the rank
construction and pivot ledger. This is a
finite exact rank argument rather than a
numerical tolerance or an assumption of full
matrix generation.

In particular every matrix unit inside
\(V_+\), every linear map from \(V_+\) into
\(I_-\), and every scalar map of \(I_-\)
belongs to the envelope. No map sending
\(I_-\) outside itself belongs to it.
A generated matrix is not necessarily a
single \(L_x\); neither is it necessarily
an automorphism of the raw product.

\subsubsection{Lie closure of the left generators}
\begin{proposition}[Exact left Lie envelope]
\label{FR02_NEW_S012_C0004}
The real Lie algebra generated by the
seventeen left maps under endomorphism
commutators is the same 273-dimensional
line stabilizer. On the closed carrier
\[
 \mathscr A_{\rm arm}=C_{\rm anc}\oplus F_{\rm arm}
\]
the Lie algebra generated by its five
basis left maps is the corresponding
21-dimensional line stabilizer.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0004:p03:proof]{proof}.

The modular span dimensions at successive generation stages are tabulated in Figure~\ref{FR02_NEW_S012_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c|rrrr}
\toprule
Cumulative stage&0&1&2&3\\
\midrule
Associative span, full carrier&1&17&255&273\\
Lie span, full carrier&17&135&153&273\\
Lie span, arm--anchor&5&11&15&21\\
\bottomrule
\end{tabular}
\caption{Exact modular span growth, with the identity
as stage zero of the associative filtration and the
left generators as stage zero of each Lie filtration.
Stages count generated operator expressions, not time.}
\label{FR02_NEW_S012_F001}
\end{figure}

\subsubsection{Complete invariant subspaces and ideal lattice}
\begin{theorem}[Ideals and common invariant subspaces]
\label{FR02_NEW_S012_C0005}
The real subspaces invariant under every
\(L_x\) are exactly
\begin{equation}
 \{0_V\},\quad I_-,\quad V_{17}.
 \label{FR02_NEW_S012_C0005_E01}
\end{equation}
These are also all two-sided ideals.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0005:p04:proof]{proof}.

This is a complete classification, not a
test of selected eigenvectors. In particular
\(I_-\) is the unique common invariant line
and the only nonzero proper ideal.

\subsubsection{Mixed operator commutators and the link algebra}
\begin{proposition}[Special linear link algebra]
\label{FR02_NEW_S012_C0006}
The restrictions to \(W_{15}\) of the
36 operators
\[
 [L_{e_a},L_{e_j}],\qquad
 1\le a\le3,\quad4\le j\le15,
\]
generate the real Lie algebra
\begin{equation}
 \mathfrak{sl}(15,\mathbb R),\qquad
 \dim\mathfrak{sl}(15,\mathbb R)=224 .
 \label{FR02_NEW_S012_C0006_E01}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0006:p05:proof]{proof}.

The direct mixed products are raw zero,
yet the composed left operators retain
a nontrivial link. This is a mathematical
operator statement, not an identification
with physical gauge interactions. The
link algebra need not preserve the entire
raw multiplication.

\subsubsection{The derivation equation and its integral witnesses}
\label{FR02_NEW_S012_C0007}
A derivation is a real-linear map \(D\)
with \(D(xy)=D(x)y+xD(y)\).
Equivalently
\begin{equation}
 [D,L_{e_i}]=L_{D(e_i)},\qquad 0\le i\le16 .
 \label{FR02_NEW_S012_C0007_E01}
\end{equation}
Evaluation on arbitrary vectors and
linearity in the first argument establish
the equivalence. In particular \(D(e_0)=0_V\).
Write \(\mathscr D_0,\ldots,\mathscr D_5\) for the six integral
derivation witnesses;
they are operators, not the diagonal
groups \(D_t\).
They all vanish on \(e_0,e_{16}\).
The first is zero on the rim, and
\[
 \mathscr D_0(e_1)=e_2-e_3,\quad
 \mathscr D_0(e_2)=e_3-e_1,\quad
 \mathscr D_0(e_3)=e_1-e_2 .
\]
This is the negative of \(A_F\) on the
arm coefficient carrier. The remaining
five are zero on the arms. For \(0\le r<12\)
their rim columns are
\begin{align}
 \mathscr D_1(e_{4+r})
 &=(-1)^r(e_{4+\langle5-r\rangle_{12}}
                    +e_{4+\langle11-r\rangle_{12}}),\\
 \mathscr D_2(e_{4+r})
 &=e_{4+\langle r+4\rangle_{12}}
                    -e_{4+\langle r+8\rangle_{12}},\\
 \mathscr D_3(e_{4+r})
 &=(-1)^r(e_{4+\langle1-r\rangle_{12}}
                    +e_{4+\langle7-r\rangle_{12}}),\\
 \mathscr D_4(e_{4+r})
 &=e_{4+\langle r+2\rangle_{12}}
                    -e_{4+\langle r+10\rangle_{12}},\\
 \mathscr D_5(e_{4+r})
 &=(-1)^r(e_{4+\langle3-r\rangle_{12}}
                    +e_{4+\langle9-r\rangle_{12}}).
 \label{FR02_NEW_S012_C0007_E02}
\end{align}
The brackets on the integer indices denote
reduction modulo twelve, not a clock
operation or a reassignment of basis
symbols. These equations specify every
column of the six static matrices.

\subsubsection{Completeness of the derivation space}
\begin{theorem}[Exact derivation dimension]
\label{FR02_NEW_S012_C0008}
\begin{equation}
 \operatorname{Der}_\mu(V_{17})
 =\operatorname{span}_{\mathbb R}
    \{\mathscr D_0,\ldots,\mathscr D_5\},\qquad
 \dim\operatorname{Der}_\mu(V_{17})=6 .
 \label{FR02_NEW_S012_C0008_E01}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0008:p06:proof]{proof}; \hyperref[der:algebra:s12:c0008:p06:step-01]{equation~\ref*{der:algebra:s12:c0008:p06:step-01}}.

Every derivation therefore annihilates
the two anchor basis elements and
preserves each of the two non-boundary
summands.

\subsubsection{The derivation brackets and the Killing form}
\label{FR02_NEW_S012_C0009}
The matrix commutator of two derivations
is a derivation: apply Leibniz twice
and subtract, cancelling the cross
terms. The exact nonzero independent
brackets are
\begin{align}
 [\mathscr D_1,\mathscr D_2]&=2\mathscr D_3-2\mathscr D_5,\\
 [\mathscr D_1,\mathscr D_3]&=-2\mathscr D_2+2\mathscr D_4,\\
 [\mathscr D_1,\mathscr D_4]&=-2\mathscr D_3+2\mathscr D_5,\\
 [\mathscr D_1,\mathscr D_5]&=2\mathscr D_2-2\mathscr D_4,\\
 [\mathscr D_2,\mathscr D_3]&=2\mathscr D_1-2\mathscr D_5,\\
 [\mathscr D_2,\mathscr D_5]&=-2\mathscr D_1+2\mathscr D_3,\\
 [\mathscr D_3,\mathscr D_4]&=2\mathscr D_1-2\mathscr D_5,\\
 [\mathscr D_3,\mathscr D_5]&=-2\mathscr D_2+2\mathscr D_4,\\
 [\mathscr D_4,\mathscr D_5]&=2\mathscr D_1-2\mathscr D_3 .
 \label{FR02_NEW_S012_C0009_E01}
\end{align}
All brackets with \(\mathscr D_0\) and
all unlisted pairs with increasing indices
are zero. The reverse orders follow
by antisymmetry. The companion evaluates
all fifteen independent pair matrices.

The central directions are
\[
 \mathscr D_0,\quad\mathscr D_2+\mathscr D_4,\quad
 \mathscr D_1+\mathscr D_3+\mathscr D_5 .
\]
The derived ideal has the ordered basis
\[
 X_1=\mathscr D_3-\mathscr D_5,\qquad
 X_2=\mathscr D_4-\mathscr D_2,\qquad
 X_3=\mathscr D_1-\mathscr D_5 .
\]
All displayed brackets lie in this
span and contain generators of it.
The central and derived directions
together are independent.
The matrix of the Killing form
\(\operatorname{tr}(\operatorname{ad}_{X_i}
\operatorname{ad}_{X_j})\) is
\begin{equation}
 K_{\rm der}=\begin{pmatrix}
 -96&0&-48\\0&-96&0\\-48&0&-96
 \end{pmatrix}.
 \label{FR02_NEW_S012_C0009_E02}
\end{equation}
Its eigenvalues are \(-144,-96,-48\);
it is negative definite. Thus the
derived ideal is the compact real
three-dimensional semisimple Lie
algebra, isomorphic to \(\mathfrak{so}(3)\).
In particular it has zero center, so
the three listed central directions
are the complete center. We obtain
\begin{equation}
 \boxed{\operatorname{Der}_\mu(V_{17})
          \cong\mathfrak{so}(3)\oplus\mathbb R^3.}
 \label{FR02_NEW_S012_C0009_E03}
\end{equation}
The second summand is abelian. This
six-dimensional Lie algebra of
operators is not the seventeen-dimensional
two-step nilpotent Lie algebra of
raw element commutators. Its compact
derived summand is carried by rim
operators; the arm derivation belongs
to its center. The classical identification
does not select a physical rotation
or a gauge-field law.

\subsubsection{Infinitesimal related triples}
\begin{theorem}[Exact related-triple dimension]
\label{FR02_NEW_S012_C0010}
Let \(P_{\rm rel},Q_{\rm rel},T_{\rm rel}\)
be linear maps satisfying
\begin{equation}
 T_{\rm rel}(xy)=P_{\rm rel}(x)y+xQ_{\rm rel}(y).
 \label{FR02_NEW_S012_C0010_E01}
\end{equation}
Their space is a nine-dimensional Lie
algebra under componentwise commutator.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0010:p07:proof]{proof}; \hyperref[der:algebra:s12:c0010:p07:step-01]{equation~\ref*{der:algebra:s12:c0010:p07:step-01}}, \hyperref[der:algebra:s12:c0010:p07:step-03]{equation~\ref*{der:algebra:s12:c0010:p07:step-03}}, \hyperref[der:algebra:s12:c0010:p07:step-02]{equation~\ref*{der:algebra:s12:c0010:p07:step-02}}.

The result concerns infinitesimal related
triples, not a classification of all
connected components of finite autotopies.
Each triple gives a one-parameter family
\[
 (\exp(tP_{\rm rel}),\exp(tQ_{\rm rel}),
                         \exp(tT_{\rm rel})).
\]
Indeed differentiating the raw product of
the first two transformed vectors gives
\(T_{\rm rel}\) applied to that product
by the defining relation. Uniqueness of the
linear differential equation proves the
finite related-triple identity for this
family. The parameter is a mathematical
parameter; no temporal law is selected.

\subsubsection{The quotient by the invariant line}
\begin{theorem}[Canonical quotient]
\label{FR02_NEW_S012_C0012}
Define
\[
 Q_{16}=V_{17}/I_-,\qquad
 \pi_Q:V_{17}\to Q_{16},\qquad
 1_Q=\pi_Q(e_0)=\pi_Q(e_{16}).
\]
The quotient map is a surjective algebra
homomorphism of rank sixteen. The quotient
has no nonzero proper two-sided ideal.
Its multiplication is
\begin{equation}
 (a1_Q+u)(c1_Q+v)=
 (ac+\mathcal B_+(u,v))1_Q+av+cu .
 \label{FR02_NEW_S012_C0012_E01}
\end{equation}
Here \(u,v\) name their identified
non-boundary coordinates.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0012:p08:proof]{proof}.

This algebraic quotient is not an assumed
physical projection and is not injective
on the original carrier. The negative
coordinate is retained in every raw claim.

\subsubsection{No multiplicative section of the quotient}
\begin{obstruction}[Non-splitting as algebras]
\label{FR02_NEW_S012_C0013}
There is no real-linear multiplicative
map \(s:Q_{16}\to V_{17}\) satisfying
\(\pi_Qs=I\), even without a separate
unit-preserving requirement.
\end{obstruction}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0013:p09:proof]{proof}.

A linear section exists, but no such
section preserves the multiplication.
This is an intrinsic obstruction to
recovering the missing signed coordinate
by a choice of representatives.

\subsubsection{Raw automorphisms and intrinsic recovery of carriers}
\label{FR02_NEW_S012_C0014}
Any raw automorphism \(g\) fixes the
unit and preserves the image \(C_{\rm anc}\)
of the raw bracket. Its image of
\(e_{16}\) lies in that plane,
is independent of \(e_0\), and
has square \(e_0\). It is therefore
\(e_{16}\) or \(-e_{16}\).
The negative possibility would exchange
\(p_+\) and \(p_-\), contradicting
invariance of the unique proper nonzero
ideal. Thus both anchor basis vectors
and both idempotents are fixed.
For \(x=ap_++bp_-+w\), \(b\) is
the action scalar of \(L_x\) on
\(I_-\), and \(\operatorname{tr}L_x=16a+b\).
Since \(L_{g(x)}=gL_xg^{-1}\),
both signed coefficients are invariant.
Their joint kernel \(W_{15}\) is
therefore invariant. Preservation of
the raw product on this carrier gives
preservation of \(\mathcal B_+\) and
\(\mathcal B_-\), hence of their
symmetric parts and of the pencil
operator \(\mathcal K_{\rm sq}\).
Its eigenvalue-one space is \(F_{\rm arm}\);
the orthogonal complement for \(\mathcal S_+\)
is \(R_{\rm addr}\). Both are preserved.
Conversely an invertible linear map
fixing the anchor plane pointwise and preserving
these two subspaces and their two
bilinear forms preserves the raw
multiplication by the product normal
form. This characterizes all raw
automorphisms by explicit simultaneous
form-preservation equations.
It does not enumerate all connected
components of their group.
The cyclic permutation of the arms
and the whole-carrier sign reversal
on either the arms or rim are immediate
examples: both signs cancel in products
within the negated carrier, the mixed
products vanish, and the anchor action
is scalar. These are fixed algebraic
symmetries, not an evolving address chart.

\subsubsection{Jordan spin factor on the symmetrized quotient}
\begin{theorem}[Exact Jordan identity on a declared product]
\label{FR02_NEW_S012_C0015}
On \(Q_{16}\) declare
\(x\circ y=(xy+yx)/2\). Then
\begin{equation}
 (a1_Q+u)\circ(c1_Q+v)
 =(ac+\mathcal S_+(u,v))1_Q+av+cu
 \label{FR02_NEW_S012_C0015_E01}
\end{equation}
and
\begin{equation}
 ((x\circ x)\circ y)\circ x
       =(x\circ x)\circ(y\circ x).
 \label{FR02_NEW_S012_C0015_E02}
\end{equation}
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:algebra:jordan-spin-factor}
\noindent\textbf{Classical correspondence --- Jordan spin factor.}
The identity in \eqref{FR02_NEW_S012_C0015_E02} follows from the
\hyperref[der:algebra:s12:jordan-commutation]{commuting left maps
(equation~\ref*{der:algebra:s12:jordan-commutation})}.
The correspondence applies to the declared symmetrized product on
\(Q_{16}\), not to the original raw multiplication.
\end{equationcard}

Its left matrix has blocks
\[
 T_{a1_Q+u}^{\rm J}=
 \begin{pmatrix}a&\mathcal S_+(u,\cdot)\\
                 u&aI_{15}\end{pmatrix}.
\]
Define the normalized Jordan trace by \(\tau_{\rm J}(x)=\operatorname{tr}(T_x^{\rm J})/16\), which is \(a\) for the displayed matrix. The trace form on the symmetrized quotient is \(\beta_J(x,y)=\tau_{\rm J}(x\circ y)\); it is not the normalized trace of a composition of left operators. In particular,
\[
 \beta_J(a1_Q+u,c1_Q+v)=ac+\mathcal S_+(u,v)
\]
of inertia \((3,13,0)\).
The Jordan identity belongs to the newly
declared commutative quotient product.
It is not attributed to the original
nonassociative multiplication. Its
discarded alternating component remains
part of the raw algebra.

\subsubsection{The square-preserving level of the left envelope}
\begin{proposition}[Dimension 137]
\label{FR02_NEW_S012_C0016}
The infinitesimal isometries of \(q_+\)
on \(V_{17}\) in the left envelope have
dimension 137.
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s12:c0016:p11:proof]{proof}; \hyperref[der:algebra:s12:c0016:p11:step-01]{equation~\ref*{der:algebra:s12:c0016:p11:step-01}}.

This is preservation of a particular
square coefficient, not preservation
of the whole vector square or the
raw product. The derivations preserve
that form infinitesimally, but form
preservation alone does not imply
the Leibniz identity.

\subsubsection{Lorentz and Poincare algebras from the arm form}
\label{FR02_NEW_S012_C0017}
On the closed arm--anchor carrier the
positive square reading is
\(a^2-\|f\|^2\), with radical \(I_-\).
The matrix on the four nonradical
coordinates \((a,f)\) is
\(G_{\rm arm}=\operatorname{diag}(1,-1,-1,-1)\).
The left-generated Lie algebra there
is the complete line stabilizer by
the earlier dimension-21 theorem.
Its positive-form isometry Lie algebra
therefore consists of
\begin{equation}
 \begin{pmatrix}B&0\\\ell&d\end{pmatrix},
 \quad B^{\mathsf T}G_{\rm arm}+G_{\rm arm}B=0,\quad
 \ell\in\mathbb R^{1\times4},\quad d\in\mathbb R .
 \label{FR02_NEW_S012_C0017_E01}
\end{equation}
There are six independent \(B\) directions:
three antisymmetric arm-pair matrices
and three symmetric off-diagonal matrices
coupling coordinate \(a\) to one arm
coordinate. They satisfy the stated
form-preservation equation. This is
\(\mathfrak{so}(1,3)\).
The four translation rows commute
among themselves; for \(d=0\) their
commutator with the Lorentz block
is the dual four-vector representation,
identified with the vector representation
via \(G_{\rm arm}\).
Thus the ten-dimensional subalgebra is
\begin{equation}
 \boxed{\mathfrak{iso}(1,3)
   \cong\mathfrak{so}(1,3)\ltimes\mathbb R^4.}
 \label{FR02_NEW_S012_C0017_E02}
\end{equation}
Allowing \(d\) yields an eleven-dimensional
extension by radical scaling. The scaling
does not commute with the translation
rows, so this extension is not a direct
sum with a commuting scalar algebra.
These are exact mathematical correspondences
within the form-preserving left-generated
operators. The translation acts into a
one-dimensional ideal, not an assumed
physical position space. No physical
metric, speed, velocity law or spacetime
interpretation is obtained from this
identification alone.

The other signed reading on the same
five-dimensional carrier has radical
\(\mathbb Rp_+\). Its abstract
degenerate-form isometry algebra also
has dimension eleven, but its radical
translations need not lie in the
left envelope preserving \(I_-\).
The mean square reading there has
signature \((2,3)\); its full
nondegenerate-form isometry algebra
is \(\mathfrak{so}(2,3)\). It is not
asserted that all of this last algebra
belongs to the left envelope.
These are separate conditions on
different coefficient forms.

\subsubsection{Alternating arm form and symplectic structure}
\label{FR02_NEW_S012_C0018}
Use the balanced arm plane with
\[
 f=p(e_1-e_2)+q(e_2-e_3),\qquad
 g=p'(e_1-e_2)+q'(e_2-e_3).
\]
Both coefficient columns sum to zero.
The exact arm alternating matrix yields
\begin{equation}
 \tfrac12[e_{16}]([f,g]_\mu)=3(pq'-qp').
 \label{FR02_NEW_S012_C0018_E01}
\end{equation}
The form is nondegenerate with matrix
\(3J\), where
\(J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}\).
For a two-by-two real matrix \(A\)
direct multiplication proves
\(A^{\mathsf T}JA=(\det A)J\).
The form-preserving group is consequently
\[
 \operatorname{Sp}(2,\mathbb R)
     =\operatorname{SL}(2,\mathbb R),
 \qquad \mathfrak{sl}(2,\mathbb R)
 \quad\text{as its Lie algebra}.
\]
This exact symplectic correspondence is
on the named two-dimensional plane.
It is not a claim that every such matrix
preserves the symmetric arm form or
extends to a raw automorphism. No writer
or physical motion is elected here.

\subsubsection{Hierarchy of the exact structures}
\label{FR02_NEW_S012_C0019}
\begin{table}[htbp]
\centering\small
\begin{tabularx}{\textwidth}{@{}X r X@{}}
\toprule
Structure&Dimension&Defining requirement\\
\midrule
Raw bracket Lie algebra&17&Alternating raw product\\
Derivation Lie algebra&6&Full Leibniz identity\\
Infinitesimal related triples&9&Three-map relation\\
Positive square isometries, full carrier&137&Preserve \(q_+\)\\
Positive square isometries, arm--anchor&11&Local degenerate form\\
Balanced-plane symplectic algebra&3&Alternating arm pairing\\
Associative and Lie left envelopes&273&Preserve \(I_-\)\\
Link Lie algebra on \(W_{15}\)&224&Traceless mixed contrasts\\
\bottomrule
\end{tabularx}
\caption{Exact structures on distinct carriers. Their
dimensions are not to be added.}
\label{FR02_NEW_S012_T001}
\end{table}
These results separate raw multiplication
preservation, form preservation, and
membership in a generated operator algebra.
They also show why the associative envelope
does not make the raw algebra associative.
Classical mathematical identities are
derived on their actual carriers; a
physical interpretation is a separate
obligation.

\subsubsection{Scope of the rank calculations}
\label{FR02_NEW_S012_C0020}
The Leibniz and related-triple conditions reduce to linear
systems on the indicated carriers. Their rank conclusions
combine modular lower bounds with analytical upper bounds
or independent exact witnesses, as appropriate. The bracket
and Killing forms concern the six-dimensional derivation
algebra; the larger matrix envelopes concern left
multiplication. No time or physical interpretation is assumed.

\subsection{Ternary coupling and information recovery}
\label{FR02_NEW_S013}

\subsubsection{The ordered arm-pair payload}
\label{FR02_NEW_S013_C0001}
We retain \(e_{16}^2=e_0\) as the first dependency.
The raw binary return of each positive complementary
arm pair is \(e_{16}\). To specify the retained and
lost data without altering that return, use the exterior
carrier \(P_{\rm comp}=\bigwedge^2F_{\rm arm}\) with
ordered basis
\[
 \zeta_1=e_2\wedge e_3,\quad
 \zeta_2=e_3\wedge e_1,\quad
 \zeta_3=e_1\wedge e_2 .
\]
The exterior product here is the ordinary formal
alternating tensor product, not the raw multiplication.
The anchor-valued alternating product
\begin{equation}
 m_{\wedge,\rm anc}(x\wedge y)=\tfrac12[x,y]_\mu
 \quad(x,y\in F_{\rm arm})
 \label{FR02_NEW_S013_C0001_E01}
\end{equation}
has matrix \((1\ 1\ 1)\) in that basis and the
output basis \(e_{16}\). Hence it has rank one,
and its kernel consists of precisely the triples
of coefficients whose sum is zero.

In contrast, the map \(\mathcal C_L\) of
Section~\ref{FR02_NEW_S010} has Gram matrix
\(5I_3+9\mathbf1\mathbf1^{\mathsf T}\). The
positive eigenvalues \(32,5,5\) prove that
\begin{equation}
 \mathcal R_{\rm pair}=(m_{\wedge,\rm anc},\mathcal C_L):
 P_{\rm comp}\longrightarrow
 \mathbb Re_{16}\oplus\operatorname{End}(V_{17})
 \label{FR02_NEW_S013_C0001_E02}
\end{equation}
is injective of rank three. This is a declared
ordered-pair record of two typed outputs. It does
not replace \(m_{\wedge,\rm anc}\) by an inverse
where its kernel is nonzero.

The six operators
\(L_{e_a},\mathcal C_L(\zeta_a)\), \(a=1,2,3\),
are independent. Indeed, evaluate a vanishing
linear combination at \(e_0\): the first three
give the independent arm outputs, while the last
three give multiples of \(e_{16}\). Thus the first
three coefficients vanish; independence of the
remaining three follows from their positive Gram
matrix. This also supplies a direct proof of the
rank of the stated six-operator family.

The six signed atoms \(\pm\zeta_a\) are distinct,
but span only a three-dimensional real vector
space. If six formal generators are sent to these
atoms, the three sums of opposite generators form
a basis of the kernel. Atom discrimination is
therefore not the same as independence of six
linear coefficients. The additional operator
record does not erase this formal kernel.

\subsubsection{A nonzero ternary channel through the binary wall}
\begin{proposition}[Mixed associator]
\label{FR02_NEW_S013_C0002}
For \(f,g\in F_{\rm arm}\), \(r\in R_{\rm addr}\),
\begin{equation}
 \operatorname{As}_\mu(f,g,r)
       =\chi_+(fg)r,\qquad
 \operatorname{As}_\mu(f,r,s)
       =-\chi_+(rs)f\quad(s\in R_{\rm addr}).
 \label{FR02_NEW_S013_C0002_E01}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s13:c0002:p01:proof]{proof}.

In particular for \(a,b\in\{1,2,3\}\) and
any rim basis vector \(e_{4+t}\),
\[
 \operatorname{As}_\mu(e_a,e_b,e_{4+t})=
 \begin{cases}
 e_{4+t},&b=c(a),\\
 -e_{4+t},&a=b\text{ or }a=c(b),
 \end{cases}
\]
where \(c(1)=2,c(2)=3,c(3)=1\).
The formula covers all 108 ordered choices of the basis inputs.
The three positive complementary arm pairs act
identically on the rim at this ternary level.
Thus this particular ternary return opens no
new binary cell and does not distinguish the
three pair labels. The contrast record of the
preceding subsection retains the missing labels.

\subsubsection{Odd-address commutator blindness and ternary image}
\begin{theorem}[Full odd-address associator image]
\label{FR02_NEW_S013_C0003}
Let
\[
 R_{\rm odd}=\operatorname{span}
 \{e_5,e_7,e_9,e_{11},e_{13},e_{15}\}.
\]
Then \([R_{\rm odd},R_{\rm odd}]_\mu=0_V\), but
the linearization of the restricted associator
on \(R_{\rm odd}^{\otimes3}\) has image
\(R_{\rm odd}\), rank six and kernel dimension 210.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s13:c0003:p02:proof]{proof}; \hyperref[der:algebra:s13:c0003:p02:step-01]{equation~\ref*{der:algebra:s13:c0003:p02:step-01}}, \hyperref[der:algebra:s13:c0003:p02:step-02]{equation~\ref*{der:algebra:s13:c0003:p02:step-02}}, \hyperref[der:algebra:s13:c0003:p02:step-03]{equation~\ref*{der:algebra:s13:c0003:p02:step-03}}, \hyperref[der:algebra:s13:c0003:p02:step-04]{equation~\ref*{der:algebra:s13:c0003:p02:step-04}}, \hyperref[der:algebra:s13:c0003:p02:step-05]{equation~\ref*{der:algebra:s13:c0003:p02:step-05}}, \hyperref[FR02_NEW_S013_C0003_E01]{equation~\ref*{FR02_NEW_S013_C0003_E01}}.

The term recovery here refers to spanning the
full output carrier. It does not mean that an
arbitrary input triple can be reconstructed
from its single associator value. Binary
commutator blindness and ternary surjectivity
are compatible because the maps have different
domains and retain different information.

\subsubsection{Static ordered diagonal frames and the odd contrast}
\label{FR02_NEW_S013_C0004}
The ordinary contiguous groups and the diagonal
groups of Section~\ref{FR02_NEW_S008} remain
distinct. For an integer address index \(t\)
and coefficient slot \(a=0,1,2\), use the
ordered static list
\[
 e_{4+\langle t+4a\rangle_{12}}.
\]
Changing \(t\) in this definition merely
specifies another ordered list; no motion
or time parameter is assumed. Let
\[
 C_{\rm arm}=\begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix}
\]
be the registered three-cycle matrix in the
arm coefficient order. Define
\[
 c_t^{\rm diag}=
 \begin{cases}e_0&t\text{ even},\\e_{16}&t\text{ odd}.\end{cases}
\]
For the ordered pair of lists at \(t,t+1\),
\begin{equation}
 e_{4+\langle t+4a\rangle_{12}}
 e_{4+\langle t+1+4b\rangle_{12}}
 = (M_{\rm diag}^-)_{ab}c_t^{\rm diag},
 \qquad
 M_{\rm diag}^-=
 \begin{pmatrix}1&0&-1\\-1&1&0\\0&-1&1\end{pmatrix}
 =I_3-C_{\rm arm}.
 \label{FR02_NEW_S013_C0004_E01}
\end{equation}
The displacement is \(1+4(b-a)\bmod12\).
For \(b-a=0,1,2\bmod3\) it is respectively
\(1,5,9\). The first pair is positive,
the second forbidden, and the third negative.
Their admitted channel is fixed by
\(2t+1\bmod4\), giving the stated anchor
lane. This proves the complete matrix.
Every row and column contains \(+1,0,-1\)
once; both row and column sums are zero.
Reversing the specified two lists gives the
negative transpose, since the admitted
distances are odd. It is not the same
ordered reader.

\subsubsection{The complementary even weld of rank three}
\begin{theorem}[Static even-frame matrix]
\label{FR02_NEW_S013_C0005}
With
\[
 \kappa_t^{\rm diag}=
 \begin{cases}e_{16}&t\text{ even},\\e_0&t\text{ odd},\end{cases}
\]
the pair of lists at \(t,t+2\) gives
\begin{equation}
 e_{4+\langle t+4a\rangle_{12}}
 e_{4+\langle t+2+4b\rangle_{12}}
 =(M_{\rm diag}^+)_{ab}\kappa_t^{\rm diag},
 \quad
 M_{\rm diag}^+=
 \begin{pmatrix}1&0&1\\1&1&0\\0&1&1\end{pmatrix}
 =I_3+C_{\rm arm}.
 \label{FR02_NEW_S013_C0005_E01}
\end{equation}
Its determinant equals two and its inverse is
\[
 (M_{\rm diag}^+)^{-1}
 =\tfrac12(I_3-C_{\rm arm}+C_{\rm arm}^2)
 =\tfrac12\begin{pmatrix}
 1&1&-1\\-1&1&1\\1&-1&1
 \end{pmatrix}.
\]
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s13:c0005:p03:proof]{proof}.

The two superscripts on \(M_{\rm diag}^\pm\)
refer to the signed difference and unsigned
sum construction, not to the idempotents \(p_\pm\).
Both matrices are real coefficient arrays.
Their respective excluded slots belong to
windows five and six; the raw product at
those slots remains zero.

The two static readers are compared in the same order in Figure~\ref{FR02_NEW_S013_F001}.

\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\qquad}c}
\toprule
Odd ordered contrast & Even ordered weld\\
\midrule
\(\begin{array}{ccc}
 +&0&-\\-&+&0\\0&-&+
 \end{array}\)
&
\(\begin{array}{ccc}
 +&0&+\\+&+&0\\0&+&+
 \end{array}\)\\[2mm]
Window-five excluded slots&Window-six excluded slots\\
Rank two&Rank three\\
Constant-line kernel&No kernel\\
\bottomrule
\end{tabular}
\caption{The two static diagonal-frame readers, in
the same coefficient order. The identical support
has different signs and distinct forbidden windows.}
\label{FR02_NEW_S013_F001}
\end{figure}

\subsubsection{The incidence bridge to the preceding relational foundation}
\label{FR02_NEW_S013_C0006}
The abstract triangle introduced as the relational foundation has
directed incidence matrix
\[
 \partial_1^{\triangle}=\begin{pmatrix}-1&0&1\\1&-1&0\\0&1&-1\end{pmatrix}
     =C_{\rm arm}-I_3
\]
as an integer array, before identifying its
coordinates with arm coefficients. Its rows
are formal endpoint names and its columns
the ordered edges \((0,1),(1,2),(2,0)\).
Map those ordered endpoint and edge bases
separately to the three real coordinate slots.
Under these two explicitly declared coordinate
identifications the raw odd contrast is
\(-\partial_1^{\triangle}\). The unsigned endpoint-sum map sends
an edge to the sum of its two endpoint names;
its matrix in the same formal bases is
\[
 |\partial_1^{\triangle}|_{\rm entry}=I_3+C_{\rm arm}=M_{\rm diag}^+.
\]
Here the absolute value is entrywise, not
a determinant or matrix norm.
This supplies a direct bridge between the
formal oriented and unsigned incidence arrays
and the two arrays derived from the raw table.
The unsigned endpoint map is an additional
declared reading of the preceding incidence
data, not its oriented boundary map.
Write \(\partial_2^\triangle\) for the oriented face-to-edge
boundary on this triangle, in the displayed edge order.
The oriented boundary identity is
\(\partial_1^\triangle\partial_2^\triangle=0\);
it does not assert the corresponding identity for the
unsigned endpoint-sum map.
The previously established nonuniqueness of gluing distinct
faces also remains: a single matching local
array does not choose a global complex.

\subsubsection{Complementary Gram identity and full coefficient recovery}
\begin{theorem}[Exact contrast--weld complementarity]
\label{FR02_NEW_S013_C0007}
For the two arrays just derived,
\begin{align}
 (M_{\rm diag}^-)^{\mathsf T}M_{\rm diag}^-
     &=3I_3-\mathbf1\mathbf1^{\mathsf T},\\
 (M_{\rm diag}^+)^{\mathsf T}M_{\rm diag}^+
     &=I_3+\mathbf1\mathbf1^{\mathsf T},\\
 \boxed{(M_{\rm diag}^-)^{\mathsf T}M_{\rm diag}^-
     +(M_{\rm diag}^+)^{\mathsf T}M_{\rm diag}^+=4I_3.}
 \label{FR02_NEW_S013_C0007_E01}
\end{align}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s13:c0007:p04:proof]{proof}.

The first Gram matrix is the ordinary
triangle graph Laplacian and the second
its signless Laplacian. Their eigenvalues
on the constant line and its orthogonal
complement are respectively \(0,3\) and
\(4,1\). This is a precise occurrence of
standard graph matrices in the raw algebraic
coefficient comparison.
For every coefficient column \(x\),
\begin{equation}
 \|M_{\rm diag}^-x\|^2+\|M_{\rm diag}^+x\|^2
       =4\|x\|^2 .
 \label{FR02_NEW_S013_C0007_E02}
\end{equation}
Thus \(x\mapsto(M_{\rm diag}^-x,M_{\rm diag}^+x)/2\)
is an isometry into the direct sum of the two
coefficient spaces, with exact reconstruction
\[
 x=\tfrac14\left((M_{\rm diag}^-)^{\mathsf T}
        (M_{\rm diag}^-x)+(M_{\rm diag}^+)^{\mathsf T}
        (M_{\rm diag}^+x)\right).
\]
Equivalently the contrast alone determines
the balanced part and the retained scalar
\(\mathbf1^{\mathsf T}x\) determines the
constant part:
\[
 x=\tfrac13\mathbf1(\mathbf1^{\mathsf T}x)
             +\tfrac13(M_{\rm diag}^-)^{\mathsf T}M_{\rm diag}^-x .
\]
The two channels must keep their anchor-lane
and ordering tags. This identity is not
a time-evolution conservation law or a
damping coefficient. The zero total of the
odd contrast does not imply an absence of
its constituent ordered returns.

\subsubsection{The integer parity lattice of the even weld}
\begin{proposition}[Coefficient lattice]
\label{FR02_NEW_S013_C0008}
On the declared integer arm coefficient subgroup,
\begin{equation}
 M_{\rm diag}^+\mathbb Z^3=
 \{(x_1,x_2,x_3)\in\mathbb Z^3:
                 x_1+x_2+x_3\equiv0\pmod2\}.
 \label{FR02_NEW_S013_C0008_E01}
\end{equation}
\end{proposition}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s13:c0008:p05:proof]{full proof};
\hyperref[der:algebra:s13:even-lattice-inverse]{equation~\ref*{der:algebra:s13:even-lattice-inverse}}.

The three image generators in \(F_{\rm arm}\) are
\[
 w_1=e_1+e_2,\quad w_2=e_2+e_3,\quad w_3=e_3+e_1.
\]
By the arm square and the positive coefficient
form \(g_F\) of Section~\ref{FR02_NEW_S007},
each \(w_a^2=-2e_0\), and their Gram matrix
has diagonal two and off-diagonal one.
For \(a\ne b\), \((w_a-w_b)^2=-2e_0\).
The coefficient volume of their parallelotope
relative to the original arm basis is two.
On this integer subgroup with its positive
coefficient form, the resulting lattice is
the classical root lattice \(\mathrm{D}_3\), equivalently
the face-centered cubic lattice in this
normalization. The nonzero shortest vectors
are the twelve \(\pm e_a\pm e_b\), \(a<b\):
a squared integer length one would have
odd coordinate sum, while the displayed
vectors have squared length two.
The integer restriction and the use of
\(g_F\) specify the carrier of this identification.
No physical lattice, spatial dimension, cell
growth rule, or global gluing is selected.

\subsubsection{Forbidden binary windows and nonzero ternary witnesses}
\label{FR02_NEW_S013_C0009}
For every rim address \(r\) the raw products
at separations five and six are zero.
Nevertheless, with indices reduced modulo twelve,
\begin{align}
 \operatorname{As}_\mu(e_{4+r},e_{4+\langle r+1\rangle_{12}},
                         e_{4+\langle r+6\rangle_{12}})
 &=e_{4+\langle r+6\rangle_{12}},\\
 \operatorname{As}_\mu(e_{4+r},e_{4+\langle r-1\rangle_{12}},
                         e_{4+\langle r+5\rangle_{12}})
 &=-e_{4+\langle r+5\rangle_{12}} .
 \label{FR02_NEW_S013_C0009_E01}
\end{align}
The first left tree has a positive admitted
adjacent pair followed by an anchor action,
and its other tree has a forbidden inner
pair of separation five. In the second
case the first pair is negative and the
other inner pair has separation six.
These witnesses are consequences of explicit
parenthesization, not permission to change
either excluded binary cell.

\subsubsection{Two inequivalent intermediate readers}
\begin{definition}[Paired and GC1 readers]
\label{FR02_NEW_S013_C0010}
For this subsection only let
\(i(r)=4+\langle r\rangle_{12}\) denote
an integer basis index. Define the finite set
\[
 \mathcal I(r,s)=
 \{k\in\mathbb Z_{12}: k\ne r,s,\
 e_{i(r)}e_{i(k)}\ne0_V,\
 e_{i(k)}e_{i(s)}\ne0_V\}.
\]
The paired intermediate reader is
\begin{equation}
 \mathcal W(r,s)=\sum_{k\in\mathcal I(r,s)}
             (e_{i(r)}e_{i(k)})(e_{i(k)}e_{i(s)}).
 \label{FR02_NEW_S013_C0010_E01}
\end{equation}
The distinct fully left-associated reader is
\begin{equation}
 \mathcal B_{\rm GC1}(r,s)=
 \sum_{k=0}^{11}(((e_{i(r)}e_{i(k)})e_{i(s)})e_{i(k)}).
 \label{FR02_NEW_S013_C0010_E02}
\end{equation}
\end{definition}
Both use the raw table. Their binary trees,
summation rules and ordered outputs differ.
In particular the paired reader is not
the GC1 evaluation of its four-letter word.

\begin{theorem}[Complete static forbidden-window evaluations]
\label{FR02_NEW_S013_C0011}
For all \(r\in\mathbb Z_{12}\),
\begin{align}
 \mathcal W(r,r+5)&=2p_+,&
 \mathcal B_{\rm GC1}(r,r+5)&=2(-1)^r p_-,\\
 \mathcal W(r,r+6)&=6e_{16},&
 \mathcal B_{\rm GC1}(r,r+6)&=2p_+,\\
 \mathcal W(r,r-5)&=-2p_+,&
 \mathcal B_{\rm GC1}(r,r-5)&=0_V .
 \label{FR02_NEW_S013_C0011_E01}
\end{align}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s13:c0011:p06:proof]{full proof};
\hyperref[der:algebra:s13:intermediate-support]{equation~\ref*{der:algebra:s13:intermediate-support}}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{c l l}
\toprule
\(d\)& Ordered intermediate offsets \(h\)& Paired returns in that order\\
\midrule
5&\(1,2,3,4,8,9\)&
 \(e_{16},e_0,e_{16},e_0,-e_0,-e_{16}\)\\
6&\(2,3,4,8,9,10\)&
 \(e_{16},e_{16},e_{16},e_{16},e_{16},e_{16}\)\\
7&\(3,4,8,9,10,11\)&
 \(e_0,e_{16},-e_{16},-e_0,-e_{16},-e_0\)\\
\bottomrule
\end{tabular}
\caption{Complete paired route census, independent
of the initial address parity.}
\label{FR02_NEW_S013_T001}
\end{table}
\begin{table}[htbp]
\centering\small
\begin{tabular}{c l l}
\toprule
\(d\)&\(r\) even: GC1 terms&\(r\) odd: GC1 terms\\
\midrule
5&\(e_{16},-e_{16},e_0,-e_0,e_0,-e_{16}\)&
 \(e_0,-e_0,e_{16},-e_{16},e_{16},-e_0\)\\
6&\(e_0,-e_0,e_{16},e_{16},-e_{16},e_0\)&
 \(e_{16},-e_{16},e_0,e_0,-e_0,e_{16}\)\\
7&\(e_{16},-e_{16},e_{16},-e_0,e_0,-e_{16}\)&
 \(e_0,-e_0,e_0,-e_{16},e_{16},-e_0\)\\
\bottomrule
\end{tabular}
\caption{GC1 outputs in the intermediate offset
order of the paired table. The sums do not
equal the paired sums.}
\label{FR02_NEW_S013_T002}
\end{table}

These exact formulas distinguish the
two forbidden separations and the two
directions of separation five, without
opening their raw binary products.
For the local anchor quadratic form
\(q_{\rm anc}(\alpha e_0+\beta e_{16})
=\alpha^2-\beta^2\),
\[
 q_{\rm anc}(\mathcal W(r,r\pm5))=0,\qquad
 q_{\rm anc}(\mathcal W(r,r+6))=-36.
\]
Moreover
\[
 \mathcal W(r,r\pm5)^2=4p_+,\qquad
 \mathcal W(r,r+6)^2=36e_0 .
\]
Thus squaring the paired return erases
its sign at the directed fifth window.
The GC1 fifth-window return instead lies
on the complementary negative anchor
line, with square \(4p_-\).
The GC1 opposite-window return lies on
the positive anchor line with square
\(4p_+\). The zero GC1 return at \(d=7\)
is not a zero paired return.
Neither coefficient nullity nor these
finite sums constitutes a physical
null signal or a transition law.

\subsubsection{An admitted triangle and its exact closure defect}
\label{FR02_NEW_S013_C0012}
For three named rim addresses \(r,r-2,r+2\),
form the three separately tagged admitted
returns
\[
 \ell_1=e_{i(r)}e_{i(r-2)},\qquad
 \ell_2=e_{i(r)}e_{i(r+2)},\qquad
 \ell_3=e_{i(r-2)}e_{i(r+2)}.
\]
Their separations are \(2,2,4\), all admitted.
For even \(r\) the returns are
\((e_{16},e_{16},e_0)\); for odd \(r\)
they are \((e_0,e_0,e_{16})\).
The lane calculation is directly
\(2r-2,2r+2,2r\bmod4\).
Since the anchor plane is associative
and both basis returns are self-inverse,
\begin{equation}
 \ell_1\ell_2-\ell_3=
 \begin{cases}0_V&r\text{ even},\\2p_-&r\text{ odd},\end{cases}
 \qquad
 H_{\rm tri}=\ell_1\ell_2\ell_3^{-1}
 =\begin{cases}e_0&r\text{ even},\\e_{16}&r\text{ odd}.\end{cases}
 \label{FR02_NEW_S013_C0012_E01}
\end{equation}
The two signed readings of the loop product
are \(1,(-1)^r\). This is a group-valued
triangle loop on the declared edge labels
in the two-element subgroup \(\{e_0,e_{16}\}\).
In the terminology of a declared discrete
connection it is its local holonomy.
No global connection or geometric curvature
has been constructed by this calculation.
It is also distinct from the oriented
boundary identity of the abstract triangle. The triangle
defect at odd \(r\) is in the negative
anchor line, whereas the paired fifth
window return is in the positive line.

\subsubsection{Information retained by the readers}
\label{FR02_NEW_S013_C0013}
The static results establish three precise
limitations of using only a returned value:
the raw pair compression forgets balanced
arm coefficients; the odd-address bracket
forgets its entire carrier; and the two
window readers, despite sharing the same
set of intermediate indices in the excluded
windows, differ in their anchor outputs.
A record of a compound word must therefore
retain its ordered labels, evaluation tree,
reader type and relevant coefficient data
when recovery of that information is required.
An address or returned element is not a
complete ordered history. No father--child
law is inferred from the triangle alone.

\subsection{The three anchor actions and their algebraic sectors}
\label{FR02_NEW_S014}

\subsubsection{A common element square and three distinct comparison products}
\label{FR02_NEW_S014_C0001}
The governing relation is
\begin{equation}
 \boxed{e_{16}^2=(-e_{16})(-e_{16})=e_0.}
 \label{FR02_NEW_S014_C0001_E01}
\end{equation}
The equality with the two negative factors follows
from bilinearity. It does not identify the two
signed elements \(e_{16},-e_{16}\), nor does
it by itself prescribe the square of a regular
operator on an arbitrary third argument.

We recall the comparison family already defined in
Section~\ref{FR02_NEW_S009}. Let \(j\in\{0,1,6\}\)
and let \(\mu^{[j]}\) retain every cell of the fixed multiplication table
except the two symmetric anchor--rim blocks:
\begin{equation}
 \mu^{[j]}(e_{16},e_{4+r})
 =\mu^{[j]}(e_{4+r},e_{16})
 =e_{4+\langle r+j\rangle_{12}}.
 \label{FR02_NEW_S014_C0001_E02}
\end{equation}
The case \(j=0\) is exactly the authorized
frozen multiplication \(\mu\).
The case \(j=1\) records the historical
adjacent-address anchor action in a controlled
comparison, and \(j=6\) records the half-turn
address comparison. The words adjacent and
half-turn refer to the static cyclic labels;
no temporal operation is introduced here.

\begin{table}[htbp]
\centering
\begin{tabular}{c l l}
\toprule
Product& Anchor--rim action & Status\\
\midrule
\(\mu^{[0]}\)&\(e_{4+r}\mapsto e_{4+r}\)&Fixed multiplication table\\
\(\mu^{[1]}\)&\(e_{4+r}\mapsto e_{4+\langle r+1\rangle_{12}}\)&Comparison only\\
\(\mu^{[6]}\)&\(e_{4+r}\mapsto e_{4+\langle r+6\rangle_{12}}\)&Comparison only\\
\bottomrule
\end{tabular}
\caption{The three complete products are specified by
the same raw table and the two changed ordered blocks.
No additional product is selected by this table.}
\label{FR02_NEW_S014_T001}
\end{table}

The two alternative products each change 24 ordered
cells. All other 265 ordered cells agree with the fixed multiplication table.
In particular the unit, every basis square, the arm
law, the mixed arm--rim wall, all four rim channels,
and the raw excluded windows five and six agree.
Every basis product has the same two anchor
coefficients in all three comparisons; the changed
outputs lie entirely in \(R_{\rm addr}\).

Because the changed cells are symmetric, all three
products have exactly the same antisymmetrization
\[
 [x,y]_{\mu^{[j]}}=[x,y]_\mu .
\]
Hence the two-step nilpotent Lie structure and the
Jacobi and Malcev conclusions of Section~\ref{FR02_NEW_S006}
are preserved. This is not a claim that the raw
associator or the full algebra is preserved.
Equality of a bracket is weaker than equality
of a bilinear multiplication.

\subsubsection{Static relabeling and preservation of the raw channels}
\label{FR02_NEW_S014_C0002}
For an integer \(h\), denote the purely static
basis relabeling on the rim by \(P_h^{\rm lab}\),
\[
 P_h^{\rm lab}e_{4+r}
 =e_{4+\langle r+h\rangle_{12}},
\]
and extend it by the identity on \(C_{\rm anc}\)
and \(F_{\rm arm}\) when explicitly referring
to the full carrier. This is a permutation
of coordinate names, not an additional raw
multiplication and not a dynamical generator.

Simultaneous relabeling of a rim pair keeps its
directed displacement and its admission status.
Its channel index increases by \(2h\bmod4\).
For even \(h\) it follows that every raw cell
is preserved, including the squares, mixed wall
and anchor cells. Thus the full relabeling is
a raw automorphism for even \(h\).
For odd \(h\) the admitted distinct rim returns
exchange the two anchor basis outputs, while
their signs stay fixed. Equal-address negative
squares are not exchanged. By bilinearity,
on \(R_{\rm addr}\) the exact identity is
\begin{equation}
 (P_h^{\rm lab}x)(P_h^{\rm lab}y)
 =e_{16}(xy)-2\langle x,y\rangle_{\rm coef}p_-
 \qquad(h\text{ odd}).
 \label{FR02_NEW_S014_C0002_E01}
\end{equation}
The coefficient pairing is the ordinary
sum of corresponding real basis coefficients.
For equal basis inputs the right-hand side
is \(-e_{16}-2p_-=-e_0\), as required.
For distinct admitted inputs the second term
vanishes and multiplication by \(e_{16}\)
exchanges the anchor lanes. For excluded
inputs both terms vanish.
The witness \(e_4e_5=e_0\) but
\(e_5e_6=e_{16}\) shows that the odd
relabeling is not a raw automorphism.
These are static table-covariance statements.

\subsubsection{The anchor element versus its restricted operator}
\begin{theorem}[Representation defect]
\label{FR02_NEW_S014_C0003}
For \(c=ae_0+be_{16}\in C_{\rm anc}\), write
\[
 \rho_j(c)=L_c^{[j]}|_{R_{\rm addr}},
 \qquad A_{{\rm anc},j}=L_{e_{16}}^{[j]}|_{R_{\rm addr}} .
\]
Then
\begin{equation}
 \rho_j(c)=aI_R+bA_{{\rm anc},j},\qquad
 \rho_j(c)\rho_j(d)-\rho_j(cd)
       =b d_{16}(A_{{\rm anc},j}^{\,2}-I_R)
 \label{FR02_NEW_S014_C0003_E01}
\end{equation}
for \(d=d_0e_0+d_{16}e_{16}\).
The restriction \(\rho_j\) is multiplicative
precisely for \(j=0,6\), and is both
multiplicative and injective precisely
for \(j=6\).
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s14:c0003:p01:proof]{proof}.

The representation of the anchor plane on
the rim is a different question from
injectivity of the full left family
\(x\mapsto L_x^{[j]}\) on \(V_{17}\).
The latter holds for all three products
because \(L_x^{[j]}(e_0)=x\).

The general relation
\[
 L_{(-e_{16})}^{[j]}=-L_{e_{16}}^{[j]}
\]
follows from linearity, so the two signs
have the same operator square. But the
operator square need not equal the
operator of the element square:
\[
 (L_{e_{16}}^{[j]})^2
 \quad\hbox{versus}\quad L_{e_{16}^2}^{[j]}=I.
\]
For \(j=1\) the two expressions differ
on the rim. The element axiom alone
does not contradict this comparison.

If the candidate family were extended
to all twelve static translations, a
root-preserving translation in the
residue-\(3\) root chart must satisfy
\(j\equiv0\pmod3\). Requiring in
addition an involutive restricted
operator imposes \(2j\equiv0\pmod{12}\).
The remaining choices would then be
\(0,6\); a nonidentity requirement
would leave only \(6\). This is a
conditional uniqueness result for
those extra constraints. It is not a
proof that the constraints must be
imposed on the anchor action itself.

\subsubsection{Element idempotents and the operator rank comparison}
\label{FR02_NEW_S014_C0004}
In every comparison product,
\(p_\pm^2=p_\pm\), because the
local anchor plane has not changed.
Nevertheless their restricted left
maps are
\begin{equation}
 L_{p_\pm}^{[j]}|_R
   =\tfrac12(I_R\pm A_{{\rm anc},j}),
 \qquad
 (L_{p_\pm}^{[j]}|_R)^2-L_{p_\pm}^{[j]}|_R
   =\tfrac14(A_{{\rm anc},j}^{\,2}-I_R).
 \label{FR02_NEW_S014_C0004_E01}
\end{equation}
For the current law the plus and minus
ranks on \(R_{\rm addr}\) are 12 and zero.
For \(j=1\), a twelve-cycle has a
one-dimensional fixed space and a
one-dimensional alternating-sign
space; the two ranks are both 11.
The maps in this case are not
idempotent. The square defect has rank
10: the square of a twelve-cycle has
two six-cycles, hence fixed space of
dimension two.
For \(j=6\), the action has six
disjoint two-cycles, contributing
one positive and one negative
direction each. Both maps are then
idempotent of rank six and annihilate
one another under composition.
No independent third idempotent is
created in the anchor plane.

On the two-dimensional anchor plane
itself \(L_{p_+}\) and \(L_{p_-}\)
each have rank one. On the arms the
plus map is identity and the minus
map is zero. Adding those unchanged
contributions gives full-carrier
ranks:
\[
 \operatorname{rank}L_{p_+}^{[j]}
       =16,15,10,\qquad
 \operatorname{rank}L_{p_-}^{[j]}
       =1,12,7
\]
in the order \(j=0,1,6\).

\subsubsection{Comparison of associator images and nuclei}
\label{FR02_NEW_S014_C0005}
The element-square comparison by itself
does not capture the changed ternary
products. Define \(\operatorname{As}_{[j]}\)
by the two raw trees, now both evaluated
using the particular \(\mu^{[j]}\).
For each table all 4913 ordered basis
triples have been evaluated as full
coefficient vectors. The resulting
census is:
\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\toprule
Quantity&\(j=0\)&\(j=1\)&\(j=6\)\\
\midrule
Changed ordered cells&0&24&24\\
Nonzero basis associators&2682&2742&2586\\
Changed associators relative to RAW&0&1380&1368\\
Rank of associator linearization&16&17&17\\
Middle-slot failures for \(e_{16}\)&0&108&0\\
First-slot failures for \(e_{16}\)&117&123&105\\
Dimension of middle nucleus&2&1&2\\
Rim rank of \(L_{p_-}\)&0&11&6\\
Full rank of \(L_{p_-}\)&1&12&7\\
\bottomrule
\end{tabular}
\caption{Exact comparison census. All associators
use the same ordered basis and their own specified
binary table. Counts of basis witnesses are not
in general basis-independent invariants.}
\label{FR02_NEW_S014_T002}
\end{table}

For clarity the middle-nucleus equality
for the half-turn comparison has an
analytical upper-bound witness.
On the rim the map \(P_6^{\rm lab}\)
is involutive and preserves the
rim product under simultaneous
relabeling, because six is even.
Thus
\[
 ((P_6^{\rm lab}x)y)=x(P_6^{\rm lab}y)
 \qquad(x,y\in R_{\rm addr}).
\]
Indeed simultaneously relabel the
pair \(x,P_6^{\rm lab}y\), noting
that the output is in the fixed
anchor plane. This proves the
middle-slot identity for two rim
arguments. The remaining cases
use the fixed arm action, the mixed
wall, and \( (P_6^{\rm lab})^2=I_R\)
for the adjacent anchor factors.
Hence \(C_{\rm anc}\) belongs to
the middle nucleus for \(j=6\),
as it already does for \(j=0\).
The unit alone supplies the required
null direction for \(j=1\).
The modular ranks of the three
middle-slot systems are 15,16,15
over \(\mathbb F_{1009}\); the
explicit null directions provide
matching characteristic-zero
upper bounds. This proves the
three nucleus dimensions.
For the associator images the
current upper bound and lower
bound were established in
Section~\ref{FR02_NEW_S010}.
The alternatives each have 17
independent rows modulo 1009,
so their image dimension is
the full ambient dimension 17.

\subsubsection{The positive reader of the outer-anchor defect}
\begin{theorem}[A complete rank discriminator for the three actions]
\label{FR02_NEW_S014_C0006}
Let \(B_R\) be the \(12\times12\) matrix of the rim bilinear form
defined by the coefficient reader \(\chi_+\),
\[
 (B_R)_{rs}=\chi_+(e_{4+r}e_{4+s}),
 \qquad \det B_R=129600.
\]
For rim vectors \(x,y\), the
positive coefficient of the
outer-anchor associator in the
comparison table is
\begin{equation}
 \chi_+(\operatorname{As}_{[j]}(e_{16},x,y))
 =x^{\mathsf T}(A_{{\rm anc},j}-I_R)^{\mathsf T}
                       B_R y.
 \label{FR02_NEW_S014_C0006_E01}
\end{equation}
Its bilinear matrix ranks are
\(0,11,6\) for \(j=0,1,6\),
respectively.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s14:c0006:p02:proof]{proof}.

The \(+\) in \(\chi_+\) denotes the \(p_+\) coefficient,
not positivity of the form: \((B_R)_{00}=\chi_+(e_4^2)=-1\).

In particular the half-turn and current
tables both satisfy the restricted
operator-square requirement, but the
positive outer-anchor reader distinguishes
them. A concrete static witness is
\(f=e_4-e_{10}\). Its square is
\(-2e_0\), since the cross terms
are excluded at separation six.
In the current law
\(\operatorname{As}_{[0]}(e_{16},f,f)=-4p_-\).
In the half-turn law
\(A_{{\rm anc},6}f=-f\), so
\(\operatorname{As}_{[6]}(e_{16},f,f)=4p_+\).
These are different signed outputs of
the same declared input triple.
The rank discriminator is not a norm,
a field strength or an election rule.

\subsubsection{Change of ideal and associative left envelope}
\begin{theorem}[The three comparison algebras are not isomorphic]
\label{FR02_NEW_S014_C0007}
Only the current product has
the proper ideal line \(\mathbb Rp_-\).
Each of the two alternative products
has the full matrix algebra as its
associative left-generated envelope,
and hence has no nonzero proper
left ideal or two-sided ideal.
All three products are pairwise
nonisomorphic as real algebras.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s14:c0007:p03:proof]{proof}; \hyperref[der:algebra:s14:c0007:p03:step-01]{equation~\ref*{der:algebra:s14:c0007:p03:step-01}}, \hyperref[der:algebra:s14:c0007:p03:step-02]{equation~\ref*{der:algebra:s14:c0007:p03:step-02}}, \hyperref[der:algebra:s14:c0007:p03:step-03]{equation~\ref*{der:algebra:s14:c0007:p03:step-03}}, \hyperref[FR02_NEW_S014_C0007_E01]{equation~\ref*{FR02_NEW_S014_C0007_E01}}.

The computed cumulative span ranks are shown in Figure~\ref{FR02_NEW_S014_F001}.

\begin{figure}[htbp]
\centering\small
\begin{tabular}{c|rrrrr}
\toprule
Length of operator word&0&1&2&3&4\\
\midrule
Current&1&17&255&273&273\\
Adjacent comparison&1&17&266&289&289\\
Half-turn comparison&1&17&247&278&289\\
\bottomrule
\end{tabular}
\caption{Cumulative ranks of the associative
left-generated spans. Once an ambient or invariant
upper bound is attained, further words do not
increase the rank. The horizontal index counts
operator factors, not elapsed time.}
\label{FR02_NEW_S014_F001}
\end{figure}
No conclusion of this comparison is
an instruction to replace the fixed multiplication table.
The invariant line, for example,
is essential for the current
signed information structure,
but loss of that line in another
comparison is a mathematical
difference to be recorded, not
by itself a criterion of physical
acceptance or rejection.

\subsubsection{Realization of the three static actions using only current left maps}
\begin{theorem}[Raw operator realization]
\label{FR02_NEW_S014_C0008}
There is an explicit operator in the
current left envelope realizing each
static relabeling on the rim and
vanishing on the arm and anchor
summands.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s14:c0008:p04:proof]{proof}; \hyperref[der:algebra:s14:c0008:p04:step-01]{equation~\ref*{der:algebra:s14:c0008:p04:step-01}}, \hyperref[FR02_NEW_S014_C0008_E01]{equation~\ref*{FR02_NEW_S014_C0008_E01}}.

In particular \(T_0^{\rm op}\) is
the rim coordinate idempotent,
and the current-envelope operator
\begin{equation}
 \mathcal L_h^{\rm cmp}
    =L_{e_{16}}+T_h^{\rm op}-T_0^{\rm op}
 \label{FR02_NEW_S014_C0008_E02}
\end{equation}
agrees on all seventeen basis
vectors with \(L_{e_{16}}^{[h]}\)
for \(h=0,1,6\). The raw element
\(e_{16}\) and its left map
have not changed. The new
expression is a composite
endomorphism in the existing
left envelope. The two routes
are equal as operators but
use different middle anchor
returns. The exact companion
checks both routes on all
seventeen inputs for all three
indices, using the integer
adjugate of \(B_R\) and the
common denominator 129600.

This realization does not realize
the whole alternative product
inside the current left envelope:
every current composed left map
preserves \(\mathbb Rp_-\),
while the full collection of
alternative left maps does not.
The index \(h\) is supplied to
the construction; its selection
is not proved by the operator
identity.

\subsubsection{Three real sectors of a declared comparison operator}
\label{FR02_NEW_S014_C0009}
We retain the definitions
\(K_j=(A_{{\rm anc},j})^3\) and
\(S_+^{(j)},S_-^{(j)},S_{\rm osc}^{(j)}\)
from Section~\ref{FR02_NEW_S009}.
Since the restricted matrix
is a permutation shifting the
twelve static labels by \(j\),
\(K_j^4=I_R\) for all three
comparisons.
The real primary factors of its
annihilating polynomial are
\[
 X^4-1=(X-1)(X+1)(X^2+1).
\]
They are pairwise coprime over
the reals. The three polynomial
readers
\[
 \begin{aligned}
 P_{S+}^{(j)}&=\tfrac14(I+K_j+K_j^2+K_j^3),\\
 P_{S-}^{(j)}&=\tfrac14(I-K_j+K_j^2-K_j^3),\\
 P_{S{\rm osc}}^{(j)}&=\tfrac12(I-K_j^2)
 \end{aligned}
\]
are complementary idempotent
operators. Multiplication modulo
\(X^4-1\) proves their sum is
\(I_R\), their mutual products
vanish, and their images are
the kernels of \(K_j-I\),
\(K_j+I\), and \(K_j^2+I\)
respectively. They are
self-adjoint in the ordinary
coefficient pairing since
\(K_j^{\mathsf T}=K_j^{-1}\).
The cube here is the cube
of the specified operator,
not the cube of the element
\(e_{16}\).

\begin{table}[htbp]
\centering
\begin{tabular}{c|rrr|rrr}
\toprule
&\multicolumn{3}{c|}{Rim carrier}
 &\multicolumn{3}{c}{Full left-map cube}\\
\(j\)&Positive&Negative&Oscillatory
     &Positive&Negative&Oscillatory\\
\midrule
0&12&0&0&16&1&0\\
1&3&3&6&7&4&6\\
6&6&6&0&10&7&0\\
\bottomrule
\end{tabular}
\caption{The three real primary sectors for each
declared comparison. The right-hand columns use
\((L_{e_{16}}^{[j]})^3\) on the full carrier,
not a cube of an element.}
\label{FR02_NEW_S014_T003}
\end{table}

\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s14:c0009:p05:proof]{proof}.

The three sectors are not three
primitive anchor idempotents.
Indeed on \(C_{\rm anc}\) the
coordinate product in the
\(p_\pm\) basis is componentwise.
Its only idempotents are
\(0_V,p_+,p_-,e_0\). Three
nonzero pairwise annihilating
idempotents would be independent:
multiplication by each one
in a linear dependence isolates
its coefficient. That is
impossible on a two-dimensional
carrier. The third sector
above is a real operator
subspace of a declared larger
carrier, not a third element
or a third independent anchor
character.

For \(j=1\) the two fixed-sign
sectors combine to
\[
 S_+^{(1)}\oplus S_-^{(1)}
 =\ker(A_{{\rm anc},6}-I_R),
 \qquad
 S_{\rm osc}^{(1)}
 =\ker(A_{{\rm anc},6}+I_R).
\]
This follows from
\(K_1^2=A_{{\rm anc},6}\)
and the three polynomial
kernel definitions.
It is a refinement of a
two-sector decomposition by
the explicitly declared
comparison operator. It
does not select a physical
role for that operator.

\subsubsection{The diagonal oscillatory witness and its two signed square readings}
\label{FR02_NEW_S014_C0010}
Use the fixed diagonal sums \(d_t\)
of Section~\ref{FR02_NEW_S008},
with \(t\) reduced modulo four.
Set \(x_{\rm osc}=d_0-d_2\),
\(y_{\rm osc}=d_1-d_3\) as in
Section~\ref{FR02_NEW_S009}.
For the fixed-label comparison
\(K_1\), the action on a diagonal
sum is \(d_t\mapsto d_{t+3}\).
Consequently
\[
 K_1x_{\rm osc}=-y_{\rm osc},\qquad
 K_1y_{\rm osc}=x_{\rm osc},\qquad
 K_1^2|_{\operatorname{span}\{x_{\rm osc},y_{\rm osc}\}}=-I.
\]
The two other diagonal combinations
\[
 d_{\rm sum}=d_0+d_1+d_2+d_3,\qquad
 d_{\rm alt}=d_0-d_1+d_2-d_3
\]
are respectively fixed and
negated by this comparison.
This gives the decomposition
\(1+1+2\) on the four-dimensional
diagonal sum carrier, distinct
from \(3+3+6\) on the entire rim.

The raw diagonal product table
gives
\[
 x_{\rm osc}^2=6e_0-12e_{16},\quad
 y_{\rm osc}^2=-18e_0+12e_{16},\quad
 x_{\rm osc}y_{\rm osc}+y_{\rm osc}x_{\rm osc}=0_V.
\]
Thus for \(v=a x_{\rm osc}+b y_{\rm osc}\),
\begin{equation}
 v^2=-6(a^2+b^2)p_++(18a^2-30b^2)p_-.
 \label{FR02_NEW_S014_C0010_E01}
\end{equation}
The comparison sends the coefficient
pair \((a,b)\) to \((b,-a)\).
The positive square coefficient
is unchanged, and the negative
one becomes \(18b^2-30a^2\).
Their two negative values can
be written as their common
mean \(-6(a^2+b^2)\) plus
or minus \(24(a^2-b^2)\).
Two applications of \(K_1\)
send \(v\) to \(-v\), which
has the original square.
In particular the four distinct
signed vectors
\(x_{\rm osc},-y_{\rm osc},-x_{\rm osc},y_{\rm osc}\)
have alternating negative
square coefficients 18 and
\(-30\), with constant positive
coefficient \(-6\).
The sign reversal of the vector
is lost in the square.

The comparison operator's orbit on the declared carrier is shown in Figure~\ref{FR02_NEW_S014_F002}.

\begin{figure}[htbp]
\centering
\[
 \begin{array}{ccc}
 x_{\rm osc}&\longrightarrow&-y_{\rm osc}\\
 \uparrow&&\downarrow\\
 y_{\rm osc}&\longleftarrow&-x_{\rm osc}
 \end{array}
\]
\[
 \begin{array}{c|cccc}
 v&x_{\rm osc}&-y_{\rm osc}&-x_{\rm osc}&y_{\rm osc}\\
 \hline
 \chi_+(v^2)&-6&-6&-6&-6\\
 \chi_-(v^2)&18&-30&18&-30
 \end{array}
\]
\caption{The orbit of one declared comparison
operator on the static diagonal sum carrier.
Arrows represent applications of that operator,
not clock motion or physical time.}
\label{FR02_NEW_S014_F002}
\end{figure}
The diagram uses the active
fixed-label convention; reversing
the map reverses the orbit.
No claim is made here that this
comparison action is the actual
clock or that the diagonal
sum plane exhausts the six-dimensional
oscillatory sector.

\subsubsection{The finite-list selection obstruction}
\begin{obstruction}[One unlabelled linear map cannot switch among three actions pointwise]
\label{FR02_NEW_S014_C0011}
Let \(T:R_{\rm addr}\to R_{\rm addr}\)
be real-linear and suppose
\[
 Tx\in\{A_{{\rm anc},0}x,A_{{\rm anc},1}x,
                      A_{{\rm anc},6}x\}
 \qquad\text{for every }x\in R_{\rm addr}.
\]
Then \(T\) equals one fixed candidate
on the whole carrier.
\end{obstruction}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s14:c0011:p06:proof]{proof}.

The statement holds for any
finite list of linear maps
over the infinite field
\(\mathbb R\). It does not
exclude comparison-dependent
operations on a separately
tagged record, a nonlinear
selection, or an action
specified only on a list
of basis atoms. Such a
selection would require its
own explicit domain, rule
and verification.
The square of the anchor
alone supplies none of
those choices.

\subsubsection{Scope of the comparison algebras}
\label{FR02_NEW_S014_C0012}
Each comparison table is obtained by changing
only the declared 24 ordered cells. The 14739 basis triples
across the three products determine their trilinear associators;
the middle-nucleus systems and
left-word ranks distinguish their multiplication actions. The reader
and polynomial sector identities use the indicated rim carrier.
The dimension proofs combine
modular lower bounds with explicit
analytical upper bounds; they are
not floating-point rank estimates.

The three comparisons preserve
the basis squares and binary
channel ledger but differ in
their associators, ideal structure,
and available regular envelopes.
No clock action or rule for
selecting a comparison table
is introduced. The current
multiplication remains the fixed multiplication table.

\subsection{Boolean algebra, logic gates and reversible information}
\label{FR02_NEW_S015}

The Boolean operations here act on the two idempotent coordinates
of the associative anchor plane. We obtain the carrier from anchor
multiplication, then compute the gates in those coordinates.
Reversible circuits, the raw sign reader, and the independent residue
sign act on separately specified carriers.

\subsubsection{The two independent anchor activation coordinates}
\label{FR02_NEW_S015_C0001}
The first dependency is \(e_{16}^2=e_0\).
In the associative commutative anchor plane
\[
 p_+=\tfrac12(e_0+e_{16}),\qquad
 p_-=\tfrac12(e_0-e_{16}),
\]
and direct multiplication gives
\[
 p_\pm^2=p_\pm,\quad p_+p_-=p_-p_+=0_V,\quad
 p_++p_-=e_0 .
\]
A vector \(c=up_++vp_-\) is idempotent if and
only if \(u^2=u,\ v^2=v\). Over the real field
this forces \(u,v\in\{0,1\}\), giving exactly
four anchor idempotents. Define their set by
\begin{equation}
 \mathscr I_{\rm anc}
 =\{up_++vp_-:u,v\in\{0,1\}\}
 =\{0_V,p_+,p_-,e_0\}.
 \label{FR02_NEW_S015_C0001_E01}
\end{equation}
This is a subset of the anchor plane, not an
assertion that the full seventeen-dimensional
algebra has only four idempotents.

\begin{table}[H]
\centering
\begin{tabular}{cccl}
\toprule
\(u\)&\(v\)&Element&Activation state\\
\midrule
0&0&\(0_V\)&Neither coordinate active\\
1&0&\(p_+\)&Positive coordinate only\\
0&1&\(p_-\)&Negative coordinate only\\
1&1&\(e_0\)&Both coordinates active\\
\bottomrule
\end{tabular}
\caption{All four local idempotents and their two
independent activation bits. The sign of the
second character does not make its activation
bit a negative real number.}
\label{FR02_NEW_S015_T001}
\end{table}

In particular the state in which both
coordinates are active is \(e_0\), not
a third independent anchor idempotent.
The two bits have all four combinations
available. A third indicator for simultaneous
activation is the dependent bit \(uv\).
The two readings \(\chi_\pm\) on the
anchor plane distinguish all four
states. This is a Boolean carrier
constructed from real algebraic
idempotents; it does not assume a
physical two-state device.

\subsubsection{Seven Boolean operations derived on the anchor idempotents}
\begin{theorem}[Exact componentwise Boolean algebra]
\label{FR02_NEW_S015_C0002}
For \(A,B\in\mathscr I_{\rm anc}\) the
following seven operations are closed
on \(\mathscr I_{\rm anc}\):
\begin{align}
 \operatorname{AND}(A,B)&=AB,\\
 \operatorname{OR}(A,B)&=A+B-AB,\\
 \operatorname{NOT}(A)&=e_0-A,\\
 \operatorname{XOR}(A,B)&=A+B-2AB,\\
 \operatorname{NAND}(A,B)&=e_0-AB,\\
 \operatorname{NOR}(A,B)&=e_0-A-B+AB,\\
 \operatorname{XNOR}(A,B)&=e_0-A-B+2AB.
 \label{FR02_NEW_S015_C0002_E01}
\end{align}
Under the coordinate identification
\(up_++vp_-\mapsto(u,v)\), these are
exactly the corresponding ordinary
Boolean operations applied independently
to the two coordinates.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:algebra:boolean-anchor}
\noindent\textbf{Classical correspondence --- Boolean algebra of two coordinates.}
The \hyperref[der:algebra:s15:c0002:p01:step-01]{coordinate product
(equation~\ref*{der:algebra:s15:c0002:p01:step-01})} gives
conjunction independently on each bit; the other operations in
\eqref{FR02_NEW_S015_C0002_E01} follow on the same four-element carrier; see the \hyperref[der:algebra:s15:c0002:p01:proof]{polynomial derivation}.
\end{equationcard}

\begin{table}[H]
\centering\small
\begin{tabular}{cc|rrrrrr}
\toprule
\(a\)&\(b\)&AND&OR&XOR&NAND&NOR&XNOR\\
\midrule
0&0&0&0&0&1&1&1\\
0&1&0&1&1&1&0&0\\
1&0&0&1&1&1&0&0\\
1&1&1&1&0&0&0&1\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{cc}
\toprule
\(a\)&NOT\\
\midrule
0&1\\
1&0\\
\bottomrule
\end{tabular}
\caption{Scalar truth tables for each signed activation
coordinate. They are consequences of the polynomial
gate definitions on idempotent inputs.}
\label{FR02_NEW_S015_T002}
\end{table}

\begin{table}[H]
\centering\small

\(\texttt{00}=0_V,\ \texttt{10}=p_+,\ \texttt{01}=p_-,\
\texttt{11}=e_0\), with the \(p_+\) bit first.\par\smallskip
\begin{tabular}{cc|cccccc}
\toprule
\(A\)&\(B\)&AND&OR&XOR&NAND&NOR&XNOR\\
\midrule
\texttt{00}&\texttt{00}&\texttt{00}&\texttt{00}&\texttt{00}&\texttt{11}&\texttt{11}&\texttt{11}\\
\texttt{00}&\texttt{01}&\texttt{00}&\texttt{01}&\texttt{01}&\texttt{11}&\texttt{10}&\texttt{10}\\
\texttt{00}&\texttt{10}&\texttt{00}&\texttt{10}&\texttt{10}&\texttt{11}&\texttt{01}&\texttt{01}\\
\texttt{00}&\texttt{11}&\texttt{00}&\texttt{11}&\texttt{11}&\texttt{11}&\texttt{00}&\texttt{00}\\
\texttt{01}&\texttt{00}&\texttt{00}&\texttt{01}&\texttt{01}&\texttt{11}&\texttt{10}&\texttt{10}\\
\texttt{01}&\texttt{01}&\texttt{01}&\texttt{01}&\texttt{00}&\texttt{10}&\texttt{10}&\texttt{11}\\
\texttt{01}&\texttt{10}&\texttt{00}&\texttt{11}&\texttt{11}&\texttt{11}&\texttt{00}&\texttt{00}\\
\texttt{01}&\texttt{11}&\texttt{01}&\texttt{11}&\texttt{10}&\texttt{10}&\texttt{00}&\texttt{01}\\
\texttt{10}&\texttt{00}&\texttt{00}&\texttt{10}&\texttt{10}&\texttt{11}&\texttt{01}&\texttt{01}\\
\texttt{10}&\texttt{01}&\texttt{00}&\texttt{11}&\texttt{11}&\texttt{11}&\texttt{00}&\texttt{00}\\
\texttt{10}&\texttt{10}&\texttt{10}&\texttt{10}&\texttt{00}&\texttt{01}&\texttt{01}&\texttt{11}\\
\texttt{10}&\texttt{11}&\texttt{10}&\texttt{11}&\texttt{01}&\texttt{01}&\texttt{00}&\texttt{10}\\
\texttt{11}&\texttt{00}&\texttt{00}&\texttt{11}&\texttt{11}&\texttt{11}&\texttt{00}&\texttt{00}\\
\texttt{11}&\texttt{01}&\texttt{01}&\texttt{11}&\texttt{10}&\texttt{10}&\texttt{00}&\texttt{01}\\
\texttt{11}&\texttt{10}&\texttt{10}&\texttt{11}&\texttt{01}&\texttt{01}&\texttt{00}&\texttt{10}\\
\texttt{11}&\texttt{11}&\texttt{11}&\texttt{11}&\texttt{00}&\texttt{00}&\texttt{00}&\texttt{11}\\
\bottomrule
\end{tabular}
\caption{All ordered binary inputs of the two-coordinate
carrier. The string \texttt{uv} represents
\(up_++vp_-\), so \texttt{00}, \texttt{01},
\texttt{10}, \texttt{11} denote \(0_V,p_-,p_+,e_0\).
The six binary operations give 96 entries; unary complement is listed below.}
\label{FR02_NEW_S015_T003}
\end{table}
For NOT on this carrier the complete list is
\(\texttt{00}\leftrightarrow\texttt{11}\) and
\(\texttt{01}\leftrightarrow\texttt{10}\).
Complemented gates are Boolean complements
relative to the local unit \(e_0\).
The displayed polynomials are not globally
Boolean operations on arbitrary raw vectors.

\subsubsection{De Morgan laws, distributivity and functional completeness}
\label{FR02_NEW_S015_C0003}
Write \(A^\complement=e_0-A\) on this
Boolean carrier. Direct expansion in the
associative anchor plane gives
\begin{align}
 (AB)^\complement
 &=A^\complement+B^\complement
                         -A^\complement B^\complement,\\
 (A+B-AB)^\complement
 &=A^\complement B^\complement .
 \label{FR02_NEW_S015_C0003_E01}
\end{align}
These are precisely De Morgan's two laws.
For example
\(A^\complement B^\complement=e_0-A-B+AB\);
inserting this expression proves the first
formula as well. Idempotence and the
absorption and distributive identities
follow either by the same expansions or
by applying the scalar truth identities
to both coordinates. The bottom and top
are \(0_V,e_0\) and the two atoms are
\(p_+,p_-\). This proves the exact Boolean
algebra isomorphism
\[
 \mathscr I_{\rm anc}\simeq
 \mathcal P(\{+,-\})
 \simeq\{0,1\}\times\{0,1\},
\]
where \(\mathcal P\) denotes the power
set with intersection, union and complement.

The scalar functional completeness of
AND and NOT follows constructively.
For every accepting row of any Boolean
truth table take the conjunction of the
input variables or their complements
specified by that row. It is one exactly
on that row. Disjoin all such terms. With at least
one input \(x\), the empty disjunction is realized
by \(x\wedge\neg x\), and its negation gives one.
If zero-input truth functions are included, zero
and one are supplied as constants; a circuit
built only from positive-arity gates and no inputs
has no source wire. OR itself is expressible by De Morgan
using AND and NOT. The result is every
Boolean truth function of the specified
input bits. NAND alone also suffices,
since \(\operatorname{NAND}(A,A)=A^\complement\)
and complementing NAND gives AND.
The corresponding statement holds for
NOR alone.

These constructions apply componentwise
to the two anchor activation coordinates.
They do not show that componentwise
gates alone can read the other coordinate:
a composition of componentwise maps
continues to act componentwise, by
induction on its expression tree.
A cross-coordinate operation must be
specified separately. For example the
already defined local split-complex
conjugation
\[
 C_{\rm swap}(\alpha e_0+\beta e_{16})
           =\alpha e_0-\beta e_{16}
\]
exchanges \(p_+,p_-\) and thereby exchanges
the two activation coordinates.
This is a declared local reader,
not a new raw product and not the
non-boundary sign involution \(\Gamma\).

\subsubsection{Reversible extensions of the Boolean gates}
\label{FR02_NEW_S015_C0004}
The ordinary two-input AND gate
cannot determine both its inputs
from its single output. To preserve
the input data, a reversible
extension of a scalar Boolean
function \(f\) of a bit tuple \(z\)
is the declared map
\begin{equation}
 (z,s)\longmapsto(z,s\oplus f(z)).
 \label{FR02_NEW_S015_C0004_E01}
\end{equation}
Here \(\oplus\) means exclusive
disjunction of scalar bits,
not a direct-sum symbol.
The second application restores
\(s\), since \(s\oplus f(z)\oplus
f(z)=s\). Thus the map is a
bijection and an involution.
For \(f(z)=z_1\) this is the
controlled NOT gate. For
\(f(z)=z_1z_2\) it is the
three-bit Toffoli gate:
\[
 (x_1,x_2,t)\longmapsto(x_1,x_2,t\oplus x_1x_2).
\]
The two controls are retained
and the third bit is toggled
exactly when both controls are
one. AND and XOR in these
formulas have the truth
polynomials already derived
on the idempotent carrier.
The additional independent
target coordinate and its
control rule are explicit
extensions of that carrier.
They are not derived as a
unique physical update from
the anchor square.

The independent target bit of the reversible extension is shown in Figure~\ref{FR02_NEW_S015_F001}.

\begin{figure}[H]
\centering
\[
 \begin{array}{ccl}
 x_1&\longrightarrow& x_1\\
 x_2&\longrightarrow& x_2\\
 t&\longrightarrow& t\oplus(x_1x_2)
 \end{array}
 \qquad
 \begin{array}{l}
 x_1,x_2\text{ retained}\\
 x_1x_2\text{ computed by AND}\\
 \text{XOR on target }t
 \end{array}
\]
\caption{A reversible three-bit extension of the
derived scalar Boolean gates. The independent target
bit makes input recovery possible. This is a
mathematical circuit, not a physical device.}
\label{FR02_NEW_S015_F001}
\end{figure}

\subsubsection{A raw Boolean reader of the four unit residues}
\begin{theorem}[Two signed coefficient predicates]
\label{FR02_NEW_S015_C0005}
Use the fixed numerical chart
\(n\mapsto e_{n+3}\) for \(1\le n\le12\);
in particular the numerical label one
is \(e_4\), not the unit \(e_0\).
For \(n\in\{1,5,7,11\}\) define
\[
 K_{\rm num}(n)=e_4e_{n+3},\qquad
 k_\pm(n)=\chi_\pm(K_{\rm num}(n)).
\]
The two declared scalar predicates
\begin{equation}
 u_{\rm num}(n)=1-\tfrac12(k_+^2+k_+),
 \qquad
 v_{\rm num}(n)=\tfrac12(k_-^2-k_-)
 \label{FR02_NEW_S015_C0005_E01}
\end{equation}
are bits, and the four resulting
anchor idempotents
\[
 I_{\rm num}(n)=u_{\rm num}(n)p_+
                       +v_{\rm num}(n)p_-
\]
are distinct.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s15:c0005:p02:proof]{proof}.

\begin{table}[H]
\centering
\begin{tabular}{c|c|rr|cc|c}
\toprule
\(n\)&\(K_{\rm num}(n)\)&\(k_+\)&\(k_-\)
     &\(u_{\rm num}\)&\(v_{\rm num}\)&\(I_{\rm num}(n)\)\\
\midrule
1&\(-e_0\)&-1&-1&1&1&\(e_0\)\\
5&\(e_0\)&1&1&0&0&\(0_V\)\\
7&\(0_V\)&0&0&1&0&\(p_+\)\\
11&\(e_{16}\)&1&-1&0&1&\(p_-\)\\
\bottomrule
\end{tabular}
\caption{The two Boolean predicates evaluated on
the actual raw signed returns of the four
unit residues modulo twelve.}
\label{FR02_NEW_S015_T004}
\end{table}
The zero raw return at numerical label seven
does not force both Boolean readouts to be
false. The specified polynomials return
\((1,0)\) there. The zero vector and Boolean
false are different types before a reader
has been specified.

For an odd prime \(\ell>3\), the classical
quadratic reciprocity identities
\[
 \left(\frac{-3}{\ell}\right)=
     \left(\frac{\ell}{3}\right),\qquad
 \left(\frac{3}{\ell}\right)=
     \left(\frac{-1}{\ell}\right)
     \left(\frac{\ell}{3}\right)
\]
imply the following arithmetic identification.
The first predicate is one precisely when
\(X^2+12\) has a root modulo \(\ell\);
the second is one precisely when \(X^2-12\)
has a root modulo \(\ell\).
Indeed \(4\) is a nonzero square modulo
\(\ell\), so the two root conditions are
equivalent to the two displayed Legendre
symbols being \(+1\). The residues modulo
three and modulo four give exactly the
four rows above. The arithmetic theorem
is used here to identify the meaning
of the finite raw predicates; it is
not proved by those four products alone.
The assumption that \(\ell\) is prime
is essential to that formulation.
This is not a test of primality of an
arbitrary integer.

\subsubsection{Residue multiplication and the exact XNOR law}
\label{FR02_NEW_S015_C0006}
Let the two rejection bits be
\[
 b_{\rm num}^{(1)}=1-u_{\rm num},\qquad
 b_{\rm num}^{(2)}=1-v_{\rm num}.
\]
Their table identifies the group of
units modulo twelve with the product
of two two-element groups. Explicitly
the two acceptance signs
\(2u_{\rm num}-1\) and \(2v_{\rm num}-1\)
are the characters
\((n/3)\) and \((-1)^{(n-1)/2}(n/3)\)
on the four unit residues, respectively.
Their multiplication follows either
from the elementary characters modulo
three and four or by multiplying the
four residues and consulting the table.
Thus for unit residues \(m,n\),
\begin{align}
 b_{\rm num}^{(i)}(mn)&=
 b_{\rm num}^{(i)}(m)\oplus b_{\rm num}^{(i)}(n)
 \quad(i=1,2),\\
 u_{\rm num}(mn)&=1-(u_{\rm num}(m)\oplus u_{\rm num}(n)),\\
 v_{\rm num}(mn)&=1-(v_{\rm num}(m)\oplus v_{\rm num}(n)).
 \label{FR02_NEW_S015_C0006_E01}
\end{align}
The arguments \(mn\) in these equations
are reduced modulo twelve. In particular
\[
 I_{\rm num}(mn)
     =\operatorname{XNOR}(I_{\rm num}(m),I_{\rm num}(n)).
\]
All sixteen ordered residue pairs
satisfy this identity.
It is an isomorphism of the residue
group with the four-element group
under componentwise XNOR, not an
equality between the multiplication
of residues and the raw multiplication
of the corresponding rim elements.

\subsubsection{The binary sign involution supplied directly by the anchor}
\label{FR02_NEW_S015_C0007}
The raw anchor action on its own
plane is
\[
 \tau_{\rm anc}=L_{e_{16}}|_{C_{\rm anc}},
 \qquad \tau_{\rm anc}p_\pm=\pm p_\pm,\qquad
 \tau_{\rm anc}^2=I.
\]
This is the previously established
anchor involution, not the coordinate
swap \(C_{\rm swap}\). Define the
two signed states
\begin{equation}
 \sigma(s)=(-1)^s p_-,\qquad s\in\{0,1\}.
 \label{FR02_NEW_S015_C0007_E01}
\end{equation}
They obey
\begin{equation}
 \boxed{\tau_{\rm anc}\sigma(s)=\sigma(1-s).}
 \label{FR02_NEW_S015_C0007_E02}
\end{equation}
This is an exact NOT action on a
sign-coded two-state carrier.
It differs from the Boolean complement
\(e_0-A\) on the four activation states.
For example \(-p_-\) is not an
idempotent in the Boolean carrier:
\((-p_-)^2=p_-\).
Both sign-coded states have the same
square, so that square alone loses
the sign bit. The signed coefficient
reader distinguishes them.
There is no physical time variable
in the definition.

\subsubsection{A dependent Gray readout of the four-state comparison orbit}
\label{FR02_NEW_S015_C0008}
To distinguish this binary sign carrier
from another finite coding, consider
only the declared static comparison
orbit of Section~\ref{FR02_NEW_S014}.
The four distinct vectors can be coded as
follows:
\begin{table}[H]
\centering
\begin{tabular}{c|ccc|rr}
\toprule
Vector&\(a_{\rm G}\)&\(b_{\rm G}\)&\(c_{\rm G}\)
 &\(\chi_+(v^2)\)&\(\chi_-(v^2)\)\\
\midrule
\(x_{\rm osc}\)&0&0&0&-6&18\\
\(y_{\rm osc}\)&0&1&1&-6&-30\\
\(-x_{\rm osc}\)&1&1&0&-6&18\\
\(-y_{\rm osc}\)&1&0&1&-6&-30\\
\bottomrule
\end{tabular}
\caption{One declared Gray encoding of the four
comparison vectors. The third coordinate is a
dependent readout, not an independent bit.}
\label{FR02_NEW_S015_T005}
\end{table}
Every legal code satisfies
\(c_{\rm G}=a_{\rm G}\oplus b_{\rm G}\).
For the active fixed-label comparison
\(K_1x_{\rm osc}=-y_{\rm osc}\),
\(K_1y_{\rm osc}=x_{\rm osc}\),
the induced permutation is
\begin{equation}
 (a_{\rm G},b_{\rm G},c_{\rm G})
 \longmapsto
 (1-b_{\rm G},a_{\rm G},1-c_{\rm G}).
 \label{FR02_NEW_S015_C0008_E01}
\end{equation}
This is the inverse of the
permutation
\((a_{\rm G},b_{\rm G},c_{\rm G})
\mapsto(b_{\rm G},1-a_{\rm G},1-c_{\rm G})\)
obtained with the reverse orientation.
Both are bijections and have order
four; on the four legal codes they
preserve the relation defining
\(c_{\rm G}\). The negative square
coefficient is \(18-48c_{\rm G}\).
It distinguishes the two indicated
pairs of vectors, but not a vector
from its negative. Hence this
three-position code has only two
independent bits. It is a declared
static coding of a comparison,
not an application of the actual
clock and not an independent
third anchor character.

\subsubsection{A separate finite carrier with three independent bits}
\begin{definition}[Primitive residue state carrier]
\label{FR02_NEW_S015_C0009}
Define
\[
 \mathscr P_m=
 \{(u,v)\in(\mathbb Z/m\mathbb Z)^2:
                         \gcd(u,v,m)=1\}.
\]
For \(m=12\) use the Chinese remainder
isomorphism
\begin{equation}
 \mathscr P_{12}\simeq
 \mathscr P_4\times(\mathbb F_3^2\setminus\{0\}).
 \label{FR02_NEW_S015_C0009_E01}
\end{equation}
The two record coordinates and their
coprimality restriction are part of
this declared finite arithmetic model.
They are not new raw basis vectors.
\end{definition}
The Chinese remainder theorem applies
coordinate by coordinate, since \(3,4\)
are coprime. Primitivity modulo twelve
means that both coordinates cannot
be even and cannot both vanish modulo
three. In \(\mathscr P_4\) there
are \(16-4=12\) pairs, excluding
the four pairs with both coordinates
even. The second factor has \(9-1=8\)
pairs. Hence the total cardinality
is exactly
\[
 |\mathscr P_{12}|=12\cdot8=96.
\]
Choose the four ordered line representatives
\[
 v_0=(1,0),\quad v_1=(0,1),\quad
 v_2=(1,1),\quad v_3=(1,2)
 \quad\text{in }\mathbb F_3^2.
\]
Every nonzero vector of \(\mathbb F_3^2\)
belongs to exactly one of their four
one-dimensional subspaces; its only
nonzero scalar multiples are itself
and its negative. Therefore the
representation
\begin{equation}
 (u,v)\bmod3=(-1)^s v_{2a+d},\qquad
             a,d,s\in\{0,1\},
 \label{FR02_NEW_S015_C0009_E02}
\end{equation}
is unique and all eight bit
triples occur. Unlike the Gray
readout, the sign bit \(s\)
is independent of the two
direction bits \(a,d\).

The choice of representatives
is a declared coordinate choice.
There is no claim that it is
the unique such chart.
Neither direction bit here
is identified with the
activation bits of
\(\mathscr I_{\rm anc}\).
Likewise \(s\) is not
identified with a return,
side or covering bit from
another record carrier.

\subsubsection{The two declared residue writers and their reversible transitions}
\label{FR02_NEW_S015_C0010}
Use the two integral record matrices
\begin{equation}
 M_{\rm rec}=\begin{pmatrix}1&1\\0&1\end{pmatrix},
 \qquad
 B_{\rm rec}=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
 \label{FR02_NEW_S015_C0010_E01}
\end{equation}
They act on a column \((u,v)^{\mathsf T}\)
by \(M_{\rm rec}(u,v)=(u+v,v)\)
and \(B_{\rm rec}(u,v)=(u,u+v)\),
respectively. Both have determinant
one. Their inverse integer matrices
are obtained by changing the
off-diagonal one to minus one.
Thus they preserve primitive
residue states and act as
permutations on \(\mathscr P_{12}\).
Their action respects the two CRT
factors because matrix multiplication
commutes with reduction modulo four
and modulo three.

The complete eight-state transition
table in the chosen chart
\eqref{FR02_NEW_S015_C0009_E02}
is:
\begin{table}[H]
\centering
\begin{tabular}{c|c|cc}
\toprule
Code \(ads\)&Vector modulo three&\(M_{\rm rec}\)&\(B_{\rm rec}\)\\
\midrule
\texttt{000}&\((1,0)\)&\texttt{000}&\texttt{100}\\
\texttt{001}&\((2,0)\)&\texttt{001}&\texttt{101}\\
\texttt{010}&\((0,1)\)&\texttt{100}&\texttt{010}\\
\texttt{011}&\((0,2)\)&\texttt{101}&\texttt{011}\\
\texttt{100}&\((1,1)\)&\texttt{111}&\texttt{110}\\
\texttt{101}&\((2,2)\)&\texttt{110}&\texttt{111}\\
\texttt{110}&\((1,2)\)&\texttt{011}&\texttt{000}\\
\texttt{111}&\((2,1)\)&\texttt{010}&\texttt{001}\\
\bottomrule
\end{tabular}
\caption{All eight independent three-bit states and
both reversible transitions on the modulo-three
factor. Each row follows by a single multiplication
and the specified representative choice.}
\label{FR02_NEW_S015_T006}
\end{table}
The two matrices on that factor
have exact order three: each is
\(I+N\) with \(N^2=0\), \(N\ne0\)
and characteristic three, so
\((I+N)^3=I\) but neither
matrix is identity. This
is a property of these
declared residue writers.
It is not an order-three
property of \(\tau_{\rm anc}\)
or of a raw basis vector.

\subsubsection{The precise connection of the independent sign bit to the raw anchor}
\begin{theorem}[Conditional typed sign conjugacy]
\label{FR02_NEW_S015_C0011}
In the finite record model let
\[
 A_{\rm rec}=M_{\rm rec}^4B_{\rm rec}^8M_{\rm rec}^4.
\]
Then
\begin{equation}
 A_{\rm rec}=
 \begin{pmatrix}33&136\\8&33\end{pmatrix}
 \equiv
 \begin{pmatrix}9&4\\8&9\end{pmatrix}\pmod{12},
 \qquad A_{\rm rec}^2\equiv5I_2\pmod{12}.
 \label{FR02_NEW_S015_C0011_E01}
\end{equation}
Define the bijection on primitive states
\begin{equation}
 \mathscr F(u,v)=
 ((u,v)\bmod4,a,d,\sigma(s))
 \label{FR02_NEW_S015_C0011_E02}
\end{equation}
with codomain
\(\mathscr P_4\times\{0,1\}^2\times\{p_-,-p_-\}\).
Then
\begin{equation}
 \boxed{\begin{aligned}
 \mathscr F(A_{\rm rec}^2z)
 &=\bigl(\operatorname{id}_{\mathscr P_4}
 \times\operatorname{id}_{\{0,1\}}
 \times\operatorname{id}_{\{0,1\}}
 \times\tau_{\rm anc}\bigr)\mathscr F(z).
 \end{aligned}}
 \label{FR02_NEW_S015_C0011_E03}
\end{equation}
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s15:c0011:p03:proof]{proof}; \hyperref[der:algebra:s15:c0011:p03:step-01]{equation~\ref*{der:algebra:s15:c0011:p03:step-01}}.

This is an exact conjugacy for
the one specified writer-square
action on the stated finite
carrier. It links the independent
third bit to the raw anchor
without equating the record
matrix and the raw left
multiplication. It does not
derive the two writers from
the fixed multiplication table alone, does not state
that every individual writer
flips the sign bit, and does
not choose a physical
occurrence rule.

The fourth power of \(A_{\rm rec}\)
is identity modulo twelve because
\(25\equiv1\pmod{12}\).
No primitive state is fixed
by its square: the nonzero
modulo-three factor is
negated and is not equal to
its own negative in
characteristic three.
Consequently all 96
primitive states lie on
24 four-cycles of this
particular finite permutation.
Its modulo-three factor
has two four-cycles.
An invariant subset of that
factor must be a union of
whole four-cycles, so its
cardinality can only be
zero, four or eight.
In particular no six-element
subset is closed under this
particular action. This
scoped obstruction does
not rule out a distinct
six-element carrier of
another raw-derived operator.

The fixed coordinates and the exchanged anchor coordinate are shown in Figure~\ref{FR02_NEW_S015_F002}.

\begin{figure}[H]
\centering
\[
 \begin{array}{ccccc}
 \mathscr P_{12}&\xrightarrow{\ A_{\rm rec}^2\ }&
                   \mathscr P_{12}\\
 \downarrow\scriptstyle{\mathscr F}&&
                   \downarrow\scriptstyle{\mathscr F}\\
 ((u,v)_4,a,d,\sigma(s))
     &\xrightarrow{\ \operatorname{id}\times\tau_{\rm anc}\ }&
 ((u,v)_4,a,d,\sigma(1-s))
 \end{array}
\]
\caption{The commuting diagram for the declared
finite writer-square action. The two direction
bits and the modulo-four factor remain intact;
only the independent signed anchor coordinate
is exchanged.}
\label{FR02_NEW_S015_F002}
\end{figure}

\subsubsection{Finite residue equality is not equality of writing histories}
\label{FR02_NEW_S015_C0012}
For a finite word in the two
writer names, we explicitly use
application order from left to
right. Its matrix is the
corresponding reversed product
of matrices in conventional
composition notation.
The word consisting of four
\(M_{\rm rec}\) letters, eight
\(B_{\rm rec}\) letters and
four \(M_{\rm rec}\) letters
has length sixteen and
integral matrix \(A_{\rm rec}\).
The positive words
\[
 \texttt{BBMMMMBB},\qquad
 \texttt{MMBBMMBB}
\]
have length eight and matrices
equal modulo twelve to
\(A_{\rm rec}\) and \(5I_2\),
respectively. Their first
matrix as an integer matrix
is
\(\begin{pmatrix}9&4\\20&9\end{pmatrix}\),
not \(A_{\rm rec}\) itself.
Thus the reduced matrix of
the first short word is
equal to that of the longer
word, but the integer matrices
and word histories differ.

Exact breadth-first enumeration
on the four matrix residues,
starting from \(I_2\) and
appending each of the two
letters, reaches 1152
distinct residue matrices.
The first occurrence of the
two target residues has
length eight in both cases,
proving minimality within
positive words in these
two generators. This is
a finite enumeration of
the declared model, not
a lower bound on a
general algebraic
computation problem.

The square of the original
length-sixteen word
contains 32 written letters;
the square of the equivalent
length-eight representative
contains 16. The direct
length-eight word for
\(5I_2\) is yet another
history. All three
implement the same reduced
square action where stated.
Counting these written letters separately distinguishes the three implementations. Returning a
residue matrix or flipping
one signed bit does not
erase the history of its
implementation.

\subsubsection{The raw window reader and necessity of the independent sign}
\label{FR02_NEW_S015_C0013}
For a primitive pair \((u,v)\)
define its two rim address
indices by \(r=u-1,\ t=v-1
\bmod12\). These are index
assignments, not raw elements
equal to the integers.
Use the GC1 reader
\(\mathcal B_{\rm GC1}\)
of Section~\ref{FR02_NEW_S013}.
For directed difference
\(\delta=t-r\bmod12\)
equal to \(5,6,7\),
its exact values are
\[
 2(-1)^r p_-,\qquad2p_+,\qquad0_V
\]
respectively. The underlying
binary product is zero in
all three cases.
Other directed differences
are designated admitted
in this finite output
model, without claiming
that the GC1 sum itself
vanishes there.

The two states \((0,1)\) and
\((0,5)\) modulo twelve
have the same modulo-four
factor and the same
representative line modulo
three. Their signs in
\eqref{FR02_NEW_S015_C0009_E02}
are respectively zero
and one. Their differences
are one and five, giving
different raw admission
outputs. Consequently
the third independent
sign cannot be deleted
from this state record
without losing an output
distinction.

A stronger witness has equal
positive word length
and equal count of the
second writer. Starting
with the integer seed
\((1,1)\), the two words
\[
 \texttt{BMMBMMB},\qquad
 \texttt{MMBBBMM}
\]
produce the integer
pairs \((19,26)\) and
\((23,10)\), respectively.
Both have seven letters
and three \(B_{\rm rec}\)
letters. Their modulo-four
pairs agree, and their
modulo-three vectors are
opposites on the same
line. But their directed
differences modulo twelve
are seven and eleven:
the former is forbidden
and the latter admitted.
Thus retaining these
two counts and the
representative line is
not sufficient for the
declared raw output.
No assertion is made
about a different
unread return or side
bit, or about equality
of physical histories.

\subsubsection{How the isolated sign flip changes the finite window output}
\label{FR02_NEW_S015_C0014}
Because \(A_{\rm rec}^2=5I\)
in the finite model,
it sends \(\delta\) to
\(5\delta\bmod12\).
In particular it exchanges
\(5\) with \(1\), \(7\)
with \(11\), and fixes
\(6\). The remaining
admitted differences
other than these two
remain admitted.
Direct enumeration on
all 96 primitive pairs
gives:
\begin{table}[H]
\centering
\begin{tabular}{lr}
\toprule
Window-output transition&States\\
\midrule
Admitted \(\to5\)&12\\
\(5\to\) admitted&12\\
Admitted \(\to7\)&12\\
\(7\to\) admitted&12\\
Admitted \(\to\) admitted&44\\
\(6\to6\)&4\\
\bottomrule
\end{tabular}
\caption{The sign-flip action on the directed
window classification of the declared finite
state model. The index seven denotes
directed difference minus five modulo twelve.}
\label{FR02_NEW_S015_T007}
\end{table}
This census can also be obtained
directly from primitivity:
for a fixed \(\delta\), the
pairs are \((u,u+\delta)\).
When \(\delta\) is odd and
not divisible by three,
all twelve \(u\) are
allowed. For \(\delta=6\),
\(u\) must be odd and
not divisible by three,
giving four.
Exactly 48 states cross
between admitted and
the two directed fifth
windows. The opposite
window remains classified
as six and its GC1 output
stays \(2p_+\).
This is a change in the
readout of the two
new address labels,
not a change in the
raw table or an opening
of forbidden cells.

\subsubsection{Exact finite-state memory lower bounds}
\begin{theorem}[Minimal deterministic state counts for the declared readers]
\label{FR02_NEW_S015_C0015}
Consider the deterministic output
machine with initial state
\((1,1)\in\mathscr P_{12}\)
and two transitions defined
by \(M_{\rm rec},B_{\rm rec}\).
If its output distinguishes
the admitted class, the
two signs of the directed
fifth-window GC1 readout,
the opposite window and
the directed seventh
window, then its minimum
number of states is 96.
Even without distinguishing
the two signs in the fifth
window the minimum remains 96.
If only admitted versus
forbidden is observed,
the minimum is 48.
\end{theorem}
\noindent\emph{Detailed derivation:} \hyperref[der:algebra:s15:state-refinement]{equation~\ref*{der:algebra:s15:state-refinement}}.

\begin{table}[H]
\centering\small
\begin{tabularx}{\textwidth}{@{}X rrrrrrrr@{}}
\toprule
Output definition&0&1&2&3&4&5&6&7\\
\midrule
Admitted, \(5+\), \(5-\), \(6\), \(7\)
 &5&34&46&76&91&95&96&96\\
Admitted, \(5\), \(6\), \(7\)
 &4&31&41&67&91&95&96&96\\
Admitted or forbidden
 &2&7&12&28&45&48&48&48\\
GC1 restricted to excluded windows
 &4&19&30&59&91&95&96&96\\
\bottomrule
\end{tabularx}
\caption{Exact partition-refinement counts. The last
row declares the output zero outside the excluded
windows and at directed window seven; it too
requires 96 states. A stable partition remains
unchanged at all greater depths.}
\label{FR02_NEW_S015_T008}
\end{table}
A fixed-width binary encoding
of 96 distinguishable states
requires at least seven bits,
because \(2^6=64<96\le128=2^7\).
For 48 states the corresponding
minimum is six bits.
These are precise finite
memory bounds for the
stated deterministic
input alphabet and
output functions. They
do not bound the memory
required to recover the
unbounded original word
history. The three
independent bits for the
modulo-three factor
encode eight states, not
all 96 states.
This standard finite-state
distinguishability and
minimization argument
does not decide the
general complexity-class
question \(P\) versus
\(NP\).

\subsubsection{The three different types of bits and the scope of the connection}
\label{FR02_NEW_S015_C0016}
The preceding results must
retain their distinct carriers:
\begin{table}[H]
\centering\small
\begin{tabularx}{\textwidth}{@{}X c X@{}}
\toprule
Named carrier&Independent bits&Third coordinate\\
\midrule
Anchor Boolean idempotents&2&
 \(uv\) is a dependent simultaneous-activation indicator.\\
Static Gray encoding of the four comparison vectors&2&
 \(c_{\rm G}=a_{\rm G}\oplus b_{\rm G}\) is a dependent reading.\\
Nonzero modulo-three vector factor&3&
 \(s\) is independent of the two direction bits.\\
Entire primitive residue model&At least 7 for full readout&
 The modulo-four factor must also be retained.\\
\bottomrule
\end{tabularx}
\caption{The word bit does not imply equality of
the carriers. Only the explicitly proved typed
conjugacy identifies the independent sign action
with the anchor involution.}
\label{FR02_NEW_S015_T009}
\end{table}
No independent third idempotent
is inferred in the two-dimensional
anchor plane. No quantum bit,
superposition, physical signal,
clock law or probability law
is inferred from the Boolean
operations.
The finite writer-square
conjugacy is an exact
bridge on a declared
carrier, not an assertion
that all future writer
actions are already
determined by the raw
anchor. The missing
election rule and the
connection to the
unbounded ordered record
remain separate obligations.

\subsubsection{Finite Boolean and writer domains}
\label{FR02_NEW_S015_C0017}
The four anchor idempotents give sixteen ordered inputs for
each of the six binary gates and four inputs for the unary gate.
These are \(6\cdot16+4=100\) evaluations on the declared
Boolean carrier. The residue writer acts on 96 primitive
states with two transitions from each state. The finite-state
conclusions do not identify distinct unbounded histories.

\subsection{Classical mathematical correspondences and conclusions}
\label{FR02_NEW_S016}

\subsubsection{The origin and the type of each correspondence}
\label{FR02_NEW_S016_C0001}
The governing first dependency remains
\begin{equation}
 \boxed{e_{16}^2=e_0.}
 \label{FR02_NEW_S016_C0001_E01}
\end{equation}
The constitutional clauses in Section~\ref{FR02_NEW_S004}
and the unique fixed-basis realization proved in
Section~\ref{FR02_NEW_S005} define the real bilinear
product \(\mu\) on \(V_{17}\). A mathematical structure
may then occur in several logically different ways.
It may be an actual subalgebra of this product, a
derived operation on the original space, an operator
algebra, a quotient with a new specified operation,
an arithmetic construction on a restricted coefficient
carrier, or a comparison under additional hypotheses.
The following survey retains the defining map and
carrier for each identification. In particular no
external equation is installed as a new raw
multiplication merely because it has a familiar name.

For the reader of this section the proofs are located
in the preceding numbered claims. Selected short
derivations are restated here to make the connecting
mechanism explicit. This does not count a repeated
result as an independent discovery. All standard
mathematical names refer to the corresponding
mathematical object, not to a claim of historical
priority by OHSS--17.

\subsubsection{Three kinds of real associative quadratic planes}
\label{FR02_NEW_S016_C0002}
On the anchor plane, the map
\begin{equation}
 ae_0+be_{16}\longmapsto (a+b,a-b)
 \label{FR02_NEW_S016_C0002_E01}
\end{equation}
is a real-algebra isomorphism onto the componentwise
product \(\mathbb R\times\mathbb R\). Its inverse is
\((u,v)\mapsto up_++vp_-\).
Indeed bilinearity and the anchor square give
\[
 (ae_0+be_{16})(ce_0+de_{16})
 =(ac+bd)e_0+(ad+bc)e_{16},
\]
and adding or subtracting the two coefficients
factors them as \((a\pm b)(c\pm d)\).
In the group algebra of the two-element cyclic
group \(C_2\), the nonidentity group element
has square equal to the unit. Sending it to
\(e_{16}\) gives another bijective multiplicative map.
Consequently the exact local identifications are
\begin{equation}
 C_{\rm anc}\cong \mathbb R[C_2]
 \cong\mathbb R[X]/(X^2-1)
 \cong\mathbb R\times\mathbb R .
 \label{FR02_NEW_S016_C0002_E02}
\end{equation}
This is the split-complex algebra. It is not a
field, since the two nonzero elements \(p_+,p_-\)
annihilate one another.

For every nonunit basis vector with negative
square, the corresponding two-dimensional plane
is instead a real-algebra copy of the complex
numbers:
\[
 ae_0+be_j\longleftrightarrow a+ib,\qquad
 j=1,\ldots,15.
\]
The product has coefficients
\(ac-bd,ad+bc\), which proves multiplicativity.
The ordinary \(i\) on the right is the standard
complex-number coordinate in the comparison
algebra. It is not a new element of the raw
basis. The ambient scalar field remains real.

Finally, for every even diagonal index \(t\),
the nonzero vector \(n_{\rm arm}+d_t\) has square
zero. This follows from the two separate
squares \(-3e_0,3e_0\) and the mixed zero wall.
The map sending the formal class of \(X\) to
that vector gives an isomorphism from the
dual-number algebra \(\mathbb R[X]/(X^2)\)
to its unit-containing local plane.

All three identifications are instances of
the same proved quadratic-plane construction:
if \(v\notin\mathbb Re_0\) and
\(v^2=\kappa e_0\), then
\[
 A_v\cong\mathbb R[X]/(X^2-\kappa).
\]
The three cases are distinguished by the sign
of the real scalar \(\kappa\), not by assigning
a complex scalar field to all seventeen
coordinates. They are exact subalgebra
identifications. Their local associativity
cannot be transferred to arbitrary products
of the full algebra.

\subsubsection{Euler's formula, the hyperbolic identity, and rational quadratic fields}
\label{FR02_NEW_S016_C0003}
In each associative local plane, use the
ordinary real convergent exponential series.
Grouping its even and odd terms, as proved
in Section~\ref{FR02_NEW_S009_C0008}, yields
\begin{align}
 \exp(te_j)&=e_0\cos t+e_j\sin t
            &&(1\le j\le15),\\
 \exp(te_{16})&=e_0\cosh t+e_{16}\sinh t,\\
 \exp(tv)&=e_0+tv &&(v^2=0_V).
 \label{FR02_NEW_S016_C0003_E01}
\end{align}
The first is Euler's identity on a real
algebraic copy of the complex plane.
The second is the corresponding identity
on the split-complex plane. The last is
the exact nilpotent exponential on a
dual-number plane. The scalar \(t\) in
these formulas is a real analytic
parameter, not a clock or a physical
time variable.

Since the negative-square planes and
the anchor plane are associative, the
usual exponential addition property
holds on each of them. Comparing the
two coefficients of the product of
two exponentials recovers the ordinary
trigonometric and hyperbolic addition
formulas. Multiplying the hyperbolic
expression by its local conjugate gives
\[
 \cosh^2 t-\sinh^2 t=1.
\]
The analogous negative-square calculation
gives \(\cos^2 t+\sin^2 t=1\).
The usual real exponential and its
trigonometric series are standard
analytical constructions on the proved
local algebra. Neither the number
\(\pi\) nor an angle is needed as an
axiom of the multiplication table.
The occurrence of circle groups does
not require that an angular speed or
a physical clock be assigned.

The aggregate-square witnesses
\[
 n_{\rm arm}^2=-3e_0,\qquad d_0^2=3e_0
\]
also supply two exact rational
subalgebras:
\[
 \mathbb Qe_0+\mathbb Qn_{\rm arm}
       \cong\mathbb Q(\sqrt{-3}),\qquad
 \mathbb Qe_0+\mathbb Qd_0
       \cong\mathbb Q(\sqrt3).
\]
These maps use the rational coefficient
subspaces of the real algebra and the
irreducible polynomials \(X^2+3,X^2-3\).
They are not real field extensions of
\(\mathbb R\). They are separate from
the numerical residue predicates of
Section~\ref{FR02_NEW_S015}.

\subsubsection{Arm coefficient identities and the continuous arm automorphisms}
\label{FR02_NEW_S016_C0004}
For arm vectors \(f,g\) with coefficient
columns \(\mathbf f,\mathbf g\), the complete
raw arm product is
\[
 fg=-(\mathbf f^{\mathsf T}\mathbf g)e_0+
       (\mathbf f^{\mathsf T}A_F\mathbf g)e_{16}.
\]
The first coefficient is the negative
Euclidean coefficient pairing.
The second is the sum of the three
oriented two-by-two minors. The three
marked readers from
Section~\ref{FR02_NEW_S007_C0005}
recover those minors individually.
Their ordered recovery gives the usual
coefficient cross product, not the
unmarked raw arm product itself.

In these named coordinates, expanding
the sum of squared minors gives
\begin{equation}
 \|\mathbf f\times\mathbf g\|^2
  +(\mathbf f^{\mathsf T}\mathbf g)^2
  =\|\mathbf f\|^2\|\mathbf g\|^2 .
 \label{FR02_NEW_S016_C0004_E01}
\end{equation}
This is Lagrange's identity and yields
the Cauchy--Schwarz inequality. The
equality condition is exactly linear
dependence of the two coefficient
columns. Both the symmetric and the
marked alternating coefficients are
read from the raw table.

The normalized alternating matrix
\(J_F=A_F/\sqrt3\) obeys
\[
 J_F^2=-P_{\perp,\rm arm},\qquad
 J_F\mathbf n=0.
\]
It is a complex structure on the
balanced arm plane, not on all of
\(F_{\rm arm}\).
Its exponential is
\[
 P_n+\cos\theta\,P_{\perp,\rm arm}
          +\sin\theta\,J_F.
\]
The proof that its extension is a
raw automorphism is the blockwise
Leibniz and form-preservation proof
in Section~\ref{FR02_NEW_S007_C0008}.
In particular this is a one-parameter
orthogonal family on a specified
coefficient plane, leaving the
collective arm fixed. It is not a
derivation of the physical clock.

The equal-factor and symmetric
distinct-factor arm relations give
\[
 e_i e_j+e_j e_i=-2\delta_{ij}e_0
 \qquad (i,j\in\{1,2,3\}).
\]
This is an exact Clifford-type
anticommutator relation on the arm
generators. However \(e_1e_2=e_{16}\)
and
\[
 (e_1e_2)e_3=e_3,\qquad
 e_1(e_2e_3)=e_1.
\]
The two unequal expressions exclude
a raw identification with Hamilton's
quaternions or with an associative
Clifford algebra. A relation on
generators is not an isomorphism
of the full product.

\subsubsection{The registered four-character subcarrier and Walsh--Hadamard structure}
\label{FR02_NEW_S016_C0005}
The earlier numerical-origin correction
must not erase a previously registered
static subalgebra. Retain the canonical
SYM-ALG-SUBALGEBRAS carrier
\begin{equation}
 V_{\rm unit}=\operatorname{span}_{\mathbb R}
      \{e_5,e_9,e_{11},e_{15}\},\qquad
 A_{\rm unit}=C_{\rm anc}\oplus V_{\rm unit}.
 \label{FR02_NEW_S016_C0005_E01}
\end{equation}
These are the original fixed address
residues \(1,5,7,11\) as distinguished
from the corrected numerical labels
\(1,5,7,11\) assigned to
\(e_4,e_8,e_{10},e_{14}\) in
Section~\ref{FR02_NEW_S008_C0009}.
The subscript \({\rm unit}\) is a
registered historical carrier name,
not permission to merge those two
different lists of basis elements.

All products of two vectors in
\(V_{\rm unit}\) return to the
anchor plane. Multiplication with
the anchor plane preserves the
four-dimensional rim carrier.
Consequently \(A_{\rm unit}\) is a
closed six-dimensional real
subalgebra. Its rim block in the
registered basis order is the
following complete table:
\[
 \begin{array}{c|rrrr}
 &e_5&e_9&e_{11}&e_{15}\\ \hline
 e_5&-e_0&e_{16}&0_V&e_0\\
 e_9&e_{16}&-e_0&e_0&0_V\\
 e_{11}&0_V&e_0&-e_0&e_{16}\\
 e_{15}&e_0&0_V&e_{16}&-e_0
 \end{array}
\]
Every off-diagonal admitted pair
has even distance; the two
opposite pairs are excluded.
The table is symmetric.

Let the four registered character
vectors be
\begin{align}
 ch_0&=(e_5+e_9+e_{11}+e_{15})/2,\\
 ch_3&=(e_5-e_9+e_{11}-e_{15})/2,\\
 ch_4&=(e_5+e_9-e_{11}-e_{15})/2,\\
 ch_{12}&=(e_5-e_9-e_{11}+e_{15})/2 .
 \label{FR02_NEW_S016_C0005_E02}
\end{align}
The subscripts are character names,
not numerical rim addresses or
powers. The order in the present
display is the row order of the
registered normalized
Walsh--Hadamard matrix
\begin{equation}
 Hd_4=\frac12
 \begin{pmatrix}
 1&1&1&1\\
 1&-1&1&-1\\
 1&1&-1&-1\\
 1&-1&-1&1
 \end{pmatrix}.
 \label{FR02_NEW_S016_C0005_E03}
\end{equation}
Its rows are mutually orthogonal
and have norm one, as is seen
by taking the sixteen pairings.
Hence it is a real orthogonal
change of coefficient basis,
with inverse \(Hd_4^{\mathsf T}\).

\begin{theorem}[Exact four-character product]
\label{FR02_NEW_S016_C0006}
In the ordered basis
\((ch_0,ch_3,ch_4,ch_{12})\) the
raw bilinear product on
\(V_{\rm unit}\) is diagonal:
\begin{equation}
 \begin{array}{c|rrrr}
 &ch_0&ch_3&ch_4&ch_{12}\\ \hline
 ch_0&e_{16}&0_V&0_V&0_V\\
 ch_3&0_V&-2e_0-e_{16}&0_V&0_V\\
 ch_4&0_V&0_V&-2e_0+e_{16}&0_V\\
 ch_{12}&0_V&0_V&0_V&-e_{16}
 \end{array}
 \label{FR02_NEW_S016_C0006_E01}
\end{equation}
The output still lies in \(C_{\rm anc}\);
the displayed diagonal entries are
raw squares, not four scalar
multiplication identities.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:algebra:walsh-quartet}
\noindent\textbf{Classical correspondence --- Walsh--Hadamard change of basis.}
The normalized matrix in \eqref{FR02_NEW_S016_C0005_E03}
acts on the specified four coefficients and satisfies \(Hd_4Hd_4^{\mathsf T}=I_4\). The \hyperref[der:algebra:s16:c0006:p01:step-01]{two raw coefficient matrices} are simultaneously diagonalized by the \hyperref[der:algebra:s16:c0006:p01:step-02]{displayed congruence transformations}. The resulting product still takes values in the anchor plane.
\end{equationcard}

For the restricted composition trace
define
\begin{equation}
 g_L(x,y)=\sum_{k\in\{5,9,11,15\}}
                      [e_k](L_xL_y(e_k)),
 \qquad x,y\in V_{\rm unit}.
 \label{FR02_NEW_S016_C0006_E02}
\end{equation}
For a basis input \(e_k\), the
inner multiplication \(ye_k\)
lies in the anchor plane, and
\(x(ye_k)=\chi_+(ye_k)x\).
Writing \(x=\sum_k x_ke_k\)
therefore gives
\[
 g_L(x,y)=\sum_k x_k\chi_+(ye_k)
         =\chi_+(yx)=\chi_+(xy)
\]
because the raw block is symmetric.
This equality is proved for the
declared carrier and the actual
composition \(L_xL_y\); it is not
obtained by replacing that composition
by \(L_{xy}\).
The normalized character coordinates
give the exact matrix
\begin{equation}
 [g_L]_{(ch_0,ch_3,ch_4,ch_{12})}
        =\operatorname{diag}(1,-3,-1,-1).
 \label{FR02_NEW_S016_C0006_E03}
\end{equation}
It has inertia \((1,3,0)\) and
determinant \(-3\). This is a
registered coefficient trace
form on a fixed subcarrier, not
a physical spacetime metric.
It is different from the arm
quadratic form even when their
inertias agree.

A simultaneous diagonalization
does not make the whole subalgebra
associative. For example,
\[
 (ch_0^2)ch_3=e_{16}ch_3=ch_3,\qquad
 ch_0(ch_0ch_3)=0_V.
\]
Thus the four characters are
not four independent multiplicative
units and are not a direct product
of four scalar fields. The proof
preserves the two anchor output
coordinates and their distinct
roles.

The character vectors and transform above use the displayed
carrier and row order. The identification is the standard
Walsh--Hadamard transform on these four coordinates.

\subsubsection{Jacobi, Malcev, and three different Lie constructions}
\label{FR02_NEW_S016_C0007}
The raw commutator on the
original carrier,
\[
 [x,y]_\mu=xy-yx,
\]
has image \(C_{\rm anc}\) and
commutes with every raw vector
at the bracket level. Hence
each nested commutator of
length three vanishes.
The Jacobi identity follows
for all real vectors from
the sum of three such terms;
the Malcev identity follows
as well from the same
two-step bracket structure.
The polarized Malcev test
in Section~\ref{FR02_NEW_S006}
is separate from the raw
product and covers the
repeated input correctly.

The associated Lie algebra
is two-step nilpotent of
dimension seventeen, with
derived ideal of dimension
two and center of dimension
seven. In particular the
three-element bracket
systems
\[
 (e_4,e_5,2e_0),\qquad
 (e_1,e_2,2e_{16})
\]
are copies of the
three-dimensional Heisenberg
Lie algebra: the first two
bracket to the third and
the third is bracket-central.
This is an exact Lie
correspondence, not an
associative raw product
identification.

By contrast the derivation
operators of the raw algebra
satisfy the Leibniz identity.
The six independent derivations,
their complete constraint rank,
and their commutators were
proved in Section~\ref{FR02_NEW_S012}.
The derived ideal has a
negative-definite Killing
form and dimension three;
the complementary central
directions have dimension
three. Thus
\begin{equation}
 \operatorname{Der}_\mu(V_{17})
      \cong\mathfrak{so}(3)\oplus\mathbb R^3 .
 \label{FR02_NEW_S016_C0007_E01}
\end{equation}
The three-dimensional compact
Lie algebra here consists
of rim derivation operators.
The arm derivation is in
the center of the six-dimensional
derivation algebra. Neither
the carrier nor the bracket
is the raw element Lie
algebra above.

A third Lie construction uses
the ordinary commutator of
composed left operators.
The full left Lie envelope
is the line stabilizer of
\(I_-=\mathbb Rp_-\) and
has dimension 273.
The restrictions of the
mixed arm--rim operator
commutators generate
\(\mathfrak{sl}(15,\mathbb R)\)
on \(W_{15}\), of dimension
224, although the direct
raw arm--rim product is
zero. This is the exact
link of Section~\ref{FR02_NEW_S012_C0006},
with the stated restrictions
and operator compositions.
These three Lie constructions
are not interchangeable.

The universal five-term
associator identity, also
called the Teichm\"uller
identity, has the general
bilinear-algebra form
\[
 \operatorname{As}_\mu(wx,y,z)
 -\operatorname{As}_\mu(w,xy,z)
 +\operatorname{As}_\mu(w,x,yz)
 =w\operatorname{As}_\mu(x,y,z)
   +\operatorname{As}_\mu(w,x,y)z .
\]
It follows by expanding each
parenthesized product and
cancelling equal terms
(Section~\ref{FR02_NEW_S010_C0009}).
It is an exact universal
identity, not a special
replacement of raw
nonassociativity by
associativity.

\subsubsection{Jordan's identity and the unavoidable quotient distinction}
\label{FR02_NEW_S016_C0008}
The raw ideal \(I_-\) gives
the canonical quotient
\(Q_{16}=V_{17}/I_-\).
For its explicitly symmetrized
product \(x\circ y\), the
closed formula is
\[
 (a1_Q+u)\circ(c1_Q+v)
 =(ac+\mathcal S_+(u,v))1_Q+av+cu.
\]
This is the real spin-factor
Jordan algebra of the specified
nondegenerate symmetric form.
Indeed, in its own left-operator
family,
\[
 T^{\rm J}_{x\circ x}
     =2aT^{\rm J}_x
         +(\mathcal S_+(u,u)-a^2)I
 \qquad(x=a1_Q+u).
\]
The two displayed operators
commute and give the Jordan
identity
\[
 ((x\circ x)\circ y)\circ x
       =(x\circ x)\circ(y\circ x).
\]
The map is not a multiplicative
section from the quotient to
the original raw algebra.
Section~\ref{FR02_NEW_S012_C0013}
proves that such a real-linear
section does not exist even
without requiring it to preserve
the original unit.
The Jordan structure is exact
on its constructed carrier;
the lost signed information
must remain in the full
raw algebra when it is
required.

\subsubsection{Lorentzian, Poincar\'e and symplectic form correspondences}
\label{FR02_NEW_S016_C0009}
The anchor plane carries
\(q_{\rm anc}(ae_0+be_{16})=a^2-b^2\).
Its hyperbolic-exponential
multiplication yields the
two-by-two matrix
\[
 \mathsf B(t)=
 \begin{pmatrix}\cosh t&\sinh t\\
                 \sinh t&\cosh t\end{pmatrix},
 \qquad
 \mathsf B(t)^{\mathsf T}
     \operatorname{diag}(1,-1)\mathsf B(t)
       =\operatorname{diag}(1,-1).
\]
These matrices form the identity component of the real group preserving \(\operatorname{diag}(1,-1)\), characterized by determinant \(+1\) and a positive upper-left entry. The positive entry alone does not distinguish the identity component of the full group. The converse follows from the
\hyperref[der:algebra:s09:boost-group]{anchor-plane classification}.
No external metric is postulated. The parameter is
unassigned and the map need
not fix the algebraic unit.

The raw arm square gives the
four-coordinate coefficient
form
\[
 q_{\rm arm,0}(ae_0+f)
        =a^2-\|\mathbf f\|^2 .
\]
The positive signed square on
the five-dimensional closed
arm--anchor carrier gives
the same diagonal form on its
four nonradical coordinates,
and has radical \(I_-\).
The full line stabilizer
on that carrier is obtained
from left-generated operators
as proved earlier.
The infinitesimal preservation
equation for its nonradical
block is
\[
 B^{\mathsf T}G_{\rm arm}
       +G_{\rm arm}B=0,\qquad
 G_{\rm arm}=\operatorname{diag}(1,-1,-1,-1).
\]
The six-dimensional solution
space is \(\mathfrak{so}(1,3)\).
Together with four commuting
rows into \(I_-\), with zero
radical scaling, it forms
\[
 \mathfrak{iso}(1,3)
       =\mathfrak{so}(1,3)\ltimes\mathbb R^4.
\]
The radical scaling extends
this to an eleven-dimensional
Lie algebra but does not
commute with the four rows.
The other signed reading
and the average have
different radicals or
inertias; the average
on the five-dimensional
carrier has isometry Lie
algebra \(\mathfrak{so}(2,3)\).
These are exact preservation
statements on the particular
coefficient forms of
Section~\ref{FR02_NEW_S012_C0017},
not a claim that all those
operators are raw algebra
automorphisms.

On the balanced arm plane
the alternating form
has matrix \(3J\), where
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The elementary identity
\(A^{\mathsf T}JA=(\det A)J\)
for a two-by-two real matrix
then proves
\[
 \operatorname{Sp}(2,\mathbb R)
       =\operatorname{SL}(2,\mathbb R)
\]
as the alternating-form
preservation group.
This is a separate
symplectic correspondence
and does not supply a
Hamiltonian evolution.
The usual complex structures,
the Lorentzian forms,
and the alternating form
preserve different data.
No physical projection,
speed, field or metric
identification is imposed.

\subsubsection{The golden matrix and the Fibonacci recurrence}
\label{FR02_NEW_S016_C0010}
The trace-augmented anchor construction and the first occurrence
of the related classical equations are in
Section~\ref{FR02_NEW_S010_C0012}.
The Fibonacci matrix, golden-ratio complement, Cassini identity
and Binet formula are consequences of that declared construction
and the conventional recurrence, with the same hypotheses.
The single complete derivation is referenced there.
These results do not select a clock, scale, ladder or damping
law, and the operator is not the raw anchor exchange.
\hyperref[card:algebra:fibonacci-matrix]{Fibonacci matrix card}, \hyperref[card:algebra:golden-root]{golden-ratio card}, \hyperref[card:algebra:cassini]{Cassini card}, \hyperref[card:algebra:binet]{Binet card}.

\subsubsection{Triangle incidence, graph Laplacians and an integer lattice}
\label{FR02_NEW_S016_C0011}
The three-cycle \(C_{\rm arm}\)
on coefficient slots yields
the two different diagonal
readers
\[
 M_{\rm diag}^-=I-C_{\rm arm},\qquad
 M_{\rm diag}^+=I+C_{\rm arm}.
\]
The first has rank two
and the second rank three.
They correspond to the
negative of the oriented
triangle incidence matrix
and its entrywise absolute
value under the typed
basis correspondence to
the relational foundation established in
Section~\ref{FR02_NEW_S013_C0006}.
Their Gram arrays are
\[
 3I-\mathbf1\mathbf1^{\mathsf T},
 \qquad I+\mathbf1\mathbf1^{\mathsf T},
\]
the standard triangle graph
Laplacian and its signless
counterpart. Their sum is
\(4I\), giving the exact
coefficient reconstruction
proved in
Section~\ref{FR02_NEW_S013_C0007}.
The distinction between
the two matrix ranks is
visible already in their
integer arrays, not in
a chosen spatial embedding.

The inverse of \(M_{\rm diag}^+\)
and its determinant two give
the integer parity subgroup
\[
 M_{\rm diag}^+\mathbb Z^3
 =\{x\in\mathbb Z^3:\textstyle\sum_i x_i
                               \equiv0\pmod2\}.
\]
With the positive arm
coefficient form this
is the root lattice \(\mathrm{D}_3\),
equivalently the face-centered
cubic lattice in that
normalization. The twelve
shortest nonzero coefficient
vectors are the permutations
of the three-coordinate
vectors \((\pm1,\pm1,0)\).
The correspondence uses a
declared integer coefficient
subgroup and the form already
derived from the arm square.
It neither establishes a
physical lattice nor selects
how distinct local faces
are glued. The latter
remains subject to the
preceding relational
nonuniqueness result.

The triangle loop in
Section~\ref{FR02_NEW_S013_C0012}
has its values in the
two-element multiplicative
subgroup \(\{e_0,e_{16}\}\).
It is an exact group-valued
edge-label closure readout,
not a global curvature
theorem. In particular
the orientation tags and
the distinction between
the paired window reader
and GC1 cannot be
discarded.

\subsubsection{Chinese remainders, the Klein four group, and Boolean logic}
\label{FR02_NEW_S016_C0012}
The label decomposition
\(r\bmod3,r\bmod4\)
is the classical Chinese
remainder identification
of the twelve residue
labels.
The ordinary triples,
diagonal triples and root
fibres are different
subsets or labelings of
that residue carrier;
none is identified with
an independent physical
axis by CRT alone.

The units modulo twelve
form the Klein four group.
Their two independent
Dirichlet sign characters
give the two raw Boolean
predicates of
Section~\ref{FR02_NEW_S015}.
The arithmetic comparison
with roots of \(X^2+12\)
and \(X^2-12\) for primes
greater than three uses
quadratic reciprocity
as a standard separate
arithmetic theorem.
The raw predicates
match the four residue
classes; they do not
prove the primality of
an integer.

On the local idempotent
set
\(\mathscr I_{\rm anc}=\{0_V,p_+,p_-,e_0\}\),
componentwise multiplication
and the complement \(A\mapsto e_0-A\)
give the Boolean algebra
of all subsets of a
two-element set. The
seven gate formulas and
the De Morgan identities
are exact consequences of
the anchor product.
The two independent
activation coordinates
are not an independent
three-bit state.

The independent sign
coordinate on the
eight-state nonzero
modulo-three vector
factor is connected
to the raw anchor
involution by the
typed conjugacy
\[
 \mathscr F(A_{\rm rec}^2z)
   =(\operatorname{id}\times\operatorname{id}
                \times\operatorname{id}
                \times\tau_{\rm anc})\mathscr F(z).
\]
The hypotheses include
the specified primitive
residue carrier, the
declared two writers,
the chosen line chart
and the square of the
specified word.
The correspondence is
not a deduction of those
writers from the raw
multiplication alone.
The finite-state
distinguishability
calculation proves
96 or 48 minimal
states for the two
stated output interfaces,
not a general complexity
class separation or
a bound on the memory
of unbounded histories.

\subsubsection{Obstructions as part of the mathematical correspondence}
\label{FR02_NEW_S016_C0013}
A correct comparison must
also state what cannot
be identified.

\paragraph{Finite-matrix trace obstruction.}
If a real- or complex-matrix
bracket representation sent
\(e_0\) to \(I_n\) for
\(n>0\), the raw bracket
\([e_4,e_5]_\mu=2e_0\)
would imply \(AB-BA=2I_n\).
Cyclicity of the finite
trace gives \(0=2n\),
a contradiction.
This is the standard trace
obstruction to that
finite-dimensional unital
commutator representation.
The assumptions do not
establish a canonical
infinite-dimensional
representation, a
commutation constant
with physical units,
or a uniqueness theorem
for such a representation.

\paragraph{Global norm obstruction.}
The mixed binary zero
\(e_1e_4=0_V\) forbids
a scalar multiplicative
norm nonzero on the
basis vectors and
normalized to zero
at the zero vector.
Without the normalization,
the constant-one map
is an explicit trivial
exception, as proved
in Section~\ref{FR02_NEW_S011_C0014}.
The sixteen local quadratic
norms cannot be pasted
into a single such
global multiplicative norm.

\paragraph{Raw weight obstruction.}
The equal-factor squares
and unit force every
strictly positive
basis-homogeneous
multiplicative weight
to equal one.
This does not rule out
weights defined on
a distinct typed record
or scale construction.
It prohibits silently
turning a nontrivial
later scale into a
raw multiplicative
basis weight.

\paragraph{Anchor selection obstruction.}
The common square of the
three comparison tables
does not imply equality
of the squares of their
restricted regular maps.
Nor can a single
unlabelled real-linear
map select independently
among three candidate
values on every vector,
unless it equals one
fixed candidate everywhere.
The finite-union argument
of Section~\ref{FR02_NEW_S014_C0011}
specifies the precise
hypotheses of this
obstruction.
It does not exclude
a separately typed
state-dependent record
action; it requires
its selection rule to
be supplied and proved.

\subsubsection{Consolidated map of mathematical appearances}
\label{FR02_NEW_S016_C0014}
The following inventory
classifies the recovered
classical objects by their
mathematical scope. An
exact derived identification
is different from equality
of the original raw law.
The cross-references point
to the defining equations
and proofs in the preceding
sections.

\begin{longtable}{@{}p{.28\textwidth}p{.30\textwidth}p{.34\textwidth}@{}}
\caption{Classical mathematical structures and the exact OHSS--17 carriers.}
\label{FR02_NEW_S016_T001}\\
\toprule
Classical structure & Exact carrier or construction & Scope and proof\\
\midrule
\endfirsthead
\toprule
Classical structure & Exact carrier or construction & Scope and proof\\
\midrule
\endhead
\bottomrule
\endfoot
Split-complex algebra; group algebra of \(C_2\) &
 \(C_{\rm anc}\), signed character factorization &
 Exact real-algebra isomorphism; Sec.~\ref{FR02_NEW_S016_C0002}.\\
Complex numbers and dual numbers &
 Unit-containing quadratic planes &
 Exact local subalgebras; Sec.~\ref{FR02_NEW_S009_C0007}.\\
Euler and hyperbolic identities &
 Exponential series in associative local planes &
 Exact analytic identities on those planes; Sec.~\ref{FR02_NEW_S009_C0008}.\\
Quadratic fields \(\mathbb Q(\sqrt{\pm3})\) &
 Rational coefficient planes of \(n_{\rm arm},d_0\) &
 Exact rational-field isomorphisms; Sec.~\ref{FR02_NEW_S009_C0010}.\\
Dot product, marked cross product, Lagrange and Cauchy--Schwarz &
 Arm coefficient pairing and separately recovered minors &
 Exact coefficient identities, not equality of raw cross product; Sec.~\ref{FR02_NEW_S007_C0005}.\\
Real complex structure, circle of automorphisms &
 Balanced arm plane and extended \(\exp(\theta J_F)\) &
 Exact static automorphisms with declared parameter; Sec.~\ref{FR02_NEW_S007_C0008}.\\
Clifford-type anticommutator &
 Symmetric raw relation on arm generators &
 Restricted relation, not global Clifford or quaternion product; Sec.~\ref{FR02_NEW_S007_C0010}.\\
Walsh--Hadamard transform &
 Fixed \(V_{\rm unit}\) character basis &
 Exact orthogonal simultaneous diagonalization; Sec.~\ref{FR02_NEW_S016_C0006}.\\
Jacobi and Malcev; Heisenberg Lie algebra &
 Antisymmetrization of \(\mu\) and two local triples &
 Exact derived bracket, not raw associativity; Sec.~\ref{FR02_NEW_S006_C0010}.\\
Teichm\"uller identity &
 Raw associator with explicit binary trees &
 Universal exact bilinear-algebra identity; Sec.~\ref{FR02_NEW_S010_C0009}.\\
\(\mathfrak{so}(3)\oplus\mathbb R^3\) &
 Raw derivation operators &
 Exact Lie-algebra isomorphism; Sec.~\ref{FR02_NEW_S012_C0009}.\\
Line stabilizer; \(\mathfrak{sl}(15,\mathbb R)\) &
 Left-generated operators and mixed operator restrictions &
 Exact operator-algebra identifications; Secs.~\ref{FR02_NEW_S012_C0003}, \ref{FR02_NEW_S012_C0006}.\\
Jordan spin factor &
 Symmetrized product on \(Q_{16}\) &
 Exact new declared quotient product, no raw section; Sec.~\ref{FR02_NEW_S012_C0015}.\\
Lorentzian forms and connected two-coordinate Lorentz group &
 Arm coefficient form; anchor plane hyperbolic multipliers &
 Exact mathematical form relations; Secs.~\ref{FR02_NEW_S007_C0009}, \ref{FR02_NEW_S009_C0009}.\\
Lorentz and Poincar\'e Lie algebras &
 Form-preserving blocks of the arm--anchor left envelope &
 Exact restricted Lie constructions; Sec.~\ref{FR02_NEW_S012_C0017}.\\
\(\mathfrak{so}(2,3)\) &
 Isometries of mean square form on arm--anchor carrier &
 Exact abstract form stabilizer; not all asserted inside the raw envelope.\\
\(\operatorname{Sp}(2,\mathbb R)=\operatorname{SL}(2,\mathbb R)\) &
 Balanced arm alternating form &
 Exact form group; Sec.~\ref{FR02_NEW_S012_C0018}.\\
Fibonacci recurrence and golden polynomial &
 \(G_{\rm gold}=L_{e_{16}}|_{C_{\rm anc}}+P_\tau\) &
 Exact declared operator sum, no scale selection; Sec.~\ref{FR02_NEW_S010_C0012}.\\
Oriented incidence, graph and signless Laplacians &
 \(M_{\rm diag}^-,M_{\rm diag}^+\) &
 Exact typed comparison to the relational foundation and Gram identity; Sec.~\ref{FR02_NEW_S013_C0007}.\\
Root lattice \(\mathrm{D}_3\) &
 \(M_{\rm diag}^+\mathbb Z^3\) with \(g_F\) &
 Exact integer coefficient identification; Sec.~\ref{FR02_NEW_S013_C0008}.\\
Chinese remainder theorem, Klein four group &
 Residue labels and unit residues &
 Exact arithmetic carriers, not raw multiplication; Sec.~\ref{FR02_NEW_S002}.\\
Boolean algebra, De Morgan and seven gates &
 \(\mathscr I_{\rm anc}\) with polynomial gates &
 Exact local Boolean algebra; Sec.~\ref{FR02_NEW_S015_C0002}.\\
Gray encoding, reversible Boolean extensions &
 Declared finite code and gate extensions &
 Exact finite constructions with extra carrier choices; Sec.~\ref{FR02_NEW_S015}.\\
Finite-state minimization &
 Primitive residue writer model with specified outputs &
 Exact finite memory bounds; Sec.~\ref{FR02_NEW_S015_C0015}.\\
Trace, norm, selection and quotient obstructions &
 Stated restricted representation or selection problems &
 Exact negative results under their hypotheses; Sec.~\ref{FR02_NEW_S016_C0013}.\\
\end{longtable}

\subsubsection{What the algebra establishes and what remains to be joined}
\label{FR02_NEW_S016_C0015}
Figure~\ref{FR02_NEW_S016_F001} summarizes the dependency directions without identifying different mathematical types.

\begin{figure}[htbp]
\centering
\[
 \begin{array}{c}
 \text{Typed relational foundation (the relational foundation)}\\
 \downarrow\ \text{declared realization and compatibility}\\
 \boxed{\ e_{16}^2=e_0,\quad
       \text{A1--A10},\quad\mu\ }\\
 \swarrow\quad\downarrow\quad\searrow\\[-1mm]
 \begin{array}{c}
 \text{Arm and rim}\\
 \text{ordered products}
 \end{array}
 \quad
 \begin{array}{c}
 \text{Anchor}\\
 \text{signed readings}
 \end{array}
 \quad
 \begin{array}{c}
 \text{Left operators}\\
 \text{and associators}
 \end{array}\\
 \searrow\quad\downarrow\quad\swarrow\\
 \text{Typed recovery maps and exact correspondences}\\
 \downarrow\ \text{only with separately justified interfaces}\\
 \text{Subsequent sections}
 \end{array}
\]
\caption{One-way dependency organization. The first
arrow specifies a realization; the lower arrows do
not replace the raw product or prescribe a physical
evolution.}
\label{FR02_NEW_S016_F001}
\end{figure}

The main algebraic results
are the existence and
uniqueness of the complete
declared multiplication,
the exact commutator
identities, the complete
arm and rim relations,
the signed anchor algebra,
the nonassociative and
operator structure,
the two signed forms,
the explicitly different
neutralities and the
information-recovery
constructions. These
all have named carriers,
definitions and scopes.
The three anchor comparison
tables retain their
mathematical functions
and are not combined into
an unlabelled fourth table.

The algebra supplies
distinct static structures
that can support later
work: the real quadratic
planes, the arm contrast,
the four channels, the
accepted and excluded
windows, the complementary
diagonal readers, the
two signed anchor lines
and the third oscillatory
operator sector under
its explicit comparison
condition.
It supplies both exact
golden and Boolean
constructions.
It does not, merely
from these structures,
select a law of
occurrence, a scale,
a damping update,
a global cell gluing,
or a physical law.

No Maxwell, Schr\"odinger,
Dirac, Einstein field,
or Noether conservation
equation is claimed as
derived in this algebra
section. The occurrence
of Lorentz-type forms,
Lie algebras and
symplectic structures
does not by itself
supply their physical
dynamics, dimensions,
coupling constants,
observables or conserved
quantities.
Their eventual derivation
requires separately
proved connections on
the appropriate carriers.
No result of a subsequent
section was imported as
a premise of a proof
here.

The next part of the
research must start
from these named static
relations rather than
reverse the dependency
direction. It must
retain the distinction
between an address return
and a history return,
between raw zeros and
compound readers, between
the two anchor characters
and the three comparison
sectors, and between
element powers and
operator compositions.
These distinctions specify the domains of the identities above.

\subsection{Finite algebraic consequences and their scope}
\label{FR02_NEW_S017}

\subsubsection{Order of dependencies and types of evidence}
\label{FR02_NEW_S017_C0001}
Every raw check starts from the pinned real product,
whose first dependency is \(e_{16}^2=e_0\).
The presentation sequence is deliberate: the declared
relational realization and compatibility conditions precede
the constitutional clauses, complete multiplication table,
and foundational commutator verification. Subsequent
structures are derived on explicitly specified carriers.

Five different kinds of statements are distinguished:
definitions and chosen realizations; analytical consequences
of stated hypotheses; exact finite computations; conditional
comparisons or separately declared operations; and unresolved
selection or interface questions.
A finite test establishes its evaluated statement, not an
arbitrary universal theorem. A proof using bilinearity,
multilinearity, or a justified finite upper bound can
extend the result to its stated general domain.
The claims in this manuscript are limited to the definitions,
proofs, and verification material included with it.

\subsubsection{Constitutional cross-reference}
\label{FR02_NEW_S017_C0002}
The ten clauses are collected and explained together
in Section~\ref{FR02_NEW_S004}. The following table is a
cross-reference to that register, not a second axiom set.
Its local numbering is not presumed identical to every
historical constitution numbering.

\begin{longtable}{@{}p{.09\textwidth}p{.52\textwidth}p{.31\textwidth}@{}}
\caption{Constitutional clauses and exact verification roles.}
\label{FR02_NEW_S017_T001}\\
\toprule
Clause & Statement or role & Evidence and scope\\
\midrule
\endfirsthead
\toprule
Clause & Statement or role & Evidence and scope\\
\midrule
\endhead
\bottomrule
\endfoot
A1 & \(e_{16}^2=e_0\), first dependency. &
 \ref{FR02_NEW_S004_A01}; raw cell and operator checks separately.\\
A2 & Real bilinearity on the fixed carrier. &
 \ref{FR02_NEW_S004_A02}; bilinear extension proof.\\
A3 & \(e_0x=xe_0=x\). &
 \ref{FR02_NEW_S004_A03}; 33 cells and linearity.\\
A4 & \(e_i^2=-e_0\), \(1\le i\le15\). &
 \ref{FR02_NEW_S004_A04}; 15 negative squares.\\
A5 & \(e_{16}w=we_{16}=w\) on \(W_{15}\). &
 \ref{FR02_NEW_S004_A05}; 30 ordered raw cells.\\
A6 & Positive arm cycle returns \(e_{16}\), reverse returns its negative. &
 \ref{FR02_NEW_S004_A06}; six ordered arm cells.\\
A7 & Both ordered arm--rim products are zero. &
 \ref{FR02_NEW_S004_A07}; 72 cells.\\
A8 & Distinct rim pairs of distance five or six return \(0_V\). &
 \ref{FR02_NEW_S004_A08}; 36 cells.\\
A9 & Admitted distances one through four, four channels and signed rules. &
 \ref{FR02_NEW_S004_A09}; 96 cells.\\
A10 & Designated unparenthesized multi-letter words are evaluated left nested. &
 \ref{FR02_NEW_S004_A10}; syntax convention GC1, not associativity.\\
\end{longtable}

The disjoint binary cell blocks have sizes
\[
 1+33+15+30+6+72+36+96=289.
\]
There are 108 zero and 181 nonzero cells. The 96
admitted distinct rim cells split into four 24-cell
channels, 48 even and 48 odd ordered pairs.
The complete table and fixed-basis existence and uniqueness
proof are in Section~\ref{FR02_NEW_S005}. A10 concerns
evaluation syntax, not additional binary entries.
The C1--C8 contract of Section~\ref{FR02_NEW_S003}
is a typed compatibility bridge to the relational foundation, not an
unconditional deduction of every cell from the preceding
relational domain alone. The conditional support,
clause-block independence and contrast classification
retain their separate hypotheses.

\subsubsection{Foundational Jacobi and Malcev verification}
\label{FR02_NEW_S017_C0003}
The exact analytical proof in Section~\ref{FR02_NEW_S006}
uses
\[
 [V_{17},V_{17}]_\mu=C_{\rm anc},\qquad
 [C_{\rm anc},V_{17}]_\mu=0_V .
\]
All nested brackets of length three vanish. This proves
Jacobi and Malcev for all real vectors with the
antisymmetrized product, not for arbitrary reassociations
of the raw multiplication.
The Malcev residual is quadratic in its repeated argument.
Testing only basis triples does not, by itself, establish
a quadratic identity for every vector.
Its polarized residual is therefore separately tested
on every ordered quadruple of basis inputs, and the
analytical two-step proof supplies the general conclusion.

\begin{table}[htbp]
\centering
\begin{tabular}{lrr}
\toprule
Executed test & Inputs & Failures\\
\midrule
Constitutional products&289&0\\
Nested brackets&4913&0\\
Jacobi basis triples&4913&0\\
Malcev basis triples&4913&0\\
Polarized Malcev basis quadruples&83521&0\\
\bottomrule
\end{tabular}
\caption{Actual finite foundational checks, replayed
by an exact basiswise calculation.}
\label{FR02_NEW_S017_T002}
\end{table}

The verifier evaluates complete signed coefficient vectors,
not a selected maximum component. A separate in-memory
mutant changing only \(e_{16}e_3\) to \(0_V\) produces
nonzero Jacobi, Malcev and polarized residuals.
The mutation and the nonzero residuals are specific to this rejection test.
This mutation is a rejection control, never a change
to the fixed multiplication table. The same frozen bracket occurs in the three
comparison products of Section~\ref{FR02_NEW_S014};
their distinct associators and ideal structures show
why bracket verification alone cannot select the entire
raw multiplication.

\subsubsection{Finite arithmetic checks}
\label{FR02_NEW_S017_C0004}
The analytical proofs use bilinearity and the defining basis products
where indicated. The companion calculations compare complete finite
ledgers rather than representative output magnitudes.

\begin{longtable}{@{}p{.45\textwidth}p{.46\textwidth}@{}}
\caption{Selected finite results with included verification material.}
\label{FR02_NEW_S017_T003}\\
\toprule
Check & Exact scope and result\\
\midrule
\endfirsthead
\toprule
Check & Exact scope and result\\
\midrule
\endhead
\bottomrule
\endfoot
Ordered basis products & All 289 entries of the signed table.\\
Rim aggregates & Fifty ordered products of the four declared aggregate families.\\
Minimal residue imprints & 1296 two-block entries, of which 928 are null, including 288 zero imprints.\\
Forbidden-window readers & Seventy-two paired or left-associated sums on the prescribed ordered pairs.\\
Writer-state classifiers & Ninety-six reachable states; minimum 96 or 48 states according to the output retained.\\
Four-character change of basis & Sixteen coefficient inner products and sixteen raw products.\\
\end{longtable}

\subsubsection{Distinctions tested by finite witnesses}
\label{FR02_NEW_S017_C0005}
Separate carriers and binary trees need separate evaluations.
The following checks concern specified finite or algebraic distinctions,
not a claim that every property of the algebra is decided by enumeration.

\begin{longtable}{@{}p{.43\textwidth}p{.48\textwidth}@{}}
\caption{Scoped distinctions and their mathematical witnesses.}
\label{FR02_NEW_S017_T004}\\
\toprule
Distinction & Witness or governing equation\\
\midrule
\endfirsthead
\toprule
Distinction & Witness or governing equation\\
\midrule
\endhead
\bottomrule
\endfoot
Paired versus fully left-associated evaluation &
The two reader sums at the same forbidden separation,
equation~\ref{FR02_NEW_S013_C0011_E01}.\\
Anchor element versus left operator &
The same square with different comparison ranks,
equation~\ref{FR02_NEW_S014_C0006_E01}.\\
Finite state versus ordered history &
Class refinement under the two declared residue transitions,
equation~\ref{der:algebra:s15:state-refinement}.\\
Orthogonal coefficient transform versus scalar product outputs &
The four-character product, equation~\ref{FR02_NEW_S016_C0006_E01}.\\
\end{longtable}

\subsubsection{Integrity of the included multiplication table}
\label{FR02_NEW_S017_C0006}
The machine-readable version of the table in
Section~\ref{FR02_NEW_S005} is included in the verification material.
Its SHA-256 digest is
\begin{center}\small
\texttt{c75907348dff0b6f40187754c3d133f8a}\allowbreak
\texttt{48a7c891cfded3543b68296b7f92ca3}.
\end{center}
The digest identifies the enclosed table.

\subsubsection{Scope of the formal verification}
\label{FR02_NEW_S017_C0007}
The included formal check uses integer anchor coordinates and the
exact source multiplicities of the four possible one-block imprints.
The independent finite replay checks those multiplicities; the formal
check does not certify the full real algebra.

\begin{longtable}{@{}p{.52\textwidth}p{.39\textwidth}@{}}
\caption{Formal conclusions in the included scoped check.}
\label{FR02_NEW_S017_T005}\\
\toprule
Conclusion & Scope\\
\midrule
\endfirsthead
\toprule
Conclusion & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
Conjugate product is the difference of squares &
Integer coordinates in the two-dimensional anchor.\\
Two-block catalog has $1296$ entries & Declared source multiplicities.\\
$928$ null and $368$ non-null imprints &
Conjugate-product nullity, not raw-square-zero.\\
$288$ of the null imprints are zero &
Zero as an anchor vector, not a statement about light.\\
\end{longtable}

\subsubsection{Mathematical dependencies and scope}
\label{FR02_NEW_S017_C0008}
The following table records the relationships between the evidence
families and the eighteen subsections in this manuscript. 

\begin{longtable}{@{}p{.33\textwidth}p{.16\textwidth}p{.43\textwidth}@{}}
\caption{Principal source families and manuscript destinations.}
\label{FR02_NEW_S017_T006}\\
\toprule
Source&Subsections&Disposition and boundary\\
\midrule
\endfirsthead
\toprule
Source&Subsections&Disposition and boundary\\
\midrule
\endhead
\bottomrule
\endfoot
Relational foundation and incidence&1--3,13&
 Typed realization and incidence comparison, no reverse premise.\\
Defining real algebra&2--14,16&
 Fixed ordered products and their algebraic consequences.\\
Static algebra derivations&4--14,16&
 Static algebraic proofs on the stated carriers.\\
Static structural results&7--16&
 Previous finite results, retained only at the scope proved here.\\
Static arm and rim aggregates&7--8&
 Static arm/rim and aggregate catalogue.\\
Anchor comparison work&9,14&
 Three products retained, raw versus comparisons.\\
Cell and primitive constructions&8--9,13--16&
 Static welds, groups, Boolean and finite residue identities.\\
Support and ideal analysis&12,14&
 Ideal obstruction and associator rank discriminator.\\
Declared writer-state model&15&
 Declared finite model, not full genealogy.\\
Signed quartet and its transform&16&
 Fixed quartet in its stated coordinate order.\\
\end{longtable}

The manuscript distinguishes
the raw center and the commuting subspace, element
squares and operator squares, the corrected contrast
classification with its support and column conditions,
the constant-one exception to the unnormalized norm
obstruction, active and passive orientations,
old and corrected numerical-origin carriers, paired
and GC1 evaluation trees, and the length-sixteen
writer word versus its length-eight modular
representative. Equal finite outputs do not justify
erasing distinct histories.

\subsubsection{Evidence contained in this work}
\label{FR02_NEW_S017_C0009}
Every referenced result is tied to material present in this work.
The statements are restricted to the explicitly given carriers and hypotheses.

\begin{longtable}{@{}p{.40\textwidth}p{.51\textwidth}@{}}
\caption{Evidence locations within this work.}
\label{FR02_NEW_S017_T007}\\
\toprule
Evidence & Location and scope\\
\midrule
\endfirsthead
\toprule
Evidence & Location and scope\\
\midrule
\endhead
\bottomrule
\endfoot
Signed multiplication table and defining law &
Section~\ref{FR02_NEW_S005}; all ordered basis products.\\
Analytical derivations &
The numbered equations reached from their theorem statements.\\
Rim aggregate and nullity checks &
The derivations linked from Section~\ref{FR02_NEW_S008}; includes
independent finite replay and scoped formal evidence in the
companion verification material.\\
\end{longtable}

\subsubsection{Limits of the algebraic conclusions}
\label{FR02_NEW_S017_C0010}
The fixed multiplication and its consequences do not select a
physical law, a temporal rule, or a comparison product. A finite
enumeration establishes its stated finite assertion. A general
assertion requires the stated analytical extension and its hypotheses.

\subsection{Algebraic symbol register and scope conventions}
\label{FR02_NEW_S018}
\label{FR02_NEW_S018_C0001}
This register is part of the algebraic manuscript, not an
additional axiom set. Its entries distinguish sets, vectors,
scalar functions, raw products, linear maps, operator products,
comparison structures and finite records. The governing
first relation is \(e_{16}^2=e_0\), and the real ordered
basis uses lowercase \(e\) throughout. In particular a
basis element, its coefficient vector and its left operator
must not be silently identified.

The final column points to the defining subsection. A local
variable is interpreted only within its stated carrier and formula.

\label{FR02_NEW_S018_C0002}
\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Foundational carriers and realization.}\label{FR02_NEW_S018_T001}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(\mathcal D_{17,\mathrm{pre}}\)&\textit{Typed set}. Disjoint set of two boundary labels, three original labels and twelve copy labels.& Sec.~\ref{FR02_NEW_S001}\\
\(\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm m}\)&\textit{Labels}. Direct and mediated boundary labels; not vectors before realization.& Sec.~\ref{FR02_NEW_S001}\\
\(\mathsf a_u,\mathsf x_{u,m},\mathsf r_u\)&\textit{Records}. Original label, copy label, and separately typed root record; \(u\in\mathbb Z_3,\ m\in\mathbb Z_4\).& Sec.~\ref{FR02_NEW_S001}\\
\(\rho\)&\textit{Map}. Basis naming: boundary labels to \(e_0,e_{16}\), original and copy labels to \(e_{1+u},e_{4+3m+u}\).& Sec.~\ref{FR02_NEW_S001}\\
\(V_{17}\)&\textit{Real space}. \(\operatorname{span}_{\mathbb R}\{e_0,\ldots,e_{16}\}\), with the ordered basis fixed.& Sec.~\ref{FR02_NEW_S001}\\
\(e_k,\quad 0\le k\le16\)&\textit{Basis vector}. Only lowercase \(e\) denotes raw basis elements. \(e_{16}^2=e_0\); \(e_k^2=-e_0\) for \(1\le k\le15\).& Sec.~\ref{FR02_NEW_S001}\\
\(0_V,\ e_0,\ e_{16}\)&\textit{Vectors}. Additive zero, two-sided unit, and distinguished anchor, respectively. The three are distinct.& Sec.~\ref{FR02_NEW_S001}\\
\(\mathcal A_{17}\)&\textit{Algebra}. The real space with the pinned product \(\mu\); printed sections normally specify the carrier and product separately. Not an associative matrix algebra.& Sec.~\ref{FR02_NEW_S001}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Raw carriers, indices and constitutional maps.}\label{FR02_NEW_S018_T002}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(C_{\rm anc}\)&\textit{Subalgebra}. \(\mathbb Re_0\oplus\mathbb Re_{16}\).& Sec.~\ref{FR02_NEW_S002}\\
\(F_{\rm arm}\)&\textit{Subspace}. \(\operatorname{span}_{\mathbb R}\{e_1,e_2,e_3\}\).& Sec.~\ref{FR02_NEW_S002}\\
\(R_{\rm addr}\)&\textit{Subspace}. \(\operatorname{span}_{\mathbb R}\{e_4,\ldots,e_{15}\}\).& Sec.~\ref{FR02_NEW_S002}\\
\(W_{15}\)&\textit{Subspace}. \(F_{\rm arm}\oplus R_{\rm addr}\); the canonical fifteen-dimensional nonboundary space.& Sec.~\ref{FR02_NEW_S002}\\
\(r,s,\ \langle r\rangle_m\)&\textit{Indices}. Residue addresses, with \(\langle r\rangle_m\) the representative in \(0,\ldots,m-1\). Raw rim element \(e_{4+\langle r\rangle_{12}}\).& Sec.~\ref{FR02_NEW_S002}\\
\(\delta(r,s),\Delta(r,s)\)&\textit{Integers}. Directed residue \(\langle s-r\rangle_{12}\) and unsigned distance \(\min(\delta,12-\delta)\).& Sec.~\ref{FR02_NEW_S004}\\
\(T_m\)&\textit{Set}. \(\{e_{4+3m},e_{5+3m},e_{6+3m}\}\), \(0\le m\le3\); ordinary adjacent triples.& Sec.~\ref{FR02_NEW_S002}\\
\(D_t\)&\textit{Set}. \(\{e_{4+t},e_{8+t},e_{12+t}\}\), \(0\le t\le3\); diagonal triples, not ordinary triples.& Sec.~\ref{FR02_NEW_S002}\\
\(\mathrm{Fib}_u\)&\textit{Set}. \(\{e_{4+u+3m}:0\le m\le3\}\), \(0\le u\le2\); root fibre.& Sec.~\ref{FR02_NEW_S002}\\
\(\mathrm{C1},\ldots,\mathrm{C8}\)&\textit{Clause IDs}. Typed compatibility contract with the relational foundation; not a second multiplication table.& Sec.~\ref{FR02_NEW_S003}\\
\(\operatorname{MedRec}_{\mathrm{pre}},\ \operatorname{ori}_{\mathrm{pre}}\)&\textit{Record maps}. Mediated pair record and its orientation label; \(\Gamma_{\mathrm{med}}\) realizes its signed return as \(e_{16}\) or \(-e_{16}\).& Sec.~\ref{FR02_NEW_S003}\\
\(\mu(x,y)=xy\)&\textit{Bilinear map}. Pinned the fixed multiplication table product on \(V_{17}\), with the displayed order retained.& Sec.~\ref{FR02_NEW_S004}\\
\(\mathrm{A1},\ldots,\mathrm{A10}\)&\textit{Clause IDs}. Local consolidated constitution, including GC1; not an assertion of equivalence with every historical axiom numbering.& Sec.~\ref{FR02_NEW_S004}\\
\(c_{\rm ch},\ c_{\rm anc}\)&\textit{Maps}. \(c_{\rm ch}(r,s)=\langle r+s\rangle_4\). Selector \(c_{\rm anc}(0)=c_{\rm anc}(1)=e_0,\ c_{\rm anc}(2)=c_{\rm anc}(3)=e_{16}\).& Sec.~\ref{FR02_NEW_S004}\\
\(\varepsilon_{\rm par},\varepsilon_{\rm dir}\)&\textit{Parity and sign}. Distance parity \(\Delta\bmod2\); directed sign \(+1\) or \(-1\) for the admitted forward or reverse displacement.& Sec.~\ref{FR02_NEW_S004}\\
\(\operatorname{GC1}\)&\textit{Word evaluator}. Left-nested product of a designated unparenthesized word; not arbitrary reassociation.& Sec.~\ref{FR02_NEW_S004}\\
\(\widehat\mu\)&\textit{Linear map}. \(V_{17}\otimes V_{17}\to V_{17}\), \(x\otimes y\mapsto xy\).& Sec.~\ref{FR02_NEW_S005}\\
\(\mathsf D,\mathsf G,H,\mathbf u\)&\textit{Local matrices}. Signed contrast, its Gram matrix \(\mathsf G=3I_3-\mathbf u\mathbf u^{\mathsf T}\), candidate contrast and all-one column.& Sec.~\ref{FR02_NEW_S005}\\
\(h,\tau_{\rm ret}\)&\textit{Local maps}. Channel-output candidate and exchange of the two return labels; not an elected evolution.& Sec.~\ref{FR02_NEW_S005}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Commutator, arm forms and marked coordinates.}\label{FR02_NEW_S018_T003}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\([x,y]_\mu\)&\textit{Bilinear bracket}. \(xy-yx\); its image is \(C_{\rm anc}\), central for this bracket only.& Sec.~\ref{FR02_NEW_S006}\\
\(\mathcal J_\mu\)&\textit{Trilinear map}. Cyclic sum of \([[x,y]_\mu,z]_\mu\); Jacobi residual.& Sec.~\ref{FR02_NEW_S006}\\
\(\mathcal M_\mu\)&\textit{Polynomial map}. \(\mathcal J_\mu(x,y,[x,z]_\mu)-[\mathcal J_\mu(x,y,z),x]_\mu\).& Sec.~\ref{FR02_NEW_S006}\\
\(\mathcal P_\mu(a,b;y,z)\)&\textit{Four-linear map}. Polarization of the repeated argument of \(\mathcal M_\mu\).& Sec.~\ref{FR02_NEW_S006}\\
\(n_{\rm arm},\mathbf n\)&\textit{Vector and column}. \(e_1+e_2+e_3\) and \((1,1,1)^{\mathsf T}\), respectively.& Sec.~\ref{FR02_NEW_S007}\\
\(S_F,A_F\)&\textit{Coefficient matrices}. Symmetric and alternating raw arm forms; \(S_F=-I_3\) and \(A_F\) has cyclic positive entries \(12,23,31\).& Sec.~\ref{FR02_NEW_S007}\\
\(g_F,\mathbf f,\mathbf g\)&\textit{Form and columns}. \(g_F(f,g)=-[e_0](fg+gf)/2\); ordinary real coefficient columns of the two arm vectors.& Sec.~\ref{FR02_NEW_S007}\\
\(\mathcal R_i(f)\)&\textit{Marked reader}. \(-((e_i f+f e_i)e_i)/2=f_i e_i\); no unmarked raw cross product is inferred.& Sec.~\ref{FR02_NEW_S007}\\
\(P_n,P_{\perp,\rm arm}\)&\textit{Idempotent maps}. \(\mathbf n\mathbf n^{\mathsf T}/3\) and \(I_3-P_n\), on arm coefficient space.& Sec.~\ref{FR02_NEW_S007}\\
\(J_F\)&\textit{Linear map}. \(A_F/\sqrt3\), with \(J_F^2=-P_{\perp,\rm arm}\); not a clock.& Sec.~\ref{FR02_NEW_S007}\\
\(C_{\rm arm}\)&\textit{Permutation}. Three-cycle on the named ordered arm slots.& Sec.~\ref{FR02_NEW_S007}\\
\(q_{\rm arm,0}\)&\textit{Quadratic form}. \(q_{\rm arm,0}(ae_0+f)=a^2-\|\mathbf f\|^2\), algebraic coefficient form only.& Sec.~\ref{FR02_NEW_S007}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Rim sums, the numerical chart and finite imprints.}\label{FR02_NEW_S018_T004}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(\chi_{-4},\chi_{-3}\)&\textit{Arithmetic characters}. Dirichlet sign characters on the units of the relevant residue rings; distinct from signed anchor readers.& Sec.~\ref{FR02_NEW_S008}\\
\(t_m,d_t,v_u\)&\textit{Vectors}. Sums over \(T_m,D_t,\mathrm{Fib}_u\), respectively. A sum, its support set and its span are different types.& Sec.~\ref{FR02_NEW_S008}\\
\(J_t\)&\textit{Inclusion}. \(e_a\mapsto e_{4+t+4(a-1)}\), \(a=1,2,3\); static diagonal coordinate inclusion.& Sec.~\ref{FR02_NEW_S008}\\
\(n,j(n)\)&\textit{Integer and label}. \(n\ge1\), \(j(n)=1+\langle n-1\rangle_{12}\), assigned raw basis element \(e_{j(n)+3}\).& Sec.~\ref{FR02_NEW_S008}\\
\(P_{\rm num},B_{\rm num},C_{\rm num}\)&\textit{Sets of labels}. \(\{1,5,7,11\}\), \(\{2,4,8,10\}\), \(\{3,6,9,12\}\), in that order. Numerical unit labels are not the canonical fixed quartet.& Sec.~\ref{FR02_NEW_S008}\\
\(q_P,q_B,q_C\)&\textit{Vectors}. Sums over the raw elements assigned by the corrected numerical chart to the three preceding sets.& Sec.~\ref{FR02_NEW_S008}\\
\(\mathfrak b^{\rm rim}_{rs}\)&\textit{Ordered record}. \((e_{4+r},e_{4+s};e_{4+r}e_{4+s})\), \(\Delta(r,s)\le4\).& Sec.~\ref{FR02_NEW_S008}\\
\(\operatorname{res}_R\)&\textit{Map}. Residue of the block: \(\langle r+s\rangle_3\).& Sec.~\ref{FR02_NEW_S008}\\
\(\mathfrak B,\operatorname{Imp}^{\rm anc}_R\)&\textit{Multiset and map}. Finite admissible block multiset and sum of its raw anchor outputs; record order is not recovered from that sum.& Sec.~\ref{FR02_NEW_S008}\\
\(H_0,H_{16}\)&\textit{Signed counts}. Coefficients of \(e_0,e_{16}\) in the anchor imprint.& Sec.~\ref{FR02_NEW_S008}\\
\(N_{\rm diag},N^{\rm even}_0,N^{\rm even}_{16}\)&\textit{Counts}. Number of squares and of distinct even pairs returning the indicated anchor basis element.& Sec.~\ref{FR02_NEW_S008}\\
\(N_1^\pm,N_3^\pm\)&\textit{Counts}. Numbers of odd-return blocks in channel 1 or 3 with the indicated sign.& Sec.~\ref{FR02_NEW_S008}\\
\(\mathcal C_1,\mathcal C_2,\mathcal C_3\)&\textit{Integer sets}. One-, two-, and three-block imprint supports with \(\ell^1\) radii \(1\), \(\{0,2\}\), \(\{1,3\}\), respectively.& Sec.~\ref{FR02_NEW_S008}\\
\(X,Y,F\)&\textit{Local formal symbols}. Laurent variables and signed-output enumerator in the multiplicity calculation; \(F\) here is not a carrier or Fibonacci number.& Sec.~\ref{FR02_NEW_S008}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Anchor algebra and signed coordinate structures.}\label{FR02_NEW_S018_T005}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(p_+,p_-\)&\textit{Idempotents}. \((e_0+e_{16})/2,(e_0-e_{16})/2\); orthogonal for raw multiplication.& Sec.~\ref{FR02_NEW_S009}\\
\(\chi_+,\chi_-\)&\textit{Linear readers}. On \(a e_0+b e_{16}\), values \(a+b,a-b\); extended by zero on \(W_{15}\).& Sec.~\ref{FR02_NEW_S009}\\
\(q_{\rm anc}\)&\textit{Quadratic form}. \(a^2-b^2\) on \(ae_0+be_{16}\); not the vector square.& Sec.~\ref{FR02_NEW_S009}\\
\(A_v,\kappa\)&\textit{Local plane and scalar}. \(\operatorname{span}\{e_0,v\}\), with \(v^2=\kappa e_0\) when the plane construction applies.& Sec.~\ref{FR02_NEW_S009}\\
\(\mathsf B(t),G_C\)&\textit{Matrices}. Hyperbolic two-coordinate multiplier with diagonal \(\cosh t\) and off-diagonal \(\sinh t\); \(G_C=\operatorname{diag}(1,-1)\).& Sec.~\ref{FR02_NEW_S009}\\
\(x=a p_++b p_-+w\)&\textit{Decomposition}. \(a,b\) are signed coefficients, \(w\in W_{15}\); distinct from the coefficients of \(e_0,e_{16}\).& Sec.~\ref{FR02_NEW_S010}\\
\(\mathcal B_\pm(w,v)\)&\textit{Bilinear forms}. \(\chi_\pm(wv)\) on \(W_{15}\); canonical signed product readings.& Sec.~\ref{FR02_NEW_S010}\\
\(\mathcal S_\pm,\mathcal A_\pm\)&\textit{Bilinear forms}. Symmetric and alternating parts of \(\mathcal B_\pm\), each with factor \(1/2\).& Sec.~\ref{FR02_NEW_S011}\\
\(B_\pm^{\rm mat},S_\pm^{\rm mat},A_\pm^{\rm mat}\)&\textit{Matrices}. Matrices of the full signed bilinear forms, their symmetric parts and their alternating parts, in the fixed nonboundary basis.& Sec.~\ref{FR02_NEW_S011}\\
\(S_{\rm addr},A_{\rm addr}\)&\textit{Restricted forms}. Symmetric and alternating rim forms as specified by the canonical registry; a sign or restriction must accompany any identification.& Sec.~\ref{FR02_NEW_S011}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Left multiplication, associators and golden operator.}\label{FR02_NEW_S018_T006}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(L_x,L_{xy},L_xL_y\)&\textit{Linear maps}. \(L_x(y)=xy\); \(L_{xy}\) uses the raw product of \(x,y\), whereas \(L_xL_y\) is composition. No right-regular family is introduced.& Sec.~\ref{FR02_NEW_S004_A10} (definition) and Sec.~\ref{FR02_NEW_S010} (contrast)\\
\(\operatorname{As}_\mu(x,y,z)\)&\textit{Trilinear map}. \((xy)z-x(yz)\).& Sec.~\ref{FR02_NEW_S010}\\
\(\widetilde{\operatorname{As}}_\mu\)&\textit{Linear map}. Tensor linearization of the associator on \(V_{17}^{\otimes3}\).& Sec.~\ref{FR02_NEW_S010}\\
\(N_L,N_M,N_R\)&\textit{Subspaces}. Left, middle and right associator nuclei, defined by vanishing in the corresponding slot. A slot name does not denote a right-regular operator.& Sec.~\ref{FR02_NEW_S010}\\
\(\mathcal D_\mu\)&\textit{Operator-valued map}. \(\mathcal D_\mu(x,y)=L_{[x,y]_\mu}-[L_x,L_y]\).& Sec.~\ref{FR02_NEW_S010}\\
\(\mathscr P_{\rm op}\)&\textit{Record map}. \((L_{xy},[L_x,L_y],\mathcal D_\mu(x,y))\).& Sec.~\ref{FR02_NEW_S010}\\
\(\mathcal C_L(x\wedge y)\)&\textit{Exterior reader}. \([L_x,L_y]\); composition commutator retaining alternating input information.& Sec.~\ref{FR02_NEW_S010}\\
\(G_{\rm pair}\)&\textit{Gram matrix}. \(5I_3+9\mathbf u\mathbf u^{\mathsf T}\) for the ordered arm-pair contrast.& Sec.~\ref{FR02_NEW_S010}\\
\(P_\tau\)&\textit{Linear reader}. \(P_\tau(c)=\operatorname{tr}(L_c|_{C_{\rm anc}})e_0/2\).& Sec.~\ref{FR02_NEW_S010}\\
\(G_{\rm gold}\)&\textit{Operator}. \(L_{e_{16}}|_{C_{\rm anc}}+P_\tau\), in basis \((e_0,e_{16})\); characteristic polynomial \(z^2-z-1\).& Sec.~\ref{FR02_NEW_S010}\\
\(\varphi,F_k\)&\textit{Scalar and sequence}. \(\varphi=(1+\sqrt5)/2\), \(\varphi^{-1}+\varphi^{-2}=1\); \(F_0=0,F_1=1,F_{k+2}=F_{k+1}+F_k\).& Sec.~\ref{FR02_NEW_S010}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Square map, neutralities and quadratic classifications.}\label{FR02_NEW_S018_T007}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(\Gamma\)&\textit{Linear map}. Fixes \(C_{\rm anc}\) and negates \(W_{15}\); not the order-reversing map.& Sec.~\ref{FR02_NEW_S011}\\
\(\kappa_{\rm rev}\)&\textit{Involution}. Fixes \(e_0,e_{16},e_1\), exchanges \(e_2,e_3\), sends \(e_{4+r}\) to \((-1)^r e_{4+r}\); reverses raw products.& Sec.~\ref{FR02_NEW_S011}\\
\(Q(x),B_Q(x,y)\)&\textit{Quadratic map and polarization}. \(Q(x)=x\Gamma(x)\); \(B_Q=(Q(x+y)-Q(x)-Q(y))/2\).& Sec.~\ref{FR02_NEW_S011}\\
\(\operatorname{Sq}(x)\)&\textit{Quadratic map}. Raw square \(x^2\), not operator square \(L_x^2\).& Sec.~\ref{FR02_NEW_S011}\\
\(q_+,q_-,q_0^{\rm sq}\)&\textit{Scalar forms}. \(q_+=a^2+\mathcal S_+(w,w)\), \(q_-=b^2+\mathcal S_-(w,w)\), \(q_0^{\rm sq}=(q_++q_-)/2\).& Sec.~\ref{FR02_NEW_S011}\\
\(\mathcal K_{\rm sq}\)&\textit{Matrix}. \((S_+^{\rm mat})^{-1}S_-^{\rm mat}\), generalized comparison of the symmetric signed forms.& Sec.~\ref{FR02_NEW_S011}\\
\(\mathcal D_{\rm sq}\)&\textit{Difference form}. Difference of the two signed symmetric forms; its kernel is the arm carrier.& Sec.~\ref{FR02_NEW_S011}\\
\(P_F\)&\textit{Projector}. Polynomial \(g(\mathcal K_{\rm sq})/g(1)\) specified in Section 11; recovers the arm carrier.& Sec.~\ref{FR02_NEW_S011}\\
\(\mathcal F_\sigma(b,w)\)&\textit{Constraint map}. \((\mathcal S_+(w,w)-\sigma,\ b^2+\mathcal S_-(w,w)-\sigma)\) on the stated zero-first-coefficient branch.& Sec.~\ref{FR02_NEW_S011}\\
\(n_j,n_{\rm anc}\)&\textit{Local norms}. Associative-plane norm \(a^2+b^2\) for a negative-square basis vector and \(a^2-b^2\) on the anchor plane.& Sec.~\ref{FR02_NEW_S011}\\
\(\omega_i\)&\textit{Hypothetical weight}. Positive multiplicative basis weight in a nonselection test; not a spectral scale.& Sec.~\ref{FR02_NEW_S011}\\
\(C_k,b_k\)&\textit{Local recurrence}. Faddeev--LeVerrier matrix and coefficient recurrence for characteristic polynomials; not copy labels or bits.& Sec.~\ref{FR02_NEW_S011}\\
\(u_0,u_1,u_2,u_3\)&\textit{Local witnesses}. Four explicitly specified square-fibre witnesses in Section 11; subscripts are labels, not powers.& Sec.~\ref{FR02_NEW_S011}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Ideals, left envelopes, derivations and constructed Lie algebras.}\label{FR02_NEW_S018_T008}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(I_-,V_+\)&\textit{Ideal and complement}. \(I_-=\mathbb Rp_-\), \(V_+=\mathbb Rp_+\oplus W_{15}\); the latter is not a raw subalgebra.& Sec.~\ref{FR02_NEW_S012}\\
\(\mathfrak M_L\)&\textit{Operator algebra}. Associative algebra generated by all \(L_x\); equals the stabilizer of \(I_-\), dimension \(273\).& Sec.~\ref{FR02_NEW_S012}\\
\(\mathscr A_{\rm arm}\)&\textit{Subalgebra}. \(C_{\rm anc}\oplus F_{\rm arm}\), canonical five-dimensional arm--anchor subalgebra.& Sec.~\ref{FR02_NEW_S012}\\
\(B,\ell,d\)&\textit{Local blocks}. Operator on \(V_+\), linear functional on \(V_+\), and scalar on \(I_-\) in the block stabilizer matrix.& Sec.~\ref{FR02_NEW_S012}\\
\(\mathscr D_0,\ldots,\mathscr D_5\)&\textit{Derivations}. The six explicitly defined raw derivations in Section 12, including arm rotation and rim maps.& Sec.~\ref{FR02_NEW_S012}\\
\(m_{ij}^k,D_{ok}\)&\textit{Coefficients}. Raw structure coefficient \([e_k](e_i e_j)\) and matrix entries of a tested derivation \(D\).& Sec.~\ref{FR02_NEW_S012}\\
\(X_1,X_2,X_3,K_{\rm der}\)&\textit{Derived Lie data}. Derived-ideal basis \(\mathscr D_3-\mathscr D_5,\mathscr D_4-\mathscr D_2,\mathscr D_1-\mathscr D_5\) and its Killing matrix.& Sec.~\ref{FR02_NEW_S012}\\
\(P_{\rm rel},Q_{\rm rel},T_{\rm rel}\)&\textit{Related triple}. Three endomorphisms constrained by the related-triple equation of Section 12; not a physical triple.& Sec.~\ref{FR02_NEW_S012}\\
\(Q_{16},\pi_Q,1_Q\)&\textit{Quotient data}. \(Q_{16}=V_{17}/I_-\); quotient map and common class \(\pi_Q(e_0)=\pi_Q(e_{16})\).& Sec.~\ref{FR02_NEW_S012}\\
\(\circ,T_x^{\rm J},\beta_J\)&\textit{Constructed product and maps}. Symmetrized quotient product, its left map, and its trace form. Not raw multiplication.& Sec.~\ref{FR02_NEW_S012}\\
\(G_+,G_{\rm arm}\)&\textit{Form matrices}. Positive-coordinate form on the indicated quotient/complement, and \(\operatorname{diag}(1,-1,-1,-1)\) on the stated arm coordinates.& Sec.~\ref{FR02_NEW_S012}\\
\(J\)&\textit{Local matrix}. Two-by-two standard alternating matrix \(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\); distinct from \(J_F,J_t\).& Sec.~\ref{FR02_NEW_S012}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Paired records and static forbidden-window readers.}\label{FR02_NEW_S018_T009}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(P_{\rm comp},\zeta_1,\zeta_2,\zeta_3\)&\textit{Exterior carrier and basis}. \(\bigwedge^2 F_{\rm arm}\); ordered cyclic wedges \(e_2\wedge e_3,e_3\wedge e_1,e_1\wedge e_2\).& Sec.~\ref{FR02_NEW_S013}\\
\(m_{\wedge,\rm anc},\mathcal R_{\rm pair}\)&\textit{Maps}. Half raw commutator on exterior pairs, and combined anchor/left-operator pair reader.& Sec.~\ref{FR02_NEW_S013}\\
\(R_{\rm odd}\)&\textit{Subspace}. \(\operatorname{span}\{e_5,e_7,e_9,e_{11},e_{13},e_{15}\}\).& Sec.~\ref{FR02_NEW_S013}\\
\(M_{\rm diag}^-,M_{\rm diag}^+\)&\textit{Coefficient matrices}. \(I_3-C_{\rm arm},I_3+C_{\rm arm}\), ranks two and three.& Sec.~\ref{FR02_NEW_S013}\\
\(c_t^{\rm diag},\kappa_t^{\rm diag}\)&\textit{Anchor factors}. For even \(t\), \(e_0,e_{16}\); for odd \(t\), \(e_{16},e_0\), respectively, in the two diagonal readers.& Sec.~\ref{FR02_NEW_S013}\\
\(\partial_1^\triangle,\partial_2^\triangle\)&\textit{Incidence matrices in the relational foundation}. Inherited boundary matrices of the abstract triangle. In this scope not the diagonal support sets \(D_t\).& Sec.~\ref{FR02_NEW_S013}\\
\(w_1,w_2,w_3;\ \mathrm{D}_3\)&\textit{Generators and lattice}. \(e_1+e_2,e_2+e_3,e_3+e_1\); coefficient lattice of integer triples with even coordinate sum, not a raw diagonal group.& Sec.~\ref{FR02_NEW_S013}\\
\(i(r),\mathcal I(r,s)\)&\textit{Index and intermediate set}. \(i(r)=4+\langle r\rangle_{12}\); allowed distinct two-leg intermediates for the paired reader.& Sec.~\ref{FR02_NEW_S013}\\
\(\mathcal W(r,s)\)&\textit{Anchor reader}. Sum of paired products \((e_{i(r)}e_{i(k)})(e_{i(k)}e_{i(s)})\) over the prescribed intermediate set.& Sec.~\ref{FR02_NEW_S013}\\
\(\mathcal B_{\rm GC1}(r,s)\)&\textit{Anchor reader}. The explicitly left-nested intermediate sum of Section 13, not the paired reader \(\mathcal W\).& Sec.~\ref{FR02_NEW_S013}\\
\(\ell_1,\ell_2,\ell_3,H_{\rm tri}\)&\textit{Anchor labels}. Three triangle edge labels and \(H_{\rm tri}=\ell_1\ell_2\ell_3^{-1}\); local labeled closure, not curvature.& Sec.~\ref{FR02_NEW_S013}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Anchor comparison laws and three conditional sectors.}\label{FR02_NEW_S018_T010}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(\mu^{[j]},L_x^{[j]}\)&\textit{Comparison laws}. \(j=0,1,6\) in the stated order of raw, successor and opposite anchor actions; \(j=0\) is fixed multiplication table.& Sec.~\ref{FR02_NEW_S014}\\
\(P_h^{\rm lab}\)&\textit{Permutation}. Static address relabeling by \(h\bmod12\), not an elected clock.& Sec.~\ref{FR02_NEW_S014}\\
\(A_{{\rm anc},j},\rho_j\)&\textit{Restricted maps}. \(L_{e_{16}}^{[j]}|_{R_{\rm addr}}\) and \(c\mapsto L_c^{[j]}|_{R_{\rm addr}}\), respectively.& Sec.~\ref{FR02_NEW_S014}\\
\(\operatorname{As}_{[j]}\)&\textit{Associator}. Associator of comparison product \(\mu^{[j]}\).& Sec.~\ref{FR02_NEW_S014}\\
\(B_R,d_r^*\)&\textit{Matrix and dual vector}. \((B_R)_{rs}=\chi_+(e_{4+r}e_{4+s})\); \(\chi_+(d_r^*e_{4+s})=\delta_{rs}\).& Sec.~\ref{FR02_NEW_S014}\\
\(T_h^{\rm op},\mathcal L_h^{\rm cmp}\)&\textit{Left-operator constructions}. Two-route rim operator in Section 14, and \(L_{e_{16}}+T_h^{\rm op}-T_0^{\rm op}\).& Sec.~\ref{FR02_NEW_S014}\\
\(K_j\)&\textit{Operator}. Cube of the stated comparison operator on the rim, not a raw cube of the anchor.& Sec.~\ref{FR02_NEW_S014}\\
\(S_+^{(j)},S_-^{(j)},S_{\rm osc}^{(j)}\)&\textit{Subspaces}. Kernels of \(K_j-I,K_j+I,K_j^2+I\), respectively; third sector oscillatory, dependent on the comparison law.& Sec.~\ref{FR02_NEW_S014}\\
\(P_{S+}^{(j)},P_{S-}^{(j)},P_{S{\rm osc}}^{(j)}\)&\textit{Projectors}. Polynomial sector projectors in the declared comparison, not physical projections.& Sec.~\ref{FR02_NEW_S014}\\
\(d_{\rm sum},d_{\rm alt}\)&\textit{Vectors}. Constant and alternating combinations of the four diagonal sums.& Sec.~\ref{FR02_NEW_S014}\\
\(x_{\rm osc},y_{\rm osc}\)&\textit{Vectors}. \(d_0-d_2,d_1-d_3\); the oscillatory witness plane of the selected static comparison.& Sec.~\ref{FR02_NEW_S014}\\
\(\tau_{\rm anc},\sigma(s)\)&\textit{Map and signed vector}. \(L_{e_{16}}|_{C_{\rm anc}}\); \(\sigma(s)=(-1)^s p_-\) and \(\tau_{\rm anc}\sigma(s)=\sigma(1-s)\).& Sec.~\ref{FR02_NEW_S015}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Boolean carriers and finite residue histories.}\label{FR02_NEW_S018_T011}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(\mathscr I_{\rm anc}\)&\textit{Finite carrier}. \(\{0_V,p_+,p_-,e_0\}\), the four anchor idempotents.& Sec.~\ref{FR02_NEW_S015}\\
\(A,B,u,v\)&\textit{Gate inputs and bits}. \(A,B\in\mathscr I_{\rm anc}\); a gate input \(up_++vp_-\), \(u,v\in\{0,1\}\). These local bits are not automatically history bits.& Sec.~\ref{FR02_NEW_S015}\\
\(\operatorname{AND},\operatorname{OR},\operatorname{NOT}\)&\textit{Gate maps}. \(AB,\ A+B-AB,\ e_0-A\).& Sec.~\ref{FR02_NEW_S015}\\
\(\operatorname{XOR},\operatorname{XNOR}\)&\textit{Gate maps}. \(A+B-2AB,\ e_0-(A+B-2AB)\).& Sec.~\ref{FR02_NEW_S015}\\
\(\operatorname{NAND},\operatorname{NOR}\)&\textit{Gate maps}. \(e_0-AB,\ e_0-(A+B-AB)\).& Sec.~\ref{FR02_NEW_S015}\\
\(C_{\rm swap}\)&\textit{Map}. Exchange of the two anchor idempotent coordinates; not \(\Gamma\) or \(\tau_{\rm anc}\).& Sec.~\ref{FR02_NEW_S015}\\
\(\oplus\ \text{(bits)}\)&\textit{Binary operation}. Addition modulo two, distinct from the direct-sum notation between spaces.& Sec.~\ref{FR02_NEW_S015}\\
\(a_{\rm G},b_{\rm G},c_{\rm G}\)&\textit{Bits}. Gray-code coordinates with dependent parity \(c_{\rm G}=a_{\rm G}\oplus b_{\rm G}\); not the independent mod-three sign bit.& Sec.~\ref{FR02_NEW_S015}\\
\(K_{\rm num}(n),k_\pm(n)\)&\textit{Raw output and readers}. \(e_4 e_{n+3}\) in the stated unit-residue range; \(k_\pm=\chi_\pm(K_{\rm num})\).& Sec.~\ref{FR02_NEW_S015}\\
\(u_{\rm num},v_{\rm num}\)&\textit{Predicates}. \(1-(k_+^2+k_+)/2\) and \((k_-^2-k_-)/2\), respectively.& Sec.~\ref{FR02_NEW_S015}\\
\(I_{\rm num},b_{\rm num}^{(i)}\)&\textit{Idempotent and bits}. \(u_{\rm num}p_++v_{\rm num}p_-\); rejection bits \(1-u_{\rm num},1-v_{\rm num}\).& Sec.~\ref{FR02_NEW_S015}\\
\(\mathscr P_m\)&\textit{Finite set}. Primitive residue pairs \((u,v)\bmod m\) with \(\gcd(u,v,m)=1\).& Sec.~\ref{FR02_NEW_S015}\\
\(\mathscr P_4,\mathbb F_3^2\setminus\{0\}\)&\textit{CRT factors}. Twelve states and eight nonzero vectors, giving \(|\mathscr P_{12}|=96\).& Sec.~\ref{FR02_NEW_S015}\\
\(v_0,v_1,v_2,v_3;\ a,d,s\)&\textit{Line chart and bits}. Four ordered line representatives modulo three; direction bits \(a,d\) and independent sign bit \(s\). See the defining chart; not Gray parity.& Sec.~\ref{FR02_NEW_S015}\\
\(M_{\rm rec},B_{\rm rec}\)&\textit{Integer writers}. \(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right),\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\), declared residue-history maps.& Sec.~\ref{FR02_NEW_S015}\\
\(A_{\rm rec}\)&\textit{Integer matrix}. \(M_{\rm rec}^4B_{\rm rec}^8M_{\rm rec}^4\); its square is \(5I_2\bmod12\), not equality as integer matrices.& Sec.~\ref{FR02_NEW_S015}\\
\(\mathscr F\)&\textit{Bijection}. \((u,v)\mapsto((u,v)\bmod4,a,d,\sigma(s))\) in the fixed CRT and line chart.& Sec.~\ref{FR02_NEW_S015}\\
\(\delta,\ z\)&\textit{Local record variables}. Directed residue difference and a primitive residue state in the finite-state analysis; not a clock displacement or an arbitrary physical event.& Sec.~\ref{FR02_NEW_S015}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Restored registered quartet and classical identification notation.}\label{FR02_NEW_S018_T012}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(V_{\rm unit},A_{\rm unit}\)&\textit{Subspace and subalgebra}. \(\operatorname{span}\{e_5,e_9,e_{11},e_{15}\}\) and \(C_{\rm anc}\oplus V_{\rm unit}\); fixed canonical quartet, not \(P_{\rm num}\).& Sec.~\ref{FR02_NEW_S016}\\
\(Hd_4\)&\textit{Orthogonal matrix}. Normalized four-row Walsh--Hadamard sign matrix in the registered order; explicit matrix in Section 16.& Sec.~\ref{FR02_NEW_S016}\\
\(ch_0,ch_3,ch_4,ch_{12}\)&\textit{Basis vectors}. Rows of \(Hd_4\) applied to the ordered quartet \(e_5,e_9,e_{11},e_{15}\); character indices are names.& Sec.~\ref{FR02_NEW_S016}\\
\(B_0,B_{16}\)&\textit{Product matrices}. Coefficient matrices of the two anchor outputs on the fixed quartet, simultaneously diagonalized by \(Hd_4\).& Sec.~\ref{FR02_NEW_S016}\\
\(g_L(x,y)\)&\textit{Trace form}. \(\sum_{k\in\{5,9,11,15\}}[e_k](L_xL_y(e_k))=\chi_+(xy)\) on the quartet, not an assumed metric.& Sec.~\ref{FR02_NEW_S016}\\
\(\mathfrak{so},\mathfrak{sl},\mathfrak{iso},\operatorname{Sp},\operatorname{SL}\)&\textit{Classical notation}. Standard Lie algebras and groups used on their specifically identified carriers, with dimensions and preservation hypotheses in Sections 12 and 16.& Sec.~\ref{FR02_NEW_S016}\\
\(C_2,\ C_2\times C_2,\ \mathbb Q(\sqrt{\pm3})\)&\textit{Classical structures}. Two-element group, Klein group and two rational quadratic fields; not new raw basis labels.& Sec.~\ref{FR02_NEW_S016}\\
\end{longtable}

\begin{longtable}{@{}p{.26\textwidth}p{.49\textwidth}p{.18\textwidth}@{}}
\caption{Standard mathematics and local dummy variables.}\label{FR02_NEW_S018_T013}\\
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endfirsthead
\toprule
Symbol & Type and definition & Scope\\
\midrule
\endhead
\bottomrule
\endfoot
\(\mathbb R,\mathbb Q,\mathbb Z,\mathbb Z_m,\mathbb F_p\)&\textit{Standard sets}. Real and rational fields, integers, residue ring and prime finite field.& Sec.~\ref{FR02_NEW_S018}\\
\(a,b,c,d,\alpha,\beta,\theta,t\)&\textit{Local scalars}. Real or finite coefficients and auxiliary parameters as typed at each definition. In exponentials \(t,\theta\) are mathematical parameters, not selected physical time.& Sec.~\ref{FR02_NEW_S018}\\
\(i,j,k,m,n,r,s,t,u\)&\textit{Local indices}. Ranges are those stated for each family; the same letter in separate formulas does not identify the underlying record.& Sec.~\ref{FR02_NEW_S018}\\
\(x,y,z,w,v,f,g\)&\textit{Local vectors}. Elements of the declared domain of each map. Bold symbols denote real coefficient columns when explicitly specified.& Sec.~\ref{FR02_NEW_S018}\\
\([e_k](x),\delta_{ij}\)&\textit{Scalar readings}. Coefficient of \(e_k\) in \(x\), and Kronecker delta; neither is the raw bracket or directed residue \(\delta(r,s)\).& Sec.~\ref{FR02_NEW_S018}\\
\(I,I_n,\operatorname{id}\)&\textit{Identity maps}. Identity on the displayed domain or \(n\)-coordinate space. Not the raw element \(e_0\).& Sec.~\ref{FR02_NEW_S018}\\
\(\ker,\operatorname{im},\operatorname{rank},\det,\operatorname{tr}\)&\textit{Standard operations}. Kernel, image, rank, determinant and trace, on the indicated maps or matrices.& Sec.~\ref{FR02_NEW_S018}\\
\(\operatorname{span},\operatorname{End},\operatorname{Alg},\operatorname{Der}\)&\textit{Standard constructions}. Linear span, endomorphism algebra, generated algebra and derivation algebra.& Sec.~\ref{FR02_NEW_S018}\\
\(\oplus,\otimes,\wedge,\sqcup\)&\textit{Standard operations}. Direct sum, tensor product, exterior product, disjoint union; none denotes raw multiplication.& Sec.~\ref{FR02_NEW_S018}\\
\({}^{\mathsf T},{}^{-1},{}^k\)&\textit{Operators}. Transpose, inverse when defined, and specified power. Operator powers are composition; raw word powers use stated parentheses.& Sec.~\ref{FR02_NEW_S018}\\
\(\|\cdot\|,\ \langle\cdot,\cdot\rangle,\ \exp,\ \pi\)&\textit{Standard notation}. Named coefficient norm or pairing, exponential and mathematical circle constant. A physical scale is not assumed.& Sec.~\ref{FR02_NEW_S018}\\
\end{longtable}

\subsubsection{Reserved, deferred and disambiguated names}
\label{FR02_NEW_S018_C0003}
\begin{longtable}{@{}p{.30\textwidth}p{.63\textwidth}@{}}
\toprule
Name or convention & Boundary of the present algebra section\\
\midrule
\endhead
\bottomrule
\endfoot
Capital-letter rim aliases & Retired for basis labels in this manuscript. The lowercase ordered basis is the only raw basis convention.\\
Right-regular operator notation & Not introduced. Reversing the order of a binary product in a commutator or in an anti-automorphism identity does not introduce a second regular representation.\\
Father, child, return and history &
 Typed record notions. The finite writer chart does not
 replace the full ordered history or identify independent
 sign, parity, orientation and return bits.\\
\(p_\pm\) versus \(S^{(j)}_\pm,S^{(j)}_{\rm osc}\) &
 Anchor idempotents versus conditional operator-sector
 subspaces; do not count the third oscillatory sector as
 a third nonzero primitive idempotent.\\
\(P_n,P_F,P_{S\pm}^{(j)}\) &
 Algebraic projectors on named carriers, not physical
 projections or an interpretation of dimensional reduction.\\
\(D_t,\partial_1^\triangle,\partial_2^\triangle,\mathrm{D}_3\) &
 Diagonal sets, inherited boundary matrices and the named
 classical integer lattice are distinguished by scope.
 Derivation matrices use their own declared names.\\
\(\chi_\pm,\chi_{-4},\chi_{-3},ch_j\) &
 Signed anchor coefficient readers, arithmetic characters
 and quartet character basis vectors, respectively.\\
\(Q,Q_{16},q_\pm,q_0^{\rm sq},q_{\rm anc}\) &
 Quadratic vector map, quotient carrier and scalar
 quadratic forms, respectively.\\
\(V_{\rm unit},P_{\rm num}\) &
 Preserve the historical registered quartet and corrected
 numerical unit-residue chart separately.\\
\end{longtable}

\label{FR02_NEW_S018_C0004}
The notation distinguishes the carriers and operations in which the
symbols are defined. Identical numerical values in different carriers
do not identify their definitions or interpretations.

\clearpage
\section{The Structural Clock: Signed Addresses, Spectral Sectors and Exact Readers}
\label{sec:clock:structural}

The structural clock follows from the signed raw multiplication table of
the real seventeen-dimensional algebra. The chapter separates
cyclic address motion from multiplication by the distinguished anchor,
and distinguishes exact algebraic readouts from chosen dynamics.
Signed diagonal groups, the four odd/even channels, the acceptance
windows, and the full rim carrier remain explicit.

\subsection{The signed structural clock and its three anchor actions}
\label{thm:clock:foundation:section}

Let \(V_{17}\) denote the given real unital nonassociative algebra with
basis \(e_0,\ldots,e_{16}\), multiplication \(\mu(x,y)=xy\), and frozen signed
multiplication table. We assume \(e_0\) is its multiplicative unit,
\(e_{16}^2=e_0\), and \(e_j^2=-e_0\) for \(1\leq j\leq15\).
Set \(C=\operatorname{span}_{\mathbb R}\{e_0,e_{16}\}\),
\(F=\operatorname{span}_{\mathbb R}\{e_1,e_2,e_3\}\), and
\(R=\operatorname{span}_{\mathbb R}\{e_4,\ldots,e_{15}\}\).
The normalized coefficient inner product on \(R\) makes these twelve
basis elements orthonormal. Indexing \(r\in\mathbb Z/12\mathbb Z\), write
\(e_{4+[r]_{12}}\) with \([r]_{12}\in\{0,\ldots,11\}\), without assigning
another name to an algebra element. A zero raw product is \(0_V\), not
\(e_0\). Distinct basis pairs at circular distance \(1,\ldots,4\)
are admitted; distances \(5,6\) have zero raw product.

\begin{definition}[Signed anchor reading]
\label{def:clock:anchor:character}
For \(a,b\in\mathbb R\) set
\(\chi_\pm(ae_0+be_{16})=a\pm b\) and
\(p_\pm=(e_0\pm e_{16})/2\). These are respectively functionals
and two orthogonal idempotents on \(C\), not clock eigenspaces on \(R\).
\end{definition}

\begin{theorem}[Oriented successor from the signed table]
\label{thm:clock:oriented:successor}
In the fixed signed basis, the forbidden graph together with
\(\chi_+\) distinguishes the positive neighboring address from its
negative counterpart. The counterclockwise successor \(U\) is the
linear map fixing \(C\oplus F\) and satisfying
\begin{equation}
Ue_{4+[r]_{12}}=e_{4+[r+1]_{12}},\qquad U^{12}=I_{17}.
\label{eq:clock:oriented:successor}
\end{equation}
It has exact order twelve. The angle \(\theta_r=r\pi/6\)
with reference \(e_4\) at zero is an \emph{address chart}, not a
two-dimensional realization of \(R\). Complete derivation:
\hyperref[der:clock:oriented:zero-neighbours]{forbidden neighbors
(Appendix Eq.~\ref*{der:clock:oriented:zero-neighbours})};
\hyperref[der:clock:oriented:fourcycle-census]{four-cycle edge distinction
(Eq.~\ref*{der:clock:oriented:fourcycle-census})};
\hyperref[der:clock:oriented:five-step-recovery]{five-step adjacency recovery
(Eq.~\ref*{der:clock:oriented:five-step-recovery})};
\hyperref[der:clock:oriented:positive-neighbour]{signed direction
(Eq.~\ref*{der:clock:oriented:positive-neighbour})};
\hyperref[der:clock:oriented:order]{exact order
(Eq.~\ref*{der:clock:oriented:order})}.
\end{theorem}

Figure~\ref{fig:clock:reference-face} shows the reference marks, the three labelled arms, and the orientation of the successor.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\definecolor{ClockTeal}{HTML}{007D7F}
\definecolor{ClockInk}{HTML}{15363F}
\definecolor{ClockGray}{HTML}{9BACB0}
\draw[ClockGray!65,line width=.55pt] (0,0) circle (2.62);
\foreach \r in {0,...,11}{
 \pgfmathtruncatemacro{\element}{4+\r}
 \draw[ClockGray!70] ({30*\r}:2.48)--({30*\r}:2.62);
 \fill[ClockInk] ({30*\r}:2.62) circle (1.7pt);
 \node[text=ClockInk] at ({30*\r}:2.97) {$e_{\element}$};
}
\draw[->,ClockTeal,line width=1.05pt] (0:.37)--(0:2.49) node[pos=.57,above] {$e_1$};
\draw[->,ClockInk!80,line width=.8pt] (120:.37)--(120:2.49) node[pos=.54,left=2pt] {$e_2$};
\draw[->,ClockInk!80,line width=.8pt] (240:.37)--(240:2.49) node[pos=.54,left=2pt] {$e_3$};
\node[circle,fill=ClockInk,text=white,minimum size=7mm,inner sep=0] at (0,0) {$e_0$};
\fill[ClockTeal] (0:2.62) circle (2.2pt);
\node[text=ClockTeal,font=\small\bfseries] at (3.52,0) {$0^\circ$};
\draw[->,ClockTeal,line width=1.05pt] (17:3.35) arc[start angle=17,end angle=63,radius=3.35];
\node[draw=ClockTeal!65,rounded corners=1.5pt,fill=ClockTeal!8,text=ClockInk,inner sep=3.5pt] at (2.83,3.42) {$e_{16}$};
\node[text=ClockTeal,anchor=west,font=\scriptsize] at (2.15,2.91) {Counterclockwise};
\end{tikzpicture}
\caption{Structural clock at the reference frame. The zero ray passes through $e_4$, and the marked arms $e_1,e_2,e_3$ point to $e_4,e_8,e_{12}$, respectively. The unit $e_0$ is at the hub. The label $e_{16}$ above the orientation arrow is a fixed anchor label, not a rim address or a moving pointer. The diagram represents address order, not a planar realization of the rim space.}
\label{fig:clock:reference-face}
\end{figure}

\paragraph{Reading the dial.}
One tick advances a rim address by one mark counterclockwise; two ticks preserve the ordered multiplication table under simultaneous transport of both inputs and the output. In particular, the consecutive pairs $(e_4,e_5)$, $(e_5,e_6)$ and $(e_6,e_7)$ have respective products $e_0$, $e_{16}$ and $e_0$. The arm labels in the figure belong to the reference frame; the moving arm-to-address assignment is specified in Section~\ref{sec:clock:arm:frames}. Neither the orientation arrow nor the placement of the anchor label identifies multiplication by $e_{16}$ with the clock shift.

\begin{theorem}[The one-tick defect and exact two-tick symmetry]
\label{thm:clock:two-tick:raw}
For any \(x,y\in R\), with \(U\) fixing the anchor output,
\begin{equation}
\mu(Ux,Uy)=e_{16}\mu(x,y)-2\langle x,y\rangle_Rp_-.
\label{eq:clock:one-tick:identity}
\end{equation}
The expression \(e_{16}\mu(x,y)\) is an actual, explicitly
parenthesized binary raw product in \(C\). In contrast,
\(\mu(U^2x,U^2y)=U^2\mu(x,y)\) for every \(x,y\in V_{17}\).
Thus \(U^2\) is a raw algebra automorphism and \(U\) is not.
A full ordered-table comparison yields 96 changed products at one
tick. Derivations:
\hyperref[der:clock:tick:channel]{channel exchange
(Eq.~\ref*{der:clock:tick:channel})};
\hyperref[der:clock:tick:diagonal]{diagonal correction
(Eq.~\ref*{der:clock:tick:diagonal})};
\hyperref[der:clock:tick:full-identity]{bilinear identity
(Eq.~\ref*{der:clock:tick:full-identity})};
\hyperref[der:clock:tick:two-step]{two-tick symmetry
(Eq.~\ref*{der:clock:tick:two-step})};
\hyperref[der:clock:tick:defect-count]{defect census
(Eq.~\ref*{der:clock:tick:defect-count})}.
\end{theorem}

\begin{theorem}[Three associated, but nonidentical, anchor actions]
\label{thm:clock:anchor:three-actions}
Let \(\tau=L_{e_{16}}\), defined by \(\tau x=e_{16}x\),
and define \(\mathcal A_j=\tau U^j\) for \(j\in\{0,1,6\}\).
They restrict to \(I,U,U^6\) on \(R\), respectively,
and act as the same interchange \(e_0\leftrightarrow e_{16}\)
on \(C\). In particular,
\begin{equation}
\tau^2=I,\quad [\tau,U]=0,\quad
\mathcal A_j^2=U^{2j},\quad
\langle\mathcal A_0,\mathcal A_1,\mathcal A_6\rangle
\simeq C_2\times C_{12}.
\label{eq:clock:anchor:actions}
\end{equation}
This group has 24 elements, whereas the clock itself has 12 phases.
Neither \(e_{16}^{\,2}=e_0\) alone nor these three available
actions determines which action is selected at a future event.
Derivations:
\hyperref[der:clock:anchor:raw-action]{raw action
(Eq.~\ref*{der:clock:anchor:raw-action})};
\hyperref[der:clock:anchor:commutation]{commutation
(Eq.~\ref*{der:clock:anchor:commutation})};
\hyperref[der:clock:anchor:group]{generated group
(Eq.~\ref*{der:clock:anchor:group})}.
\end{theorem}

The structural results above do not identify the finite address
phase with an unwrapped history, a physical time coordinate,
or an observable light/energy dynamics. Diagonal sums, all four
signed parity channels, two half-cycle sectors, three real
clock slices, and the exact rim readers will be treated in the
subsequent parts without erasing either anchor coordinate.

\subsection{The four diagonal families and their exact algebra}
\label{sec:clock:diagonal:families}

Within the full twelve-dimensional rim carrier \(R\), let
\(t\in\mathbb Z/4\mathbb Z\) and define the \emph{basis support},
its three-dimensional \emph{span}, and its \emph{sum} respectively by
\[
 \operatorname{supp}_{R}(d_t)
 =\{e_{4+[t+4a]_{12}}:a=0,1,2\},\qquad
 \mathrm{Diag}_t=\operatorname{span}_{\mathbb R}
        \operatorname{supp}_{R}(d_t),\qquad
 d_t=\sum_{a=0}^{2}e_{4+[t+4a]_{12}} .
\]
These three objects have different mathematical types; the sum is
not the zero vector even when the three arrows in the planar
address chart close.

\begin{theorem}[Diagonal transport, four-tick return and rank]
\label{thm:clock:diagonal:transport}
The orthogonal decomposition of \(R\) and the distinct return
periods are
\begin{equation}
 R=\bigoplus_{t=0}^{3}\mathrm{Diag}_t,\qquad
 U\mathrm{Diag}_t=\mathrm{Diag}_{t+1},\qquad
 Ud_t=d_{t+1},\qquad U^4d_t=d_t .
\label{eq:clock:diag:transport}
\end{equation}
Each marked basis address has period twelve, rather than four.
The intrinsic diagonal averaging operator
\(\Pi_3=(I+U^4+U^8)/3\) satisfies
\(\Pi_3^2=\Pi_3\), \(\operatorname{rank}\Pi_3=4\), and
\(\operatorname{im}\Pi_3=\operatorname{span}\{d_0,\ldots,d_3\}\);
its rank-eight kernel is retained in the complete rim.
Full derivation:
\hyperref[der:clock:diag:partition]{partition
(Eq.~\ref*{der:clock:diag:partition})},
\hyperref[der:clock:diag:tick]{transport
(Eq.~\ref*{der:clock:diag:tick})},
\hyperref[der:clock:diag:projector]{averaging operator
(Eq.~\ref*{der:clock:diag:projector})}, and
\hyperref[der:clock:diag:proj-rank]{rank and image
(Eq.~\ref*{der:clock:diag:proj-rank})}.
\end{theorem}

\begin{theorem}[The complete signed four-by-four multiplication law]
\label{thm:clock:diagonal:products}
The entire table of raw products of the four sum vectors is
\begin{equation}
\begin{array}{c|cccc}
 &d_0&d_1&d_2&d_3\\\hline
d_0&3e_0&0_V&6e_{16}&0_V\\
d_1&0_V&-3e_0+6e_{16}&0_V&6e_0\\
d_2&6e_{16}&0_V&3e_0&0_V\\
d_3&0_V&6e_0&0_V&-3e_0+6e_{16}
\end{array}
\label{eq:clock:diag:products}
\end{equation}
The raw law additionally gives the \emph{left-associated}
identity \((d_t^2)d_t=3d_t\) for all four residues.
Zeros between two \emph{sums} arise from cancellation, not from
declaring all their constituent raw products forbidden.
Derivations:
\hyperref[der:clock:diag:raw-square]{squares
(Eq.~\ref*{der:clock:diag:raw-square})},
\hyperref[der:clock:diag:opposite]{opposite groups
(Eq.~\ref*{der:clock:diag:opposite})},
\hyperref[der:clock:diag:neighbor]{adjacent groups
(Eq.~\ref*{der:clock:diag:neighbor})},
\hyperref[der:clock:diag:table]{table closure
(Eq.~\ref*{der:clock:diag:table})}, and
\hyperref[der:clock:diag:cube]{left-associated cube
(Eq.~\ref*{der:clock:diag:cube})}.
\end{theorem}

\begin{corollary}[Full-square versus positive-reading neutrality]
\label{thm:clock:diagonal:neutrality}
Set \(f=e_1+e_2+e_3\). Then the signed, \emph{full algebra}
square obeys
\begin{equation}
(f+d_t)^2=
\begin{cases}
0_V,&t=0,2,\\
-12p_-,&t=1,3.
\end{cases}
\label{eq:clock:diag:neutrality}
\end{equation}
The odd case has \(\chi_+((f+d_t)^2)=0\) but not
\((f+d_t)^2=0_V\). Thus the two anchor readings cannot be
silently identified. Derivations:
\hyperref[der:clock:diag:arm-square]{arm square
(Eq.~\ref*{der:clock:diag:arm-square})},
\hyperref[der:clock:diag:mixed]{mixed raw wall
(Eq.~\ref*{der:clock:diag:mixed})}, and
\hyperref[der:clock:diag:full-neutrality]{the full signed result
(Eq.~\ref*{der:clock:diag:full-neutrality})}.
\end{corollary}

\begin{theorem}[An exact local Jordan spin-factor subalgebra]
\label{thm:clock:diagonal:jordan}
For \(t=0\) or \(2\) the three-dimensional unital subspace
\(W_t=\operatorname{span}_{\mathbb R}\{e_0,f,d_t\}\) is
\emph{closed under the original raw product}. It is commutative
and, for every \(x,y\in W_t\), satisfies the classical
\emph{Jordan identity}
\begin{equation}
 \boxed{\bigl((x^2)y\bigr)x=x^2(yx).}
\label{eq:clock:diag:jordan}
\end{equation}
It is a real spin-factor Jordan algebra with split quadratic
vector form \(-3b^2+3c^2\), \emph{not} an associative algebra
and \emph{not} a theorem about the entire \(V_{17}\).
In particular \(f\pm d_t\ne0_V\) and
\((f\pm d_t)^2=0_V\), but
\((f+d_t)(f-d_t)=-6e_0\).
The associated conjugate product, a quadratic form of
signature \((2,1)\), is
\begin{equation}
 (ae_0+bf+cd_t)(ae_0-bf-cd_t)
       =(a^2+3b^2-3c^2)e_0 .
\label{eq:clock:diag:quad-norm}
\end{equation}
The separate rational subalgebras generated by \(f\) and
\(d_t\) are respectively \(\mathbb Q(\sqrt{-3})\) and
\(\mathbb Q(\sqrt3)\), with their standard quadratic norm
forms; the norm of the mixed \(W_t\) is \emph{not}
multiplicative. No spacetime metric or physical light ray
is thereby selected.

Derivations:
\hyperref[der:clock:diag:null-pair]{square-zero pair
(Eq.~\ref*{der:clock:diag:null-pair})},
\hyperref[der:clock:diag:spin-multiplication]{raw closed product
(Eq.~\ref*{der:clock:diag:spin-multiplication})},
\hyperref[der:clock:diag:jordan-operator]{Jordan identity
(Eq.~\ref*{der:clock:diag:jordan-operator})},
\hyperref[der:clock:diag:associator-no-go]{nonassociative witness
(Eq.~\ref*{der:clock:diag:associator-no-go})},
\hyperref[der:clock:diag:norm]{quadratic form
(Eq.~\ref*{der:clock:diag:norm})}, and
\hyperref[der:clock:diag:field-norms]{quadratic fields
(Eq.~\ref*{der:clock:diag:field-norms})}.
\end{theorem}

\begin{proposition}[An intrinsic Eisenstein arithmetic subring]
\label{thm:clock:diagonal:eisenstein}
Inside the \emph{associative} rational subalgebra generated by
the arm sum \(f\), define the typed algebra element
\(\omega_f=(f-e_0)/2\). Then
\begin{equation}
 \omega_f^2+\omega_f+e_0=0_V,\qquad \omega_f^3=e_0,\qquad
 (me_0+n\omega_f)(me_0+n\omega_f^2)
 =(m^2-mn+n^2)e_0 .
\label{eq:clock:diag:eisenstein}
\end{equation}
For \(m,n\in\mathbb Z\) this realizes the standard
\emph{Eisenstein integer norm} inside a two-dimensional
associative subalgebra obtained from raw. It is a known
arithmetic structure, not an additional global multiplication
rule or a physical threefold time. Derivations:
\hyperref[der:clock:diag:eisenstein-root]{cubic root
(Eq.~\ref*{der:clock:diag:eisenstein-root})} and
\hyperref[der:clock:diag:eisenstein-norm]{integer norm
(Eq.~\ref*{der:clock:diag:eisenstein-norm})}.
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:clock:pell}
\textbf{Pell equation on the selected even diagonal}\par The powers of the chosen unit \(2e_0+d_t\), for even \(t\), give \(a_n^2-3b_n^2=1\) and the Pell recurrence. These powers do not describe a clock tick.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:diag:pell-unit]{Eq.~\ref*{der:clock:diag:pell-unit}}; \hyperref[der:clock:diag:pell-recursion]{Eq.~\ref*{der:clock:diag:pell-recursion}}; \hyperref[der:clock:diag:pell-norm]{Eq.~\ref*{der:clock:diag:pell-norm}}.
\end{equationcard}

\begin{proposition}[The selected Pell unit and its recurrence]
\label{thm:clock:diagonal:pell}
For the same even \(t\), the \emph{chosen} algebra
element \(2e_0+d_t\) has inverse \(2e_0-d_t\).
Its nonnegative integer powers yield
\begin{equation}
 (2e_0+d_t)^n=a_ne_0+b_nd_t,\qquad
 a_n^2-3b_n^2=1,\qquad
 \binom{a_{n+1}}{b_{n+1}}
 =\begin{pmatrix}2&3\\1&2\end{pmatrix}
 \binom{a_n}{b_n},\quad (a_0,b_0)=(1,0).
 \label{eq:clock:diag:pell}
\end{equation}
Thus \(2+\sqrt3\) is the smallest 
unit of integer norm one \emph{strictly greater than (1)}
in the positive real embedding; its inverse
\(2-\sqrt3\in(0,1)\) is also positive,
the familiar solution of \emph{Pell's equation}
for \(D=3\). The exponent \(n\) here counts
\emph{chosen algebraic powers}; it is not a
derived clock tick, Lambda ladder or physical
time evolution. Derivations:
\hyperref[der:clock:diag:pell-unit]{unit
(Eq.~\ref*{der:clock:diag:pell-unit})},
\hyperref[der:clock:diag:pell-recursion]{recurrence
(Eq.~\ref*{der:clock:diag:pell-recursion})}, and
\hyperref[der:clock:diag:pell-norm]{norm and minimality
(Eq.~\ref*{der:clock:diag:pell-norm})}.
\end{proposition}

\begin{proposition}[The odd-diagonal quadratic is a two-anchor reading]
\label{thm:clock:diagonal:odd-norm}
For \(t=1,3\), without selecting or discarding either
anchor idempotent,
\begin{equation}
 (ae_0+bd_t)(ae_0-bd_t)
 =(a^2-3b^2)p_++(a^2+9b^2)p_- .
\label{eq:clock:diag:odd-norm}
\end{equation}
Consequently the positive channel alone is insufficient to
recover the full product. Derivation:
\hyperref[der:clock:diag:odd-norm]{both components
(Eq.~\ref*{der:clock:diag:odd-norm})}.
\end{proposition}

\subsection{Ordinary triads, root fibres, and exact incidence geometry}
\label{sec:clock:address-partitions}

The same twelve independent rim basis elements admit three
distinct \emph{partitions of their address set}. For
\(m,t\in\mathbb Z/4\mathbb Z\) and \(u\in\mathbb Z/3\mathbb Z\), put
\[
\begin{gathered}
 T_m=\{e_{4+3m+j}:j=0,1,2\},\qquad
 \mathrm{Fib}_u=\{e_{4+[u+3m]_{12}}:m=0,1,2,3\},
 \\
 \operatorname{supp}_R(d_t)
   =\{e_{4+[t+4a]_{12}}:a=0,1,2\}.
\end{gathered}
\]
The ordinary triples \(T_m\) are consecutive, the
diagonal triples \(\operatorname{supp}_R(d_t)\) have spacing four, and the
four-element root fibres \(\mathrm{Fib}_u\) have spacing three.
They are \emph{sets of algebra elements}, not new basis
elements or additional multiplication laws.

Figures~\ref{fig:clock:ordinary-rim} and~\ref{fig:clock:diagonal-rim} show the two partitions on the same reference rim. The ordinary triples follow consecutive addresses. In the diagonal partition each triple is obtained by taking every fourth address. The curves and chords in the diagrams encode membership only.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.485\linewidth}
\centering
\begin{tikzpicture}[x=.66cm,y=.66cm,font=\small]
\definecolor{ClockA}{HTML}{007C82}
\definecolor{ClockB}{HTML}{9E501B}
\definecolor{ClockC}{HTML}{6746A2}
\definecolor{ClockD}{HTML}{246145}
\draw[black!20] (0,0) circle (2.66);
\foreach \i/\col in {0/ClockA,1/ClockB,2/ClockC,3/ClockD}{
 \draw[\col,line width=2.3pt] ({90*\i-13}:2.5) arc[start angle={90*\i-13},end angle={90*\i+73},radius=2.5];
 \node[text=\col,fill=\col!9,circle,inner sep=2pt] at ({90*\i+30}:1.70) {$T_{\i}$};
}
\foreach \r in {0,...,11}{
 \pgfmathtruncatemacro{\el}{4+\r}
 \pgfmathtruncatemacro{\ro}{floor(\r/3)}
 \ifcase\ro\def\co{ClockA}\or\def\co{ClockB}\or\def\co{ClockC}\or\def\co{ClockD}\fi
 \fill[\co] ({30*\r}:2.66) circle (1.7pt);
 \node[text=\co] at ({30*\r}:3.02) {$e_{\el}$};
}
\node[font=\scriptsize,text=ClockA,above] at (3.03,0.24) {$0^\circ$};
\end{tikzpicture}
\caption{Ordinary triples: each colored arc joins three consecutive addresses.}
\label{fig:clock:ordinary-rim}
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}
\centering
\begin{tikzpicture}[x=.66cm,y=.66cm,font=\small]
\definecolor{ClockA}{HTML}{007C82}
\definecolor{ClockB}{HTML}{9E501B}
\definecolor{ClockC}{HTML}{6746A2}
\definecolor{ClockD}{HTML}{246145}
\draw[black!20] (0,0) circle (2.66);
\foreach \i/\col in {0/ClockA,1/ClockB,2/ClockC,3/ClockD}{
 \draw[\col,line width=.72pt] ({30*\i}:2.66)--({30*\i+120}:2.66)--({30*\i+240}:2.66)--cycle;
}
\foreach \r in {0,...,11}{
 \pgfmathtruncatemacro{\el}{4+\r}
 \pgfmathtruncatemacro{\re}{mod(\r,4)}
 \ifcase\re\def\co{ClockA}\or\def\co{ClockB}\or\def\co{ClockC}\or\def\co{ClockD}\fi
 \fill[\co] ({30*\r}:2.66) circle (1.7pt);
 \node[text=\co] at ({30*\r}:3.02) {$e_{\el}$};
}
\node[font=\scriptsize,text=ClockA,above] at (3.03,0.24) {$0^\circ$};
\node[font=\scriptsize,fill=white,align=center] at (0,0) {Four marks apart\\$120^\circ$};
\end{tikzpicture}
\caption{Diagonal triples: each triangle joins addresses four marks apart. Chord crossings have no algebraic meaning.}
\label{fig:clock:diagonal-rim}
\end{minipage}
\end{figure}

\begin{theorem}[Chinese remainder coordinates and the two tick charts]
\label{thm:clock:partition:crt}
The map from a rim address \(r\) to its root--diagonal
residues is bijective:
\begin{equation}
 (u,t)=([r]_3,[r]_4),\qquad
 r=[4u+9t]_{12},\qquad
 U:(u,t)\longmapsto(u+1,t+1).
 \label{eq:clock:partition:crt}
\end{equation}
The two coordinate periods are three and four, with
joint period twelve. In contrast the ordinary chart
\(r=3m+u\), \(0\leq u\leq2\), has a carry at \(u=2\).
This reconstructs the clock's address organization but
does not derive any extra physical coordinate.
The exact proof is given by
\hyperref[der:clock:partition:crt]{the inverse congruence
(Eq.~\ref*{der:clock:partition:crt})},
\hyperref[der:clock:partition:unique]{uniqueness
(Eq.~\ref*{der:clock:partition:unique})},
\hyperref[der:clock:partition:carry]{the carry rule
(Eq.~\ref*{der:clock:partition:carry})},
\hyperref[der:clock:partition:tick]{the simultaneous tick
(Eq.~\ref*{der:clock:partition:tick})}, and
\hyperref[der:clock:partition:periods]{the return orders
(Eq.~\ref*{der:clock:partition:periods})}.
\end{theorem}

\begin{theorem}[Exact incidence and the four-by-four design]
\label{thm:clock:partition:incidence}
Every root fibre meets every ordinary or diagonal triple
in exactly one element. The ordinary--diagonal incidence
matrix \(B_{\rm od}\), with rows \(m\) and columns \(t\),
has precisely one zero in each row and column and satisfies
\begin{equation}
 B_{\rm od}=
 \begin{pmatrix}
 1&1&1&0\\
 1&1&0&1\\
 1&0&1&1\\
 0&1&1&1
 \end{pmatrix},\qquad
 B_{\rm od}^{\mathsf T}B_{\rm od}
 =I_4+2\mathbf1_4\mathbf1_4^{\mathsf T},\qquad
 \det B_{\rm od}=-3 .
 \label{eq:clock:partition:incidence}
\end{equation}
It is the familiar symmetric \(2\text{-}(4,3,2)\)
combinatorial design, in a distinguished arrangement
fixed by the cyclic address labeling.
The exact inverse is also determined, but matrix
invertibility must not be confused with equality
of the underlying four-dimensional coefficient subspaces.
See
\hyperref[der:clock:incidence:fibre-ordinary]{root--ordinary
(Eq.~\ref*{der:clock:incidence:fibre-ordinary})},
\hyperref[der:clock:incidence:fibre-diagonal]{root--diagonal
(Eq.~\ref*{der:clock:incidence:fibre-diagonal})},
\hyperref[der:clock:incidence:missing]{missing incidence
(Eq.~\ref*{der:clock:incidence:missing})},
\hyperref[der:clock:incidence:matrix]{matrix identity
(Eq.~\ref*{der:clock:incidence:matrix})},
\hyperref[der:clock:incidence:gram]{Gram identity
(Eq.~\ref*{der:clock:incidence:gram})},
\hyperref[der:clock:incidence:inverse]{inverse and determinant
(Eq.~\ref*{der:clock:incidence:inverse})}, and
\hyperref[der:clock:incidence:design]{design counts
(Eq.~\ref*{der:clock:incidence:design})}.
\end{theorem}

For the following comparisons let \(s_m^{\rm ord}\)
and \(s_u^{\rm fib}\) denote the respective sums of the
members of \(T_m\) and \(\mathrm{Fib}_u\). All scalar
products and transpose symbols in this subsection refer
only to the canonical coefficient inner product on \(R\).
Set \(P_{\rm ord}\) and \(\Pi_4\) to be the orthogonal
coefficient-space projectors onto the spans of these sums.
The diagonal-sum projector remains
\(\Pi_3=(I+U^4+U^8)/3\).

\begin{theorem}[A one-dimensional intersection and three equal angles]
\label{thm:clock:partition:angles}
The ordinary and diagonal sum subspaces are each
four-dimensional. They intersect on precisely the
uniform vector \(v_{\rm const}=\sum_{r=0}^{11}e_{4+r}\).
The cosines of their four principal angles are
\[
 1,\qquad\tfrac13,\qquad\tfrac13,\qquad\tfrac13 .
\]
Consequently the joint span has dimension seven,
its orthogonal complement has dimension five, and
\begin{equation}
 \operatorname{tr}(P_{\rm ord}\Pi_3)=\tfrac43,\qquad
 [P_{\rm ord},\Pi_3]\ne0 .
 \label{eq:clock:partition:angle-obstruction}
\end{equation}
The coefficient geometry is \emph{not} a physical
spacetime metric or a projection selecting a
substitute for the full rim. Its derivation consists of
\hyperref[der:clock:geometry:orthonormal]{orthonormal coefficient bases
(Eq.~\ref*{der:clock:geometry:orthonormal})},
\hyperref[der:clock:geometry:overlap]{overlap matrix
(Eq.~\ref*{der:clock:geometry:overlap})},
\hyperref[der:clock:geometry:spectrum]{principal-angle spectrum
(Eq.~\ref*{der:clock:geometry:spectrum})},
\hyperref[der:clock:geometry:intersection]{intersection and complement
(Eq.~\ref*{der:clock:geometry:intersection})}, and
\hyperref[der:clock:geometry:commutator]{noncommutation witness
(Eq.~\ref*{der:clock:geometry:commutator})}.
\end{theorem}

\begin{theorem}[The root-fibre average retains one common mode]
\label{thm:clock:partition:root-average}
The root-fibre average and the uniform-mode average
are exact polynomials in the clock:
\begin{equation}
 \Pi_4=\tfrac14(I+U^3+U^6+U^9),
 \quad \operatorname{rank}\Pi_4=3,\quad
 \Pi_4\Pi_3=\Pi_3\Pi_4
 =\Pi_4P_{\rm ord}=P_{\rm ord}\Pi_4
 =\tfrac1{12}\sum_{k=0}^{11}U^k .
 \label{eq:clock:partition:root-average}
\end{equation}
The product is a rank-one averaging map, not
annihilation or identification of the remaining
eleven coefficient directions. The full proof is
\hyperref[der:clock:root:fibre-mean]{root-fibre average
(Eq.~\ref*{der:clock:root:fibre-mean})},
\hyperref[der:clock:root:diag-mean]{root--diagonal product
(Eq.~\ref*{der:clock:root:diag-mean})},
\hyperref[der:clock:root:ordinary-mean]{root--ordinary product
(Eq.~\ref*{der:clock:root:ordinary-mean})}, and
\hyperref[der:clock:root:common-vector]{uniform rank-one operator
(Eq.~\ref*{der:clock:root:common-vector})}.
\end{theorem}

\begin{proposition}[Exact support capacities and their limits]
\label{thm:clock:partition:support-ranks}
The span of \(k\) distinct ordinary triples has
dimension \(3k\) for \(k=1,2,3,4\); their successive
capacities are \(3,6,9,12\). In particular a rank-nine
ordinary carrier omits exactly one independent triple.
It is not automatically the rank-nine carrier made
from three \emph{diagonal} triples, nor a faithful
measurement of an arbitrary vector in the full rim.
Proof:
\hyperref[der:clock:rank:ordinary]{ordinary support ranks
(Eq.~\ref*{der:clock:rank:ordinary})} and
\hyperref[der:clock:rank:nine]{nine-versus-twelve obstruction
(Eq.~\ref*{der:clock:rank:nine})}.
\end{proposition}

\subsection{Moving arm frames and the signed two-phase clock reader}
\label{sec:clock:arm:frames}

Keep the full algebraic decomposition
\(V_{17}=C\oplus F\oplus R\) and the raw rule
\(e_{16}^2=e_0\). The following frames are
\emph{linear coefficient identifications}, not
homomorphisms of the raw nonassociative product.
Let \(C_{\rm arm}:F\to F\) cycle
\(e_1\mapsto e_2\mapsto e_3\mapsto e_1\).
For \(a\in\{0,1,2\}\) and integer \(n\), define
\(\mathcal J_n e_{a+1}=e_{4+[n+4a]_{12}}\).
A transpose of such a frame is always taken
with the fixed coefficient inner products.

\paragraph{Return of the set and of its markings.}
At phase zero the ordered arm targets are $(e_4,e_8,e_{12})$.
One tick gives $(e_5,e_9,e_{13})$. At four ticks the original diagonal triple has returned as a set, but the ordered targets are $(e_8,e_{12},e_4)$. After twelve ticks the three marked arms again point to their original targets.

\begin{theorem}[Twelve marked frames and the four-stage twist]
\label{thm:clock:arm:frame}
Every \(\mathcal J_n\) is an isometric inclusion,
and its marked support is the diagonal triple
with residue \([n]_4\). The exact relations are
\begin{equation}
\mathcal J_n^{\mathsf T}\mathcal J_n=I_F,\quad
U\mathcal J_n=\mathcal J_{n+1},\quad
\mathcal J_{n+4}=\mathcal J_n C_{\rm arm},\quad
\mathcal J_{n+12}=\mathcal J_n .
\label{eq:clock:arm:frame}
\end{equation}
Four ticks restore the unmarked diagonal set,
not the ordering of the three marked arm
coefficients. The full marked return is twelve.
A fixed reference ray uses \(\mathcal J_{-n}\)
for the inverse address chart without reversing
the prescribed successor.
Complete derivations:
\hyperref[der:clock:arm:frame-orthogonality]{isometry
(Eq.~\ref*{der:clock:arm:frame-orthogonality})},
\hyperref[der:clock:arm:frame-twist]{four-tick twist
(Eq.~\ref*{der:clock:arm:frame-twist})}, and
\hyperref[der:clock:arm:frame-period]{marked return
(Eq.~\ref*{der:clock:arm:frame-period})}.
\end{theorem}

Define a signed antipodal reader on the rim
coefficient column \(x=(x_0,\ldots,x_{11})^{\mathsf T}\)
by \(X_0x=(x_0-x_6,x_4-x_{10},x_8-x_2)^{\mathsf T}\).
This is a coordinate-difference reader only:
it neither changes raw products nor removes
the complementary half-period carrier.

\begin{theorem}[Antipodal reading and the signed three-step return]
\label{thm:clock:arm:signed-reader}
Let \(S=-C_{\rm arm}^{-1}\) be expressed
in the ordered arm-coefficient basis. Then
\begin{equation}
 S=\begin{pmatrix}0&-1&0\\0&0&-1\\-1&0&0\end{pmatrix},
 \quad X_0U^2=SX_0,\quad
 S^3=-I_3,\quad S^6=I_3,\quad
 X_n:=X_0U^{-n},\quad X_{n+1}U=X_n .
\label{eq:clock:arm:signed-reader}
\end{equation}
The signed return is a six-step coefficient
action even though the rim address clock
returns after twelve steps. The identity
\(S^3=-I\) is not a negative value for
a zero raw window.
Proof:
\hyperref[der:clock:arm:reader-coordinates]{coordinate rows
(Eq.~\ref*{der:clock:arm:reader-coordinates})},
\hyperref[der:clock:arm:reader-intertwining]{intertwining
(Eq.~\ref*{der:clock:arm:reader-intertwining})}, and
\hyperref[der:clock:arm:reader-moving]{moving chart
(Eq.~\ref*{der:clock:arm:reader-moving})}.
\end{theorem}

\begin{theorem}[Exact two-phase reconstruction of the negative carrier]
\label{thm:clock:arm:two-read}
Set
\(Y=(X_0^{\mathsf T},(X_0U^3)^{\mathsf T})^{\mathsf T}\)
as a six-by-twelve coefficient matrix, and
\(\iota=Y^{\mathsf T}/2\). Then
\begin{equation}
 YY^{\mathsf T}=2I_6,\qquad
 Y^{\mathsf T}Y=I_{12}-U^6,\qquad
 \iota Y=\tfrac12(I_{12}-U^6),\quad Y\iota=I_6 .
\label{eq:clock:arm:two-read}
\end{equation}
Thus \(Y:\ker(U^6+I)\to\mathbb R^6\)
is a linear isomorphism with inverse \(\iota\).
On the complementary six-dimensional
\(\ker(U^6-I)\), the reader vanishes; it
cannot reconstruct an arbitrary twelve-
coordinate rim vector from these six reads.
Proof:
\hyperref[der:clock:arm:reader-gram]{row Gram
(Eq.~\ref*{der:clock:arm:reader-gram})},
\hyperref[der:clock:arm:reader-projection]{column Gram
(Eq.~\ref*{der:clock:arm:reader-projection})}, and
\hyperref[der:clock:arm:reader-inverse]{exact reconstruction
(Eq.~\ref*{der:clock:arm:reader-inverse})}.
\end{theorem}

\begin{proposition}[Signed arm--diagonal nonhomomorphism]
\label{thm:clock:arm:raw-obstruction}
For each positively cyclic pair \((a,b)\) of
arm labels \((1,2),(2,3),(3,1)\),
\begin{equation}
 e_ae_b-(\mathcal J_ne_a)(\mathcal J_ne_b)
 =-\bigl(1+(-1)^n\bigr)p_- .
\label{eq:clock:arm:raw-obstruction}
\end{equation}
Although the squares of the two individual
anchor outputs agree, reversing the arm order
changes the arm product's sign and does not
change the diagonal product. Consequently
there is no injective linear multiplicative map from the
closed arm--anchor algebra \(C\oplus F\) into \(V_{17}\)
whose restriction to \(F\) is \(\mathcal J_n\). Indeed, such a map
would send \(e_{16}\) and \(-e_{16}\) to the same product,
since the two diagonal images commute.
Proof:
\hyperref[der:clock:arm:product-forward]{forward comparison
(Eq.~\ref*{der:clock:arm:product-forward})} and
\hyperref[der:clock:arm:product-reverse]{reverse counterexample
(Eq.~\ref*{der:clock:arm:product-reverse})}.
\end{proposition}

\begin{proposition}[A typed moving linear covariance, not event selection]
\label{thm:clock:arm:moving-intertwiner}
Put \(G_F=\operatorname{diag}(S,S)\).
The exact identities \(YU^2=G_FY\) and
\(U^2\iota=\iota G_F\) hold on the
declared carriers. If a six-dimensional
linear operator \(W_0\) is \emph{chosen},
then \(W_n=G_F^nW_0G_F^{-n}\) induces
\(T_n=\iota W_nY\) on \(\ker(U^6+I)\),
with
\begin{equation}
 U^2T_n=T_{n+1}U^2 .
\label{eq:clock:arm:moving-intertwiner}
\end{equation}
This identity determines transport
\emph{given} \(W_0\), not which
operator or future branch is selected.
Proof:
\hyperref[der:clock:arm:two-read-covariance]{two-read covariance
(Eq.~\ref*{der:clock:arm:two-read-covariance})} and
\hyperref[der:clock:arm:moving-covariance]{induced covariance
(Eq.~\ref*{der:clock:arm:moving-covariance})}.
\end{proposition}

\subsection{Circular acceptance windows and the forbidden graph}
\label{sec:clock:window:acceptance}

For two original rim addresses let
\(d=[s-r]_{12}\) be the directed displacement
and \(\Delta(r,s)=\min(d,12-d)\) their
undirected circular separation. These
are address predicates, not multiplication
of the indices themselves. The raw product
has twelve diagonal squares and is supported
on distinct windows \(1\le\Delta\le4\).
The two forbidden strata \(\Delta=5,6\)
are kept separate: their zero products
remain genuine statements about the
original seventeen-dimensional algebra.

\begin{theorem}[Complete ordered and unordered window census]
\label{thm:clock:window:census}
For \(\Delta=0,1,\ldots,6\), the number
of \emph{ordered} rim input pairs is
\begin{equation}
 (N_0,\ldots,N_6)=(12,24,24,24,24,24,12),\quad
 N_{\rm allowed}=108,\quad
 N_{\rm forbidden}=36 .
\label{eq:clock:window:census}
\end{equation}
The allowed count includes the twelve
nonzero squares, which all equal \(-e_0\);
it does \emph{not} count twelve new
off-diagonal bonds. Among distinct
unordered pairs there are exactly
48 admitted and 18 forbidden pairs.
Proof:
\hyperref[der:clock:window:directed]{directed separation
(Eq.~\ref*{der:clock:window:directed})},
\hyperref[der:clock:window:ordered]{ordered count
(Eq.~\ref*{der:clock:window:ordered})}, and
\hyperref[der:clock:window:unordered]{unordered count
(Eq.~\ref*{der:clock:window:unordered})}.
\end{theorem}

\begin{theorem}[Arithmetic of the fixed-separation graphs]
\label{thm:clock:window:components}
For \(1\le k\le6\), let \(\mathcal G_k\)
be the \emph{undirected} graph on the twelve
addresses with edges \(\{r,[r+k]_{12}\}\).
Then
\begin{equation}
 \#\operatorname{components}(\mathcal G_k)
 =\gcd(k,12),\qquad
 |\operatorname{component}|=\frac{12}{\gcd(k,12)} .
\label{eq:clock:window:components}
\end{equation}
In particular step four gives four
triangular cycles, step three gives
three quadrilaterals, step five gives
one twelve-cycle, and the antipodal
step six gives six distinct unoriented
edges. These graph cycles do not
supply filled simplicial faces.
Proof:
\hyperref[der:clock:window:coset]{coset action
(Eq.~\ref*{der:clock:window:coset})},
\hyperref[der:clock:window:component-table]{component table
(Eq.~\ref*{der:clock:window:component-table})}, and
\hyperref[der:clock:window:edge-count]{undirected edge count
(Eq.~\ref*{der:clock:window:edge-count})}.
\end{theorem}

\begin{proposition}[The exact accepted--forbidden partition]
\label{thm:clock:window:complement}
The eight distinct admitted neighbours
of any rim address and its three
forbidden neighbours partition the
other eleven addresses. Their simple
undirected graphs are complements
inside \(K_{12}\). Consequently
\begin{equation}
  \deg\mathcal G_{\rm adm}=8,\quad
  \deg\mathcal G_{\rm forb}=3,\quad
  |\mathcal E_{\le4}|=48,\quad
  |\mathcal E_{5,6}|=18,\quad
  48+18=\binom{12}{2}=66 .
\label{eq:clock:window:complement}
\end{equation}
At each source address the forbidden
antipode is the unique member of its
three-element forbidden neighbourhood
whose raw products with both other
members are \emph{antisymmetric}.
This distinction does not promote
either forbidden product to nonzero.
Proof:
\hyperref[der:clock:window:neighbor-sets]{neighbour partition
(Eq.~\ref*{der:clock:window:neighbor-sets})},
\hyperref[der:clock:window:global-complement]{global complement
(Eq.~\ref*{der:clock:window:global-complement})}, and
\hyperref[der:clock:window:antipode]{signed antipode witness
(Eq.~\ref*{der:clock:window:antipode})}.
\end{proposition}

\begin{theorem}[Support covariance does not imply product covariance]
\label{thm:clock:window:translation}
A simultaneous address shift keeps
the directed displacement and
the acceptance predicate unchanged:
\begin{equation}
 [s+n-(r+n)]_{12}=[s-r]_{12},\qquad
 \Delta([r+n]_{12},[s+n]_{12})=\Delta(r,s) .
 \label{eq:clock:window:translation}
\end{equation}
Nevertheless one tick exchanges the
two nonzero anchor output labels
on distinct allowed pairs, whereas
two ticks act by a raw algebra
automorphism. This is why the
zero pattern alone cannot replace
the four signed channels. The
complete derivation is
\hyperref[der:clock:window:translation]{translation and output
(Eq.~\ref*{der:clock:window:translation})}.
\end{theorem}

The step-five and antipodal
step-six forbidden edges were
distinguished by \emph{different
four-cycle counts} in the
preceding clock reconstruction.
A step-five edge has one simple
four-cycle and a step-six edge
has two; walking five step-five
edges recovers the undirected
nearest-neighbour relation since
\(5^2\equiv1\pmod{12}\).
That argument recovers adjacency,
not orientation. Orientation
requires the original signed
raw product.

\subsection{Four signed channels, pair orbits and parity-labelled quartets}
\label{sec:clock:channels:signed}

The original signed multiplication must retain
four pieces of information separately:
the source addresses, the admission window,
the ordered sign, and the anchor output label.
A one-tick clock movement preserves the first
two relations up to index translation but
\emph{need not preserve the raw product}.
Throughout, \(e_{16}^2=e_0\) and
\(p_\pm=(e_0\pm e_{16})/2\); the additive
zero remains \(0_V\).

\begin{definition}[The four nonzero distinct-pair lanes]
\label{def:clock:channels:four}
For distinct admitted addresses put
\(d=[s-r]_{12}\) and \(c=[r+s]_4\).
Define \(a_c=e_0\) for \(c=0,1\)
and \(a_c=e_{16}\) for \(c=2,3\).
The raw signed output is
\begin{equation}
 e_{4+r}e_{4+s}=\sigma(d)a_c,\qquad
 \sigma(d)=
 \begin{cases}
 +1,&d\in\{1,2,3,4,8,10\},\\
 -1,&d\in\{9,11\}.
 \end{cases}
 \label{eq:clock:channels:law}
\end{equation}
These four lanes apply \emph{only} to
distinct admitted products. Every
rim square is \(-e_0\); the
forbidden displacements \(5,6,7\)
remain zero. Complete derivation:
\hyperref[der:clock:channels:admitted]{admitted displacement
(Eq.~\ref*{der:clock:channels:admitted})},
\hyperref[der:clock:channels:anchor]{anchor switch
(Eq.~\ref*{der:clock:channels:anchor})}, and
\hyperref[der:clock:channels:exceptions]{square and zero exceptions
(Eq.~\ref*{der:clock:channels:exceptions})}.
\end{definition}

\begin{theorem}[Channel census, reversal and one-tick exchange]
\label{thm:clock:channels:census}
Each of the four channels has 24
distinct admitted \emph{ordered} inputs,
corresponding to 12 distinct unordered
admitted edges. Reversal of an
ordered pair is symmetric for
even \(c\) and antisymmetric for
odd \(c\). A simultaneous one-tick
translation preserves \(\sigma\)
and circular separation while
interchanging \(0\leftrightarrow2\)
and \(1\leftrightarrow3\):
\begin{equation}
 c([r+1]_{12},[s+1]_{12})=[c+2]_4,\qquad
 a_{[c+2]_4}=e_{16}a_c,\qquad
 \sigma([12-d]_{12})=(-1)^c\sigma(d).
\label{eq:clock:channels:covariance}
\end{equation}
No forbidden window becomes nonzero
under translation; the full binary
raw product is invariant under
two ticks, not under one.
Proof:
\hyperref[der:clock:channels:count]{four-lane count
(Eq.~\ref*{der:clock:channels:count})},
\hyperref[der:clock:channels:reverse]{reversal
(Eq.~\ref*{der:clock:channels:reverse})}, and
\hyperref[der:clock:channels:tick]{one-tick action
(Eq.~\ref*{der:clock:channels:tick})}.
\end{theorem}

\begin{theorem}[Complete even-tick orbit classification]
\label{thm:clock:channels:orbits}
Under the simultaneous two-tick
action on the full \(12\times12\)
ordered rim input domain, each orbit
contains six elements. The pair
invariants \((d,c)\) classify these
orbits exactly; there are
\begin{equation}
\begin{gathered}
18\ \text{admitted ordered orbits}
 \quad(108\ \text{pairs, including squares}),\qquad
 \\
6\ \text{forbidden ordered orbits}
 \quad(36\ \text{pairs}).
\end{gathered}
\label{eq:clock:channels:orbits}
\end{equation}
The admitted set has eight
distinct-pair displacements and
one diagonal displacement.
This must not be mistaken for
18 physically different times.
Proof:
\hyperref[der:clock:channels:orbit-invariants]{pair invariants
(Eq.~\ref*{der:clock:channels:orbit-invariants})},
\hyperref[der:clock:channels:orbit-length]{orbit length
(Eq.~\ref*{der:clock:channels:orbit-length})}, and
\hyperref[der:clock:channels:orbit-census]{orbit census
(Eq.~\ref*{der:clock:channels:orbit-census})}.
\end{theorem}

\begin{proposition}[Three parity-labelled quartets are not spectral slices]
\label{thm:clock:channels:quartets}
Let \(j=r+1\in\{1,\ldots,12\}\) be
only an auxiliary label for the
existing rim basis addresses.
The partition into odd nonmultiples
of three, even nonmultiples of
three, and multiples of three is
\begin{equation}
 \mathcal I_1=\{1,5,7,11\},\qquad
 \mathcal I_2=\{2,4,8,10\},\qquad
 \mathcal I_{3}=\{3,6,9,12\}.
\label{eq:clock:channels:quartets}
\end{equation}
A translation by three exchanges
the first two sets and preserves
the third \emph{as a set}. The
translation subgroup preserving
this three-set partition is
\(\{0,3,6,9\}\) modulo twelve.
These three equal-size address
groups are neither the clock's
\(3+3+6\) real spectral slices
nor the three stages of an event.
Proof:
\hyperref[der:clock:channels:quartet-partition]{partition
(Eq.~\ref*{der:clock:channels:quartet-partition})} and
\hyperref[der:clock:channels:quartet-stabilizer]{stabilizer
(Eq.~\ref*{der:clock:channels:quartet-stabilizer})}.
\end{proposition}

A four-lane source classification
does not by itself select any
future branch, Einstein metric,
quantum amplitude or gauge charge.
Those require separate typed
bridges and independent proofs.

\subsection{Transported multiplication and the rank-one clock defect}
\label{sec:clock:transported-product}

Let \(\mu(x,y)=xy\) denote the \emph{original} signed
bilinear multiplication, with \(e_{16}^2=e_0\).
The coefficient clock \(U\) fixes the anchor
plane and the arms and cyclically translates the
twelve rim addresses. It is not left
multiplication by \(e_{16}\).

\begin{theorem}[Exact even-translation symmetry and odd obstruction]
\label{thm:clock:transport:parity}
On the entire real seventeen-dimensional algebra,
\begin{equation}
 \mu(U^{2m}x,U^{2m}y)=U^{2m}\mu(x,y)
 \quad (m\in\mathbb Z),\qquad
 U^{2m+1}\notin\operatorname{Aut}(\mu),\quad
 U^{2m+1}\notin\operatorname{AntiAut}(\mu).
 \label{eq:clock:transport:parity}
\end{equation}
Exactly \(96\) of the \(289\) ordered basis
products fail the one-tick multiplicativity
identity. Their nonzero defect values are
\(\pm2p_-\); no square or forbidden raw
binary product fails.
The entire basis-type proof, including
the odd anti-automorphism counterexample,
is at
\hyperref[der:clock:transport:raw-counterexample]{the signed
counterexample (Eq.~\ref*{der:clock:transport:raw-counterexample})}
and
\hyperref[der:clock:transport:96-count]{the exhaustive defect
count (Eq.~\ref*{der:clock:transport:96-count})}.
\end{theorem}

\begin{theorem}[Two transported tensors and a rank-one defect]
\label{thm:clock:transport:two-tensors}
Introduce the pulled-forward products
\(\mu_n(x,y)=U^n\mu(U^{-n}x,U^{-n}y)\)
and \(\delta=\mu_1-\mu_0\).
For distinct admitted rim addresses
with \(d=[s-r]_{12}\), \(c=[r+s]_4\),
and the raw sign \(\sigma(d)\),
\begin{equation}
 \mu_{n+2}=\mu_n,\quad
 U\mu_n(x,y)=\mu_{n+1}(Ux,Uy),\quad
 \delta(e_{4+r},e_{4+s})
 =-2\sigma(d)(-1)^{\lfloor c/2\rfloor}p_- .
 \label{eq:clock:transport:tensors}
\end{equation}
The defect vanishes on every other type of
ordered basis pair, and its bilinear image
is precisely \(\mathbb Rp_-\).
The even and odd combinations
\(\mu_{\rm even}=(\mu_0+\mu_1)/2\),
\(\mu_{\rm odd}=(\mu_0-\mu_1)/2\)
are respectively invariant and negated
by one clock pullback; they are
\emph{not} asserted to be independent
raw algebra laws. Proof:
\hyperref[der:clock:transport:period]{period and covariance
(Eq.~\ref*{der:clock:transport:period})};
\hyperref[der:clock:transport:delta]{explicit rank-one formula
(Eq.~\ref*{der:clock:transport:delta})};
\hyperref[der:clock:transport:evenodd]{tensor exchange
(Eq.~\ref*{der:clock:transport:evenodd})}.
\end{theorem}

\begin{theorem}[Double-defect insertions and exact associator variation]
\label{thm:clock:transport:associator}
With left-nested associator
\(\operatorname{As}_\nu(x,y,z)
=\nu(\nu(x,y),z)-\nu(x,\nu(y,z))\),
the transported defect obeys
\begin{equation}
 \delta(\delta(x,y),z)=
 \delta(x,\delta(y,z))=0_V,\qquad
 \operatorname{As}_{\mu_1}-\operatorname{As}_{\mu_0}
 \in\mathbb Rp_- .
 \label{eq:clock:transport:associator}
\end{equation}
Of the \(17^3\) ordered basis triples,
exactly \(192\) have nonzero
associator \emph{variation}, each
equal to \(\pm4p_-\).
This count concerns the difference
of associators, not the number of
nonzero associators of the raw algebra.
Proof:
\hyperref[der:clock:transport:double-insert]{insertion
(Eq.~\ref*{der:clock:transport:double-insert})};
\hyperref[der:clock:transport:assoc-outer]{outer anchor
cases (Eq.~\ref*{der:clock:transport:assoc-outer})};
\hyperref[der:clock:transport:assoc-census]{complete
case count (Eq.~\ref*{der:clock:transport:assoc-census})}.
\end{theorem}

\begin{proposition}[Precisely what the one-tick quotient loses]
\label{thm:clock:transport:ideal}
The line \(\mathbb Rp_-\) is a two-sided
ideal. The induced operator on the
sixteen-dimensional quotient
\(V_{17}/\mathbb Rp_-\) is a
multiplicative one-tick automorphism,
because the clock defect lies
in the identified line:
\begin{equation}
 p_-e_j=e_jp_-=0_V\ (1\le j\le15),
 \qquad e_{16}p_-=-p_-,\qquad
 \bar\mu(\bar U\bar x,\bar U\bar y)
 =\bar U\bar\mu(\bar x,\bar y).
 \label{eq:clock:transport:quotient}
\end{equation}
This quotient deliberately identifies
the two anchor directions and is
therefore \emph{not} a faithful
replacement for the original algebra.
Proof:
\hyperref[der:clock:transport:ideal]{ideal multiplication
(Eq.~\ref*{der:clock:transport:ideal})};
\hyperref[der:clock:transport:quotient]{induced symmetry
(Eq.~\ref*{der:clock:transport:quotient})}.
\end{proposition}

\subsection{The cyclic clock spectrum and exact-order carriers}
\label{sec:clock:finite-spectrum}

Let \(R=\operatorname{span}_{\mathbb R}
\{e_4,\ldots,e_{15}\}\) be the twelve-dimensional
rim coefficient space with its original ordered basis.
The clock is the shift \(Ue_{4+r}=e_{4+[r+1]_{12}}\);
the anchor multiplication, including
\(e_{16}^2=e_0\), remains a \emph{different operation}.

\begin{theorem}[A single twelve-cycle and its full-carrier extension]
\label{thm:clock:spectrum:cyclic}
The twelve rim columns form a permutation
matrix of exact order twelve and odd sign:
\begin{equation}
 U_{rs}=\delta_{r,[s+1]_{12}},\quad
 U^{\mathsf T}=U^{-1},\quad U^{12}=I_R,\quad
 \det_RU=-1,\quad
 m_{U|R}(z)=\chi_{U|R}(z)=z^{12}-1 .
 \label{eq:clock:spectrum:cyclic}
\end{equation}
On the full seventeen-dimensional algebra,
where \(U\) fixes \(e_0,e_1,e_2,e_3,e_{16}\),
the characteristic polynomial is
\((z-1)^5(z^{12}-1)\), while the minimal
polynomial remains \(z^{12}-1\).
Proof:
\hyperref[der:clock:spectrum:cycle]{basis permutation
(Eq.~\ref*{der:clock:spectrum:cycle})};
\hyperref[der:clock:spectrum:polynomials]{minimal and characteristic
polynomials (Eq.~\ref*{der:clock:spectrum:polynomials})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:clock:fourier}
\textbf{Fourier diagonalization and cyclotomic factors}\par On the complexified twelve-address carrier, \(U\psi_k=\zeta^k\psi_k\) with \(\zeta=e^{2\pi i/12}\). The spectral polynomial is \(z^{12}-1=\prod_{d\mid12}\varphi_d(z)\).
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:spectrum:eigenvectors]{Eq.~\ref*{der:clock:spectrum:eigenvectors}}; \hyperref[der:clock:spectrum:orthogonal]{Eq.~\ref*{der:clock:spectrum:orthogonal}}; \hyperref[der:clock:spectrum:cyclotomic]{Eq.~\ref*{der:clock:spectrum:cyclotomic}}.
\end{equationcard}

\begin{theorem}[A complete Fourier basis and primitive factors]
\label{thm:clock:spectrum:fourier}
Let \(\zeta=\exp(2\pi i/12)\).
In the complexification \(R_\mathbb C\),
\begin{equation}
 \psi_k=\frac1{\sqrt{12}}\sum_{r=0}^{11}
 \zeta^{-kr}e_{4+r},\quad
 U\psi_k=\zeta^k\psi_k,\quad
 \langle\psi_j,\psi_k\rangle=\delta_{jk},\quad
 z^{12}-1=\prod_{d\mid12}\varphi_d(z).
 \label{eq:clock:spectrum:fourier}
\end{equation}
Here \(\varphi_d\) is the ordinary
monic cyclotomic polynomial; the six
distinct factors for \(d=1,2,3,4,6,12\)
are respectively
\(z-1,z+1,z^2+z+1,z^2+1,z^2-z+1,
z^4-z^2+1\).
This is a specialization of the classical
cyclotomic factorization to a carrier
constructed by the clock; it is not a
derivation of all number theory.
Proof:
\hyperref[der:clock:spectrum:eigenvectors]{eigenvectors
(Eq.~\ref*{der:clock:spectrum:eigenvectors})};
\hyperref[der:clock:spectrum:orthogonal]{orthogonality
(Eq.~\ref*{der:clock:spectrum:orthogonal})};
\hyperref[der:clock:spectrum:cyclotomic]{factorization
(Eq.~\ref*{der:clock:spectrum:cyclotomic})}.
\end{theorem}

\begin{theorem}[Five oriented real rotation planes]
\label{thm:clock:spectrum:real}
There are two real clock eigenlines, of
eigenvalues \(+1\) and \(-1\), and
five mutually orthogonal invariant
real planes \(R_k\), \(1\le k\le5\),
of spectral angles \(\theta_k=k\pi/6\).
For \(P_k=\frac1{12}\sum_{j=0}^{11}
\zeta^{-kj}U^j\), set
\(Q_k=P_k+P_{12-k}\), the real
orthogonal rank-two projector:
\begin{equation}
 R=R_0\oplus R_6\oplus
 \bigoplus_{k=1}^{5}R_k,\quad
 U|_{R_k}
 =\cos\theta_k\,I+\sin\theta_k\,J_k,\quad
 J_k^2=-I_{R_k}.
 \label{eq:clock:spectrum:real}
\end{equation}
No time duration or physical
Hamiltonian follows from these
finite rotation angles.
Proof:
\hyperref[der:clock:spectrum:projectors]{character projectors
(Eq.~\ref*{der:clock:spectrum:projectors})};
\hyperref[der:clock:spectrum:real-blocks]{real blocks
(Eq.~\ref*{der:clock:spectrum:real-blocks})}.
\end{theorem}

\begin{proposition}[Exact-order carrier dimensions and Euler's totient]
\label{thm:clock:spectrum:totient}
For every \(d\mid12\), the real
primitive-order subspace
\(\Phi_d=\ker\varphi_d(U|_R)\)
has dimension \(\varphi(d)\), where
\(\varphi(d)\) denotes Euler's
totient function:
\begin{equation}
 \begin{array}{c|rrrrrr}
 d&1&2&3&4&6&12\\ \hline
 \dim_{\mathbb R}\Phi_d&1&1&2&2&2&4
 \end{array},
 \qquad
 \sum_{d\mid12}\varphi(d)=12 .
 \label{eq:clock:spectrum:totient}
\end{equation}
The last identity is obtained directly
here as the complete eigenvalue census
of a cyclic permutation; no identity
at arbitrary modulus is claimed.
Proof:
\hyperref[der:clock:spectrum:orders]{primitive index census
(Eq.~\ref*{der:clock:spectrum:orders})};
\hyperref[der:clock:spectrum:sumtotient]{carrier dimension
(Eq.~\ref*{der:clock:spectrum:sumtotient})}.
\end{proposition}

\subsection{The reduced real logarithm and the rational Cayley clock}
\label{sec:clock:log-cayley}

Let \(R_k\) (\(1\le k\le5\)) be the real
clock-rotation planes of angles
\(\theta_k=k\pi/6\), with oriented
complex structures \(J_k\).
The two real eigenlines of \(U\)
have eigenvalues \(+1\) and \(-1\).
Define the ten-dimensional
invariant carrier
\(R_{10}=\bigoplus_{k=1}^5R_k\).
Neither a selected infinitesimal
operator nor a physical tick duration
is part of the raw multiplication
table \(e_{16}^2=e_0\).

\begin{theorem}[A real logarithm on ten dimensions, and a full-rim obstruction]
\label{thm:clock:log:reduced}
The skew-adjoint block operator
\begin{equation}
 A_{\log}=\bigoplus_{k=1}^{5}
   \theta_kJ_k,\quad
 \exp(A_{\log})=U|_{R_{10}},
 \qquad
 \det(U|_R)=-1
 \ \Longrightarrow\
 \nexists B\in M_{12}(\mathbb R):
 \exp B=U|_R
 \label{eq:clock:log:reduced}
\end{equation}
is a valid real logarithm on \(R_{10}\).
It is a \emph{chosen} branch:
\(\theta_k+2\pi m_k\) yields further
valid branches, \(m_k\in\mathbb Z\).
The same determinant obstruction
applies to the full seventeen-dimensional
clock.
Proof:
\hyperref[der:clock:log:exponential]{block exponentials
(Eq.~\ref*{der:clock:log:exponential})};
\hyperref[der:clock:log:det-obstruction]{real determinant
obstruction (Eq.~\ref*{der:clock:log:det-obstruction})};
\hyperref[der:clock:log:branches]{branch family
(Eq.~\ref*{der:clock:log:branches})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:clock:cayley}
\textbf{Cayley transform}\par \(A_{\rm Cay}=2(U-I)(U+I)^{-1}\) on \(R_{10}\), with \(U\) restricted to that carrier, where \(U+I\) is invertible. This rational transform is not the real logarithm.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:log:cayley-identity]{Eq.~\ref*{der:clock:log:cayley-identity}}; \hyperref[der:clock:log:cayley-modulus]{Eq.~\ref*{der:clock:log:cayley-modulus}}.
\end{equationcard}

\begin{theorem}[Rational Cayley transform and exact five-mode values]
\label{thm:clock:log:cayley}
Since the \(-1\) eigenline has
been removed, the rational transform
\begin{equation}
 A_{\rm Cay}
 =2(U|_{R_{10}}-I_{R_{10}})(U|_{R_{10}}+I_{R_{10}})^{-1},
 \quad A_{\rm Cay}^{\mathsf T}=-A_{\rm Cay},
 \quad U|_{R_{10}}=(I_{R_{10}}-A_{\rm Cay}/2)^{-1}(I_{R_{10}}+A_{\rm Cay}/2)
 \label{eq:clock:log:cayley}
\end{equation}
is defined on \(R_{10}\).
Its positive singular values,
each of multiplicity two, are
\[
 4-2\sqrt3,\quad
 \frac2{\sqrt3},\quad 2,\quad
 2\sqrt3,\quad4+2\sqrt3 .
\]
This is a finite rational
transformation of the specified
clock and \emph{not} the logarithm.
Proof:
\hyperref[der:clock:log:cayley-identity]{Cayley inverse
(Eq.~\ref*{der:clock:log:cayley-identity})};
\hyperref[der:clock:log:cayley-modulus]{skewness and
modulus (Eq.~\ref*{der:clock:log:cayley-modulus})};
\hyperref[der:clock:log:singular-values]{five exact modal
values (Eq.~\ref*{der:clock:log:singular-values})}.
\end{theorem}

\begin{proposition}[Exact determinant and trace invariants]
\label{thm:clock:log:invariants}
On this ten-dimensional carrier,
the clock selects three additional
exact invariants:
\begin{equation}
 \det(I+U|_{R_{10}})=6,\qquad
 \det A_{\rm Cay}=1024,\qquad
 \operatorname{tr}\sqrt{-A_{\log}^2}=5\pi .
 \label{eq:clock:log:invariants}
\end{equation}
These are direct spectral consequences,
not adjusted numerical matches to
external physical constants.
Proof:
\hyperref[der:clock:log:char-eval]{characteristic
evaluation (Eq.~\ref*{der:clock:log:char-eval})};
\hyperref[der:clock:log:cayley-det]{Cayley product
(Eq.~\ref*{der:clock:log:cayley-det})};
\hyperref[der:clock:log:log-trace]{logarithmic positive
trace (Eq.~\ref*{der:clock:log:log-trace})}.
\end{proposition}

\begin{theorem}[Polar decomposition of the selected logarithm]
\label{thm:clock:log:polar}
The positive operator
\(H_{\log}=\sqrt{-A_{\log}^2}\)
is invertible on \(R_{10}\).
Its normalized skew factor
\(J_{\log}=A_{\log}H_{\log}^{-1}\)
is an orthogonal complex structure:
\begin{equation}
 H_{\log}|_{R_k}=\theta_kI,\qquad
 J_{\log}^2=-I_{R_{10}},\qquad
 A_{\log}=J_{\log}H_{\log}
 =H_{\log}J_{\log}.
 \label{eq:clock:log:polar}
\end{equation}
No such assertion about
\(J_{\log}\) on the discarded
real \(-1\) eigenspace is made.
Proof:
\hyperref[der:clock:log:polar-block]{blockwise
polar decomposition (Eq.~\ref*{der:clock:log:polar-block})}.
\end{theorem}

\subsection{Quarter, half, three-quarter and integer clock powers}
\label{sec:clock:powers}

Every statement below concerns the
permutation action of \(U\)
on the \emph{twelve independent}
rim coefficients, not multiplication
by \(e_{16}\) or return of
an unwrapped event history.
For any integer \(n\), put
\(g(n)=\gcd(n,12)\) with
\(g(0)=12\) and \(B_n=I-U^n\).

\begin{theorem}[Exact orders and fixed-space ranks]
\label{thm:clock:powers:gcd}
The power \(U^n\) consists of
\(g(n)\) disjoint cycles, each
of length \(12/g(n)\):
\begin{equation}
 \operatorname{ord}(U^n)=\frac{12}{g(n)},\quad
 \dim\ker B_n=g(n),\quad
 \operatorname{rank}B_n=12-g(n).
 \label{eq:clock:powers:gcd}
\end{equation}
In particular powers
\(n=1,2,3,4,6,9,12\)
have fixed-space dimensions
\(1,2,3,4,6,3,12\),
respectively. The quarter
\(U^3\), half \(U^6\) and
three-quarter \(U^9\)
operators remain distinct.
Proof:
\hyperref[der:clock:powers:cycles]{cycle cosets
(Eq.~\ref*{der:clock:powers:cycles})};
\hyperref[der:clock:powers:ranks]{fixed ranks
(Eq.~\ref*{der:clock:powers:ranks})}.
\end{theorem}

\begin{theorem}[Exact coincidence loci for the three anchor actions]
\label{thm:clock:powers:coincidence}
Consider the three \emph{distinct}
declared actions on the rim,
\(I\), \(U\) and \(H=U^6\).
The pairwise coincidence
subspaces have dimensions
\begin{equation}
 \dim\ker(I-U)=1,\qquad
 \dim\ker(I-H)=6,\qquad
 \dim\ker(U-H)=1 .
 \label{eq:clock:powers:coincidence}
\end{equation}
Their common coincidence
subspace is the single
uniform coefficient line.
These coincidences do not
select \emph{which} action
an event applies.
Proof:
\hyperref[der:clock:powers:equalizers]{equalizer
factorization (Eq.~\ref*{der:clock:powers:equalizers})}.
\end{theorem}

\begin{theorem}[Difference identities and genuine antipodal projectors]
\label{thm:clock:powers:difference}
The clock differences obey
\begin{equation}
 B_{a+b}=B_a+U^aB_b,\qquad
 B_6=B_3(I+U^3),\quad
 B_9=-U^9B_3,\quad B_{12}=0 .
 \label{eq:clock:powers:composition}
\end{equation}
Their ranks at
\(n=3,6,9,12\) are
\(9,6,9,0\). Moreover,
\(\frac12(I-U^6)\) is a
rank-six orthogonal projector,
whereas \(\frac12(I-U)\)
is \emph{not} idempotent.
Proof:
\hyperref[der:clock:powers:composition]{difference algebra
(Eq.~\ref*{der:clock:powers:composition})};
\hyperref[der:clock:powers:projector]{projector
counterexample (Eq.~\ref*{der:clock:powers:projector})}.
\end{theorem}

\begin{proposition}[Intersections of fixed carriers]
\label{thm:clock:powers:intersection}
For all integers \(a,b\),
with \(g=\gcd(a,b,12)\),
\begin{equation}
 \ker(I-U^a)\cap\ker(I-U^b)
 =\ker(I-U^g),\qquad
 \dim\bigl(\ker B_a\cap\ker B_b\bigr)=g .
 \label{eq:clock:powers:intersection}
\end{equation}
For instance, the only
vector fixed by both
\(U^3\) and \(U^4\)
is a uniform coefficient
vector. This is a
cyclic-group compatibility
statement, not a raw
multiplicative identity.
Proof:
\hyperref[der:clock:powers:intersection]{generated subgroup
(Eq.~\ref*{der:clock:powers:intersection})}.
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:clock:smith}
\textbf{Smith normal form of clock differences}\par On the integral clock lattice, \(I-U^n\) has \(12-\gcd(n,12)\) unit invariant factors and \(\gcd(n,12)\) zeros. This is not the Smith form of raw multiplication.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:powers:smith-block]{Eq.~\ref*{der:clock:powers:smith-block}}; \hyperref[der:clock:powers:smith-full]{Eq.~\ref*{der:clock:powers:smith-full}}.
\end{equationcard}

\begin{theorem}[An integral Smith-normal-form consequence]
\label{thm:clock:powers:smith}
Relative to the original
twelve-element rim basis,
each \(B_n\) is integral.
It has no nontrivial
Smith invariant factors:
\begin{equation}
 \operatorname{SNF}_{\mathbb Z}(I-U^n)
 =\operatorname{diag}
 (\underbrace{1,\ldots,1}_{12-g(n)},
  \underbrace{0,\ldots,0}_{g(n)}),\qquad
 \operatorname{coker}_{\mathbb Z}(I-U^n)
 \cong\mathbb Z^{g(n)} .
 \label{eq:clock:powers:smith}
\end{equation}
This follows from the
primitive integer cycle-difference
lattices and shows that
the clock-power differences
introduce no finite torsion
in this particular cokernel.
It does \emph{not} compute
the Smith form of the
nonassociative raw multiplication
or of a physical boundary complex.
Proof:
\hyperref[der:clock:powers:smith-block]{integral single-cycle
reduction (Eq.~\ref*{der:clock:powers:smith-block})};
\hyperref[der:clock:powers:smith-full]{direct-sum
Smith form (Eq.~\ref*{der:clock:powers:smith-full})}.
\end{theorem}

\subsection{Three real clock slices and the six-dimensional oscillating sector}
\label{sec:clock:three-slices}

The genuine real clock carrier is
\(R=\operatorname{span}_{\mathbb R}
\{e_4,\ldots,e_{15}\}\).
The anchor identity \(e_{16}^2=e_0\)
continues to hold independently.
Put \(J_4=U^3\) and \(H=U^6=J_4^2\).
These are \emph{coefficients' cyclic
operators}, not new algebra basis elements,
physical observers or time coordinates.

\begin{theorem}[The complete three-slice decomposition]
\label{thm:clock:slices:three}
The real coefficient rim decomposes
into mutually orthogonal \(J_4\)-invariant
spaces of dimensions \(3,3,6\):
\begin{equation}
 \begin{gathered}
 R=\mathcal S^{\rm clk}_+\oplus\mathcal S^{\rm clk}_-
   \oplus\mathcal S^{\rm clk}_{\rm osc},\\
 P_{\mathcal S+}=\frac{I+J_4+J_4^2+J_4^3}{4},
 \quad
 P_{\mathcal S-}=\frac{I-J_4+J_4^2-J_4^3}{4},
 \quad
 P_{\rm osc}=\frac{I-J_4^2}{2}.
 \end{gathered}
 \label{eq:clock:slices:three}
\end{equation}
Here \(J_4=+I\) on \(\mathcal S^{\rm clk}_+\),
\(J_4=-I\) on \(\mathcal S^{\rm clk}_-\),
and \(J_4^2=-I\) on the
six-dimensional oscillating slice.
No coefficient is discarded.
Proof:
\hyperref[der:clock:slices:root-vectors]{three
four-coordinate fibres
(Eq.~\ref*{der:clock:slices:root-vectors})};
\hyperref[der:clock:slices:action]{signed quarter action
(Eq.~\ref*{der:clock:slices:action})};
\hyperref[der:clock:slices:projectors]{polynomial
projectors (Eq.~\ref*{der:clock:slices:projectors})}.
\end{theorem}

\begin{theorem}[Exact antipodal half-period splitting]
\label{thm:clock:slices:half}
The antipodal involution \(H=U^6\)
has two orthogonal real eigenspaces,
each of dimension six, but these
are \emph{not} the final three slices:
\begin{equation}
 N_+=\ker(H-I)=\mathcal S^{\rm clk}_+\oplus\mathcal S^{\rm clk}_-,
 \qquad
 N_-=\ker(H+I)=\mathcal S^{\rm clk}_{\rm osc},\quad
 (\dim N_+,\dim N_-)=(6,6).
 \label{eq:clock:slices:half}
\end{equation}
The oscillating sector contains
three real rotation planes,
each of dimension two and
exact quarter-phase order four.
Proof:
\hyperref[der:clock:slices:antipodal]{antipodal
pair eigenvectors (Eq.~\ref*{der:clock:slices:antipodal})};
\hyperref[der:clock:slices:oscillating]{three exact
oscillators (Eq.~\ref*{der:clock:slices:oscillating})}.
\end{theorem}

\begin{proposition}[Cyclotomic identity of the three slices]
\label{thm:clock:slices:cyclotomic}
With \(\Phi_d=\ker\varphi_d(U)\)
the exact-order spaces
of the twelve-cycle,
the three slices split into
disjoint primitive-order
sectors as
\begin{equation}
 \mathcal S^{\rm clk}_+=\Phi_1\oplus\Phi_3,\qquad
 \mathcal S^{\rm clk}_-=\Phi_2\oplus\Phi_6,\qquad
 \mathcal S^{\rm clk}_{\rm osc}=\Phi_4\oplus\Phi_{12}.
 \label{eq:clock:slices:cyclotomic}
\end{equation}
The ranks are precisely
\(1+2,\ 1+2,\ 2+4\).
This directly joins the
real three-slice clock
decomposition to the
primitive-order Fourier
census, without identifying
three slices with three
directions of spacetime.
Proof:
\hyperref[der:clock:slices:indices]{exact Fourier
index classes (Eq.~\ref*{der:clock:slices:indices})}.
\end{proposition}

\begin{theorem}[Diagonal rank-four and contrast rank-eight crosswalk]
\label{thm:clock:slices:diagonal}
Let \(\Pi_3=(I+U^4+U^8)/3\),
the equal-weight coefficient
average along each diagonal
triple. The \emph{rank-four}
diagonal sum carrier and its
\emph{rank-eight} orthogonal
complement have the following
intersections with the
three slices:
\begin{equation}
 \dim(\operatorname{im}\Pi_3\cap
 (\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,\mathcal S^{\rm clk}_{\rm osc}))
 =(1,1,2),\quad
 \dim(\ker\Pi_3\cap
 (\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,\mathcal S^{\rm clk}_{\rm osc}))
 =(2,2,4).
 \label{eq:clock:slices:diagonal}
\end{equation}
Intersections here mean the
three separately listed
intersection dimensions,
not an intersection with
a tuple. The statements
describe linear coefficient
carriers, not a physical
projection law.
Proof:
\hyperref[der:clock:slices:diag-basis]{diagonal
basis and quarter action
(Eq.~\ref*{der:clock:slices:diag-basis})};
\hyperref[der:clock:slices:intersections]{rank crosswalk
(Eq.~\ref*{der:clock:slices:intersections})}.
\end{theorem}

\begin{proposition}[An independent parity-contrast partition]
\label{thm:clock:slices:parity}
Let \(P_e,P_o\) select even and
odd original rim addresses,
and let \(v_e,v_o\) be their
respective all-ones vectors.
Then
\begin{equation}
 K_e=P_e-\frac{v_ev_e^{\mathsf T}}6,\quad
 K_o=P_o-\frac{v_ov_o^{\mathsf T}}6,\quad
 K_0=\frac{v_ev_e^{\mathsf T}
             +v_ov_o^{\mathsf T}}6,\quad
 (\operatorname{rank}K_e,\operatorname{rank}K_o,
   \operatorname{rank}K_0)=(5,5,2).
 \label{eq:clock:slices:parity}
\end{equation}
The one-tick action exchanges
\(K_e,K_o\) under conjugation
and preserves \(K_0\).
The \(5+5+2\) parity
contrasts and \(3+3+6\)
clock slices are different
decompositions of the
\emph{same} twelve-dimensional
coefficient space.
Proof:
\hyperref[der:clock:slices:parity-projections]{parity
orthogonality (Eq.~\ref*{der:clock:slices:parity-projections})};
\hyperref[der:clock:slices:parity-covariance]{one-tick
conjugation (Eq.~\ref*{der:clock:slices:parity-covariance})}.
\end{proposition}

\subsection{Compatible complex structure and three intrinsic two-planes}
\label{sec:clock:complex-negative}

On the real twelve-dimensional rim let
\(H=U^6\), \(P_-^R=(I-H)/2\),
\(N_-=\operatorname{im}P_-^R\).
Since \(e_{16}^2=e_0\) is a relation
inside the raw anchor multiplication,
the projector \(P_-^R\) must not be
identified with the anchor idempotent
\(p_-=(e_0-e_{16})/2\). The
quarter-shift \(J=U^3|_{N_-}\)
acts only on rim coefficients.

\begin{theorem}[A canonical complex three-space and alternating form]
\label{thm:clock:complex:kahler}
The restricted quarter-clock obeys
\(J^2=-I_{N_-}\), \(J^{\mathsf T}=-J\),
and \(J^{\mathsf T}J=I\).
With the coefficient Euclidean form
\(g(x,y)=x^{\mathsf T}y\), define
\(\omega(x,y)=g(Jx,y)\).
Then
\begin{equation}
 \omega(y,x)=-\omega(x,y),\quad
 \omega(x,Jx)=g(x,x),\quad
 h(x,y)=g(x,y)+i\omega(x,y).
 \label{eq:clock:complex:kahler}
\end{equation}
Here \(h\) is a positive Hermitian
form, conjugate-linear in its first
argument for complex multiplication
\(ix=Jx\); \(N_-\) has complex dimension
three. These statements do not supply
canonical quantum commutators.
Proof:
\hyperref[der:clock:complex:basis]{exact three paired
coefficient vectors (Eq.~\ref*{der:clock:complex:basis})};
\hyperref[der:clock:complex:form]{alternating and
Hermitian compatibility (Eq.~\ref*{der:clock:complex:form})}.
\end{theorem}

\begin{theorem}[Three two-dimensional submodes inside the six-space]
\label{thm:clock:complex:modes}
Set \(\Pi_3=(I+U^4+U^8)/3\),
\(Q_\perp=I-\Pi_3\),
\(K=(U^4-U^8)/\sqrt3\), and
\[
 T=Q_\perp P_-^R,\qquad
 Z=KU^3P_-^R .
\]
Three mutually orthogonal real
rank-two projectors are
\begin{equation}
 P_{\rm ax}=\Pi_3P_-^R,\quad
 P_{{\rm tr},\pm}=\frac12(T\pm Z),\quad
 \operatorname{rank}(P_{\rm ax},
 P_{{\rm tr},+},P_{{\rm tr},-})=(2,2,2),\quad
 P_{\rm ax}+P_{{\rm tr},+}+P_{{\rm tr},-}=P_-^R .
 \label{eq:clock:complex:three-modes}
\end{equation}
Each range is invariant under the
complex structure \(J\).
These three modes do not change
the real \(3+3+6\) decomposition
of the \emph{entire} rim, and
are not three independent time
axes or physical light modes.
Proof:
\hyperref[der:clock:complex:Ksquare]{cubic-frequency
factor (Eq.~\ref*{der:clock:complex:Ksquare})};
\hyperref[der:clock:complex:involution]{rank-four
involution (Eq.~\ref*{der:clock:complex:involution})};
\hyperref[der:clock:complex:projectors]{three ranks and
orthogonality (Eq.~\ref*{der:clock:complex:projectors})}.
\end{theorem}

\begin{proposition}[Complex-linear skew operator algebra]
\label{thm:clock:complex:lie}
The real space of operators on
\(N_-\) that are skew-adjoint for
\(g\) and commute with \(J\)
has real dimension nine.
Its zero-complex-trace subalgebra
has dimension eight:
\begin{equation}
 \mathfrak u_J=\{X:XJ=JX,\ X^{\mathsf T}=-X\}
 \cong\mathfrak u(3),\qquad
 \dim_{\mathbb R}\mathfrak u_J=9,\quad
 \dim_{\mathbb R}\mathfrak{su}_J=8 .
 \label{eq:clock:complex:lie}
\end{equation}
This is an operator-Lie-algebra
identification on an explicitly
defined complex coefficient space;
it does \emph{not} identify
the eight-dimensional
diagonal-contrast carrier
with eight physical gluons.
Proof:
\hyperref[der:clock:complex:lie-block]{block classification
(Eq.~\ref*{der:clock:complex:lie-block})}.
\end{proposition}

\begin{theorem}[Global equivariance obstruction and selected extension]
\label{thm:clock:complex:extension}
No real complex structure on
the full twelve-coordinate rim
can commute with \(U\), because
\(U\) has real one-dimensional
eigenlines. Nevertheless, let
\(D\) act by \(+1\) on residues
\(0,1\bmod4\) and by \(-1\)
on residues \(2,3\bmod4\).
The explicitly \emph{chosen}
extension
\begin{equation}
 J_R=U^3P_-^R+D\,U^3P_-^R D,\qquad
 J_R^2=-I_R,\quad
 J_R^{\mathsf T}=-J_R,\quad
 [J_R,U]\ne0
 \label{eq:clock:complex:extension}
\end{equation}
exists without erasing \(N_+\);
the sign involution \(D\) is
additional selected structure.
Proof:
\hyperref[der:clock:complex:extension-check]{extension
calculation (Eq.~\ref*{der:clock:complex:extension-check})};
\hyperref[der:clock:complex:no-commuting]{one-dimensional
obstruction (Eq.~\ref*{der:clock:complex:no-commuting})}.
\end{theorem}

\begin{proposition}[Finite-dimensional commutator boundary]
\label{thm:clock:complex:no-CCR}
For every pair of endomorphisms
\(A,B\) of any nonzero finite
complex-dimensional carrier,
\begin{equation}
 \operatorname{tr}_{\mathbb C}[A,B]=0
 \quad\Longrightarrow\quad
 [A,B]\ne i\hbar I
 \quad\text{when }\hbar\in\mathbb R\setminus\{0\}.
 \label{eq:clock:complex:no-CCR}
\end{equation}
Therefore the present
three-complex-dimensional
space cannot itself realize
the canonical commutation relation
with nonzero central scalar.
Proof:
\hyperref[der:clock:complex:trace-nogo]{trace identity
(Eq.~\ref*{der:clock:complex:trace-nogo})}.
\end{proposition}

\subsection{Moving nine-coordinate receivers and signed frame comparisons}
\label{sec:clock:moving-nine}

The marked arm coefficient frame
\(\mathcal J_n:\mathbb R^3\to R\)
maps the three arm labels to rim
addresses \(n,n+4,n+8\).
This is a linear \emph{coefficient
assignment}; it neither changes
the original arm products nor
identifies \(U\) with left
multiplication by \(e_{16}\).
The complete four-slot
twelve-coordinate reconstruction
was established earlier and
remains the reference for
all incomplete receivers.

\begin{theorem}[A nine-coordinate moving isometry with a visible complement]
\label{thm:clock:nine:receiver}
Let \(\mathcal I_9:\mathbb R^9\to R\)
send the formal coefficient
unit labelled \((j,a)\),
\(j,a=0,1,2\), to
\(e_{4+j+4a}\). Define
\(C_9(j,a)=(j,a+1\bmod3)\)
on those labels, and
\(\mathcal R_n=U^n\mathcal I_9C_9^{-n}\).
Then
\begin{equation}
 \mathcal R_n^{\mathsf T}\mathcal R_n=I_9,\quad
 \mathcal R_{n+1}C_9=U\mathcal R_n,\quad
 \mathcal R_{n+4}=\mathcal R_n,\quad
 \operatorname{rank}(I_R-\mathcal R_n\mathcal R_n^{\mathsf T})=3 .
 \label{eq:clock:nine:covariance}
\end{equation}
The missing directions are
exactly one full diagonal
triple (three independent
rim coefficients). The
receiver is \emph{not} injective
as a nine-scalar measurement
of an arbitrary twelve-vector.
Proof:
\hyperref[der:clock:nine:isometry]{nine addresses and
omitted support (Eq.~\ref*{der:clock:nine:isometry})};
\hyperref[der:clock:nine:transport]{transported
four-return (Eq.~\ref*{der:clock:nine:transport})}.
\end{theorem}

\begin{theorem}[Twelve consecutive marked triples yield a tight frame]
\label{thm:clock:nine:tight}
Define
\(\mathcal L_n:R\to(\mathbb R^3)^{12}\)
by \(\mathcal L_nx=
(\mathcal J_n^{\mathsf T}x,\ldots,
\mathcal J_{n+11}^{\mathsf T}x)\).
This is a complete
thirty-six-output analysis,
not a thirty-six-dimensional
new carrier:
\begin{equation}
 \mathcal L_n^{\mathsf T}\mathcal L_n=3I_R,\quad
 x=\frac13\mathcal L_n^{\mathsf T}\mathcal L_nx,\quad
 \|\mathcal L_nx\|^2=3\|x\|^2,\quad
 \mathcal L_{n+1}U=\mathcal L_n .
 \label{eq:clock:nine:tight}
\end{equation}
Exactly three of the
recorded entries reproduce
each original rim coefficient.
Proof:
\hyperref[der:clock:nine:triple-count]{multiplicity
count (Eq.~\ref*{der:clock:nine:triple-count})};
\hyperref[der:clock:nine:reconstruction]{reconstruction
and covariance (Eq.~\ref*{der:clock:nine:reconstruction})}.
\end{theorem}

\begin{theorem}[Three offsets give three exact signed comparison matrices]
\label{thm:clock:nine:comparisons}
For \(a,b=0,1,2\), form the ordered
raw products
\((\mathcal J_ne_{a+1})
(\mathcal J_{n+k}e_{b+1})\),
with offsets \(k=1,2,3\).
They are respectively
\begin{equation}
 M_1 h_n,\quad M_2h_{n+1},\quad
 M_3h_{n+1},\qquad
 M_1=M_3=I_3-C_{\rm arm},\quad
 M_2=I_3+C_{\rm arm},
 \label{eq:clock:nine:comparisons}
\end{equation}
where \(h_n=e_0\) for even \(n\)
and \(h_n=e_{16}\) for odd \(n\);
\(C_{\rm arm}\) cyclically
increments the three
arm coefficient labels.
The odd-offset matrices
have rank two and singular
values \((\sqrt3,\sqrt3,0)\);
the even-offset matrix has
rank three and singular
values \((2,1,1)\).
Proof:
\hyperref[der:clock:nine:offsets]{all nine ordered
products for each offset
(Eq.~\ref*{der:clock:nine:offsets})};
\hyperref[der:clock:nine:gram]{Gram matrices and
rank (Eq.~\ref*{der:clock:nine:gram})}.
\end{theorem}

\begin{proposition}[All signed two-tick arm intertwiners]
\label{thm:clock:nine:intertwiner}
For \(S=-C_{\rm arm}^{-1}\),
the real vector space of
linear \(L:R\to\mathbb R^3\)
satisfying \(LU^2=SL\)
has dimension six.
Every such \(L\) annihilates
\(N_+=\ker(U^6-I)\):
\begin{equation}
 \dim_{\mathbb R}\{L:LU^2=SL\}=6,\qquad
 S^3=-I_3,\qquad LP_{N+}=0 .
 \label{eq:clock:nine:intertwiner}
\end{equation}
Hence a single three-coordinate
reader cannot be injective
even on the six-dimensional
\(N_-\); a second independent
phase can be necessary.
Proof:
\hyperref[der:clock:nine:seed]{two independent
parity seeds (Eq.~\ref*{der:clock:nine:seed})};
\hyperref[der:clock:nine:annihilator]{half-cycle
annihilation (Eq.~\ref*{der:clock:nine:annihilator})}.
\end{proposition}

\begin{proposition}[Nine-coordinate supports need their identity, not just their rank]
\label{thm:clock:nine:overlap}
At the chosen \(n=0\)
reference, the diagonal
nine-address support of \(\operatorname{im}\mathcal I_9\)
and the nine-address support
of the first three ordinary
consecutive triples
intersect in dimension seven:
\begin{equation}
 \dim(V_{\rm diag9}\cap V_{\rm ord9})=7,\quad
 \dim(V_{\rm diag9}+V_{\rm ord9})=11 .
 \label{eq:clock:nine:overlap}
\end{equation}
Neither is the other
despite their common
dimension nine, and their
combined coefficient support
still misses one rim address.
Proof:
\hyperref[der:clock:nine:overlap]{explicit support
intersection (Eq.~\ref*{der:clock:nine:overlap})}.
\end{proposition}

\subsection{Subgroup neutralities, clock Laplacians and channel graphs}
\label{sec:clock:averages}

An internal return \(U^{12}=I_R\)
must be distinguished from averaging
over the clock orbit. In particular
a nonzero rim vector can have zero
average while all its original
coefficients remain present.
The raw product at forbidden
window distances five and six
remains zero; the positive
operators below are \emph{unweighted
coefficient differences}, not
changes to the signed multiplication
or imported damping.

\begin{theorem}[Complete commuting subgroup-average lattice]
\label{thm:clock:average:lattice}
For every divisor \(m\mid12\),
define
\(\Pi_m=m^{-1}\sum_{j=0}^{m-1}
U^{12j/m}\).
Then
\begin{equation}
 \Pi_m^{\mathsf T}=\Pi_m,\quad
 \Pi_m^2=\Pi_m,\quad
 \operatorname{rank}\Pi_m=\frac{12}{m},\quad
 \Pi_m\Pi_n=\Pi_{\operatorname{lcm}(m,n)} .
 \label{eq:clock:average:lattice}
\end{equation}
Thus \(\Pi_2\) is the positive
half-cycle projector, \(\Pi_3\)
the four-dimensional diagonal
coefficient average, \(\Pi_4\)
the three root-fibre sums,
\(\Pi_6\) the two parity constants,
and \(\Pi_{12}\) the uniform line.
In particular \(\Pi_3\Pi_4=\Pi_{12}\)
and the common kernel of
\(\Pi_3,\Pi_4\) has dimension six.
Proof:
\hyperref[der:clock:average:subgroup]{projectors and ranks
(Eq.~\ref*{der:clock:average:subgroup})};
\hyperref[der:clock:average:lcm]{least common multiple
(Eq.~\ref*{der:clock:average:lcm})};
\hyperref[der:clock:average:meet]{intersection dimension
(Eq.~\ref*{der:clock:average:meet})}.
\end{theorem}

\begin{theorem}[Finite-difference Laplacians and a cubic polynomial identity]
\label{thm:clock:average:chebyshev}
For \(1\le k\le6\) put
\(\Delta_k=(U^k-I)^{\mathsf T}
(U^k-I)=2I-U^k-U^{-k}\).
Each is positive semidefinite,
\(\operatorname{rank}\Delta_k
=12-\gcd(k,12)\), and
\begin{equation}
 \Delta_k\psi_j=
 \left(2-2\cos\frac{\pi jk}{6}\right)\psi_j,
 \qquad
 \boxed{\Delta_3=\Delta_1(\Delta_1-3I)^2}.
 \label{eq:clock:average:chebyshev}
\end{equation}
The polynomial equality follows
from the twelve-cycle algebra,
not from an assumed continuum
field equation.
Proof:
\hyperref[der:clock:average:positive]{difference quadratic
form (Eq.~\ref*{der:clock:average:positive})};
\hyperref[der:clock:average:polynomial]{Chebyshev-type
polynomial reduction
(Eq.~\ref*{der:clock:average:polynomial})}.
\end{theorem}

\begin{theorem}[Moment separation and full admitted-window modal values]
\label{thm:clock:average:moments}
The first three power traces
of \(\Delta_1,\Delta_3\) coincide,
but the fourth differs:
\begin{equation}
 \bigl(\operatorname{tr}\Delta_1^p\bigr)_{p=1}^{4}
 =(24,72,240,840),\quad
 \bigl(\operatorname{tr}\Delta_3^p\bigr)_{p=1}^{4}
 =(24,72,240,864).
 \label{eq:clock:average:moments}
\end{equation}
The accepted-window
coefficient Laplacian
\(\Delta_{\rm win}=\sum_{k=1}^4\Delta_k\)
has modal values at Fourier
indices \(j=0,\ldots,6\)
\[
 0,\ 8-\sqrt3,\ 11,\ 8,\ 9,\
 8+\sqrt3,\ 8 .
\]
The remaining \(j=7,\ldots,11\)
repeat the values in conjugate
order. Its rank is eleven and
trace \(96\), although it does
not encode raw output signs.
Proof:
\hyperref[der:clock:average:traces]{first unequal trace
(Eq.~\ref*{der:clock:average:traces})};
\hyperref[der:clock:average:modal]{all modal values and
multiplicities (Eq.~\ref*{der:clock:average:modal})}.
\end{theorem}

\begin{theorem}[All four positive channel-Laplacian kernels]
\label{thm:clock:average:channels}
Let \(\mathcal G_c\) consist of
the twelve admitted distinct
\emph{unordered} rim pairs
in signed channel \(c\in\{0,1,2,3\}\).
For coefficient difference columns
\(b_{rs}=e_{4+r}-e_{4+s}\),
let
\(\mathcal L_c^{\rm ch}
 =\sum_{\{r,s\}\in\mathcal G_c}
 b_{rs}b_{rs}^{\mathsf T}\),
where the outer products
are real coefficient operators.
Then
\begin{equation}
 \operatorname{rank}
 (\mathcal L_0^{\rm ch},\mathcal L_1^{\rm ch},
 \mathcal L_2^{\rm ch},\mathcal L_3^{\rm ch})
 =(9,10,9,10),\qquad
 \sum_{c=0}^{3}\mathcal L_c^{\rm ch}
 =\Delta_{\rm win} .
 \label{eq:clock:average:channels}
\end{equation}
Writing \(d_t=\sum_{a=0}^{2}
e_{4+[t+4a]_{12}}\),
their complete nullspaces are
\[
 \begin{array}{c|l}
 c&\ker\mathcal L_c^{\rm ch}\\\hline
 0&\operatorname{span}(d_0,d_2,d_1+d_3)\\
 1&\operatorname{span}(d_0+d_1,d_2+d_3)\\
 2&\operatorname{span}(d_1,d_3,d_0+d_2)\\
 3&\operatorname{span}(d_0+d_3,d_1+d_2)
 \end{array}.
\]
Proof:
\hyperref[der:clock:average:components]{connected components
and null bases (Eq.~\ref*{der:clock:average:components})};
\hyperref[der:clock:average:sum]{complete four-channel
support identity (Eq.~\ref*{der:clock:average:sum})}.
\end{theorem}

\begin{proposition}[Odd and even combined channel neutralities]
\label{thm:clock:average:odd-even}
The combined even-channel
difference operator has rank ten
and kernel the two-dimensional
even/odd constant plane.
The combined odd-channel
operator has rank eleven,
with only the uniform line
in its kernel:
\begin{equation}
 \ker(\mathcal L_0^{\rm ch}+
 \mathcal L_2^{\rm ch})
 =\operatorname{span}(v_{\rm const},v_{\rm alt}),\quad
 \operatorname{rank}=10,\qquad
 \operatorname{rank}(\mathcal L_1^{\rm ch}+
 \mathcal L_3^{\rm ch})=11 .
 \label{eq:clock:average:odd-even}
\end{equation}
The odd combined form sends
the alternating coefficient
vector to \(8v_{\rm alt}\);
a one-tick relabeling exchanges
the two even and the two odd
individual channels.
Proof:
\hyperref[der:clock:average:parity]{even versus odd
graph connectivity (Eq.~\ref*{der:clock:average:parity})}.
\end{proposition}

\subsection{Two anchor-coordinate forms and exact signed rim neutralities}
\label{sec:clock:anchor-forms}

For rim coefficient vectors \(x,y\in R\),
their \emph{raw} product lies in the
two-dimensional anchor space:
\[
 xy=[xy]_0e_0+[xy]_{16}e_{16}.
\]
Let \(B_0,B_{16}\) be the unique
real matrices satisfying
\([xy]_0=x^{\mathsf T}B_0y\)
and \([xy]_{16}=x^{\mathsf T}B_{16}y\).
The two signed anchor characters
are \(\chi_\pm(ae_0+be_{16})=a\pm b\);
write \(B_\pm=B_0\pm B_{16}\).
The \(e_{16}^2=e_0\) relation
guarantees the distinct
anchor idempotents
\(p_\pm=(e_0\pm e_{16})/2\);
the coordinate forms are
\emph{not} an assumed metric
on physical spacetime.

\begin{theorem}[Exact signed covariance, with an affine correction]
\label{thm:clock:forms:affine}
The positive and negative
ordered anchor readings
transform differently under
a common one-tick shift:
\begin{equation}
 U^{\mathsf T}B_+U=B_+,\qquad
 U^{\mathsf T}B_-U=-B_--2I_R .
 \label{eq:clock:forms:affine}
\end{equation}
The term \(-2I_R\)
is forced by the negative
rim squares; omitting it
would falsely claim sign
reversal on diagonal pairs.
Proof:
\hyperref[der:clock:forms:rows]{two exact first rows
(Eq.~\ref*{der:clock:forms:rows})};
\hyperref[der:clock:forms:one-tick]{covariance
of every ordered input
(Eq.~\ref*{der:clock:forms:one-tick})}.
\end{theorem}

\begin{theorem}[Invertible positive reading and exact signed spectral operators]
\label{thm:clock:forms:spectra}
With \(V_k=U^k+U^{-k}\),
\(D_{\rm alt}e_{4+r}=(-1)^re_{4+r}\),
\(C_{\rm pd}=-(V_1-V_2-V_3+V_4)\)
and \(K_{\rm pd}=D_{\rm alt}C_{\rm pd}\),
\begin{equation}
 \begin{aligned}
 B_+&=-I+V_2+V_4+U^{-1}-U+U^{-3}-U^3,\\
 B_-&=-I-K_{\rm pd},\qquad
 \det B_+=129600,\quad
 \operatorname{rank}B_-=10.
 \end{aligned}
 \label{eq:clock:forms:spectra}
\end{equation}
The ordered positive character
matrix is invertible, while
the ordered negative one
has a two-dimensional kernel.
These are distinct from the
nullities of their symmetric
quadratic parts.
Proof:
\hyperref[der:clock:forms:laurent]{raw Laurent
factorization (Eq.~\ref*{der:clock:forms:laurent})};
\hyperref[der:clock:forms:gram]{four-sector positive
Gram spectrum (Eq.~\ref*{der:clock:forms:gram})};
\hyperref[der:clock:forms:negative]{signed spectral
rank (Eq.~\ref*{der:clock:forms:negative})}.
\end{theorem}

\begin{theorem}[Separate anchor-coordinate matrices remain full rank]
\label{thm:clock:forms:coordinate}
The two matrices recording
\emph{individual} anchor
coordinates are both
nondegenerate as ordered
bilinear maps, although
the quadratic form obtained
by symmetrizing \(B_0\)
has a two-dimensional
kernel:
\begin{equation}
 \det B_0=-1323,\quad
 \det B_{16}=-1024,\quad
 \operatorname{rank}\operatorname{Sym}(B_0)=10,\quad
 \operatorname{rank}\operatorname{Sym}(B_{16})=12 .
 \label{eq:clock:forms:coordinate}
\end{equation}
A zero quadratic reading
is \emph{not} a zero
ordered raw product.
Proof:
\hyperref[der:clock:forms:det-coordinates]{exact paired
determinants (Eq.~\ref*{der:clock:forms:det-coordinates})};
\hyperref[der:clock:forms:sym-ranks]{symmetric ranks
(Eq.~\ref*{der:clock:forms:sym-ranks})}.
\end{theorem}

\begin{proposition}[Diagonal-four restrictions and two inequivalent signatures]
\label{thm:clock:forms:diagonal}
Let \(d_t=\sum_{a=0}^2
e_{4+[t+4a]_{12}}\), and
let \(D_{\rm sum}\) have
columns \(d_0,\ldots,d_3\).
The two restricted symmetric
quadratic forms have
signatures
\begin{equation}
 \operatorname{sig}
 (D_{\rm sum}^{\mathsf T}B_+D_{\rm sum})=(2,2),
 \qquad
 \operatorname{sig}
 (D_{\rm sum}^{\mathsf T}B_-D_{\rm sum})=(1,3).
 \label{eq:clock:forms:diagonal}
\end{equation}
Neither signature is
the Lorentz form on the
three distinguished arms
without a separately derived
carrier-preserving bridge.
Proof:
\hyperref[der:clock:forms:diag-matrices]{restricted
Gram matrices (Eq.~\ref*{der:clock:forms:diag-matrices})};
\hyperref[der:clock:forms:diag-signs]{eigenvalue
sign census (Eq.~\ref*{der:clock:forms:diag-signs})}.
\end{proposition}

\begin{theorem}[Exact decoupling and a bracket-sensitive residual]
\label{thm:clock:forms:decoupling}
Let \(V_D=\operatorname{im}\Pi_3\)
be the diagonal sum carrier,
and \(V_C=\ker\Pi_3\)
its eight-dimensional
coefficient complement.
For \(x,z\in V_D\), \(y\in V_C\),
\begin{equation}
 xy=yx=0_V,\qquad
 \operatorname{As}(y,x,z)
 =(yx)z-y(xz)=-\chi_+(xz)y .
 \label{eq:clock:forms:decoupling}
\end{equation}
This illustrates why vanishing
mixed \emph{binary} products
does not force a nested
associator to vanish.
Proof:
\hyperref[der:clock:forms:block-zero]{ordered raw
cross-block vanishing (Eq.~\ref*{der:clock:forms:block-zero})};
\hyperref[der:clock:forms:associator]{left-nested
associator calculation
(Eq.~\ref*{der:clock:forms:associator})}.
\end{theorem}

\begin{theorem}[A coefficient-norm identity from two anchor readings]
\label{thm:clock:forms:norm}
On the \emph{entire} original
twelve-dimensional real
coefficient rim, with
\(H=U^6\),
\begin{equation}
 -\operatorname{Sym}(B_0)+
 \operatorname{Sym}(HB_{16})=I_R,\qquad
 -[x^2]_0+[(Hx)x]_{16}
 =\|x\|_{\rm coef}^2 .
 \label{eq:clock:forms:norm}
\end{equation}
This is a directly checked
finite raw-algebra quadratic
identity, not an imported
kinetic-energy law.
Proof:
\hyperref[der:clock:forms:sector-norm]{sectorwise
matrix identity (Eq.~\ref*{der:clock:forms:sector-norm})};
\hyperref[der:clock:forms:quadratic-norm]{arbitrary-vector
evaluation (Eq.~\ref*{der:clock:forms:quadratic-norm})}.
\end{theorem}

\subsection{Blind ordered readers, minimal completion and phase-sensitive ports}
\label{sec:clock:blind-readers}

Every reader here is a specifically
defined linear map of coefficients.
A vanishing reading is not the
additive zero vector, a zero raw
binary product, or a missing
physical event. The two anchor
coordinates remain distinct,
with \(e_{16}^2=e_0\),
and the true raw zero
windows are still five
and six.

\begin{theorem}[Twelve ordered pair-sum outputs can retain only ten dimensions]
\label{thm:clock:blind:pair}
For \(x\in R\), let
\(\ell_r(x)=
\chi_+((e_{4+r}+e_{4+[r+2]_{12}})x)\)
and let \(\mathcal L_{\rm pair}\)
stack these twelve scalar
readings. With the
invertible positive anchor
matrix \(B_+\),
\begin{equation}
 \mathcal L_{\rm pair}=(I+U^{-2})B_+,\qquad
 \ker\mathcal L_{\rm pair}
 =\Phi_4=\ker(U^2+I_R),\quad
 \operatorname{rank}\mathcal L_{\rm pair}=10 .
 \label{eq:clock:blind:pair}
\end{equation}
The lost real two-plane
is the axial component
of the six-dimensional
half-period-antisymmetric
sector \(N_-\); the other
four dimensions of \(N_-\)
are not lost.
Proof:
\hyperref[der:clock:blind:row-sum]{exact row sum
(Eq.~\ref*{der:clock:blind:row-sum})};
\hyperref[der:clock:blind:kernel]{spectral kernel
(Eq.~\ref*{der:clock:blind:kernel})}.
\end{theorem}

\begin{theorem}[Precisely two independent signed rows restore the full rim]
\label{thm:clock:blind:completion}
Let \(d_t=\sum_{a=0}^2
e_{4+[t+4a]_{12}}\) and
\(\beta_t(x)=d_t^{\mathsf T}
(B_-+I_R)x\), \(t=0,1\).
Writing \(z_0=d_0-d_2\),
\(z_1=d_1-d_3\),
\begin{equation}
 \beta_0=2z_0^{\mathsf T},\quad
 \beta_1=-2z_1^{\mathsf T},\quad
 P_{\Phi_4}x=
 \frac{\beta_0(x)z_0-\beta_1(x)z_1}{12},
 \quad
 \operatorname{rank}
 \begin{pmatrix}\mathcal L_{\rm pair}\\
 \beta_0\\\beta_1\end{pmatrix}=12 .
 \label{eq:clock:blind:completion}
\end{equation}
Exactly two \emph{additional
scalar linear rows} are
necessary and sufficient
to repair its rank-two
blindness. Their negative
anchor information is
not interchangeable
with repeated positive
pair-sum rows.
Proof:
\hyperref[der:clock:blind:beta]{explicit signed
rows (Eq.~\ref*{der:clock:blind:beta})};
\hyperref[der:clock:blind:recovery]{complete inverse
(Eq.~\ref*{der:clock:blind:recovery})}.
\end{theorem}

\begin{theorem}[A two-read pure clock fold has rank eleven, not twelve]
\label{thm:clock:blind:fold}
On a \emph{separate}
twelve-coordinate return
record \(R_{\rm ret}=\mathbb R^6
\oplus\mathbb R^6\), let \(T_6\)
be one cyclic permutation
of six labels, and put
\[
 W_{\rm ret}=
 \begin{pmatrix}0&T_6\\I_6&0\end{pmatrix},
 \qquad F_{\rm fold}=(I_6\ \ I_6).
\]
The two pure clock readings
have a one-dimensional blind
line:
\begin{equation}
 \operatorname{rank}
 \begin{pmatrix}F_{\rm fold}\\
 F_{\rm fold}W_{\rm ret}\end{pmatrix}=11,\qquad
 \ker
 \begin{pmatrix}F_{\rm fold}\\
 F_{\rm fold}W_{\rm ret}\end{pmatrix}
 =\mathbb R(\mathbf1_6,-\mathbf1_6).
 \label{eq:clock:blind:fold}
\end{equation}
There is no linear one-tick
descent on the folded six-space
compatible with \(F_{\rm fold}\),
although two ticks do descend.
Repeated pure-clock folding
cannot remove that remaining
blind line.
Proof:
\hyperref[der:clock:blind:fold-kernel]{kernel and
rank (Eq.~\ref*{der:clock:blind:fold-kernel})};
\hyperref[der:clock:blind:fold-descent]{one-/two-tick
descent (Eq.~\ref*{der:clock:blind:fold-descent})}.
\end{theorem}

\begin{theorem}[Three-port phase readers: distinguish the two anchor coordinates]
\label{thm:clock:blind:three-port}
Define the explicitly chosen
three-coefficient inclusion
\[
 \Xi(v)=\tfrac12\bigl[
 v_1(e_5-e_{11})+
 v_2(e_9-e_{15})+
 v_3(e_{13}-e_7)\bigr]
 \in N_-,
\]
and set
\(a_r(v)=2[\Xi(v)e_{4+r}]_0\),
\(b_r(v)=2[\Xi(v)e_{4+r}]_{16}\),
\(c_r(v)=a_r(v)+b_r(v)\).
For three consecutive rows
beginning at \(r\), the
\(e_0\)-only reader \(P_r^a\)
loses rank at the odd phases,
while the positive-character
reader \(P_r^c\) is always
invertible:
\begin{equation}
 \begin{aligned}
 (\det P_r^a)_{r=0}^{11}
 &=(3,0,-3,0)^{\times3},\\
 (\det P_r^c)_{r=0}^{11}
 &=(3,2,-3,-2)^{\times3}.
 \end{aligned}
 \label{eq:clock:blind:three-port}
\end{equation}
Replacing only the \emph{first}
\(e_0\)-reading at odd \(r\)
by the \(e_{16}\) reading
also gives the latter
nonzero determinant sequence.
This restores the selected
three-dimensional input,
not an arbitrary
twelve-dimensional rim state.
Proof:
\hyperref[der:clock:blind:three-matrices]{source-exact
three-port matrices
(Eq.~\ref*{der:clock:blind:three-matrices})};
\hyperref[der:clock:blind:three-determinants]{full
phase determinant census
(Eq.~\ref*{der:clock:blind:three-determinants})};
\hyperref[der:clock:blind:hybrid]{minimal
channel switch
(Eq.~\ref*{der:clock:blind:hybrid})}.
\end{theorem}

\begin{proposition}[Why extra pure shifts are not independent information]
\label{thm:clock:blind:pure-no-go}
The kernel \(\Phi_4\)
of \(\mathcal L_{\rm pair}\)
is invariant under \(U\);
hence any family of readers
obtained only by shifting
the \emph{same} pair-sum
rows has the same blind plane.
Likewise the pure-fold
blind line is invariant
under \(W_{\rm ret}\).
In particular
\begin{equation}
 \bigcap_{n\in\mathbb Z}
 \ker(\mathcal L_{\rm pair}U^n)
 =\Phi_4,\qquad
 \bigcap_{n\in\mathbb Z}
 \ker(F_{\rm fold}W_{\rm ret}^n)
 \supseteq\mathbb R(\mathbf1_6,-\mathbf1_6).
 \label{eq:clock:blind:pure-no-go}
\end{equation}
A new signed channel
or selected refinement is
therefore logically distinct
from watching more ticks
of an unchanged reader.
Proof:
\hyperref[der:clock:blind:shift-invariance]{two exact
blind invariance arguments
(Eq.~\ref*{der:clock:blind:shift-invariance})}.
\end{proposition}

\subsection{Faithful twelve-port reading and limits of nine-port views}
\label{sec:clock:17}

Let \(R=\operatorname{span}_{\mathbb R}\{e_4,\ldots,e_{15}\}\). The original raw law has \(e_{16}^2=e_0\), with \(e_0\) multiplicative unit. Define \(\chi_+(ae_0+be_{16})=a+b\) on the anchor plane. For the ordered product define \(G_{rs}=\chi_+(e_{4+r}e_{4+s})\). The coefficient clock \(U\) is the twelve-cycle, not \(L_{e_{16}}\). Every reader below specifies its exact input and output carrier.

\begin{theorem}[Twelve exact signed raw ports]
\label{thm:clock:17:twelve}
The twelve readings \(\mathfrak P(x)_r=\chi_+(xe_{4+r})\) recover every rim coefficient of \(x\in R\), without quotienting either half-period carrier.
\begin{equation}
 \det G=129600=360^2,\quad
 \mathfrak P(x)=G^{\mathsf T}x,\quad
 x=(G^{\mathsf T})^{-1}\mathfrak P(x).
 \label{eq:clock:17:twelve}
\end{equation}
Proof: \hyperref[der:clock:17:matrix]{Eq.~\ref*{der:clock:17:matrix}}; \hyperref[der:clock:17:invert]{Eq.~\ref*{der:clock:17:invert}}.
\end{theorem}

\begin{theorem}[Both half-period carriers are visible]
\label{thm:clock:17:half}
The \(U^6\)-even and \(U^6\)-odd subspaces are each six-dimensional, are invariant under \(G\), and each has an invertible signed raw reader.
\begin{equation}
 \det G|_{N_+}=1296=36^2,\qquad
 \det G|_{N_-}=100=10^2,\qquad
 N_+\oplus N_-=R.
 \label{eq:clock:17:half}
\end{equation}
Proof: \hyperref[der:clock:17:block]{Eq.~\ref*{der:clock:17:block}}.
\end{theorem}

\begin{theorem}[Three-port and nine-coordinate operator envelope are selected]
\label{thm:clock:17:nine}
For the specifically chosen three-coordinate inclusion \(\Xi\) and the positive-character three-consecutive-port reader \(P_r^c\) defined earlier, the induced map \(\mathcal M_r=\operatorname{diag}(P_r^c,P_r^c,P_r^c)\) is bijective on \(M_3(\mathbb R)\). This nine-coordinate statement is not recovery of a general twelve-coordinate rim vector.
\begin{equation}
 \operatorname{rank}P_r^c=3\ (0\le r<12),\qquad
 \det P_r^c=(3,2,-3,-2)^{\times3},\qquad
 \det\mathcal M_r=(\det P_r^c)^3\ne0.
 \label{eq:clock:17:nine}
\end{equation}
Proof: \hyperref[der:clock:17:operator]{Eq.~\ref*{der:clock:17:operator}}.
\end{theorem}

\begin{proposition}[A twelve-port inverse cannot cure an arbitrary three-port lift]
\label{thm:clock:17:lift}
Even with the twelve-port map \(G^{\mathsf T}\) bijective, a selected three-row restriction \(QG^{\mathsf T}\iota\) need not be injective for every injective lift \(\iota\). No event law or physical port selection follows.
\begin{equation}
 \det G\ne0\quad\not\Longrightarrow\quad
 \operatorname{rank}(QG^{\mathsf T}\iota)=3
 \quad\text{for every }\iota:\mathbb R^3\hookrightarrow R.
 \label{eq:clock:17:lift}
\end{equation}
Proof: \hyperref[der:clock:17:counter]{Eq.~\ref*{der:clock:17:counter}}.
\end{proposition}

The multi-left-word realization of these coefficients is developed separately. Nothing in a full-rank linear reader chooses which raw-compatible port is physically activated; the four signed channels, diagonal groups and forbidden fifth/sixth binary windows are unchanged.

\subsection{Six-port exact tomography of the negative half-cycle carrier}
\label{sec:clock:18}

The real half-period-antisymmetric rim carrier \(N_-=\ker(U^6+I_R)\) has dimension six, equivalently complex dimension three under \(J=U^3|_{N_-}\), \(J^2=-I\). Define \(w(t)=\sum_{j=0}^5t_j(e_{4+j}-e_{10+j})\). Only \emph{admitted probe sums} with shifts \(d=1,2,3,4\) are used below; they are not new binary products at the forbidden distances five and six.

\begin{theorem}[Four admissible window-sum observability ranks]
\label{thm:clock:18:window}
For \(\mathscr T_d(w)_r=\chi_+((e_{4+r}+e_{4+[r+d]_{12}})w)\), the second accepted window alone misses precisely the axial real two-plane. The other three accepted pair-sum readers are injective on \(N_-\).
\begin{equation}
 \operatorname{rank}_{\mathbb R}(\mathscr T_1,\mathscr T_2,
 \mathscr T_3,\mathscr T_4)=(6,4,6,6),\qquad
 \ker(\mathscr T_2|_{N_-})=\Phi_4.
 \label{eq:clock:18:window}
\end{equation}
Proof: \hyperref[der:clock:18:factor]{Eq.~\ref*{der:clock:18:factor}}.
\end{theorem}

\begin{theorem}[An exact six-by-six raw port inverse]
\label{thm:clock:18:six}
Take four outputs of accepted window two at phases \(0,1,2,3\) and two outputs of accepted window one at phases \(0,1\). Together these six scalars recover all six independent signed-antipodal coefficients.
\begin{equation}
 \det M_6=200,\qquad
 t=M_6^{-1}\,\bigl(
 \mathscr T_2(w)_{0:3},\,\mathscr T_1(w)_{0:1}\bigr)^{\mathsf T}.
 \label{eq:clock:18:six}
\end{equation}
Proof: \hyperref[der:clock:18:matrix]{Eq.~\ref*{der:clock:18:matrix}}; \hyperref[der:clock:18:inverse]{Eq.~\ref*{der:clock:18:inverse}}.
\end{theorem}

\begin{proposition}[The two-dimensional missing mode is not a lost physics state]
\label{thm:clock:18:limit}
A blind two-plane in one selected reader is an observability property, not a state deletion. An invertible six-port reconstruction does not select when the ports fire, does not measure \(N_+\), and does not establish an electromagnetic or quantum measurement law.
\begin{equation}
 \dim N_-=6,\qquad
 \dim\ker\mathscr T_2=2,\qquad
 \operatorname{rank}\mathscr T_2=4,\qquad
 \operatorname{rank}M_6=6.
 \label{eq:clock:18:limit}
\end{equation}
Proof: \hyperref[der:clock:18:scope]{Eq.~\ref*{der:clock:18:scope}}.
\end{proposition}

The three internal \(2+2+2\) complex carrier modes are a finer subdivision of \(N_-\), not the clock's real \(3+3+6\) full-rim slices. All conclusions are conditional on the declared linear port family.

\subsection{Forbidden raw windows and nonzero left-nested associator transports}
\label{sec:clock:19}

On the original basis \(e_0,\ldots,e_{16}\), \(e_{16}^2=e_0\) and all rim squares are \(-e_0\). Fix distinct rim addresses \(r,s\) of cyclic distance five or six. Their binary product \(e_{4+r}e_{4+s}=0_V\) is exactly forbidden. Throughout this subsection \(\operatorname{As}(x,y,z)=(xy)z-x(yz)\), and every four-word expression carries its displayed left-nested parentheses.

\begin{theorem}[The zero binary window generates a nonzero nested operator]
\label{thm:clock:19:as}
The vanishing of a forbidden binary product does not imply vanishing of a triple associator containing a repeated rim element.
\begin{equation}
e_{4+r}e_{4+s}=0_V,\quad
 -\operatorname{As}(e_{4+r},e_{4+r},e_{4+s})=e_{4+s}\qquad
 \bigl(\Delta(r,s)\in\{5,6\}\bigr).
\label{eq:clock:19:as}
\end{equation}
Proof: \hyperref[der:clock:19:triple]{Eq.~\ref*{der:clock:19:triple}}.
\end{theorem}

\begin{theorem}[All three forbidden directed transports are recovered]
\label{thm:clock:19:operators}
Let \(P_r\) select the single coefficient at address \(r\). Each forbidden distinct pair defines a rank-one \emph{derived} transport; summing the appropriate twelve operators yields the indicated cyclic coefficient permutation.
\begin{equation}
F_{s,r}x:=-\operatorname{As}(P_rx,e_{4+r},e_{4+s})
 =x_r e_{4+s},\qquad
 \sum_rF_{r+d,r}=U^d\quad (d\in\{5,-5,6\}).
\label{eq:clock:19:operators}
\end{equation}
Proof: \hyperref[der:clock:19:rankone]{Eq.~\ref*{der:clock:19:rankone}}; \hyperref[der:clock:19:clock]{Eq.~\ref*{der:clock:19:clock}}.
\end{theorem}

\begin{theorem}[The full four-word directed fifth/sixth returns are different]
\label{thm:clock:19:fourword}
All \(36\) indicated directed source pairs have been re-evaluated from the full signed raw table: orientation and anchor output distinguish three separate cases although every corresponding binary pair is forbidden.
\begin{equation}
\begin{aligned}
 \mathcal B(r,r+5)&=2(-1)^rp_-,\\
 \mathcal B(r,r-5)&=0_V,\\
 \mathcal B(r,r+6)&=2p_+,
 \end{aligned}\qquad
 \mathcal B(r,s)=\sum_{t=0}^{11}(((e_{4+r}e_{4+t})e_{4+s})e_{4+t}).
\label{eq:clock:19:fourword}
\end{equation}
Proof: \hyperref[der:clock:19:evaluate]{Eq.~\ref*{der:clock:19:evaluate}}; \hyperref[der:clock:19:census]{Eq.~\ref*{der:clock:19:census}}.
\end{theorem}

\begin{proposition}[Four-word orientation is information, not automatic event selection]
\label{thm:clock:19:limit}
The nested operator distinguishes an oriented fifth window but does not supply a rule selecting \(+5\) rather than \(-5\) at a physical event. The parity factor \((-1)^r\) is determined by the address and is not a freely added event bit.
\begin{equation}
\mathcal B(r,r+5)\ne\mathcal B(r,r-5)
 \quad\text{while}\quad
 e_{4+r}e_{4+[r\pm5]_{12}}=0_V.
\label{eq:clock:19:limit}
\end{equation}
Proof: \hyperref[der:clock:19:negative]{Eq.~\ref*{der:clock:19:negative}}.
\end{proposition}

The original \(5\)/\(6\) binary exclusions remain zero in all cases. This subsection identifies an exact nested-algebraic mechanism without replacing the accepted windows \(1\)--\(4\), the clock's distinct anchor actions, or any later event law.

\subsection{Integral clock boundary, cut, winding and selected long-cycle extensions}
\label{sec:clock:20}

The coefficient clock \(U\) has exact order twelve, whereas a nonnegative iteration count \(n\) carries unwrapped information. This distinction is an integer-module statement, not an assertion that physical time has a twelve-step period. Define the oriented integral clock-edge module \(C_1=\mathbb Z\langle a_0,\ldots,a_{11}\rangle\) and the vertex module \(C_0=\mathbb Z\langle e_4,\ldots,e_{15}\rangle\), where the latter uses original basis labels solely as integral coefficient coordinates.

\begin{theorem}[Exact integral cycle homology in its specified chain model]
\label{thm:clock:20:boundary}
The image is precisely the rank-eleven zero-sum integer vertex lattice; the only integral one-cycle is the primitive oriented full circuit. This is a chosen one-dimensional clock chain complex, not a determination of higher-dimensional cell topology.
\begin{equation}
\partial_{\rm clk}a_r=e_{4+[r+1]_{12}}-e_{4+r},\qquad
 \ker_{\mathbb Z}\partial_{\rm clk}
 =\mathbb Z\sum_{r=0}^{11}a_r,\qquad
 \operatorname{rank}_{\mathbb Z}\partial_{\rm clk}=11.
\label{eq:clock:20:boundary}
\end{equation}
Proof: \hyperref[der:clock:20:boundary]{Eq.~\ref*{der:clock:20:boundary}}.
\end{theorem}

\begin{theorem}[Cut commutator and unavoidable wrap correction]
\label{thm:clock:20:cut}
The real diagonal representative index cannot satisfy a globally exact Heisenberg-like commutation relation \([D,U]=U\) on this finite carrier.
\begin{equation}
D_{\rm cut}e_{4+r}=re_{4+r},\quad
 R_{\rm wrap}e_{15}=e_4,\quad
 [D_{\rm cut},U]=U-12R_{\rm wrap}.
\label{eq:clock:20:cut}
\end{equation}
Proof: \hyperref[der:clock:20:wrap]{Eq.~\ref*{der:clock:20:wrap}}.
\end{theorem}

\begin{theorem}[Winding and parity labels are not recoverable from clock phase]
\label{thm:clock:20:winding}
The quotient \(w\) is a genuine nonnegative integer not contained in the cyclic operator \(U^n\). One clock return has not undone a prior write into an external history carrier.
\begin{equation}
n=12w+2q+b,\quad
 w\in\mathbb N_0,\ 0\le q<6,\ b\in\{0,1\},
 \qquad U^n=U^{2q+b}.
\label{eq:clock:20:winding}
\end{equation}
Proof: \hyperref[der:clock:20:division]{Eq.~\ref*{der:clock:20:division}}.
\end{theorem}

\begin{proposition}[Twelve, twenty-four, thirty and three-hundred-sixty are different statements]
\label{thm:clock:20:periods}
Longer integers may label distinct selected extensions, but none of these equalities makes \(U\) itself a cycle of length twenty-four or three hundred sixty.
\begin{equation}
U^{12}=U^{24}=U^{360}=I_R,\qquad
 U^{30}=U^6\ne I_R,\qquad
 \operatorname{lcm}(12,24,30,60)=120.
\label{eq:clock:20:periods}
\end{equation}
Proof: \hyperref[der:clock:20:returns]{Eq.~\ref*{der:clock:20:returns}}.
\end{proposition}

\begin{theorem}[A finite integer clock polynomial has an order-five cokernel]
\label{thm:clock:20:quotient5}
The selected integral clock polynomial defines a quotient of order five. Its residue coordinate is the alternating coefficient sum modulo five, not a new raw algebra element or an intrinsic fifth-window nonzero product.
\begin{equation}
S_0=U+U^{-1},\quad
 G_5=S_0^2-S_0-I_R,\quad
 \det G_5=5,\quad
 \operatorname{coker}_{\mathbb Z}(G_5)\cong\mathbb Z/5\mathbb Z.
\label{eq:clock:20:quotient5}
\end{equation}
Proof: \hyperref[der:clock:20:det5]{Eq.~\ref*{der:clock:20:det5}}; \hyperref[der:clock:20:cokernel]{Eq.~\ref*{der:clock:20:cokernel}}.
\end{theorem}

The cut, its rank-one wrap and the order-five cokernel are statements of integer arithmetic, not a physical clock duration, prime oracle or recurrence for the parent/child writer.

\subsection{Fifth/sixth forbidden pair labels, derived transport and symmetric blindness}
\label{sec:clock:21}

The original fifth- and sixth-distance rim products are the additive zero, but the \emph{sets of excluded ordered or unordered pairs} are well-defined finite combinatorial carriers. Define the independent real label spaces \(Q_5,Q_6\) on the twelve fifth-distance unordered edges and the six antipodal unordered pairs. Their basis labels are not the algebra elements \(e_i\) and do not assign nonzero values to the excluded binary products.

\begin{theorem}[Two different excluded-relation carriers and exact orders]
\label{thm:clock:21:carriers}
The \(+5\) unordered pair starting at \(r\) is unique modulo twelve; the antipodal pair starting at \(r\) is identified with that starting at \(r+6\). The induced successor clocks have exact orders twelve and six.
\begin{equation}
\dim Q_5=12,\quad \dim Q_6=6,\qquad
 (U_5^{\rm rel})^{12}=I_{Q_5},\quad
 (U_6^{\rm rel})^6=I_{Q_6}.
\label{eq:clock:21:carriers}
\end{equation}
Proof: \hyperref[der:clock:21:count]{Eq.~\ref*{der:clock:21:count}}.
\end{theorem}

\begin{theorem}[Two-to-one folding loses exactly six free coefficients]
\label{thm:clock:21:fold}
A selected pairing of the twelve fifth-distance labels into six groups gives a surjective forgetful map. It does not identify the \emph{raw pair positions}, which remain distinct, and one auxiliary bit per basis label cannot reconstruct arbitrary lost linear coefficients.
\begin{equation}
F_{5\to6}:Q_5\to Q_6,\quad
 F_{5\to6}b_{2q}^{(5)}
 =F_{5\to6}b_{2q+1}^{(5)}
 =b_q^{(6)},\quad
 \operatorname{rank}F_{5\to6}=6,\quad\dim\ker F_{5\to6}=6.
\label{eq:clock:21:fold}
\end{equation}
Proof: \hyperref[der:clock:21:null]{Eq.~\ref*{der:clock:21:null}}.
\end{theorem}

\begin{theorem}[Fifth-distance symmetric comparison has an exact blind plane]
\label{thm:clock:21:symmetric}
The symmetric sum of the two directed fifth-step transports loses the order-four two-plane even though each directed permutation is separately invertible.
\begin{equation}
S_5=U^5+U^{-5},\quad D_5=U^5-U^{-5},\qquad
 S_5^2-D_5^2=4I_R,\quad
 \ker S_5=\Phi_4,\quad\operatorname{rank}S_5=10.
\label{eq:clock:21:symmetric}
\end{equation}
Proof: \hyperref[der:clock:21:identity]{Eq.~\ref*{der:clock:21:identity}}; \hyperref[der:clock:21:blind]{Eq.~\ref*{der:clock:21:blind}}.
\end{theorem}

\begin{proposition}[Derived forbidden transports reconstruct the original clock]
\label{thm:clock:21:reconstruct}
The three sums of the explicitly bracketed associator transports constructed earlier satisfy the group relations above. They are not new raw fifth/sixth products, and identity means the identity on the twelve-coordinate rim only.
\begin{equation}
U^6U^{-5}=U,\quad U^6U^5=U^{-1},\qquad
 U^5U^{-5}=I_R.
\label{eq:clock:21:reconstruct}
\end{equation}
Proof: \hyperref[der:clock:21:typed]{Eq.~\ref*{der:clock:21:typed}}.
\end{proposition}

The two relation clocks \(U_5^{\rm rel}\) and \(U_6^{\rm rel}\) are different from \(U\) on the original rim; their cardinalities and folds do not encode which of the \(\mu_0,\mu_1,\mu_6\) anchor actions an event elects.

\subsection{Return folding, selected refinement and the exact Smith obstruction}
\label{sec:clock:22}

Let \(R_{\mathrm{ret}}=\mathbb R^6\oplus\mathbb R^6\) be the separate two-tag return coefficient carrier. Let \(T_6\) be the permutation of one cycle of six labels. Neither this carrier nor its refinement is the raw multiplication of two original basis elements. The original cyclic rim operator has \(U^{12}=I_R\), while the anchor retains \(e_{16}^2=e_0\).

\begin{theorem}[Pure clock folding loses a persistent line]
\label{thm:clock:22:fold}
Two pure periodic-clock folded readings cannot recover all twelve return coefficients. Their single missing line remains invisible under arbitrarily many repeated folds.
\begin{equation}
W_{\rm ret}=\begin{pmatrix}0&T_6\\I_6&0\end{pmatrix},\
 F_{\rm fold}=(I_6\ \ I_6),\quad
 \operatorname{rank}\binom{F_{\rm fold}}{F_{\rm fold}W_{\rm ret}}=11,\quad
 \ker\binom{F_{\rm fold}}{F_{\rm fold}W_{\rm ret}}
 =\mathbb R(\mathbf1_6,-\mathbf1_6).
\label{eq:clock:22:fold}
\end{equation}
Proof: \hyperref[der:clock:22:foldrank]{Eq.~\ref*{der:clock:22:foldrank}}; \hyperref[der:clock:22:nodescent]{Eq.~\ref*{der:clock:22:nodescent}}.
\end{theorem}

\begin{theorem}[A separately specified refinement has an invertible double read]
\label{thm:clock:22:refine}
The selected integer refinement \(B_{\rm ref}(x,y)=(x+T_6y,x)\) is invertible, and its second folded reading repairs all twelve coordinates. The value \(63\) is not a raw binary window-six product.
\begin{equation}
B_{\rm ref}=\begin{pmatrix}I_6&T_6\\I_6&0\end{pmatrix},
 \quad\mathcal H_{56}=\binom{F_{\rm fold}}{F_{\rm fold}B_{\rm ref}}
 =\begin{pmatrix}I_6&I_6\\2I_6&T_6\end{pmatrix},\quad
 \det\mathcal H_{56}=63.
\label{eq:clock:22:refine}
\end{equation}
Proof: \hyperref[der:clock:22:inverse]{Eq.~\ref*{der:clock:22:inverse}}.
\end{theorem}

\begin{theorem}[The selected double read satisfies an exact integer recurrence]
\label{thm:clock:22:recurrence}
The double reader conjugates the specified refinement to a two-step companion update. This recurrence is a \emph{selected algebraic transport}, not a writer law automatically derived from the periodic rim.
\begin{equation}
z_n=F_{\rm fold}B_{\rm ref}^{\,n}(x,y),\quad
 z_{n+2}=z_{n+1}+T_6z_n,\quad
 \mathcal H_{56}B_{\rm ref}
 =\begin{pmatrix}0&I_6\\T_6&I_6\end{pmatrix}\mathcal H_{56}.
\label{eq:clock:22:recurrence}
\end{equation}
Proof: \hyperref[der:clock:22:companion]{Eq.~\ref*{der:clock:22:companion}}.
\end{theorem}

\noindent For the classical identity, see \hyperref[card:clock:smith]{Smith normal form}; the application below uses its own stated carrier.

\begin{theorem}[Smith invariant 63 and its characteristic-three/seven obstruction]
\label{thm:clock:22:smith}
The rational/real double-reader is invertible but not unimodular over the integers. Exactly characteristics three and seven lose one rank after reduction.
\begin{equation}
\operatorname{SNF}_{\mathbb Z}(\mathcal H_{56})
 =\operatorname{diag}(1^{11},63),\quad
 \operatorname{coker}_{\mathbb Z}\mathcal H_{56}
 \cong\mathbb Z/63\mathbb Z,\quad
 \operatorname{rank}_{\mathbb F_p}\mathcal H_{56}
 =\begin{cases}11,&p\in\{3,7\},\\12,&p\notin\{3,7\}.\end{cases}
\label{eq:clock:22:smith}
\end{equation}
Proof: \hyperref[der:clock:22:cokernel]{Eq.~\ref*{der:clock:22:cokernel}}.
\end{theorem}

The historical fold and its refinement are different operators. Their respective rank eleven and rank twelve readings cannot be interchanged. No numerical result above chooses a physical event, a timing parameter or a parent-child action.

\subsection{Möbius exact-order projectors and the independent directed-edge root carrier}
\label{sec:clock:23}

Two number-theoretic and geometric constructions on the twelve-address clock must remain distinct: arithmetic Möbius inversion on divisors, and a selected bijection between rim addresses and the twelve oriented edges of a four-vertex graph. The latter uses ordinary real coefficient space and does not change the raw product or derive physical Hodge duality.

\begin{equationcard}
\phantomsection\label{card:clock:mobius}
\textbf{Arithmetic M\"obius inversion}\par For \(d\mid12\), \(P_{\Phi_d}=\sum_{c\mid d}\mu_{\rm ar}(d/c)F_c\) with \(F_c=\operatorname{proj}\ker(U^c-I_R)\). The exact-order rank is \(\varphi_{\rm ar}(d)\).
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:23:divisor]{Eq.~\ref*{der:clock:23:divisor}}.
\end{equationcard}

\begin{theorem}[Exact-order clock projectors by arithmetic Möbius inversion]
\label{thm:clock:23:mobius}
For every \(d\mid12\), the projector onto Fourier modes of exact multiplicative order \(d\) is recovered by ordinary divisor Möbius inversion. Its real rank is Euler's totient at this divisor.
\begin{equation}
F_d=\Pi_{12/d}=\operatorname{proj}\ker(U^d-I_R),\qquad
 P_{\Phi_d}=\sum_{c\mid d}\mu_{\rm ar}(d/c)\,F_c,\quad
 \operatorname{rank}P_{\Phi_d}=\varphi_{\rm ar}(d).
\label{eq:clock:23:mobius}
\end{equation} Here \(\varphi_{\rm ar}\) is Euler's totient function.
Proof: \hyperref[der:clock:23:divisor]{Eq.~\ref*{der:clock:23:divisor}}.
\end{theorem}

\begin{theorem}[Directed-edge incidence yields exactly the A3 root configuration]
\label{thm:clock:23:incidence}
Each clock address labels one of the twelve distinct directed edges of the complete graph on four vertices. Their incidence vectors are the twelve oriented roots of type \(A_3\) in the three-dimensional zero-sum subspace.
\begin{equation}
\epsilon(3m+u)=(m,q),\quad q=[m-u-1]_4\ne m,\quad
 D_{\rm ed}e_{4+3m+u}=v_q-v_m,\quad
 D_{\rm ed}D_{\rm ed}^{\mathsf T}
 =8\left(I_4-\frac{\mathbf1_4\mathbf1_4^{\mathsf T}}4\right).
\label{eq:clock:23:incidence}
\end{equation}
Proof: \hyperref[der:clock:23:all-ed]{Eq.~\ref*{der:clock:23:all-ed}}.
\end{theorem}

\begin{theorem}[Reversal even, gradient and cycle carrier ranks are 6+3+3]
\label{thm:clock:23:reversal}
Reversing the orientation of each of the six edge-pairs gives an orthogonal involution. Its symmetric six-space and antisymmetric six-space admit the displayed exact orthogonal gradient/cycle decomposition.
\begin{equation}
\begin{gathered}
P_{\rm odd,ed}=\frac{I-R_{\rm ed}}2,\quad
 P_{\rm grad}=\frac{D_{\rm ed}^{\mathsf T}D_{\rm ed}}8,\quad
 \\
P_{\rm cyc}=P_{\rm odd,ed}-P_{\rm grad},\quad
 \operatorname{rank}(I-P_{\rm odd,ed},P_{\rm grad},P_{\rm cyc})=(6,3,3).
\end{gathered}
\label{eq:clock:23:reversal}
\end{equation}
Proof: \hyperref[der:clock:23:project]{Eq.~\ref*{der:clock:23:project}}.
\end{theorem}

\begin{proposition}[Directed-edge reversal is not the rim antipodal return]
\label{thm:clock:23:distinction}
The chosen edge-reversal eigenspaces are not automatically the \(N_\pm\) half-period eigenspaces of \(U^6\). Their diagonal/root-fibre interactions can be tested without identifying either with spacetime.
\begin{equation}
R_{\rm ed}\ne U^6,\qquad
 P_{\rm grad}\Pi_4=0,\qquad
 \operatorname{rank}(P_{\rm grad}\Pi_3)=3.
\label{eq:clock:23:distinction}
\end{equation}
Proof: \hyperref[der:clock:23:different]{Eq.~\ref*{der:clock:23:different}}.
\end{proposition}

\begin{proposition}[A selected exterior complex structure is typed, not physical Hodge]
\label{thm:clock:23:duality}
Under the explicitly chosen isometry from the reversal-odd six-space to \(\bigwedge^2\mathbb R^4\), complementary-edge Hodge duality interchanges its gradient and cycle three-spaces, producing a compatible complex structure there. No four-dimensional physical manifold is assumed.
\begin{equation}
\star_{\rm ed}^2=P_{\rm odd,ed},\qquad
 J_{\rm ed}=\star_{\rm ed}(P_{\rm grad}-P_{\rm cyc}),\qquad
 J_{\rm ed}^{\mathsf T}=-J_{\rm ed},\quad
 J_{\rm ed}^2=-P_{\rm odd,ed}.
\label{eq:clock:23:duality}
\end{equation}
Proof: \hyperref[der:clock:23:star]{Eq.~\ref*{der:clock:23:star}}.
\end{proposition}

Arithmetic Möbius inversion, graph edge reversal and exterior duality are three separately typed constructions. No general prime-zero theorem, physical spacetime, or projection from the full algebra has been established.

\subsection{Raw left-multiplication envelope, all rim matrix units and mixed operator bridges}
\label{sec:clock:24}

Let \(V_{17}\) carry the original nonassociative raw multiplication \(\mu\), with \(e_{16}^2=e_0\) and \(e_0\) multiplicative unit. Write \(L_x(y)=xy\) for each \emph{single left multiplication}; composition of the \(L_x\) is associative as an operator operation, while multiplication of elements generally is not. Let \(F=\operatorname{span}(e_1,e_2,e_3)\) and \(R=\operatorname{span}(e_4,\ldots,e_{15})\) with \(FR=RF=0_V\) in the raw table.

\begin{theorem}[The ordered positive anchor form creates all rim matrix units]
\label{thm:clock:24:units}
Because the previously derived ordered positive character matrix \(B_+\) is invertible, each rim coefficient functional is represented uniquely by raw left multiplication with a rim vector. Four successive left maps then produce \emph{actual} matrix units extended by zero outside the rim.
\begin{equation}
\chi_+(y_rx)=x_r,\quad
 F^L_{s,r}=-L_{e_{4+s}}L_{e_1}^{\,2}L_{y_r},\quad
 F^L_{s,r}e_{4+t}=\delta_{rt}e_{4+s}.
\label{eq:clock:24:units}
\end{equation}
Proof: \hyperref[der:clock:24:dual]{Eq.~\ref*{der:clock:24:dual}}; \hyperref[der:clock:24:four-left]{Eq.~\ref*{der:clock:24:four-left}}.
\end{theorem}

\begin{theorem}[The rim projector and all clock shifts lie in the left-operator envelope]
\label{thm:clock:24:clock}
The algebra generated by the \(17\) raw left multiplication operators contains the rim identity and the specified cyclic clock, even though the clock is not left multiplication by \(e_{16}\) itself.
\begin{equation}
F^L_{s,r}F^L_{u,v}=\delta_{ru}F^L_{s,v},\quad
 P_R=\sum_{r=0}^{11}F^L_{r,r},\quad
 U=I_{17}-P_R+\sum_{r=0}^{11}F^L_{[r+1]_{12},r}.
\label{eq:clock:24:clock}
\end{equation}
Proof: \hyperref[der:clock:24:matrix-law]{Eq.~\ref*{der:clock:24:matrix-law}}.
\end{theorem}

\begin{theorem}[All 36 mixed arm-rim commutators are independent]
\label{thm:clock:24:mixed}
Despite the raw binary wall \(FR=RF=0_V\), the \emph{commutators of left multiplication maps} transport information in both directions between the arm and rim coefficient carriers.
\begin{equation}
[L_{e_i},L_v]\big|_{F\oplus R}
 =\begin{pmatrix}
 0&e_i\,v^{\mathsf T}B_+\\
 v\,M_{i,:}&0
 \end{pmatrix},\quad
 M=\begin{pmatrix}1&-1&1\\1&1&-1\\-1&1&1\end{pmatrix},\
 \det M=4.
\label{eq:clock:24:mixed}
\end{equation}
Proof: \hyperref[der:clock:24:comm]{Eq.~\ref*{der:clock:24:comm}}; \hyperref[der:clock:24:independent]{Eq.~\ref*{der:clock:24:independent}}.
\end{theorem}

\begin{theorem}[Every 15-by-15 matrix unit occurs as a two-left-word restriction]
\label{thm:clock:24:all15}
On \(W_{15}=F\oplus R\), the raw positive-character matrix is a block-direct sum of the arm and rim readers. Two-left-word restrictions span all \(225\) real coordinate matrix units. The claim is about \emph{operator restrictions}, not a single raw binary multiplication or a gauge algebra.
\begin{equation}
B_{15}=(-M)\oplus B_+,\quad
 \det B_{15}=-518400,\quad
 \operatorname{span}_{\mathbb R}
 \{L_xL_y|_{W_{15}}:x,y\in W_{15}\}
 =\operatorname{End}_{\mathbb R}(W_{15}).
\label{eq:clock:24:all15}
\end{equation}
Proof: \hyperref[der:clock:24:rank225]{Eq.~\ref*{der:clock:24:rank225}}.
\end{theorem}

\begin{proposition}[A selected mixed two-plane supports a genuine complex structure]
\label{thm:clock:24:plane}
A particular ordered signed probe of the rim defines a mixed real two-plane with a complex structure after an exact scalar normalization. It is not the intrinsic quarter-clock \(J\) on \(N_-\).
\begin{equation}
v=\frac15(0,-1,2,0,-3,-4,0,1,-2,0,3,4)^{\mathsf T},\
 a=(1^6,-1^6)^{\mathsf T},\quad
 B_+^{\mathsf T}v=a,\quad
 [L_{e_i},L_v]^2|_{\operatorname{span}(e_i,v)}
 =-\frac{12}{5}I.
\label{eq:clock:24:plane}
\end{equation}
Proof: \hyperref[der:clock:24:planecheck]{Eq.~\ref*{der:clock:24:planecheck}}.
\end{proposition}

The operator identities furnish precisely typed bridges between arms and rim without ever redefining their zero mixed \emph{raw} binary products. An arm label cannot be selected by any scalar polynomial in \(U\) alone, since \(U|_F=I_F\).

\subsection{Exact raw associator seam, diagonal kernel and its three real clock slices}
\label{sec:clock:25}

In the original nonassociative algebra let \(e_{16}^2=e_0\) with \(e_0\) the multiplicative unit, and let the cyclic rim basis be \(e_{4+r}\), \(r\bmod12\). The two directed distance-two rim products are admitted and have positive raw sign. Define the strictly bracketed associator \(\operatorname{As}(x,y,z)=(xy)z-x(yz)\). A new real endomorphism may be defined \emph{from} this raw three-factor expression without changing the original binary multiplication.

\begin{theorem}[Twelve exact three-point associator seam vectors]
\label{thm:clock:25:raw}
For each of the twelve rim addresses, the algebraic associator across the two distance-two neighbours is exactly their oriented difference, never zero. This identity is a raw multiplication calculation, not a physical torsion tensor.
\begin{equation}
\operatorname{As}(e_{4+[r-2]_{12}},e_{4+r},
 e_{4+[r+2]_{12}})
 =e_{4+[r+2]_{12}}-e_{4+[r-2]_{12}}\ne0_V.
\label{eq:clock:25:raw}
\end{equation}
Proof: \hyperref[der:clock:25:triple]{Eq.~\ref*{der:clock:25:triple}}.
\end{theorem}

\begin{theorem}[A skew clock seam has rank eight and a precise rank-four kernel]
\label{thm:clock:25:kernel}
Extending these twelve raw associator outputs linearly defines \(\mathcal A\). Its entire kernel is the four-dimensional diagonal-sum coefficient carrier, not the full half-period-positive six-space.
\begin{equation}
\mathcal A=U^2-U^{-2},\quad
 \mathcal A^{\mathsf T}=-\mathcal A,\quad
 \mathcal A^2=-3(I_R-\Pi_3),\quad
 \ker\mathcal A=\operatorname{im}\Pi_3,\quad
 \operatorname{rank}\mathcal A=8.
\label{eq:clock:25:kernel}
\end{equation}
Proof: \hyperref[der:clock:25:poly]{Eq.~\ref*{der:clock:25:poly}}; \hyperref[der:clock:25:kernel]{Eq.~\ref*{der:clock:25:kernel}}.
\end{theorem}

\begin{theorem}[The seam defines a complex structure only on the diagonal contrast carrier]
\label{thm:clock:25:complex}
On the eight-dimensional real complement of the four diagonal sums, the normalized seam is an orthogonal complex structure. It is distinct from \(J=U^3|_{N_-}\), whose domain is a six-dimensional carrier.
\begin{equation}
K_D=\ker\Pi_3,\quad
 J_{\rm seam}=\frac1{\sqrt3}\mathcal A\big|_{K_D},\quad
 J_{\rm seam}^2=-I_{K_D},\quad
 J_{\rm seam}^{\mathsf T}=-J_{\rm seam}.
\label{eq:clock:25:complex}
\end{equation}
Proof: \hyperref[der:clock:25:complex]{Eq.~\ref*{der:clock:25:complex}}.
\end{theorem}

\begin{theorem}[All three real clock slices survive the seam with precise ranks]
\label{thm:clock:25:slices}
The \(3+3+6\) decomposition by \(U^3\) commutes with \(\mathcal A\) and \(\Pi_3\). The seam has ranks \(2,2,4\) on the three slices, and the diagonal kernel meets them in dimensions \(1,1,2\).
\begin{equation}
\begin{array}{c|ccc}
 &\mathcal S^{\rm clk}_+&\mathcal S^{\rm clk}_-&\mathcal S^{\rm clk}_{\rm osc}\\\hline
 \dim&3&3&6\\
 \operatorname{rank}\mathcal A&2&2&4\\
 \dim\ker\mathcal A&1&1&2
 \end{array}.
\label{eq:clock:25:slices}
\end{equation}
Proof: \hyperref[der:clock:25:intersections]{Eq.~\ref*{der:clock:25:intersections}}.
\end{theorem}

\begin{proposition}[Diagonal A3 roots are invisible to the isolated seam]
\label{thm:clock:25:roots}
For the three differences of consecutive diagonal sums, the isolated seam vanishes identically. Consequently obtaining a nontrivial weighted root response requires a \emph{separately defined} operator that changes the root input before \(\mathcal A\) acts; it cannot be attributed to \(\mathcal A\) alone.
\begin{equation}
d_t=\sum_{a=0}^{2}e_{4+t+4a},\
 \alpha_i=d_{i-1}-d_i\ (i=1,2,3),\qquad
 \mathcal A\alpha_i=0_V.
\label{eq:clock:25:roots}
\end{equation}
Proof: \hyperref[der:clock:25:rootzero]{Eq.~\ref*{der:clock:25:rootzero}}.
\end{proposition}

A raw associator may be interpreted as a \emph{coefficient seam} or an oriented difference, but a physical torsion tensor, frame solder, dynamical damping or event-clock coupling requires a separately proven typed bridge. No inferred Flag completion or physical manifold is used.

\subsection{The primitive signed-shadow A2 lattice and its exact hexagonal two-tick action}
\label{sec:clock:26}

The original ordered negative anchor character \(\chi_-(ae_0+be_{16})=a-b\) is fixed by the relation \(e_{16}^2=e_0\). On the real twelve-dimensional rim define the signed raw reader matrix \(B_-=(\chi_-(e_{4+r}e_{4+s}))_{r,s=0}^{11}\). Its nullspace is a \emph{real two-plane}; the lattice below concerns the integer points in this raw-defined plane, not an assumed spatial honeycomb, a parent-child writer, or a physical length scale.

\begin{theorem}[Two explicit integer blind directions and exact primitive A2 Gram]
\label{thm:clock:26:lattice}
The negative-character ordered reader has rank ten. Its integral null lattice has the explicitly given primitive basis \(b_1,b_2\), whose coefficient Gram form is eight times the conventional \(A_2\) root Gram.
\begin{equation}
\begin{gathered}
B_-b_1=B_-b_2=0,\quad
 \\
b_1=(1,2,1,1,0,-1,-1,-2,-1,-1,0,1)^{\mathsf T},\quad
 \\
b_2=(0,-1,-1,-2,-1,-1,0,1,1,2,1,1)^{\mathsf T},\quad
 \\
(b_i^{\mathsf T}b_j)_{ij}
 =8\begin{pmatrix}2&-1\\-1&2\end{pmatrix}.
\end{gathered}
\label{eq:clock:26:lattice}
\end{equation}
Proof: \hyperref[der:clock:26:vectors]{Eq.~\ref*{der:clock:26:vectors}}; \hyperref[der:clock:26:gram]{Eq.~\ref*{der:clock:26:gram}}; \hyperref[der:clock:26:primitive]{Eq.~\ref*{der:clock:26:primitive}}.
\end{theorem}

\begin{theorem}[Two clock ticks act as an integral hexagonal rotation]
\label{thm:clock:26:twotick}
The original address permutation \(U^2\) preserves the entire primitive negative-reader null lattice. In its ordered basis \(b_1,b_2\), the exact action has trace one, determinant one and order six.
\begin{equation}
U^2b_1=-b_2,\quad U^2b_2=b_1+b_2,\quad
 T=\begin{pmatrix}0&1\\-1&1\end{pmatrix},\quad
 T^2-T+I_2=0,\ T^3=-I_2,\ T^6=I_2.
\label{eq:clock:26:twotick}
\end{equation}
Proof: \hyperref[der:clock:26:matrix]{Eq.~\ref*{der:clock:26:matrix}}.
\end{theorem}

\begin{theorem}[The signed shadow distinguishes half-return from full return]
\label{thm:clock:26:halfsign}
Three consecutive two-tick steps reverse the two independent lattice directions; six return. A scalar squared norm cannot record this sign reversal, although an oriented signed reader can do so when it has the appropriate domain.
\begin{equation}
U^6b_i=-b_i,\quad U^{12}b_i=b_i,\qquad
 \|U^6x\|_{\rm coef}^2=\|x\|_{\rm coef}^2,\quad
 U^6x\ne x\quad(0\ne x\in\ker B_-).
\label{eq:clock:26:halfsign}
\end{equation}
Proof: \hyperref[der:clock:26:parity]{Eq.~\ref*{der:clock:26:parity}}.
\end{theorem}

\begin{proposition}[A2 geometry from a reader kernel is not spatial honeycomb geometry]
\label{thm:clock:26:scope}
The normalized integer two-plane gives the familiar six nearest root directions and a hexagonal/triangular coefficient lattice, but does not select an embedding into the arm carrier, a geometry of parent and child cells, the Lorentz/null rays or an external measurement scale.
\begin{equation}
\begin{gathered}
\|m b_1+n b_2\|_{\rm coef}^2
 =16(m^2-mn+n^2),\quad
 \\
\{(m,n):m^2-mn+n^2=1\}
 =\{(\pm1,0),(0,\pm1),(1,1),(-1,-1)\}.
\end{gathered}
\label{eq:clock:26:scope}
\end{equation}
Proof: \hyperref[der:clock:26:six]{Eq.~\ref*{der:clock:26:six}}.
\end{proposition}

The A2 norm and even-tick rotation are directly determined by the signed RAW character and clock, with no fitted angle or golden parameter. The negative reader's blindness is an exact information-loss statement for that single reader, not a removal of genuine algebraic states.

\subsection{Signed clock transport and the strict boundary between quadratic and raw multiplication invariance}
\label{sec:clock:27}

Let \(V_{17}=\operatorname{span}_{\mathbb R}\{e_0,\ldots,e_{16}\}\) with \(e_{16}^2=e_0\), \(e_0\) its multiplicative identity, and \(R=\operatorname{span}\{e_{4+\langle r\rangle_{12}}:r\in\mathbb Z/12\mathbb Z\}\). The raw ordered product is bilinear but not assumed associative. The address clock \(U e_{4+\langle r\rangle_{12}}=e_{4+\langle r+1\rangle_{12}}\) is distinct from \(L_{e_{16}}\). Define a sign operator \(D_{\rm sgn} e_{4+\langle r\rangle_{12}}=(-1)^re_{4+\langle r\rangle_{12}}\) and the selected signed transport \(V_{\rm sgn}=UD_{\rm sgn}\) on \(R\). No transport is identified with the election of a physical event.

\begin{theorem}[The exact twelve-step signed clock]
\label{thm:clock:27:signed}
On the declared rim coefficient carrier, the signed transport is orthogonal, its square is the negative two-tick shift, and its twelfth power returns exactly. The sign reversal after two steps is not a new negative binary rim product.
\begin{equation}
V_{\rm sgn}^2=-U^2,\qquad V_{\rm sgn}^{12}=I_R,\qquad V_{\rm sgn}^{\mathsf T}V_{\rm sgn}=I_R.
\label{eq:clock:27:signed}
\end{equation}
Proof: \hyperref[der:clock:27:signed:step]{Eq.~\ref*{der:clock:27:signed:step}}; \hyperref[der:clock:27:signed:orth]{Eq.~\ref*{der:clock:27:signed:orth}}.
\end{theorem}

\begin{theorem}[A signed raw quadratic form preserved by two different transports]
\label{thm:clock:27:quadratic}
With \(\chi_+(ae_0+be_{16})=a+b\), use the ordered rim reader \(G\) of \ref{thm:clock:17:twelve}, with entries \(G_{rs}=\chi_+(e_{4+\langle r\rangle_{12}}e_{4+\langle s\rangle_{12}})\) and \(S_G=G+G^{\mathsf T}\). The quadratic is computed from the original bilinear product, without silently symmetrizing the product itself. Both \(U\) and \(V_{\rm sgn}\) preserve that quadratic; \(S_G\) need not be positive definite.
\begin{equation}
q_+(x)=\chi_+(x^2)=\tfrac12x^{\mathsf T}S_Gx,\qquad U^{\mathsf T}S_GU=V_{\rm sgn}^{\mathsf T}S_GV_{\rm sgn}=S_G.
\label{eq:clock:27:quadratic}
\end{equation}
Proof: \hyperref[der:clock:27:quadratic:sym]{Eq.~\ref*{der:clock:27:quadratic:sym}}; \hyperref[der:clock:27:quadratic:matrix]{Eq.~\ref*{der:clock:27:quadratic:matrix}}.
\end{theorem}

\begin{proposition}[Forty-eight ordered RAW failures obstruct multiplicativity]
\label{thm:clock:27:notraw}
The signed quadratic invariance does not extend to the full ordered RAW table. Its specific antisymmetric information is lost by the quadratic probe. Since rim products lie in the anchor plane and \(V_{\rm sgn}\) is defined only on \(R\), any proposed extension must also state how it acts on the anchors and arms.
\begin{equation}
\#\{(r,s):(V_{\rm sgn}^{\mathsf T}GV_{\rm sgn})_{rs}\ne G_{rs}\}=48,\qquad V_{\rm sgn}^{\mathsf T}GV_{\rm sgn}\ne G.
\label{eq:clock:27:notraw}
\end{equation}
Proof: \hyperref[der:clock:27:notraw:count]{Eq.~\ref*{der:clock:27:notraw:count}}.
\end{proposition}

\begin{proposition}[Moving reference frames are defined readers, not event selectors]
\label{thm:clock:27:moving}
If \(\mathcal L^{\rm mov}_0\subset R\) is any chosen readout domain, transport it covariantly to \(\mathcal L^{\rm mov}_j=V_{\rm sgn}^j\mathcal L^{\rm mov}_0\). A state \(x_j\in \mathcal L^{\rm mov}_j\) is compared in the fixed reference by \(V_{\rm sgn}^{-j}x_j\). This construction preserves dimension but neither selects the label \(j\) nor determines a future writer branch.
\begin{equation}
\mathcal L^{\rm mov}_j=V_{\rm sgn}^j\mathcal L^{\rm mov}_0,\quad x_j\in \mathcal L^{\rm mov}_j\Longleftrightarrow V_{\rm sgn}^{-j}x_j\in \mathcal L^{\rm mov}_0,\quad \dim \mathcal L^{\rm mov}_j=\dim \mathcal L^{\rm mov}_0.
\label{eq:clock:27:moving}
\end{equation}
Proof: \hyperref[der:clock:27:moving:inverse]{Eq.~\ref*{der:clock:27:moving:inverse}}.
\end{proposition}

The four signed odd/even channels, four diagonal sums, raw acceptance distances \(1,\ldots,4\), and raw-zero distances \(5,6\) remain separate data types. Quadratic covariance cannot replace the missing direction-sensitive reader or the parent/child event label.

\subsection{Six-phase conjugation of rim operators}
\label{sec:clock:28}

The two-tick clock acts on linear operators on the rim by conjugation. This is an operator action, distinct from the action of the clock on rim vectors.

\begin{theorem}[Two-tick conjugation has order dividing six]
\label{thm:clock:28:orbit}
For \(A\in\operatorname{End}(R)\), write \(\operatorname{Ad}_{U^2}(A)=U^2AU^{-2}\). The orbit of \(A\) has period dividing six. Squaring the signed clock gives the same conjugation.
\begin{equation}
(\operatorname{Ad}_{U^2})^6=\mathrm{id}_{\operatorname{End}(R)},\qquad
\operatorname{Ad}_{V_{\rm sgn}^2}=\operatorname{Ad}_{U^2}.
\label{eq:clock:28:orbit}
\end{equation}
Proof: \hyperref[der:clock:28:orbit:conj]{Eq.~\ref*{der:clock:28:orbit:conj}}.
\end{theorem}

\subsection{Golden return polynomial and the Lambda ladder}
\label{sec:clock:29}

Keep the anchor identity \(e_{16}^2=e_0\) and the genuine rim period \(U^{12}=I_R\). On the separately chosen six-pair return carrier \(R_{\rm ret}=\mathbb R^6\oplus\mathbb R^6\), let \(T_6=U_{\mathrm{pair}}\) be the cyclic six-permutation. The refinement below is explicitly selected; the raw twelve-cycle alone has no algebraic command forcing this refinement or choosing a golden physical unit.

\begin{theorem}[An invertible block refinement on the paired return carrier]
\label{thm:clock:29:refinement}
Define \(B_{\rm ref}(x,y)=(x+T_6y,x)\) and fold \(F_{\rm fold}(x,y)=x+y\). The map is invertible over the integers, even though a single folded observation loses six degrees of freedom.
\begin{equation}
B_{\rm ref}=\begin{pmatrix}I_6&T_6\\I_6&0\end{pmatrix},\quad B_{\rm ref}^{-1}(u,v)=(v,T_6^{-1}(u-v)),\quad \det B_{\rm ref}=-1.
\label{eq:clock:29:refinement}
\end{equation}
Proof: \hyperref[der:clock:29:refinement:block]{Eq.~\ref*{der:clock:29:refinement:block}}.
\end{theorem}

\begin{theorem}[The Fibonacci characteristic polynomial arises on the declared uniform subspace]
\label{thm:clock:29:golden}
On the two-dimensional invariant subspace spanned by \((\mathbf1_6,0)\) and \((0,\mathbf1_6)\), the chosen refinement has the classical Fibonacci companion matrix. Its positive characteristic root is the golden ratio. This is a direct result of the declared refinement, not a unique weight derived from all 289 raw products.
\begin{equation}
Q=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad \det(zI_2-Q)=z^2-z-1,\quad \operatorname{spec}Q=\{\varphi,-\varphi^{-1}\},\quad \varphi=\frac{1+\sqrt5}{2}.
\label{eq:clock:29:golden}
\end{equation}
Proof: \hyperref[der:clock:29:golden:restriction]{Eq.~\ref*{der:clock:29:golden:restriction}}; \hyperref[der:clock:29:golden:root]{Eq.~\ref*{der:clock:29:golden:root}}.
\end{theorem}

\noindent For the classical identity, see \hyperref[card:algebra:cassini]{Cassini's identity}; the application below uses its own stated carrier.

\begin{theorem}[A selected Fibonacci return yields Cassini's classical determinant identity]
\label{thm:clock:29:cassini}
With \(F_0=0,F_1=1\) and \(F_{n+1}=F_n+F_{n-1}\), the matrix powers on this two-dimensional carrier immediately give Cassini's identity. Its provenance is a chosen return block followed by elementary integer matrix algebra, not the unrefined raw multiplication table.
\begin{equation}
Q^n=\begin{pmatrix}F_{n+1}&F_n\\F_n&F_{n-1}\end{pmatrix},\quad F_{n+1}F_{n-1}-F_n^2=(-1)^n\quad(n\ge1).
\label{eq:clock:29:cassini}
\end{equation}
Proof: \hyperref[der:clock:29:cassini:induction]{Eq.~\ref*{der:clock:29:cassini:induction}}.
\end{theorem}

\begin{theorem}[Two-fold reconstruction and its exact integer obstruction]
\label{thm:clock:29:tworead}
Two consecutive folds are an invertible twelve-coordinate observation over \(\mathbb Q\), with determinant \(63\); their image over \(\mathbb Z\) has index \(63\). One fold alone cannot support a closed six-dimensional return rule. These are fixed properties of the selected refinement \(B_{\rm ref}\).
\begin{equation}
\mathcal H_{56}=\begin{pmatrix}F_{\rm fold}\\F_{\rm fold}B_{\rm ref}\end{pmatrix}=\begin{pmatrix}I_6&I_6\\2I_6&T_6\end{pmatrix},\quad\det\mathcal H_{56}=63,\quad\operatorname{SNF}(\mathcal H_{56})=\operatorname{diag}(1^{11},63).
\label{eq:clock:29:tworead}
\end{equation}
Proof: \hyperref[der:clock:29:tworead:det]{Eq.~\ref*{der:clock:29:tworead:det}}; \hyperref[der:clock:29:tworead:smith]{Eq.~\ref*{der:clock:29:tworead:smith}}; \hyperref[der:clock:29:tworead:nofold]{Eq.~\ref*{der:clock:29:tworead:nofold}}.
\end{theorem}

\begin{proposition}[Golden eigenvalues do not choose a Lambda ladder or a damping exponent]
\label{thm:clock:29:lambda}
For a separately chosen ladder \(\lambda_k=\varphi^{k/16}\), its complement relation is valid by exponent arithmetic, but the denominator 16, orientation and physical interpretation are not consequences of the matrix \(Q\).
\begin{equation}
\lambda_k\lambda_{16-k}=\varphi\quad(0\le k\le16),\qquad g^{32}=\varphi,\quad \lambda_1=g^2,\quad \text{only after both choices are declared}.
\label{eq:clock:29:lambda}
\end{equation}
Proof: \hyperref[der:clock:29:lambda:powers]{Eq.~\ref*{der:clock:29:lambda:powers}}.
\end{proposition}

The golden root and Cassini identity are rigorous mathematical correspondences of a chosen six-pair block refinement. Any transfer to lengths, energies, Lorentz velocities or spacetime demands an additional typed law and a separately checked physical calibration.

\subsection{Dirichlet traces, characters, theta correspondences and exact limits of finite clock arithmetic}
\label{sec:clock:30}

The anchor \(e_{16}^2=e_0\) fixes the two one-dimensional characters \(\chi_\pm(ae_0+be_{16})=a\pm b\), but does not create the real number Dirichlet weight \(n^{-s}\). The twelve-step address clock \(U\) is a real cyclic permutation and is not the left anchor multiplier. The four signed rim channels and the four diagonal groups control which raw data are available. The arithmetic series below are defined on explicitly additional integer-level carriers, and the raw-zero windows \(5,6\) remain zero.

\begin{equationcard}
\phantomsection\label{card:clock:zeta}
\textbf{Riemann zeta function: clock-trace specialization}\par Choosing the separate weight \(n^{-s}\) gives \(\sum_{n\ge1}\operatorname{tr}(U^n)n^{-s}=12^{1-s}\zeta(s)\) for \(\Re s>1\). This identity in the half-plane of convergence is not a zero-set claim.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:30:trace:basis]{Eq.~\ref*{der:clock:30:trace:basis}}; \hyperref[der:clock:30:trace:dirichlet]{Eq.~\ref*{der:clock:30:trace:dirichlet}}.
\end{equationcard}

\begin{theorem}[Finite cycle trace and a weighted Dirichlet-series correspondence]
\label{thm:clock:30:trace}
The exact characteristic polynomial, spectral determinant and trace of the twelve-cycle are finite-dimensional identities. After independently choosing the classical weight \(n^{-s}\), the trace sequence has a Dirichlet generating series proportional to the Riemann zeta function for \(\Re s>1\). The factor of proportionality is nonzero, so their zeros agree wherever this identity holds. This correspondence does not identify zeros of the finite spectral determinant in \(z\) with zeros of the zeta function in \(s\).
\begin{equation}
\det(zI_R-U)=z^{12}-1,\qquad \operatorname{tr}(U^n)=12\mathbf 1_{12\mid n},\qquad \sum_{n\ge1}\frac{\operatorname{tr}(U^n)}{n^s}=12^{1-s}\zeta(s)\quad(\Re s>1).
\label{eq:clock:30:trace}
\end{equation}
Proof: \hyperref[der:clock:30:trace:basis]{Eq.~\ref*{der:clock:30:trace:basis}}; \hyperref[der:clock:30:trace:dirichlet]{Eq.~\ref*{der:clock:30:trace:dirichlet}}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:clock:chi12}
\textbf{Quadratic Dirichlet character modulo twelve}\par The reader gives \(\chi_{12}(n)=\operatorname{tr}(K_{\chi_{12}}U^n)/6\); on the unit residues in order \(1,5,7,11\) the values are \(1,-1,-1,1\). Its arithmetic multiplicativity is distinct from raw multiplication. Compare the \hyperref[card:algebra:dirichlet-rim]{earlier residue construction}.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:30:character:trace]{Eq.~\ref*{der:clock:30:character:trace}}; \hyperref[der:clock:30:character:square]{Eq.~\ref*{der:clock:30:character:square}}.
\end{equationcard}

\begin{theorem}[The signed four-residue character from a finite clock trace]
\label{thm:clock:30:character}
The cyclic reader \(K_{\chi_{12}}=(I_R-U^6)(U+U^{-1})/2\) gives the real primitive character modulo twelve. It distinguishes four permitted odd residues; its values on all other residues vanish. The character is read from the clock but multiplicativity is the elementary arithmetic law of these residues, not an algebra law on arbitrary rim pairs.
\begin{equation}
\chi_{12}(n)=\tfrac16\operatorname{tr}(K_{\chi_{12}}U^n)=\begin{cases}1&n\equiv1,11\pmod{12},\\-1&n\equiv5,7\pmod{12},\\0&\text{otherwise}.\end{cases}
\label{eq:clock:30:character}
\end{equation}
Proof: \hyperref[der:clock:30:character:trace]{Eq.~\ref*{der:clock:30:character:trace}}; \hyperref[der:clock:30:character:square]{Eq.~\ref*{der:clock:30:character:square}}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:clock:poisson}
\textbf{Poisson inversion and the Mellin transform}\par The selected even-character theta series satisfies \(\Theta_{12}(t)=t^{-1/2}\Theta_{12}(1/t)\) for \(t>0\). The analytical step invokes Gaussian Fourier analysis and Poisson summation; the stated Dirichlet \(L\)-integral starts at \(\Re s>1\).
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:30:theta:gauss]{Eq.~\ref*{der:clock:30:theta:gauss}}; \hyperref[der:clock:30:theta:poisson]{Eq.~\ref*{der:clock:30:theta:poisson}}.
\end{equationcard}

\begin{theorem}[A theta functional relation requires imported Gaussian Fourier and Poisson analysis]
\label{thm:clock:30:theta}
Define the even-character theta sum for \(t>0\) as written below. The real Gauss character sum is computed from the twelve residues; combining it with the classical Poisson formula supplies theta inversion and, under the initial convergence restriction, the Mellin integral of the Dirichlet \(L\)-function. These classical analytic tools are not consequences of a finite matrix alone.
\begin{equation}
\begin{gathered}
\Theta_{12}(t)=\sum_{n\in\mathbb Z}\chi_{12}(n)e^{-\pi n^2t/12},\quad \Theta_{12}(t)=t^{-1/2}\Theta_{12}(1/t),\\
\tfrac12\int_0^\infty\Theta_{12}(t)t^{s/2-1}dt=(12/\pi)^{s/2}\Gamma(s/2)L(s,\chi_{12})\ (\Re s>1).
\end{gathered}
\label{eq:clock:30:theta}
\end{equation}
Proof: \hyperref[der:clock:30:theta:gauss]{Eq.~\ref*{der:clock:30:theta:gauss}}; \hyperref[der:clock:30:theta:poisson]{Eq.~\ref*{der:clock:30:theta:poisson}}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:clock:totient}
\textbf{Euler totient Dirichlet quotient}\par On the selected coprime-pair carrier, \(1+\operatorname{Tr}(C_\chi e^{-sH_{\rm lev}})=L(s-1,\chi)/L(s,\chi)\) for \(\Re s>2\). The level count and the character weight are explicit.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:clock:30:totient:levels]{Eq.~\ref*{der:clock:30:totient:levels}}; \hyperref[der:clock:30:totient:conv]{Eq.~\ref*{der:clock:30:totient:conv}}.
\end{equationcard}

\begin{theorem}[Writer-level totient traces and the exact Dirichlet quotient]
\label{thm:clock:30:totient}
For positive coprime writer pairs \((p,q)\), each integer level \(N=p+q\ge2\) contains \(\varphi_{\rm ar}(N)\) pairs. On \(\ell^2\) of these pairs, define the diagonal operator \(H_{\rm lev}\) with eigenvalue \(\log(p+q)\) and the multiplier \(C_\chi\) with eigenvalue \(\chi(p+q)\) on the basis vector indexed by \((p,q)\), for a Dirichlet character \(\chi\). The product \(C_\chi e^{-sH_{\rm lev}}\) is trace class for \(\Re s>2\) and satisfies the classical totient Dirichlet convolution identity.
\begin{equation}
\operatorname{Tr}(C_\chi e^{-sH_{\rm lev}})=\sum_{N\ge2}\frac{\varphi_{\rm ar}(N)\chi(N)}{N^s},\qquad 1+\operatorname{Tr}(C_\chi e^{-sH_{\rm lev}})=\frac{L(s-1,\chi)}{L(s,\chi)}\quad(\Re s>2).
\label{eq:clock:30:totient}
\end{equation}
Proof: \hyperref[der:clock:30:totient:levels]{Eq.~\ref*{der:clock:30:totient:levels}}; \hyperref[der:clock:30:totient:conv]{Eq.~\ref*{der:clock:30:totient:conv}}.
\end{theorem}

\begin{proposition}[Finite clock filters cannot determine a critical-line cancellation rate]
\label{thm:clock:30:limits}
A fixed-length linear filter changes cumulative sums only by the endpoint terms in the identity below, plus its total weight times the unfiltered sum. For \(a_m=O(\log(m+2))\), the endpoint error is \(O_w(\log(M+2))\). A zero-sum filter can leave only this endpoint error; a nonzero-sum filter transfers bounds on any scale dominating the error, but not cancellation at or below that scale without an additional endpoint estimate. Thus no Riemann hypothesis follows from finite-clock theta symmetry, Möbius projectors or an unweighted rim Laplacian.
\begin{equation}
b_m=\sum_{j=0}^Jw_ja_{m+j},\quad B_M-cS_M=\sum_{j=0}^Jw_j\left(\sum_{r=M}^{M+j-1}a_r-\sum_{r=0}^{j-1}a_r\right),\quad c=\sum_{j=0}^Jw_j.
\label{eq:clock:30:limits}
\end{equation}
Proof: \hyperref[der:clock:30:limits:boundary]{Eq.~\ref*{der:clock:30:limits:boundary}}; \hyperref[der:clock:30:limits:zero]{Eq.~\ref*{der:clock:30:limits:zero}}.
\end{proposition}

The finite trace identity and character readout are exact clock correspondences. The theta and Mellin steps invoke classical Gaussian analysis, and the writer trace invokes a declared integer spectrum. None provides a critical-line zero theorem or promotes an excluded raw window to a nonzero binary product.

\subsection{Unwrapped writer histories and the non-return theorem beyond the periodic address clock}
\label{sec:clock:31}

In OHSS17 the distinguished anchor relation \(e_{16}^2=e_0\) and the rim \(U^{12}=I_R\) coexist with a nonassociative RAW table. The finite address step is not a record of completed writes. For the following non-return result use the history-index carrier \(\mathcal H_{\rm hist}=\ell^2(\mathbb N_0)\), with orthonormal basis \(\{|n\rangle:n\ge0\}\); each level here is the one-dimensional line generated by its index vector. Its unilateral shift is a bookkeeping operator, not a time Hamiltonian. The same argument on a graded Hilbert space with internal levels requires specified isometric maps between consecutive levels; such maps are not inferred from the rim. The four rim channels, diagonal sums and three clock spectral slices are internal clock data, not three physical time coordinates.

\begin{theorem}[Internal clock return does not return the parent--child history]
\label{thm:clock:31:history}
Define \(S|n\rangle=|n+1\rangle\) and extend by linearity and continuity to the stated history-index space. Set \(\mathcal P_{\rm hist}=S\otimes U\) on its tensor product with the rim. An internal twelve-tick return acts trivially on the address but advances the record by twelve slots, so the composite is not periodic on a nonzero initial record.
\begin{equation}
\mathcal P_{\rm hist}^{12}(|0\rangle\otimes x)=|12\rangle\otimes x\ne|0\rangle\otimes x\quad(0\ne x\in R),\qquad U^{12}=I_R.
\label{eq:clock:31:history}
\end{equation}
Proof: \hyperref[der:clock:31:history:tensor]{Eq.~\ref*{der:clock:31:history:tensor}}; \hyperref[der:clock:31:history:noback]{Eq.~\ref*{der:clock:31:history:noback}}.
\end{theorem}

\begin{theorem}[Exact predecessor reconstruction and open forward branching of the two writers]
\label{thm:clock:31:writer}
For positive integer pairs let \(M_{\rm wr}(p,q)=(p+q,q)\) and \(B_{\rm wr}(p,q)=(p,p+q)\). Both preserve the gcd and strictly increase \(N=p+q\). Every coprime positive pair other than \((1,1)\) has one subtraction predecessor in the positive coprime-pair tree; from a given parent both forward children remain admissible in the underlying two-map model, unless a separate branch protocol is imposed.
\begin{equation}
\gcd(M_{\rm wr}(p,q))=\gcd(B_{\rm wr}(p,q))=\gcd(p,q),\quad \Delta_{M_{\rm wr}} N=q>0,\quad \Delta_{B_{\rm wr}} N=p>0.
\label{eq:clock:31:writer}
\end{equation}
Proof: \hyperref[der:clock:31:writer:euclid]{Eq.~\ref*{der:clock:31:writer:euclid}}; \hyperref[der:clock:31:writer:incr]{Eq.~\ref*{der:clock:31:writer:incr}}.
\end{theorem}

\begin{theorem}[History multiplicity differs from the number of rim and CELLS states]
\label{thm:clock:31:count}
In the elementary model where each of six roots branches into two histories at each generation, the count of new generation-\(j\) histories is \(6\cdot2^j\), while the cumulative count through level \(n-1\) is \(6(2^n-1)\). This enumeration counts path words, not geometric cells or the twelve cyclic clock addresses. No count of geometric cells follows from this word enumeration.
\begin{equation}
h_j=6\cdot2^j,\qquad H_n=\sum_{j=0}^{n-1}h_j=6(2^n-1),\quad n\ge1.
\label{eq:clock:31:count}
\end{equation}
Proof: \hyperref[der:clock:31:count:geom]{Eq.~\ref*{der:clock:31:count:geom}}.
\end{theorem}

\begin{proposition}[Three temporal descriptions remain separate typed notions]
\label{thm:clock:31:triple}
Three different objects are present: a cyclic rim phase, a unilateral record-depth index, and a before/during/after observation protocol. Likewise the clock's \(3+3+6\) eigenspaces, a three-read tomography of a selected \(\operatorname{Herm}(3)\) carrier, and the three phases of one event are not interchangeable. For an observation protocol whose two-read block has rank at most seven and whose one-read block has rank at most four, the \(2+1\) observation across an unknown event cannot recover two independently variable nine-dimensional Hermitian states.
\begin{equation}
\dim_{\mathbb R}\operatorname{Herm}(3)^2=18,\quad \operatorname{rank}O_{2+1}\le7+4=11,\quad \dim\ker O_{2+1}\ge7.
\label{eq:clock:31:triple}
\end{equation}
Proof: \hyperref[der:clock:31:triple:rank]{Eq.~\ref*{der:clock:31:triple:rank}}.
\end{proposition}

\begin{proposition}[An algebraic history arrow does not choose a future physical event]
\label{thm:clock:31:event}
Strict growth of the declared writer level \(N\) is a structural partial order on legal writer moves. On the product of the positive writer-pair set and the rim \(R\), let the clock-only map be \(\mathrm{id}\times U:(p,q,x)\mapsto(p,q,Ux)\). Extend \(N\) to that product by \(N(p,q,x)=p+q\). Then \(\mathrm{id}\times U\) leaves \(N\) unchanged; it supplies no physical time calibration. Selecting a realized future writer and a positive energy--momentum budget remains an additional problem; the unknown branch need not be predictable to reconstruct a recorded event after it occurs.
\begin{equation}
\begin{aligned}N(\mathrm{child})&>N(\mathrm{parent})\quad\text{for each }M_{\rm wr},B_{\rm wr}\text{ write},\\ N\circ(\mathrm{id}\times U)&=N.\end{aligned}
\label{eq:clock:31:event}
\end{equation}
Proof: \hyperref[der:clock:31:event:scope]{Eq.~\ref*{der:clock:31:event:scope}}.
\end{proposition}

Internal recurrence, written history, and phase-of-event readout are different layers with distinct invariants. The non-return theorem is closed within its declared unilateral carrier and does not require forecasting which writer branch is chosen.

\subsection{Clock identities and limits of their extension}
\label{sec:clock:32}

This section inventories what the declared OHSS17 clock actually determines and where a new algebraic-to-physical bridge is still required. The starting anchor is \(e_{16}^2=e_0\) (where \(e_0\) is the multiplicative identity, not the additive zero). A cyclic address map \(U\), the original nonassociative RAW product \(\mu\), the four diagonal sums, the four odd/even signed channels and the two anchor idempotents must not be conflated. Distinct binary rim products at distances five and six vanish; nested associators can still be nonzero. The adjacent mathematical theorems are the subject of the preceding subsections; here the completeness claims are explicitly bounded.

\begin{theorem}[Anchor split and neutral directions must retain their carriers]
\label{thm:clock:32:anchors}
The two idempotents are central within the associative anchor plane, but not in the full nonassociative algebra: each has a nonzero right associator. They are nonzero zero-divisors. Their actions and the rim half-period projectors have different domains. The abstract split anchor norm is indefinite and is not positive probability.
\begin{equation}
p_\pm=\tfrac12(e_0\pm e_{16}),\quad p_\pm^2=p_\pm,\quad p_+p_-=0_V,\quad p_++p_-=e_0,\qquad q_{\rm anc}(ae_0+be_{16})=a^2-b^2.
\label{eq:clock:32:anchors}
\end{equation}
Proof: \hyperref[der:clock:32:anchors:idempotent]{Eq.~\ref*{der:clock:32:anchors:idempotent}}; \hyperref[der:clock:32:anchors:norm]{Eq.~\ref*{der:clock:32:anchors:norm}}.
\end{theorem}

\begin{theorem}[Raw zeros, bracketed returns and diagonal associator are different theorems]
\label{thm:clock:32:windows}
For original rim addresses the binary acceptance window remains distances one through four. Forbidden distances five and six are binary zeros, but higher nested words can have nonzero outputs. In particular the admitted distance-two associator defines a skew real operator with exactly four diagonal-sum zero modes; it is a coefficient seam, not a physical torsion tensor.
\begin{equation}
\begin{gathered}
e_{4+\langle r\rangle_{12}}e_{4+\langle r+5\rangle_{12}}=e_{4+\langle r\rangle_{12}}e_{4+\langle r+6\rangle_{12}}=0_V,\\
\mathcal A e_{4+\langle r\rangle_{12}}=\operatorname{As}(e_{4+\langle r-2\rangle_{12}},e_{4+\langle r\rangle_{12}},e_{4+\langle r+2\rangle_{12}})=e_{4+\langle r+2\rangle_{12}}-e_{4+\langle r-2\rangle_{12}},\\
\ker\mathcal A=\operatorname{span}\{d_0,d_1,d_2,d_3\}.
\end{gathered}
\label{eq:clock:32:windows}
\end{equation}
Proof: \hyperref[der:clock:25:triple]{Eq.~\ref*{der:clock:25:triple}}; \hyperref[der:clock:25:kernel]{Eq.~\ref*{der:clock:25:kernel}}.
\end{theorem}

\begin{theorem}[Three clock eigenslices coexist with independent two-anchor rays]
\label{thm:clock:32:slices}
The three real \(U^3\)-spectral slices have dimensions \(3,3,6\), and the seam ranks \(2,2,4\). This genuine triple split neither reduces to the two anchor idempotents nor implies three spacetime time axes. The six-dimensional negative half-period carrier has a natural complex structure from \(J=J_4|_{N_-}\) on that carrier.
\begin{equation}
\begin{gathered}
J_4=U^3,\\
J_4^4=I_R,\\
R=\mathcal S^{\rm clk}_+\oplus\mathcal S^{\rm clk}_-\oplus\mathcal S^{\rm clk}_{\rm osc},\\
\dim(3,3,6),\\
\operatorname{rank}(\mathcal A|_{\mathcal S^{\rm clk}_*})=(2,2,4),\\
J^2=-I_{N_-}.
\end{gathered}
\label{eq:clock:32:slices}
\end{equation}
Proof: \hyperref[der:clock:slices:projectors]{Eq.~\ref*{der:clock:slices:projectors}}; \hyperref[der:clock:25:intersections]{Eq.~\ref*{der:clock:25:intersections}}.
\end{theorem}

\begin{theorem}[Typed reconstruction does not provide a universal physical observer]
\label{thm:clock:32:readers}
A twelve-port RAW reader is invertible on the full twelve-dimensional rim, and a selected two-fold return refinement has determinant \(63\). Neither result gives a unique arm-to-rim lift, measurement interface, or event selection. The primitive signed-shadow \(A_2\) kernel is an exact integer lattice, but its \(120^\circ\) coefficient geometry is not a physical honeycomb embedding.
\begin{equation}
\begin{gathered}\det G=129600,\qquad\det\mathcal H_{56}=63,\\\ker_{\mathbb Z}B_-=\mathbb Zb_1+\mathbb Zb_2,\qquad(b_i^{\mathsf T}b_j)=8\begin{pmatrix}2&-1\\-1&2\end{pmatrix}.\end{gathered}
\label{eq:clock:32:readers}
\end{equation}
Proof: \hyperref[der:clock:32:readers:types]{Eq.~\ref*{der:clock:32:readers:types}}.
\end{theorem}

\begin{proposition}[Explicit no-go atlas for physical promotion]
\label{thm:clock:32:limits}
The one-tick address shift and the signed transport are not automorphisms of the original product. No positive coercive bound for the unweighted difference energy holds on the full rim, since a nonzero constant vector has zero energy. The \(2+1\) map with the rank bounds in \hyperref[thm:clock:31:triple]{the preceding proposition} cannot recover independently unknown pre- and post-event states. The raw seam does not select spatial faces or a physical connection. An event-to-field map, a balance law, or a measurable geometry would require additional assumptions.
\begin{equation}
\begin{gathered}V_{\rm sgn}^{\mathsf T}S_GV_{\rm sgn}=S_G,\qquad V_{\rm sgn}^{\mathsf T}GV_{\rm sgn}\ne G,\\(I_R-U^d)\mathbf1_{12}=0\quad(1\le d\le4),\qquad \operatorname{rank}O_{2+1}\le11<18.\end{gathered}
\label{eq:clock:32:limits}
\end{equation}
Proof: \hyperref[der:clock:32:limits:obstruction]{Eq.~\ref*{der:clock:32:limits:obstruction}}; \hyperref[der:clock:32:limits:physical]{Eq.~\ref*{der:clock:32:limits:physical}}.
\end{proposition}

These identities concern their stated algebraic and analytic carriers. They do not determine relativistic field equations, a physical photon model, a Yang--Mills mass gap, Riemann zero locations, or a physical thermal time.

\clearpage

\subsection*{Clock notation}
\label{sec:clock:notation}
\begin{longtable}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning in this chapter}\\
\midrule
\endfirsthead
\toprule
\textbf{Symbol} & \textbf{Meaning in this chapter}\\
\midrule
\endhead
\bottomrule
\endlastfoot
\(e_0,\ldots,e_{16};\ V_{17},\mu\) &
Ordered basis, its real span, and the bilinear product \(\mu(x,y)=xy\). The unit is \(e_0\).\\
\(C,F,R\) &
The anchor, arm and rim subspaces, respectively \(C_{\rm anc},F_{\rm arm},R_{\rm addr}\).\\
\(r,[r]_m,\theta_r\) &
Rim address \(r\), least nonnegative residue modulo \(m\), and angle \(r\pi/6\) in the counterclockwise address convention.\\
\(U,\tau,L_x\) &
The one-tick cyclic shift on \(R\) (\(L_{12,\rm addr}\)), extended when acting on \(V_{17}\) by fixing \(C\oplus F\); \(\tau=L_{e_{16}}\), where \(L_x(y)=xy\).\\
\(p_\pm,\chi_\pm,q_{\rm anc}\) &
The idempotents \((e_0\pm e_{16})/2\), their coefficient readers on \(C\), and \(q_{\rm anc}(ae_0+be_{16})=a^2-b^2\).\\
\(\mathrm{Diag}_t,d_t\) &
Diagonal subspace with addresses \(t+4a\bmod12\), \(a=0,1,2\), and the sum of its three basis elements.\\
\(T_m,\mathrm{Fib}_u\) &
Three consecutive rim elements and the four basis elements at a common residue modulo three, respectively. When a linear carrier is needed, take the span of the indicated elements.\\
\(B_{\rm od},J_{4,\rm all},P^{\rm miss}\) &
Ordinary-triad to diagonal incidence matrix, the \(4\times4\) all-ones matrix (not \(J_4\)), and the reversal permutation.\\
\(\mathcal E_{\le4},\mathcal E_{5,6}\) &
Unordered rim edges at circular distance at most four (excluding self-pairs) and at distances five or six.\\
\(d,c,\sigma(d),a_c\) &
In the signed pair rule, \(d=[s-r]_{12}\), \(c=[r+s]_4\), \(\sigma(d)\) is the signed distance coefficient and \(a_c\) the anchor output before applying the coefficient.\\
\(\mu_n,\delta,\mu_{\rm even},\mu_{\rm odd}\) &
The transported products \(U^n\mu(U^{-n}\cdot,U^{-n}\cdot)\), \(\delta=\mu_1-\mu_0\), and the half-sum and half-difference of \(\mu_0,\mu_1\), in that order.\\
\(\zeta,\psi_k,\varphi_d(z),\Phi_d\) &
Twelfth root \(\exp(2\pi i/12)\), its normalized Fourier modes, the \(d\)-th cyclotomic polynomial and the real exact-order-\(d\) carrier. The polynomial is not the arithmetic totient.\\
\(\Pi_m,F_d,P_{\Phi_d}\) &
Order-\(m\) subgroup average on \(R\); \(F_d=\Pi_{12/d}\) is the fixed-space projector for \(U^d\); \(P_{\Phi_d}\) projects to the exact-order carrier.\\
\(\Delta_k,\Delta_{\rm win}\) &
\(2I-U^k-U^{-k}\) on \(R\), and the unweighted window Laplacian \(\sum_{k=1}^4\Delta_k\).\\
\(R_{10},A_{\log},A_{\rm Cay}\) &
The sum of the five real rotation planes, and the real logarithm and rational Cayley generators on that carrier, respectively.\\
\(J_4,H;\ N_\pm,P_{N_\pm}\) &
The full rim shifts \(U^3,U^6\), followed by the \(\pm1\) eigenspaces of \(H\) and the corresponding orthogonal projectors.\\
\(J,\ g_-,\omega\) &
The restriction \(U^3|_{N_-}\), the real inner product on \(N_-\), and \(\omega(v,w)=g_-(Jv,w)\). In particular \(J^2=-I_{N_-}\), not \(-I_R\).\\
\(\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,\mathcal S^{\rm clk}_{\rm osc}\) &
The \(+1\), \(-1\) and oscillating slices of \(J_4\), of real dimensions \(3,3,6\); their projectors are \(P_{\mathcal S+},P_{\mathcal S-},P_{\rm osc}\).\\
\(\mathcal I_9,C_9,\mathcal R_n\) &
Initial nine-coordinate inclusion, its coefficient permutation, and the transported inclusions \(U^n\mathcal I_9 C_9^{-n}\).\\
\(B_0,B_{16},B_\pm,G\) &
Ordered rim product matrices at \(e_0,e_{16}\); \(B_\pm=B_0\pm B_{16}\). The ordered positive-character matrix \(G\) is \(B_+\) in the rim basis.\\
\(\mathfrak P,P_r^c,\mathcal M_r\) &
The twelve-port reader \(x\mapsto G^{\mathsf T}x\), the three-consecutive-port reader on its chosen inclusion, and its three-block lift.\\
\(D_{\rm cut},R_{\rm wrap}\) &
The diagonal address-index operator and the rank-one wrap from \(e_{15}\) to \(e_4\), zero on the other rim basis elements.\\
\(T_6,B_{\rm ref},F_{\rm fold},\mathcal H_{56}\) &
Six-cycle shift, selected paired return refinement, fold \((x,y)\mapsto x+y\), and the two-fold observation on that paired carrier.\\
\(\mu_{\rm ar},\varphi_{\rm ar}\) &
Arithmetic M\"obius and Euler totient functions on the positive integers, distinct from \(\mu\) and the golden constant \(\varphi\).\\
\(D_{\rm ed},R_{\rm ed},P_{\rm grad},P_{\rm cyc}\) &
Directed incidence, edge reversal, and the gradient and circulation projectors of the directed-edge carrier.\\
\(\operatorname{As},\mathcal A,K_D,J_{\rm seam}\) &
The associator \((xy)z-x(yz)\), its seam operator \(U^2-U^{-2}\), the diagonal complement \(\ker\Pi_3\), and the normalized seam on that complement.\\
\(b_1,b_2\) &
The ordered integer lattice basis in the two-dimensional nullspace of \(B_-\).\\
\(D_{\rm sgn},V_{\rm sgn}\) &
Alternating address-sign involution and signed clock \(V_{\rm sgn}=UD_{\rm sgn}\).\\
\(S_G,q_+,\mathcal L^{\rm mov}_j\) &
The symmetric double \(G+G^{\mathsf T}\), the positive-character coefficient of the square (not a positive-definite norm), and the chosen transported subspaces.\\
\(\operatorname{Ad}_{U^2}\) &
Two-tick conjugation \(A\mapsto U^2AU^{-2}\) on rim endomorphisms.\\
\(Q,F_n,\varphi,\lambda_k\) &
Fibonacci return restriction on its uniform paired carrier, Fibonacci numbers, the positive root of \(t^2=t+1\), and the separately chosen scalars \(\varphi^{k/16}\).\\
\(K_{\chi_{12}},\chi_{12}\) &
Finite signed cyclic trace reader and the primitive even quadratic Dirichlet character modulo twelve.\\
\(\Theta_{12},L(s,\chi),\zeta(s)\) &
Theta series, Dirichlet \(L\)-function and Riemann zeta function on the stated domains; \(\zeta(s)\) is distinct from the Fourier scalar \(\zeta\).\\
\(H_{\rm lev},C_\chi\) &
Diagonal log-level and character multiplication operators on the positive coprime-pair carrier.\\
\(B_M,S_M,w_j\) &
Local weighted and unweighted sums and weights in the finite endpoint identity.\\
\(\mathcal H_{\rm hist},\mathcal H_n,S,\mathcal P_{\rm hist}\) &
Graded history space, its slots, unilateral shift and joint history--rim shift \(S\otimes U\).\\
\(M_{\rm wr},B_{\rm wr},N\) &
The two positive-integer-pair maps and their level \(N=p+q\).\\
\(h_j,H_n,O_{2+1}\) &
The six-seed history-layer count, its cumulative count, and the observation matrix of the specified three-read protocol.\\
\end{longtable}

\clearpage
\section{The Golden Lambda Ladder: Spectral Origin and Selected Scale}
\label{sec:lambda:ladder}
The golden ratio arises on a specified
quotient of the signed admitted four-window
reader, while the finite positive ladder
requires a separately declared interpolation.
\subsection{The golden spectral quotient and the positive ladder}
\label{sec:lambda:window:golden}

Let \(V_{17}\) be the given algebra with basis
\(e_0,\ldots,e_{16}\), \(e_0\) a multiplicative unit,
\(e_{16}^2=e_0\), and \(e_j^2=-e_0\) for
\(1\leq j\leq15\). The earlier signed-clock
successor \(U\) permutes the twelve rim addresses on \(R=R_{\rm addr}\).
It is not the left multiplication \(L_{e_{16}}\).
The admitted distinct raw separations are one through
four; separations five and six have zero raw product.

\begin{definition}[Forward-window reading]
\label{def:lambda:forward:reading}
For \(r\in\mathbb Z/12\mathbb Z\) let
\(W_r^{\rm win}=\operatorname{span}_{\mathbb R}
\{e_{4+[r+d]_{12}}:1\leq d\leq4\}\).
On this \emph{open} four-position window define
\(C_r^{\rm win}:W_r^{\rm win}\to\operatorname{span}\{e_0,e_{16}\}\)
by the frozen binary product \(C_r^{\rm win}(v)=e_{4+r}v\).
With \(Q_r^{\rm win}\) the orthogonal coordinate projection
onto \(W_r^{\rm win}\), define \(A_r^{\rm win}=Q_r^{\rm win}(U+U^{-1})|_{W_r^{\rm win}}\).
This is a chosen unit one-step induced adjacency;
it does not redefine the original raw multiplication.
\end{definition}

\begin{equationcard}
\phantomsection\label{card:lambda:perron}
\textbf{Perron--Frobenius on the golden quotient}\par On the selected open four-position window, \(G_r^{\rm win}\geq0\), \((G_r^{\rm win})^2>0\) entrywise, and the positive dominant root is simple. The golden quadratic is already stated in the \hyperref[card:algebra:golden-root]{anchor construction}; the window quotient is distinct.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:lambda:intertwiner]{Eq.~\ref*{der:lambda:intertwiner}}; \hyperref[der:lambda:quotient]{Eq.~\ref*{der:lambda:quotient}}; \hyperref[der:lambda:golden]{Eq.~\ref*{der:lambda:golden}}.
\end{equationcard}

\noindent For the classical identity, see \hyperref[card:algebra:fibonacci-matrix]{the Fibonacci matrix identity}; the application below uses its own stated carrier.

\begin{theorem}[Four-window golden quotient]
\label{thm:lambda:window:golden}
The map \(C_r^{\rm win}\) is surjective and intertwines
\(A_r^{\rm win}\) with one unique two-coordinate quotient
operator \(G_r^{\rm win}\). In the natural anchor basis,
\[
G_r^{\rm win}=\begin{cases}
\begin{pmatrix}0&1\\1&1\end{pmatrix},
&r\ \text{even},\\[2pt]
\begin{pmatrix}1&1\\1&0\end{pmatrix},
&r\ \text{odd}.
\end{cases}
\]
In either case \((G_r^{\rm win})^2=G_r^{\rm win}+I_2\), and its
positive dominant eigenvalue is
\(\boxed{\varphi=(1+\sqrt5)/2}\).
For even \(r\), the Perron eigenvector has
coordinates \((1,\varphi)^{\mathsf T}\).
This spectrum is derived on the stated
finite quotient, not on the bare anchor action.
Complete exact derivation:
\hyperref[der:lambda:raw]{Eq.~\ref*{der:lambda:raw}}; \hyperref[der:lambda:reader]{Eq.~\ref*{der:lambda:reader}}; \hyperref[der:lambda:adjacency]{Eq.~\ref*{der:lambda:adjacency}}; \hyperref[der:lambda:surjection]{Eq.~\ref*{der:lambda:surjection}}; \hyperref[der:lambda:intertwiner]{Eq.~\ref*{der:lambda:intertwiner}}; \hyperref[der:lambda:quotient]{Eq.~\ref*{der:lambda:quotient}}; \hyperref[der:lambda:golden]{Eq.~\ref*{der:lambda:golden}}; \hyperref[der:lambda:parity]{Eq.~\ref*{der:lambda:parity}}.
\end{theorem}

\paragraph{Classical correspondences at first appearance.}
\textbf{Perron--Frobenius}: \(G_r^{\rm win}\geq0\) and
\((G_r^{\rm win})^2>0\) entrywise, so the positive dominant
root is simple; a standard theorem applied to
this explicitly constructed quotient.
\textbf{Path-graph spectrum}: for the specified
four-vertex path, \(2\cos(\pi/5)=\varphi\).
\textbf{Fibonacci matrix identity}:
\(G_{\rm ev}^n=(F_{n-1},F_n;F_n,F_{n+1})\),
where \(F_0=0,F_1=1\).
All identities are exact only on their
declared carriers. Derivations: \hyperref[der:lambda:pathpoly]{Eq.~\ref*{der:lambda:pathpoly}}; \hyperref[der:lambda:trig]{Eq.~\ref*{der:lambda:trig}}; \hyperref[der:lambda:fibonacci]{Eq.~\ref*{der:lambda:fibonacci}}.

\begin{equationcard}
\phantomsection\label{card:lambda:complement}
\textbf{Selected scale complement}\par The chosen endpoint ratio and least-distortion interpolation give \(\lambda_k\lambda_{16-k}=\varphi\), \(0\le k\le16\). The interpolation is an explicit selection, not a law of the original product.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:lambda:endpoints]{Eq.~\ref*{der:lambda:endpoints}}; \hyperref[der:lambda:bound]{Eq.~\ref*{der:lambda:bound}}; \hyperref[der:lambda:ladder]{Eq.~\ref*{der:lambda:ladder}}; \hyperref[der:lambda:complement]{Eq.~\ref*{der:lambda:complement}}.
\end{equationcard}

\begin{theorem}[Selected sixteen-gap Lambda ladder]
\label{thm:lambda:path:selection}
Declare that the positive eigenvector ratio
\(1:\varphi\) is used as the endpoint ratio
of a \emph{different}, open seventeen-position
ordered path. Select the minimum of
\(\sum_{k=0}^{15}(\alpha_{k+1}-\alpha_k)^2\)
under \(\alpha_0=0,\alpha_{16}=1\).
Then the unique positive profile is
\[
\boxed{\lambda_k=\varphi^{k/16}},\qquad
\boxed{\lambda_k\lambda_{16-k}=\varphi}
\quad(0\leq k\leq16).
\]
The normalized endpoint assignment and
minimum-distortion principle are explicit
selections, not raw-product consequences.
Cauchy--Schwarz supplies the sharp finite
inequality. Full derivation: \hyperref[der:lambda:endpoints]{Eq.~\ref*{der:lambda:endpoints}}; \hyperref[der:lambda:bound]{Eq.~\ref*{der:lambda:bound}}; \hyperref[der:lambda:ladder]{Eq.~\ref*{der:lambda:ladder}}; \hyperref[der:lambda:complement]{Eq.~\ref*{der:lambda:complement}}.
\end{theorem}

\paragraph{Restrictions and rejected alternatives.}
The bare square \(e_{16}^2=e_0\) produces
only an anchor involution. Closing the
four-coordinate window changes the dominant
spectral root to \(2\). Nontrivial diagonal
Lambda weights are not raw automorphisms,
and the endpoints alone do not select the
intermediate weights. The positive scalar
\(\gamma_\Lambda=\varphi^{1/32}\) is
a half-step of \(\beta_\Lambda=\varphi^{1/16}\),
not a replacement for its exponent basis.
These statements have exact witnesses:
\hyperref[der:lambda:bareanchor]{Eq.~\ref*{der:lambda:bareanchor}}; \hyperref[der:lambda:closed]{Eq.~\ref*{der:lambda:closed}}; \hyperref[der:lambda:notauto]{Eq.~\ref*{der:lambda:notauto}}; \hyperref[der:lambda:alternatives]{Eq.~\ref*{der:lambda:alternatives}}; \hyperref[der:lambda:halfstep]{Eq.~\ref*{der:lambda:halfstep}}.

\subsection{Finite role paths, golden weights and the full address transfer}
\label{sec:lambda:genealogy}

The previously derived positive eigenvalue \(\varphi\) belongs
to a two-coordinate quotient of a specified four-window reader.
We now \emph{select} a two-role transition rule with the same
two-coordinate matrix up to interchange of its labels.
This substitution is not inferred from \(e_{16}^2=e_0\) alone.
The six pair labels in the construction below are
coordinate \emph{types}, not rim basis vectors
or outcomes of the original raw product.

\begin{definition}[Selected two-role transitions]
\label{def:lambda:genealogy}
The role/address type set is
\(\mathcal A_{\rm gen}=\mathbb Z_6\times\{+,-\}\).
From \((q,+)\), the allowed next types are \((q,+)\) and \((q,-)\).
From \((q,-)\), the sole allowed next type is \(([q+1]_6,+)\).
At the finer rim-address scale, each role change advances
one rim address. These two descriptions use different labels. A finite path records the successive transitions, not merely a two-component count.
See \hyperref[der:lambda:gene:genealogy-types]{carrier and clock-shift condition (Eq.~\ref*{der:lambda:gene:genealogy-types})}
and \hyperref[der:lambda:gene:substitution]{ordered substitution (Eq.~\ref*{der:lambda:gene:substitution})}.
\end{definition}

\begin{theorem}[Fibonacci count of finite role paths]
\label{thm:lambda:genealogy:count}
Begin with one path of length zero for each of the twelve types.
At depth \(n\geq0\), the number of paths is
\(6F_{n+3}\) (\(F_0=0,F_1=1\)).
The first values are \(12,18,30,48,78\).
Counting paths does not supply an inverse map
reconstructing their ordered histories.
Derivation: \hyperref[der:lambda:gene:count-recurrence]{two-role count recurrence (Eq.~\ref*{der:lambda:gene:count-recurrence})}
and \hyperref[der:lambda:gene:path-count]{closed count formula (Eq.~\ref*{der:lambda:gene:path-count})}.
\end{theorem}

\begin{theorem}[Perron--Parry role weights]
\label{thm:lambda:genealogy:parry}
On the selected primitive nonnegative two-role matrix, normalized
positive edge weights are
\[
+\to+:\ a_{\varphi}=\varphi^{-1},\qquad
+\to-:\ b_{\varphi}=\varphi^{-2},\qquad
-\to+:\ 1,\qquad a_{\varphi}+b_{\varphi}=1.
\]
In the row-stochastic convention each row indexes the initial type; in the column-stochastic convention each column does. Their nonstationary role-only eigenvalue is
\(-b_{\varphi}\); the stationary role masses are
\((1/(1+b_{\varphi}),b_{\varphi}/(1+b_{\varphi}))\).
These are \emph{conditional finite transition weights}. Derivations:
\hyperref[der:lambda:gene:perron-roles]{Perron eigenvector (Eq.~\ref*{der:lambda:gene:perron-roles})};
\hyperref[der:lambda:gene:transition-normalization]{positive normalized edges (Eq.~\ref*{der:lambda:gene:transition-normalization})};
\hyperref[der:lambda:gene:transfer-conventions]{matrix conventions (Eq.~\ref*{der:lambda:gene:transfer-conventions})};
\hyperref[der:lambda:gene:role-spectrum]{exact role spectrum (Eq.~\ref*{der:lambda:gene:role-spectrum})};
\hyperref[der:lambda:gene:role-stationary]{stationary split (Eq.~\ref*{der:lambda:gene:role-stationary})}.
\end{theorem}

\noindent\textbf{Classical identification --- Perron--Parry
normalization.}
The expression \(p(i\to j)=M_{ij}h_j/(\rho h_i)\)
is the classical positive-eigenvector normalization
of a finite nonnegative matrix, applied here to the
declared two-role matrix. Its positivity and
row normalization follow directly from the
finite eigenvector equation; it is not a
probabilistic law obtained solely from raw multiplication.

\begin{theorem}[Address-dependent blocking and noncontraction]
\label{thm:lambda:genealogy:address}
Extend the selected role transfer by the actual
twelve-address successor \(U\), with the memory
edge holding its address and each advance edge
moving one address. On the separately defined
24-dimensional role/address coefficient carrier, the parity
of the rim address together with the role distinguishes two
invariant copies of the twelve-type transition system. The two-step law is
\[
\mathcal P_{\rm gen}(U)^2=a_{\varphi}\mathcal P_{\rm gen}(U)+
b_{\varphi}\,\operatorname{diag}(U^2,U^2).
\]
Unlike the two-role reduction, the full transfer
has a \emph{nonconstant} eigenvector of eigenvalue
\(1\). In particular, universal decay with
rate \(\varphi^{-2n}\) is false.
Derivations: \hyperref[der:lambda:gene:full-transfer]{typed transport (Eq.~\ref*{der:lambda:gene:full-transfer})};
\hyperref[der:lambda:gene:two-step-blocking]{two-step calculation (Eq.~\ref*{der:lambda:gene:two-step-blocking})};
\hyperref[der:lambda:gene:alternating-control]{nonconstant fixed mode (Eq.~\ref*{der:lambda:gene:alternating-control})}.
\end{theorem}

\begin{proposition}[Finite cylinder isometry]
\label{prop:lambda:genealogy:isometry}
For \(\mathcal H_{\rm gen,n}=\ell^2(\mathcal P_{\rm gen,n})\),
the map sending each path to the weighted sum
of its allowed one-step extensions,
with amplitudes \(\sqrt p\), obeys
\(V_n^*V_n=I_{\mathcal H_{\rm gen,n}}\).
Derivation: \hyperref[der:lambda:gene:cylinder-isometry]{exact orthogonality and norm (Eq.~\ref*{der:lambda:gene:cylinder-isometry})}.
\end{proposition}

The role-transition carrier is distinguishable from the
original twelve-dimensional rim, the four raw
signed product channels, and the earlier three
clock slices. The role-only rate is not a uniform contraction rate on the full coefficient carrier.

\subsection{Exact coefficients and the selected operator grading}
\label{sec:lambda:coefficient-grading}

The positive scale \(\beta_\Lambda=\varphi^{1/16}\)
is supplied by the preceding selected finite ladder.
Its defining equation places it in an exact algebraic
number field; it is not an approximate empirical constant.

\begin{theorem}[Exact Lambda coefficient field]
\label{thm:lambda:exact-field}
The polynomial \(X^{32}-X^{16}-1\) is irreducible over
\(\mathbb Q\), and the scalar field
\(\mathbb Q(\beta_\Lambda)\) has degree \(32\).
For the positive half-step \(\gamma_\Lambda=\varphi^{1/32}\),
the polynomial \(X^{64}-X^{32}-1\) is irreducible over \(\mathbb Q\);
the corresponding coefficient field instead has degree \(64\).
The finite ladder has \(33\) distinct ratios
and full product \(\varphi^{17/2}\).
All these are consequences of the selected ladder,
with no change to the original binary product.
Derivations: \hyperref[der:lambda:grading:field]{Eq.~\ref*{der:lambda:grading:field}}; \hyperref[der:lambda:grading:irreducibility]{Eq.~\ref*{der:lambda:grading:irreducibility}}; \hyperref[der:lambda:grading:ratio]{Eq.~\ref*{der:lambda:grading:ratio}}; \hyperref[der:lambda:grading:product]{Eq.~\ref*{der:lambda:grading:product}}.
\end{theorem}

\noindent\textbf{Classical identification --- binomial
irreducibility and field towers.}
The irreducibility argument invokes the classical
binomial criterion over \(\mathbb Q(\sqrt5)\)
and the extension degree multiplication law.
The mathematical contribution here is the
exact identification of the coefficient field
for the specified finite scale, not a general
new theorem of field theory.

\begin{theorem}[Diagonal Lambda representation]
\label{thm:lambda:operator-grading}
On the ordered basis \(e_0,\ldots,e_{16}\)
define \(W_\Lambda e_k=\lambda_ke_k\).
This is an invertible linear map.
Its selected index reflection is an involution
satisfying \(R_\Lambda W_\Lambda R_\Lambda
=\varphi W_\Lambda^{-1}\).
The uncentered and centered index-coordinate
operators have exact finite traces.
The diagonal conjugation action induces
a \(\mathbb Z\)-grading of
\(\operatorname{End}_{\mathbb R}(V_{17})\)
into \(33\) possible degrees \(m=-16,\ldots,16\)
of dimensions \(17-|m|\), and zero spaces for \(|m|>16\). Degrees add
under nonzero operator composition.
Derivations: \hyperref[der:lambda:grading:operator]{Eq.~\ref*{der:lambda:grading:operator}}; \hyperref[der:lambda:grading:reflection]{Eq.~\ref*{der:lambda:grading:reflection}}; \hyperref[der:lambda:grading:centered]{Eq.~\ref*{der:lambda:grading:centered}}; \hyperref[der:lambda:grading:grades]{Eq.~\ref*{der:lambda:grading:grades}}; \hyperref[der:lambda:grading:dimensions]{Eq.~\ref*{der:lambda:grading:dimensions}}; \hyperref[der:lambda:grading:composition]{Eq.~\ref*{der:lambda:grading:composition}}.
\end{theorem}

\paragraph{Boundary of this construction.}
The grading is an \emph{operator} grading
on a chosen ordered linear basis, not a
multiplicative character of the frozen
nonassociative algebra. Indeed \(e_1^2=-e_0\)
gives a direct obstruction to identifying
\(W_\Lambda\) with a raw algebra automorphism.
See \hyperref[der:lambda:grading:obstruction]{Eq.~\ref*{der:lambda:grading:obstruction}}.

\subsection{Selected rim weights and their exact transport}
\label{sec:lambda:rim:section}
The positive finite ladder restricts to twelve
existing signed rim addresses. Its fixed cut
cannot be erased by forcing the same positive
weight ratio around a closed cycle.

\begin{theorem}[Rank-one wrap defect]
\label{thm:lambda:rim:cut}
The weighted address successor differs from
a constant-ratio successor by a nonzero
rank-one wrap term. A nontrivial constant
positive ratio on all twelve closed arrows
is impossible. The product of the twelve
rim weights is \(\varphi^{57/8}\).
Complete derivation: \hyperref[der:lambda:rim:weights]{Eq.~\ref*{der:lambda:rim:weights}}; \hyperref[der:lambda:rim:cut]{Eq.~\ref*{der:lambda:rim:cut}}; \hyperref[der:lambda:rim:defect]{Eq.~\ref*{der:lambda:rim:defect}}; \hyperref[der:lambda:rim:cycle-nogo]{Eq.~\ref*{der:lambda:rim:cycle-nogo}}; \hyperref[der:lambda:rim:det]{Eq.~\ref*{der:lambda:rim:det}}.
\end{theorem}

\begin{theorem}[Finite covariant address transport]
\label{thm:lambda:rim:similarity}
Conjugating the rim successor with the selected
positive diagonal weight leaves its twelfth
power equal to the identity, and preserves
the simultaneously transported positive
coefficient form. In contrast, a coefficient
matrix invariant under the fixed successor
and commuting with the distinct weights
must be scalar.
Complete derivation: \hyperref[der:lambda:rim:transport]{Eq.~\ref*{der:lambda:rim:transport}}; \hyperref[der:lambda:rim:metric]{Eq.~\ref*{der:lambda:rim:metric}}; \hyperref[der:lambda:rim:rigidity]{Eq.~\ref*{der:lambda:rim:rigidity}}.
\end{theorem}

\noindent\textbf{Classical identification --- similarity
and congruence.} Similarity of a finite linear
operator preserves its spectrum and polynomial
identities; the inverse-transpose rule
transports its associated coefficient form.
These standard constructions are applied
to the specified twelve-coordinate representation.

\begin{proposition}[The four diagonal groups]
\label{prop:lambda:rim:groups}
The four diagonal residue groups and
two other predetermined partitions of
the twelve addresses produce different
group weight-products. The product
across each entire partition equals
the common rim determinant.
Proof: \hyperref[der:lambda:rim:partitions]{Eq.~\ref*{der:lambda:rim:partitions}}.
\end{proposition}

\begin{theorem}[Fixed weighted quotient obstruction]
\label{thm:lambda:rim:obstruction}
Weighting the four-window reader need not preserve
its quotient under the \emph{fixed} adjacency.
For the selected nonuniform weights, an
explicit kernel vector has a nonzero
signed-anchor image. Joint transport
of both reader and adjacency restores the
intertwining identity, without changing
raw multiplication or reopening forbidden
separations.
Proof: \hyperref[der:lambda:rim:window-kernel]{Eq.~\ref*{der:lambda:rim:window-kernel}}; \hyperref[der:lambda:rim:window-witness]{Eq.~\ref*{der:lambda:rim:window-witness}}; \hyperref[der:lambda:rim:window-transport]{Eq.~\ref*{der:lambda:rim:window-transport}}.
\end{theorem}

\begin{proposition}[Distinguishing selected basis addresses]
\label{prop:lambda:rim:address}
A weighted signed raw reading discriminates
the twelve named rim basis addresses
through finite exact scalar polynomials,
but does not give an injective linear
reading of arbitrary rim vectors.
Proof: \hyperref[der:lambda:rim:mediator]{Eq.~\ref*{der:lambda:rim:mediator}}; \hyperref[der:lambda:rim:mediator-test]{Eq.~\ref*{der:lambda:rim:mediator-test}}.
\end{proposition}

\subsection{Centered projective and split-anchor Lambda coordinates}
\label{sec:lambda:projective:section}
The finite scale has a natural centered
reciprocal coordinate because
\(\lambda_k\lambda_{16-k}=\varphi\).
The following correspondences are exact
on this \emph{selected} scale.

\begin{proposition}[Finite supported scalar factors]
\label{prop:lambda:depth}
On the four admitted separations, the
selected factors \(c_d=\varphi^{-d}\)
obey the exact index-sixteen relation
with the basic ladder step.
No such factor gives a new raw product
outside the accepted windows.
Proof: \hyperref[der:lambda:projective:depth]{Eq.~\ref*{der:lambda:projective:depth}}.
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:lambda:mobius}
\textbf{Fractional-linear M\"obius transformation}\par The selected positive scale step of ratio \(q>0\) gives \(\xi\mapsto q\xi/(1-\xi+q\xi)\) for \(0<\xi<1\). This is separate from arithmetic divisor inversion.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:lambda:projective:center]{Eq.~\ref*{der:lambda:projective:center}}; \hyperref[der:lambda:projective:mobius]{Eq.~\ref*{der:lambda:projective:mobius}}.
\end{equationcard}

\begin{theorem}[Exact projective step and reflection]
\label{thm:lambda:projective}
The normalized centered path admits positive
coordinates \(\xi_k\) and signed coordinates
\(v_k\) with a fractional-linear one-step
rule. Complementary indices act by
\(\xi\mapsto1-\xi\), \(v\mapsto-v\).
These identities are finite reparameterizations.
Proof: \hyperref[der:lambda:projective:center]{Eq.~\ref*{der:lambda:projective:center}}; \hyperref[der:lambda:projective:projective]{Eq.~\ref*{der:lambda:projective:projective}}; \hyperref[der:lambda:projective:reflection]{Eq.~\ref*{der:lambda:projective:reflection}}; \hyperref[der:lambda:projective:mobius]{Eq.~\ref*{der:lambda:projective:mobius}}; \hyperref[der:lambda:projective:addition]{Eq.~\ref*{der:lambda:projective:addition}}.
\end{theorem}

\noindent\textbf{Classical identification --- Möbius
transformation.} The exact fractional-linear rule
\(\xi\mapsto q\xi/(1-\xi+q\xi)\)
is a Möbius transformation on the
specified real interval, derived by
changing variables in the positive
finite ratio progression.

\begin{proposition}[Selected smooth interpolation]
\label{prop:lambda:projective:smooth}
The projective coordinate extends smoothly
to a chosen real scalar parameter \(\eta\).
Its explicitly defined derivatives take
the standard logistic and Riccati forms.
The derivatives are taken with respect to the interpolation parameter.
Proof: \hyperref[der:lambda:projective:differential]{Eq.~\ref*{der:lambda:projective:differential}}.
\end{proposition}

\noindent\textbf{Classical identification --- logistic
and Riccati/tanh forms.} The scalar identities
\(d\xi/d\eta=2\xi(1-\xi)\) and
\(dv/d\eta=1-v^2\) are exact matches
to these standard differential forms,
but \(\eta\) is only the declared
positive-scale interpolation coordinate.

\begin{theorem}[Split-anchor reciprocal realization]
\label{thm:lambda:anchor:reciprocal}
Within the two-dimensional associative anchor
generated by \(e_{16}^2=e_0\),
the selected complementary scalar weights
are the two idempotent coefficients of one
scaled anchor exponential. Their norm product
is \(\varphi\), and after centering it is one.
Proof: \hyperref[der:lambda:projective:anchor-projectors]{Eq.~\ref*{der:lambda:projective:anchor-projectors}}; \hyperref[der:lambda:projective:anchor-lambda]{Eq.~\ref*{der:lambda:projective:anchor-lambda}}; \hyperref[der:lambda:projective:hyperbolic]{Eq.~\ref*{der:lambda:projective:hyperbolic}}.
\end{theorem}

\noindent\textbf{Classical identification --- hyperbolic
identity.} The exact equation
\(\cosh^2\eta-\sinh^2\eta=1\)
is realized by the declared split-anchor
exponential.

\begin{proposition}[Conditional golden anchor element]
\label{prop:lambda:anchor:conditional}
The additional equation \(g^2=g+e_0\)
has four solutions in the anchor plane.
Selecting the mixed solution with positive
\(\chi_+\) singles out a reciprocal golden
element; the equation is an explicit
extra condition not selected by
the original anchor square.
Proof: \hyperref[der:lambda:projective:conditional-g]{Eq.~\ref*{der:lambda:projective:conditional-g}}; \hyperref[der:lambda:projective:golden-inverse]{Eq.~\ref*{der:lambda:projective:golden-inverse}}.
\end{proposition}

\begin{proposition}[Encoding a supplied additive path record]
\label{prop:lambda:path:character}
Any supplied additive integer record on
a composable path admits the indicated
positive exponential encoding and exact
logarithmic inverse. The finite Lambda
algebra does not itself provide that record.
Proof: \hyperref[der:lambda:projective:integer-character]{Eq.~\ref*{der:lambda:projective:integer-character}}.
\end{proposition}

\begin{proposition}[Normalized relative weight on the selected open path]
\label{prop:lambda:path:relative}
Let \(\mathcal P_{\rm lad}\) be the
selected open path category with distinct objects
\(q_0,\ldots,q_{16}\), and a unique forward
arrow \(\gamma_{ij}:q_i\to q_j\)
for \(i\le j\), and no wrap arrow.
The prescribed positive relative
weight \(\Lambda_{\rm rel}(\gamma_{ij})
=\lambda_j/\lambda_i\) is normalized
on identities and multiplicative
under path composition.
This is a path-category structure,
not a multiplicative character of
the frozen raw algebra.
Proof: \hyperref[der:lambda:projective:path-category]
{Eq.~\ref*{der:lambda:projective:path-category}}.
\end{proposition}

\subsection{Mixed operator weights and signed Lambda readouts}
\label{sec:lambda:readouts:section}
The original algebra has vanishing binary
arm--rim products, but compositions of its
left multiplication operators can be
nonzero. This distinction is preserved
throughout the selected Lambda operator
grading and finite signed readouts.

\begin{theorem}[Mixed operator envelope]
\label{thm:lambda:readouts:mixed}
The ordered mixed left-operator compositions
span two opposite Hom blocks,
each of dimension \(36\), and hence a
\(72\)-dimensional direct sum. The fixed
positive diagonal Lambda action assigns
nonzero integer degrees to all these blocks;
the clock conjugation cyclically permutes
six families of length twelve.
Proof: \hyperref[der:lambda:readout:mixed-actions]{Eq.~\ref*{der:lambda:readout:mixed-actions}}; \hyperref[der:lambda:readout:determinants]{Eq.~\ref*{der:lambda:readout:determinants}}; \hyperref[der:lambda:readout:hom-spaces]{Eq.~\ref*{der:lambda:readout:hom-spaces}}; \hyperref[der:lambda:readout:grade-census]{Eq.~\ref*{der:lambda:readout:grade-census}}; \hyperref[der:lambda:readout:clock-operator]{Eq.~\ref*{der:lambda:readout:clock-operator}}.
\end{theorem}

\begin{proposition}[Two distinct degree scales]
\label{prop:lambda:readouts:scale}
Actual diagonal conjugation rescales opposite matrix units
by reciprocal factors, whose geometric mean on all directed mixed
units is \(1\). A separately selected symmetric contraction
by the absolute degree has geometric mean \(\varphi^{-15/32}\).
Using unscaled absolute degrees instead gives \(\varphi^{-15/2}\).
Neither contracted mean is the mean of the conjugation factors.
Proof: \hyperref[der:lambda:readout:scale-control]{Eq.~\ref*{der:lambda:readout:scale-control}}.
\end{proposition}

\begin{theorem}[Signed arm and retained pointer readings]
\label{thm:lambda:readouts:pointer}
The signed cyclic arm multiplication yields
a coefficient cross-product reader.
Three distinct positive selected weights
give an invertible Vandermonde readout.
A separately specified finite pointer
retaining the input vectors gives another
invertible three-reading matrix; its
determinant vanishes under uniform weights.
These are recoveries of arm \emph{coefficients}.
Proof: \hyperref[der:lambda:readout:arm-bilinear]{Eq.~\ref*{der:lambda:readout:arm-bilinear}}; \hyperref[der:lambda:readout:vandermonde]{Eq.~\ref*{der:lambda:readout:vandermonde}}; \hyperref[der:lambda:readout:retained-pointer]{Eq.~\ref*{der:lambda:readout:retained-pointer}}.
\end{theorem}

\noindent\textbf{Classical identification --- Vandermonde
determinant.} Three evaluations at the
pairwise distinct positive nodes
\(\beta_\Lambda^5,\beta_\Lambda^4,\beta_\Lambda^3\)
form an invertible Vandermonde matrix.
This standard theorem applies to the
specified three-coordinate arm coefficient
reader; no universal state reconstruction
is inferred.

\begin{proposition}[Retained signed circuit contrasts]
\label{prop:lambda:readouts:circuits}
The directed four-edge and three-edge
cycles within the original admitted
windows have exact weighted signed
anchor sums. The unweighted cancellation
of one anchor component does not imply
its disappearance under nonuniform
positive weights. The formulas are
finite ordered algebraic sums.
Proof: \hyperref[der:lambda:readout:square-circuits]{Eq.~\ref*{der:lambda:readout:square-circuits}}; \hyperref[der:lambda:readout:triangle-circuits]{Eq.~\ref*{der:lambda:readout:triangle-circuits}}.
\end{proposition}

\begin{theorem}[Three diagonal probes and their obstruction]
\label{thm:lambda:readouts:diagonal}
Using all four named diagonal groups in
three selected left-operator probes gives
a rank-three arm coefficient reader.
It has a nine-dimensional kernel on the
full rim and is not a complete inverse.
The raw anchor can instead be recovered
in both coefficients from its positive
reader together with one explicitly
parenthesized associator coefficient.
Proof: \hyperref[der:lambda:readout:diagonal-probes]{Eq.~\ref*{der:lambda:readout:diagonal-probes}}; \hyperref[der:lambda:readout:probe-kernel]{Eq.~\ref*{der:lambda:readout:probe-kernel}}; \hyperref[der:lambda:readout:anchor-associator]{Eq.~\ref*{der:lambda:readout:anchor-associator}}; \hyperref[der:lambda:readout:anchor-recovery]{Eq.~\ref*{der:lambda:readout:anchor-recovery}}.
\end{theorem}

\paragraph{Finite symmetric-carrier boundary.}
The \(78\)-dimensional symmetric rim
coefficient carrier does not become
invertibly identified with the two
raw central outputs solely because
both are constructed from rim pairs.
Its symmetrized raw product has
a \(76\)-dimensional kernel.
Proof: \hyperref[der:lambda:readout:symmetric-warning]{Eq.~\ref*{der:lambda:readout:symmetric-warning}}.

Only the stated finite carriers, signed
raw reads, selected scalar weights
and composed linear maps have been
established. The two coefficients do not define an isometry on the full symmetric carrier.

\subsection{Direction sensitivity and the minimal golden selector}
\label{sec:lambda:selector:complete}
The four admitted forward addresses carry
a specified open path adjacency, distinct from
the frozen binary product. Its exact positive
two-coordinate quotient has the golden root
as proved in
\hyperref[der:lambda:intertwiner]{the quotient identity
(Eq.~\ref*{der:lambda:intertwiner})}.
The choice of the open unit adjacency remains
an explicit premise.

\begin{theorem}[Exact descent criterion and direction controls]
\label{thm:lambda:selector:direction}
The selected open adjacency preserves the
kernel of the forward central reader.
A general weighted one-step forward/backward
combination descends precisely when its two
coefficients are equal. The opposite address
window fails the same descent, whereas
reversing the factors at fixed forward
addresses gives the \emph{negative}
two-coordinate quotient.
Proof: \hyperref[der:lambda:selector:kernel]{Eq.~\ref*{der:lambda:selector:kernel}}; \hyperref[der:lambda:selector:invariant]{Eq.~\ref*{der:lambda:selector:invariant}}; \hyperref[der:lambda:selector:truncated]{Eq.~\ref*{der:lambda:selector:truncated}}; \hyperref[der:lambda:selector:backward]{Eq.~\ref*{der:lambda:selector:backward}}; \hyperref[der:lambda:selector:factor-reversal]{Eq.~\ref*{der:lambda:selector:factor-reversal}}.
\end{theorem}

\begin{proposition}[Rejected extensions do not enlarge the quotient]
\label{prop:lambda:selector:extension}
Including the self-square as an additional
coordinate or appending the first forbidden
zero-product coordinate destroys invariance
of the indicated kernel. Neither extension
may be used to redefine the admitted
raw windows.
Proof: \hyperref[der:lambda:selector:zero-extension]{Eq.~\ref*{der:lambda:selector:zero-extension}}; \hyperref[der:lambda:selector:forbidden-extension]{Eq.~\ref*{der:lambda:selector:forbidden-extension}}.
\end{proposition}

\begin{proposition}[Odd--even adjacency and phase ordering]
\label{prop:lambda:selector:parity}
Separating the four window positions by
parity gives two equivalent positive
two-by-two count factors with
characteristic polynomial \(z^2-3z+1\).
Alternating the two quotient parities,
however, yields unipotent two-step matrices,
not the square of a fixed-parity quotient.
Proof: \hyperref[der:lambda:selector:bipartite]{Eq.~\ref*{der:lambda:selector:bipartite}}; \hyperref[der:lambda:selector:phase-order]{Eq.~\ref*{der:lambda:selector:phase-order}}.
\end{proposition}

\begin{theorem}[Minimal primitive unimodular selector]
\label{thm:lambda:selector:minimal}
Within the separately declared class of
primitive nonnegative integer
two-by-two matrices of determinant
\(\pm1\), the least possible Perron
root is \(\varphi=(1+\sqrt5)/2\).
The minimizer is unique up to exchanging
its two labels and equals the
Fibonacci \(Q\)-matrix.
This theorem does not select that class
from the original raw multiplication.
Proof: \hyperref[der:lambda:selector:selector-class]{Eq.~\ref*{der:lambda:selector:selector-class}}; \hyperref[der:lambda:selector:minus-case]{Eq.~\ref*{der:lambda:selector:minus-case}}; \hyperref[der:lambda:selector:plus-case]{Eq.~\ref*{der:lambda:selector:plus-case}}; \hyperref[der:lambda:selector:unique-matrix]{Eq.~\ref*{der:lambda:selector:unique-matrix}}; \hyperref[der:lambda:selector:nonselection]{Eq.~\ref*{der:lambda:selector:nonselection}}.
\end{theorem}

\noindent\textbf{Classical identification ---
Perron--Frobenius and the Fibonacci matrix.}
The smallest positive spectral root above
is obtained by an exact integer trace and
determinant argument \emph{within the stated
matrix class}. The classical Fibonacci
matrix is thereby identified as the
two-role minimizer; the algebraic
square relation alone does not impose
this minimization.

\begin{proposition}[Uniform restriction of an explicitly given refinement]
\label{prop:lambda:selector:uniform}
Suppose a finite coefficient refinement is
defined on two copies of a twelve-address
carrier by the block rule
\(\mathcal B=\left(\begin{smallmatrix}I&T\\
I&0\end{smallmatrix}\right)\), with
\(T\mathbf1=\mathbf1\).
Then the two-dimensional subspace of
uniform coefficient pairs is invariant,
and its restriction is exactly the
Fibonacci selector. The result is
conditional on this specified refinement,
not on the anchor square alone.
Proof: \hyperref[der:lambda:selector:uniform-restriction]
{Eq.~\ref*{der:lambda:selector:uniform-restriction}}.
\end{proposition}

\subsection{Exact signed address polynomials and transported finite readings}
\label{sec:lambda:finite-read}
On the twelve frozen rim addresses, the
positive selected weights \(w_r=\beta_\Lambda^{4+r}\)
provide a central two-coordinate readout
without changing any signed raw product.

\begin{theorem}[Complete signed weighted address table]
\label{thm:lambda:finite-read:table}
The two central coefficients for every
left rim basis factor are finite integer
polynomials in \(\beta_\Lambda\).
Their twelve complete signed expressions
are displayed in
Appendix Table~\ref{tbl:lambda:finite-read:polynomial}. All four scalar
families \(A_r^{\rm med},B_r^{\rm med},A_r^{\rm med}+B_r^{\rm med},(A_r^{\rm med}+B_r^{\rm med})^2\)
separate the twelve individual basis
addresses. Such discrimination is not
an injective linear reading of every
rim coefficient vector.
Proof: \hyperref[der:lambda:finite-read:mediator-symbols]{Eq.~\ref*{der:lambda:finite-read:mediator-symbols}}; \hyperref[der:lambda:finite-read:polynomials]{Eq.~\ref*{der:lambda:finite-read:polynomials}}; \hyperref[der:lambda:finite-read:source-irreducibility]{Eq.~\ref*{der:lambda:finite-read:source-irreducibility}}; \hyperref[der:lambda:finite-read:unweighted]{Eq.~\ref*{der:lambda:finite-read:unweighted}} and
\hyperref[der:lambda:rim:mediator-test]{the
distinctness proof (Eq.~\ref*{der:lambda:rim:mediator-test})}.
\end{theorem}

\begin{proposition}[Fixed parenthesization and invisible anchor line]
\label{prop:lambda:finite-read:anchor}
The exactly left-nested central read
followed by a rim factor retains only
\(\chi_+\), and the negative anchor
idempotent annihilates the rim.
A nonzero signed negative-anchor
component must therefore be retained
before such a further multiplication
if it is to remain available.
Proof: \hyperref[der:lambda:finite-read:nested]{Eq.~\ref*{der:lambda:finite-read:nested}}.
\end{proposition}

\begin{theorem}[Fixed and transported half-cycle reading]
\label{thm:lambda:finite-read:neutrality}
A selected three-column arm-to-rim
coefficient embedding lies in the
positive half-cycle eigenspace of
the original clock. Its nonuniform
Lambda-weighted columns can have
nonzero readout through the \emph{fixed}
negative half-cycle projector.
When the projector is transported
together with the weighted columns,
this readout vanishes exactly.
The difference concerns two frames,
not an intrinsic passage into a new
raw product channel.
Proof: \hyperref[der:lambda:finite-read:embedding]{Eq.~\ref*{der:lambda:finite-read:embedding}}; \hyperref[der:lambda:finite-read:fixed-readout]{Eq.~\ref*{der:lambda:finite-read:fixed-readout}}; \hyperref[der:lambda:finite-read:comoving-readout]{Eq.~\ref*{der:lambda:finite-read:comoving-readout}}.
\end{theorem}

\begin{proposition}[Transport of the three clock slices]
\label{prop:lambda:finite-read:slices}
The order-four operator \(J_4=U^3\)
has three real coefficient projectors
of ranks \(3,3,6\). Under a
joint positive Lambda similarity,
their ranks, idempotency and invariance
relationships are unchanged even though
their untransported matrices do not
commute with the nonconstant diagonal
weights.
Proof: \hyperref[der:lambda:finite-read:slices]{Eq.~\ref*{der:lambda:finite-read:slices}}; \hyperref[der:lambda:finite-read:slices-transport]{Eq.~\ref*{der:lambda:finite-read:slices-transport}}.
\end{proposition}

\begin{proposition}[Finite averaging and fixed arm-form condition]
\label{prop:lambda:finite-read:form}
Averaging the selected diagonal rim
weights over the twelve internal
clock steps gives a scalar coefficient
operator. On the \emph{separately
specified} fixed arm coefficient
form, diagonal self-adjointness
requires equal arm weights.
This restriction is not a ban on
simultaneously transporting a
linear operator and its coefficient
form.
Proof: \hyperref[der:lambda:finite-read:orbit-average]{Eq.~\ref*{der:lambda:finite-read:orbit-average}}; \hyperref[der:lambda:finite-read:arm-form]{Eq.~\ref*{der:lambda:finite-read:arm-form}}.
\end{proposition}

\subsection{Normalized signed-sheet obstruction and finite equivalence limits}
\label{sec:lambda:two-sheet:section}
The two central anchor characters give
two \emph{different} real signed bilinear
readers on the frozen rim. The following equations use those unweighted signed matrices and their stated normalization. The golden weights enter the explicit feasible positive example.

\begin{theorem}[Six-dimensional intertwiner space]
\label{thm:lambda:two-sheet:space}
The real three-by-twelve maps satisfying
the specified two-tick signed arm
intertwining equation form a vector
space of dimension six. An explicit
six-map family constructed entirely
from finite clock polynomials spans it.
The complete signed rim coefficients
used by these maps are given in
\hyperref[tbl:lambda:finite-read:polynomial]{the
preceding twelve-row table}.
Proof: \hyperref[der:lambda:two-sheet:signed-readers]{Eq.~\ref*{der:lambda:two-sheet:signed-readers}}; \hyperref[der:lambda:two-sheet:intertwiner-space]{Eq.~\ref*{der:lambda:two-sheet:intertwiner-space}}; \hyperref[der:lambda:two-sheet:cyclic-projectors]{Eq.~\ref*{der:lambda:two-sheet:cyclic-projectors}}; \hyperref[der:lambda:two-sheet:transverse-projectors]{Eq.~\ref*{der:lambda:two-sheet:transverse-projectors}}; \hyperref[der:lambda:two-sheet:basis-generator]{Eq.~\ref*{der:lambda:two-sheet:basis-generator}}; \hyperref[der:lambda:two-sheet:quadratic-parameters]{Eq.~\ref*{der:lambda:two-sheet:quadratic-parameters}}; \hyperref[der:lambda:two-sheet:norm-identity]{Eq.~\ref*{der:lambda:two-sheet:norm-identity}}.
\end{theorem}

\begin{theorem}[No simultaneous normalized two-sheet intertwiner]
\label{thm:lambda:two-sheet:impossibility}
There is no real matrix \(Y\) for which
all four requirements hold:
\[
YU^2=S_{\rm cell}Y,\qquad YY^{\mathsf T}=2I_3,\qquad
YB_+Y^{\mathsf T}=2F_+,\qquad
YB_-Y^{\mathsf T}=2F_-.
\]
The obstruction is exact. Matching the
positive sheet fixes three squared
coefficient norms; matching the negative
sheet would then violate Cauchy--Schwarz.
Exact six-diagonal and fifteen-pair
contraction identities:
\hyperref[der:lambda:two-sheet:polarized-diagonal]
{Eq.~\ref*{der:lambda:two-sheet:polarized-diagonal}};
\hyperref[der:lambda:two-sheet:polarized-cross]
{Eq.~\ref*{der:lambda:two-sheet:polarized-cross}}.
Proof: \hyperref[der:lambda:two-sheet:plus-identity]{Eq.~\ref*{der:lambda:two-sheet:plus-identity}}; \hyperref[der:lambda:two-sheet:minus-skew]{Eq.~\ref*{der:lambda:two-sheet:minus-skew}}; \hyperref[der:lambda:two-sheet:normalization]{Eq.~\ref*{der:lambda:two-sheet:normalization}}; \hyperref[der:lambda:two-sheet:forced-split]{Eq.~\ref*{der:lambda:two-sheet:forced-split}}; \hyperref[der:lambda:two-sheet:negative-demand]{Eq.~\ref*{der:lambda:two-sheet:negative-demand}}; \hyperref[der:lambda:two-sheet:cauchy-contradiction]{Eq.~\ref*{der:lambda:two-sheet:cauchy-contradiction}}.
\end{theorem}

\noindent\textbf{Classical identification ---
Cauchy--Schwarz inequality.}
The final impossibility arises from
the elementary real inner-product
bound on two coefficient pairs,
once the normalized positive-sheet
conditions have fixed their squared
norm product to \(2/3\).
The result applies only to this exact
intertwiner class with the declared
normalizations.

\begin{proposition}[Feasible positive sheet and strict scope]
\label{prop:lambda:two-sheet:positive}
The positive sheet alone admits an
explicit golden-weighted real
intertwiner. Failure of the simultaneous
normalized two-sheet equations does
not rule out an unnormalized construction,
nor does it imply that the original
seventeen-dimensional algebra loses
its signed product information.
Proof: \hyperref[der:lambda:two-sheet:positive-witness]{Eq.~\ref*{der:lambda:two-sheet:positive-witness}}.
\end{proposition}

\clearpage

\section*{Notation and symbols}
\addcontentsline{toc}{section}{Notation and symbols}
\label{sec:lambda:notation}
The symbols below refer to precisely the finite algebraic
carriers, linear maps and selected scalar constructions
defined in this chapter. An ordinary index or coefficient
letter is local to its displayed definition; the same
letter in a different typed coordinate space does not
identify the underlying mathematical objects.

\begingroup
\small
\begin{longtable}{@{}p{.34\linewidth}p{.61\linewidth}@{}}
\toprule
Symbol & Meaning and mathematical carrier\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning and mathematical carrier\\
\midrule
\endhead
\(e_0,\ldots,e_{16}\) & Frozen real algebra basis; \(e_0\) is the multiplicative unit and \(e_{16}^2=e_0\).\\
\(V_{17},\mu\) & Seventeen-dimensional real carrier and its original ordered bilinear, generally nonassociative multiplication.\\
\(C_{\rm anc}, F_{\rm arm},R_{\rm addr}\) & Anchor, arm and rim subspaces of dimensions \(2,3,12\), respectively.\\
\(p_\pm,\chi_\pm\) & Anchor idempotents \((e_0\pm e_{16})/2\) and scalar characters \(\chi_\pm(Ae_0+Be_{16})=A\pm B\).\\
\(r,[r]_{12},U\) & Rim address in \(\mathbb Z_{12}\), its cyclic reduction and positive cyclic successor \(Ue_{4+r}=e_{4+[r+1]_{12}}\); \(U\) is not multiplication by \(e_{16}\).\\
\(A_r^{\rm win},A_{\rm win},F_{\rm win}\) & Selected open four-position unit adjacency \(A_{\rm win}=[A_r^{\rm win}]\) and its truncated forward coordinate shift.\\
\(C_r^{\rm win},G_r^{\rm win},J_C\) & Four-window reader and descended adjacency, with even/odd matrices \(C_{\rm ev},C_{\rm od}\) and \(G_{\rm ev},G_{\rm od}\); \(J_C\) swaps the anchor coordinates.\\
\(W_r^{\rm win},Q_r^{\rm win},v_j,\mathsf M^{\rm win}_{ij}\) & Selected open four-position carrier and its coordinate projector, ordered local positions and ordinary \(4\times4\) coordinate matrix units; these differ from global \(\mathsf M_{ij}\) on \(V_{17}\).\\
\(\varphi\) & Golden ratio \((1+\sqrt5)/2\), the positive root of \(z^2-z-1\); reserved for this scalar throughout this chapter.\\
\(\mathfrak S,M_{\rm ret}\) & Declared class of primitive nonnegative unimodular \(2\times2\) integer selectors and its minimizing Fibonacci matrix.\\
\(\lambda_k,\beta_\Lambda,\gamma_\Lambda\) & Selected finite ladder \(\lambda_k=\varphi^{k/16}\), basic positive step \(\beta_\Lambda=\varphi^{1/16}\), and distinct half-step \(\gamma_\Lambda=\varphi^{1/32}\).\\
\(\alpha_k,\mathcal E_{\rm dist}\) & Selected logarithmic interpolation exponents and discrete least-distortion functional; these are not clock phase indices.\\
\(\mathcal A_{\rm gen},\varsigma\) & Six-label-by-two-role finite transition-type carrier and its declared ordered substitution.\\
\(\mathcal P_{\rm gen,n},\mathcal H_{\rm gen,n},\pi_{n+1,n},V_n\) & Finite role-path set, its finite \(\ell^2\) space, truncation by one transition and the induced normalized finite path-space isometry.\\
\(a_{\varphi},b_{\varphi},P_{\rm col},P_{\rm row}\) & Role-transition coefficients \(a_{\varphi}=\varphi^{-1}\), \(b_{\varphi}=\varphi^{-2}\) and the two explicitly transposed role-transition conventions.\\
\(\mathcal P_{\rm gen}(U),\mathcal C_{\rm gen}\) & Twenty-four-coordinate role/address transfer and its two-step operator \(\mathcal C_{\rm gen}=\operatorname{diag}(U^2,U^2)\); neither is a raw product.\\
\(v_{\rm alt}\) & Alternating signed twelve-address coefficient vector, an eigenvector of \(U\) of eigenvalue \(-1\).\\
\(\mathcal P_{\rm lad},\gamma_{ij},\Lambda_{\rm rel}\) & Selected seventeen-object open path, its forward morphisms and normalized positive relative multiplicative weight functor.\\
\(K_\Lambda,W_\Lambda\) & Algebraic coefficient field \(\mathbb Q(\beta_\Lambda)\) and the selected full diagonal ladder operator on \(V_{17}\).\\
\(P_k,N_\Lambda,Z_\Lambda,R_\Lambda\) & Coordinate idempotents, uncentered and centered index operators, and reflection of the selected seventeen-position path.\\
\(\mathsf M_{ij},\mathcal E_m^\Lambda\) & Real coefficient matrix units and integer Lambda-degree homogeneous subspaces of \(\operatorname{End}_{\mathbb R}(V_{17})\).\\
\(w_r,W_{\rm addr}\) & Positive rim weights \(w_r=\lambda_{4+r}\) and their twelve-dimensional diagonal operator.\\
\(D_{\rm cut},R_{\rm wrap}\) & Selected linear cut-position operator and rank-one address wrap arrow; both act on the rim coefficient carrier.\\
\(\widehat U_\Lambda,G_\Lambda,H_{\rm coef}\) & Similarity-transported rim successor and its simultaneously transported positive coefficient form; the comparison form is local and distinct.\\
\(\omega_{\rm tri},\omega_{\rm fib},\omega_{\rm diag}\) & Products of selected address weights over the three explicitly named finite rim partitions.\\
\(W_{\rm win},C_W,A_W\) & Selected four-window positive diagonal, weighted central reader and consistently conjugated open adjacency, all on their stated four-coordinate carrier.\\
\(H_\Lambda,A_r^{\rm med}(X),B_r^{\rm med}(X),\sigma_r(X)\) & Weighted sum of the twelve rim basis elements, its two signed anchor coefficient polynomials and their sum \(\sigma_r=A_r^{\rm med}+B_r^{\rm med}\).\\
\(c_d\) & Selected positive separation factor \(\varphi^{-d}\) for admitted distances \(d=1,2,3,4\).\\
\(t_k,y_k,\xi_k,v_k,\eta_k\) & Centered positive scale, its square, its projective and signed projective coordinates, and its scalar logarithmic coordinate.\\
\(\mathrm{lc}_k,g_*\) & Centered split-anchor element of complementary ladder weights, and a particular root of the separately imposed equation \(g^2=g+e_0\).\\
\(\Lambda_\beta,\nu\) & Conditional positive path encoding and its supplied additive integer path record.\\
\(\mathcal M_{RF},\mathcal M_{FR}\) & Two opposite \(36\)-dimensional Hom spaces generated by compositions of typed left multiplication operators.\\
\(\mathcal M_{\rm mix},\mathsf M_{ij}\) & Their \(72\)-dimensional mixed direct sum and the ordinary coordinate matrix units.\\
\(W^{(k)},M_{\beta_\Lambda}\) & Selected arm diagonal weight at scalar exponent \(k\), and a separate finite three-by-three weighted pointer reading matrix.\\
\(Q_a^\Lambda,T_t^\Lambda\) & Selected signed and positively weighted ordered four-edge and three-edge rim circuit sums.\\
\(d_j,u_i,C_{\Lambda,\rm probe},\mathcal T_\Lambda\) & Four diagonal rim sums, three typed probe combinations, their rank-three coefficient reader and its map into the arm carrier.\\
\(\operatorname{As}\) & Precisely parenthesized algebra associator \((xy)z-x(yz)\); no unlicensed reassociation of raw products.\\
\(\mathsf S,\mathsf S_\Lambda,C_{\rm arm}\) & Three-column normalized arm-to-rim coefficient embedding, its positive Lambda transport and the cyclic arm basis permutation.\\
\(P_{N_-},\Pi_3\) & Negative-half-cycle coefficient projector and the order-three rim subgroup average, distinct from the anchor idempotents \(p_\pm\).\\
\(J_4,P_{\mathcal S+},P_{\mathcal S-},P_{\rm osc}\) & Full-rim order-four operator \(J_4=U^3\) and the three clock coefficient projectors of ranks \(3,3,6\); \(J_4\) is not globally a complex structure.\\
\(\widehat P\) & A selected rim projector conjugated by \(W_{\rm addr}\) together with the operator to which it is compared.\\
\(B_\pm,F_\pm,A_F\) & Two signed rim coefficient matrices, their signed arm analogues, and the canonical skew arm coefficient matrix.\\
\(S_{\rm cell}\) & Typed signed arm cyclic matrix \(-C_{\rm arm}^{-1}\), acting on the three arm coordinates and satisfying \(S_{\rm cell}^3=-I_3\).\\
\(J_{\rm tr},H_{\rm split}\) & Declared transverse finite clock polynomial and the induced symmetric split involution on a selected four-dimensional coefficient sector.\\
\(P_{\rm unif,-},P_{\rm tr,-}\) & Rank-two uniform and rank-four transverse projectors within the six-dimensional negative half-cycle carrier.\\
\(P_A,P_B,X,Y_i,Y,L_{\rm wit}\) & Two rank-two transverse projectors, a typed seed matrix, six basis intertwiners, a general real intertwiner and one explicitly normalized positive-sheet witness.\\
\(P_n,P_{\perp,\rm arm}\) & Uniform arm-line projector and its orthogonal transverse arm coefficient complement.\\
\(\mathsf{Pol}_{ij}\) & Polarized coefficient-matrix bilinear contraction used in the finite normalized two-sheet calculation.\\
\(D_{\rm win,alt}\) & Four-position diagonal sign operator for the reversed ordered reader.\\
\(C_{\rm back,ev},C_{\rm rev}\) & Backward even reader and reverse-factor reader, distinct from the forward signed window.\\
\bottomrule
\end{longtable}
\endgroup

\clearpage
\section{Structural Damping: Raw Deficits, Weighted Responses and Exact Orbits}
\label{sec:damping:structural}

The positive coefficient response is constructed from the signed
raw algebra and its admitted address windows. Selected weights,
matrix conjugation and finite response comparisons are distinct
constructions. The original multiplication remains unchanged.

\subsection{Coefficient carrier, raw-square deficit and admitted responses}
\label{sec:damping:finite-foundations}

Let \(V_{17}\) be the real, unital, generally nonassociative algebra with
the fixed signed product. Its multiplicative unit is \(e_0\), and the
fundamental square law is \(e_{16}^{\,2}=e_0\), whereas
\(e_j^{\,2}=-e_0\) for \(1\leq j\leq15\).
We work on the twelve-dimensional \emph{address coefficient carrier}
\(R_{\rm addr}=\operatorname{span}_{\mathbb R}\{e_4,\ldots,e_{15}\}\).
An address \(r\in\mathbb Z/12\mathbb Z\) denotes the existing basis
element \(e_{4+[r]_{12}}\), never a new algebra element.
The coefficient column of \(x=\sum_{r=0}^{11}x_re_{4+r}\) is again
written \(x=(x_r)\); the Euclidean pairing of these columns is only
a specified coefficient pairing.

We import the established counterclockwise successor
\(Ue_{4+[r]_{12}}=e_{4+[r+1]_{12}}\), with \(U^{12}=I\).
It is \emph{not} raw left multiplication by the anchor:
\(e_{16}e_4=e_4\), while \(Ue_4=e_5\).
Products of distinct address elements are admitted at circular
separations \(1,2,3,4\); products at separations \(5,6\) are zero.
The central reader is
\(\chi_+(ae_0+be_{16})=a+b\) on
\(\operatorname{span}_{\mathbb R}\{e_0,e_{16}\}\).
All matrix products in what follows are compositions on the coefficient
carrier, not reassociations of raw products.

\begin{theorem}[Raw-square structural deficit]
\label{thm:damping:raw-square}
With \(L_d=(I-U^d)^{\mathsf T}(I-U^d)\) and
\(D_{\rm raw}=L_2+L_4\), the binary raw square obeys
\[
 \chi_+(x^2)=3\,x^{\mathsf T}x-x^{\mathsf T}D_{\rm raw}x,
 \qquad
 x^{\mathsf T}D_{\rm raw}x\geq0
 \quad(x\in R_{\rm addr}).
\]
The deficit is determined by the even, symmetric part of the signed
table. Its square does not retain the directions of the two odd
ordered channels.
Derivation:
\hyperref[der:damping:raw:anchor-and-unit]{square law
(Eq.~\ref*{der:damping:raw:anchor-and-unit})};
\hyperref[der:damping:raw:ordered-sign-witness]{ordered and rejected
witnesses (Eq.~\ref*{der:damping:raw:ordered-sign-witness})};
\hyperref[der:damping:raw:symmetric-read]{symmetric reader
(Eq.~\ref*{der:damping:raw:symmetric-read})};
\hyperref[der:clock:average:positive]{imported finite differences
(Eq.~\ref*{der:clock:average:positive})};
\hyperref[der:damping:raw:quadratic]{raw-square identity
(Eq.~\ref*{der:damping:raw:quadratic})};
\hyperref[der:damping:raw:edge-squares]{positive deficit
(Eq.~\ref*{der:damping:raw:edge-squares})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:damping:incidence}
\textbf{Weighted graph Laplacian and Dirichlet energy}\par \(\mathcal D(m)=\mathcal B^{\mathsf T}M\mathcal B\), where \(\mathcal B\) uses the admitted edges and \(M\) is a positive diagonal conductance matrix. This coefficient-space quadratic form is not a new multiplication rule.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:damping:msd:weighted-incidence]{Eq.~\ref*{der:damping:msd:weighted-incidence}}; \hyperref[der:damping:msd:positive-kernel]{Eq.~\ref*{der:damping:msd:positive-kernel}}.
\end{equationcard}

\begin{theorem}[Accepted-window incidence family]
\label{thm:damping:accepted-incidence}
For \(1\leq d\leq4\) put
\(b_{d,s}=\epsilon_{s+d}-\epsilon_s\), where
\(\epsilon_r\) is the standard coefficient column and subscripts are
reduced modulo twelve. The unweighted accepted-window response
\(\Delta_{\rm win}=\sum_{d=1}^4L_d\) and its channel census
are established by the structural clock. We use that result here,
without repeating its proof.
More generally, for \emph{declared} positive coefficients
\(m_{d,s}>0\) define
\[
 {\cal D}(m)=\sum_{d=1}^4\sum_{s=0}^{11}
       m_{d,s}\,b_{d,s}b_{d,s}^{\mathsf T}.
\]
Both responses are positive semidefinite, annihilate the uniform
column \(\mathbf1\), and have exactly that one-dimensional kernel
and rank eleven. A prescribed symmetric off-diagonal edge matrix
has a unique zero-row-sum diagonal completion.
No coefficient is inserted on forbidden raw separations.
Derivation:
\hyperref[der:clock:average:components]{imported channel components
(Eq.~\ref*{der:clock:average:components})};
\hyperref[der:clock:average:sum]{imported unit-window sum
(Eq.~\ref*{der:clock:average:sum})};
\hyperref[der:damping:msd:weighted-incidence]{general positive incidence
(Eq.~\ref*{der:damping:msd:weighted-incidence})};
\hyperref[der:damping:msd:positive-kernel]{kernel and rank
(Eq.~\ref*{der:damping:msd:positive-kernel})};
\hyperref[der:damping:msd:neutral-completion]{diagonal completion
(Eq.~\ref*{der:damping:msd:neutral-completion})}.
\end{theorem}

\noindent\textbf{Classical identification --- Kirchhoff graph
Laplacian and graph Dirichlet form.}
The finite incidence identity
\({\cal D}(m)={\cal B}^{\mathsf T}M{\cal B}\), with
\(M=\operatorname{diag}(m_{d,s})>0\), is precisely the
weighted graph Laplacian on the stated twelve-vertex support, and
\(x^{\mathsf T}{\cal D}(m)x\) is its Dirichlet form.
The support comes from the signed algebra; the incidence factorization
is derived on its coefficient carrier. This is a scoped realization of
a classical construction, \emph{not} a derivation of the general
graph-Laplacian theory.
See the directly linked
\hyperref[der:clock:average:sum]{unweighted incidence
(Eq.~\ref*{der:clock:average:sum})},
\hyperref[der:damping:msd:weighted-incidence]{weighted form
(Eq.~\ref*{der:damping:msd:weighted-incidence})} and
\hyperref[der:damping:msd:positive-kernel]{kernel computation
(Eq.~\ref*{der:damping:msd:positive-kernel})}.

\begin{proposition}[Correct row ownership of an edge weight]
\label{prop:damping:row-alignment}
Let \(C_d=I-U^{-d}\), \(B_d=I-U^d\), and
\(M_d^{\rm edge}=\operatorname{diag}(m_{d,s})\).
Then \(M_d^{\rm row}=U^dM_d^{\rm edge}U^{-d}\) is necessary for
the two incidence orientations to describe the same response:
\[
 {\cal D}(m)=\sum_{d=1}^4 C_d^{\mathsf T}M_d^{\rm edge}C_d
            =\sum_{d=1}^4 B_d^{\mathsf T}M_d^{\rm row}B_d.
\]
Using unshifted edge weights with \(B_d\) is false in general,
as an explicit positive counterexample shows.
Derivation:
\hyperref[der:damping:msd:aligned-rows]{row relabeling
(Eq.~\ref*{der:damping:msd:aligned-rows})};
\hyperref[der:damping:msd:negative-control]{rejection witness
(Eq.~\ref*{der:damping:msd:negative-control})}.
\end{proposition}

The general positive family is not yet the \emph{selected} weighted
multiscale response. Positive endpoint rescaling and depth weights
are additional declared interfaces; they are inspected separately.
No universal geometric-mean damping rule is inferred here.
The three positive raw-channel families, the three components under
conjugation by \(J_4=U^3\), and the clock's three vector slices belong
to different typed decompositions and are not identified by their
cardinalities.

\subsection{Source-fixed multiscale weights and the neutral response}
\label{sec:damping:multiscale:weights}

The preceding positive-edge form does not select an edge
conductance by itself. For the present \emph{specified} weighted
family, import the earlier conditional choice of the golden
ladder: the endpoint ratio \(\varphi=(1+\sqrt5)/2\) is used
with a uniformly spaced logarithmic interpolation,
\(\lambda_k=\varphi^{k/16}\) for \(0\leq k\leq16\).
That choice has a proof and separate assumptions in the ladder
construction; neither the anchor square \(e_{16}^{\,2}=e_0\)
alone nor the unweighted finite clock elects it.
The
\hyperref[der:lambda:golden]{finite spectral quotient
(Eq.~\ref*{der:lambda:golden})},
\hyperref[der:lambda:endpoints]{chosen endpoint
(Eq.~\ref*{der:lambda:endpoints})} and
\hyperref[der:lambda:ladder]{selected interpolation
(Eq.~\ref*{der:lambda:ladder})}
are used by reference, not reproduced here.

\begin{definition}[Positive coefficient profile]
\label{def:damping:source:weight}
For \(s\in\{0,\ldots,11\}\), \(1\leq d\leq4\),
let \(t=[s+d]_{12}\) and let \(\gamma_\Lambda=\varphi^{1/32}>1\).
The source-fixed set of \(48\) strictly positive coefficients is
\[
 m_{d,s}=\gamma_\Lambda^{q(d,s)},\qquad
 q(d,s)=8+s+t-32d,\qquad
 M_d^{\rm edge}=\operatorname{diag}(m_{d,0},\ldots,m_{d,11}).
\]
The exponent list is interpreted in powers of \(\gamma_\Lambda\),
\emph{not} in powers of \(\varphi^{1/16}\).
As a conditional consistency interface, these coefficients admit
the factorization
\(m_{d,s}=\varphi^{-d}\sqrt{w_sw_t}\),
\(w_s=\varphi^{(4+s)/16}\); this is not the selection of a
universal geometric-mean damping law.
\end{definition}

\begin{theorem}[Exact selected finite MSD response]
\label{thm:damping:multiscale:source}
With the accepted support and the imported coefficient profile,
the response \(D=\Delta_{\rm MSD}\) is the unique real symmetric
zero-row-sum matrix whose off-diagonal entries are the negatives
of the prescribed edge weights. It has the explicit realization
\[
 D=\sum_{d=1}^4\sum_{s=0}^{11}
 m_{d,s}(\epsilon_{s+d}-\epsilon_s)
          (\epsilon_{s+d}-\epsilon_s)^{\mathsf T}.
\]
Its \(48\) edges give exactly \(192\) signed contributions
to matrix coefficients before aggregation; these are not
\(192\) distinct cells or edges. In particular
\(\ker D=\mathbb R\mathbf1\), \(\operatorname{rank}D=11\)
and \(\operatorname{im}D=\mathbf1^\perp\).
Derivation:
\hyperref[der:damping:weights:factor-interface]{conditional
factor interface (Eq.~\ref*{der:damping:weights:factor-interface})};
\hyperref[der:damping:weights:exponent]{correct exponent basis
(Eq.~\ref*{der:damping:weights:exponent})};
\hyperref[der:damping:weights:expansion]{all edge matrix terms
(Eq.~\ref*{der:damping:weights:expansion})};
\hyperref[der:damping:msd:aligned-rows]{row/edge alignment
(Eq.~\ref*{der:damping:msd:aligned-rows})};
\hyperref[der:damping:msd:positive-kernel]{kernel and rank
(Eq.~\ref*{der:damping:msd:positive-kernel})};
\hyperref[der:damping:msd:neutral-completion]{uniqueness
(Eq.~\ref*{der:damping:msd:neutral-completion})}.
\end{theorem}

\begin{theorem}[Coefficient range and coercive comparison]
\label{thm:damping:weights:bounds}
The \(48\) source exponents have minimum \(-116\) and
maximum \(-3\), as shown by the
complete exponent table (Appendix Table~\ref{tab:damping:weights:exponents}). Consequently the selected response obeys,
in the Loewner order of symmetric matrices,
\[
 \varphi^{-29/8}\Delta_{\rm win}
 \preceq D\preceq
 \varphi^{-3/32}\Delta_{\rm win}.
\]
For each \(x\perp\mathbf1\),
\(x^{\mathsf T}Dx\geq
 \varphi^{-29/8}(8-\sqrt3)\|x\|^2\).
The final spectral constant is the established
finite-clock gap, not a measured relaxation rate.
Derivation:
\hyperref[der:damping:weights:range]{verified exponent limits
(Eq.~\ref*{der:damping:weights:range})};
\hyperref[der:damping:weights:loewner]{quadratic order
(Eq.~\ref*{der:damping:weights:loewner})};
\hyperref[der:clock:average:modal]{clock modal gap
(Eq.~\ref*{der:clock:average:modal})};
\hyperref[der:damping:weights:coercive]{coercivity
(Eq.~\ref*{der:damping:weights:coercive})}.
\end{theorem}

\noindent\textbf{Classical identification --- Loewner order and
the finite weighted Poincar\'e bound.}
The inequalities above compare positive
symmetric coefficient matrices in
Loewner order: \(A\preceq B\) if
\(x^{\mathsf T}(B-A)x\ge0\) for every real \(x\).
The lower bound on the uniform orthogonal
complement is the corresponding finite
spectral-gap (Poincar\'e) inequality.
Both are derived on this selected
twelve-address graph.
Derivation:
\hyperref[der:damping:weights:loewner]{coefficientwise
Loewner comparison
(Eq.~\ref*{der:damping:weights:loewner})};
\hyperref[der:damping:weights:coercive]{finite
spectral bound
(Eq.~\ref*{der:damping:weights:coercive})}.

No continuous evolution follows from these algebraic forms.
The edge weights retain the four signed source channels
as separate records, while the positive quadratic response
itself does not reproduce their ordered signs. The comparisons
in this subsection are on the real coefficient carrier.

\subsection{Four signed channels and three positive weighted families}
\label{sec:damping:positive:families}

For each admitted edge \(\{s,t\}\), the frozen raw
product records a channel \(j=[s+t]_4\). The
\emph{ordered} products in channels one and three
retain an antisymmetric sign which no positive
incidence form can reproduce. We therefore keep
the four channel labels even though the positive
edge differences admit a useful three-family grouping.
The four unweighted channel component graphs and
their exact nullspaces have already been established
in the clock section:
\hyperref[der:clock:average:components]{component proof
(Eq.~\ref*{der:clock:average:components})}.

\begin{theorem}[Weighted channel kernels are support-rigid]
\label{thm:damping:weighted:channels}
Let \(D_j^w\) be the selected positive incidence response
restricted to the admitted edges with \([s+t]_4=j\).
For the real coefficient columns
\[
 u_t=\sum_{a=0}^{2}\epsilon_{t+4a},
 \qquad t=0,1,2,3,
\]
their exact kernels are
\[
\begin{array}{c|l|c}
 j&\ker D_j^w&\operatorname{rank}D_j^w\\\hline
 0&\operatorname{span}(u_0,u_2,u_1+u_3)&9\\
 1&\operatorname{span}(u_0+u_1,u_2+u_3)&10\\
 2&\operatorname{span}(u_1,u_3,u_0+u_2)&9\\
 3&\operatorname{span}(u_0+u_3,u_1+u_2)&10
\end{array}
\]
All ranks hold for \emph{any strictly positive weights}
on precisely these four graphs, not only the golden
profile. The weighted operators need not commute
with the one-tick successor.
Derivation:
\hyperref[der:damping:channels:weighted-parts]{exact weighted
partition (Eq.~\ref*{der:damping:channels:weighted-parts})};
\hyperref[der:damping:channels:support-kernel]{positive-weight
kernel transfer (Eq.~\ref*{der:damping:channels:support-kernel})};
\hyperref[der:damping:channels:bases]{component null bases
(Eq.~\ref*{der:damping:channels:bases})}.
\end{theorem}

\begin{theorem}[Positive three-family response]
\label{thm:damping:weighted:triple}
With
\(\mathcal D_0=D_0^w\),
\(\mathcal D_{16}=D_2^w\) and
\(\mathcal D_{\rm anti}=D_1^w+D_3^w\),
we have the positive decomposition
\[
 D=\mathcal D_0+\mathcal D_{16}
                +\mathcal D_{\rm anti},
 \qquad
 \bigl(\operatorname{rank}\mathcal D_0,
       \operatorname{rank}\mathcal D_{16},
       \operatorname{rank}\mathcal D_{\rm anti}\bigr)
 =(9,9,11).
\]
The first two share the alternating null direction;
the third removes it without removing uniform
neutrality. In particular this grouping cannot
be identified with the operator-phase decomposition
under conjugation by \(J_4=U^3\), whose projectors
act on \emph{matrices}, not on the signed raw edge labels.
Derivation:
\hyperref[der:damping:channels:three-positive]{positive
decomposition (Eq.~\ref*{der:damping:channels:three-positive})};
\hyperref[der:damping:channels:alternating]{alternating
contrast (Eq.~\ref*{der:damping:channels:alternating})};
\hyperref[der:damping:channels:union]{combined kernels
(Eq.~\ref*{der:damping:channels:union})}.
\end{theorem}

The channel groups are recorded on a twelve-dimensional
coefficient carrier, and are not oscillation eigenmodes. Distinguishing the two raw central output
ports from their positive forms requires the signed
raw multiplication readers separately.

\subsection{The three operator phases under quarter-period conjugation}
\label{sec:damping:operator:phases}

The successor \(U\) is an operator on the twelve-dimensional
address carrier. Its third power \(J_4=U^3\) has \(J_4^4=I\).
We now apply \emph{conjugation} by \(J_4\) to a
\emph{matrix} \(A\in\operatorname{End}_{\mathbb R}(R_{\rm addr})\):
\(\mathcal T_3(A)=J_4AJ_4^{-1}\). This has a
different domain from either an address-slice
decomposition or a partition of signed raw edges.

\begin{theorem}[Real three-phase polynomial decomposition]
\label{thm:damping:phase:decomposition}
The fixed source-weighted response has the unique decomposition
\(D=D_{\rm fix}+D_{\rm sign}+D_{\rm osc}\), where
\[
\begin{aligned}
D_{\rm fix}&=\tfrac14(D+\mathcal T_3 D+\mathcal T_3^2D+\mathcal T_3^3D),\\
D_{\rm sign}&=\tfrac14(D-\mathcal T_3 D+\mathcal T_3^2D-\mathcal T_3^3D),\\
D_{\rm osc}&=\tfrac12(D-\mathcal T_3^2D).
\end{aligned}
\]
The three real projection operators on matrix space
are mutually annihilating and sum to the identity.
They satisfy
\(\mathcal T_3 D_{\rm fix}=D_{\rm fix}\),
\(\mathcal T_3 D_{\rm sign}=-D_{\rm sign}\), and
\(\mathcal T_3^2D_{\rm osc}=-D_{\rm osc}\).
Their existence is valid for \emph{any} matrix \(D\);
the ranks below use the specified source weights.
Derivation:
\hyperref[der:damping:phase:operator-order]{operator order
(Eq.~\ref*{der:damping:phase:operator-order})};
\hyperref[der:damping:phase:projectors]{polynomial projectors
(Eq.~\ref*{der:damping:phase:projectors})};
\hyperref[der:damping:phase:eigenspaces]{eigenspace
identities (Eq.~\ref*{der:damping:phase:eigenspaces})}.
\end{theorem}

\noindent\textbf{Classical identification --- real cyclic
group character projectors.}
The displayed decomposition is the
\(C_4\) character decomposition of the real
matrix representation \(\mathcal T_3\); the two
non-real complex characters combine into one
real two-dimensional rotation type. The projectors
are derived by reducing polynomials modulo
\(z^4-1\) on this stated carrier.
They are not an identification of three
independent clock slices or of three forces.
Derivation:
\hyperref[der:damping:phase:projectors]{finite
character projectors (Eq.~\ref*{der:damping:phase:projectors})};
\hyperref[der:damping:phase:eigenspaces]{their action
(Eq.~\ref*{der:damping:phase:eigenspaces})}.

\begin{theorem}[Exact ranks and signatures of the specified response]
\label{thm:damping:phase:ranks}
For the specified strictly positive \(48\)-edge weights,
the three real symmetric components have
\[
\begin{array}{c|c|c}
\text{component}&\operatorname{rank}&(n_+,n_-,n_0)\\\hline
D_{\rm fix}&11&(11,0,1)\\
D_{\rm sign}&10&(5,5,2)\\
D_{\rm osc}&10&(5,5,2)
\end{array}
\]
The first component is positive semidefinite.
The latter two are \emph{signed} contrasts and are
not positive damping responses by themselves.
The rank of \(D_{\rm osc}\) has an analytical
six-by-six connected-chain proof; the lower
bound for \(D_{\rm sign}\) is certified by
a nonzero exact algebraic-field minor, using the
\hyperref[der:lambda:grading:irreducibility]{degree-64 coefficient
lemma (Eq.~\ref*{der:lambda:grading:irreducibility})}.
Derivation:
\hyperref[der:damping:phase:halfblock]{half-clock
block expression (Eq.~\ref*{der:damping:phase:halfblock})};
\hyperref[der:damping:phase:halfkernel]{oscillating
kernel/signature (Eq.~\ref*{der:damping:phase:halfkernel})};
\hyperref[der:damping:phase:fixed-positive]{fixed
positivity (Eq.~\ref*{der:damping:phase:fixed-positive})};
\hyperref[der:damping:phase:sign-minor]{signed rank
certificate (Eq.~\ref*{der:damping:phase:sign-minor})}.
\end{theorem}

\begin{proposition}[Nontrivial real oscillation plane]
\label{prop:damping:phase:osc-plane}
For \(X=D_{\rm osc}\ne0\) and \(Y=\mathcal T_3 X\),
the real operator orbit is \(X,Y,-X,-Y\),
with \(X,Y\) linearly independent.
This is a rotation of \emph{operators};
it is not the assertion that \(J_4^2=-I\)
on the entire twelve-dimensional coefficient carrier.
Derivation:
\hyperref[der:damping:phase:osc-plane]{operator
rotation (Eq.~\ref*{der:damping:phase:osc-plane})}.
\end{proposition}

This matrix-phase triple has ranks \((11,10,10)\),
whereas the positive raw-channel-family triple
has ranks \((9,9,11)\). There is no mathematical
basis for merging the two decompositions.

\subsection{The full twelve-frame orbit and its faithful linear span}
\label{sec:damping:orbit:faithful}

The selected coefficient profile has a fixed address
origin. For \(r\in\mathbb Z_{12}\) define its
clock-translated response
\(D_r^{\rm orb}=U^rDU^{-r}\).
Each such response retains the same admitted
support and the same strictly positive
edge weights after their common transport.
It is not a new raw multiplication law.

\begin{equationcard}
\phantomsection\label{card:damping:reynolds}
\textbf{Reynolds average}\par \(\overline D=\tfrac1{12}\sum_{r=0}^{11}U^rDU^{-r}\) is the orthogonal matrix average for the cyclic action. It is distinct from the selected source-fixed response.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:damping:orbit:covariance]{Eq.~\ref*{der:damping:orbit:covariance}}; \hyperref[der:damping:orbit:average]{Eq.~\ref*{der:damping:orbit:average}}; \hyperref[der:damping:orbit:reynolds]{Eq.~\ref*{der:damping:orbit:reynolds}}.
\end{equationcard}

\begin{theorem}[Orbit average and loss of the source cut]
\label{thm:damping:orbit:reynolds}
The average
\[
 \overline D=\frac1{12}\sum_{r=0}^{11}
     D_r^{\rm orb}
 =\sum_{d=1}^{4}\overline m_dL_d,
 \qquad
 \overline m_d=\frac1{12}\sum_{s=0}^{11}m_{d,s}>0,
\]
is positive semidefinite with
\(\ker\overline D=\mathbb R\mathbf1\),
\(\operatorname{rank}\overline D=11\),
and \([U,\overline D]=0\).
The averaging operator is an orthogonal
projection in the Frobenius pairing on
real matrices. The averaged matrix \(\overline D\)
is not the source-fixed response \(D\):
the latter has distinct distance-four conductances
\(m_{4,0}=\gamma_\Lambda^{-116}\) and
\(m_{4,1}=\gamma_\Lambda^{-114}\), whereas the average
has a common conductance at that distance.
Derivation:
\hyperref[der:damping:orbit:covariance]{clock covariance
(Eq.~\ref*{der:damping:orbit:covariance})};
\hyperref[der:damping:orbit:average]{explicit average
(Eq.~\ref*{der:damping:orbit:average})};
\hyperref[der:damping:orbit:reynolds]{Frobenius
projection (Eq.~\ref*{der:damping:orbit:reynolds})}.
\end{theorem}

\noindent\textbf{Classical identification --- Reynolds
averaging.}
The finite mean of conjugation by \(C_{12}\)
is the Reynolds operator of this
orthogonal representation, with the
explicit fixed-point space consisting of
matrices commuting with \(U\).
This is a finite classical group average,
derived on the real matrix carrier.
Proof:
\hyperref[der:damping:orbit:reynolds]{the finite
idempotent (Eq.~\ref*{der:damping:orbit:reynolds})}.

\begin{theorem}[Exact linear independence of all twelve frames]
\label{thm:damping:orbit:independence}
For the specified coefficients
\(m_{d,s}=\gamma_\Lambda^{8+s+[s+d]_{12}-32d}\),
the twelve matrices \(D_r^{\rm orb}\)
are linearly independent over \(\mathbb R\).
The proof uses the
\hyperref[der:lambda:grading:irreducibility]{degree-64
coefficient-field lemma
(Eq.~\ref*{der:lambda:grading:irreducibility})}.
The linear map specified on the genuine
raw rim basis by
\[
 \mathcal F_D(e_{4+r})=D_r^{\rm orb}
 \quad(0\leq r<12)
\]
is consequently an isomorphism onto its
twelve-dimensional image and satisfies
\(\mathcal F_D(Ux)=
 U\mathcal F_D(x)U^{-1}\).
This is a clock-equivariant \emph{linear}
representation, not an algebra
homomorphism for the raw product.
Derivation:
\hyperref[der:damping:orbit:circulant]{distance-four
coefficient matrix (Eq.~\ref*{der:damping:orbit:circulant})};
\hyperref[der:damping:orbit:degree-bound]{field-degree
nonvanishing (Eq.~\ref*{der:damping:orbit:degree-bound})};
\hyperref[der:damping:orbit:minor-certificates]{independent
finite-field witnesses (Eq.~\ref*{der:damping:orbit:minor-certificates})};
\hyperref[der:damping:orbit:linear-map]{faithfulness
(Eq.~\ref*{der:damping:orbit:linear-map})}.
\end{theorem}

\noindent\textbf{Classical identification --- circulant
Fourier criterion.}
The auxiliary matrix of translated
distance-four coefficients is circulant.
Its determinant is the product of its
twelve Fourier eigenvalues, each
proved nonzero using the degree of
the selected algebraic coefficient.
This is an instance of classical
finite Fourier diagonalization,
not a claim of novelty for the
general circulant theorem.
Derivation:
\hyperref[der:damping:orbit:circulant]{circulant
construction (Eq.~\ref*{der:damping:orbit:circulant})};
\hyperref[der:damping:orbit:degree-bound]{nonzero
Fourier values (Eq.~\ref*{der:damping:orbit:degree-bound})}.

\noindent For the classical identity, see \hyperref[card:clock:fourier]{finite Fourier diagonalization}; the application below uses its own stated carrier.

\begin{theorem}[Six-phase response and its distance-two circulant]
\label{thm:damping:orbit:even}
For the weighted response \(D\) of
\hyperref[thm:damping:multiscale:source]{the finite multiscale construction},
the six responses \(D_{2k}^{\rm orb}\), \(0\le k<6\), are independent. Their six selected distance-two reads form a circulant matrix with a strictly positive determinant:
\begin{equation}
\begin{aligned}
 C^{(2)}_{jk}&=-(D_{2k}^{\rm orb})_{2j,[2j+2]_{12}},\\
 \det C^{(2)}&=\gamma_\Lambda^{-324}(t-1)^6\varphi_4(t)\varphi_3(t)^6\varphi_{12}(t),
 \qquad t=\gamma_\Lambda^4>1 .
\end{aligned}
\label{eq:damping:orbit:even-det}
\end{equation}
Here \(\varphi_d(t)\) denotes the \(d\)-th cyclotomic polynomial;
the factor \(\varphi_{12}(t)\) does not increase the period.
Within the six-phase operator span the exact-order sectors of
\(\operatorname{Ad}_{U^2}\) at \(d=1,2,3,6\) have dimensions \(1,1,2,2\),
respectively. They are not the vector slices of the clock. An optical
quadratic with fewer modes does not determine these weighted sectors
without an intertwining map.
Derivation:
\hyperref[der:damping:orbit:even-reads]{six coefficient reads},
\hyperref[der:damping:orbit:even-det]{determinant factorization},
and \hyperref[der:damping:orbit:even-sectors]{exact-order sectors}.
\end{theorem}

\begin{proposition}[Faithful orbit is not raw multiplicativity]
\label{prop:damping:orbit:no-raw-hom}
The uniform coefficient direction has a
nonzero image under the orbit map,
although every individual response
annihilates that direction as a state.
Furthermore, there are raw-zero
rim products whose \emph{image matrices}
have a nonzero operator product.
Therefore no raw multiplication identity
is inferred from orbit equivariance.
Derivation:
\hyperref[der:damping:orbit:trace]{uniform image and
trace (Eq.~\ref*{der:damping:orbit:trace})};
\hyperref[der:damping:orbit:product-no-go]{zero-product
obstruction (Eq.~\ref*{der:damping:orbit:product-no-go})}.
\end{proposition}

Clock conjugation compares coefficient frames.

\subsection{The generated real matrix algebra and signed recovery}
\label{sec:damping:envelope:recovery}

On the same real coefficient carrier
let \(H_6=U^6\), \(D_6^{\rm orb}=H_6DH_6^{-1}\)
and \(a_{\rm half}=(\mathbf1_6,-\mathbf1_6)^{\mathsf T}\).
The oscillating contrast established
earlier has exactly the two-dimensional
kernel \(\operatorname{span}(\mathbf1,a_{\rm half})\),
whereas \(D\) has only the uniform kernel.
That distinction supplies a rank-one
operator inside the matrix algebra
generated by two response frames.

\begin{theorem}[Cyclic recovery and full matrix envelope]
\label{thm:damping:envelope:full}
For the specified weights, the eleven
Krylov columns
\[
 \mathcal K_a=[a_{\rm half},Da_{\rm half},
 \ldots,D^{10}a_{\rm half}]
\]
are linearly independent and span
\(\mathbf1^\perp\). They are sufficient
to generate, together with the uniform
projection, all endomorphisms of that
eleven-dimensional complement:
\[
 \boxed{\operatorname{Alg}_{\mathbb R}
 (I,D,D_6^{\rm orb})
 \cong\mathbb R\oplus M_{11}(\mathbb R)},
 \qquad \dim_{\mathbb R}=122.
\]
The generated algebra of the entire
twelve-frame orbit and the identity
is the same. The nonzero-minor inference uses the
\hyperref[der:lambda:grading:irreducibility]{degree-64
coefficient-field lemma
(Eq.~\ref*{der:lambda:grading:irreducibility})}. This is an associative
algebra of \emph{coefficient matrices},
not a statement that the original
seventeen-dimensional raw product
is associative.
Derivation:
\hyperref[der:damping:envelope:kernel-projectors]{polynomial
kernel projectors
(Eq.~\ref*{der:damping:envelope:kernel-projectors})};
\hyperref[der:damping:envelope:krylov]{finite cyclic-vector
certificate (Eq.~\ref*{der:damping:envelope:krylov})};
\hyperref[der:damping:envelope:dyads]{121 dyads
(Eq.~\ref*{der:damping:envelope:dyads})};
\hyperref[der:damping:envelope:block-algebra]{complete
envelope (Eq.~\ref*{der:damping:envelope:block-algebra})}.
\end{theorem}

\noindent\textbf{Classical identification --- finite
Krylov controllability/observability criterion.}
The columns \(a,Da,\ldots,D^{10}a\)
form a cyclic basis of \(\mathbf1^\perp\).
Since \(D=D^{\mathsf T}\), their
transpose rows provide an injective
signed linear reading on that subspace.
The uniform row must be added for
full recovery on \(\mathbb R^{12}\).
This is the finite Krylov rank criterion on the coefficient space.
Derivation:
\hyperref[der:damping:envelope:krylov]{independence
(Eq.~\ref*{der:damping:envelope:krylov})};
\hyperref[der:damping:envelope:reader]{signed
readout (Eq.~\ref*{der:damping:envelope:reader})}.

\begin{proposition}[Signed half-period reconstruction]
\label{prop:damping:envelope:halfturn}
The two frames \(D,D_6^{\rm orb}\),
together with the specified
\emph{signed} source column
\(a_{\rm half}\), determine the
half-period permutation \(H_6\)
by an exact Gram-inverse formula.
The two matrices \emph{alone} do not distinguish
\(H_6\) from \(2E-H_6\), where \(E\) projects onto the
uniform line. For the nonzero probe \(a_{\rm half}\),
the prescribed action is \(H_6a_{\rm half}=-a_{\rm half}\),
whereas \((2E-H_6)a_{\rm half}=a_{\rm half}\).
Replacing the probe by its negative does not change
either eigenvalue.
Derivation:
\hyperref[der:damping:envelope:reader]{cyclic
reader (Eq.~\ref*{der:damping:envelope:reader})};
\hyperref[der:damping:envelope:halfturn]{half-turn
reconstruction (Eq.~\ref*{der:damping:envelope:halfturn})};
\hyperref[der:damping:envelope:sign-choice]{unresolved
sign from frames alone
(Eq.~\ref*{der:damping:envelope:sign-choice})}.
\end{proposition}

The numerical dimension \(122\)
comes from \(1+11^2\) on a declared
direct-sum carrier.

\subsection{The cyclic ring response and rejected-window diagnostics}
\label{sec:damping:ring:diagnostics}

The order-twelve address successor determines the
unweighted ring difference
\(L_1=2I-U-U^{-1}\). Its general
difference proof, spectrum and kernel
are part of the clock construction,
not repeated here:
\hyperref[der:clock:average:positive]{the exact finite
clock difference theorem
(Eq.~\ref*{der:clock:average:positive})}.
The \emph{weighted} ring is a distinct,
source-conditioned response.

\begin{proposition}[Weighted nearest-neighbour ring]
\label{prop:damping:ring:weighted}
Restrict the specified weights to distance one:
\[
 D_{\rm ring}
 =\sum_{s=0}^{11}m_{1,s}
 (\epsilon_{s+1}-\epsilon_s)
 (\epsilon_{s+1}-\epsilon_s)^{\mathsf T}.
\]
The indices on \(\epsilon\) are taken modulo twelve.
All weights are strictly positive.
Thus \(D_{\rm ring}\succeq0\),
\(\ker D_{\rm ring}=\mathbb R\mathbf1\)
and \(\operatorname{rank}D_{\rm ring}=11\).
The response is not generally the
unweighted circulant \(L_1\), nor is it
automatically invariant under a one-tick shift.
Derivation:
\hyperref[der:damping:ring:weighted]{single-window
weighted form (Eq.~\ref*{der:damping:ring:weighted})};
\hyperref[der:damping:msd:positive-kernel]{common positive
kernel principle
(Eq.~\ref*{der:damping:msd:positive-kernel})}.
\end{proposition}

\begin{theorem}[Complete accepted/rejected coefficient partition]
\label{thm:damping:ring:complement}
Define \emph{diagnostic} differences on the
otherwise raw-forbidden separations:
\[
 \Delta_{\rm rej}=L_5+\tfrac12L_6,\qquad
 Q_0=I-\tfrac1{12}\mathbf1\mathbf1^{\mathsf T}.
\]
Then
\[
 \boxed{\Delta_{\rm win}+\Delta_{\rm rej}
       =12Q_0},\qquad
 \ker\Delta_{\rm rej}=\mathbb R\mathbf1.
\]
These are identities of finite coefficient
Laplacians. They do \emph{not} reopen
products at raw distances five or six.
Derivation:
\hyperref[der:damping:ring:complete]{complete
edge complement
(Eq.~\ref*{der:damping:ring:complete})};
\hyperref[der:damping:ring:rejected-kernel]{diagnostic
kernel (Eq.~\ref*{der:damping:ring:rejected-kernel})};
\hyperref[der:damping:ring:raw-no-go]{raw-zero
counterexample (Eq.~\ref*{der:damping:ring:raw-no-go})}.
\end{theorem}

\noindent\textbf{Classical identification --- complete-graph
Laplacian.}
The relation \(12Q_0=12I-\mathbf1\mathbf1^{\mathsf T}\)
is the Laplacian of the complete
twelve-vertex simple graph. The
accepted and rejected diagnostic supports
partition its edges, with the antipodal
separation counted once by the factor
one half. The identity is obtained on
this finite carrier and does not alter
the original product.
Derivation:
\hyperref[der:damping:ring:complete]{exact
partition (Eq.~\ref*{der:damping:ring:complete})}.

An extension to a ring with another
number of cells requires specifying
its own coefficient carrier and shift;
neither the twelve-address raw table
nor the selected MSD weights silently
define such a family. In particular
the operator acts only on cyclic address coefficients.

\subsection{A conditional dimensionless comparison and its local budget}
\label{sec:damping:comparison:conditional}

The positive finite response \(D\) is a matrix, not
an elected time-evolution generator. We therefore
introduce the following comparison only \emph{after}
explicitly choosing an independent, dimensionless
parameter \(u\geq0\).

\begin{equationcard}
\phantomsection\label{card:damping:heat}
\textbf{Finite graph heat semigroup}\par \(S_D(u)=e^{-uD}\) for \(u\geq0\) is the symmetric contraction of the stipulated positive comparison \(x'=-Dx\); \(u\) is a chosen dimensionless parameter.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:damping:comparison:semigroup]{Eq.~\ref*{der:damping:comparison:semigroup}}; \hyperref[der:damping:comparison:decay]{Eq.~\ref*{der:damping:comparison:decay}}.
\end{equationcard}

\begin{proposition}[Finite positive contraction comparison]
\label{prop:damping:comparison:semigroup}
For the separately chosen linear comparison
\(\frac{dx}{du}=-Dx\) on the real address
coefficient space,
\[
 S_D(u)=e^{-uD},\qquad x(u)=S_D(u)x(0),
\]
the maps form a symmetric contraction
semigroup. Each conserves the uniform
coefficient mean, fixes the uniform
line pointwise and contracts its
orthogonal complement with
\[
 \|S_D(u)x\|\leq
 e^{-u\,\varphi^{-29/8}(8-\sqrt3)}
 \|x\|\qquad (x\perp\mathbf1).
\]
This is a theorem about the chosen
functional calculus, not about a
fundamental rate of damping.
Derivation:
\hyperref[der:damping:comparison:semigroup]{spectral
functional calculus
(Eq.~\ref*{der:damping:comparison:semigroup})};
\hyperref[der:damping:comparison:decay]{positive gap
bound (Eq.~\ref*{der:damping:comparison:decay})}.
\end{proposition}

\noindent\textbf{Classical identification --- finite
graph heat semigroup.}
The selected system \(x'=-Dx\)
is the finite-dimensional heat
equation associated with a
weighted graph Laplacian.
Its exponential formula and
contraction are directly
obtained from the spectrum
on this coefficient carrier.
The norm and parameter are those of the stated coefficient model.
Derivation:
\hyperref[der:damping:comparison:semigroup]{the
semigroup (Eq.~\ref*{der:damping:comparison:semigroup})};
\hyperref[der:damping:comparison:decay]{the
contraction (Eq.~\ref*{der:damping:comparison:decay})}.

\begin{theorem}[Exact conditional local coefficient-square budget]
\label{thm:damping:comparison:budget}
Define \(I_r=x_r^2\),
\(j_{r\to s}=m_{\{r,s\}}(I_r-I_s)\)
and \(d_r=\sum_s m_{\{r,s\}}(x_r-x_s)^2\),
with \(m_{\{r,s\}}=0\) outside
the admitted support. Along
the \emph{chosen} comparison \(x'=-Dx\),
\[
 I_r'+\sum_s j_{r\to s}+d_r=0,\qquad
 j_{r\to s}=-j_{s\to r},\qquad
 \sum_r d_r=2x^{\mathsf T}Dx\geq0.
\]
This is a local \emph{coefficient-square}
identity.
Derivation:
\hyperref[der:damping:comparison:local-identity]{two-square
identity (Eq.~\ref*{der:damping:comparison:local-identity})};
\hyperref[der:damping:comparison:budget]{local and global
budget (Eq.~\ref*{der:damping:comparison:budget})}.
\end{theorem}

A second mathematical comparison, such as
an affine positive update or midpoint
scheme, would require an explicit new
selection rule. Such alternatives
are not silently equated to the finite
exponential, and the existence of one
contraction does not specify a unique comparison map.

\subsection{Fixed-frame obstructions and scale ambiguity}
\label{sec:damping:obstructions:typed}

The structural response is fixed on a
twelve-dimensional coefficient carrier.
A cyclic address clock, its half-period
eigenspaces and the selected positive
conductances are specified on this coefficient carrier.

\begin{proposition}[Exact mixing of the two half-period sectors]
\label{prop:damping:obstructions:halfcycle}
Let \(P_\pm=(I\pm U^6)/2\) be the
half-period coefficient projectors,
not the anchor idempotents
\(p_\pm=(e_0\pm e_{16})/2\).
For the source-fixed weighted matrix
\(D\), the two half-period sectors
are \emph{not} separately invariant.
In fact, with
\(x=e_5-e_{11}\in\operatorname{im}P_-\) and
\(y=e_4+e_{10}\in\operatorname{im}P_+\),
\[
 \langle y,Dx\rangle
 =\gamma_\Lambda^{-11}-\gamma_\Lambda^{-23}>0,\qquad
 \gamma_\Lambda=\varphi^{1/32}>1.
\]
This is a statement about the
original real coefficient frame.
It does not contradict the
clock invariance of the
\emph{averaged} response.
Derivation:
\hyperref[der:damping:obstructions:half-witness]{exact
cross-sector witness
(Eq.~\ref*{der:damping:obstructions:half-witness})};
\hyperref[der:damping:orbit:average]{invariant
average (Eq.~\ref*{der:damping:orbit:average})}.
\end{proposition}

\begin{proposition}[No nontrivial common static selector]
\label{prop:damping:obstructions:static}
Let \(W_{\rm addr}=
\operatorname{diag}(\varphi^{(4+r)/16})_{r=0}^{11}\),
the declared positive restriction of
the earlier ladder. Every real
coefficient matrix commuting with
both \(W_{\rm addr}\) and the
\emph{unit} accepted-window
response \(\Delta_{\rm win}\)
is a scalar multiple of \(I\):
\[
 \{A:[A,W_{\rm addr}]=0,\
       [A,\Delta_{\rm win}]=0\}
 =\mathbb RI.
\]
The conclusion applies only to
this declared pair of fixed
matrices, and does not rule
out joint transport of both.
Derivation:
\hyperref[der:damping:obstructions:commutant]{connected
support rigidity
(Eq.~\ref*{der:damping:obstructions:commutant})}.
\end{proposition}

The three \emph{positive} support
families, the three real
\(J\)-conjugation \emph{operator} phases
and any three \emph{vector} slices
of the clock have different carriers
and ranks. No equality between them
is inferred merely from their
triadic form.

\begin{proposition}[Static response does not fix a scale for the exponential comparison]
\label{prop:damping:obstructions:physics}
The same fixed operator \(D\) admits the separately scaled dimensionless families \(e^{-cuD}\), for every \(c>0\). Hence the fixed operator and coefficient carrier do not distinguish these normalizations.
Derivation:
\hyperref[der:damping:obstructions:typed-map]{domain/codomain
boundary (Eq.~\ref*{der:damping:obstructions:typed-map})}.
\end{proposition}

\subsection{The nested positive channel algebras}
\label{sec:damping:positive:envelopes}

A decomposition into three positive
weighted edge families does not by
itself give the three signed operator
phases. It does, however, admit a
further \emph{matrix-generation}
test, with strictly positive source
conductances and a fixed real
coefficient carrier.

\begin{theorem}[The even-port matrix algebra has dimension fifty-one]
\label{thm:damping:positive:algebra51}
Let \(\mathcal D_0,\mathcal D_{16}\)
be the two positive even-channel
responses of the source-fixed
weighted matrix, and define the
unital real algebra
\(\mathscr A_e=\operatorname{Alg}_{\mathbb R}
(I,\mathcal D_0,\mathcal D_{16})\).
Then
\[
 \boxed{\mathscr A_e
 \cong\mathbb R\oplus M_5(\mathbb R)
                 \oplus M_5(\mathbb R)},
 \qquad \dim_{\mathbb R}\mathscr A_e=51.
\]
The two \(5\times5\) blocks act on
the centered even and centered odd
address subspaces, respectively.
The scalar block acts on their
two-dimensional parity-constant
orthogonal complement.
The rank-one projectors are recovered
from the kernels, and the two
five-dimensional Krylov bases have
nonzero exact algebraic minors.
Derivation:
\hyperref[der:damping:positive:parity-carriers]{carriers
(Eq.~\ref*{der:damping:positive:parity-carriers})};
\hyperref[der:damping:positive:rank-one]{neutral
rank-one lines (Eq.~\ref*{der:damping:positive:rank-one})};
\hyperref[der:damping:positive:two-krylov]{two exact
cyclic bases (Eq.~\ref*{der:damping:positive:two-krylov})};
\hyperref[der:damping:positive:even-envelope]{generated
algebra (Eq.~\ref*{der:damping:positive:even-envelope})}.
\end{theorem}

\begin{theorem}[The odd support enlarges the envelope to dimension 122]
\label{thm:damping:positive:algebra122}
Upon adjoining
\(\mathcal D_{\rm anti}\), the
connected positive odd-channel
union, the generated algebra becomes
\[
 \boxed{\operatorname{Alg}_{\mathbb R}
 (I,\mathcal D_0,\mathcal D_{16},
     \mathcal D_{\rm anti})
 \cong\mathbb R\oplus M_{11}(\mathbb R)},
 \qquad \dim_{\mathbb R}=122.
\]
This is the same \emph{block type}
as the two-frame response envelope,
but it is obtained from a
different set of generators.
A cyclic alternating column
has an exact eleven-dimensional
Krylov certificate. The shared
parity neutrality disappears from
the odd response except for the
uniform coefficient line.
Derivation:
\hyperref[der:damping:positive:odd-cyclic]{odd
eleven-column certificate
(Eq.~\ref*{der:damping:positive:odd-cyclic})};
\hyperref[der:damping:positive:full-envelope]{full
positive envelope
(Eq.~\ref*{der:damping:positive:full-envelope})};
\hyperref[der:damping:envelope:dyads]{single
previously proved dyad principle
(Eq.~\ref*{der:damping:envelope:dyads})}.
\end{theorem}

Both algebra identifications refer to
ordinary associative products of
\(12\times12\) real coefficient
matrices. Neither supplies a
replacement multiplication for the
seventeen raw basis elements.
The enlargement from \(51\) to
\(122\) records additional
linear observability under the
specified positive supports.

\subsection{Four diagonal sums and exact multi-read recovery}
\label{sec:damping:diagonal:readers}

The four diagonal address groups are
already defined by the clock. Let
\(u_t=\sum_{a=0}^2\epsilon_{t+4a}\),
\(t=0,1,2,3\), and put
\(A=[u_0,u_1,u_2,u_3]\).
This \(12\times4\) matrix has
full column rank. The diagonal
groups themselves and their
subgroup averaging projector
are imported, not reconstructed
from the damping weights.

\begin{theorem}[Krylov recovery from the diagonal sums]
\label{thm:damping:diagonal:krylov}
For the source-fixed response
\(D=\Delta_{\rm MSD}\), define
\(\mathcal R_k=[A,DA,\ldots,D^kA]\).
Then
\[
 \boxed{\bigl(\operatorname{rank}
 \mathcal R_0,\operatorname{rank}\mathcal R_1,
 \operatorname{rank}\mathcal R_2,\operatorname{rank}
 \mathcal R_3\bigr)=(4,7,10,12)}.
\]
Thus the transpose of
\(\mathcal R_3\) is an injective
sixteen-by-twelve \emph{signed}
linear reader of the coefficient
carrier. The result uses
the specific nonuniform source
weights. With unit conductances
the analogous observation
family remains confined to
the four-dimensional diagonal
carrier.
Derivation:
\hyperref[der:damping:diagonal:seeds]{four source
groups (Eq.~\ref*{der:damping:diagonal:seeds})};
\hyperref[der:damping:diagonal:rankbound]{general
rank bound (Eq.~\ref*{der:damping:diagonal:rankbound})};
\hyperref[der:damping:diagonal:certificates]{exact
ranks (Eq.~\ref*{der:damping:diagonal:certificates})};
\hyperref[der:damping:diagonal:unit-reject]{unit-weight
negative control (Eq.~\ref*{der:damping:diagonal:unit-reject})}.
\end{theorem}

\begin{theorem}[Complete one-insertion clock-phase classification]
\label{thm:damping:diagonal:phases}
For distinct phase labels
\(j_1,\ldots,j_s\in\{0,\ldots,11\}\)
define
\[
 \mathcal R_U(j_1,\ldots,j_s)
 =[A,U^{j_1}DA,\ldots,U^{j_s}DA].
\]
Each single-phase reader has rank
seven; each unordered two-phase
reader has rank ten. Of the
\(\binom{12}{3}=220\)
three-phase readers, \(216\)
have full rank twelve, while
exactly four have rank ten:
\[
 \{0,4,8\},\quad
 \{1,5,9\},\quad
 \{2,6,10\},\quad
 \{3,7,11\}.
\]
Their rank defect follows from
the order-three diagonal average,
not from a numerical degeneracy.
Nonzero finite-field minors give lower bounds on the
real ranks. They attain the ambient dimension for all
nonexceptional triples and the analytic upper bound in
all four exceptional cases.
Derivation:
\hyperref[der:damping:diagonal:phase-def]{one-insertion
matrices (Eq.~\ref*{der:damping:diagonal:phase-def})};
\hyperref[der:damping:diagonal:four-exceptions]{four
exact obstructions (Eq.~\ref*{der:damping:diagonal:four-exceptions})};
\hyperref[der:damping:diagonal:phase-census]{complete
finite census (Eq.~\ref*{der:damping:diagonal:phase-census})}.
\end{theorem}

These are \emph{finite linear
reconstruction} statements; a
squared or unsigned observation
can lose the sign of \(x\).

\subsection{Ordered signed path readers and exact determinant barriers}
\label{sec:damping:signed:paths}

The frozen binary product contains
orientation data that the symmetric
positive response does not record.
An ordered signed matrix reader
may retain that information without
requiring an associative extension
of the raw product. Let
\(T_{\rm path}=U^{-1}\) denote a forward
row-to-column address step, and
\(H_{\rm alt}=\operatorname{diag}((-1)^r)\).

\begin{theorem}[Two exact directed unit readers]
\label{thm:damping:path:unit}
The positive and signed central
readers of one forward admitted
step have the matrix polynomials
\[
 S_+^{\rm path}=T_{\rm path}(I+T_{\rm path})(I+T_{\rm path}^2),\qquad
 S_-^{\rm path}=H_{\rm alt}
               T_{\rm path}(I-T_{\rm path})(I-T_{\rm path}^2).
\]
The first records the four
unit positive forward
coefficients. The second retains
the alternating anchor-port
signs and is not a positive
damping matrix.
These are compositions of
\emph{directed readers}, not
left-nested iterated raw products.
Derivation:
\hyperref[der:damping:path:raw-signs]{source
sign sequence (Eq.~\ref*{der:damping:path:raw-signs})};
\hyperref[der:damping:path:unit-factors]{finite
reader polynomials
(Eq.~\ref*{der:damping:path:unit-factors})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:damping:cyclic-det}
\textbf{Classical cyclic determinant in the signed reader}\par For the twelve-cycle \(T_{\rm path}\), \(\det(I\pm aT_{\rm path})=1-a^{12}\). Applying the factorization to the dressed readers produces the specific weighted determinant stated here; the dressed result is not the classical identity itself.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:damping:path:shift-dets]{Eq.~\ref*{der:damping:path:shift-dets}}; \hyperref[der:damping:path:weighted-det]{Eq.~\ref*{der:damping:path:weighted-det}}.
\end{equationcard}

\begin{theorem}[Selected weighted signed-reader determinant]
\label{thm:damping:path:weighted}
Under the already chosen
positive ladder and depth
interface, put \(a=\varphi^{-1}\)
and \(H_w=\operatorname{diag}(\gamma_\Lambda^{4+r})\),
\(\gamma_\Lambda=\varphi^{1/32}\).
Define two independently
typed \emph{directed weighted}
readers
\[
 \begin{aligned}
 K_+^\Lambda&=H_waT_{\rm path}(I+aT_{\rm path})(I+a^2T_{\rm path}^2)H_w,\\
 K_-^\Lambda&=H_wH_{\rm alt}aT_{\rm path}
                 (I-aT_{\rm path})(I-a^2T_{\rm path}^2)H_w.
 \end{aligned}
\]
Both have the exact nonzero
determinant
\[
 \boxed{\det K_+^\Lambda
       =\det K_-^\Lambda
       =-\varphi^{-39/8}
         (1-\varphi^{-12})^3}.
\]
The interval \(0<a<1\) suffices for nonzero determinants
with invertible endpoint dressings; no uniqueness of that
interval is asserted. At \(a=1\), with the same dressings,
the ranks drop to nine and ten, respectively.
Derivation:
\hyperref[der:damping:path:shift-dets]{cyclic
shift determinants
(Eq.~\ref*{der:damping:path:shift-dets})};
\hyperref[der:damping:path:weighted-det]{exact
factorized determinant
(Eq.~\ref*{der:damping:path:weighted-det})};
\hyperref[der:damping:path:unit-reject]{unit-depth
rank witnesses
(Eq.~\ref*{der:damping:path:unit-reject})}.
\end{theorem}

\noindent\textbf{Classical identification --- determinants
of cyclic-shift polynomials.}
For a permutation whose cycles
have a prescribed length,
the determinant of \(I-tT\)
factors as a product of
\(1-t^\ell\) over those cycles.
Applying this finite characteristic
identity gives the two displayed
reader determinants. This is an
exact instance of classical
cyclic-shift algebra on the
declared coefficient carrier.
Derivation:
\hyperref[der:damping:path:shift-dets]{cycle
factorization (Eq.~\ref*{der:damping:path:shift-dets})};
\hyperref[der:damping:path:weighted-det]{chosen
weight formula (Eq.~\ref*{der:damping:path:weighted-det})}.

The directed readers are not
substitutes for the symmetric
source-weighted Laplacian.
A nonzero determinant of a directed reader does not give an inverse to the symmetric response.

\subsection{Neutral contrasts and their exact real matrix relations}
\label{sec:damping:neutral:clifford}

The four weighted channel kernels already obtained
are independent of the values of the strictly positive
conductances. Their \emph{orthogonal projectors}
therefore retain information that the single full
weighted response kernel does not.
The following construction uses those kernels as
input; it does not repeat their component-graph proofs.

Let \(u_t=\sum_{a=0}^2\epsilon_{t+4a}\),
\(z_0=u_0-u_2\), \(z_1=u_1-u_3\).
The uniform and alternating columns are
\(\mathbf1=(1,\ldots,1)^{\mathsf T}\) and
\(h=((-1)^r)_{r=0}^{11}\), respectively.
All these are \emph{coefficient columns},
not new raw algebra elements.

\begin{theorem}[Diagonal contrast recovered from all four kernels]
\label{thm:damping:neutral:recovery}
Write \(N_j=P_{\ker D_j^w}\) for the
Euclidean orthogonal projector onto the kernel
of the \(j\)-th positive channel response.
Let \(E=\mathbf1\mathbf1^{\mathsf T}/12\)
and \(N_{\rm even}=E+hh^{\mathsf T}/12\).
The rank-two diagonal contrast projector is
\[
 P_{\Phi_4}=\frac{z_0z_0^{\mathsf T}
                      +z_1z_1^{\mathsf T}}6
 =N_0+N_2-2N_{\rm even}
 =N_1+N_3-2E.
\]
The identity holds for \emph{every} strictly
positive edge-weight assignment on the
frozen four channels.
Derivation:
\hyperref[der:damping:neutral:norms]{orthogonal
normalization (Eq.~\ref*{der:damping:neutral:norms})};
\hyperref[der:damping:neutral:four-projectors]{kernel
projectors (Eq.~\ref*{der:damping:neutral:four-projectors})};
\hyperref[der:damping:neutral:diagonal-plane]{diagonal
contrast identity (Eq.~\ref*{der:damping:neutral:diagonal-plane})}.
\end{theorem}

\begin{theorem}[Real Clifford relations from two neutral contrasts]
\label{thm:damping:neutral:clifford}
Define \(Z_N=N_0-N_2\) and \(X_N=N_1-N_3\).
On the two-dimensional image of \(P_{\Phi_4}\)
these operators act as two real reflections.
On the full twelve-dimensional coefficient
space they satisfy
\[
 Z_N^2=X_N^2=P_{\Phi_4},\qquad
 Z_NX_N+X_NZ_N=0,\qquad
 Z_NX_N=U^3P_{\Phi_4}.
\]
The four operators
\(P_{\Phi_4},Z_N,X_N,Z_NX_N\)
span the full real matrix algebra on
the stated two-dimensional plane.
No claim that the full raw
seventeen-dimensional multiplication
is a Clifford or associative algebra follows.
Derivation:
\hyperref[der:damping:neutral:clock-action]{clock
on contrasts (Eq.~\ref*{der:damping:neutral:clock-action})};
\hyperref[der:damping:neutral:two-matrices]{real
two-matrix representation (Eq.~\ref*{der:damping:neutral:two-matrices})};
\hyperref[der:damping:neutral:clifford]{ordered
products (Eq.~\ref*{der:damping:neutral:clifford})}.
\end{theorem}

\noindent\textbf{Classical identification --- a real
two-generator Clifford representation.}
The displayed anticommutation and square relations
realize the two standard real Clifford generators
on the declared rank-two diagonal-contrast carrier.
Their ordered product is a quarter-turn induced
by the already defined clock.
This is a finite representation of a familiar
algebra, not a new identification of the
nonassociative raw product with that algebra.
Derivation:
\hyperref[der:damping:neutral:two-matrices]{explicit
matrices (Eq.~\ref*{der:damping:neutral:two-matrices})};
\hyperref[der:damping:neutral:clifford]{real
Clifford identities (Eq.~\ref*{der:damping:neutral:clifford})}.

\begin{proposition}[Signed central difference is indefinite]
\label{prop:damping:neutral:signed}
Let \(S_-\) be the symmetric part of the
ordered \(\chi_-\) raw rim reader
and put \(T_{\rm sig}=S_-+I\).
This unit-signed response obeys
\[
 T_{\rm sig}^2=4P_{N_-}+12P_{\Phi_4},
 \qquad P_{N_-}=\tfrac12(I-U^6).
\]
It is not a positive damping form:
its nonzero spectrum contains both
signs, and a one-tick conjugation
negates it. It is not the weighted
difference \(D_2^w-D_0^w\).
Derivation:
\hyperref[der:damping:neutral:signed-reader]{signed raw
channels (Eq.~\ref*{der:damping:neutral:signed-reader})};
\hyperref[der:damping:neutral:signed-square]{exact
spectral square (Eq.~\ref*{der:damping:neutral:signed-square})}.
\end{proposition}

\subsection{Frame transport, weighted adjoints and nonselection}
\label{sec:damping:frames:transport}

The positive ladder gives an invertible diagonal
coefficient map \(W_{\rm addr}\) on the address
carrier. Transport by this map is a change of
coefficient frame; choosing positive conductances
for a \emph{fixed} frame is a different operation.
The clock itself is not raw multiplication by
\(e_{16}\), and its transported matrix must
be transformed along with the response if
clock covariance is to be preserved.

\begin{theorem}[Similarity and the correct transported metric]
\label{thm:damping:frames:similarity}
Let \(D_*\) be any real symmetric
positive semidefinite response on
\(R_{\rm addr}\) and let
\(W=W_{\rm addr}=
\operatorname{diag}(\varphi^{(4+r)/16})\).
Define
\[
 \widehat D_*=WD_*W^{-1},\qquad
 G_\Lambda=W^{-\mathsf T}W^{-1},\qquad
 \widehat U_\Lambda=WUW^{-1}.
\]
The similarity preserves the spectrum,
rank, and algebraic multiplicities of
\(D_*\), while
\[
 \widehat D_*^{\mathsf T}G_\Lambda
 =G_\Lambda\widehat D_*,
 \qquad
 x^{\mathsf T}G_\Lambda\widehat D_*x\ge0,
 \qquad
 \widehat U_\Lambda^{\mathsf T}G_\Lambda\widehat U_\Lambda=G_\Lambda.
\]
The transported kernel is \(W\ker D_*\).
For a connected positive response with
\(\ker D_*=\mathbb R\mathbf1\), this kernel
is \(\mathbb RW\mathbf1\), distinct from the
uniform line in the original fixed coordinates.
Derivation:
\hyperref[der:damping:frames:adjoint]{weighted
adjointness and positivity
(Eq.~\ref*{der:damping:frames:adjoint})};
\hyperref[der:damping:frames:clock]{clock
metric transport (Eq.~\ref*{der:damping:frames:clock})};
\hyperref[der:damping:frames:kernel]{kernel
comparison (Eq.~\ref*{der:damping:frames:kernel})}.
\end{theorem}

\begin{proposition}[A coordinate change cannot repair a commutator]
\label{prop:damping:frames:nonselection}
For any invertible coefficient map
\(T\), simultaneous similarity
conjugation of \(A,B\) preserves the
vanishing or nonvanishing of
their commutator:
\[
 [TAT^{-1},TBT^{-1}]
   =T[A,B]T^{-1}.
\]
Hence a simultaneous change of coefficient frame cannot make two noncommuting operators commute.
The already proved scalar
common static commutant of
\(W_{\rm addr},\Delta_{\rm win}\)
remains a scoped obstruction,
not a statement against covariant
transport of both matrices.
Derivation:
\hyperref[der:damping:frames:commutator]{similarity
commutator (Eq.~\ref*{der:damping:frames:commutator})};
\hyperref[der:damping:obstructions:commutant]{earlier
static common commutant
(Eq.~\ref*{der:damping:obstructions:commutant})}.
\end{proposition}

\begin{proposition}[Congruence is not neutral completion]
\label{prop:damping:frames:congruence}
Let \(H_W=W^{1/2}\) and let
\(D_c=\sum_{d=1}^4\varphi^{-d}L_d\)
be a positive connected uniform
response. The simple congruence
\(H_W D_c H_W\) has kernel
\(\mathbb R H_W^{-1}\mathbf1\),
rather than \(\mathbb R\mathbf1\).
In contrast the specified
response has the uniform kernel,
which is imposed by its exact
zero-row-sum neutral completion.
These two constructions are not
interchangeable.
Derivation:
\hyperref[der:damping:frames:congruence]{two
different kernels
(Eq.~\ref*{der:damping:frames:congruence})}.
\end{proposition}

\noindent\textbf{Classical identification --- similarity and
weighted self-adjointness.}
The formula \(G_\Lambda=W^{-\mathsf T}W^{-1}\)
is the positive definite Gram form
transported by an invertible linear
change of basis. It makes the
similar response \(G_\Lambda\)-self-adjoint
without changing its eigenvalues.
This is standard finite-dimensional
linear algebra, applied to the
chosen coefficient frame.
Derivation:
\hyperref[der:damping:frames:adjoint]{metric
adjoint (Eq.~\ref*{der:damping:frames:adjoint})};
\hyperref[der:damping:frames:clock]{clock
covariance (Eq.~\ref*{der:damping:frames:clock})}.

The positive definite coefficient pairing
\(G_\Lambda\) in this section is induced by
an explicitly declared change of frame.

\subsection{Spanning-tree counts, boundary response and finite incidence lifts}
\label{sec:damping:graph:comparisons}

The accepted-unit, raw-even and rejected-diagnostic
coefficient graphs have already been defined
on the twelve clock addresses. Their finite
spectra are imported from the established
clock calculations; we do not repeat
their Fourier derivations. The graph
enumeration formula used here is a
\emph{classical theorem}, not a
new result of the raw multiplication.

\begin{theorem}[Exact Kirchhoff tree counts on the prescribed graphs]
\label{thm:damping:graph:trees}
For the unweighted accepted-window
graph and the complementary
rejected diagnostic graph, the numbers
of spanning trees are respectively
\[
 \boxed{\tau_{\rm win}
 =\frac{8^3\,9^2\,11^2\,61^2}{12}
 =1\,556\,032\,896},
 \qquad
 \boxed{\tau_{\rm rej}
 =\frac{4^3\,3^2\,13^2}{12}
 =8\,112}.
\]
The raw-even graph has two separate
six-vertex components, each with
\(384\) spanning trees, so the
disconnected twelve-vertex raw-even
graph has \emph{no} spanning tree.
The rejected graph is an
independent diagnostic on
coefficient pairs; raw multiplication
at separations five and six remains zero.
Derivation:
\hyperref[der:clock:average:modal]{accepted
modal values
(Eq.~\ref*{der:clock:average:modal})};
\hyperref[der:damping:graph:matrix-tree]{classical
tree formula applied
(Eq.~\ref*{der:damping:graph:matrix-tree})};
\hyperref[der:damping:graph:three-counts]{three
finite counts
(Eq.~\ref*{der:damping:graph:three-counts})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:damping:kirchhoff}
\noindent\textbf{Classical theorem card --- Kirchhoff's
matrix-tree theorem.}
For a connected loopless undirected graph
with \(n\) vertices and nonzero
Laplacian eigenvalues
\(\sigma_1,\ldots,\sigma_{n-1}\),
the number of its spanning trees is
\(\tau=n^{-1}\prod_i\sigma_i\).
Equivalently it is any principal
cofactor of the Laplacian. We
\emph{import} this classical theorem
and apply it to graphs whose finite
spectra were obtained from the clock;
we do not claim a new proof
of the general theorem from
the raw algebra.
Evidence:
\hyperref[der:damping:graph:matrix-tree]{finite
classical formula
(Eq.~\ref*{der:damping:graph:matrix-tree})};
\hyperref[der:damping:graph:three-counts]{derived
special counts
(Eq.~\ref*{der:damping:graph:three-counts})}.
\end{equationcard}

\begin{proposition}[Exact boundary Dirichlet comparison]
\label{prop:damping:graph:boundary}
Fix the source-weighted positive
response \(D\) and impose
\(V_0=1,V_6=0\), while allowing
the other ten real vertex
coefficients to vary. The
strictly convex quadratic
problem \(\min V^{\mathsf T}DV\)
has one minimizer, characterized
by \((DV)_r=0\) on the ten
interior addresses. At this
minimum
\[
 (DV)_0=-(DV)_6=V^{\mathsf T}DV>0.
\]
The response is transmitted
through accepted paths, even though
there is no direct raw product
between the antipodal
addresses.
Derivation:
\hyperref[der:damping:graph:boundary-minimum]{strict
minimum and Euler equations
(Eq.~\ref*{der:damping:graph:boundary-minimum})};
\hyperref[der:damping:graph:boundary-current]{boundary
identity
(Eq.~\ref*{der:damping:graph:boundary-current})}.
\end{proposition}

\noindent\textbf{Classical identification --- finite
Dirichlet principle.}
The boundary comparison is the
standard finite graph energy-minimization
problem: fixing nonempty boundary
values and minimizing the strictly
positive interior Dirichlet form
selects a unique harmonic extension.
Here the only fixed vertices are
addresses zero and six, with boundary
values one and zero. The resulting
positive boundary current is an
algebraic coefficient response.
Derivation:
\hyperref[der:damping:graph:boundary-minimum]{unique
minimizer (Eq.~\ref*{der:damping:graph:boundary-minimum})};
\hyperref[der:damping:graph:boundary-current]{boundary
current (Eq.~\ref*{der:damping:graph:boundary-current})}.

\begin{theorem}[Incidence square-root identities and a completion barrier]
\label{thm:damping:graph:incidence-lift}
Stack the \(48\) admitted edge
difference rows in \(\mathcal B\);
let \(M\) be the positive
diagonal matrix of their
weights and
\(\mathcal I=M^{1/2}\mathcal B\).
On the explicitly added
coefficient carrier
\(\mathbb R^{12}\oplus\mathbb R^{48}\)
put
\[
 Q_{\rm inc}=\begin{pmatrix}0&0\\\mathcal I&0\end{pmatrix}.
\]
Then \(Q_{\rm inc}^2=0\) and
\[
 (Q_{\rm inc}+Q_{\rm inc}^{\mathsf T})^2
 =-\,(Q_{\rm inc}-Q_{\rm inc}^{\mathsf T})^2
 =\operatorname{diag}
     (D,\mathcal I\mathcal I^{\mathsf T}).
\]
Suppose a linear complementary map \(B(u)\) is required
to preserve the total coefficient norm:
\[
 \|e^{-uD}x\|^2+\|B(u)x\|^2=\|x\|^2
 \quad\text{for all }x\in\mathbb R^{12}.
\]
The codomain of \(B(u)\) then requires dimension at least
eleven for \(u>0\). If \(D\ne0\), such a map with \(B(0)=0\)
cannot be differentiable at \(u=0\).
Derivation:
\hyperref[der:damping:graph:block-square]{block
square calculation
(Eq.~\ref*{der:damping:graph:block-square})};
\hyperref[der:damping:graph:completion-rank]{rank
obstruction
(Eq.~\ref*{der:damping:graph:completion-rank})};
\hyperref[der:damping:graph:completion-smooth]{initial
smoothness obstruction
(Eq.~\ref*{der:damping:graph:completion-smooth})}.
\end{theorem}

\subsection{Clock-invariant balance and retained signed residuals}
\label{sec:damping:balance:four-windows}

The weighted response and its twelve-frame
clock average must not be identified.
The average is a finite Laurent
polynomial in \(U\), but it need
not have equal modal responses
on the three conjugate odd-index
Fourier pairs. We distinguish
\emph{equality of all three rates}
from a weaker arithmetic balance.

\begin{theorem}[Exact odd-mode equality and balance criteria]
\label{thm:damping:balance:modal}
For real coefficients
\(\alpha_1,\ldots,\alpha_4\) let
\(D_\alpha=\sum_{d=1}^4\alpha_dL_d\).
Its odd-index Fourier-pair values are
\[
\begin{aligned}
\rho_1^{\rm bal}&=(2-\sqrt3)\alpha_1+\alpha_2
                     +2\alpha_3+3\alpha_4,\\
\rho_3^{\rm bal}&=2\alpha_1+4\alpha_2+2\alpha_3,\\
\rho_5^{\rm bal}&=(2+\sqrt3)\alpha_1+\alpha_2
                     +2\alpha_3+3\alpha_4 .
\end{aligned}
\]
They are all equal if and only if
\(\alpha_1=0\) and \(\alpha_2=\alpha_4\).
The weaker balance
\(\rho_1^{\rm bal}+\rho_5^{\rm bal}=2\rho_3^{\rm bal}\) holds
if and only if \(\alpha_2=\alpha_4\).
Neither criterion is equivalent
to commutation with \(U\);
every \(D_\alpha\) commutes with \(U\).
Derivation:
\hyperref[der:damping:balance:three-values]{mode
values (Eq.~\ref*{der:damping:balance:three-values})};
\hyperref[der:damping:balance:distinct-tests]{two
distinct criteria
(Eq.~\ref*{der:damping:balance:distinct-tests})}.
\end{theorem}

\begin{theorem}[A canonical balanced comparison with both residuals retained]
\label{thm:damping:balance:orthogonal}
For the source-fixed \(D\), write
\(\bar D=\sum_d\bar m_dL_d\),
where \(\bar D\) is the
clock-orbit mean. Then
\(\bar m_2>\bar m_4>0\) for
the actual source exponents.
With
\(b=(\bar m_2+\bar m_4)/2\) set
\[
\begin{aligned}
 D_{\rm bal}
 &=\bar m_1L_1+b(L_2+L_4)+\bar m_3L_3,\\
 R_{\rm cut}&=D-\bar D,\qquad
 R_{\rm even}=\tfrac12(\bar m_2-\bar m_4)(L_2-L_4).
\end{aligned}
\]
The exact decomposition
\(D=D_{\rm bal}+R_{\rm cut}+R_{\rm even}\)
is orthogonal in the Frobenius
matrix pairing. Here \(D_{\rm bal}\)
is a positive four-window comparison
with balanced even coefficients,
while the nonzero signed residuals
record cut nonuniformity and
even-window imbalance.
They are \emph{not} positive
damping matrices by themselves.
Derivation:
\hyperref[der:damping:balance:weight-order]{strict
source ordering (Eq.~\ref*{der:damping:balance:weight-order})};
\hyperref[der:damping:balance:decomposition]{exact
three-term decomposition
(Eq.~\ref*{der:damping:balance:decomposition})};
\hyperref[der:damping:balance:orthogonality]{Frobenius
orthogonality and uniqueness
(Eq.~\ref*{der:damping:balance:orthogonality})}.
\end{theorem}

The balanced comparison does not replace the specified weighted matrix. Balance on Fourier pairs is weaker than scalar attenuation.

\clearpage

\section*{Notation and symbols}
\addcontentsline{toc}{section}{Notation and symbols}
\label{sec:damping:notation}
The symbols below distinguish the coefficient carriers, their scalar weights,
and the operators acting on them. An index or auxiliary scalar in a displayed
calculation is local to that calculation.

\begingroup
\small
\begin{longtable}{@{}p{.36\linewidth}p{.59\linewidth}@{}}
\toprule
Symbol & Meaning and carrier\\
\midrule
\endfirsthead
\toprule
Symbol & Meaning and carrier\\
\midrule
\endhead
\(e_0,\ldots,e_{16},\mu\) & Original real basis and its ordered bilinear product; \(e_0\) is the multiplicative unit.\\
\(R_{\rm addr},\epsilon_r,\mathbf1\) & Rim coefficient carrier, standard coefficient columns, and the uniform column, respectively.\\
\(p_\pm,\chi_\pm\) & Idempotents and signed scalar characters on the associative anchor plane.\\
\(U,J_4,H_6\) & Cyclic address shift, its third power, and its half-period power \(H_6=U^6\).\\
\(L_d,\Delta_{\rm win},D_{\rm raw}\) & Unweighted difference operator, admitted-window sum, and positive-channel raw-square deficit matrix.\\
\(B_d,C_d,M_d^{\rm edge},M_d^{\rm row}\) & Forward and reverse differences and the corresponding diagonal coefficient profiles with shifted row indexing.\\
\(\varphi,\lambda_k,\gamma_\Lambda\) & Golden scalar, selected finite ladder and positive half-step \(\gamma_\Lambda=\varphi^{1/32}\).\\
\(w_s,m_{d,s}\) & The address weight \(w_s=\lambda_{4+s}\) and the specified edge coefficient \(m_{d,s}\), expressed in powers of \(\gamma_\Lambda\).\\
\(D=\Delta_{\rm MSD}\) & Fixed weighted response on the twelve-address coefficient space, with the uniform null line.\\
\(D_j^w,\mathcal D_0,\mathcal D_{16},\mathcal D_{\rm anti}\) & Four channel matrices and the three positive coefficient families, not conjugation eigenslices.\\
\(\mathcal T_3,P^{\rm conj}_{\rm fix},P^{\rm conj}_{\rm sign},P^{\rm conj}_{\rm osc}\) & Quarter-period conjugation and its three projectors on the real matrix carrier, distinct from vector projectors of the clock.\\
\(D_{\rm fix},D_{\rm sign},D_{\rm osc}\) & The three quarter-period conjugation components of the weighted response.\\
\(D_r^{\rm orb},\overline D\) & Clock-translated response and the average of the twelve translates.\\
\(C^{(2)},\mathcal E_k^{\rm op},\mathcal P_d^{\rm op}\) & Six-by-six distance-two readout and fixed-period and exact-order projectors on the even response orbit.\\
\(\mathcal F_D\) & Linear map sending a rim basis vector to the corresponding clock-translated weighted response.\\
\(E,a_{\rm half},D_6^{\rm orb}\) & Uniform-line projector, signed half-period probe and response conjugated by the half-turn.\\
\(\Delta_{\rm rej},Q_0\) & Unweighted rejected-window comparison and the Euclidean projection onto the zero-sum rim space.\\
\(u,S_D(u),I_r,j_{r\to s},d_r\) & Dimensionless comparison parameter, matrix semigroup, squared-coordinate read, antisymmetric flux of coefficients and local quadratic loss term.\\
\(u_t,z_0,z_1,h\) & Four disjoint diagonal coefficient sums, two contrast columns and the alternating column.\\
\(N_j,P_{N_-},P_{\Phi_4}\) & Channel kernel projectors, the clock negative half-period projector, and the separate rank-two exact-order-four projector.\\
\(Z_N,X_N,T_{\rm sig}\) & Two contrast reflections and the signed coefficient reader on their declared carriers.\\
\(T_{\rm path},H_{\rm alt},S_\pm^{\rm path}\) & Backward coordinate permutation used in the directed path reader, alternating diagonal, and its two signed unit readers.\\
\(H_w,K_\pm^\Lambda\) & Positive coordinate diagonal and the selected weighted directed readers, not the symmetric response.\\
\(W_{\rm addr},G_\Lambda,\widehat U_\Lambda\) & Rim ladder weights, their transported coefficient metric and the jointly transported successor.\\
\(D_*,\widehat D_*,H_W,D_c\) & An arbitrary positive semidefinite response and its similar operator; the positive square root of the address weight and the uniform-depth comparison response.\\
\(\mathcal I,Q_{\rm inc}\) & Ordered graph incidence map and its nilpotent block lift to the vertex/edge direct sum.\\
\(R_{\rm cut},R_{\rm even},\rho_j^{\rm bal}\) & Difference from the cycle average, the separate even-window residual, and the modal values of the balance comparison.\\
\bottomrule
\end{longtable}
\endgroup

\clearpage
\ifcsname equationcard\endcsname
\else
\newenvironment{equationcard}{\par\smallskip\noindent\ignorespaces}{\par\smallskip}
\fi
\section{Integrated Algebraic Structure and Structural Bridges}
\label{sec:bridges:structural}
The distinguished relation \(e_{16}^2=e_0\) underlies the
ordered raw multiplication. The arm, rim, clock and weighted
response carriers retain their distinct definitions. We study
explicit coefficient maps between these carriers without
changing the raw product or identifying address motion with
left multiplication.
\subsection{Recovering the ordered arm-pair coefficients through rim ports}
\label{sec:bridges:pair:ports}
Use the exterior carrier \(P_{\rm comp}\) and its ordered
basis \((\zeta_1,\zeta_2,\zeta_3)=(e_2\wedge e_3,e_3\wedge e_1,e_1\wedge e_2)\)
from Section~\ref{FR02_NEW_S013}. For
\(c=(c_1,c_2,c_3)\), the raw alternating anchor return is
\((c_1+c_2+c_3)e_{16}\); it does not determine the two
independent coefficient contrasts. We retain the ordered
exterior coefficients before taking this return, and evaluate
their complementary left-operator record at the fixed element \(e_0+e_1+e_2+e_3\)
and specify two rim ports.
\begin{theorem}[Faithful three-component arm--rim reader]
\label{thm:bridges:pair:ports}
Let \(c\in\mathbb R^3\) be the exterior coefficients,
\(K(c)=\mathcal C_L(\sum_a c_a\zeta_a)(e_0+e_1+e_2+e_3)\),
where \(\mathcal C_L(x\wedge y)=[L_x,L_y]\).
Write \(d(c)\) for the three arm coefficients of \(K(c)\).
Use the selected linear lift \(\Xi\) of
Theorem~\ref{thm:clock:blind:three-port}; its image is
in \(N_-=\ker(U^6+I_R)\).
The ordered reader
\[
 \mathcal R_{\rm pair,port}(c)=
 \begin{pmatrix}
 [e_0](e_{16}K(c))\\
 2[e_0](\Xi(d(c))e_4)\\
 2[e_0](\Xi(d(c))e_6)
 \end{pmatrix}
 =M_{\rm pair,port}c
\]
has
\[
 M_{\rm pair,port}=\begin{pmatrix}2&2&2\\1&-2&1\\2&-1&-1\end{pmatrix},
 \qquad \det M_{\rm pair,port}=18.
\]
Thus the selected three scalar readings retain all three
exterior coefficients, even though \(F_{\rm arm}R_{\rm addr}=
R_{\rm addr}F_{\rm arm}=0_V\) in the binary product.
\end{theorem}
Derivation:
\hyperref[der:bridges:pair:commutator]{Eq.~\ref*{der:bridges:pair:commutator}};
\hyperref[der:bridges:pair:lift]{Eq.~\ref*{der:bridges:pair:lift}};
\hyperref[der:bridges:pair:probes]{Eq.~\ref*{der:bridges:pair:probes}};
\hyperref[der:bridges:pair:inverse]{Eq.~\ref*{der:bridges:pair:inverse}}.
The lift and the choice of ports are declared. The composition
commutator \([L_x,L_y]\) is used as an operator record; no
Leibniz identity is required for this construction. The inverse
is for the three-reading map on the stated coefficient carrier,
not for the rank-one raw return and not for arbitrary input
vectors. No binary forbidden-window entry is modified.

\subsection{A faithful joint reader and its invariant coefficient form}
\label{sec:bridges:joint:gram}
Use the ordered anchor matrices \(B_+,B_-\) of
Section~\ref{sec:clock:anchor-forms}. The twelve-port
matrix of Section~\ref{sec:clock:17} has the same ordered
entries as \(B_+\); here use its column action, not the
transposed left-argument port convention. The corrected
signed reader is \(-K_{\rm pd}=B_-+I_R\), by
\hyperref[eq:clock:forms:spectra]{Eq.~\ref*{eq:clock:forms:spectra}},
not a modification of \(\mu\).
\begin{theorem}[Exact joint Gram spectrum]
\label{thm:bridges:joint:gram}
The declared map
\(\mathcal R_{\rm joint}:x\mapsto(B_+x,(-K_{\rm pd})x)\)
on the complete rim coefficient space satisfies
\[
 B_+U=UB_+,\quad (-K_{\rm pd})U=-U(-K_{\rm pd}),\quad
 G_{\rm joint}:=B_+^{\mathsf T}B_++
 K_{\rm pd}^{\mathsf T}K_{\rm pd},
 \quad U^{\mathsf T}G_{\rm joint}U=G_{\rm joint}.
\]
The spectrum of the Gram matrix \(G_{\rm joint}\), with multiplicities, is
\[
 9^{[2]},17^{[2]},21^{[4]},
 (17-4\sqrt3)^{[2]},(17+4\sqrt3)^{[2]}.
\]
Consequently it is positive definite and
\[
 9\|x\|_{\rm coef}^2\le
 \|\mathcal R_{\rm joint}x\|^2
 \le(17+4\sqrt3)\|x\|_{\rm coef}^2 .
\]
The corrected signed matrix has rank ten, with kernel
spanned by the constant and alternating columns; its
kernel is distinct from that of the raw \(B_-\).
\end{theorem}
Derivation:
\hyperref[der:bridges:joint:rows]{Eq.~\ref*{der:bridges:joint:rows}};
\hyperref[der:bridges:joint:covariance]{Eq.~\ref*{der:bridges:joint:covariance}};
\hyperref[der:bridges:joint:circulant]{Eq.~\ref*{der:bridges:joint:circulant}};
\hyperref[der:bridges:joint:spectrum]{Eq.~\ref*{der:bridges:joint:spectrum}};
\hyperref[der:bridges:joint:kernel]{Eq.~\ref*{der:bridges:joint:kernel}}.

\begin{equationcard}
\phantomsection\label{card:bridges:gram}
\textbf{Classical relation --- Gram matrix and norm bounds}\par
The squared norm of the joint signed reading is $x^{\mathsf T}G_{\rm joint}x$. The extreme eigenvalues give the two sharp bounds in the theorem. The positive lane alone already separates states; the second lane changes the coefficient form, not the injectivity requirement.
\par\smallskip\noindent\textit{Statement: }\hyperref[thm:bridges:joint:gram]{the result above}. \textit{Derivation: }\hyperref[der:bridges:joint:covariance]{Eq.~\ref*{der:bridges:joint:covariance}}; \hyperref[der:bridges:joint:spectrum]{Eq.~\ref*{der:bridges:joint:spectrum}}.
\end{equationcard}
The positive ordered port \(B_+\) is already invertible.
The second reading supplies the additional signed lane and
changes the joint coefficient form; it is not needed merely
to make the map injective. Its positivity is not positivity of the raw
anchor quadratic form. The clock invariance is not a selection
of a physical metric or a law of evolution.

\subsection{Compatibility and obstruction for the weighted response}
\label{sec:bridges:joint:damping}
Use \(D=\Delta_{\rm MSD}\), with its specified positive
coefficients from Section~\ref{sec:damping:multiscale:weights},
and the joint reader of Section~\ref{sec:bridges:joint:gram}.
All maps act on the stated coefficient carriers.
\begin{theorem}[Unique transported response and a symmetry obstruction]
\label{thm:bridges:joint:damping}
On \(\operatorname{im}\mathcal R_{\rm joint}\) there exists
a unique operator \(D_{\rm joint}\) satisfying
\[
 D_{\rm joint}\mathcal R_{\rm joint}=\mathcal R_{\rm joint}D.
\]
It is similar to \(D\) there. It is self-adjoint for the
inner product transported from the original rim via the
inverse of the reader, but not for the ordinary Euclidean
inner product restricted to the reader image. Indeed,
\[
 \gamma_\Lambda^{120}[G_{\rm joint},D]_{0,1}
 =2\gamma_\Lambda^{36}(\gamma_\Lambda^6-1)
   +4\gamma_\Lambda^6(\gamma_\Lambda^2-1)>0.
\]
Its rank is eleven and its null line is
\(\mathcal R_{\rm joint}(\mathbb R\mathbf1)\).
\end{theorem}
Derivation:
\hyperref[der:bridges:damping:transport]{Eq.~\ref*{der:bridges:damping:transport}};
\hyperref[der:bridges:damping:adjoint]{Eq.~\ref*{der:bridges:damping:adjoint}};
\hyperref[der:bridges:damping:edge]{Eq.~\ref*{der:bridges:damping:edge}};
\hyperref[der:bridges:damping:witness]{Eq.~\ref*{der:bridges:damping:witness}};
\hyperref[der:bridges:damping:positive]{Eq.~\ref*{der:bridges:damping:positive}}.
The obstruction concerns the two specified inner products.
It does not prohibit other compatible forms or a transported
operator, and it does not select a continuous evolution.

\subsection{Minimal completion by marked diagonal sums}
\label{sec:bridges:diagonal:completion}
Keep \(e_{16}^2=e_0\), the frozen ordered product and the
rim basis in address order. The corrected ordered signed
reader \(-K_{\rm pd}=B_-+I_R\) is the earlier
clock operator with its specified sign
(Section~\ref{sec:clock:anchor-forms}).
Use the columns \(u_t,\mathbf1,h\) of
Theorem~\ref{thm:damping:neutral:recovery}, where
\(h_r=(-1)^r\).

\begin{theorem}[Minimal marked diagonal completion]
\label{thm:bridges:diagonal:completion}
On the full real rim coefficient space, put
\begin{equation}
 \mathcal R_{\rm alt}x=((-K_{\rm pd})x,h^{\mathsf T}x),
 \quad
 \mathcal R_{\rm alt,full}x=
 ((-K_{\rm pd})x,h^{\mathsf T}x,\mathbf1^{\mathsf T}x).
 \label{eq:bridges:diagonal:records}
\end{equation}
The output dimensions are thirteen and fourteen;
the ranks of the original reader and the two completed
readers are \(10,11,12\), respectively. In particular
\[
 \ker\mathcal R_{\rm alt}=\mathbb R\mathbf1,\qquad
 \ker\mathcal R_{\rm alt,full}=\{0\}.
\]
The two added rows are combinations of the four marked
diagonal sums:
\(h^{\mathsf T}=\sum_{t=0}^3(-1)^tu_t^{\mathsf T}\) and
\(\mathbf1^{\mathsf T}=\sum_{t=0}^3u_t^{\mathsf T}\).
Appending any two opposite-parity diagonal sums gives
full rank; two distinct same-parity sums give rank eleven.
Two additional scalar linear rows are necessary for
full recovery from the original reader.
The square minor formed by its first ten rows followed
by \(h^{\mathsf T},\mathbf1^{\mathsf T}\) has determinant
\(-2592\); using \(u_0^{\mathsf T},u_1^{\mathsf T}\)
instead gives \(-324\). The two records obey
\begin{equation}
 \mathcal R_{\rm alt}U=\operatorname{diag}(-U,-1)\mathcal R_{\rm alt},
 \quad
 \mathcal R_{\rm alt,full}U=
 \operatorname{diag}(-U,-1,1)\mathcal R_{\rm alt,full}.
 \label{eq:bridges:diagonal:clock}
\end{equation}
\end{theorem}
Derivation:
\hyperref[der:bridges:diagonal:kernel]{Eq.~\ref*{der:bridges:diagonal:kernel}};
\hyperref[der:bridges:diagonal:parity]{Eq.~\ref*{der:bridges:diagonal:parity}};
\hyperref[der:bridges:diagonal:minor]{Eq.~\ref*{der:bridges:diagonal:minor}};
\hyperref[der:bridges:diagonal:minor-ratio]{Eq.~\ref*{der:bridges:diagonal:minor-ratio}};
\hyperref[der:bridges:diagonal:clock]{Eq.~\ref*{der:bridges:diagonal:clock}}.

The additions are readings of the original column, not
quantities reconstructed from the deficient signed value.
The result requires signed, labelled real data. A change
of field, order or encoding requires a new recovery test.

\subsection{Exact transfer under the clock and the weighted response}
\label{sec:bridges:common:closure}
Use \(D=\Delta_{\rm MSD}\) with the prescribed positive
weights of Section~\ref{sec:damping:multiscale:weights};
\(\gamma_\Lambda=\varphi^{1/32}>1\). Raw binary windows five
and six remain zero. Sufficiency of a record for one
operator is not sufficiency for another.

\begin{proposition}[Criterion for a retained linear record]
\label{prop:bridges:common:fibre}
For linear maps \(R_0,T_0\) on the same real domain,
there exists a unique linear factor
\(F_0:\operatorname{im}R_0\to\operatorname{im}T_0\)
with \(T_0=F_0R_0\) exactly when
\(\ker R_0\subseteq\ker T_0\).
A specified endomorphism \(A\) induces an operator on
the image of \(R_0\) exactly when
\(A(\ker R_0)\subseteq\ker R_0\).
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:bridges:quotient}
\textbf{Classical relation --- Linear factorization through a quotient}\par
One may pass from a retained record to a target precisely when every difference invisible to the record is invisible to the target. For repeated action on the same record this requires an invariant kernel. The later weighted-response result uses this same criterion, not a second factorization theorem.
\par\smallskip\noindent\textit{Statement: }\hyperref[prop:bridges:common:fibre]{the result above}. \textit{Derivation: }\hyperref[der:bridges:common:fibre]{Eq.~\ref*{der:bridges:common:fibre}}.
\end{equationcard}

This is the standard linear factorization criterion,
applied to retained coefficient data.
Derivation:
\hyperref[der:bridges:common:fibre]{Eq.~\ref*{der:bridges:common:fibre}}.

\begin{theorem}[Minimal common record for the specified operators]
\label{thm:bridges:common:closure}
The original corrected signed reader does not determine
its subsequent reading under the fixed \(D\):
\begin{equation}
 \ker\begin{bmatrix}(-K_{\rm pd})\\(-K_{\rm pd})D\end{bmatrix}
 =\mathbb R\mathbf1,\quad
 \operatorname{rank}\begin{bmatrix}
 (-K_{\rm pd})\\(-K_{\rm pd})D\end{bmatrix}=11 .
 \label{eq:bridges:common:stack}
\end{equation}
The completed \(\mathcal R_{\rm alt}\) suffices to compute
the entire \(Dx\). It is closed under \(U,D\), and
each \(D_j^w\). Every finite word \(A\) of these coefficient
operators induces a unique operator \(\widehat A\) on
\(\operatorname{im}\mathcal R_{\rm alt}\) with
\(\widehat A\mathcal R_{\rm alt}=\mathcal R_{\rm alt}A\).
Induced composition retains word order. Among linear
records from which the original signed reader can be
computed, every record closed under \(D\) has rank at
least eleven. Equality forces its kernel to be precisely
the uniform line.
\end{theorem}
Derivation:
\hyperref[der:bridges:common:source-gap]{Eq.~\ref*{der:bridges:common:source-gap}};
\hyperref[der:bridges:common:witness]{Eq.~\ref*{der:bridges:common:witness}};
\hyperref[der:bridges:common:stack]{Eq.~\ref*{der:bridges:common:stack}};
\hyperref[der:bridges:common:factor]{Eq.~\ref*{der:bridges:common:factor}};
\hyperref[der:bridges:common:words]{Eq.~\ref*{der:bridges:common:words}};
\hyperref[der:bridges:common:minimal]{Eq.~\ref*{der:bridges:common:minimal}}.

The minimal record does not recover the uniform component
of the original column. It must be retained separately
for full state reconstruction. The induced operators do
not identify original ordered factors, bracketed raw
words, or deleted labels. The Euclidean symmetry
obstruction of Theorem~\ref{thm:bridges:joint:damping}
remains.

\subsection{Three clock slices and four weighted channel interfaces}
\label{sec:bridges:slices:channels}
Keep the three mutually orthogonal coefficient slices
of Theorem~\ref{thm:clock:slices:three}, with projectors
\(P_{\mathcal S+},P_{\mathcal S-},P_{\rm osc}\), and
the four weighted channels of
Theorem~\ref{thm:damping:weighted:channels}.
These are different from the three phases of operator
conjugation. All restriction ranks retain the entire
output coefficient space.

\begin{theorem}[Signed-reader exchange and restricted channel ranks]
\label{thm:bridges:slices:channels}
The corrected ordered signed reader satisfies
\[
 (-K_{\rm pd})P_{\mathcal S+}=P_{\mathcal S-}(-K_{\rm pd}),
 \quad (-K_{\rm pd})P_{\mathcal S-}=P_{\mathcal S+}(-K_{\rm pd}),
 \quad (-K_{\rm pd})P_{\rm osc}=P_{\rm osc}(-K_{\rm pd}).
\]
The ranks on the three indicated input slices are
\[
\begin{array}{c|ccc}
 &\mathcal S^{\rm clk}_+&\mathcal S^{\rm clk}_-&
 \mathcal S^{\rm clk}_{\rm osc}\\\hline
 (-K_{\rm pd})&2&2&6\\
 D_0^w&2&2&5\\
 D_1^w&2&3&5\\
 D_2^w&2&2&5\\
 D_3^w&2&3&5
\end{array}
\]
for every strictly positive assignment on the four
specified channel supports. Moreover,
\(\operatorname{rank}((-K_{\rm pd})D_j^w)=9\)
for each channel under those same conditions.
\end{theorem}
Derivation:
\hyperref[der:bridges:slices:exchange]{Eq.~\ref*{der:bridges:slices:exchange}};
\hyperref[der:bridges:slices:kernel-bases]{Eq.~\ref*{der:bridges:slices:kernel-bases}};
\hyperref[der:bridges:slices:restriction]{Eq.~\ref*{der:bridges:slices:restriction}};
\hyperref[der:bridges:slices:output]{Eq.~\ref*{der:bridges:slices:output}}.
These restriction ranks do not assert that a weighted
response preserves each slice.

\begin{proposition}[Parity-specific loss for the fixed weights]
\label{prop:bridges:slices:debt}
For the source-fixed R05 coefficients,
\begin{equation}
 \left(\operatorname{rank}
 \begin{bmatrix}(-K_{\rm pd})\\(-K_{\rm pd})D_j^w\end{bmatrix}
 \right)_{j=0}^3=(10,11,10,11).
 \label{eq:bridges:slices:debt}
\end{equation}
Thus the original corrected signed reader is closed
under either even channel, but not under either fixed
odd channel. The rank-eleven completed record suffices
for all four. Non-descent of the odd channels here is a
statement about the specified weights, not every positive
assignment.
\end{proposition}
Derivation:
\hyperref[der:bridges:slices:even]{Eq.~\ref*{der:bridges:slices:even}};
\hyperref[der:bridges:slices:odd-gap]{Eq.~\ref*{der:bridges:slices:odd-gap}};
\hyperref[der:bridges:slices:debt]{Eq.~\ref*{der:bridges:slices:debt}}.

A positive channel response and its restriction ranks
do not reconstruct the signs or order of raw products,
or alter the rejected binary windows.

\subsection{Marked co-moving ports and phase-independent coefficient recovery}
\label{sec:bridges:pair:phase}
Retain \(e_{16}^2=e_0\) and the exterior coefficient
order, \(K(c)\), and \(d(c)\) of
Theorem~\ref{thm:bridges:pair:ports}.
The lift is the existing \(\Xi\) of
Theorem~\ref{thm:clock:blind:three-port}, identified with
the moving signed reader in Eq.~\ref{der:bridges:pair:lift}.
For a marked phase \(n\) modulo twelve, use the column
\(U^n\Xi(d(c))\) and two co-moving right probes
\(e_{4+[n]_{12}}\), \(e_{4+[n+2]_{12}}\).

\begin{theorem}[Two co-moving anchor lanes and their sum]
\label{thm:bridges:pair:phase}
For \(\ell=0,16\), define the three-reading matrix by
\[
 M_n^{(\ell)}c=
 \begin{pmatrix}
 [e_0](e_{16}K(c))\\
 2[e_\ell]((U^n\Xi(d(c)))e_{4+[n]_{12}})\\
 2[e_\ell]((U^n\Xi(d(c)))e_{4+[n+2]_{12}})
 \end{pmatrix}.
\]
With \(M=M_{\rm pair,port}\) and the local matrix
\(N=\begin{pmatrix}2&2&2\\2&-1&-1\\1&1&-2\end{pmatrix}\),
\begin{equation}
 (M_n^{(0)},M_n^{(16)})=
 \begin{cases}(M,N),&n\text{ even},\\(N,M),&n\text{ odd},\end{cases}
 \quad \det M=\det N=18 .
 \label{eq:bridges:pair:phase}
\end{equation}
Replacing only the two rim probe coefficients by
\(\chi_+\) gives the phase-independent matrix
\begin{equation}
 M_n^{(+)}=\begin{pmatrix}2&2&2\\3&-3&0\\3&0&-3\end{pmatrix},
 \qquad \det M_n^{(+)}=54 .
 \label{eq:bridges:pair:positive}
\end{equation}
It recovers the exterior coefficients without knowing
phase parity.
\end{theorem}
Derivation:
\hyperref[der:bridges:phase:second-lane]{Eq.~\ref*{der:bridges:phase:second-lane}};
\hyperref[der:bridges:phase:covariance]{Eq.~\ref*{der:bridges:phase:covariance}};
\hyperref[der:bridges:phase:positive]{Eq.~\ref*{der:bridges:phase:positive}}.

\begin{proposition}[Phase metadata are not implied by rank]
\label{prop:bridges:pair:phase-loss}
Despite the invertible lane matrices,
\(M(1,0,0)^{\mathsf T}=N(2/3,2/3,-1/3)^{\mathsf T}\).
Their relative output-coordinate comparison is
\[
 NM^{-1}=\operatorname{diag}(1,T_{\rm port}),\qquad
 T_{\rm port}=\begin{pmatrix}0&1\\-1&1\end{pmatrix}.
\]
This two-dimensional block has order six, with exactly
the numerical array of the earlier lattice action
\hyperref[eq:clock:26:twotick]{Eq.~\ref*{eq:clock:26:twotick}},
but a different input carrier. Consecutive comparisons
alternate between the block and its inverse, not a
six-step evolution.
\end{proposition}
Derivation:
\hyperref[der:bridges:phase:ambiguity]{Eq.~\ref*{der:bridges:phase:ambiguity}};
\hyperref[der:bridges:phase:relative]{Eq.~\ref*{der:bridges:phase:relative}}.
The positive reading recovers the exterior coefficients,
not the deleted phase label or original ordered factors.
The declared two-probe moving record is distinct from
the fixed three-consecutive-port reader in
Theorem~\ref{thm:clock:blind:three-port}.

\subsection{Marked aggregate families and two-reading recovery}
\label{sec:bridges:aggregate:recovery}
Use the ordinary, diagonal and root-fibre partitions
of Section~\ref{sec:clock:address-partitions}.
Let \(Q_{\rm diag},Q_{\rm ord},Q_{\rm fib}\) be their
previously defined sum-column matrices
(\hyperref[der:clock:geometry:orthonormal]{Eq.~\ref*{der:clock:geometry:orthonormal}}
and \hyperref[der:clock:root:fibre-mean]{Eq.~\ref*{der:clock:root:fibre-mean}}).
For the full rim coefficient column, define the
single marked record
\[
 A_{\rm agg}=\begin{pmatrix}
 Q_{\rm diag}^{\mathsf T}\\ Q_{\rm ord}^{\mathsf T}\\
 Q_{\rm fib}^{\mathsf T}
 \end{pmatrix}.
\]
The row counts are \(4,4,3\), in that order.
These three address-sum families are not the three
spectral clock slices.

\begin{theorem}[Two-reading ranks and minimal completion]
\label{thm:bridges:aggregate:rank}
Over \(\mathbb Q\) or \(\mathbb R\),
\begin{equation}
 \operatorname{rank}A_{\rm agg}=9,\qquad
 \operatorname{rank}\begin{pmatrix}A_{\rm agg}\\A_{\rm agg}U^k\end{pmatrix}
 =\begin{cases}9,&3\mid k,\\12,&3\nmid k.\end{cases}
 \label{eq:bridges:aggregate:rank}
\end{equation}
A one-tick reading cannot be determined from the
single record on the full rim; a three-tick reading
can. Three additional scalar linear readings are
necessary and sufficient for full recovery. The first
three ordinary rows of \(Q_{\rm ord}^{\mathsf T}U\)
are such a completion. The two readings concern the
same column under its prescribed clock action, not
two independently variable states.
\end{theorem}
Derivation:
\hyperref[der:bridges:aggregate:rank]{Eq.~\ref*{der:bridges:aggregate:rank}};
\hyperref[der:bridges:aggregate:minor]{Eq.~\ref*{der:bridges:aggregate:minor}};
\hyperref[der:bridges:aggregate:kernel]{Eq.~\ref*{der:bridges:aggregate:kernel}};
\hyperref[der:bridges:aggregate:phase]{Eq.~\ref*{der:bridges:aggregate:phase}};
\hyperref[der:bridges:aggregate:witness]{Eq.~\ref*{der:bridges:aggregate:witness}}.

\begin{theorem}[Integer field and encoding boundaries]
\label{thm:bridges:aggregate:field}
The adjacent-reading stack has integer Smith invariant
factors \((1,1,1,1,1,1,1,1,1,1,4,4)\).
It has rank twelve over \(\mathbb Q\) and every
odd-prime field, but ten over \(\mathbb F_2\).
Entrywise absolute values or squares of the record
do not determine the original real column:
\(e_4+e_9\) and \(e_4-e_9\) give identical encoded
adjacent records. Removing the order of the two
phases identifies the records of \(h\) and \(-h\).
\end{theorem}
Derivation:
\hyperref[der:bridges:aggregate:lattice]{Eq.~\ref*{der:bridges:aggregate:lattice}};
\hyperref[der:bridges:aggregate:smith]{Eq.~\ref*{der:bridges:aggregate:smith}};
\hyperref[der:bridges:aggregate:encoding]{Eq.~\ref*{der:bridges:aggregate:encoding}}.
The \hyperref[thm:clock:powers:smith]{earlier Smith normal form for clock differences} treats clock differences. Here the matrix is the adjacent aggregate stack; the two invariant factors equal to four account for the rank loss in characteristic two.
This integral result concerns the marked aggregate
reader, not the separate derived \(5/6\) reader or
a change to forbidden binary windows.

\subsection{Left-composition reversal and retained evaluation trees}
\label{sec:bridges:composition:loss}
Keep the anchor relation \(e_{16}^2=e_0\), its
idempotents \(p_\pm\), and the non-anchor carrier
\(W_{15}\) of Section~\ref{FR02_NEW_S009}.
The following maps act on the real tensor carrier
\(V_{17}\otimes V_{17}\). Composition of left maps
remains distinct from raw multiplication and Leibniz
derivations.

\begin{theorem}[Rank and kernel of a two-order composition record]
\label{thm:bridges:composition:rank}
Let \(\mathcal P_{L,2}(x\otimes y)=L_xL_y\), and
\(\tau_2(x\otimes y)=y\otimes x\).
The raw linearized multiplication factors through
\(\mathcal P_{L,2}\) by evaluation at the unit.
Consequently appending it cannot increase rank.
The earlier two-factor span
(Figure~\ref{FR02_NEW_S012_F001}) has rank \(255\),
so the kernel of \(\mathcal P_{L,2}\) has dimension \(34\).
For the ordered negative form of
Section~\ref{FR02_NEW_S010_C0004}, define its left
radical on \(W_{15}\) by
\[
 K_-^{\rm left}=\{w:\mathcal B_-(w,v)=0
                         \text{ for every }v\in W_{15}\}.
\]
It has dimension two. The new common kernel is
\begin{equation}
\begin{aligned}
 &\ker\mathcal P_{L,2}\cap\ker(\mathcal P_{L,2}\tau_2)\\
 &=\{e_0\otimes w-w\otimes e_0:w\in W_{15}\}\\
 &\quad\oplus(K_-^{\rm left}\otimes\mathbb Rp_-)
 \oplus(\mathbb Rp_-\otimes K_-^{\rm left})\\
 &\quad\oplus\operatorname{span}
 (p_+\otimes p_-,p_-\otimes p_+).
\end{aligned}
 \label{eq:bridges:composition:kernel}
\end{equation}
It has dimension \(21\), giving rank \(268\) for
the two-order record. Reversal adds thirteen
independent dimensions, not full recovery of the
ordered tensor.
\end{theorem}
Derivation:
\hyperref[der:bridges:composition:unit]{Eq.~\ref*{der:bridges:composition:unit}};
\hyperref[der:bridges:composition:radical]{Eq.~\ref*{der:bridges:composition:radical}};
\hyperref[der:bridges:composition:kernel]{Eq.~\ref*{der:bridges:composition:kernel}};
\hyperref[der:bridges:composition:reversal]{Eq.~\ref*{der:bridges:composition:reversal}}.
Even the pairs \((e_0,e_0)\) and \((e_{16},e_{16})\)
coincide under both compositions and the raw return,
by \hyperref[FR02_NEW_S009_C0005_E02]{Eq.~\ref*{FR02_NEW_S009_C0005_E02}}.
Operator powers must retain the distinction from
bracketed element powers already established in
Section~\ref{FR02_NEW_S014}.

\begin{proposition}[Four-letter zero-pattern census]
\label{prop:bridges:composition:trees}
For all \(12^4=20736\) ordered four-tuples of original
rim basis elements, retaining the five binary evaluation
trees, the numbers whose evaluations are all nonzero,
all zero, or contain both zero and nonzero values
are respectively \(6708,4116,9912\).
A zero return from one tree does not justify deletion
or replacement of that tree; a nonzero compound word
does not open a forbidden binary window.
\end{proposition}
Derivation:
\hyperref[der:bridges:trees:zero-pattern]{Eq.~\ref*{der:bridges:trees:zero-pattern}};
\hyperref[der:bridges:trees:count]{Eq.~\ref*{der:bridges:trees:count}};
\hyperref[der:bridges:trees:witness]{Eq.~\ref*{der:bridges:trees:witness}}.

\begin{equationcard}
\phantomsection\label{card:bridges:closed-walks}
\textbf{Classical relation --- Adjacency-matrix trace and closed walks}\par
The fourth-power trace counts marked closed four-step walks in the admitted Boolean support, including repetitions and the admitted loops. It counts the cases in which both tree tests succeed, rather than the values or signs of the ordered products.
\par\smallskip\noindent\textit{Statement: }\hyperref[prop:bridges:composition:trees]{the result above}. \textit{Derivation: }\hyperref[der:bridges:trees:zero-pattern]{Eq.~\ref*{der:bridges:trees:zero-pattern}}; \hyperref[der:bridges:trees:count]{Eq.~\ref*{der:bridges:trees:count}}.
\end{equationcard}

\subsection{Compatible coefficient forms and the distinct Lambda action}
\label{sec:bridges:compatible:forms}
Keep \(e_{16}^2=e_0\), the marked rim and the source-fixed
\(D=\Delta_{\rm MSD}\). The separate diagonal operator
\(W_{\rm addr}\) is the existing rim ladder restriction
(\hyperref[der:lambda:rim:weights]{Eq.~\ref*{der:lambda:rim:weights}}).
Using the ladder as a weight source is not the same
operation as applying that operator to a column.

\begin{theorem}[All compatible fixed-frame coefficient forms]
\label{thm:bridges:compatible:forms}
For a real symmetric form \(H_{\rm met}\), with the
established uniform projector \(E=\mathbf1\mathbf1^{\mathsf T}/12\),
\begin{equation}
 \begin{gathered}
 U^{\mathsf T}H_{\rm met}U=H_{\rm met},\quad
 D^{\mathsf T}H_{\rm met}=H_{\rm met}D\\
 \Longleftrightarrow\quad H_{\rm met}=aE+b(I_R-E),
 \qquad a,b\in\mathbb R .
 \end{gathered}
 \label{eq:bridges:compatible:forms}
\end{equation}
Positive definiteness is equivalent to \(a,b>0\).
All four weighted channels are self-adjoint for such forms.
Requiring \(W_{\rm addr}\) to be self-adjoint as a further
fixed operator forces \(a=b\).
The simultaneous frame transport of
Theorem~\ref{thm:damping:frames:similarity} is not excluded.
\end{theorem}
Derivation:
\hyperref[der:bridges:compatible:commutant]{Eq.~\ref*{der:bridges:compatible:commutant}};
\hyperref[der:bridges:compatible:blocks]{Eq.~\ref*{der:bridges:compatible:blocks}};
\hyperref[der:bridges:compatible:lambda]{Eq.~\ref*{der:bridges:compatible:lambda}}.

\begin{proposition}[Source dependence and the neutral record]
\label{prop:bridges:compatible:neutral}
The classification depends on the fixed conductances.
The unit response \(\Delta_{\rm win}\) admits the additional
compatible positive form \(3I_R+U+U^{-1}\).
The rank-eleven record \(\mathcal R_{\rm alt}\) does not
descend under the separate ladder operator:
\begin{equation}
 \mathcal R_{\rm alt}\mathbf1=0,\quad
 h^{\mathsf T}W_{\rm addr}\mathbf1
 =(1-\beta_\Lambda)\sum_{k=0}^5\beta_\Lambda^{4+2k}\ne0 .
 \label{eq:bridges:compatible:leak}
\end{equation}
\end{proposition}
Derivation:
\hyperref[der:bridges:compatible:unit]{Eq.~\ref*{der:bridges:compatible:unit}};
\hyperref[der:bridges:compatible:leak]{Eq.~\ref*{der:bridges:compatible:leak}}.
No physical metric or time step is selected.

\subsection{Root--diagonal margins, clock slices, and weighted recovery}
\label{sec:bridges:margins:recovery}
Use the residue chart of Theorem~\ref{thm:clock:partition:crt}
and the existing diagonal and root sum-column matrices
\(Q_{\rm diag},Q_{\rm fib}\).
The marked seven-row record
\[
 A_{\rm marg}=\begin{pmatrix}Q_{\rm diag}^{\mathsf T}\\
 Q_{\rm fib}^{\mathsf T}\end{pmatrix}
\]
has four diagonal rows followed by three root rows.
Unlike \(A_{\rm agg}\), it omits the ordinary contiguous groups.

\begin{theorem}[Marginal capacities and the three spectral slices]
\label{thm:bridges:margins:slices}
Over the real rim, \(A_{\rm marg}\) has rank six and nullity six.
Its restriction ranks on the positive, negative and
oscillating clock slices are \((3,1,2)\).
The kernel consists of rectangular \(3\times4\) arrays
with zero row and column sums in the fixed residue chart.
It is invariant under \(U\); the next clock reading
is determined by the current margins, but the full
column is not. On \(N_-\) only two dimensions are retained.
\end{theorem}
Derivation:
\hyperref[der:bridges:margins:rank]{Eq.~\ref*{der:bridges:margins:rank}};
\hyperref[der:bridges:margins:rectangles]{Eq.~\ref*{der:bridges:margins:rectangles}};
\hyperref[der:bridges:margins:slices]{Eq.~\ref*{der:bridges:margins:slices}};
\hyperref[der:bridges:margins:clock]{Eq.~\ref*{der:bridges:margins:clock}}.

\begin{theorem}[Minimal weighted completion]
\label{thm:bridges:margins:weighted}
For the specified \(D=\Delta_{\rm MSD}\), successive signed
readings of the same input satisfy
\begin{equation}
 \operatorname{rank}A_{\rm marg}=6,\quad
 \operatorname{rank}\begin{pmatrix}A_{\rm marg}\\A_{\rm marg}D\end{pmatrix}=11,\quad
 \operatorname{rank}\begin{pmatrix}A_{\rm marg}\\A_{\rm marg}D\\A_{\rm marg}D^2\end{pmatrix}=12 .
 \label{eq:bridges:margins:weighted}
\end{equation}
Five extra scalar rows of \(A_{\rm marg}D\), with zero-based
indices \(0,1,2,4,5\), and row zero of \(A_{\rm marg}D^2\)
form a minimal six-scalar completion of the initial record.
For unit weights all corresponding stacks containing
the initial margins instead have rank six.
\end{theorem}
Derivation:
\hyperref[der:bridges:margins:bound]{Eq.~\ref*{der:bridges:margins:bound}};
\hyperref[der:bridges:margins:minor]{Eq.~\ref*{der:bridges:margins:minor}};
\hyperref[der:bridges:margins:weighted]{Eq.~\ref*{der:bridges:margins:weighted}};
\hyperref[der:bridges:margins:unit]{Eq.~\ref*{der:bridges:margins:unit}}.

\begin{equationcard}
\phantomsection\label{card:bridges:krylov}
\textbf{Classical relation --- Krylov observability by stacked readings}\par
The known finite observability construction is used here with several margin rows on the same input, rather than with the single cyclic vector of the earlier response analysis (see \hyperref[der:damping:envelope:krylov]{Eq.~\ref*{der:damping:envelope:krylov}}). The fixed weighted response makes the stack injective at the second response; the unit-response stack never increases the initial rank.
\par\smallskip\noindent\textit{Statement: }\hyperref[thm:bridges:margins:weighted]{the result above}. \textit{Derivation: }\hyperref[der:bridges:margins:bound]{Eq.~\ref*{der:bridges:margins:bound}}; \hyperref[der:bridges:margins:minor]{Eq.~\ref*{der:bridges:margins:minor}}; \hyperref[der:bridges:margins:unit]{Eq.~\ref*{der:bridges:margins:unit}}.
\end{equationcard}
These are finite signed observations under known
coefficient operators, not observations of independently
variable states or a physical transition law.

\subsection{Integrated closure of the declared coefficient records}
\label{sec:bridges:integrated:closure}
Keep \(e_{16}^2=e_0\) and the complete ordered raw product.
The factorization criterion of
Proposition~\ref{prop:bridges:common:fibre} applies to each
of the declared coefficient operators separately.

\begin{theorem}[All clock--response closed linear records]
\label{thm:bridges:integrated:records}
On the real rim, a linear record \(R_0\) admits induced
operators for both fixed \(U,D\) exactly when
\begin{equation}
 \ker R_0\in\{\{0\},\mathbb R\mathbf1,\mathbf1^\perp,R_{\rm addr}\}.
 \label{eq:bridges:integrated:records}
\end{equation}
The only possible ranks are \(12,11,1,0\).
Every such record also admits the four weighted channel
responses. A record retaining the total and any row
not proportional to it must therefore be injective if
it admits \(U,D\). A record retaining the corrected
signed reader but not necessarily the total may have
rank eleven as in Theorem~\ref{thm:bridges:common:closure}.
\end{theorem}
Derivation:
\hyperref[der:bridges:integrated:algebra]{Eq.~\ref*{der:bridges:integrated:algebra}};
\hyperref[der:bridges:integrated:kernels]{Eq.~\ref*{der:bridges:integrated:kernels}};
\hyperref[der:bridges:integrated:retained]{Eq.~\ref*{der:bridges:integrated:retained}}.

\begin{theorem}[Separate Lambda action and full retention]
\label{thm:bridges:integrated:lambda}
On the original marked real rim,
\begin{equation}
 \operatorname{Alg}_{\mathbb R}(I_R,U,W_{\rm addr})
 =\operatorname{End}_{\mathbb R}(R_{\rm addr}).
 \label{eq:bridges:integrated:lambda}
\end{equation}
Every nonzero linear record admitting both \(U,W_{\rm addr}\)
is injective. Requiring \(D\) and the four weighted
channels additionally does not weaken the conclusion.
This is stronger than using Lambda only in the conductances.
\end{theorem}
Derivation:
\hyperref[der:bridges:integrated:lambda-units]{Eq.~\ref*{der:bridges:integrated:lambda-units}};
\hyperref[der:bridges:integrated:lambda-kernel]{Eq.~\ref*{der:bridges:integrated:lambda-kernel}}.

\begin{equationcard}
\phantomsection\label{card:bridges:lagrange}
\textbf{Classical relation --- Lagrange interpolation and spectral projectors}\par
Evaluate the Lagrange basis polynomials at the diagonal ladder operator. Each polynomial isolates one marked address because the twelve weights are distinct. The clock then moves that isolated column to any address, producing all matrix units on the same carrier.
\par\smallskip\noindent\textit{Statement: }\hyperref[thm:bridges:integrated:lambda]{the result above}. \textit{Derivation: }\hyperref[der:bridges:integrated:lambda-units]{Eq.~\ref*{der:bridges:integrated:lambda-units}}; \hyperref[der:bridges:integrated:lambda-kernel]{Eq.~\ref*{der:bridges:integrated:lambda-kernel}}.
\end{equationcard}

\paragraph{Scope.}
The arm exterior coefficients and rim coefficients
are different carriers. Their faithful readers do not
invert the rank-one raw alternating return or reconstruct
an arbitrary ordered tensor. The field and encoding
restrictions of Theorems~\ref{thm:bridges:aggregate:field}
and \ref{thm:bridges:composition:rank} remain.
The three clock slices and four channels retain their
separate meanings and ranks.
Neither forbidden binary windows nor evaluation trees
are modified; no subsequent event is selected.

\clearpage
\section*{Notation and symbols}
\addcontentsline{toc}{section}{Notation and symbols}
\label{sec:bridges:notation}
Structural symbols below retain their registered meanings. Bound
variables are local to the indicated definition or proof; they do
not introduce additional algebra elements or physical assumptions.
The references identify the definition or proof context.
\begingroup
\small
\begin{longtable}{@{}p{.35\linewidth}p{.60\linewidth}@{}}
\textbf{Symbol} & \textbf{Meaning and scope}\\
\hline
\endfirsthead
\textbf{Symbol} & \textbf{Meaning and scope}\\
\hline
\endhead
\(e_0,\ldots,e_{16};\ V_{17}\), \(\mu\), \(0_V\) & Original basis, real carrier, ordered bilinear multiplication and additive zero; the unit is \(e_0\). (\ref{FR02_NEW_S009}).\\
\(C_{\rm anc}\), \(F_{\rm arm}\), \(R_{\rm addr}\), \(W_{15}\) & Anchor, arm, rim and fifteen-dimensional non-anchor carriers, with existing definitions. (\ref{FR02_NEW_S010_C0004}).\\
\(p_\pm\), \(\chi_\pm\), \([e_\ell]\) & Anchor idempotents, coefficient characters and indicated basis-coordinate extraction. (\ref{FR02_NEW_S009_C0003_E02}).\\
\(P_{\rm comp}\), \(\zeta_a\) & Exterior arm-pair carrier and registered ordered basis. (\ref{FR02_NEW_S013}).\\
\(L_x\), \(\mathcal C_L\), \([A,B]\) & Left multiplication, left-operator commutator record and operator commutator. (\ref{FR02_NEW_S010_C0001}).\\
\(\widetilde\mu\), \(\mathcal B_-\) & Linearized raw multiplication and negative ordered form. (\ref{FR02_NEW_S010_C0004_E02}).\\
\(U\), \(I_R\), \(J_4\), \(N_-\) & Rim cyclic address map, identity, quarter-period action and negative half-period carrier. (\ref{thm:clock:slices:three}).\\
\(\epsilon_r\), \(\mathbf1\), \(h\) & Standard rim coordinate column, uniform column and alternating column. (\ref{thm:damping:neutral:recovery}).\\
\(u_t\), \(z_0\), \(z_1\) & Registered diagonal columns and the two diagonal contrasts. (\ref{thm:damping:neutral:recovery}).\\
\(X_0\), \(\Xi\) & Antipodal reader at phase zero and existing lift; \(\Xi=(X_0U^{-1})^{\mathsf T}/2\). (\ref{thm:clock:blind:three-port}).\\
\(B_+\), \(B_-\), \(K_{\rm pd}\) & Ordered positive and negative character matrices; corrected signed reader is \(-K_{\rm pd}=B_-+I_R\). (\ref{eq:clock:forms:spectra}).\\
\(\mathcal R_{\rm pair,port}\), \(M_{\rm pair,port}\) & Three-scalar pair-port reader and its matrix. (\ref{thm:bridges:pair:ports}).\\
\(\mathcal R_{\rm joint}\), \(G_{\rm joint}\) & Joint ordered reader and its positive Gram matrix. (\ref{thm:bridges:joint:gram}).\\
\(D_{\rm joint}\) & Transport of fixed response to the joint reader image. (\ref{thm:bridges:joint:damping}).\\
\(\varphi\), \(\lambda_k\), \(\beta_\Lambda\), \(\gamma_\Lambda\) & Golden ratio, ladder coefficients, step and half-step factors. (\ref{thm:lambda:exact-field}).\\
\(W_{\rm addr}\), \(w_r\) & Rim restriction of ladder and its diagonal coefficients. (\ref{der:lambda:rim:weights}).\\
\(D=\Delta_{\rm MSD}\), \(D_j^w\), \(D_6^{\rm orb}\) & Fixed weighted response, its four channels and sixth clock conjugate. (\ref{thm:damping:multiscale:source}).\\
\(E\), \(\mathbf1^\perp\) & Orthogonal projector onto uniform line and orthogonal complement of that line. (\ref{der:damping:envelope:kernel-projectors}).\\
\(\mathcal R_{\rm alt}\), \(\mathcal R_{\rm alt,full}\) & Signed reader completed by alternating row, or by alternating and uniform rows. (\ref{thm:bridges:diagonal:completion}).\\
\(C_{\rm read}\), \(J_{\rm read}\) & Completion minor and ordered retained-row selector; proof-local. (\ref{der:bridges:diagonal:minor}).\\
\(\mathcal S^{\rm clk}_+\), \(\mathcal S^{\rm clk}_-\), \(\mathcal S^{\rm clk}_{\rm osc}\) & Positive, negative and oscillating clock slices of dimensions 3, 3 and 6. (\ref{thm:clock:slices:three}).\\
\(P_{\mathcal S+}\), \(P_{\mathcal S-}\), \(P_{\rm osc}\) & Projectors onto the three existing coefficient slices. (\ref{eq:clock:slices:three}).\\
\(Q_{\rm diag}\), \(Q_{\rm ord}\), \(Q_{\rm fib}\) & Existing matrices of diagonal, ordinary and root-fibre sum columns; identical ordered definitions. (\ref{der:clock:geometry:orthonormal}).\\
\(M_n^{(\ell)}\), \(M_n^{(+)}\), \(T_{\rm port}\) & Marked co-moving port matrices and relative two-port comparison. (\ref{thm:bridges:pair:phase}).\\
\(A_{\rm agg}\) & Eleven-row diagonal, ordinary and root-fibre aggregate record. (\ref{thm:bridges:aggregate:rank}).\\
\(C_{\rm agg}\), \(H_{\rm agg}\), \(K_{\rm agg}\) & Selected minor, adjacent stack and initial kernel basis; proof-local. (\ref{der:bridges:aggregate:minor}).\\
\(\mathcal P_{L,2}\), \(\tau_2\), \(K_-^{\rm left}\) & Linearized two-factor left composition, tensor exchange and left radical. (\ref{thm:bridges:composition:rank}).\\
\(\operatorname{Adj}_{\rm win}\), \(\Delta_{\rm win}\), \(L_d\) & Accepted Boolean support including squares, unit response and separation Laplacian. (\ref{eq:clock:window:census}).\\
\(A_{\rm marg}\) & Seven-row diagonal and root-fibre sum record; distinct from the eleven-row record. (\ref{thm:bridges:margins:slices}).\\
\(c\), \(K(c)\), \(d(c)\), \(z\), \(v\) & Local pair coordinates, evaluated commutator record, arm coefficients, fixed evaluation element and lift input. (\ref{thm:bridges:pair:ports}).\\
\(M\), \(N\), \(c'\) & Local abbreviations for co-moving matrices and alternative coefficient vector. (\ref{prop:bridges:pair:phase-loss}).\\
\(R_0\), \(T_0\), \(F_0\), \(A\), \(\widehat A\) & Local record, target map, factor, coefficient action and induced action. (\ref{prop:bridges:common:fibre}).\\
\(H_{\rm met}\), \(a\), \(b\) & Local symmetric coefficient form and its two block scalars. (\ref{thm:bridges:compatible:forms}).\\
\(\mathsf C_m\), \(r(u,t)\) & Local cyclic row-label permutation and existing residue-chart address function. (\ref{der:bridges:margins:clock}).\\
\(g\), \(w\) & Local half-step shorthand and rational row certificate; w is not the indexed ladder weight. (\ref{der:bridges:common:witness}).\\
\(r\), \(s\), \(t\), \(d\), \(i\), \(j\), \(k\), \(n\), \(u\), \(m\), \(\ell\) & Bound indices, offsets, row or column numbers, residue or phase labels. (\ref{sec:bridges:structural}).\\
\(P\), \(Q\), \(x\), \(y\), \(a\), \(b\), \(c\), \(d\), \(v\), \(w\), \(K\) & Locally declared predicates, vectors, factors or scalars; their declarations and domains govern each proof. (\ref{sec:bridges:structural}).\\
\(\operatorname{ev}_{e_0}\), \(\operatorname{Comm}\), \(\operatorname{SNF}\), \(\odot\) & Unit evaluation, commutant, integer Smith normal form and entrywise multiplication. (\ref{sec:bridges:structural}).\\
\end{longtable}
\endgroup

\clearpage
\section{Algebraic Geometry, Signature and Nullity}
\label{sec:geometry:algebraic}
The relation \(e_{16}^2=e_0\) and the ordered product
determine the signed forms considered here. The anchor,
arm and rim carriers retain their established meanings.
We study quadratic level sets and exact compatibility
with the declared coefficient operators.
\subsection{The complete signed quadratic pencil}
\label{sec:geometry:pencil}
Retain \(e_{16}^2=e_0\) and the signed square readings
\(q_\pm\) of Section~\ref{FR02_NEW_S011_C0015}.
Write \(x=ap_++bp_-+w\), \(w\in W_{15}\).
The complete square formula is
\hyperref[FR02_NEW_S011_C0007_E01]{Eq.~\ref*{FR02_NEW_S011_C0007_E01}};
the individual static inertias and generalized pencil
spectrum are established in Theorems~\ref{FR02_NEW_S011_C0005}
and \ref{FR02_NEW_S011_C0006}.
Here we classify all real linear combinations on the full carrier.

\begin{theorem}[Complete inertia and radical classification]
\label{thm:geometry:pencil}
For \(s,t\in\mathbb R\), define
\begin{equation}
 q^{\rm pen}_{s,t}(x)=s q_+(x)+t q_-(x).
 \label{eq:geometry:pencil}
\end{equation}
In a real chart with anchor coordinates \(a,b\),
orthonormal arm coordinates and a common orthonormal
rim eigenbasis, the diagonal entries and multiplicities are
\begin{equation}
\begin{array}{c|r@{\qquad}c|r@{\qquad}c|r}
\text{entry}&\text{mult.}&\text{entry}&\text{mult.}&\text{entry}&\text{mult.}\\\hline
s&1&t&1&-s-t&3\\
3s-t&2&-s-3t&2&-s+t&2\\
-3s-t&4&-s+3t&1&-s-5t&1
\end{array}
\label{eq:geometry:pencil:entries}
\end{equation}
The anchor chart is a congruence, not an assertion of
orthonormality for \(p_\pm\) in the original basis.
The inertia counts positive, negative and zero entries
with multiplicity. The radical is precisely the direct
sum of blocks whose entries vanish.
For \(s\ne0\), the degenerate slopes \(t/s\) are
\[
 -3,-1,-1/3,-1/5,0,1/3,1,3
\]
with respective nullities \(4,3,2,1,1,1,2,2\).
The additional ray \(s=0,\ t\ne0\) has nullity one;
at the origin the whole carrier is radical.
Every nonzero member is indefinite, including degenerate members.
Proof:
\hyperref[der:geometry:pencil:polynomial]{Eq.~\ref*{der:geometry:pencil:polynomial}};
\hyperref[der:geometry:pencil:parity]{Eq.~\ref*{der:geometry:pencil:parity}};
\hyperref[der:geometry:pencil:blocks]{Eq.~\ref*{der:geometry:pencil:blocks}};
\hyperref[der:geometry:pencil:congruence]{Eq.~\ref*{der:geometry:pencil:congruence}};
\hyperref[der:geometry:pencil:indefinite]{Eq.~\ref*{der:geometry:pencil:indefinite}}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:geometry:sylvester}
\textbf{Sylvester's law of inertia}\par
The classical law is used for a real congruence, not proved
again here. The joint blocks of the signed pencil are derived
from the ordered product. A radical vector annihilates all
arguments of the polarized form; a vanishing quadratic value
alone does not imply this.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:geometry:pencil]{the result}.
\textit{Derivation: }\hyperref[der:geometry:pencil:blocks]{Eq.~\ref*{der:geometry:pencil:blocks}};
\hyperref[der:geometry:pencil:congruence]{Eq.~\ref*{der:geometry:pencil:congruence}}.
\end{equationcard}

\subsection{Geometry of the three clock slices}
\label{sec:geometry:slices}
Use the three orthogonal clock slices
\(\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,
\mathcal S^{\rm clk}_{\rm osc}\) of
Theorem~\ref{thm:clock:slices:three}.
Their definitions are independent of the two anchor idempotents.
In the following the matrices \(B_\pm\) act on rim coefficients.

\begin{theorem}[Signed restriction spectra and centered exchange]
\label{thm:geometry:slices}
Both symmetric rim forms preserve each of the three slices.
Their exact restriction spectra are
\begin{equation}
\begin{array}{c|c|c}
 &\operatorname{Sym}(B_+)&\operatorname{Sym}(B_-)\\ \hline
 \mathcal S^{\rm clk}_+&3,-3,-3&-1,-1,-1\\
 \mathcal S^{\rm clk}_-&3,-3,-3&-1,-1,-1\\
 \mathcal S^{\rm clk}_{\rm osc}&-1\ (6)&3,1,1,-3,-3,-5
\end{array}
\label{eq:geometry:slices:spectra}
\end{equation}
Their inertias are respectively \((1,2,0),(0,3,0)\)
on each real three-space and \((0,6,0),(3,3,0)\) on the
oscillating six-space. The centered form satisfies
\begin{equation}
 (\operatorname{Sym}(B_-)+I_R)J_4
 =-J_4(\operatorname{Sym}(B_-)+I_R).
 \label{eq:geometry:slices:exchange}
\end{equation}
It vanishes on \(N_+\), and has nonzero eigenvalues
\(4,2,2,-2,-2,-4\) on \(N_-\).
The quarter-period map exchanges positive and negative
eigenspaces with opposite eigenvalues and preserves the
zero cone of the centered form.
Proof:
\hyperref[der:geometry:slices:half]{Eq.~\ref*{der:geometry:slices:half}};
\hyperref[der:geometry:slices:three]{Eq.~\ref*{der:geometry:slices:three}};
\hyperref[der:geometry:slices:quarter]{Eq.~\ref*{der:geometry:slices:quarter}};
\hyperref[der:geometry:slices:cone]{Eq.~\ref*{der:geometry:slices:cone}}.
\end{theorem}

\begin{proposition}[Exact fixed-form and fixed-cone clock conditions]
\label{prop:geometry:slices:clock}
On the entire original rim, \(q^{\rm pen}_{s,t}\) is
preserved by the common one-tick shift exactly when \(t=0\).
Every member is preserved by a two-tick shift.
The fixed zero locus of the rim pencil is preserved by
one tick exactly when \(t=0\), also for degenerate members:
\begin{equation}
 z=e_5+e_7,\qquad
 q^{\rm pen}_{s,t}(z)=0,\qquad
 q^{\rm pen}_{s,t}(Uz)=-4t.
 \label{eq:geometry:slices:fixed-cone}
\end{equation}
On \(N_+\) the one-tick obstruction vanishes for every
parameter pair. The statement concerns the fixed form,
not a moving form transported together with its argument.
Proof:
\hyperref[der:geometry:slices:fixed]{Eq.~\ref*{der:geometry:slices:fixed}};
\hyperref[der:geometry:slices:cone-witness]{cone witness (Eq.~\ref*{der:geometry:slices:cone-witness})}.
\end{proposition}
The diagonal-four restriction in
Proposition~\ref{thm:clock:forms:diagonal} and the
diagonal/contrast intersections in
Theorem~\ref{thm:clock:slices:diagonal} keep their own carriers.
Neither a signed bilinear rank nor the positive coefficient
norm is being substituted for a symmetric-form inertia.

\subsection{Full square-nullity under both clock phases}
\label{sec:geometry:nullity:phases}
Retain the exact square expansion of
\hyperref[FR02_NEW_S011_C0007_E01]{Eq.~\ref*{FR02_NEW_S011_C0007_E01}}.
Anchor norm nullity, scalar square nullity and full
square-zero elements are distinguished in
Sections~\ref{FR02_NEW_S009_C0006} and
\ref{FR02_NEW_S011_C0015}. Here \(U\) is the full-carrier
extension fixing the anchor and arms, as defined in
Theorem~\ref{thm:clock:oriented:successor}.

\begin{theorem}[Necessary and sufficient persistent-null conditions]
\label{thm:geometry:nullity:phases}
Write \(x=ap_++bp_-+f+y\), where \(f\in F_{\rm arm}\),
\(y\in R_{\rm addr}\). The condition
\((U^k x)^2=0_V\) for every integer \(k\) is equivalent to
\begin{equation}
\begin{aligned}
 a&=0,\\
 y^{\mathsf T}\operatorname{Sym}(B_+)y&=\|f\|^2,\\
 y^{\mathsf T}(\operatorname{Sym}(B_-)+I_R)y&=0,\\
 b^2&=\|f\|^2+\|y\|^2 .
\end{aligned}
\label{eq:geometry:nullity:criteria}
\end{equation}
The same conditions are equivalent to \(x^2=(Ux)^2=0_V\).
Thus every nonzero persistent square-zero element has
\(b\ne0\) and nonzero rim component. Neither the arm
subspace nor the rim subspace alone contains a nonzero
persistent square-zero element.
The set contains the nonzero element
\[
 2p_-+e_1+e_4+e_6+e_{10}.
\]
Proof:
\hyperref[der:geometry:nullity:two-phases]{Eq.~\ref*{der:geometry:nullity:two-phases}};
\hyperref[der:geometry:nullity:zero-a]{Eq.~\ref*{der:geometry:nullity:zero-a}};
\hyperref[der:geometry:nullity:sum-diff]{Eq.~\ref*{der:geometry:nullity:sum-diff}};
\hyperref[der:geometry:nullity:stable-witness]{Eq.~\ref*{der:geometry:nullity:stable-witness}}.
\end{theorem}

\begin{proposition}[Phase-dependent square-zero witnesses]
\label{prop:geometry:nullity:fragile}
The element \(2p_-+e_4+e_6\) has square zero for every even
tick and square \(4p_-\) for every odd tick.
The pure rim element \(e_5+e_7\) has square zero at
even ticks and square \(-4p_-\) at odd ticks.
Instantaneous square-nullity therefore does not imply
persistent square-nullity.
Proof:
\hyperref[der:geometry:nullity:fragile]{Eq.~\ref*{der:geometry:nullity:fragile}}.
\end{proposition}
These are exact quadratic identities of the ordered product,
not an identification of a selected null cone with a
different carrier.
Figure~\ref{fig:geometry:nullity:phases} compares the exact full-square outputs of the three witnesses in both phases.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
 every node/.style={align=center},
 phase output/.style={draw,rounded corners,minimum width=24mm,minimum height=8mm}]
 \node at (0,0) {Input};
 \node at (3,0) {Even tick};
 \node at (6,0) {Odd tick};
 \node at (0,-.9) {Persistent};
 \node[phase output] (a) at (3,-.9) {$0_V$};
 \node[phase output] (b) at (6,-.9) {$0_V$};
 \draw[<->] (a)--(b);
 \node at (0,-1.9) {Phase-dependent\\with anchor};
 \node[phase output] (c) at (3,-1.9) {$0_V$};
 \node[phase output] (d) at (6,-1.9) {$4p_-$};
 \draw[<->] (c)--(d);
 \node at (0,-3) {Phase-dependent\\rim only};
 \node[phase output] (e) at (3,-3) {$0_V$};
 \node[phase output] (f) at (6,-3) {$-4p_-$};
 \draw[<->] (e)--(f);
\end{tikzpicture}

\caption{Exact full-square outputs in the two clock phases.
The input vectors are stated in the text.}
\label{fig:geometry:nullity:phases}
\end{figure}

\subsection{The arm--anchor cone and exact conic sections}
\label{sec:geometry:arm:cone}
Use \(W_{\rm sig}^{\rm alg}=\mathbb Re_{16}\oplus F_{\rm arm}\).
The relation \(e_{16}^2=e_0\), the negative arm squares
and the established signed square expansion
\hyperref[FR02_NEW_S011_C0007_E01]{Eq.~\ref*{FR02_NEW_S011_C0007_E01}}
give, for \(x=te_{16}+f\),
\begin{equation}
 \begin{aligned}
 q_0^{\rm sq}(x)=q_+(x)=q_-(x)&=t^2-\|f\|^2,\\
 x^2&=q_0^{\rm sq}(x)e_0+2tf .
 \end{aligned}
 \label{eq:geometry:arm:cone}
\end{equation}
The scalar form has inertia \((1,3,0)\). Its zero cone
is distinct from the full-square-zero locus.

\begin{theorem}[Complete square fibre on the scalar cone]
\label{thm:geometry:cone:fibre}
On \(W_{\rm sig}^{\rm alg}\), \(x^2=0_V\) implies \(x=0_V\).
The square map restricted to the nonzero scalar cone
is onto \(F_{\rm arm}\setminus\{0_V\}\), with exactly
two inputs for every output \(z\):
\begin{equation}
 t=\pm\sqrt{\|z\|/2},\qquad f=z/(2t),\qquad x=te_{16}+f.
 \label{eq:geometry:cone:inverse}
\end{equation}
The sign of \(t\), together with \(z=x^2\), distinguishes
the two inputs. Each signed sheet is mapped bijectively.
Proof:
\hyperref[der:geometry:cone:scalar]{Eq.~\ref*{der:geometry:cone:scalar}};
\hyperref[der:geometry:cone:fibre]{Eq.~\ref*{der:geometry:cone:fibre}}.
\end{theorem}

\begin{proposition}[Conics on a declared two-arm plane]
\label{prop:geometry:cone:conics}
Choose an orthonormal pair of arm vectors with local
coefficients \(z,w\). Intersect the full scalar cone
on this three-coordinate carrier with \(t=c+\kappa z\).
The exact conic equation is
\begin{equation}
 (1-\kappa^2)z^2+w^2-2c\kappa z-c^2=0 .
 \label{eq:geometry:cone:conic}
\end{equation}
For \(c\ne0\) the section is a circle at \(\kappa=0\),
an ellipse at \(0<|\kappa|<1\), a parabola at \(|\kappa|=1\)
and a hyperbola at \(|\kappa|>1\). For \(c=0\) the sections
for \(|\kappa|<1,=1,>1\) are a point, a line and two
distinct lines, respectively.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:geometry:conics}
\textbf{Classical conic sections}\par
The selected affine plane yields a circle, ellipse, parabola
or hyperbola. The square reading does not select the section.
Restricting to a single cone sheet can omit part of the full
conic. The \hyperref[card:algebra:minkowski-coefficient]{signed scalar form}
and the \hyperref[card:algebra:pythagoras-arm]{arm norm}
were established earlier; neither is the full zero-square condition.
\par\smallskip\noindent
\textit{Statement: }\hyperref[prop:geometry:cone:conics]{the result}.
\textit{Derivation: }\hyperref[der:geometry:cone:section]{Eq.~\ref*{der:geometry:cone:section}};
\hyperref[der:geometry:cone:completion]{Eq.~\ref*{der:geometry:cone:completion}};
\hyperref[der:geometry:cone:degenerate]{Eq.~\ref*{der:geometry:cone:degenerate}}.
\end{equationcard}

Figure~\ref{fig:geometry:cone:fibre} shows the two opposite inputs of one square fibre in a two-dimensional slice. Figure~\ref{fig:geometry:cone:sections} compares the four nondegenerate sections of Proposition~\ref{prop:geometry:cone:conics}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[->,gray] (-1.7,0)--(1.7,0) node[right] {arm coordinate};
\draw[->,gray] (0,-1.7)--(0,1.7) node[above] {$t$};
\draw[thick] (-1.3,-1.3)--(1.3,1.3);
\draw[thick] (-1.3,1.3)--(1.3,-1.3);
\fill (1,1) circle (1.8pt) node[above right] {$x$};
\fill (-1,-1) circle (1.8pt) node[below left] {$-x$};
\node[draw,rounded corners,align=center] (z) at (5.2,0)
 {$z=x^2=(-x)^2$\\$z\in F_{\rm arm}\setminus\{0_V\}$};
\draw[->,thick] (1.05,1) to[bend left=12] (z.north west);
\draw[->,thick] (-.95,-1) to[bend right=12] (z.south west);
\end{tikzpicture}

\caption{Two opposite nonzero cone inputs have the same
raw square. The sign of the anchor coordinate restores the input.}
\label{fig:geometry:cone:fibre}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1.08cm,y=1.12cm]
\definecolor{SASevenCurve}{RGB}{21,94,117}
\foreach \xx/\yy/\name in {0/0/Circle,7.1/0/Ellipse,0/-4/Parabola,7.1/-4/Hyperbola}{
 \begin{scope}[shift={(\xx,\yy)}]
  \draw[gray!32] (-3,-1.55) rectangle (3,1.55);
  \draw[->,gray!72] (-3,0)--(3,0) node[right] {$z$};
  \draw[->,gray!72] (0,-1.55)--(0,1.55) node[above right] {$w$};
  \node[below] at (0,-1.62) {\name};
 \end{scope}
}
\draw[SASevenCurve,thick,domain=0:360,samples=91,smooth,variable=\a]
 plot ({cos(\a)},{sin(\a)});
\begin{scope}[shift={(7.1,0)}]
 \draw[SASevenCurve,thick,domain=0:360,samples=91,smooth,variable=\a]
  plot ({2/3+4*cos(\a)/3},{2*sin(\a)/sqrt(3)});
\end{scope}
\begin{scope}[shift={(0,-4)}]
 \draw[SASevenCurve,thick,domain=-1.42:1.42,samples=65,smooth,variable=\a]
  plot ({(\a*\a-1)/2},{\a});
\end{scope}
\begin{scope}[shift={(7.1,-4)}]
 \foreach \sgn in {-1,1}{
 \draw[SASevenCurve,thick,domain=-1.24:1.24,samples=75,smooth,variable=\a]
  plot ({-6/5+\sgn*2*(exp(\a)+exp(-\a))/5},
        {(exp(\a)-exp(-\a))/sqrt(5)});
 }
\end{scope}
\end{tikzpicture}

\caption{Nondegenerate sections of the scalar cone in the same
\((z,w)\) coordinates for \(c=1\). The panels use \(\kappa=0,1/2,1,3/2\),
respectively. Both branches of the hyperbola are shown within
the displayed window; no single-sheet restriction is imposed.}
\label{fig:geometry:cone:sections}
\end{figure}

\subsection{Exact comparison of diagonal and arm signatures}
\label{sec:geometry:diagonal:isometry}

Use the four sum vectors \(d_0,\ldots,d_3\), with products
\hyperref[eq:clock:diag:products]{Eq.~\ref*{eq:clock:diag:products}}.
Their carrier \(V_D=\operatorname{im}\Pi_3\) has the two
signatures of Proposition~\ref{thm:clock:forms:diagonal}.
We specify a linear comparison with \(W_{\rm sig}^{\rm alg}\).

\begin{theorem}[A form isometry and three obstructions]
\label{thm:geometry:diagonal:isometry}
The coefficient-orthonormal diagonal frame is
\begin{equation}
 \begin{aligned}
 v_0^{\rm diag}&=(d_0-d_2)/\sqrt6,&
 v_1^{\rm diag}&=(d_0+d_2)/\sqrt6,\\
 v_2^{\rm diag}&=(d_1+d_3)/\sqrt6,&
 v_3^{\rm diag}&=(d_1-d_3)/\sqrt6 .
 \end{aligned}
 \label{eq:geometry:diagonal:frame}
\end{equation}
The matrices of \(q_-\) and \(q_+\) in this frame are,
respectively, \(\operatorname{diag}(3,-1,-1,-5)\) and
\(\operatorname{diag}(-1,3,3,-1)\).
Define the specified map \(T_{\rm geom}:W_{\rm sig}^{\rm alg}
\to V_D\) by
\begin{equation}
\begin{gathered}
 (e_{16},e_1,e_2,e_3)\xmapsto{T_{\rm geom}}
 (v_0^{\rm diag}/\sqrt3,v_1^{\rm diag},
 v_2^{\rm diag},v_3^{\rm diag}/\sqrt5),\\
 q_-(T_{\rm geom}x)=q_0^{\rm sq}(x).
\end{gathered}
\label{eq:geometry:diagonal:isometry}
\end{equation}
No invertible comparison between these carriers can preserve
both signed forms simultaneously, or intertwine their
one-tick clock actions. No injective raw algebra homomorphism
on the closed five-dimensional carrier \(C_{\rm anc}\oplus F_{\rm arm}\)
sends all three arms into \(V_D\). The four-dimensional
signature carrier is not itself closed under the raw product.
Proof:
\hyperref[der:geometry:diagonal:forms]{restricted forms (Eq.~\ref*{der:geometry:diagonal:forms})};
\hyperref[der:geometry:diagonal:congruence]{congruence (Eq.~\ref*{der:geometry:diagonal:congruence})};
\hyperref[der:geometry:diagonal:two-forms]{joint obstruction (Eq.~\ref*{der:geometry:diagonal:two-forms})};
\hyperref[der:geometry:diagonal:clock]{clock action (Eq.~\ref*{der:geometry:diagonal:clock})};
\hyperref[der:geometry:diagonal:raw]{raw obstruction (Eq.~\ref*{der:geometry:diagonal:raw})}.
\end{theorem}

\begin{proposition}[A scalar null condition is not preserved by one tick]
\label{prop:geometry:diagonal:cone}
For \(x=e_{16}+e_3\),
\begin{equation}
 q_-(T_{\rm geom}x)=0,\qquad
 q_-(UT_{\rm geom}x)=-16/15.
 \label{eq:geometry:diagonal:leak}
\end{equation}
Two ticks preserve \(q_-\) on the diagonal carrier.
Thus matching signatures does not transfer the full
clock action or its nullity conditions.
Proof:
\hyperref[der:geometry:diagonal:leak]{exact witness (Eq.~\ref*{der:geometry:diagonal:leak})}.
\end{proposition}

\subsection{Root-plane areas and oriented arm volume}
\label{sec:geometry:arm:volume}

The coefficient pairing and ordered arm minors are established
in Section~\ref{FR02_NEW_S016_C0004}. Retain the collective
arm \(n_{\rm arm}=e_1+e_2+e_3\).
For arm elements \(f,g\), write the raw commutator
\([f,g]=fg-gf\).

\begin{proposition}[Root-plane oriented area from an anchor return]
\label{prop:geometry:root:area}
The balanced arm plane has the ordered basis
\(u=e_1-e_2,\ v=e_2-e_3\), with Gram matrix
\(\begin{pmatrix}2&-1\\-1&2\end{pmatrix}\).
It has the classical \(A_2\) simple-root geometry,
on this carrier rather than the distinct clock-reader
kernel of Theorem~\ref{thm:clock:26:lattice}.
For \(f=au+bv,\ g=cu+dv\),
\begin{equation}
 [f,g]e_{16}=6(ad-bc)e_0,\qquad
 {\rm Area}(0,f,g)=\frac{\sqrt3}{2}|ad-bc|.
 \label{eq:geometry:root:area}
\end{equation}
The orientation is that of \(u,v\). Outside the balanced
plane one raw commutator is not the full exterior record.
Proof:
\hyperref[der:geometry:root:gram]{root Gram (Eq.~\ref*{der:geometry:root:gram})};
\hyperref[der:geometry:root:comm]{signed return (Eq.~\ref*{der:geometry:root:comm})};
\hyperref[der:geometry:root:area]{area (Eq.~\ref*{der:geometry:root:area})}.
\end{proposition}

\begin{theorem}[An alternating volume reading directly in the algebra]
\label{thm:geometry:arm:volume}
For arbitrary \(f,g,h\in F_{\rm arm}\),
\begin{equation}
 \boxed{-\frac16\sum_{\rm cyc}
       (fn_{\rm arm})([g,h]e_{16})
       =\det[\mathbf f,\mathbf g,\mathbf h]e_0 .}
 \label{eq:geometry:arm:volume}
\end{equation}
The sum is over \((f,g,h),(g,h,f),(h,f,g)\);
all parentheses are retained.
The determinant uses the original ordered arm basis.
Its absolute value divided by six is the ordinary volume
of the tetrahedron with specified vertices \(0,f,g,h\).
Proof:
\hyperref[der:geometry:volume:axial]{axial returns (Eq.~\ref*{der:geometry:volume:axial})};
\hyperref[der:geometry:volume:cyclic]{cyclic expression (Eq.~\ref*{der:geometry:volume:cyclic})};
\hyperref[der:geometry:volume:alternating]{alternation (Eq.~\ref*{der:geometry:volume:alternating})};
\hyperref[der:geometry:volume:basis]{normalization (Eq.~\ref*{der:geometry:volume:basis})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:geometry:triple-product}
\textbf{Scalar triple product}\par
The ordered arm expression realizes the oriented coefficient
determinant. For the specified three-column example in
\hyperref[der:geometry:volume:height]{Eq.~\ref*{der:geometry:volume:height}}, the determinant is \(hpq\).
It vanishes at \(h=0\) even when the two in-plane vectors
have nonzero area. This is an oriented parallelepiped volume;
it takes a factor \(1/6\) for the corresponding tetrahedron.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:geometry:arm:volume]{the result}.
\textit{Derivation: }\hyperref[der:geometry:volume:axial]{Eq.~\ref*{der:geometry:volume:axial}};
\hyperref[der:geometry:volume:alternating]{Eq.~\ref*{der:geometry:volume:alternating}};
\hyperref[der:geometry:volume:basis]{Eq.~\ref*{der:geometry:volume:basis}}.
\end{equationcard}

\begin{equationcard}
\phantomsection\label{card:geometry:arm-a2}
\textbf{Simple roots of \(A_2\) and their Gram area}\par
The two arm differences have the classical \(A_2\) Gram
matrix. The Gram determinant measures unsigned area, while the
raw anchor return retains orientation. This applies the earlier
\hyperref[card:algebra:lagrange-arm]{arm Lagrange identity}
on a plane distinct from the clock-reader kernel.
\par\smallskip\noindent
\textit{Statement: }\hyperref[prop:geometry:root:area]{the result}.
\textit{Derivation: }\hyperref[der:geometry:root:gram]{Eq.~\ref*{der:geometry:root:gram}};
\hyperref[der:geometry:root:comm]{Eq.~\ref*{der:geometry:root:comm}};
\hyperref[der:geometry:root:area]{Eq.~\ref*{der:geometry:root:area}}.
\end{equationcard}

\subsection{The four signed lanes as distinct coefficient geometries}
\label{sec:geometry:lanes}

Retain \(e_{16}^2=e_0\), the four marked diagonal groups and
the ordered channel law of Definition~\ref{def:clock:channels:four}.
For \(c\in\{0,1,2,3\}\), define \(A_c^{\rm lane}\) on the
original rim by its \((r,s)\) entry: it is \(\sigma([s-r]_{12})\)
for distinct admitted pairs of channel \(c\), and zero otherwise.
The anchor output \(a_c\) is retained separately; the negative
self-square is not an additional lane. These signed ordered
matrices are not the positive channel difference Laplacians of
Theorem~\ref{thm:clock:average:channels}.

\begin{theorem}[Exact signed-lane geometry]
\label{thm:geometry:lanes}
The four matrices satisfy
\begin{equation}
 \begin{aligned}
 (A_c^{\rm lane})^{\mathsf T}&=(-1)^c A_c^{\rm lane},&
 U^{\mathsf T}A_c^{\rm lane}U&=A_{[c+2]_4}^{\rm lane},\\
 B_+&=-I_R+\sum_{c=0}^3 A_c^{\rm lane},&
 B_-&=-I_R+A_0^{\rm lane}+A_1^{\rm lane}
                 -A_2^{\rm lane}-A_3^{\rm lane}.
 \end{aligned}
 \label{eq:geometry:lanes:decomposition}
\end{equation}
The even matrices are symmetric, of rank twelve and inertia
\((5,7,0)\). Each has spectrum
\begin{equation}
 2\ (3),\quad 1\ (2),\quad -1\ (6),\quad -2\ (1).
 \label{eq:geometry:lanes:even}
\end{equation}
Parentheses here denote multiplicities.
Each odd matrix is skew-symmetric with
\begin{equation}
 (A_c^{\rm lane})^2=-3(I_R-\Pi_3),\qquad
 \ker A_c^{\rm lane}=V_D,\qquad
 \operatorname{rank}A_c^{\rm lane}=8
 \quad(c=1,3).
 \label{eq:geometry:lanes:odd}
\end{equation}
Its symmetric quadratic form is identically zero, but its
alternating bilinear form is nondegenerate on \(K_D=\ker\Pi_3\), the diagonal contrast carrier
of Theorem~\ref{thm:clock:25:complex}.
The normalized operator \(A_c^{\rm lane}/\sqrt3\) squares
to minus the identity on \(K_D\), not on the entire rim.
Proof:
\hyperref[der:geometry:lanes:sum]{ordered reconstruction (Eq.~\ref*{der:geometry:lanes:sum})};
\hyperref[der:geometry:lanes:blocks]{marked blocks (Eq.~\ref*{der:geometry:lanes:blocks})};
\hyperref[der:geometry:lanes:even]{even spectrum (Eq.~\ref*{der:geometry:lanes:even})};
\hyperref[der:geometry:lanes:odd]{odd square (Eq.~\ref*{der:geometry:lanes:odd})};
\hyperref[der:geometry:lanes:kernel]{kernel (Eq.~\ref*{der:geometry:lanes:kernel})}.
\end{theorem}

The scalar-square geometry sees the two even lanes and the
negative diagonal squares. An ordered bilinear record also
retains the two odd lanes. A vanishing quadratic reading must
therefore not be used to delete either alternating carrier.
The four raw channels and their two-by-two clock exchange
are retained; no forbidden binary entry is changed.

Figure~\ref{fig:geometry:lanes} compares the ordered ranks with the square forms; a zero square form is not a zero ordered lane.

\begin{figure}[htbp]
\centering
\begin{tabular}{c c c c}
\toprule
Lane & Raw coefficient matrix & Ordered rank & Square form\\
\midrule
0 & symmetric & 12 & inertia $(5,7,0)$\\
1 & skew-symmetric & 8 & zero\\
2 & symmetric & 12 & inertia $(5,7,0)$\\
3 & skew-symmetric & 8 & zero\\
\bottomrule
\end{tabular}
\par\smallskip
\(\displaystyle U:\quad 0\longleftrightarrow 2,\qquad
1\longleftrightarrow3.\)

\caption{The four ordered lanes and the difference between
symmetric square geometry and the alternating bilinear record.}
\label{fig:geometry:lanes}
\end{figure}

\subsection{The common signed weight condition for mediated null returns}
\label{sec:geometry:routes}

Use the two distinct bracketed readers
\(\mathcal W,\mathcal B_{\rm GC1}\) of
Definition~\ref{FR02_NEW_S013_C0010}.
For each ordered forbidden displacement \(d=5,6,7\), keep
the six allowed intermediate offsets in the original
increasing offset order of Table~\ref{FR02_NEW_S013_T001}.
Assign the same six real weights \(\rho_1,\ldots,\rho_6\)
to the corresponding terms of both readers.
The resulting sums are denoted \(\mathcal W_\rho\) and
\(\mathcal B_{{\rm GC1},\rho}\).
These are explicitly selected linear combinations of
the separate raw evaluations, not new binary products
or an assertion about every weighted response.

\begin{theorem}[Common condition for the named null lines]
\label{thm:geometry:routes:null}
At either directed fifth window \(d=5,7\),
\begin{equation}
 \begin{gathered}
 \mathcal W_\rho\in\mathbb Rp_+
 \quad\Longleftrightarrow\quad
 \mathcal B_{{\rm GC1},\rho}\in\mathbb Rp_-\\
 \Longleftrightarrow\quad
 \rho_1-\rho_2+\rho_3-\rho_4+\rho_5-\rho_6=0 .
 \end{gathered}
 \label{eq:geometry:routes:balance}
\end{equation}
This is a codimension-one weight condition, valid at
each source parity. For \(d=5\), if all weights are
strictly positive and the condition holds, the two
returns cannot both be zero. Their signed line amplitudes
need not equal the unweighted ones. For \(d=7\), retaining
the exact zero of the unweighted GC1 return requires the
additional equality \(\rho_4=\rho_5\).

At \(d=6\), the paired return equals
\((\sum_i\rho_i)e_{16}\), and is not anchor-null for
strictly positive weights. The GC1 return belongs to
the positive null line exactly when
\begin{equation}
 \rho_1-\rho_2+\rho_6=\rho_3+\rho_4-\rho_5 .
 \label{eq:geometry:routes:six}
\end{equation}
Proof:
\hyperref[der:geometry:routes:five]{forward fifth window (Eq.~\ref*{der:geometry:routes:five})};
\hyperref[der:geometry:routes:seven]{reverse fifth window (Eq.~\ref*{der:geometry:routes:seven})};
\hyperref[der:geometry:routes:condition]{shared character (Eq.~\ref*{der:geometry:routes:condition})};
\hyperref[der:geometry:routes:nonzero]{nonzero and zero conditions (Eq.~\ref*{der:geometry:routes:nonzero})};
\hyperref[der:geometry:routes:six]{antipodal return (Eq.~\ref*{der:geometry:routes:six})}.
\end{theorem}

Anchor nullity is defined by \(q_{\rm anc}=\chi_+\chi_-\),
not by a full zero square. Equation~\ref{eq:geometry:routes:balance}
preserves the \emph{specified} lines, including zero, and is
stronger than merely requiring some anchor-null line for
each return. It does not guarantee sign or state recovery.
A weight assignment with \(\rho_1=2\) and all other weights
one violates the two specified lines. In all cases the
direct binary products at windows five and six remain zero.
The weights of a particular response must first be shown
to fit the shared ordered weight record before applying
this theorem.

\begin{proposition}[All simultaneous anchor-null returns for positive shared weights]
\label{prop:geometry:routes:all-null}
Require all six shared weights to be strictly positive.
For \(d=5\), both weighted returns are anchor-null
if and only if Eq.~\ref{eq:geometry:routes:balance} holds.
For \(d=7\) there is precisely one additional branch:
\begin{equation}
 \rho_1=\rho_5+\rho_6,\qquad
 \rho_2=\rho_3+\rho_4 .
 \label{eq:geometry:routes:swapped}
\end{equation}
Thus at \(d=7\) simultaneous anchor nullity is equivalent
to the balance condition or these two equalities. If
the balance condition fails on the additional branch,
the nonzero returns belong to \(\mathbb Rp_-\) and
\(\mathbb Rp_+\), respectively, rather than the assigned
lines of Theorem~\ref{thm:geometry:routes:null}.
For example, the ordered positive weights \((3,2,1,1,2,1)\)
give \(\mathcal W_\rho=2p_-\) and
\(\mathcal B_{{\rm GC1},\rho}=2p_+\) at either source parity
in the reverse fifth window.
Proof:
\hyperref[der:geometry:routes:all-null]{nullity factorization (Eq.~\ref*{der:geometry:routes:all-null})};
\hyperref[der:geometry:routes:swapped]{branch equations (Eq.~\ref*{der:geometry:routes:swapped})};
\hyperref[der:geometry:routes:swap-witness]{positive witness (Eq.~\ref*{der:geometry:routes:swap-witness})}.
\end{proposition}

\subsection{Spectral quadratic records and a necessary slice contrast}
\label{sec:geometry:moments}

Retain \(V_2=U^2+U^{-2}\), the existing parity projectors
\(P_{\rm even},P_{\rm odd}\), and the four spectral values
\(-2,-1,1,2\) established in
\hyperref[der:geometry:pencil:parity]{Eq.~\ref*{der:geometry:pencil:parity}}.
The coefficient pairing is available from polarization
of the raw norm identity
\hyperref[eq:clock:forms:norm]{Eq.~\ref*{eq:clock:forms:norm}}.
The following are squared coefficient norms, not
state amplitudes or a new decomposition of the algebra.

\begin{theorem}[Exact eight-moment recovery]
\label{thm:geometry:moments}
For either \(\mathsf P\in\{P_{\rm even},P_{\rm odd}\}\)
define four moments, with \(j=0,1,2,3\), by
\begin{equation}
 m_{\mathsf P,j}^{\rm geom}(x)
 =\langle x,\mathsf P V_2^j x\rangle_R.
 \label{eq:geometry:moments:reads}
\end{equation}
Let \(\nu_{\mathsf P,\xi}^{\rm geom}(x)\) denote the
squared coefficient norm in the common parity and
\(V_2\)-eigenvalue \(\xi\) subspace.
The four moments for each parity recover these four
nonnegative numbers exactly:
\begin{equation}
 \begin{pmatrix}m_{\mathsf P,0}^{\rm geom}\\
 m_{\mathsf P,1}^{\rm geom}\\m_{\mathsf P,2}^{\rm geom}\\
 m_{\mathsf P,3}^{\rm geom}\end{pmatrix}
 =
 \begin{pmatrix}1&1&1&1\\-2&-1&1&2\\4&1&1&4\\
 -8&-1&1&8\end{pmatrix}
 \begin{pmatrix}\nu_{\mathsf P,-2}^{\rm geom}\\
 \nu_{\mathsf P,-1}^{\rm geom}\\
 \nu_{\mathsf P,1}^{\rm geom}\\
 \nu_{\mathsf P,2}^{\rm geom}\end{pmatrix},
 \qquad\det=72 .
 \label{eq:geometry:moments:system}
\end{equation}
They determine every quadratic-pencil value on the rim,
by the joint block table of Theorem~\ref{thm:geometry:pencil}.
Proof:
\hyperref[der:geometry:moments:projectors]{spectral projectors (Eq.~\ref*{der:geometry:moments:projectors})};
\hyperref[der:geometry:moments:decomposition]{moment system (Eq.~\ref*{der:geometry:moments:decomposition})};
\hyperref[der:geometry:moments:inverse]{inverse (Eq.~\ref*{der:geometry:moments:inverse})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:geometry:moment-vandermonde}
\textbf{Vandermonde determinant and moment recovery}\par
The classical formula already used in
Theorem~\ref{thm:lambda:readouts:pointer} yields determinant
\(72\) at four distinct clock nodes on each parity. The inverse
recovers eight squared norms, not the original signed vector.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:geometry:moments]{the result}.
\textit{Derivation: }\hyperref[der:geometry:moments:decomposition]{Eq.~\ref*{der:geometry:moments:decomposition}};
\hyperref[der:geometry:moments:inverse]{Eq.~\ref*{der:geometry:moments:inverse}}.
\end{equationcard}

\begin{proposition}[One further scalar distinguishes the three slice norms]
\label{prop:geometry:moments:slices}
The eight moments alone cannot distinguish
\(\mathcal S_+^{\rm clk}\) and \(\mathcal S_-^{\rm clk}\).
The further signed scalar
\begin{equation}
 m^{\rm slice}(x)=\langle x,J_4x\rangle_R
 =\|P_{\mathcal S+}x\|^2-\|P_{\mathcal S-}x\|^2
 \label{eq:geometry:moments:slice}
\end{equation}
suffices, together with the eight moments, to recover all
three slice norms. It is essential for this stated
eight-moment record: the inputs
\(e_4+e_7+e_{10}+e_{13}\) and \(e_4-e_7+e_{10}-e_{13}\)
have the same eight moments but opposite slice contrast.
Proof:
\hyperref[der:geometry:moments:half]{half-period norms (Eq.~\ref*{der:geometry:moments:half})};
\hyperref[der:geometry:moments:slices]{three norm reconstruction (Eq.~\ref*{der:geometry:moments:slices})};
\hyperref[der:geometry:moments:collision]{collision (Eq.~\ref*{der:geometry:moments:collision})}.
\end{proposition}

\paragraph{Ordered-record boundary.}
Quadratic moments identify \(x\) and \(-x\).
They are not an inverse of the original signed linear
record. In particular the ordered completion
\(\mathcal R_{\rm alt}\) of
Theorem~\ref{thm:bridges:diagonal:completion} retains
the alternating scalar \(h^{\mathsf T}x\).
Its specified reduced eleven-row reading cannot be
replaced by the first eleven rows of \(-K_{\rm pd}\).
Nor can the alternating row be replaced by the uniform
row: even equal rank does not repair that loss.
Proof:
\hyperref[der:geometry:moments:selection]{ordered selection witness (Eq.~\ref*{der:geometry:moments:selection})}.
The descent under the source-fixed response requires the
kernel condition of Theorem~\ref{thm:bridges:common:closure};
it does not follow from matrix size.

\subsection{Separate Lambda action and the failure of fixed-cone preservation}
\label{sec:geometry:lambda}

Use the established ladder restriction
\(\beta_\Lambda=\varphi^{1/16}>1\),
\(W_{\rm addr}e_{4+r}=w_re_{4+r}\),
\(w_r=\beta_\Lambda^{4+r}\), from
\hyperref[der:lambda:rim:weights]{Eq.~\ref*{der:lambda:rim:weights}}.
This is the separate coefficient action of the ladder,
not the use of positive weights in a response or a
simultaneous change of frame. The pencil is the one
defined in Theorem~\ref{thm:geometry:pencil} restricted
to the unchanged twelve-dimensional rim.

\begin{theorem}[Every nonzero fixed pencil cone fails]
\label{thm:geometry:lambda:cone}
For every real \((s,t)\ne(0,0)\), there is a rim vector
\(x\) with
\begin{equation}
 q^{\rm pen}_{s,t}(x)=0,\qquad
 q^{\rm pen}_{s,t}(W_{\rm addr}x)\ne0.
 \label{eq:geometry:lambda:cone}
\end{equation}
Two explicit vectors suffice for the entire parameter
family, including its degenerate forms:
\begin{equation}
\begin{array}{c|c|l}
 \text{parameters}&x&q^{\rm pen}_{s,t}(W_{\rm addr}x)\\\hline
 s+t\ne0&e_4+e_8&-(s+t)(w_0-w_4)^2\\
 s+t=0&e_4+e_6-e_{14}&4s w_0(w_2-w_{10})
\end{array}
\label{eq:geometry:lambda:witnesses}
\end{equation}
In the first row the original full raw square itself is
zero and the new full square is nonzero.
Proof:
\hyperref[der:geometry:lambda:pair]{same-channel pair (Eq.~\ref*{der:geometry:lambda:pair})};
\hyperref[der:geometry:lambda:difference]{anchor-difference witness (Eq.~\ref*{der:geometry:lambda:difference})};
\hyperref[der:geometry:lambda:nonzero]{strict weight separation (Eq.~\ref*{der:geometry:lambda:nonzero})}.
\end{theorem}

\begin{proposition}[Moving-frame values are a different comparison]
\label{prop:geometry:lambda:frame}
For any fixed symmetric rim matrix \(H_{\rm met}\), the simultaneous
replacement \(x\mapsto W_{\rm addr}x\) and
\(H_{\rm met}\mapsto W_{\rm addr}^{-\mathsf T}H_{\rm met}W_{\rm addr}^{-1}\)
preserves its quadratic value. Under the jointly transported
clock \(\widehat U_\Lambda\) of the earlier ladder theorem,
the preservation condition is precisely the old condition
\(U^{\mathsf T}H_{\rm met}U=H_{\rm met}\).
Thus the previous fixed-cone obstruction does not rule
out this coordinate transport.
Proof:
\hyperref[der:geometry:lambda:frame]{congruence and transported defect (Eq.~\ref*{der:geometry:lambda:frame})}.
\end{proposition}
The separate ladder action is neither a raw automorphism
nor a consequence of the chosen conductance response.
The classification above is for this declared pencil, not
for all nonlinear functions or other carrier geometries.

\subsection{Exact fixed-cone obstruction for the source-aligned response}
\label{sec:geometry:damping:cone}

Use \(e_{16}^2=e_0\), the fixed ordered product, and the
\(48\) conductances of Definition~\ref{def:damping:source:weight}.
Set \(D=\Delta_{\rm MSD}\) in this subsection.
The chosen dimensionless comparison
\(S_D(u)=\exp(-uD)\), \(u\geq0\), is precisely that of
Proposition~\ref{prop:damping:comparison:semigroup}.
No new evolution rule is introduced.

\begin{theorem}[No nonzero member of the signed pencil has a preserved fixed cone]
\label{thm:geometry:damping:cone}
On the rim, for every \((s,t)\ne(0,0)\), take
\(x=e_4+e_8\), \(y=e_5+e_7\). Then
\begin{equation}
 x^2=y^2=0_V,\qquad
 \left.\frac{d}{du}q^{\rm pen}_{s,t}(S_D(u)z)
 \right|_{u=0}\ne0
 \quad\text{for some }z\in\{x,y\}.
 \label{eq:geometry:damping:cone}
\end{equation}
Both inputs belong to every fixed pencil zero locus.
The two rows of tangent values for the separate signed
forms are linearly independent for every
\(\gamma_\Lambda>1\) with the prescribed exponent profile,
hence in particular for the fixed source value.
The conclusion includes degenerate members of the pencil.
For sufficiently small positive \(u\) the selected witness
leaves the zero locus. It does not assert that every
individual null vector leaves it.
Proof:
\hyperref[der:geometry:damping:tangent]{tangent rule (Eq.~\ref*{der:geometry:damping:tangent})};
\hyperref[der:geometry:damping:rows]{exact two rows (Eq.~\ref*{der:geometry:damping:rows})};
\hyperref[der:geometry:damping:ratios]{strict ratios (Eq.~\ref*{der:geometry:damping:ratios})};
\hyperref[der:geometry:damping:det]{nonzero determinant (Eq.~\ref*{der:geometry:damping:det})}.
\end{theorem}

The fixed-cone obstruction differs from the direct ladder
action in Theorem~\ref{thm:geometry:lambda:cone}.
It uses the positive source-aligned response with all four
admitted windows, not a uniform-coefficient replacement.
In particular the two-row determinant of
\hyperref[der:geometry:damping:det]{Eq.~\ref*{der:geometry:damping:det}}
vanishes at the uniform comparison value
\(\gamma_\Lambda=1\); that comparison does not certify
the same two-witness argument.
The forbidden binary windows remain zero.

\begin{proposition}[Persistent square-nullity under the selected block comparison]
\label{prop:geometry:damping:persistent}
Extend the already selected \(S_D(u)\) by the identity
on the anchor and arms. For \(x=ap_++bp_-+f+y\),
with \(f\in F_{\rm arm}\), \(y\in R_{\rm addr}\), first
apply this block comparison and then \(U^k\).
The full square vanishes for all integer \(k\) and all
\(u\) in some interval \([0,\varepsilon)\), \(\varepsilon>0\),
if and only if
\begin{equation}
 a=0,\qquad y\in\mathbb R\mathbf1,\qquad
 \|f\|^2=3\|y\|^2,\qquad b^2=4\|y\|^2 .
 \label{eq:geometry:damping:persistent}
\end{equation}
Here the uniform coefficient column is identified with
the sum of the twelve original rim basis elements.
These states are fixed by this block comparison, and
the clock preserves their square-zero property.
For the separate ladder action extended by the same
identity on anchor and arms, no nonzero persistent
square-zero state has a persistent square-zero image.
Proof:
\hyperref[der:geometry:damping:persistent-norm]{norm necessity (Eq.~\ref*{der:geometry:damping:persistent-norm})};
\hyperref[der:geometry:damping:persistent-uniform]{uniform classification (Eq.~\ref*{der:geometry:damping:persistent-uniform})};
\hyperref[der:geometry:damping:persistent-lambda]{separate ladder exclusion (Eq.~\ref*{der:geometry:damping:persistent-lambda})}.
\end{proposition}
This is a statement about two expressly declared block
comparisons, not a selection of an order of physical
operations or a new time parameter.

\subsection{Common fixed cones, invariant values and moving frames}
\label{sec:geometry:fixed:cones}
Keep the fixed clock \(U\), the specified positive
\(D=\Delta_{\rm MSD}\), and the selected dimensionless
comparison \(S_D(u)\).
The fixed-frame self-adjointness classification of
Theorem~\ref{thm:bridges:compatible:forms} concerns
\(D^{\mathsf T}H_{\rm met}=H_{\rm met}D\);
it is not a preservation-of-values assertion for
\(S_D(u)\).

\begin{theorem}[No nondegenerate indefinite common fixed cone]
\label{thm:geometry:fixed:cones}
Let \(H_{\rm met}\) be any nondegenerate real symmetric
indefinite form on the entire real rim.
Its zero locus cannot be invariant under both \(U\)
and all \(S_D(u)\) for sufficiently small \(u\geq0\).
In particular this exclusion is not restricted to the
signed pencil. It holds for the fixed source weights.
Proof:
\hyperref[der:geometry:fixed:rigidity]{quadratic cone rigidity (Eq.~\ref*{der:geometry:fixed:rigidity})};
\hyperref[der:geometry:fixed:scale]{necessary scale equations (Eq.~\ref*{der:geometry:fixed:scale})};
\hyperref[der:geometry:fixed:lines]{uniform and alternating lines (Eq.~\ref*{der:geometry:fixed:lines})};
\hyperref[der:geometry:fixed:contradiction]{both sign cases (Eq.~\ref*{der:geometry:fixed:contradiction})}.
\end{theorem}

\begin{proposition}[All exactly invariant quadratic values]
\label{prop:geometry:fixed:values}
For any real symmetric \(H_{\rm met}\), not necessarily
nondegenerate, the complete fixed-value classification is
\begin{equation}
 S_D(u)^{\mathsf T}H_{\rm met}S_D(u)=H_{\rm met}
 \ \text{for all }u\geq0
 \quad\Longleftrightarrow\quad
 H_{\rm met}=aE,\quad a\in\mathbb R,
 \label{eq:geometry:fixed:values}
\end{equation}
where \(E=\mathbf1\mathbf1^{\mathsf T}/12\) is the existing
uniform projector. These forms also preserve values under
\(U\). Self-adjointness of the response permits the larger
two-parameter family in Theorem~\ref{thm:bridges:compatible:forms};
exact invariance does not.
Proof:
\hyperref[der:geometry:fixed:values]{spectral coefficient criterion (Eq.~\ref*{der:geometry:fixed:values})}.
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:geometry:lyapunov}
\textbf{Lyapunov equation for a fixed quadratic value}\par
Differentiation gives \(DH_{\rm met}+H_{\rm met}D=0\)
for exact value preservation. Cone preservation instead allows a
scale term, \(DH_{\rm met}+H_{\rm met}D=\kappa H_{\rm met}\).
For the specified response, only multiples of the uniform
projector preserve the quadratic value. The argument uses neither
a stability claim nor a positive-definiteness assumption on \(H_{\rm met}\).
\par\smallskip\noindent
\textit{Statement: }\hyperref[prop:geometry:fixed:values]{the result}.
\textit{Derivation: }\hyperref[der:geometry:fixed:scale]{Eq.~\ref*{der:geometry:fixed:scale}};
\hyperref[der:geometry:fixed:values]{Eq.~\ref*{der:geometry:fixed:values}}.
\end{equationcard}

Simultaneous transport of a form and its arguments remains
valid by \hyperref[der:geometry:lambda:frame]{Eq.~\ref*{der:geometry:lambda:frame}}
and Theorem~\ref{thm:damping:frames:similarity}.
It neither repairs a fixed-cone counterexample nor selects
a unique form. The restriction to the real rim matters:
no exclusion of every possible form on another carrier
is asserted. The zero cone of a positive definite form
consists only of zero and is not the indefinite case.

\subsection{An algebraic curvature tensor from the correctly ordered associator}
\label{sec:geometry:curvature:algebraic}

Use the original nonanchor carrier \(W_{15}\), with
\(\mathcal S_+\) the symmetric polarization of the
positive anchor reading from Section~\ref{FR02_NEW_S011}.
Its matrix \(S_+^{\rm mat}\) has the established inertia
\((2,13,0)\) and is nondegenerate
(Theorem~\ref{FR02_NEW_S011_C0005}).
The anchor acts on \(W_{15}\) through \(\chi_+\).
The ordered associator remains
\(\operatorname{As}_\mu(x,y,z)=(xy)z-x(yz)\).

\begin{theorem}[Alternation of the correct slots]
\label{thm:geometry:curvature:algebraic}
For \(u,v,w\in W_{15}\), the directly derived map
\begin{equation}
 \boxed{\begin{aligned}
 R_{\rm alg}(u,v)w
 &=-\tfrac12\big(\operatorname{As}_\mu(u,w,v)
                  -\operatorname{As}_\mu(v,w,u)\big)\\
 &=\mathcal S_+(v,w)u-\mathcal S_+(u,w)v
 \end{aligned}}
 \label{eq:geometry:curvature:alternating}
\end{equation}
is alternating in \(u,v\). The covariant form
\(\mathscr R_{\rm alg}(u,v,w,z)
=\mathcal S_+(R_{\rm alg}(u,v)w,z)\)
has both pair antisymmetries, pair interchange symmetry,
and the first algebraic Bianchi identity.
The endomorphisms \(R_{\rm alg}(u,v)\) span precisely
the \(105\)-dimensional space of endomorphisms
skew-adjoint for \(\mathcal S_+\).
The algebraic trace contractions and plane ratio are
\begin{equation}
 \operatorname{Ric}_{\rm alg}=14\,\mathcal S_+,\qquad
 \operatorname{scal}_{\rm alg}=210,\qquad
 \frac{\mathcal S_+(R_{\rm alg}(u,v)v,u)}
 {\mathcal S_+(u,u)\mathcal S_+(v,v)-\mathcal S_+(u,v)^2}=1
 \label{eq:geometry:curvature:contractions}
\end{equation}
on every nondegenerate two-plane for the ratio.
Proof:
\hyperref[der:geometry:curvature:assoc]{anchor-factor associator (Eq.~\ref*{der:geometry:curvature:assoc})};
\hyperref[der:geometry:curvature:slots]{slot alternation (Eq.~\ref*{der:geometry:curvature:slots})};
\hyperref[der:geometry:curvature:tensor]{covariant tensor (Eq.~\ref*{der:geometry:curvature:tensor})};
\hyperref[der:geometry:curvature:bianchi]{cyclic identity (Eq.~\ref*{der:geometry:curvature:bianchi})};
\hyperref[der:geometry:curvature:exterior]{exterior isomorphism (Eq.~\ref*{der:geometry:curvature:exterior})};
\hyperref[der:geometry:curvature:trace]{trace contractions (Eq.~\ref*{der:geometry:curvature:trace})};
\hyperref[der:geometry:curvature:ratio]{nondegenerate plane ratio (Eq.~\ref*{der:geometry:curvature:ratio})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:geometry:spaceform}
\textbf{Algebraic space-form curvature and the Bianchi identity}\par
The classical tensor \(R(u,v)w=g(v,w)u-g(u,w)v\)
is obtained by alternating the correct slots of the raw
associator for the indefinite form on \(W_{15}\). The
Bianchi identity and contractions are algebraic, not
differential identities for a physical connection.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:geometry:curvature:algebraic]{the result}.
\textit{Derivation: }\hyperref[der:geometry:curvature:slots]{Eq.~\ref*{der:geometry:curvature:slots}};
\hyperref[der:geometry:curvature:bianchi]{Eq.~\ref*{der:geometry:curvature:bianchi}};
\hyperref[der:geometry:curvature:trace]{Eq.~\ref*{der:geometry:curvature:trace}};
\hyperref[der:geometry:curvature:ratio]{Eq.~\ref*{der:geometry:curvature:ratio}}.
\end{equationcard}

\begin{proposition}[Rejected slot order and distinct operator defect]
\label{prop:geometry:curvature:distinction}
The alternative slot order
\(-(\operatorname{As}_\mu(u,v,w)
-\operatorname{As}_\mu(w,v,u))/2\)
is not alternating in its first two inputs.
The left-operator defect \(-\mathcal D_\mu(u,v)w\)
is also not the tensor in Eq.~\ref{eq:geometry:curvature:alternating}.
Exact counterexamples occur already on the arm basis:
\begin{equation}
 R_{\rm alg}(e_1,e_1)e_2=0_V,\qquad
 R_{\rm alg}(e_1,e_2)e_1=e_2,\qquad
 -\mathcal D_\mu(e_1,e_2)e_1=-3e_1+e_2.
 \label{eq:geometry:curvature:distinction}
\end{equation}
Proof:
\hyperref[der:geometry:curvature:reject]{rejected order (Eq.~\ref*{der:geometry:curvature:reject})};
\hyperref[der:geometry:curvature:operator]{operator distinction (Eq.~\ref*{der:geometry:curvature:operator})}.
\end{proposition}

The tensor satisfies the algebraic curvature symmetries.
No connection on a differentiable base, geometric
parallel transport, or differential Bianchi identity
has been selected. In particular a trace contraction
is not an equation of motion.

\subsection{Even-window loop holonomy and its signed graph form}
\label{sec:geometry:loops}

Use the admitted even windows \(d=2,4\) only. The
twelve marked addresses form two connected graphs,
one on each parity, with six vertices and twelve edges
per component. The anchor edge labels are the actual
ordered products, in \(\{e_0,e_{16}\}\).
They equal their reverse labels and are their own inverses
by \(e_{16}^2=e_0\).
This is a discrete group-valued edge record, extending
the local triangle of Section~\ref{FR02_NEW_S013_C0012}.
No two-dimensional faces are inferred from the edges.

\begin{theorem}[Complete loop-label classification on both parity graphs]
\label{thm:geometry:loops:holonomy}
For a closed walk of length \(m\) with successive
allowed even-window edges, its ordered anchor product
equals
\begin{equation}
 H_{\rm loop}=
 \begin{cases}
 e_0,&\text{even address component},\\
 e_{16}^{\,m},&\text{odd address component}.
 \end{cases}
 \label{eq:geometry:loops:holonomy}
\end{equation}
Thus every loop has trivial anchor return in the even
component, while the odd component has a nontrivial
two-element loop image. Each graph has cycle-space
dimension seven. On the odd component, the three-edge
cycles already detect the nontrivial label.
Proof:
\hyperref[der:geometry:loops:edges]{ordered edge signs (Eq.~\ref*{der:geometry:loops:edges})};
\hyperref[der:geometry:loops:telescoping]{closed products (Eq.~\ref*{der:geometry:loops:telescoping})};
\hyperref[der:geometry:loops:cycle]{cycle rank (Eq.~\ref*{der:geometry:loops:cycle})}.
\end{theorem}

\begin{theorem}[Signed loop quadratic forms]
\label{thm:geometry:loops:spectrum}
Use the negative anchor character of the edge label
as a sign \(\sigma_{ij}^{\rm loop}\) on the six marked
coefficient slots of one parity component. Define the
signed graph difference operator by its quadratic form:
\begin{equation}
 x^{\mathsf T}\mathcal L_\chi^{\rm loop}x
 =\sum_{\{i,j\}\ \mathrm{edge}}
    (x_i-\sigma_{ij}^{\rm loop}x_j)^2 .
 \label{eq:geometry:loops:form}
\end{equation}
Its spectra on the two separate components are
\begin{equation}
 \begin{array}{c|c|c}
 &\text{spectrum (multiplicity)}&\operatorname{rank}\\\hline
 \text{even}&0(1),4(3),6(2)&5\\
 \text{odd}&2(2),4(3),8(1)&6
 \end{array}
 \label{eq:geometry:loops:spectrum}
\end{equation}
The even component has an alternating null column;
the odd component has none.
This is a positive semidefinite coefficient form (positive
definite on the odd component) built from signed
edge differences, not the source-fixed MSD operator,
the ordered bilinear channel matrix, or an algebraic
curvature tensor.
Proof:
\hyperref[der:geometry:loops:laplacian]{signed matrix (Eq.~\ref*{der:geometry:loops:laplacian})};
\hyperref[der:geometry:loops:gauge]{two conjugations (Eq.~\ref*{der:geometry:loops:gauge})};
\hyperref[der:geometry:loops:spectrum]{six-cycle modes (Eq.~\ref*{der:geometry:loops:spectrum})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:geometry:signed-graph}
\textbf{Signed graph Laplacian and balance}\par
The classical signed edge-difference form is evaluated on
the two even-window graphs. The raw anchor labels determine
the switching law and distinguish the two spectra although
their unsigned supports agree. This is not the weighted
response operator.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:geometry:loops:spectrum]{the result}.
\textit{Derivation: }\hyperref[der:geometry:loops:laplacian]{Eq.~\ref*{der:geometry:loops:laplacian}};
\hyperref[der:geometry:loops:gauge]{Eq.~\ref*{der:geometry:loops:gauge}};
\hyperref[der:geometry:loops:spectrum]{Eq.~\ref*{der:geometry:loops:spectrum}}.
\end{equationcard}

Figure~\ref{fig:geometry:loops} shows the two graphs with the same unsigned support and different switching classes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.82, font=\small]
\foreach \b/\xx/\ttl in {0/0/Even addresses,1/6/Odd addresses}{
 \begin{scope}[xshift=\xx cm]
 \foreach \i in {0,...,5}{
  \coordinate (p\i) at ({90-60*\i}:2);
 }
 \foreach \i in {0,...,5}{
  \foreach \step in {1,2}{
   \pgfmathtruncatemacro{\j}{mod(\i+\step,6)}
   \pgfmathtruncatemacro{\sgn}{mod(\b+\i+\j,2)}
   \ifnum\sgn=0
     \draw[thick,gray!75!black] (p\i)--(p\j);
   \else
     \draw[thick,dashed,gray!75!black] (p\i)--(p\j);
   \fi
  }
 }
 \foreach \i in {0,...,5}{
  \pgfmathtruncatemacro{\r}{\b+2*\i}
  \node[circle,draw,fill=white,inner sep=2pt] at (p\i) {\(\r\)};
 }
 \node at (0,-2.65) {\ttl};
 \end{scope}
}
\end{tikzpicture}

\caption{The two even-window graphs. Solid and dashed
edges indicate negative-character signs \(+1,-1\),
respectively; every edge shown is admitted. The marked
vertex labels remain distinct.}
\label{fig:geometry:loops}
\end{figure}

The triangle loop label is a group-valued product in
the associative anchor; the raw three-factor associator
instead gives the directed seam of
Theorem~\ref{thm:clock:25:raw}, nonzero on both parities.
Neither is identified with the algebraic tensor of
Theorem~\ref{thm:geometry:curvature:algebraic}.

\subsection{Integrated seam recovery with the weighted windows and channels}
\label{sec:geometry:seam:recovery}

Retain the raw associator seam \(\mathcal A\), its
rank eight, four-dimensional kernel and the three clock slices of
Theorems~\ref{thm:clock:25:kernel} and
\ref{thm:clock:25:slices}. Write \(D=\Delta_{\rm MSD}\)
for the source-fixed response. The diagonal roots
\(\alpha_i=d_{i-1}-d_i\), \(i=1,2,3\), are the
already defined roots of Theorem~\ref{thm:clock:25:roots}.
Let \(D_d^{\rm win}\) denote only the summand of \(D\)
with separation \(d\), \(1\leq d\leq4\), as distinguished
from a signed channel indexed by \(c\).
The seam annihilates all three roots, but a weighted
response before the seam need not do so.

\begin{theorem}[Weighted diagonal-root seam bridge]
\label{thm:geometry:seam:weighted}
On the three-dimensional carrier
\(\operatorname{span}(\alpha_1,\alpha_2,\alpha_3)\)
the restriction ranks of the four separation responses
followed by the seam are
\begin{equation}
 \operatorname{rank}(\mathcal A D_d^{\rm win}|_{\operatorname{span}(\alpha_i)})
 =(3,2,3,0)_d,\qquad
 \operatorname{rank}(\mathcal A D|_{\operatorname{span}(\alpha_i)})=3 .
 \label{eq:geometry:seam:weighted}
\end{equation}
The rank-three total restriction has an invertible
minor using the original zero-based address rows \(0,1,2\)
and the three roots in their stated order.
For comparison, the four signed channel responses
\(D_j^w\) of Theorem~\ref{thm:damping:weighted:channels}
have the different restriction ranks
\begin{equation}
 \operatorname{rank}(\mathcal A D_j^w|_{\operatorname{span}(\alpha_i)})
 =(1,2,1,2)_j .
 \label{eq:geometry:seam:signed-ranks}
\end{equation}
The four separation restrictions vanish for uniform unit
weights. The two partitions of the edges must not be
identified.
Proof:
\hyperref[der:geometry:seam:bounds]{analytic upper bounds (Eq.~\ref*{der:geometry:seam:bounds})};
\hyperref[der:geometry:seam:minor]{exact specialization (Eq.~\ref*{der:geometry:seam:minor})};
\hyperref[der:geometry:seam:signed-ranks]{signed-channel comparison (Eq.~\ref*{der:geometry:seam:signed-ranks})};
\hyperref[der:geometry:seam:unit]{uniform control (Eq.~\ref*{der:geometry:seam:unit})}.
\end{theorem}

\begin{theorem}[Complete ordered seam record]
\label{thm:geometry:seam:recovery}
The following single record, with a prescribed row order,
is injective on the whole original rim:
\begin{equation}
 \mathcal R_{\rm seam}x=
 \left(\mathcal A x,\;(\mathcal A D x)_{0:2},\;
                       \mathbf1^{\mathsf T}x\right).
 \label{eq:geometry:seam:record}
\end{equation}
The interval \(0:2\) is zero-based and inclusive.
The first block has rank eight; the first two blocks
jointly have rank eleven and kernel \(\mathbb R\mathbf1\);
the full record has rank twelve and zero kernel.
Four additional scalar readings are necessary for
full recovery from \(\mathcal A x\).
They are achieved here by the three specified weighted
seam rows followed by the total. The inverse is explicit:
\begin{equation}
 \begin{aligned}
 x_C&=-\mathcal A(\mathcal A x)/3,\\
 x&=x_C+\frac{\mathbf1^{\mathsf T}x}{12}\mathbf1+
 \sum_{i=1}^3 b_i\alpha_i,\\
 (b_i)_{i=1}^3
 &=M_{\rm seam}^{-1}
   \left((\mathcal A D x)_{0:2}-(\mathcal A D x_C)_{0:2}\right),
 \end{aligned}
 \label{eq:geometry:seam:inverse}
\end{equation}
where \(M_{\rm seam}\) has columns
\((\mathcal A D\alpha_i)_{0:2}\) in the prescribed order.
Proof:
\hyperref[der:geometry:seam:split]{exact decomposition (Eq.~\ref*{der:geometry:seam:split})};
\hyperref[der:geometry:seam:recovery]{inverse and rank (Eq.~\ref*{der:geometry:seam:recovery})};
\hyperref[der:geometry:seam:minimal]{minimality and missing total (Eq.~\ref*{der:geometry:seam:minimal})}.
\end{theorem}

\begin{equationcard}
\phantomsection\label{card:geometry:seam-record}
\textbf{Linear observability and the minimal seam completion}\par
The earlier \hyperref[card:bridges:krylov]{observability criterion}
is applied to a different record. The rank-eight seam needs
three specified weighted readings and the original total
to recover the complete twelve-dimensional input. The
total cannot be replaced by repeating a seam reading.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:geometry:seam:recovery]{the result}.
\textit{Derivation: }\hyperref[der:geometry:seam:split]{Eq.~\ref*{der:geometry:seam:split}};
\hyperref[der:geometry:seam:recovery]{Eq.~\ref*{der:geometry:seam:recovery}};
\hyperref[der:geometry:seam:minimal]{Eq.~\ref*{der:geometry:seam:minimal}}.
\end{equationcard}

Figure~\ref{fig:geometry:seam:recovery} separates the three blocks of the ordered record on the original input.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
\node[draw,rounded corners,align=center,minimum width=28mm,minimum height=11mm] (x) at (0,0) {Original rim\\dimension 12};
\node[draw,rounded corners,align=center,minimum width=31mm,minimum height=11mm] (a) at (4,1.7) {Raw seam\\rank 8};
\node[draw,rounded corners,align=center,minimum width=31mm,minimum height=11mm] (b) at (4,0) {Weighted seam\\rows 0,1,2};
\node[draw,rounded corners,align=center,minimum width=31mm,minimum height=11mm] (c) at (4,-1.7) {Uniform total\\one signed scalar};
\node[draw,rounded corners,align=center,minimum width=28mm,minimum height=11mm] (z) at (8,0) {Exact inverse\\rank 12};
\draw[->] (x)--(a);\draw[->] (x)--(b);\draw[->] (x)--(c);
\draw[->] (a)--(z);\draw[->] (b)--(z);\draw[->] (c)--(z);
\end{tikzpicture}

\caption{The rank-eight seam, the three weighted recovery
rows, and the separate uniform total. All readings refer
to the same original input.}
\label{fig:geometry:seam:recovery}
\end{figure}

This is an exact additional observability construction
on the original rim, using the ordered seam rather than
the earlier root--diagonal margins of
Theorem~\ref{thm:bridges:margins:weighted}.
It retains the constant component explicitly; neither
the number of slots nor a repeated redundant row ensures
recovery. The full inverse determines all three established clock
slice components. Keeping their ordered triple preserves
the original input; retaining any one slice alone does not:
\begin{equation}
 x=P_{\mathcal S+}x+P_{\mathcal S-}x+P_{\rm osc}x .
 \label{eq:geometry:seam:slices}
\end{equation}
Proof:
\hyperref[der:geometry:seam:slices]{slice retention (Eq.~\ref*{der:geometry:seam:slices})}.

\paragraph{Scope of the geometry.}
The signed quadratic pencil, the square fibres, the
four signed channels, the anchor loop record and
the algebraic curvature tensor concern distinct carriers
or different types of reading. Their correspondences
are specified by the preceding exact maps. The
fixed-cone obstructions and simultaneous-frame results
remain separate. These finite algebraic statements do
not select a differentiable geometric base, a physical
metric, a connection, or a process that supplies the
weighted observations. The forbidden binary windows,
the ordered brackets and all original basis labels
remain unchanged.

\clearpage\subsection*{Geometry notation}
\label{sec:geometry:notation}
\begin{longtable}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning in this chapter}\\
\midrule
\endfirsthead
\toprule
\textbf{Symbol} & \textbf{Meaning in this chapter}\\
\midrule
\endhead
\bottomrule
\endlastfoot
\(e_0,\ldots,e_{16};\,V_{17},0_V\)&Original basis, real carrier and additive zero; \(e_0\) is the unit.\\
\(p_\pm,\chi_\pm\)&Anchor idempotents and signed anchor readings (\ref{FR02_NEW_S009_C0003}).\\
\(C_{\rm anc},F_{\rm arm},R_{\rm addr},W_{15}\)&Anchor, arm, rim and nonanchor carriers (\ref{FR02_NEW_S010_C0004}).\\
\(q_\pm,q_0^{\rm sq}\)&Existing scalar square readings (\ref{FR02_NEW_S011_C0015}).\\
\(q^{\rm pen}_{s,t}\)&Real signed quadratic pencil; \(s,t\) are local real parameters (\ref{eq:geometry:pencil}).\\
\(B_\pm,\operatorname{Sym}(B_\pm)\)&Ordered rim character matrices and their symmetric parts (\ref{thm:clock:forms:affine}).\\
\(U,I_R,V_k,D_{\rm alt}\)&Clock, rim identity, inverse-paired powers and alternating sign matrix (\ref{thm:clock:forms:spectra}); \(U\) extends by the identity on anchor and arms.\\
\(J_4,N_\pm\)&Quarter-period action and signed half-period carriers (\ref{thm:clock:slices:half}).\\
\(\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,\mathcal S^{\rm clk}_{\rm osc}\)&Three orthogonal clock slices (\ref{thm:clock:slices:three}).\\
\(\|\cdot\|,\operatorname{Sym},\ker\)&Coefficient norm on the indicated carrier, symmetric matrix part and linear kernel.\\
\(x,w,f,y;\ a,b;\ u,v;\ j,k;\ s,t\)&Local vectors, anchor coefficients, scalar quadratic evaluations, integer indices and pencil parameters; not new global names.\\
\(W_{\rm sig}^{\rm alg}\)&The arm--anchor four-carrier \(\mathbb Re_{16}\oplus F_{\rm arm}\). (\ref{sec:geometry:arm:cone}).\\
\(V_D,\Pi_3,d_t\)&Diagonal sum carrier, average and sum vectors (\ref{thm:clock:diagonal:transport}).\\
\(T_{\rm geom}\)&The specified comparison isometry, not a raw homomorphism or a clock intertwiner (\ref{thm:geometry:diagonal:isometry}).\\
\(v_i^{\rm diag},G_\pm^{\rm diag}\)&Local orthonormal diagonal frame and proof-local matrices in the normalized diagonal sum frame (\ref{eq:geometry:diagonal:frame}, \ref{der:geometry:diagonal:forms}).\\
\(n_{\rm arm},\mathbf n,\mathbf f,\mathbf g,\mathbf h\)&Collective arm, its column and local arm coefficient columns (\ref{FR02_NEW_S007}).\\
\([f,g],\sum_{\rm cyc},\det,\times,{\rm Area}\)&Raw arm commutator, cyclic triple sum, determinant, coefficient cross product, triangle area (\ref{thm:geometry:arm:volume}).\\
\(t,z,w,c,\kappa,\varepsilon,u,v,a,b,d,T,A\)&Bound local coefficients, sign, root basis differences and matrices or maps, in their displayed definitions only.\\
\(A_c^{\rm lane}\)&Ordered signed distinct-pair lane matrix, with anchor output separate (\ref{thm:geometry:lanes}).\\
\(M_{\rm diag}^-,M_{\rm diag}^+\)&Earlier marked odd/even three-slot arrays (\ref{thm:clock:forms:decoupling}, \ref{FR02_NEW_S013_C0005}).\\
\(c,[c]_4,a_c,\sigma(d)\)&Earlier signed channel, residue, anchor output and displacement sign convention (\ref{def:clock:channels:four}).\\
\(\mathcal W,\mathcal B_{\rm GC1},q_{\rm anc}\)&The two distinct intermediate readers and the anchor norm (\ref{FR02_NEW_S013_C0010}).\\
\(\mathcal W_\rho,\mathcal B_{{\rm GC1},\rho}\)&Same six ordered weights in two distinct bracketed readers; no binary modification (\ref{thm:geometry:routes:null}).\\
\(\rho_1,\ldots,\rho_6\)&Local real route weights, not automatically the fixed response weights.\\
\(P_{\rm even},P_{\rm odd},P_{N_\pm}\)&Earlier parity and half-period projectors.\\
\(P_{\mathcal S+},P_{\mathcal S-},P_{\rm osc}\)&Three clock-slice projectors (\ref{thm:clock:slices:three}).\\
\(m_{\mathsf P,j}^{\rm geom},\nu_{\mathsf P,\xi}^{\rm geom}\)&Coefficient moments and squared joint spectral norms per parity (\ref{thm:geometry:moments}).\\
\(m^{\rm slice}\)&Difference of two real clock-slice squared norms (\ref{prop:geometry:moments:slices}).\\
\(\mathsf P,\xi,\eta,\ell_\xi,b_{\xi j}\)&Bound projector, nodes, interpolation polynomials and local coefficients.\\
\(\mathbf1,h,K_{\rm pd},\mathcal R_{\rm alt}\)&Existing uniform and alternating columns, defect matrix and completed record (\ref{thm:bridges:diagonal:completion}). The alternating \(h\) in the record paragraph is not the proof-local arm element in the volume theorem.\\
\(\varphi,\beta_\Lambda,w_r,W_{\rm addr}\)&Golden root, ladder ratio, address weights and separate ladder operator (\ref{der:lambda:rim:weights}).\\
\(\widehat U_\Lambda\)&Transported successor.\\
\(D=\Delta_{\rm MSD},D_j^w,D_d^{\rm win}\)&Fixed source response, four signed-channel responses and four distinct separation summands (\ref{thm:damping:weighted:channels}, \ref{thm:geometry:seam:weighted}).\\
\(S_D(u),\gamma_\Lambda,E\)&Existing chosen dimensionless semigroup, positive half-step, and uniform projector (\ref{prop:damping:comparison:semigroup}).\\
\(H_{\rm met}\)&Symmetric comparison form, as in \ref{thm:bridges:compatible:forms}. Its value and cone invariance are different conditions.\\
\(\mathcal S_+,S_+^{\rm mat},\operatorname{As}_\mu,\mathcal D_\mu\)&Existing symmetric positive-character form, its matrix, raw associator and left-operator defect (\ref{FR02_NEW_S011}, \ref{FR02_NEW_S010}).\\
\(R_{\rm alg},\mathscr R_{\rm alg}\)&New alternating algebraic curvature operator and covariant four-linear curvature tensor, on \(W_{15}\) only (\ref{thm:geometry:curvature:algebraic}).\\
\(\operatorname{Ric}_{\rm alg},\operatorname{scal}_{\rm alg}\)&Trace contractions of the algebraic tensor with \(\mathcal S_+\) (\ref{eq:geometry:curvature:contractions}).\\
\(H_{\rm loop},\sigma_{ij}^{\rm loop}\)&Anchor product along an admitted even-window closed walk and negative character of its edge labels (\ref{thm:geometry:loops:holonomy}).\\
\(\mathcal L_\chi^{\rm loop}\)&Signed graph Laplacian on the specified parity component, not MSD (\ref{thm:geometry:loops:spectrum}).\\
\(C_{\rm loop},\Gamma_{\rm loop}\)&Proof-local six-cycle successor and diagonal switching matrix on that component (\ref{der:geometry:loops:gauge}).\\
\(\mathcal A,J_{\rm seam},K_D,\alpha_i\)&Existing rank-eight seam, its normalized structure and diagonal contrast carrier (the same carrier denoted \(V_C\) in the earlier decoupling proof); the three diagonal roots (\ref{thm:clock:25:kernel}, \ref{thm:clock:25:roots}).\\
\(\mathcal R_{\rm seam},M_{\rm seam}\)&Ordered full seam reader and exact three-by-three weighted-root minor (\ref{thm:geometry:seam:recovery}).\\
\(x_C,b_i,\delta_i,\eta,\kappa,c(u),d_*\)&Proof-local contrast component, root coefficients, response eigenvalues, proportionality factors and Laurent coefficient. Local meanings apply only to their displayed definitions.\\
\end{longtable}

\clearpage
\section{Special relativity from the arm--anchor coefficient form}
\label{sec:relativity:algebraic}
The signed algebraic carrier determines a quadratic coefficient form. This section characterizes its isometries and distinguishes them from the raw product, clock, weighted response and information retained by the declared readers. Coordinates are dimensionless unless independently calibrated.
\subsection{The arm--anchor carrier and the role of the unit}
\label{sec:relativity:carrier}
Retain \(V_{17}\), \(e_{16}^{2}=e_0\), and \(e_j^2=-e_0\) for \(1\le j\le15\). The unit \(e_0\) is distinct from the additive zero \(0_V\). Work on the established \(W_{\rm sig}^{\rm alg}=\mathbb R e_{16}\oplus F_{\rm arm}\), with ordered frame \((e_{16},e_1,e_2,e_3)\). The full square and signed scalar reading are those of \hyperref[eq:geometry:arm:cone]{the arm--anchor cone equation}; the scalar coefficient is the \hyperref[card:algebra:minkowski-coefficient]{Minkowski coefficient identity}. The four coefficients are dimensionless.
\begin{proposition}[Scalar-isometric but raw-distinct embeddings]
\label{prop:relativity:carrier:embeddings}
The replacement \(te_{16}+f\mapsto te_0+f\), \(f\in F_{\rm arm}\), is a linear scalar-form isometry. Neither four-carrier is closed under raw multiplication. Their smallest raw subalgebra is \(C_{\rm anc}\oplus F_{\rm arm}\). No algebra automorphism of \(V_{17}\) maps the first carrier onto the second.
Proof: \hyperref[der:relativity:carrier:comparison]{Eq.~\ref*{der:relativity:carrier:comparison}}; \hyperref[der:relativity:carrier:hull]{Eq.~\ref*{der:relativity:carrier:hull}}; \hyperref[der:relativity:carrier:unit]{Eq.~\ref*{der:relativity:carrier:unit}}.
\end{proposition}
The clock \(U\) fixes the arm--anchor carrier pointwise (\hyperref[thm:clock:oriented:successor]{structural clock}). It is not left multiplication by \(e_{16}\). The ambient four diagonal groups, admitted windows of separation at most four, forbidden binary windows five and six, four signed channels and distinct clock slices remain unchanged. A coefficient carrier is not a complete ambient state.

\subsection{Scalar interval and full-square fibres}
\label{sec:relativity:square}
Use \hyperref[FR02_NEW_S011_C0007_E01]{the general signed square expansion} and \hyperref[eq:geometry:arm:cone]{its four-carrier restriction}. For a target \(ke_0+z\), \(k\in\mathbb R,\ z\in F_{\rm arm}\), specialize the \hyperref[FR02_NEW_S011_C0008]{general square-fibre theorem}; the nonzero scalar-null fibre is already covered by \hyperref[thm:geometry:cone:fibre]{the cone-fibre theorem}.
\begin{proposition}[Exact recovery on the four-carrier]
\label{prop:relativity:square:fibre}
For \(z\ne0_V\), define the local positive number \(h=(k+\sqrt{k^2+\|z\|^2})/2\). The full fibre is
\begin{equation}
t=\pm\sqrt h,\qquad f=z/(2t),\qquad x=te_{16}+f .
\label{eq:relativity:square:inverse}
\end{equation}
For \(z=0_V\), it is \(\{\pm\sqrt{k}\,e_{16}\}\) when \(k>0\), \(\{0_V\}\) when \(k=0\), and \(\{f\in F_{\rm arm}:\|f\|^2=-k\}\) when \(k<0\). A full square and the sign of \(t\) recover a state when \(z\ne0_V\), but not on the negative scalar-target sphere.
Proof: \hyperref[der:relativity:square:quadratic]{Eq.~\ref*{der:relativity:square:quadratic}}; \hyperref[der:relativity:square:root]{Eq.~\ref*{der:relativity:square:root}}; \hyperref[der:relativity:square:zero]{Eq.~\ref*{der:relativity:square:zero}}.
\end{proposition}
The two distinct inputs \(e_{16}+e_1,e_{16}+e_2\) share scalar value zero but not their raw square. Also \(x,-x\) have identical square and \(e_1,e_2\) have identical square \(-e_0\). The raw conjugate product \((te_{16}+f)(te_{16}-f)\) equals \((t^2+\|f\|^2)e_0\), not the signed scalar square (\hyperref[der:relativity:square:conjugate]{Eq.~\ref*{der:relativity:square:conjugate}}).

\subsection{Linear interval isometries}
\label{sec:relativity:isometries}
Let \(G=\operatorname{diag}(1,-1,-1,-1)\) be the local matrix of the established scalar reading in the ordered four-frame.
\begin{theorem}[Lorentz isometries of the coefficient form]
\label{thm:relativity:isometries}
For any real linear map \(A\) of the four-carrier,
\begin{equation}
q_0^{\rm sq}(Ax)=q_0^{\rm sq}(x)\quad(\forall x)
\quad\Longleftrightarrow\quad A^{\mathsf T}GA=G.
\label{eq:relativity:isometry}
\end{equation}
These invertible maps constitute \(O(1,3)\). The proper positive-sheet subgroup is characterized by \(\det A=1\) and \([e_{16}](Ae_{16})>0\). A selected axial family is
\begin{equation}
A(a,b)=\begin{pmatrix}a&b&0&0\\ b&a&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
\qquad a>0,\quad a^2-b^2=1 .
\label{eq:relativity:axial}
\end{equation}
Proof: \hyperref[der:relativity:isometry:polar]{Eq.~\ref*{der:relativity:isometry:polar}}; \hyperref[der:relativity:isometry:det]{Eq.~\ref*{der:relativity:isometry:det}}; \hyperref[der:relativity:isometry:sheet]{Eq.~\ref*{der:relativity:isometry:sheet}}; \hyperref[der:relativity:isometry:axial]{Eq.~\ref*{der:relativity:isometry:axial}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:lorentz}
\textbf{Lorentz form-preservation equation.}
The classical matrix equation \(A^{\mathsf T}GA=G\) is the polarization criterion for the raw-derived scalar coefficient on this four-carrier. The axial action is a choice within the group, not a selected observer or a raw automorphism. Statement: \hyperref[thm:relativity:isometries]{the theorem}. Derivation: \hyperref[der:relativity:isometry:polar]{Eq.~\ref*{der:relativity:isometry:polar}}, \hyperref[der:relativity:isometry:det]{Eq.~\ref*{der:relativity:isometry:det}}, \hyperref[der:relativity:isometry:sheet]{Eq.~\ref*{der:relativity:isometry:sheet}}, \hyperref[der:relativity:isometry:axial]{Eq.~\ref*{der:relativity:isometry:axial}}.
\end{equationcard}
\begin{proposition}[Same-size rejection]
\label{prop:relativity:isometry:witness}
The map \(A(5/4,3/4)\) preserves the interval. The equally invertible map \(A(5/4,1/2)\) gives \(q_0^{\rm sq}(Ae_{16})=21/16\). Even the first action cannot extend to a raw algebra automorphism: \((Ae_{16})^2=e_0+(15/8)e_1\).
Proof: \hyperref[der:relativity:isometry:witness]{Eq.~\ref*{der:relativity:isometry:witness}}; \hyperref[der:relativity:isometry:raw]{Eq.~\ref*{der:relativity:isometry:raw}}.
\end{proposition}
The axial section in Figure~\ref{fig:relativity:boost} shows why invertibility alone does not preserve the signed coefficient.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=2.55cm,y=2.55cm,>=stealth,font=\small]
\draw[->] (-1.28,0)--(1.66,0) node[right] {$x_1$};
\draw[->] (0,0)--(0,1.96) node[above] {$t$};
\draw[thick,blue!65!black,domain=-1.05:1.35,samples=80] plot (\x,{sqrt(1+\x*\x)});
\draw[dashed,gray] (-1.05,1.05)--(0,0)--(1.3,1.3);
\draw[->,thick,blue!65!black] (0,1)--(.75,1.25);
\fill (0,1) circle (1.8pt) node[below left] {$(0,1)$};
\fill[blue!65!black] (.75,1.25) circle (2pt) node[below right] {$(3/4,5/4)$};
\fill[red!70!black] (.5,1.25) circle (2pt);
\node[red!70!black,anchor=east] at (-.12,1.68) {$(1/2,5/4)$};
\draw[red!70!black,->] (-.1,1.66)--(.46,1.30);
\node[blue!65!black,anchor=west] at (.85,1.87) {$q_0^{\rm sq}=1$};
\node[red!70!black,anchor=west] at (.32,.38) {$q_0^{\rm sq}=21/16$};
\draw[red!70!black,->] (.75,.56)--(.53,1.19);
\end{tikzpicture}

\caption{Computed dimensionless axial section. A preserving map sends the unit anchor to the same hyperbola; an invertible map with a changed coefficient does not.}
\label{fig:relativity:boost}
\end{figure}

\subsection{Transport of interval isometries to the diagonal sums}
\label{sec:relativity:diagonal}
Use \(V_D=\operatorname{im}\Pi_3\) and the specified isometry \(T_{\rm geom}:W_{\rm sig}^{\rm alg}\to V_D\) of \hyperref[thm:geometry:diagonal:isometry]{the diagonal comparison theorem}. This is a bijection preserving \(q_-\) against \(q_0^{\rm sq}\), not a raw homomorphism.
\begin{theorem}[Conjugate isometry group]
\label{thm:relativity:diagonal:transport}
For a preserving \(A\) of Eq.~\ref{eq:relativity:isometry}, \(A_D=T_{\rm geom}AT_{\rm geom}^{-1}\) is a \(q_-\) isometry. Conjugation identifies the two isometry groups and permits recovery of all four input coordinates if the specified map is retained:
\begin{equation}
q_-(A_DT_{\rm geom}x)=q_0^{\rm sq}(x).
\label{eq:relativity:diagonal:transport}
\end{equation}
Proof: \hyperref[der:relativity:diagonal:conjugate]{Eq.~\ref*{der:relativity:diagonal:conjugate}}; \hyperref[der:relativity:diagonal:group]{Eq.~\ref*{der:relativity:diagonal:group}}.
\end{theorem}
The earlier \hyperref[prop:geometry:diagonal:cone]{one-tick witness} gives \(-16/15\) after transporting a null input and applying \(U\). The rank-four rim record \(\Pi_3\) cannot admit both fixed \(U\) and \(D=\Delta_{\rm MSD}\) as closed induced actions (\hyperref[thm:bridges:integrated:records]{closed-record classification}).
\begin{proposition}[Contrast loss is not cured by congruence]
\label{prop:relativity:diagonal:loss}
The composite record \(T_{\rm geom}^{-1}\Pi_3\) on \(R_{\rm addr}\) has exactly the eight-dimensional kernel of \(\Pi_3\). It does not admit a closed induced pair of fixed clock and response actions. Proof: \hyperref[der:relativity:diagonal:kernel]{Eq.~\ref*{der:relativity:diagonal:kernel}}.
\end{proposition}
Figure~\ref{fig:relativity:comparison} contrasts the bijective comparison of the two four-carriers with the non-injective read on the full rim.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[>=stealth,font=\small]
\node[draw,rounded corners,align=center,minimum width=4.4cm,minimum height=1.25cm] (arm) at (-3,1.6) {Arm--anchor carrier\\$W_{\rm sig}^{\rm alg}$\\$q_0^{\rm sq}: (1,3)$};
\node[draw,rounded corners,align=center,minimum width=4.4cm,minimum height=1.25cm] (diag) at (3,1.6) {Diagonal sum carrier\\$V_D$\\$q_-: (1,3)$};
\draw[<->,thick,blue!65!black] (arm.east)--(diag.west) node[midway,above] {$T_{\rm geom}$};
\node[draw,rounded corners,align=center,minimum width=4.4cm,minimum height=1.1cm] (rim) at (3,-1) {Full rim $R_{\rm addr}$\\dimension $12$};
\draw[->,thick] (rim.north)--(diag.south) node[midway,right] {$\Pi_3$};
\node[draw=red!65!black,rounded corners,align=center,text=red!65!black,minimum width=4.4cm,minimum height=1.1cm] (lost) at (-3,-1) {Unrecovered contrast\\$\dim\ker\Pi_3=8$};
\draw[dashed,red!65!black,->] (rim.west)--(lost.east);
\node[text=red!65!black,align=center] at (0,-2.05) {No closed rank-four record for both $U$ and $D$};
\end{tikzpicture}

\caption{Schematic comparison of the invertible form isometry and the non-injective four-dimensional record of the rim.}
\label{fig:relativity:comparison}
\end{figure}

\subsection{Null directions and the normalized sphere}
\label{sec:relativity:directions}
Retain \hyperref[sec:geometry:arm:cone]{the cone and conic-section classification}. Each nonzero positive-sheet vector is uniquely \(x=r(e_{16}+n)\) where \(r>0\), \(n=\sum_{i=1}^3n_i e_i\) and \(\|n\|=1\). Here the positive sheet is restricted to the scalar-null cone. Its unit slice is a sphere of directions, not a physical sphere of measured radius.
\begin{theorem}[Axial transport of normalized null directions]
\label{thm:relativity:directions}
For the family \(A(a,b)\) of Eq.~\ref{eq:relativity:axial},
\begin{equation}
r'=r(a+bn_1),\qquad n'_1=\frac{b+an_1}{a+bn_1},
\qquad (n'_2,n'_3)=\frac{(n_2,n_3)}{a+bn_1}.
\label{eq:relativity:directions}
\end{equation}
The denominator is strictly positive, \(\|n'\|=1\), and the inverse is the action with \(-b\) on the complete transformed pair. Both axial poles are fixed as directions. Discarding the scale prevents recovery.
Proof: \hyperref[der:relativity:directions:chart]{Eq.~\ref*{der:relativity:directions:chart}}; \hyperref[der:relativity:directions:action]{Eq.~\ref*{der:relativity:directions:action}}; \hyperref[der:relativity:directions:norm]{Eq.~\ref*{der:relativity:directions:norm}}; \hyperref[der:relativity:directions:inverse]{Eq.~\ref*{der:relativity:directions:inverse}}; \hyperref[der:relativity:directions:loss]{Eq.~\ref*{der:relativity:directions:loss}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:aberration}
\textbf{Longitudinal Lorentz direction transformation (aberration form).}
With the local dimensionless ratio \(\beta=b/a\), \(|\beta|<1\), the formula is \(n'_1=(n_1+\beta)/(1+\beta n_1)\). This is the direction formula of the chosen plus-sign axial isometry; physical aberration requires the independent identification of propagation directions and observers. Statement: \hyperref[thm:relativity:directions]{the theorem}. Derivation: \hyperref[der:relativity:directions:action]{Eq.~\ref*{der:relativity:directions:action}}, \hyperref[der:relativity:directions:norm]{Eq.~\ref*{der:relativity:directions:norm}}, \hyperref[der:relativity:directions:inverse]{Eq.~\ref*{der:relativity:directions:inverse}}.

\par\smallskip\noindent\textit{Additional linked steps: }\hyperref[der:relativity:directions:chart]{Eq.~\ref*{der:relativity:directions:chart}}; \hyperref[der:relativity:directions:loss]{Eq.~\ref*{der:relativity:directions:loss}}.
\end{equationcard}
The axial section and direction sphere in Figure~\ref{fig:relativity:cone:sphere} distinguish the cone scale from the normalized direction needed to specify a ray.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[>=stealth,font=\small]
\begin{scope}[x=1.35cm,y=1.35cm]
\draw[->] (-1.6,0)--(1.6,0) node[right] {$x_1$};
\draw[->] (0,-1.6)--(0,1.8) node[above] {$t$};
\fill[blue!10] (-1.4,1.4)--(0,0)--(1.4,1.4)--cycle;
\fill[blue!10] (-1.4,-1.4)--(0,0)--(1.4,-1.4)--cycle;
\draw[blue!65!black,thick] (-1.4,1.4)--(0,0)--(1.4,1.4) (-1.4,-1.4)--(0,0)--(1.4,-1.4);
\draw[dashed] (-1,1)--(1,1) node[right] {$t=1$};
\fill (0,0) circle (1.4pt);
\node[align=center] at (0,-1.95) {Axial section};
\end{scope}
\begin{scope}[xshift=7.2cm,x=1.25cm,y=1.25cm]
\draw[blue!65!black,thick] (0,0) circle (1.2);
\draw[blue!65!black] (0,0) ellipse (1.2 and .37);
\draw[blue!65!black,dashed] (0,0) ellipse (.42 and 1.2);
\draw[->] (0,0)--(1.55,0) node[right] {$n_1$};
\draw[->] (0,0)--(0,1.55) node[above] {$n_3$};
\draw[->] (0,0)--(-.9,-.85) node[below] {$n_2$};
\draw[->,thick,blue!65!black] (0,0)--(.83,.86);
\node[anchor=west] at (.7,.8) {$n$};
\node[align=center] at (0,-1.95) {Direction sphere $\|n\|=1$};
\end{scope}
\end{tikzpicture}

\caption{Schematic axial section of the two scalar-null cone sheets and the normalized direction sphere. The normalization omits the scale, which must be retained for full recovery.}
\label{fig:relativity:cone:sphere}
\end{figure}
No physical propagation, time unit or history law follows from the positive-sheet convention.

\subsection{The positive coefficient cone and its order}
\label{sec:relativity:order}
The relation \(e_{16}^2=e_0\) and the earlier signed square determine the scalar cone, not the orientation of a physical history. Choose the positive anchor sheet together with zero. Define \(x\preceq y\) when \(y-x=te_{16}+f\) satisfies \(t\ge\|f\|\). This is a relation on the entire real four-carrier, not an identification of \(e_{16}\) with measured time.

\begin{theorem}[Cone order and its exact preservation]
\label{thm:relativity:order}
The relation \(\preceq\) is a partial order invariant under common translations and positive-sheet Lorentz isometries. For positive-cone vectors \(x=te_{16}+f\) and \(y=se_{16}+h\), write \(g(x,y)=ts-\langle f,h\rangle\), the polarization of \(q_0^{\rm sq}\). Then
\begin{equation}
g(x,y)\ge\sqrt{q_0^{\rm sq}(x)q_0^{\rm sq}(y)},\qquad
\sqrt{q_0^{\rm sq}(x+y)}\ge\sqrt{q_0^{\rm sq}(x)}+\sqrt{q_0^{\rm sq}(y)} .
\label{eq:relativity:order:reverse}
\end{equation}
For two nonzero vectors equality in the latter inequality holds precisely when they are positive scalar multiples of one another. Proof:
\hyperref[der:relativity:order:cone]{Eq.~\ref*{der:relativity:order:cone}};
\hyperref[der:relativity:order:axioms]{Eq.~\ref*{der:relativity:order:axioms}};
\hyperref[der:relativity:order:reverse]{Eq.~\ref*{der:relativity:order:reverse}};
\hyperref[der:relativity:order:equality]{Eq.~\ref*{der:relativity:order:equality}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:reverse-triangle}
\textbf{Reverse Cauchy--Schwarz and reverse triangle inequalities.}
The classical inequalities hold on the chosen closed positive cone of the raw-derived scalar form, including its null boundary. Their positivity hypotheses are necessary. They concern algebraic coefficient increments, not physical elapsed times.
Statement: \hyperref[thm:relativity:order]{the theorem}.
Derivation: \hyperref[der:relativity:order:reverse]{Eq.~\ref*{der:relativity:order:reverse}} and \hyperref[der:relativity:order:equality]{Eq.~\ref*{der:relativity:order:equality}}.

\par\smallskip\noindent\textit{Additional linked steps: }\hyperref[der:relativity:order:cone]{Eq.~\ref*{der:relativity:order:cone}}; \hyperref[der:relativity:order:axioms]{Eq.~\ref*{der:relativity:order:axioms}}.
\end{equationcard}
Figure~\ref{fig:relativity:order} shows how the selected cone makes some increments comparable and leaves others incomparable.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=1.6cm,y=1.5cm,>=stealth,font=\small]
\fill[blue!10] (-1.8,1.8)--(0,0)--(1.8,1.8)--cycle;
\draw[blue!60!black,thick] (-1.8,1.8)--(0,0)--(1.8,1.8);
\draw[->] (-2,0)--(2.15,0) node[right] {$x_1$};
\draw[->] (0,-.25)--(0,2.25) node[above] {$t$};
\fill (0,0) circle (1.4pt) node[below left] {$0_V$};
\fill[blue!60!black] (.45,1.1) circle (2pt) node[above left] {$0_V\preceq x$};
\fill[red!65!black] (1.55,.6) circle (2pt) node[below] {$y$};
\draw[densely dashed,red!65!black] (0,0)--(1.55,.6);
\node[red!65!black,align=center] at (1.45,-.55) {Incomparable\\to the origin};
\node[blue!60!black] at (-.8,1.9) {Positive cone};
\end{tikzpicture}

\caption{Schematic axial coefficient plane. The order compares increments in a selected closed cone; a spatially separated vector need not be comparable to the origin.}
\label{fig:relativity:order}
\end{figure}
The map \(-I\) preserves the scalar interval but reverses the nontrivial order; the positive-sheet condition is indispensable. This order does not establish a physical causal law or an unwrapped historical arrow.

\subsection{The infinitesimal Lorentz algebra from the signed form}
\label{sec:relativity:generators}
Use the scalar polarization \(g\) of the preceding subsection. Let \(K_i^{\rm Lor}\) and \(J_{ij}^{\rm Lor}\), \(1\le i,j\le3\), be linear endomorphisms of \(W_{\rm sig}^{\rm alg}\) given by
\begin{equation}
\begin{aligned}
K_i^{\rm Lor}x&=g(e_{16},x)e_i-g(e_i,x)e_{16},\\
J_{ij}^{\rm Lor}x&=g(e_i,x)e_j-g(e_j,x)e_i.
\end{aligned}
\label{eq:relativity:generators:definition}
\end{equation}
These operators are built from the polarized coefficient of the ordered product; they are neither raw multipliers nor an additional assumption of space-time.

\begin{theorem}[Six infinitesimal isometries and their brackets]
\label{thm:relativity:generators}
In the ordered four-frame, the tangent algebra of the real isometry group is exactly the six-dimensional space \(X^{\mathsf T}G+GX=0\), with basis the three \(K_i^{\rm Lor}\) and three \(J_{ij}^{\rm Lor}\) for \(i<j\). With operator bracket \([X,Y]=XY-YX\),
\begin{equation}
\begin{aligned}
[K_i^{\rm Lor},K_j^{\rm Lor}]&=J_{ij}^{\rm Lor},\\
[J_{ij}^{\rm Lor},K_k^{\rm Lor}]&=\delta_{jk}K_i^{\rm Lor}-\delta_{ik}K_j^{\rm Lor},\\
[J_{ij}^{\rm Lor},J_{kl}^{\rm Lor}]&=\delta_{jk}J_{il}^{\rm Lor}-\delta_{ik}J_{jl}^{\rm Lor}\\
&\quad-\delta_{jl}J_{ik}^{\rm Lor}+\delta_{il}J_{jk}^{\rm Lor}.
\end{aligned}
\label{eq:relativity:generators:brackets}
\end{equation}
Here \(\delta_{ij}\) is the Kronecker symbol and \(J_{ji}^{\rm Lor}=-J_{ij}^{\rm Lor}\).
Proof: \hyperref[der:relativity:generators:polar]{Eq.~\ref*{der:relativity:generators:polar}};
\hyperref[der:relativity:generators:tangent]{Eq.~\ref*{der:relativity:generators:tangent}};
\hyperref[der:relativity:generators:blocks]{Eq.~\ref*{der:relativity:generators:blocks}};
\hyperref[der:relativity:generators:matrix]{Eq.~\ref*{der:relativity:generators:matrix}};
\hyperref[der:relativity:generators:brackets]{Eq.~\ref*{der:relativity:generators:brackets}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:lie}
\textbf{Lorentz Lie algebra \(\mathfrak{so}(1,3)\).}
The six-generator bracket algebra is obtained by differentiation of the form-preservation equation and explicit construction using the raw-derived polarization. It is an operator algebra, not the raw commutator algebra of \(V_{17}\).
Statement: \hyperref[thm:relativity:generators]{the theorem}.
Derivation: \hyperref[der:relativity:generators:tangent]{Eq.~\ref*{der:relativity:generators:tangent}},
\hyperref[der:relativity:generators:blocks]{Eq.~\ref*{der:relativity:generators:blocks}},
\hyperref[der:relativity:generators:matrix]{Eq.~\ref*{der:relativity:generators:matrix}},
\hyperref[der:relativity:generators:brackets]{Eq.~\ref*{der:relativity:generators:brackets}}.

\par\smallskip\noindent\textit{Additional linked steps: }\hyperref[der:relativity:generators:polar]{Eq.~\ref*{der:relativity:generators:polar}}; \hyperref[der:relativity:generators:raw]{Eq.~\ref*{der:relativity:generators:raw}}.
\end{equationcard}
The proper coefficient rotation fixing \(e_{16}\) with arm matrix \(\operatorname{diag}(-1,-1,1)\) preserves \(G\), yet reverses the raw return \(e_1e_3=-e_{16}\). This follows from the marked arm products, independently of the earlier continuous arm-automorphism classification. See \hyperref[der:relativity:generators:raw]{Eq.~\ref*{der:relativity:generators:raw}}.

\subsection{Boosts along an arbitrary arm direction}
\label{sec:relativity:axes}
For a unit arm \(n=\sum_i n_i e_i\), define \(K(n)=\sum_i n_i K_i^{\rm Lor}\) as a local shorthand. Its square and cube are taken in the associative endomorphism algebra, not by cubing a raw element.
\begin{theorem}[Axial boosts and the transverse fixed space]
\label{thm:relativity:axes}
For real \(a>0,b\) with \(a^2-b^2=1\), the map
\begin{equation}
\begin{aligned}
A_n(a,b)&=I+bK(n)+(a-1)K(n)^2,\\
t'&=at+b\langle n,f\rangle,\\
f'&=f+\big(bt+(a-1)\langle n,f\rangle\big)n
\end{aligned}
\label{eq:relativity:axes}
\end{equation}
is a proper positive-sheet isometry. It acts as the earlier axial two-by-two matrix on \(\operatorname{span}(e_{16},n)\), fixes the orthogonal two-arm complement pointwise, and has inverse \(A_n(a,-b)\). When \(b\ne0\) its fixed space is precisely that two-dimensional complement. For \(b\ne0\) it cannot extend to a raw algebra automorphism; the identity at \(b=0\) is not excluded.
Proof: \hyperref[der:relativity:axes:powers]{Eq.~\ref*{der:relativity:axes:powers}};
\hyperref[der:relativity:axes:decomposition]{Eq.~\ref*{der:relativity:axes:decomposition}};
\hyperref[der:relativity:axes:fixed]{Eq.~\ref*{der:relativity:axes:fixed}};
\hyperref[der:relativity:axes:raw]{Eq.~\ref*{der:relativity:axes:raw}}.
\end{theorem}
\begin{proposition}[Distinct axes do not combine as one axial boost]
\label{prop:relativity:axes:noncommute}
Take \(A_1=A_{e_1}(5/4,3/4)\) and \(A_2=A_{e_2}(5/4,3/4)\). Both preserve the form, but
\begin{equation}
(A_1A_2-A_2A_1)e_{16}=\tfrac3{16}(e_1-e_2).
\label{eq:relativity:axes:noncommute}
\end{equation}
Their product is not symmetric in the coefficient frame, whereas every map in Eq.~\ref{eq:relativity:axes} is symmetric. Thus it is not one boost of that family. Proof: \hyperref[der:relativity:axes:noncommute]{Eq.~\ref*{der:relativity:axes:noncommute}}.
\end{proposition}
In Figure~\ref{fig:relativity:axes}, two opposite orders of composition have the same anchor coefficient but different marked arm components.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=3.8cm,y=3.8cm,>=stealth,font=\small]
\draw[->] (0,0)--(1.27,0) node[right] {$x_1$};
\draw[->] (0,0)--(0,1.27) node[above] {$x_2$};
\foreach \u in {.25,.5,.75,1}{\draw (\u,.015)--(\u,-.015) node[below] {\pgfmathprintnumber{\u}};\draw (.015,\u)--(-.015,\u) node[left] {\pgfmathprintnumber{\u}};}
\draw[->,thick,blue!65!black] (0,0)--(.9375,.75);
\draw[->,thick,orange!85!black] (0,0)--(.75,.9375);
\fill[blue!65!black] (.9375,.75) circle (1.5pt) node[right] {$A_1A_2$};
\fill[orange!85!black] (.75,.9375) circle (1.5pt) node[above] {$A_2A_1$};
\draw[<->,dashed] (.75,.9375)--(.9375,.75);
\node[align=left,anchor=west] at (.04,1.43) {Same anchor coefficient \(25/16\)};
\end{tikzpicture}

\caption{Computed arm coefficients of the two ordered boost products applied to the anchor. Both anchor coefficients are \(25/16\); the order changes the arm components.}
\label{fig:relativity:axes}
\end{figure}
No marked arm direction, velocity or sequence of boosts is selected by the existence of this family.

\subsection{Rapidity, composition and reciprocal anchor scales}
\label{sec:relativity:rapidity}
Retain the hyperbolic exponential and its addition law already proved on the anchor plane (\hyperref[FR02_NEW_S009_C0009_E01]{Eq.~\ref*{FR02_NEW_S009_C0009_E01}}). The application here is to the chosen two-coordinate plane \((e_{16},n)\) inside the four-carrier, not multiplication by an anchor element.

\begin{theorem}[Additive rapidity on a fixed arm axis]
\label{thm:relativity:rapidity}
The positive axial family has the unique real parameter
\begin{equation}
\rho=\log(a+b),\quad a=\cosh\rho,\quad b=\sinh\rho .
\label{eq:relativity:rapidity}
\end{equation}
Its action on \(e_{16}\pm n\) is multiplication by \(e^{\pm\rho}\). For a fixed unit arm \(n\),
\begin{equation}
A_n(\cosh\rho,\sinh\rho) A_n(\cosh\sigma,\sinh\sigma)
=A_n(\cosh(\rho+\sigma),\sinh(\rho+\sigma)).
\label{eq:relativity:rapidity:compose}
\end{equation}
The transverse complement is fixed, and a nonidentity boost has no finite positive order. Proof:
\hyperref[der:relativity:rapidity:parameter]{Eq.~\ref*{der:relativity:rapidity:parameter}};
\hyperref[der:relativity:rapidity:eigen]{Eq.~\ref*{der:relativity:rapidity:eigen}};
\hyperref[der:relativity:rapidity:compose]{Eq.~\ref*{der:relativity:rapidity:compose}};
\hyperref[der:relativity:rapidity:order]{Eq.~\ref*{der:relativity:rapidity:order}}.
\end{theorem}

\begin{proposition}[An exact conditional application of the reciprocal ladder]
\label{prop:relativity:rapidity:lambda}
For the established ladder \(\lambda_k=\varphi^{k/16}\), \(0\le k\le16\), and \(\lambda_k\lambda_{16-k}=\varphi\), choose the two positive eigenvalues of the axial action to be \(\lambda_k/\sqrt\varphi,\lambda_{16-k}/\sqrt\varphi\). This specified comparison yields
\begin{equation}
\rho=\frac{k-8}{16}\log\varphi,\qquad
a=\frac{\lambda_k+\lambda_{16-k}}{2\sqrt\varphi},\qquad
b=\frac{\lambda_k-\lambda_{16-k}}{2\sqrt\varphi}.
\label{eq:relativity:rapidity:lambda}
\end{equation}
The normalization is required; the unnormalized pair has product \(\varphi\ne1\). The separate reciprocal scale pair \(\varphi^2,\varphi^{-2}\) gives \(a=3/2,\ b=\sqrt5/2,\ \rho=2\log\varphi\), not a rung of the finite normalized ladder.
Proof: \hyperref[der:relativity:rapidity:lambda]{Eq.~\ref*{der:relativity:rapidity:lambda}};
\hyperref[der:relativity:rapidity:golden]{Eq.~\ref*{der:relativity:rapidity:golden}}.
\end{proposition}
The earlier \hyperref[card:algebra:euler-hyperbolic]{hyperbolic exponential identity} supplies the classical analytic formula; the result here identifies its exact use on the fixed arm axis. It selects neither a physical boost nor a clock tick and does not identify the ladder with weighted damping.

\subsection{Dimensionless velocity ratios and composition}
\label{sec:relativity:velocity}
For a nonzero vector \(x=te_{16}+f\) in the positive closed cone, \(t>0\). Define the local arm ratio \(\mathbf v=f/t\) in the ordered arm coordinates; \(\|\mathbf v\|\le1\). No identification of this ratio with measured velocity is assumed. Use the plus-sign convention of the axial family and set \(\beta=b/a\).
\begin{theorem}[Full ratio transformation]
\label{thm:relativity:velocity}
Along the first arm, with \(a>0,\ a^2-b^2=1\) and \(|\beta|<1\), the transformation is
\begin{equation}
\begin{aligned}
v'_1&=\frac{v_1+\beta}{1+\beta v_1},&
(v'_2,v'_3)&=\frac{\sqrt{1-\beta^2}(v_2,v_3)}{1+\beta v_1},\\
t'&=at(1+\beta v_1),&
1-\|\mathbf v'\|^2&=\frac{(1-\beta^2)(1-\|\mathbf v\|^2)}{(1+\beta v_1)^2}.
\end{aligned}
\label{eq:relativity:velocity}
\end{equation}
The inverse replaces \(\beta\) by \(-\beta\) and acts on the complete ratio and scale. The closed unit ball and its boundary are preserved. Two boosts on the same axis combine with
\begin{equation}
\beta_{\rm comp}=\frac{\beta_1+\beta_2}{1+\beta_1\beta_2}.
\label{eq:relativity:velocity:compose}
\end{equation}
For different axes the conclusion does not apply by Proposition~\ref{prop:relativity:axes:noncommute}.
Proof:
\hyperref[der:relativity:velocity:ratio]{Eq.~\ref*{der:relativity:velocity:ratio}};
\hyperref[der:relativity:velocity:defect]{Eq.~\ref*{der:relativity:velocity:defect}};
\hyperref[der:relativity:velocity:compose]{Eq.~\ref*{der:relativity:velocity:compose}};
\hyperref[der:relativity:velocity:example]{Eq.~\ref*{der:relativity:velocity:example}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:velocity}
\textbf{Einstein velocity-addition formula (collinear case).}
The positive Lorentz factor here is \(a=(1-\beta^2)^{-1/2}\). The classical fractional composition arises from the multiplication of two preserving matrices on the same arm axis. The square-root factor in Eq.~\ref{eq:relativity:velocity} retains the transverse ratios. The formulas are dimensionless and conditional on the declared linear action; measured velocities require an independent calibration. Statement: \hyperref[thm:relativity:velocity]{the theorem}.
Derivation: \hyperref[der:relativity:velocity:ratio]{Eq.~\ref*{der:relativity:velocity:ratio}},
\hyperref[der:relativity:velocity:defect]{Eq.~\ref*{der:relativity:velocity:defect}},
\hyperref[der:relativity:velocity:compose]{Eq.~\ref*{der:relativity:velocity:compose}}.

\par\smallskip\noindent\textit{Additional linked steps: }\hyperref[der:relativity:velocity:example]{Eq.~\ref*{der:relativity:velocity:example}}; \hyperref[der:relativity:velocity:loss]{Eq.~\ref*{der:relativity:velocity:loss}}.
\end{equationcard}
The longitudinal component alone is not the full state: \(e_{16}\) and \(e_{16}+\tfrac12e_2\) have equal longitudinal ratio before and after the same first-arm boost, but different scalar intervals. See \hyperref[der:relativity:velocity:loss]{Eq.~\ref*{der:relativity:velocity:loss}}.
Figure~\ref{fig:relativity:velocity} illustrates the fixed null endpoints and the change of the interior ratios in the collinear case.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=2.9cm,y=2.45cm,>=stealth,font=\small]
\draw[->] (-1.15,0)--(1.2,0) node[right] {$v_1$};
\draw[->] (0,-1.1)--(0,1.19) node[above] {$v'_1$};
\draw[dashed,gray] (-1,-1)--(1,1);
\draw[blue!65!black,thick,domain=-1:1,samples=101] plot (\x,{(\x+.6)/(1+.6*\x)});
\foreach \u in {-1,-.5,.5,1}{\draw (\u,.025)--(\u,-.025) node[below] {\pgfmathprintnumber{\u}};\draw (.025,\u)--(-.025,\u) node[right=3pt] {\pgfmathprintnumber{\u}};}
\fill[blue!65!black] (-1,-1) circle(1.5pt);
\fill[blue!65!black] (1,1) circle(1.5pt);
\fill[blue!65!black] (0,.6) circle(1.5pt);
\node[blue!65!black,anchor=west] at (-1.02,1.78) {Boost ratio, $\beta=3/5$};
\node[gray,anchor=west] at (-1.02,1.60) {Dashed: identity; $v_1=0\Rightarrow v'_1=3/5$};
\end{tikzpicture}

\caption{Computed collinear ratio transformation for \(\beta=3/5\), against the identity on the dimensionless interval \([-1,1]\). Null endpoints are fixed; the interior is mapped bijectively.}
\label{fig:relativity:velocity}
\end{figure}

\subsection{Rest increments and simultaneity-dependent length readings}
\label{sec:relativity:rest}
Retain \(e_{16}^2=e_0\), the signed coefficient form and
the axial isometries of Theorem~\ref{thm:relativity:axes}.
All coordinates remain dimensionless. In this subsection a
rest line means an affine line with fixed arm coefficients.
Let \(n\) be the chosen unit axis, and let the local positive
number \(\ell\) be the separation of two parallel rest lines
in direction \(n\).
\begin{theorem}[Rest-increment dilation and simultaneous length]
\label{thm:relativity:rest}
Under \(A_n(a,b)\), \(a>0,\ a^2-b^2=1\), a nonnegative
rest increment \(\Delta t\,e_{16}\) has transformed anchor
increment \(\Delta t'=a\Delta t\). For two events on the
distinct rest lines chosen to have equal transformed anchor
coordinates, the axial separation satisfies
\begin{equation}
 \Delta t=-\frac ba\ell,\qquad \Delta t'=0,\qquad
 \ell'=\frac{\ell}{a}.
 \label{eq:relativity:rest:length}
\end{equation}
If instead the same pair is chosen with equal original anchor
coordinates, its transformed axial separation is \(a\ell\)
and its transformed anchor difference is \(b\ell\).
These are different comparison procedures.
Proof: \hyperref[der:relativity:rest:increment]{Eq.~\ref*{der:relativity:rest:increment}};
\hyperref[der:relativity:rest:simultaneity]{Eq.~\ref*{der:relativity:rest:simultaneity}};
\hyperref[der:relativity:rest:length]{Eq.~\ref*{der:relativity:rest:length}};
\hyperref[der:relativity:rest:reject]{Eq.~\ref*{der:relativity:rest:reject}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:dilation-contraction}
\textbf{Lorentz time dilation and length contraction.}
With \(a=(1-\beta^2)^{-1/2}\) as in
\hyperref[card:relativity:velocity]{the coefficient boost card},
the two relations are \(\Delta t'=a\Delta t\) and
\(\ell'=\ell/a\). They are derived for a rest increment
and for a different pair selected by transformed simultaneity,
respectively. Their physical names require an independently
calibrated inertial interpretation and the stated measurement
procedures.
Statement: \hyperref[thm:relativity:rest]{the theorem}.
Derivation: \hyperref[der:relativity:rest:increment]{Eq.~\ref*{der:relativity:rest:increment}};
\hyperref[der:relativity:rest:simultaneity]{Eq.~\ref*{der:relativity:rest:simultaneity}};
\hyperref[der:relativity:rest:length]{Eq.~\ref*{der:relativity:rest:length}};
\hyperref[der:relativity:rest:reject]{Eq.~\ref*{der:relativity:rest:reject}}.
\end{equationcard}
Figure~\ref{fig:relativity:rest} shows that the two simultaneity conventions select different pairs on the same rest lines.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=3.0cm,y=2.3cm,>=stealth,font=\small]
\draw[->] (-.45,0)--(1.48,0) node[right] {$x_\parallel$};
\draw[->] (0,-.9)--(0,1.25) node[above] {$t$};
\draw[gray,thick] (0,-.84)--(0,1.08);
\draw[gray,thick] (1,-.84)--(1,1.08);
\draw[blue!65!black,very thick] (0,0)--(1,0);
\draw[orange!80!black,very thick] (0,0)--(1,-.6);
\fill (0,0) circle (1.7pt);
\fill[blue!65!black] (1,0) circle (2pt) node[above right] {$(1,0)$};
\fill[orange!80!black] (1,-.6) circle (2pt) node[below right] {$(1,-3/5)$};
\node[blue!65!black,anchor=west] at (.05,.2) {$\Delta t=0$};
\node[orange!80!black,anchor=west] at (.12,-.65) {$\Delta t'=0$};
\node[gray,align=center] at (.5,1.0) {Rest lines};
\node[align=center,anchor=north] at (.5,-1.0)
 {$\Delta x'_\parallel=5/4$ (blue), $4/5$ (orange)};
\end{tikzpicture}

\caption{Computed coefficient section for \(a=5/4,b=3/4,\ell=1\).
Original simultaneity and transformed simultaneity select different
pairs on the two rest lines. All plotted coordinates are dimensionless.}
\label{fig:relativity:rest}
\end{figure}
No physical rigid body or actual clock is supplied by the two
affine lines.

\subsection{Invariant proper parameter and the loss of path information}
\label{sec:relativity:proper}
For a finite ordered path of points \(x_0,\ldots,x_m\) in the
four-carrier, assume \(x_{j-1}\preceq x_j\) using the chosen
cone order. Define its coefficient proper parameter
\begin{equation}
 \tau_{\rm prop}(x_0,\ldots,x_m)
 =\sum_{j=1}^{m}\sqrt{q_0^{\rm sq}(x_j-x_{j-1})}.
 \label{eq:relativity:proper}
\end{equation}
The square roots are nonnegative real numbers.
\begin{theorem}[Invariant path sum and strict coarse-record loss]
\label{thm:relativity:proper}
A common translation or a positive-sheet Lorentz isometry
preserves \(\tau_{\rm prop}\). Removing an intermediate point
cannot decrease it, and
\begin{equation}
 \tau_{\rm prop}(x_0,\ldots,x_m)
 \le \sqrt{q_0^{\rm sq}(x_m-x_0)} .
 \label{eq:relativity:proper:bound}
\end{equation}
Equality holds if all nonzero increments are positive multiples
of one vector (including the case of no nonzero increment).
The two increments \(3e_{16}+e_1,\ 3e_{16}-e_1\)
give \(4\sqrt2\) instead of the coarse value \(6\).
Proof: \hyperref[der:relativity:proper:invariance]{Eq.~\ref*{der:relativity:proper:invariance}};
\hyperref[der:relativity:proper:merge]{Eq.~\ref*{der:relativity:proper:merge}};
\hyperref[der:relativity:proper:equality]{Eq.~\ref*{der:relativity:proper:equality}};
\hyperref[der:relativity:proper:example]{Eq.~\ref*{der:relativity:proper:example}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:proper-time}
\textbf{Proper-time form in flat Lorentzian kinematics.}
For a continuous path on a compact parameter interval, with a finite piecewise \(C^1\) decomposition, \(x(s)=t(s)e_{16}+f(s)\)
with \(\dot t\ge\|\dot f\|\) on each smooth piece,
the limit of the ordered polygonal sums is
\(\int\sqrt{\dot t^{\,2}-\|\dot f\|^2}\,ds\).
This is the invariant coefficient path parameter, whose
physical proper-time interpretation requires calibrated coordinates.
Statement: \hyperref[thm:relativity:proper]{the path theorem}.
Derivation: \hyperref[der:relativity:proper:limit]{Eq.~\ref*{der:relativity:proper:limit}};
\hyperref[der:relativity:proper:invariance]{Eq.~\ref*{der:relativity:proper:invariance}}.
The reverse triangle inequality itself is the earlier
\hyperref[card:relativity:reverse-triangle]{classical inequality card}.

\par\smallskip\noindent\textit{Additional linked steps: }\hyperref[der:relativity:proper:merge]{Eq.~\ref*{der:relativity:proper:merge}}; \hyperref[der:relativity:proper:equality]{Eq.~\ref*{der:relativity:proper:equality}}; \hyperref[der:relativity:proper:example]{Eq.~\ref*{der:relativity:proper:example}}.
\end{equationcard}
The path in Figure~\ref{fig:relativity:proper} shows why the endpoints alone do not determine the proper parameter.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=2.5cm,y=.82cm,>=stealth,font=\small]
\draw[->] (-.6,0)--(1.65,0) node[right] {$x_1$};
\draw[->] (0,0)--(0,6.7) node[above] {$t$};
\draw[blue!65!black,very thick,->] (0,0)--(1,3);
\draw[blue!65!black,very thick,->] (1,3)--(0,6);
\draw[orange!80!black,thick,densely dashed,->] (0,0)--(0,6);
\fill (0,0) circle (1.7pt) node[below left] {$(0,0)$};
\fill[blue!65!black] (1,3) circle (1.7pt) node[right] {$(1,3)$};
\fill (0,6) circle (1.7pt) node[above right] {$(0,6)$};
\node[blue!65!black,anchor=west] at (.63,5.0) {$2\sqrt2+2\sqrt2$};
\node[orange!80!black,anchor=east] at (-.1,4.2) {$6$};
\node[anchor=west,align=left] at (.72,.55) {Same endpoints};
\end{tikzpicture}

\caption{Computed two-piece path and its endpoint-only record.
Identical endpoints need not preserve the proper parameter.}
\label{fig:relativity:proper}
\end{figure}
A coefficient path is a specified input, not a law of history or
a sequence selected by the internal clock.

\subsection{Null-scale transport and the observer-pairing condition}
\label{sec:relativity:doppler}
Take the positive scalar-null vector \(x=r(e_{16}+n)\)
of Theorem~\ref{thm:relativity:directions}.
The scale \(r>0\) is not yet a physical frequency.
Let the locally chosen comparison frame vector be a
positive timelike \(u\) with \(q_0^{\rm sq}(u)=1\).
Define the scalar read \(g(x,u)\) by the previously polarized
four-carrier form.
\begin{theorem}[Reciprocal null-scale factors]
\label{thm:relativity:doppler}
For the first-arm boost \(A=A(a,b)\) with
\(a=\cosh\rho,\ b=\sinh\rho\), one has
\begin{equation}
 \frac{r'}r=a+bn_1,\qquad
 e^{-|\rho|}\le\frac{r'}r\le e^{|\rho|},\qquad
 \frac{r'_\pm}{r_\pm}=e^{\pm\rho}
 \quad(n=\pm e_1).
 \label{eq:relativity:doppler}
\end{equation}
The paired read obeys
\begin{equation}
 g(Ax,u)=g(x,A^{-1}u),\qquad g(Ax,Au)=g(x,u).
 \label{eq:relativity:doppler:pair}
\end{equation}
Thus a transformed state relative to a fixed frame and a
common transformation of state and frame are different operations.
Proof: \hyperref[der:relativity:doppler:bounds]{Eq.~\ref*{der:relativity:doppler:bounds}};
\hyperref[der:relativity:doppler:poles]{Eq.~\ref*{der:relativity:doppler:poles}};
\hyperref[der:relativity:doppler:pair]{Eq.~\ref*{der:relativity:doppler:pair}};
\hyperref[der:relativity:doppler:reject]{Eq.~\ref*{der:relativity:doppler:reject}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:doppler}
\textbf{Relativistic Doppler factor.}
For the stated plus-sign action the axial factors are
\(e^{\pm\rho}=\sqrt{(1\pm\beta)/(1\mp\beta)}\).
This derives a null-scale ratio on the specified carrier.
A physical frequency identification requires a calibrated
null wave covector (or its metric dual) and a calibrated
observer pairing. Reversing the boost or exchanging the poles
reverses the factor. A joint frame-state transformation
does not change the scalar pairing.
Statement: \hyperref[thm:relativity:doppler]{the theorem}.
Derivation: \hyperref[der:relativity:doppler:bounds]{Eq.~\ref*{der:relativity:doppler:bounds}};
\hyperref[der:relativity:doppler:poles]{Eq.~\ref*{der:relativity:doppler:poles}};
\hyperref[der:relativity:doppler:pair]{Eq.~\ref*{der:relativity:doppler:pair}};
\hyperref[der:relativity:doppler:reject]{Eq.~\ref*{der:relativity:doppler:reject}}.
\end{equationcard}
Figure~\ref{fig:relativity:doppler} shows the two reciprocal axial factors at the endpoints of the directional scale ratio.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=3.2cm,y=2.1cm,>=stealth,font=\small]
\draw[->] (-1.15,0)--(1.2,0) node[right] {$n_1$};
\draw[->] (-1.1,0)--(-1.1,2.26) node[above] {$r'/r$};
\foreach \v in {.5,1,1.5,2}{\draw[gray!35] (-1.1,\v)--(1.05,\v);\node[anchor=east] at (-1.13,\v) {\pgfmathprintnumber{\v}};}
\foreach \u in {-1,0,1}{\draw (\u,.03)--(\u,-.03) node[below] {\pgfmathprintnumber{\u}};}
\draw[blue!65!black,very thick] (-1,.5)--(1,2);
\fill[blue!65!black] (-1,.5) circle(2pt);
\node[blue!65!black,anchor=south west] at (-.99,.64) {$1/2$};
\fill[blue!65!black] (0,1.25) circle(2pt) node[above left] {$5/4$};
\fill[blue!65!black] (1,2) circle(2pt) node[above left] {$2$};
\end{tikzpicture}

\caption{Computed scale ratio \(5/4+(3/4)n_1\) for
\(-1\le n_1\le1\). The two axial factors are \(1/2\) and \(2\).}
\label{fig:relativity:doppler}
\end{figure}
The scale and azimuthal information must be distinguished;
the direction chart alone is not an inverse state record.

\subsection{A typed energy--momentum--mass coefficient relation}
\label{sec:relativity:shell}
Keep both anchor characters, the complete rim and its earlier
orthogonal slices. On the declared \(N_-\) of
\hyperref[thm:clock:slices:half]{the half-period theorem},
retain \(J=U^3|_{N_-}\) and its normalized antipodal basis \(f_r\)
from \hyperref[der:clock:complex:basis]{the paired-basis equation}.
Use the marked chart
\(w_1=f_1,\ w_2=f_5,\ w_3=-f_3\).
Write \(X=\sum_i(q_iw_i+p_iJw_i)\), \(q,p\in\mathbb R^3\),
\(z=q+ip\). This full six-coordinate chart is invertible on
\(N_-\); it is not a replacement for the complete rim.
Let \(K_{\rm mom}\) fix \(w_i\) and negate \(Jw_i\).
For each \(i=1,2,3\), \(R_i^{\rm mom}\) negates the original
rim addresses \(r\equiv i\pmod3\) and fixes the rest.
These are the three residue groups of four, not the four
diagonal triples. They are specified reading signs, not
new raw automorphisms.
\begin{theorem}[Raw-derived kinematic read]
\label{thm:relativity:shell}
With the earlier positive rim coefficient metric \(g_-\), define
\begin{equation}
\begin{aligned}
\mathcal E&=-\chi_+(X^2),&
m_R&=g_-(X,K_{\rm mom}X),&
m_I&=g_-(X,JK_{\rm mom}X),\\
\Omega(X)&=-\tfrac12\chi_-([X,K_{\rm mom}X]_\mu),&
P_i&=\tfrac12\big(\Omega(X)+\Omega(R_i^{\rm mom}X)\big),&
\mathcal M_{\rm kin}&=\sqrt{m_R^2+m_I^2}.
\end{aligned}
\label{eq:relativity:shell:read}
\end{equation}
Here \([x,y]_\mu=xy-yx\); \(\mathbf P\) denotes the column
with scalar entries \(P_i\). On the stated marked chart,
\(\mathcal E=q^{\mathsf T}q+p^{\mathsf T}p\),
\(\mathbf P=2q\times p\), and
\(\mathcal M_{\rm kin}=|z^{\mathsf T}z|\). Consequently
\begin{equation}
 \boxed{\mathcal E^2=\|\mathbf P\|^2+\mathcal M_{\rm kin}^2}.
 \label{eq:relativity:shell}
\end{equation}
The coefficient vector \(\mathcal E e_{16}+\sum_iP_i e_i\)
belongs to the selected closed positive cone and has scalar square
\(\mathcal M_{\rm kin}^2\). Its full square is not the scalar value alone.
Proof: \hyperref[der:relativity:shell:chart]{Eq.~\ref*{der:relativity:shell:chart}};
\hyperref[der:relativity:shell:metric]{Eq.~\ref*{der:relativity:shell:metric}};
\hyperref[der:relativity:shell:negative]{Eq.~\ref*{der:relativity:shell:negative}};
\hyperref[der:relativity:shell:omega]{Eq.~\ref*{der:relativity:shell:omega}};
\hyperref[der:relativity:shell:signs]{Eq.~\ref*{der:relativity:shell:signs}};
\hyperref[der:relativity:shell:identity]{Eq.~\ref*{der:relativity:shell:identity}};
\hyperref[der:relativity:shell:carrier]{Eq.~\ref*{der:relativity:shell:carrier}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:relativity:mass-shell}
\textbf{Einstein energy--momentum--mass relation, dimensionless form.}
Equation~\ref{eq:relativity:shell} is a kinematic identity
of signed raw-product reads in the marked six-coordinate chart.
It uses \hyperref[card:algebra:lagrange-arm]{the earlier Lagrange identity}
on its real coefficient columns. The map to the four-carrier
preserves the stated scalar shell, not all input information.
No particle mass, conservation law, frequency calibration or
physical velocity is assumed or proved.
Statement: \hyperref[thm:relativity:shell]{the theorem}.
Derivation: \hyperref[der:relativity:shell:chart]{Eq.~\ref*{der:relativity:shell:chart}};
\hyperref[der:relativity:shell:metric]{Eq.~\ref*{der:relativity:shell:metric}};
\hyperref[der:relativity:shell:negative]{Eq.~\ref*{der:relativity:shell:negative}};
\hyperref[der:relativity:shell:omega]{Eq.~\ref*{der:relativity:shell:omega}};
\hyperref[der:relativity:shell:signs]{Eq.~\ref*{der:relativity:shell:signs}};
\hyperref[der:relativity:shell:identity]{Eq.~\ref*{der:relativity:shell:identity}};
\hyperref[der:relativity:shell:carrier]{Eq.~\ref*{der:relativity:shell:carrier}}.

\par\smallskip\noindent\textit{Additional linked steps: }\hyperref[der:relativity:shell:loss]{Eq.~\ref*{der:relativity:shell:loss}}; \hyperref[der:relativity:shell:opposite]{Eq.~\ref*{der:relativity:shell:opposite}}.
\end{equationcard}
\begin{proposition}[Two distinct obstructions to state or conservation recovery]
\label{prop:relativity:shell:loss}
The states \(w_1\) and \(Jw_1\) have the same
\((\mathcal E,\mathbf P,\mathcal M_{\rm kin})=(1,0,1)\)
but opposite \(m_R\). Also \(\mathcal E(2w_1)=4\ne2\mathcal E(w_1)\).
The raw square of \(w_1+Jw_2\) equals that of \(w_1-Jw_2\),
although their momentum columns are opposite and nonzero.
For two \emph{four-carrier} null vectors \(r(e_{16}+n)\),
\(s(e_{16}+n')\), \(r,s>0\), their sum has scalar value
\(2rs(1-\langle n,n'\rangle)\).
This last statement is addition of output vectors, not additivity
of the quadratic state reads.
Proof: \hyperref[der:relativity:shell:loss]{Eq.~\ref*{der:relativity:shell:loss}};
\hyperref[der:relativity:shell:opposite]{Eq.~\ref*{der:relativity:shell:opposite}};
\hyperref[der:relativity:shell:null-sum]{Eq.~\ref*{der:relativity:shell:null-sum}}.
\end{proposition}
Figure~\ref{fig:relativity:shell} separates the coincident and opposite null directions in the scalar square of their sum.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[x=2.2cm,y=1.17cm,>=stealth,font=\small]
\draw[->] (0,0)--(3.4,0) node[right] {$\theta$ (rad)};
\draw[->] (0,0)--(0,4.5) node[above] {$q_0^{\rm sq}$};
\foreach \u in {1,2,3,4}{\draw[gray!35] (0,\u)--(3.15,\u);\node[left] at (0,\u) {\u};}
\draw (1.5708,.035)--(1.5708,-.035) node[below] {$\pi/2$};
\draw (3.14159,.035)--(3.14159,-.035) node[below] {$\pi$};
\draw[blue!65!black,very thick,domain=0:3.14159,samples=100] plot (\x,{2*(1-cos(deg(\x)))});
\fill[blue!65!black] (0,0) circle (1.7pt);
\fill[blue!65!black] (1.5708,2) circle (1.7pt);
\fill[blue!65!black] (3.14159,4) circle (1.7pt) node[above left] {Opposite};
\node[blue!65!black,anchor=west] at (.08,3.9) {$2(1-\cos\theta)$};
\end{tikzpicture}

\caption{Computed scalar square of the sum of two unit-scale
null vectors against their angle in radians. The zero and
opposite-direction cases are distinct; no interaction is inferred.}
\label{fig:relativity:shell}
\end{figure}
Lorentz isometries preserve the scalar on the four-coordinate
output. A lift of a general such action to the full ordered
input state and a dynamical conservation law are separate conditions.

\subsection{Three exterior pairs and the signed six-coordinate comparison}
\label{sec:relativity:triads}
Use the earlier exterior arm basis \(\zeta_i\) of
\hyperref[FR02_NEW_S013_C0001]{the ordered arm-pair record}.
Extend it on the already defined four-carrier by
\(b_i^{\rm Lor}=e_{16}\wedge e_i\) in
\(\bigwedge^2W_{\rm sig}^{\rm alg}\).
The ordinary exterior product is not raw multiplication.
On this declared exterior carrier use the induced symmetric form
\(g_2(x\wedge y,v\wedge w)
=g(x,v)g(y,w)-g(x,w)g(y,v)\).
On \(N_-\) use the restriction
\(S_{\rm pair}=(\operatorname{Sym}(B_-)-\operatorname{Sym}(B_+))|_{N_-}\).
By \hyperref[thm:geometry:slices]{the signed slice theorem}
this equals the centered negative symmetric form on \(N_-\).
It is not the difference of ordered matrices.
\begin{theorem}[Three complete pairs and a signed comparison]
\label{thm:relativity:triads}
Using the earlier normalized \(f_r\), define
\[
u_1=(f_0-f_2+f_4)/\sqrt{12},\quad
u_2=(f_1+f_3)/2,\quad
u_3=(-f_1+f_3+2f_5)/\sqrt{12}.
\]
There is a specified real-linear bijection
\(T_{\rm pair}:N_-\to\bigwedge^2W_{\rm sig}^{\rm alg}\),
\begin{equation}
 T_{\rm pair}u_i=\zeta_i,\qquad
 T_{\rm pair}Ju_i=b_i^{\rm Lor},\qquad
 g_2(T_{\rm pair}x,T_{\rm pair}y)=x^{\mathsf T}S_{\rm pair}y .
 \label{eq:relativity:triads:comparison}
\end{equation}
With the orientation \(e_{16}\wedge e_1\wedge e_2\wedge e_3\)
the induced exterior two-form star satisfies
\(\star\zeta_i=b_i^{\rm Lor},\ \star b_i^{\rm Lor}=-\zeta_i\);
hence \(T_{\rm pair}J=\star T_{\rm pair}\) for this comparison.
No unique basis selection or equality of ordered products follows.
Proof: \hyperref[der:relativity:triads:gram]{Eq.~\ref*{der:relativity:triads:gram}};
\hyperref[der:relativity:triads:rim]{Eq.~\ref*{der:relativity:triads:rim}};
\hyperref[der:relativity:triads:comparison]{Eq.~\ref*{der:relativity:triads:comparison}};
\hyperref[der:relativity:triads:star]{Eq.~\ref*{der:relativity:triads:star}}.
\end{theorem}
\begin{proposition}[The distinguished pair depends on the selected action]
\label{prop:relativity:triads:fixed}
For \(A=A_{e_3}(a,b)\), \(b\ne0\), the exterior action
\(A^{\wedge2}\) fixes the pair \((\zeta_3,b_3^{\rm Lor})\)
pointwise and mixes the other four components in two signed
two-by-two blocks. It preserves \(g_2\) and commutes with the
stated star. Its fixed space has dimension two.
The conjugate \(T_{\rm pair}^{-1}A^{\wedge2}T_{\rm pair}\)
fixes \((u_3,Ju_3)\), but their span is not \(U^2\)-invariant:
\begin{equation}
 \operatorname{rank}[u_3,Ju_3,U^2u_3,U^2Ju_3]=4 .
 \label{eq:relativity:triads:clock}
\end{equation}
A boost on another arm fixes that arm's corresponding exterior pair.
The ordered difference \(B_--B_+\) cannot replace \(S_{\rm pair}\):
its readings at \((f_0,f_3)\) and \((f_3,f_0)\) are \(-2,2\).
Proof: \hyperref[der:relativity:triads:action]{Eq.~\ref*{der:relativity:triads:action}};
\hyperref[der:relativity:triads:fixed]{Eq.~\ref*{der:relativity:triads:fixed}};
\hyperref[der:relativity:triads:clock]{Eq.~\ref*{der:relativity:triads:clock}};
\hyperref[der:relativity:triads:ordered]{Eq.~\ref*{der:relativity:triads:ordered}}.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:relativity:bivector-action}
\textbf{Lorentz bivector transformation (exterior-square representation).}
The classical construction \(A^{\wedge2}(x\wedge y)=Ax\wedge Ay\)
uses the real four-carrier and its induced determinant form.
Here its six basis coefficients and the specified signed comparison
with the full \(N_-\) slice give a fixed pair for a selected axial
boost, with no universal choice of a distinguished pair.
This is a local representation, not a proof of a field equation
or of a general Hodge connection.
Statement: \hyperref[thm:relativity:triads]{comparison theorem};
\hyperref[prop:relativity:triads:fixed]{fixed-pair proposition}.
Derivation: \hyperref[der:relativity:triads:gram]{Eq.~\ref*{der:relativity:triads:gram}};
\hyperref[der:relativity:triads:rim]{Eq.~\ref*{der:relativity:triads:rim}};
\hyperref[der:relativity:triads:comparison]{Eq.~\ref*{der:relativity:triads:comparison}};
\hyperref[der:relativity:triads:star]{Eq.~\ref*{der:relativity:triads:star}};
\hyperref[der:relativity:triads:action]{Eq.~\ref*{der:relativity:triads:action}};
\hyperref[der:relativity:triads:fixed]{Eq.~\ref*{der:relativity:triads:fixed}};
\hyperref[der:relativity:triads:clock]{Eq.~\ref*{der:relativity:triads:clock}};
\hyperref[der:relativity:triads:ordered]{Eq.~\ref*{der:relativity:triads:ordered}}.
\end{equationcard}
Figure~\ref{fig:relativity:triads} identifies the two mixed pairs and the fixed pair for the specified axis.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[>=stealth,font=\small]
\foreach \i in {1,2,3}{
 \node[draw,rounded corners,minimum width=1.65cm,minimum height=.68cm] (z\i) at (2.45*\i,1.8) {$\zeta_{\i}$};
 \node[draw,rounded corners,minimum width=1.65cm,minimum height=.68cm] (b\i) at (2.45*\i,0) {$b_{\i}^{\rm Lor}$};
}
\draw[<->,thick,blue!65!black] (z1.south)--(b2.north);
\draw[<->,thick,orange!80!black] (z2.south)--(b1.north);
\draw[green!45!black,thick,rounded corners] (6.4,-.55) rectangle (8.3,2.35);
\node[green!45!black,anchor=north,align=center] at (7.35,-.68) {Fixed pair};
\node[align=center] at (4.0,2.9) {Two crossed blocks, diagonal coefficient $a$};
\node[blue!65!black,anchor=west] at (1.6,-.65) {$\zeta_1\leftrightarrow b_2^{\rm Lor}: -b$};
\node[orange!80!black,anchor=west] at (1.6,-1.12) {$\zeta_2\leftrightarrow b_1^{\rm Lor}: +b$};
\node[align=center] at (4.0,-1.72) {All six coordinates retained};
\end{tikzpicture}

\caption{Schematic of the complete six-component exterior action
on the chosen third axis. The crossed blocks are not missing
components; the third pair is fixed under this action only.}
\label{fig:relativity:triads}
\end{figure}
This exterior comparison uses a declared construction on the
four-carrier and the full six-dimensional slice. It does not
establish a connection, a field law, or compatibility with
the weighted response.

\subsection{Reciprocal axial scales versus the separate weighted response}
\label{sec:relativity:response}
Retain \(e_{16}^2=e_0\), the finite ladder and the fixed
source-aligned response \(D=\Delta_{\rm MSD}\).
The reciprocal axial scale construction of
Theorem~\ref{thm:relativity:rapidity} is not the separate
address ladder \(W_{\rm addr}\).
\begin{proposition}[A spectral obstruction to a response--boost identification]
\label{prop:relativity:response:spectrum}
For \(u>0\), the previously specified response comparison
\(S_D(u)=\exp(-uD)\)
has no eigenvalue greater than one. Every nonidentity positive
axial boost has a reciprocal pair of positive eigenvalues,
one strictly greater than one. Hence no invariant subspace
of this response admits a similarity to such a boost.
The same obstruction applies to the exterior-square representation
of a nonidentity positive axial boost. The separate address ladder
has every eigenvalue strictly greater than one, so it also cannot
be similar on an invariant subspace to either complete boost action.
Furthermore, if the restriction of \(S_D(u)\) to an invariant
real subspace preserves any nondegenerate symmetric form, the
subspace lies in the uniform neutral line.
Proof: \hyperref[der:relativity:response:spectrum]{Eq.~\ref*{der:relativity:response:spectrum}};
\hyperref[der:relativity:response:similarity]{Eq.~\ref*{der:relativity:response:similarity}};
\hyperref[der:relativity:response:neutral]{Eq.~\ref*{der:relativity:response:neutral}}.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:relativity:spectral-mapping}
\textbf{Spectral mapping for the matrix exponential.}
The standard exponential spectral identity is applied to
the previously established positive semidefinite response.
Its spectrum is contrasted with the reciprocal eigenvalues
of the axial isometry, not identified with them.
Statement: \hyperref[prop:relativity:response:spectrum]{the proposition}.
Derivation: \hyperref[der:relativity:response:spectrum]{Eq.~\ref*{der:relativity:response:spectrum}};
\hyperref[der:relativity:response:similarity]{Eq.~\ref*{der:relativity:response:similarity}};
\hyperref[der:relativity:response:neutral]{Eq.~\ref*{der:relativity:response:neutral}}.
\end{equationcard}
The fixed-cone obstructions for the separate ladder and
weighted response are already established in
Theorems~\ref{thm:geometry:lambda:cone} and
\ref{thm:geometry:damping:cone}. A simultaneous change of
frame remains distinct from preservation of a fixed form.

\subsection{Exact obstruction to a closed kinematic record}
\label{sec:relativity:record}
Retain the full rim and its three clock slices. Define the
kinematic read on \(N_-\) by the already established
\((\mathcal E,\mathbf P,\mathcal M_{\rm kin})\) of
Theorem~\ref{thm:relativity:shell}. The following distinguishes
that nonlinear read from a faithful six-coordinate chart.
\begin{proposition}[No linear rim record of intermediate rank closes under the fixed pair]
\label{prop:relativity:record:rank}
Any real linear rim record of rank four or six fails to
admit induced actions for both \(U,D\). In particular, neither
the four diagonal record nor the six-coordinate antipodal
record closes under the fixed pair, even if followed by
an invertible comparison on its output.
Proof: \hyperref[der:relativity:record:rank]{Eq.~\ref*{der:relativity:record:rank}}.
\end{proposition}
\begin{proposition}[The kinematic read loses a clock-relevant phase]
\label{prop:relativity:record:phase}
The two states \(w_1,Jw_1\) have equal kinematic records.
However the supplementary signed read \(m_R\) separates them.
Thus no function of the kinematic record alone recovers the
complete signed quadratic read. Equality of these records alone does not establish a factorization
of a weighted response.
Proof: \hyperref[der:relativity:record:phase]{Eq.~\ref*{der:relativity:record:phase}}.
\end{proposition}
\begin{theorem}[A closed clock action on the marked kinematic record]
\label{thm:relativity:record:clock}
On \(N_-\), define the cyclic coordinate permutation
\(C_{\rm cyc}(q_1,q_2,q_3)^{\mathsf T}=(q_3,q_1,q_2)^{\mathsf T}\).
The actual clock satisfies
\begin{equation}
 (\mathcal E,\mathbf P,\mathcal M_{\rm kin})(UX)
 =(\mathcal E(X),C_{\rm cyc}\mathbf P(X),\mathcal M_{\rm kin}(X)),
 \qquad (m_R,m_I)(UX)=-(m_R,m_I)(X).
 \label{eq:relativity:record:clock}
\end{equation}
This is a closed action on the kinematic record, although
it cannot reconstruct the signed quadratic phase.
Proof: \hyperref[der:relativity:record:clock-chart]{Eq.~\ref*{der:relativity:record:clock-chart}};
\hyperref[der:relativity:record:clock-action]{Eq.~\ref*{der:relativity:record:clock-action}}.
\end{theorem}
\begin{proposition}[A fixed weighted budget does not factor through even the phase-augmented record]
\label{prop:relativity:record:budget}
For \(X=w_1+w_2\) and \(Y=w_1-w_2\) the five reads
\((\mathcal E,\mathbf P,\mathcal M_{\rm kin},m_R,m_I)\)
agree. Nevertheless the derivative at \(u=0\) of the
full-rim coefficient-square budget along the selected
\(S_D(u)\) differs:
\begin{equation}
 \left.\frac{d}{du}\big(\|S_D(u)X\|^2-\|S_D(u)Y\|^2\big)
 \right|_{u=0}
 =-8\left(\gamma_\Lambda^{-44}
 -\tfrac12(\gamma_\Lambda^{-102}+\gamma_\Lambda^{-114})\right)<0 .
 \label{eq:relativity:record:budget}
\end{equation}
Thus neither read suffices for that budget, even initially.
The norm here is on the complete rim, not a projection of
a response output back into \(N_-\).
Proof: \hyperref[der:relativity:record:budget-fibre]{Eq.~\ref*{der:relativity:record:budget-fibre}};
\hyperref[der:relativity:record:budget-edges]{Eq.~\ref*{der:relativity:record:budget-edges}};
\hyperref[der:relativity:record:budget-derivative]{Eq.~\ref*{der:relativity:record:budget-derivative}}.
\end{proposition}
Figure~\ref{fig:relativity:record-response} distinguishes equality of the retained records from equality of the weighted response budget.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[>=stealth,font=\small]
\node[draw,rounded corners,align=center,minimum width=3.5cm] (x) at (-3.0,2.1) {$X=w_1+w_2$};
\node[draw,rounded corners,align=center,minimum width=3.5cm] (y) at (3.0,2.1) {$Y=w_1-w_2$};
\node[draw,rounded corners,align=center,minimum width=5.4cm] (read) at (0,.35) {Same augmented kinematic record\\$(2,0,2,2,0)$};
\draw[->,thick,blue!65!black] (x.south)--(read.north west);
\draw[->,thick,blue!65!black] (y.south)--(read.north east);
\node[draw,rounded corners,align=center] (clk) at (0,-1.2) {Same record after $U$};
\draw[->,thick,blue!65!black] (read)--(clk);
\node[draw,rounded corners,align=center,text=red!65!black] (budget) at (0,-2.8) {Different initial norm derivatives under $S_D(u)$\\$-8w_1^{\mathsf T}Dw_2<0$ (difference)};
\draw[dashed,red!65!black,->] (x.west)--(-5.05,2.1)--(-5.05,-2.8)--(budget.west);
\draw[dashed,red!65!black,->] (y.east)--(5.05,2.1)--(5.05,-2.8)--(budget.east);
\end{tikzpicture}

\caption{Schematic of two input states with identical kinematic and
signed quadratic records. Their clock records remain equal;
the initial full-rim coefficient-square budget distinguishes them
under the fixed weighted comparison.}
\label{fig:relativity:record-response}
\end{figure}
The general linear factorization criterion belongs to
\hyperref[prop:bridges:common:fibre]{the earlier record theorem};
its application here does not extend it to nonlinear records.

\subsection{Exact scope of the relativistic coefficient construction}
\label{sec:relativity:scope}
The central relation \(e_{16}^2=e_0\) and the negative arm
squares give the signed scalar form, with its full-square
distinction retained. The Lorentz group, its infinitesimal
algebra and its axial families are characterized in
Theorems~\ref{thm:relativity:isometries},
\ref{thm:relativity:generators} and \ref{thm:relativity:axes}.
\begin{proposition}[No unique axial selection from interval preservation]
\label{prop:relativity:scope:selection}
Even fixing a marked unit arm, the positive-sheet proper
isometry condition alone permits infinitely many distinct
axial actions. The identity and nonidentity actions satisfy
the same form criterion, but differ as raw-product symmetries.
Proof: \hyperref[der:relativity:scope:selection]{Eq.~\ref*{der:relativity:scope:selection}}.
\end{proposition}
Figure~\ref{fig:relativity:scope} separates the established coefficient constructions from the additional conditions needed for physical identification.
\begin{figure}[htbp]
\centering\begin{tikzpicture}[>=stealth,font=\small]
\node[draw,rounded corners,align=center] (raw) at (0,3) {Ordered algebra\\$e_{16}^2=e_0$};
\node[draw,rounded corners,align=center] (form) at (0,1.5) {Signed coefficient form};
\node[draw,rounded corners,align=center] (lor) at (-2.9,0) {Lorentz isometries\\and cone order};
\node[draw,rounded corners,align=center] (read) at (2.9,0) {Specified readers\\and comparisons};
\draw[->] (raw)--(form);\draw[->] (form)--(lor);\draw[->] (form)--(read);
\node[draw,dashed,rounded corners,align=center] (phys) at (0,-1.8) {Physical interpretation requires\\calibration, observers and dynamics};
\draw[dashed,->] (lor)--(phys);\draw[dashed,->] (read)--(phys);
\end{tikzpicture}

\caption{Schematic separation of the exact coefficient constructions
from the additional identification conditions. Arrows denote
logical dependence, not physical evolution.}
\label{fig:relativity:scope}
\end{figure}
The rest-line and path formulas require specified comparison
procedures; the null-scale and kinematic-shell formulas
require their declared readers. The diagonal and exterior
comparisons preserve their specified forms, but do not identify
raw multiplication, fixed clock or weighted response.
The algebraic cone order does not establish propagation or
an orientation of physical history. An identification with
measured space and time would require a calibration, a
specified observer interpretation and a demonstrated law
for propagation and measurement. A conservation law would
require a defined dynamics and proof of invariance under it.
None is inferred from the coefficient identities alone.

\clearpage\subsection*{Relativistic coefficient notation}
\label{sec:relativity:notation}
\begin{longtable}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule Symbol & Meaning in this section\\\midrule\endfirsthead
\toprule Symbol & Meaning in this section\\\midrule\endhead
\bottomrule\endlastfoot
\(e_0,\ldots,e_{16};\,V_{17},0_V\)&Original basis, real algebra and additive zero. The multiplicative unit is \(e_0\).\\
\(C_{\rm anc},F_{\rm arm},R_{\rm addr}\)&Earlier anchor, arm and rim carriers.\\
\(W_{\rm sig}^{\rm alg}\)&Earlier four-carrier \(\mathbb Re_{16}\oplus F_{\rm arm}\) (\ref{sec:geometry:arm:cone}).\\
\(q_0^{\rm sq},q_-,[e_i],\operatorname{Sq}\)&Existing scalar square coefficient, negative signed reading, basis coefficient and raw square map.\\
\(U,D=\Delta_{\rm MSD},\Pi_3,V_D,T_{\rm geom}\)&Existing clock, weighted response, diagonal average, sum carrier and specified isometry; see \ref{thm:geometry:diagonal:isometry}.\\
\(x,y,z,f,h,n,n_i\), \allowbreak \(t,x_i,k,r,s,u,v\)&Local elements, arm or anchor coordinates, target coefficient, auxiliary scalar root, norm or scale; \(h\) in the recovery equation is not the alternating column.\\
\(G,M,A,B,A_D,A(a,b)\)&Local coefficient form, form defect, linear maps, conjugate isometry and axial matrix (\ref{thm:relativity:isometries}, \ref{thm:relativity:diagonal:transport}); \(G\) is not a physical constant.\\
\(a,b,\beta,r',n'_i\)&Local axial coefficients, signed ratio \(b/a\), transformed scale and direction coordinates.\\
\(\preceq,g,\langle\cdot,\cdot\rangle,\|\cdot\|\)&Chosen cone order, signed polarization, real positive arm coefficient pairing and its norm.\\
\(K_i^{\rm Lor},J_{ij}^{\rm Lor}\)&Three boost and three rotation generators on the marked four-carrier; \(i,j=1,2,3,\ J_{ji}^{\rm Lor}=-J_{ij}^{\rm Lor}\). Not raw left multipliers (\ref{eq:relativity:generators:definition}).\\
\(X,H,\alpha,u,v,M_{ij},\delta_{ij}\)&Proof-local tangent matrix, its blocks, scalar, columns, matrix units and Kronecker symbol. Matrix index zero denotes the coefficient of \(e_{16}\).\\
\(K(n),A_n(a,b),A_1,A_2\)&Local directional generator, axial action and specified test instances; \(n\) is a unit arm, not the collective arm.\\
\(\rho,\sigma,\varphi,\lambda_k\)&Local real rapidities and the earlier golden root and ladder (\(0\le k\le16\)); no change to their definitions.\\
\(\mathbf v,v_i,t',f_i,f'_i,\beta_j,\beta_{\rm comp}\)&Local full dimensionless arm ratio, components, transformed scale, arm coefficients and composition ratios.\\
\(I,O(1,3),\mathfrak{so}(1,3)\), \allowbreak \(\det,\ker,\operatorname{rank}\)&Identity on declared carrier, conventional group and Lie algebra, determinant, linear kernel and rank.\\
\(n,\ell,\ell',\Delta t,\Delta t',\Delta x_\parallel\)&Local unit arm, separation of two parallel rest lines, transformed simultaneous separation and anchor/axial differences (Theorem~\ref{thm:relativity:rest}).\\
\(\tau_{\rm prop},x_j,v_j,c_j,m,s_j,\Delta s_j,\bar v_j\)&Coefficient proper parameter of an ordered positive-cone path, its points and increments, local nonnegative coefficients, count and partition/average derivative notation (Theorem~\ref{thm:relativity:proper}). The parameter \(s\) is not a clock tick.\\
\(u,r,r'_\pm,r_\pm,\dot x,\dot t,\dot f\)&Local positive unit timelike comparison vector, ray scales and derivatives of the prescribed continuous path; no measured observer or frequency is assumed.\\
\(N_-,J,f_r,g_-,B_\pm,\chi_\pm\)&Earlier antipodal slice, restricted quarter-clock, normalized antipodal basis, positive metric on that slice, ordered signed matrices and anchor characters. Neither \(N_-\) nor the clock is an anchor idempotent.\\
\(w_i,X,q,p,z,i\)&Local signed-permuted complex chart on \(N_-\), input state, two real coordinate columns, their complex column and the imaginary unit where used as such. The scalar \(i\) in a summation denotes an index.\\
\(K_{\rm mom},R_i^{\rm mom}\)&Marked conjugation and address-sign involutions used in the momentum read; not raw automorphisms.\\
\(\mathcal E,\mathbf P,P_i,\mathcal M_{\rm kin},m_R,m_I,\Omega\)&Nonnegative energy coefficient, three-component momentum column and its entries, nonnegative mass coefficient, two real components of the complex quadratic read and the summed negative-character commutator read (Theorem~\ref{thm:relativity:shell}).\\
\([\, ,\,]_\mu,C_{11},C_{22},T,[B_-]_{\rm mom},\theta\)&Earlier raw commutator, local chart blocks of the ordered negative matrix, and coefficient angle in radians for the null-sum graph. \(T\) is local to the derivation of the momentum read.\\
\(\zeta_i,b_i^{\rm Lor},\bigwedge^2 W_{\rm sig}^{\rm alg},g_2\)&Earlier exterior arm basis, anchor--arm exterior pairs, ordinary exterior-square carrier and its induced symmetric determinant pairing. The exterior product is distinct from raw multiplication.\\
\(S_{\rm pair},u_i,Ju_i,T_{\rm pair}\)&Local restriction of the symmetric character difference, specified normalized signed comparison basis and its bijection to the six exterior coefficients (Theorem~\ref{thm:relativity:triads}).\\
\(\star,\mathrm{vol},A^{\wedge2},M_{0:3}\)&Oriented exterior star on the stated four-carrier, its chosen volume element, induced exterior action and first-four-row minor in the clock-rank witness; no generic identification with \(J\).\\
\(S_D(u),u,\gamma_\Lambda,\beta_\Lambda,W_{\rm addr}\)&Earlier selected dimensionless response comparison, comparison parameter, positive half-step and ladder step, and separate address ladder; no identification with a boost.\\
\(d_j,L,A_L,H_{\rm met},\nu_j\)&Local response eigenvalues, invariant real subspace, restricted action, nondegenerate symmetric form on it and restricted eigenvalues. The \(\nu_j\) are not ladder rungs.\\
\(C_{\rm cyc}\)&Cyclic permutation of the three marked momentum-chart coordinates, \((q_1,q_2,q_3)\mapsto(q_3,q_1,q_2)\); used for the induced clock action only (\ref{thm:relativity:record:clock}).\\
\end{longtable}

\clearpage
\section{Quantum structures from the rim}
\label{sec:quantum:rim}
The raw multiplication and the structural rim clock furnish typed mathematical carriers. Every quantum state, channel, composite, and dynamics below is distinguished from its additional assumptions.
\subsection{The rim carrier, its three slices and admissible observations}
\label{sec:quantum:carrier}
The starting relations are \(e_{16}^2=e_0\) and \(e_j^2=-e_0\) for \(1\leq j\leq15\), where \(e_0\) is the multiplicative unit, not the additive zero \(0_V\). Use the previously established subspaces \(C_{\rm anc},F_{\rm arm},R_{\rm addr}\), the signed anchor readers \(\chi_\pm\), and the address clock \(U\ne L_{e_{16}}\). The four diagonal groups, four ordered parity channels and admitted separations 1--4 retain their definitions; the raw products at separations 5 and 6 vanish. The ladder and weighted response are distinct operators, not modifications of the raw table.

By the three-slice and half-period theorems (\hyperref[thm:clock:slices:three]{Theorem~\ref*{thm:clock:slices:three}}, \hyperref[thm:clock:slices:half]{Theorem~\ref*{thm:clock:slices:half}}), the real rim splits into the three actual invariant carriers \(\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,\mathcal S^{\rm clk}_{\rm osc}\) of dimensions \(3,3,6\). The last is precisely \(N_-=\ker(U^6+I_R)\), while the first two sum to \(N_+=\ker(U^6-I_R)\). Figure~\ref{fig:quantum:rim} illustrates the retained antipodal coordinates; it is an address diagram, not a spatial embedding.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=0.87]
\draw[gray!55] (0,0) circle (2.1);
\foreach \j in {0,...,5}{\pgfmathtruncatemacro{\k}{\j+6}\draw[teal!55,dashed] ({30*\j}:2.1)--({30*\k}:2.1);}
\foreach \r in {0,...,11}{\pgfmathtruncatemacro{\n}{4+\r}\fill[blue!65!black] ({30*\r}:2.1) circle (1.8pt);\node at ({30*\r}:2.55) {$e_{\n}$};}
\node[align=left,anchor=west] at (3.35,1.55) {\textbf{Full rim:} 12 real coordinates};
\node[align=left,anchor=west] at (3.35,.65) {$N_+$: antipodal sums (6)};
\node[align=left,anchor=west] at (3.35,-.05) {$N_-$: antipodal differences (6)};
\node[align=left,anchor=west] at (3.35,-.95) {$J=U^3|_{N_-}$; $J^2=-I$};
\node[align=left,anchor=west] at (3.35,-1.65) {$N_-\simeq\mathbb C^3$};
\end{tikzpicture}
\caption{Schematic address circle and antipodal pairs. The picture describes the clock indexing, not a two-dimensional realization of the rim.}\label{fig:quantum:rim}
\end{figure}

\begin{proposition}[The oscillating carrier is a linear sector, not a raw subalgebra]
\label{prop:quantum:carrier:raw}
For \(x\in N_+,y\in N_-\), both ordered raw products vanish. For \(y\in N_-\), its square belongs to the anchor plane and need not vanish. In particular
\begin{equation}
N_+N_-=N_-N_+=\{0_V\},\qquad (e_4-e_{10})^2=-2e_0\notin N_- .
\label{eq:quantum:carrier:raw}
\end{equation}
Proof: \hyperref[der:quantum:carrier:cross]{Eq.~\ref*{der:quantum:carrier:cross}}; \hyperref[der:quantum:carrier:square]{Eq.~\ref*{der:quantum:carrier:square}}.
\end{proposition}

The six-dimensional sector is not obtained by deleting the other six addresses. The accepted window readers \(\mathscr T_d\) of \hyperref[thm:clock:18:window]{Theorem~\ref*{thm:clock:18:window}} have ranks \(6,4,6,6\) on \(N_-\); the exact six-port inverse is owned by \hyperref[der:clock:18:inverse]{Eq.~\ref*{der:clock:18:inverse}}.
\begin{proposition}[A same-size replacement does not preserve the state record]
\label{prop:quantum:carrier:rows}
Replace the two window-one rows in that six-port reader by the next two window-two rows. The resulting \(6\times6\) map has rank four and annihilates the axial plane \(\Phi_4\). In contrast the original map has determinant 200 in the unnormalized antipodal basis. Figure~\ref{fig:quantum:readers} shows the selected entries. Proof: \hyperref[der:quantum:carrier:rows]{Eq.~\ref*{der:quantum:carrier:rows}}.
\end{proposition}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=0.54cm,y=0.48cm]
\foreach \row [count=\r from 0] in {{-1,0,-1,3,0,3},{-3,-1,0,-1,3,0},{0,-3,-1,0,-1,3},{-3,0,-3,-1,0,-1},{-2,0,1,2,2,1},{-1,-2,0,1,2,2}}{
\foreach \v [count=\c from 0] in \row {\ifnum\v<0\fill[blue!23] (\c,-\r) rectangle ++(1,-1);\else\ifnum\v>0\fill[orange!27] (\c,-\r) rectangle ++(1,-1);\else\fill[gray!9] (\c,-\r) rectangle ++(1,-1);\fi\fi\node at (\c+.5,-\r-.5) {\small\v};}}
\draw[gray] (0,0) grid (6,-6);\draw[thick] (0,-4)--(6,-4);
\node[anchor=west] at (6.25,-2) {Window 2: four rows};
\node[anchor=west] at (6.25,-5) {Window 1: two rows};
\node[anchor=west] at (6.25,-6.45) {$\det M_6=200$};
\end{tikzpicture}
\caption{Exact six-port matrix in the unnormalized antipodal basis. Signed integer entries, not probabilities. Replacing the last two rows by more window-two rows gives rank four.}\label{fig:quantum:readers}
\end{figure}

No measurement law follows from the availability or injectivity of a linear reader.

\subsection{Complex scalars, phase transport and the domain of the complex structure}
\label{sec:quantum:complex}
Use \(J=U^3|_{N_-}\), with \(J^2=-I_{N_-}\) and \(J^{\mathsf T}=-J\) from \hyperref[thm:clock:complex:kahler]{Theorem~\ref*{thm:clock:complex:kahler}}. The same symbol must not be used for a complex structure on all of \(R_{\rm addr}\); the full quarter-clock is \(J_4=U^3\), whose square is \(U^6\). Neither the two anchor idempotents nor the three full-rim spectral slices are extra complex coordinates. In the previously normalized real basis \(f_j=(e_{4+j}-e_{10+j})/\sqrt2\), \(0\leq j\leq5\), write
\[
x=\sum_{j=0}^2(q_j f_j+p_j f_{j+3}),\qquad z=(q_j+ip_j)_{j=0}^2 .
\]
The scalars \(q_j,p_j\) are local real coefficients; \(i\) acts as \(J\), not as raw multiplication by an element.

\begin{theorem}[Exact complex one-tick matrix and clock-only boundary]
\label{thm:quantum:complex:tick}
In these complex coordinates the restriction of \(U\) is unitary and is represented by
\begin{equation}
U|_{N_-}\longleftrightarrow
\begin{pmatrix}0&0&i\\1&0&0\\0&1&0\end{pmatrix},\qquad \det_{\mathbb C}(tI-U|_{N_-})=t^3-i.
\label{eq:quantum:complex:tick}
\end{equation}
Its real generated polynomial algebra has dimension six and its complex polynomial algebra dimension three; neither is the full algebra of complex endomorphisms. Proof: \hyperref[der:quantum:complex:action]{Eq.~\ref*{der:quantum:complex:action}}; \hyperref[der:quantum:complex:polynomial]{Eq.~\ref*{der:quantum:complex:polynomial}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:clock-polynomial}
\textbf{Companion matrix: the restricted clock.} On the paired address frame the complex clock has cubic polynomial \(t^3-i\); over the real coefficient space the minimal polynomial is \(t^6+1\). This fixes the clock spectrum, not the entire operator algebra.
Statement: \hyperref[thm:quantum:complex:tick]{the result}. Derivation: \hyperref[der:quantum:complex:action]{Eq.~\ref*{der:quantum:complex:action}}; \hyperref[der:quantum:complex:polynomial]{Eq.~\ref*{der:quantum:complex:polynomial}}.
\end{equationcard}

The three rank-two real modes of \hyperref[thm:clock:complex:modes]{Theorem~\ref*{thm:clock:complex:modes}} are complex lines within this carrier. Their sum, not any one of them, is \(N_-\). A selected sum of two such lines is a two-dimensional complex subspace; it is neither a separately generated factor of a tensor product nor automatically an identification with any independently defined two-complex-dimensional carrier. No composite system is supplied by this dimension count.

\subsection{The positive, alternating and Hermitian forms from the raw reading}
\label{sec:quantum:forms}
Let \(Q_\pm(x,y)=\chi_\pm(xy)\) be the ordered anchor forms. The symmetric part \(S_{\rm addr}\) of the positive-character rim matrix is not a positive inner product on the full rim. Its restriction to the negative half-period sector is different.
\begin{theorem}[Positive real and Hermitian readings on the negative sector]
\label{thm:quantum:forms:raw}
For \(x,y\in N_-\), the coefficient inner product \(g_-\) equals the negative symmetrized raw reading:
\begin{equation}
g_-(x,y)=-\tfrac12\chi_+(xy+yx),\qquad \omega(x,y)=g_-(Jx,y),\qquad
h(x,y)=g_-(x,y)+i\omega(x,y).
\label{eq:quantum:forms:raw}
\end{equation}
The convention is conjugate-linear in the first argument, linear in the second, exactly as in \hyperref[eq:clock:complex:kahler]{Eq.~\ref*{eq:clock:complex:kahler}}. With \(ix=Jx\), \(h(x,x)>0\) for \(x\ne0\), and \(\omega(x,Jx)=g_-(x,x)\). In particular
\begin{equation}
h(x,y)=-\tfrac12\chi_+(xy+yx)-\tfrac i2\chi_+((Jx)y+y(Jx)).
\label{eq:quantum:forms:hermitian}
\end{equation}
Proof of the new raw identity: \hyperref[der:quantum:forms:restriction]{Eq.~\ref*{der:quantum:forms:restriction}}; \hyperref[der:quantum:forms:raw-h]{Eq.~\ref*{der:quantum:forms:raw-h}}. The previously established Hermitian and alternating compatibility is used through \hyperref[der:clock:complex:form]{Eq.~\ref*{der:clock:complex:form}} rather than proved a second time.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:hermitian-form}
\textbf{Hermitian inner product and compatible symplectic form.} The standard finite-dimensional Hermitian form \(z^\dagger w\) is obtained on the specific complex carrier from the real raw reading and the restricted quarter-clock. Its real part is positive and its imaginary part is the nondegenerate alternating form in \hyperref[eq:quantum:forms:raw]{Eq.~\ref*{eq:quantum:forms:raw}}. The raw contribution is the restriction identity \hyperref[der:quantum:forms:restriction]{Eq.~\ref*{der:quantum:forms:restriction}} and its Hermitian extension \hyperref[der:quantum:forms:raw-h]{Eq.~\ref*{der:quantum:forms:raw-h}}; the general compatibility is the previously established result. A positive norm alone supplies no probability measure or rule of state reduction.
\end{equationcard}
Finite dimensionality gives completeness for the norm induced by \(h\). This identifies a mathematical complex Hilbert space, not a physical choice of states or observables.

\subsection{Phase-sensitive raw information and quadratic state records}
\label{sec:quantum:phase}
In the complex coordinates of \hyperref[sec:quantum:complex]{Section~\ref*{sec:quantum:complex}}, let \(\rho(z)=zz^\dagger\) and \(\sigma_{\rm ph}(z)=zz^{\mathsf T}\). These are two different algebraic records; only the first is positive Hermitian, and it has trace one only when \(\|z\|=1\). The second is complex symmetric, not a density matrix.
\begin{theorem}[Equal absolute records with distinct signed raw squares]
\label{thm:quantum:phase:witness}
Let \(x=(e_4-e_{10}+e_6-e_{12})/2\) and \(y=Jx\). Both have norm one and \(\rho(z(x))=\rho(z(y))\), so all squared absolute complex linear readings agree. However
\begin{equation}
x^2=-2e_0+e_{16},\quad y^2=-e_{16},\quad
\chi_+(x^2)=\chi_+(y^2)=-1,\quad \chi_-(x^2)=-3,\quad \chi_-(y^2)=1.
\label{eq:quantum:phase:witness}
\end{equation}
Their signed phase records differ: \(\sigma_{\rm ph}(z(y))=-\sigma_{\rm ph}(z(x))\). Proof: \hyperref[der:quantum:phase:squares]{Eq.~\ref*{der:quantum:phase:squares}}; \hyperref[der:quantum:phase:orbit]{Eq.~\ref*{der:quantum:phase:orbit}}. Figure~\ref{fig:quantum:phase} displays the actual raw coefficients.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:signed-phase}
\textbf{Second moments and signed phase.} Two RAW-derived columns differing by a quarter phase have equal density but negative-anchor square readings \(-3\) and \(1\). The paired real moment separates the Hermitian and symmetric complex records; the signed probe is not a density observable.
Statement: \hyperref[thm:quantum:phase:witness]{the result}. Derivation: \hyperref[der:quantum:phase:squares]{Eq.~\ref*{der:quantum:phase:squares}}; \hyperref[der:quantum:phase:orbit]{Eq.~\ref*{der:quantum:phase:orbit}}; \hyperref[der:quantum:phase:blocks]{Eq.~\ref*{der:quantum:phase:blocks}}.
\end{equationcard}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.12cm,y=.62cm]
\draw[->] (0,-3.35)--(0,1.65) node[above]{\small Reading (dimensionless)};\draw[gray] (0,0)--(6.1,0);
\foreach \v in {-3,-2,-1,1}{\draw[gray!55] (0,\v)--(6,\v);\node[anchor=east] at (0,\v){\small\v};}
\foreach \x/\v in {0.4/-2,1.8/1,3.2/-1,4.6/-3}{\fill[blue!65!black] (\x,0) rectangle ++(.36,\v);}
\foreach \x/\v in {.82/0,2.22/-1,3.62/-1,5.02/1}{\fill[orange!80!black] (\x,0) rectangle ++(.36,\v);}
\foreach \x/\t in {.8/{[e_0]w^2},2.2/{[e_{16}]w^2},3.6/{\chi_+(w^2)},5.0/{\chi_-(w^2)}}{\node at (\x,-3.55) {$\t$};}
\fill[blue!65!black] (1.2,1.9) rectangle ++(.25,.24);\node[anchor=west] at (1.5,2.02){$x$};
\fill[orange!80!black] (3,1.9) rectangle ++(.25,.24);\node[anchor=west] at (3.3,2.02){$Jx$};
\end{tikzpicture}
\caption{Exact signed raw-square coefficient readings for the two unit vectors. The positive-character reading agrees, while the negative-character reading differs. The bars are dimensionless algebraic values.}\label{fig:quantum:phase}
\end{figure}

\begin{theorem}[The complete real second moment splits into two distinct records]
\label{thm:quantum:phase:moment}
Write the real coefficient column as \(x=(q,p)\) in the normalized paired basis. For a complex Hermitian matrix \(A\) and a complex symmetric matrix \(B\) define the real matrix representations \(\mathcal R_{\rm mom}(A)\) and \(\mathcal A_{\rm mom}(B)\) by the block formulas in \hyperref[der:quantum:phase:blocks]{Eq.~\ref*{der:quantum:phase:blocks}}. Then
\begin{equation}
2xx^{\mathsf T}=\mathcal R_{\rm mom}(\rho)+\mathcal A_{\rm mom}(\sigma_{\rm ph}),\quad
\mathcal R_{\rm mom}(\rho)=xx^{\mathsf T}+Jxx^{\mathsf T}J^{\mathsf T},\quad
\mathcal A_{\rm mom}(\sigma_{\rm ph})=xx^{\mathsf T}-Jxx^{\mathsf T}J^{\mathsf T}.
\label{eq:quantum:phase:moment}
\end{equation}
The two real subspaces of symmetric matrices have dimensions nine and twelve, respectively. For a nonzero vector, both records together determine its real second moment and hence the vector up to sign; the density alone determines only the complex ray and norm. Proof: \hyperref[der:quantum:phase:blocks]{Eq.~\ref*{der:quantum:phase:blocks}}; \hyperref[der:quantum:phase:split]{Eq.~\ref*{der:quantum:phase:split}}; \hyperref[der:quantum:phase:fibre]{Eq.~\ref*{der:quantum:phase:fibre}}.
\end{theorem}
The phase-sensitive raw quantity is a distinct algebraic record, not a demonstration that a physical apparatus measures global quantum phase. No physical measurement rule is assumed.

\subsection{Complex endomorphisms generated by specified left words}
\label{sec:quantum:operators}
Composition of left multiplication maps is associative as operator composition, not as multiplication of algebra elements. The full rim matrix-unit theorem \hyperref[thm:clock:24:units]{Theorem~\ref*{thm:clock:24:units}} and its clock-extension formula provide actual endomorphisms, not a postulated observable algebra. In particular one may use their real linear combinations on the rim and preserve the specified subcarrier.
\begin{theorem}[The complex-linear restriction of the left envelope]
\label{thm:quantum:operators:envelope}
Let \(\mathfrak M_L\) be the previously defined real associative left-generated envelope. Consider its restrictions to \(N_-\) of operators preserving \(N_-\), and retain those restrictions commuting with \(J\). This explicitly defined set is all of \(\operatorname{End}_{\mathbb C}(N_-)\cong M_3(\mathbb C)\). In the normalized real basis put
\begin{equation}
\mathsf M^{\mathbb C}_{jk}=f_j f_k^{\mathsf T}+f_{j+3} f_{k+3}^{\mathsf T},\qquad 0\leq j,k\leq2.
\label{eq:quantum:operators:units}
\end{equation}
The eighteen real operators \(\mathsf M^{\mathbb C}_{jk}\) and \(J\mathsf M^{\mathbb C}_{jk}\) span the complex-linear algebra, and \(\mathsf M^{\mathbb C}_{jk}\mathsf M^{\mathbb C}_{lm}=\delta_{kl}\mathsf M^{\mathbb C}_{jm}\). Proof: \hyperref[der:quantum:operators:extension]{Eq.~\ref*{der:quantum:operators:extension}}; \hyperref[der:quantum:operators:units]{Eq.~\ref*{der:quantum:operators:units}}; \hyperref[der:quantum:operators:centralizer]{Eq.~\ref*{der:quantum:operators:centralizer}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:complex-units}
\textbf{Complex matrix units from left words.} The paired real rim matrix units lift every complex matrix unit on the three-dimensional clock carrier. The product rule is for composed operators, not the raw nonassociative product.
Statement: \hyperref[thm:quantum:operators:envelope]{the result}. Derivation: \hyperref[der:quantum:operators:extension]{Eq.~\ref*{der:quantum:operators:extension}}; \hyperref[der:quantum:operators:units]{Eq.~\ref*{der:quantum:operators:units}}; \hyperref[der:quantum:operators:centralizer]{Eq.~\ref*{der:quantum:operators:centralizer}}.
\end{equationcard}

\begin{proposition}[Restrictions do not turn all raw left maps into complex observables]
\label{prop:quantum:operators:boundary}
The clock alone generates the commutative subalgebra of \hyperref[thm:quantum:complex:tick]{Theorem~\ref*{thm:quantum:complex:tick}}, not the preceding eighteen-dimensional real algebra. Further, a single left map need not preserve \(N_-\): \(L_{e_4-e_{10}}(e_4-e_{10})=-2e_0\) by \hyperref[eq:quantum:carrier:raw]{Eq.~\ref*{eq:quantum:carrier:raw}}. Even a real-linear endomorphism preserving \(N_-\) need not commute with \(J\); the map which fixes the first three \(f_j\) and negates the other three anticommutes with \(J\). Proof of the latter restriction test: \hyperref[der:quantum:operators:reject]{Eq.~\ref*{der:quantum:operators:reject}}.
\end{proposition}
The operator envelope theorem licenses specified complex-linear matrices on this carrier. It does not assert that all matrices are directly realized as physical observables, nor does it select a Hamiltonian, a measurement, a composite system or a channel.

\subsection{Finite spectral resolution of the derived complex clock}
\label{sec:quantum:spectrum}
The coefficient clock on the negative half-cycle has the explicitly derived complex matrix of \hyperref[thm:quantum:complex:tick]{the preceding theorem}. The relation \(e_{16}^{2}=e_0\) remains a raw anchor identity, whereas \(J^{2}=-I_{N_-}\) is an operator identity; no identification of these two multiplication laws is used. Set \(\mathcal H=(N_-,J,h)\), and retain the orthonormal complex address frame \(f_0,f_1,f_2\).
\begin{theorem}[Three distinct clock phases and their projections]
\label{thm:quantum:spectrum:clock}
Define \(\zeta=\exp(2\pi i/3)\) and \(\nu_m=\exp(i\pi/6)\zeta^m\), \(m=0,1,2\). The restriction \(U_-=U|_{N_-}\) has three distinct unit-modulus eigenvalues \(\nu_m^3=i\), and the rank-one spectral projections are
\begin{equation}
\psi_m=\frac{\nu_m^2f_0+\nu_m f_1+f_2}{\sqrt3},\qquad
P_m^{\rm sp}=\frac{I+\nu_m^{-1}U_-+\nu_m^{-2}U_-^2}{3}.
\label{eq:quantum:spectrum:projectors}
\end{equation}
They obey \(P_m^{\rm sp}P_n^{\rm sp}=\delta_{mn}P_m^{\rm sp}\), \(\sum_mP_m^{\rm sp}=I_{\mathcal H}\), \((P_m^{\rm sp})^\dagger=P_m^{\rm sp}\), and \(U_-=\sum_m\nu_mP_m^{\rm sp}\). The full calculation is \hyperref[der:quantum:spectrum:eigen]{Eq.~\ref*{der:quantum:spectrum:eigen}}, \hyperref[der:quantum:spectrum:orthogonal]{Eq.~\ref*{der:quantum:spectrum:orthogonal}}, and \hyperref[der:quantum:spectrum:polynomial]{Eq.~\ref*{der:quantum:spectrum:polynomial}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:clock-projectors}
\textbf{Spectral projectors of the derived clock.} The degree-two spectral polynomials give the three rank-one projectors on the actual clock eigenphases. A chosen Hermitian polynomial has spectrum \(\sqrt3,-\sqrt3,0\); no Hamiltonian is selected.
Statement: \hyperref[thm:quantum:spectrum:clock]{the result}. Derivation: \hyperref[der:quantum:spectrum:polynomial]{Eq.~\ref*{der:quantum:spectrum:polynomial}}; \hyperref[der:quantum:spectrum:hermitian]{Eq.~\ref*{der:quantum:spectrum:hermitian}}.
\end{equationcard}
The usual spectral theorem is a classical input about normal finite matrices. The new content here is the precise spectrum and spectral projections of the clock already obtained from the ordered rim transport. The three positive rank-one projections are not selected measurement results.
\begin{proposition}[An explicit self-adjoint clock polynomial]
\label{prop:quantum:spectrum:hermitian}
The particular endomorphism \(H_U=U_-+U_-^\dagger\) is self-adjoint and has spectrum \(\{\sqrt3,-\sqrt3,0\}\). Its spectral zero projection is
\begin{equation}
H_U^\dagger=H_U,\qquad \operatorname{spec}(H_U)=\{\sqrt3,-\sqrt3,0\},\qquad P_{\ker H_U}=I_{\mathcal H}-\frac{H_U^2}{3}.
\label{eq:quantum:spectrum:hermitian}
\end{equation}
Proof: \hyperref[der:quantum:spectrum:hermitian]{Eq.~\ref*{der:quantum:spectrum:hermitian}}. This is a mathematical self-adjoint operator candidate, not a selected energy or Hamiltonian.
\end{proposition}

\subsection{Adjoints, unitary operators and the actual operator envelope}
\label{sec:quantum:adjoints}
The previous left-operator construction provides \(\operatorname{End}_{\mathbb C}(\mathcal H)\) only after restricting to \(N_-\), preserving it and commuting with \(J\). We now characterize the positive-adjoint involution induced by the raw-derived inner product. In the normalized basis \(h(x,y)=z(x)^\dagger z(y)\), with the first argument conjugate-linear. A generic real map of the six-dimensional sector need not be a complex observable.
\begin{theorem}[Self-adjoint and unitary conditions on the correct carrier]
\label{thm:quantum:adjoints:types}
Let \(T\in\operatorname{End}_{\mathbb R}(N_-)\). It is complex-linear precisely when \(TJ=JT\), in which case its real matrix has the unique block form \(\begin{psmallmatrix}A&-B\\B&A\end{psmallmatrix}\) for \(A,B\in M_3(\mathbb R)\). Writing \(Z=A+iB\),
\begin{equation}
T^\dagger=T\iff A^{\mathsf T}=A,\ B^{\mathsf T}=-B;\qquad
T^\dagger T=I\iff Z^\dagger Z=I;\qquad
\dim_{\mathbb R}\operatorname{Herm}(\mathcal H)=9.
\label{eq:quantum:adjoints:types}
\end{equation}
In particular \(U_-\) is unitary and \(H_U\) of \hyperref[prop:quantum:spectrum:hermitian]{the preceding proposition} is self-adjoint. The block proof and dimension count are \hyperref[der:quantum:adjoints:block]{Eq.~\ref*{der:quantum:adjoints:block}} and \hyperref[der:quantum:adjoints:unitary]{Eq.~\ref*{der:quantum:adjoints:unitary}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:operator-types}
\textbf{Adjoint and unitarity in real blocks.} The real block conditions characterize Hermitian and unitary operators on the derived complex carrier. The exhibited left-generated pair does not commute.
Statement: \hyperref[thm:quantum:adjoints:types]{the result}. Derivation: \hyperref[der:quantum:adjoints:block]{Eq.~\ref*{der:quantum:adjoints:block}}; \hyperref[der:quantum:adjoints:unitary]{Eq.~\ref*{der:quantum:adjoints:unitary}}; \hyperref[der:quantum:adjoints:comm]{Eq.~\ref*{der:quantum:adjoints:comm}}.
\end{equationcard}
\begin{proposition}[Noncommuting self-adjoint operators really occur]
\label{prop:quantum:adjoints:noncommuting}
Let \(P_0^{\rm ad}=f_0f_0^\dagger\) and \(T_{01}=\mathsf M_{01}^{\mathbb C}+\mathsf M_{10}^{\mathbb C}\), where the complex units belong to the previously constructed left envelope. Both operators are self-adjoint, but
\begin{equation}
[P_0^{\rm ad},T_{01}]=\mathsf M_{01}^{\mathbb C}-\mathsf M_{10}^{\mathbb C}\ne0.
\label{eq:quantum:adjoints:noncommuting}
\end{equation}
Proof: \hyperref[der:quantum:adjoints:comm]{Eq.~\ref*{der:quantum:adjoints:comm}}. Thus the full endomorphism algebra is genuinely noncommutative. It still does not supply a physical observable-selection principle or a preferred generator of evolution.
\end{proposition}

\subsection{Coherent superposition and relative-phase interference}
\label{sec:quantum:interference}
Superposition is vector addition on the derived complex carrier, not a new raw binary product. The raw positive norm gives a compatible Hermitian norm, yet the use of its squared projection coefficients as probabilities is a further, explicitly separated state--readout premise. Here all quantities are algebraic squared amplitudes.
\begin{theorem}[Phase-dependent spectral readout from an unchanged address modulus]
\label{thm:quantum:interference:fringes}
For an arbitrary real phase \(\theta\), put \(z_\theta=(f_0+\exp(i\theta)f_1)/\sqrt2\). Its address squared amplitudes are \((1/2,1/2,0)\), independently of \(\theta\), while the clock-spectral squared amplitudes satisfy
\begin{equation}
\big|h(\psi_m,z_\theta)\big|^2=\frac{1+\cos(\theta+\alpha_m)}3,\qquad
\alpha_m=\frac\pi6+\frac{2\pi m}{3},\qquad \sum_{m=0}^2\big|h(\psi_m,z_\theta)\big|^2=1.
\label{eq:quantum:interference:fringes}
\end{equation}
In particular \(\theta=0\) and \(\theta=\pi\) give unequal spectral records, despite the same address absolute record. The exact derivation is \hyperref[der:quantum:interference:amplitude]{Eq.~\ref*{der:quantum:interference:amplitude}} and \hyperref[der:quantum:interference:contrast]{Eq.~\ref*{der:quantum:interference:contrast}}. Figure~\ref{fig:quantum:fringes} is generated from this closed expression.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:fringe}
\textbf{Interference of two selected address amplitudes.} The derived spectral frame gives \(p_m(\theta)=[1+\cos(\theta+\alpha_m)]/3\) for the chosen coherent pair. Equal address magnitudes do not fix these values, and the rule does not supply an apparatus.
Statement: \hyperref[thm:quantum:interference:fringes]{the result}. Derivation: \hyperref[der:quantum:interference:amplitude]{Eq.~\ref*{der:quantum:interference:amplitude}}; \hyperref[der:quantum:interference:contrast]{Eq.~\ref*{der:quantum:interference:contrast}}.
\end{equationcard}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.95cm,y=2.25cm]
\draw[->] (0,0)--(6.8,0) node[below]{Relative phase $\theta$ (radians)};
\draw[->] (0,0)--(0,.74) node[above]{Squared amplitude};
\foreach \x/\lab in {0/0,1.571/{\pi/2},3.142/\pi,4.712/{3\pi/2},6.283/{2\pi}}{\draw (\x,0)--(\x,-.018) node[below]{\scriptsize $\lab$};}
\foreach \y/\lab in {0/0,.333/{1/3},.667/{2/3}}{\draw[gray!25] (0,\y)--(6.3,\y);\node[anchor=east] at (0,\y){\scriptsize $\lab$};}
\draw[blue!75!black,thick,domain=0:6.283,samples=110] plot (\x,{(1+cos(deg(\x)+30))/3});
\draw[orange!85!black,thick,dashed,domain=0:6.283,samples=110] plot (\x,{(1+cos(deg(\x)+150))/3});
\draw[teal!70!black,thick,dotted,domain=0:6.283,samples=110] plot (\x,{(1+cos(deg(\x)+270))/3});
\draw[blue!75!black,thick] (3.6,.72)--(4,.72);\node[anchor=west] at (4.05,.72){\scriptsize $m=0$};
\draw[orange!85!black,thick,dashed] (4.7,.72)--(5.1,.72);\node[anchor=west] at (5.13,.72){\scriptsize $m=1$};
\draw[teal!70!black,thick,dotted] (5.65,.72)--(6.05,.72);\node[anchor=west] at (6.07,.72){\scriptsize $m=2$};
\end{tikzpicture}
\caption{Computed from the exact clock-spectral expression $(1+\cos(\theta+\alpha_m))/3$, $0\le\theta\le2\pi$. The three nonnegative algebraic squared amplitudes sum to one; the plot is not experimental data.}\label{fig:quantum:fringes}
\end{figure}

\begin{proposition}[Global phase and relative phase are different equivalences]
\label{prop:quantum:interference:global}
For a fixed vector \(z\) and real \(\beta\), \(\rho(\exp(i\beta)z)=\rho(z)\), and therefore all complex-linear squared amplitudes coincide. In contrast the family \(z_\theta\) has off-diagonal coherence \(\rho(z_\theta)_{01}=\exp(-i\theta)/2\), which varies with the relative phase:
\begin{equation}
\rho(\exp(i\beta)z)=\rho(z),\qquad
\rho(z_\theta)=\frac12\begin{pmatrix}1&\exp(-i\theta)&0\\\exp(i\theta)&1&0\\0&0&0\end{pmatrix}.
\label{eq:quantum:interference:density}
\end{equation}
Proof: \hyperref[der:quantum:interference:density]{Eq.~\ref*{der:quantum:interference:density}}. This explicitly distinguishes a global-phase loss in a quadratic record from a relative-phase effect, without invoking a physical two-slit apparatus.
\end{proposition}

\subsection{Pure vectors, density operators and nonunique ensemble records}
\label{sec:quantum:density}
On the finite complex carrier \(\mathcal H\cong\mathbb C^3\), positivity is defined by \(h(v,\rho v)\ge0\), and the trace is the complex matrix trace. The rank-one outer product \(\rho(z)=zz^\dagger\) was already introduced as a phase-insensitive quadratic record. We now supply a separately declared normalized state convention \(\rho\succeq0\), \(\operatorname{tr}\rho=1\); it is a mathematical representation premise, not a physical preparation mechanism.
\begin{theorem}[Spectral structure of finite normalized positive operators]
\label{thm:quantum:density:structure}
Every positive trace-one operator on \(\mathcal H\) has a spectral decomposition \(\rho=\sum_{j=0}^2 p_jv_jv_j^\dagger\) with orthonormal \(v_j\), \(p_j\ge0\), \(\sum_jp_j=1\). It is rank-one precisely when \(\rho^2=\rho\), while \(\operatorname{tr}(\rho^2)\in[1/3,1]\):
\begin{equation}
\rho\succeq0,\ \operatorname{tr}\rho=1,\quad \rho^2=\rho\iff\operatorname{rank}\rho=1,\qquad \frac13\le\operatorname{tr}(\rho^2)\le1.
\label{eq:quantum:density:purity}
\end{equation}
Proof: \hyperref[der:quantum:density:spectral]{Eq.~\ref*{der:quantum:density:spectral}} and \hyperref[der:quantum:density:purity]{Eq.~\ref*{der:quantum:density:purity}}. The classical finite spectral theorem is an input; no occurrence process is deduced.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:purity}
\textbf{Density decomposition and purity.} On the positive trace-one qutrit carrier the purity ranges from \(1/3\) to one. The displayed distinct ensembles have the same density, so the density cannot retain the preparation label.
Statement: \hyperref[thm:quantum:density:structure]{the result}. Derivation: \hyperref[der:quantum:density:purity]{Eq.~\ref*{der:quantum:density:purity}}; \hyperref[der:quantum:density:ensembles]{Eq.~\ref*{der:quantum:density:ensembles}}.
\end{equationcard}
\begin{proposition}[The same density admits incompatible preparation lists]
\label{prop:quantum:density:ensembles}
For \(v_\pm=(f_0\pm f_1)/\sqrt2\),
\begin{equation}
\frac12\big(f_0f_0^\dagger+f_1f_1^\dagger\big)=\frac12\big(v_+v_+^\dagger+v_-v_-^\dagger\big)=\operatorname{diag}(1/2,1/2,0).
\label{eq:quantum:density:ensembles}
\end{equation}
The identity and its lack of recoverable ensemble labels are derived at \hyperref[der:quantum:density:ensembles]{Eq.~\ref*{der:quantum:density:ensembles}}. An ordered event/history record may distinguish the lists; the density matrix alone does not, and no such history is silently reconstructed.
\end{proposition}

\subsection{Address--phase complementarity, mutual unbiasedness and information support}
\label{sec:quantum:mub}
The clock-specific eigenframe \((\psi_m)\) of \hyperref[thm:quantum:spectrum:clock]{the spectral theorem} is distinct from an arbitrary Fourier convention. Define \(P_j^{\rm ad}=f_jf_j^\dagger\) and retain \(P_m^{\rm sp}=\psi_m\psi_m^\dagger\). These are projectors on one complex system and require no tensor-product axiom. At this stage their trace products and squared amplitudes are exact matrix data, not interpreted outcome frequencies.
\begin{theorem}[Uniform complementarity and noncommuting projectors]
\label{thm:quantum:mub:exact}
For every \(j,m=0,1,2\),
\begin{equation}
\operatorname{tr}(P_j^{\rm ad}P_m^{\rm sp})=\big|h(f_j,\psi_m)\big|^2=\frac13,\qquad
\big\|[P_j^{\rm ad},P_m^{\rm sp}]\big\|_{\rm HS}^2=\frac49.
\label{eq:quantum:mub:exact}
\end{equation}
The first equality is mutual unbiasedness; the second excludes simultaneous diagonalization of these nontrivial rank-one families. Proof: \hyperref[der:quantum:mub:gram]{Eq.~\ref*{der:quantum:mub:gram}} and \hyperref[der:quantum:mub:commutator]{Eq.~\ref*{der:quantum:mub:commutator}}. Figure~\ref{fig:quantum:mub} presents the exact constant overlap matrix.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:clock-unbiased}
\textbf{Fourier complementarity on the clock frames.} The actual address/clock overlap is \(1/3\) in squared modulus; the corresponding projector commutator has squared Hilbert--Schmidt norm \(4/9\), and the support product is at least three.
Statement: \hyperref[thm:quantum:mub:exact]{the result}. Derivation: \hyperref[der:quantum:mub:gram]{Eq.~\ref*{der:quantum:mub:gram}}; \hyperref[der:quantum:mub:commutator]{Eq.~\ref*{der:quantum:mub:commutator}}; \hyperref[der:quantum:mub:support]{Eq.~\ref*{der:quantum:mub:support}}.
\end{equationcard}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.05cm,y=.85cm]
\foreach \r in {0,1,2}{\foreach \c in {0,1,2}{\fill[blue!17] (\c,-\r) rectangle ++(1,-1);\node at (\c+.5,-\r-.5){$\frac13$};}}
\draw[black!55] (0,0) grid (3,-3);
\foreach \j in {0,1,2}{\node at (-.48,-\j-.5){$f_{\j}$};\node at (\j+.5,.3){$\psi_{\j}$};}
\node[anchor=west] at (3.35,-1.55){$\bigl|h(f_j,\psi_m)\bigr|^2$};
\end{tikzpicture}
\caption{Exact uniform matrix of nine squared overlaps between the address and clock-spectral frames. This is computed from the proven eigenvectors; it is not a count of events.}\label{fig:quantum:mub}
\end{figure}

\begin{theorem}[Finite support uncertainty]
\label{thm:quantum:mub:support}
For any nonzero \(z\in\mathcal H\), let \(s_{\rm ad}(z)\) and \(s_{\rm sp}(z)\) be the numbers of its nonzero coordinates in the address and clock-spectral frames. Then
\begin{equation}
s_{\rm ad}(z)\,s_{\rm sp}(z)\ge3.
\label{eq:quantum:mub:support}
\end{equation}
Proof: \hyperref[der:quantum:mub:support]{Eq.~\ref*{der:quantum:mub:support}}. This is a finite Fourier-support inequality, not a physical position--momentum uncertainty relation.
\end{theorem}

\subsection{Positive linear state functionals and the conditional Born representation}
\label{sec:quantum:born}
A positive quadratic form on \(N_-\) is not itself an experimentally defined probability law. We explicitly assume that a state assignment is a \emph{real-linear} functional \(s\) on the entire real vector space of Hermitian complex endomorphisms, with \(s(E)\ge0\) for every positive \(E\) and \(s(I)=1\). This requirement supplies more data than the carrier, norm or clock. The complete complex endomorphism envelope used here has already been constructed from raw left words.
\begin{theorem}[Finite matrix-state representation under positivity and linearity]
\label{thm:quantum:born:representation}
For each such \(s\) there exists a unique density matrix \(\rho\succeq0\), \(\operatorname{tr}\rho=1\), for which
\begin{equation}
s(E)=\operatorname{tr}(\rho E)\qquad(E=E^\dagger),\qquad
s(zz^\dagger)=z^\dagger\rho z\qquad(z\in\mathcal H).
\label{eq:quantum:born:trace}
\end{equation}
The detailed construction of \(\rho\) from the nine Hermitian matrix degrees of freedom, including the off-diagonal polarization and normalization, is \hyperref[der:quantum:born:matrix]{Eq.~\ref*{der:quantum:born:matrix}} and \hyperref[der:quantum:born:positive]{Eq.~\ref*{der:quantum:born:positive}}. The finite trace representation follows from the \emph{declared state-functional axioms}; they are not consequences of \(e_{16}^2=e_0\) alone.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:born-premises}
\textbf{Born representation and the dimension-two boundary.} A positive normalized real-linear assignment on the whole Hermitian space yields the trace representation. The two-outcome qubit assignment in the proof fails to have that form; the weaker frame condition is not the full-effect premise.
Statement: \hyperref[thm:quantum:born:representation]{the result}. Derivation: \hyperref[der:quantum:born:matrix]{Eq.~\ref*{der:quantum:born:matrix}}; \hyperref[der:quantum:born:positive]{Eq.~\ref*{der:quantum:born:positive}}; \hyperref[der:quantum:born:counter]{Eq.~\ref*{der:quantum:born:counter}}.
\end{equationcard}
\begin{corollary}[Squared amplitudes for an explicitly selected pure state]
\label{cor:quantum:born:pure}
If \(\rho=uu^\dagger\), \(u^\dagger u=1\), and \(P_v=vv^\dagger\), \(v^\dagger v=1\), then
\begin{equation}
s(P_v)=\operatorname{tr}(uu^\dagger vv^\dagger)=|u^\dagger v|^2.
\label{eq:quantum:born:pure}
\end{equation}
Proof: \hyperref[der:quantum:born:pure]{Eq.~\ref*{der:quantum:born:pure}}. This is the Born rule within the stated finite matrix-state premise; no physical detection mechanism is inferred.
\end{corollary}
\begin{proposition}[The dimension-two caveat]
\label{prop:quantum:born:two}
The preceding finite trace representation works in both dimensions two and three \emph{because} positivity and linearity were imposed on all Hermitian effects. In contrast a nonnegative normalized assignment on rank-one projectors obeying only the two-outcome frame condition need not be of trace form in complex dimension two. A concrete discontinuous antipodal assignment is given at \hyperref[der:quantum:born:qubit]{Eq.~\ref*{der:quantum:born:qubit}}; its failure of Born representation follows from \hyperref[der:quantum:born:counter]{Eq.~\ref*{der:quantum:born:counter}}. Any use of the stronger dimension-three Gleason theorem under weaker noncontextual frame-additivity conditions is a \emph{classical theorem imported as a separate premise}, not an OHSS-derived replacement for those hypotheses.
\end{proposition}

\subsection{Effects, projective readings and the complete-positivity gate}
\label{sec:quantum:effects}
Effects and instruments are operations on the declared complex matrix algebra. They are not the ordered raw product \(xy\) on \(V_{17}\); thus the allowed distance-one through distance-four rim windows, the two forbidden raw separations, and the signed anchor channels remain as already defined. A finite effect is an operator \(0\preceq E\preceq I\). A positive operator-valued family requires each effect positive and the sum equal to the identity; this algebraic completeness is an explicit \emph{readout convention}, not an event-choice law.
\begin{theorem}[Two exact rank-one projective decompositions]
\label{thm:quantum:effects:pvm}
The address and clock-phase projections of the preceding parts satisfy
\begin{equation}
P_j^{\rm ad}P_k^{\rm ad}=\delta_{jk}P_j^{\rm ad},\quad
P_m^{\rm sp}P_n^{\rm sp}=\delta_{mn}P_m^{\rm sp},\quad
\sum_jP_j^{\rm ad}=\sum_mP_m^{\rm sp}=I_{\mathcal H}.
\label{eq:quantum:effects:pvm}
\end{equation}
Proof: \hyperref[der:quantum:effects:pvm]{Eq.~\ref*{der:quantum:effects:pvm}}. Any convex effect family can be made from these projections by explicitly chosen nonnegative coefficients; uniqueness of a detector is not implied.
\end{theorem}
\begin{theorem}[Kraus completeness is sufficient for complete positivity and trace preservation]
\label{thm:quantum:effects:kraus}
For chosen complex-linear maps \(K_a:\mathcal H\to\mathcal H\), the finite map \(\Phi(X)=\sum_aK_aXK_a^\dagger\) is completely positive. It is trace preserving if and only if \(\sum_aK_a^\dagger K_a=I\). More generally the branch \(X\mapsto KXK^\dagger\) is trace non-increasing on positive states if \(K^\dagger K\preceq I\):
\begin{equation}
(\mathrm{id}_d\otimes\Phi)(Y)\succeq0\quad(Y\succeq0,\ d\ge1),\qquad
\operatorname{tr}\Phi(X)=\operatorname{tr}\!\left(X\sum_aK_a^\dagger K_a\right).
\label{eq:quantum:effects:kraus}
\end{equation}
Proof: \hyperref[der:quantum:effects:cp]{Eq.~\ref*{der:quantum:effects:cp}} and \hyperref[der:quantum:effects:trace]{Eq.~\ref*{der:quantum:effects:trace}}. The name quantum channel is reserved for a \emph{CPTP} map.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:kraus-transpose}
\textbf{Kraus maps and a non-completely-positive transpose.} The operator sum is completely positive on arbitrary ancillary extensions, with trace preservation fixed by the Kraus identity. The qutrit transpose remains positive on its own carrier but fails on the selected entangled probe.
Statement: \hyperref[thm:quantum:effects:kraus]{the result}. Derivation: \hyperref[der:quantum:effects:cp]{Eq.~\ref*{der:quantum:effects:cp}}; \hyperref[der:quantum:effects:trace]{Eq.~\ref*{der:quantum:effects:trace}}; \hyperref[der:quantum:effects:transpose]{Eq.~\ref*{der:quantum:effects:transpose}}.
\end{equationcard}
\begin{proposition}[A positive trace-preserving map need not be a channel]
\label{prop:quantum:effects:transpose}
Transpose \(\tau(X)=X^{\mathsf T}\) in the address basis is positive and trace preserving but not completely positive in complex dimension three. With a separately declared auxiliary copy of \(\mathcal H\),
\begin{equation}
(\mathrm{id}\otimes\tau)(|\Omega_{00}\rangle\langle\Omega_{00}|)=\tfrac13\mathbb F,
\quad\mathbb F(v\otimes w)=w\otimes v,
\quad \tfrac13\mathbb F\big|_{\wedge^2\mathcal H}=-\tfrac13 I.
\label{eq:quantum:effects:transpose}
\end{equation}
Proof: \hyperref[der:quantum:effects:transpose]{Eq.~\ref*{der:quantum:effects:transpose}}. The auxiliary copy is a mathematical test of complete positivity, not an asserted natural factorization of the original three-dimensional carrier.
\end{proposition}

\subsection{Born--Lueders instruments, alternatives and operational scope}
\label{sec:quantum:luders}
We now add an explicitly selected conditional instrument to the positive trace functional of \hyperref[thm:quantum:born:representation]{the representation theorem}. The state and instrument assumptions must be kept separate from the extraction of \(\mathcal H\), its complex form, and the raw window readers.
\begin{theorem}[Projective selective branches and the nonselective channel]
\label{thm:quantum:luders:instrument}
For either rank-one projector family \(\{P_j\}\) from the previous section, define \(\mathcal I_j(\rho)=P_j\rho P_j\) and \(\mathcal D_P=\sum_j\mathcal I_j\). Each branch is completely positive and trace non-increasing, while \(\mathcal D_P\) is CPTP. For \(P_j=|v_j\rangle\langle v_j|\),
\begin{equation}
\mathcal I_j(\rho)=\operatorname{tr}(P_j\rho)P_j,\quad
\operatorname{tr}\mathcal I_j(\rho)=\operatorname{tr}(P_j\rho),\quad
\sum_jP_j^\dagger P_j=I.
\label{eq:quantum:luders:instrument}
\end{equation}
Proof: \hyperref[der:quantum:luders:branch]{Eq.~\ref*{der:quantum:luders:branch}} and \hyperref[der:quantum:luders:cptp]{Eq.~\ref*{der:quantum:luders:cptp}}. The normalized conditional state exists only when the displayed trace is strictly positive.
\end{theorem}
\begin{proposition}[Same outcome weights do not select Lueders]
\label{prop:quantum:luders:alternative}
For arbitrarily chosen unit vectors \(q_j\), set \(K_j=|q_j\rangle\langle v_j|\), \(Q_j=|q_j\rangle\langle q_j|\). The different branch \(\widetilde{\mathcal I}_j(\rho)=K_j\rho K_j^\dagger=\operatorname{tr}(P_j\rho)Q_j\) has the same effect \(P_j\) and hence the same outcome weights, and its nonselective sum is CPTP. If \(Q_j\ne P_j\), it does not equal the Lueders branch:
\begin{equation}
\widetilde{\mathcal I}_j(\rho)=\operatorname{tr}(P_j\rho)Q_j,\qquad
K_j^\dagger K_j=P_j,\quad \sum_jK_j^\dagger K_j=I.
\label{eq:quantum:luders:alternative}
\end{equation}
Proof and counterexample: \hyperref[der:quantum:luders:alternative]{Eq.~\ref*{der:quantum:luders:alternative}}. Uniqueness in the support-preserving class follows by imposing that every positive branch output is supported in the one-dimensional range of \(P_j\), with effect \(P_j\) and linearity; see \hyperref[der:quantum:luders:restricted]{Eq.~\ref*{der:quantum:luders:restricted}}.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:quantum:luders-alternative}
\textbf{Equal Lüders outcome weights, different instruments.} The two explicit rank-one instruments have the same effects and hence the same weights; a changed output ray changes the conditional state. Support in the measured ray is sufficient for the stated rank-one uniqueness.
Statement: \hyperref[prop:quantum:luders:alternative]{the result}. Derivation: \hyperref[der:quantum:luders:alternative]{Eq.~\ref*{der:quantum:luders:alternative}}; \hyperref[der:quantum:luders:restricted]{Eq.~\ref*{der:quantum:luders:restricted}}.
\end{equationcard}
\begin{theorem}[Two mutually unbiased dephasings]
\label{thm:quantum:luders:dephase}
With \(\mathcal D_{\rm ad}\) and \(\mathcal D_{\rm sp}\) defined by the two projective frames, every normalized density has
\begin{equation}
\mathcal D_{\rm sp}\mathcal D_{\rm ad}(\rho)=\mathcal D_{\rm ad}\mathcal D_{\rm sp}(\rho)=\tfrac13I_{\mathcal H}.
\label{eq:quantum:luders:dephase}
\end{equation}
Proof: \hyperref[der:quantum:luders:double]{Eq.~\ref*{der:quantum:luders:double}}. This dephasing is a chosen channel on the matrix carrier; no occurrence of a particular outcome, nor any thermodynamic mechanism, is inferred.
\end{theorem}

\subsection{A separately typed composite carrier and the prime-dimension obstruction}
\label{sec:quantum:composite}
The single negative rim half-cycle furnishes exactly three complex dimensions. The center relation \(e_{16}^2=e_0\), the four diagonal groups and the actual real clock slices do not supply an internal tensor-factor decomposition. In particular, a two-complex-dimensional subspace is not a two-level subsystem factor.
\begin{theorem}[No nontrivial internal bipartite factor of the derived carrier]
\label{thm:quantum:composite:prime}
If \(\mathcal H\simeq\mathbb C^3\), no finite-dimensional nontrivial factors \(\mathcal K_A,\mathcal K_B\) satisfy \(\mathcal H\cong\mathcal K_A\otimes_{\mathbb C}\mathcal K_B\) with \(\dim\mathcal K_A,\dim\mathcal K_B>1\):
\begin{equation}
3=\dim_{\mathbb C}\mathcal H=\dim_{\mathbb C}\mathcal K_A\dim_{\mathbb C}\mathcal K_B
\quad\Longrightarrow\quad\min\{\dim\mathcal K_A,\dim\mathcal K_B\}=1.
\label{eq:quantum:composite:prime}
\end{equation}
Proof: \hyperref[der:quantum:composite:dimension]{Eq.~\ref*{der:quantum:composite:dimension}}. Thus superpositions of the three modes of one carrier are not bipartite entanglement.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:tensor-dimension}
\textbf{Prime dimension and a declared tensor product.} Dimension three cannot factor nontrivially over the complex field. Two separately labelled copies can instead be combined into the chosen nine-dimensional product; local operators then commute across factors.
Statement: \hyperref[thm:quantum:composite:prime]{the result}. Derivation: \hyperref[der:quantum:composite:dimension]{Eq.~\ref*{der:quantum:composite:dimension}}; \hyperref[der:quantum:composite:tensor]{Eq.~\ref*{der:quantum:composite:tensor}}.
\end{equationcard}
\begin{definition}[Selected representation-level composite]
\label{def:quantum:composite:typed}
Choose two \emph{labelled copies} \(\mathcal H_A,\mathcal H_B\) of the derived single-system carrier and declare \(\mathcal H_{AB}=\mathcal H_A\otimes_{\mathbb C}\mathcal H_B\). It has complex dimension nine, with the product inner product \(h_{AB}(a\otimes b,c\otimes d)=h(a,c)h(b,d)\). This definition adds a composition rule; it does not identify either copy with a raw algebra multiplication factor.
\end{definition}
\begin{theorem}[Locality of distinct factor operations]
\label{thm:quantum:composite:local}
For \(S,T\in M_3(\mathbb C)\) acting on the declared copies,
\begin{equation}
(S\otimes I_B)(I_A\otimes T)=S\otimes T=(I_A\otimes T)(S\otimes I_B),\qquad
\dim_{\mathbb C}\mathcal H_{AB}=9.
\label{eq:quantum:composite:local}
\end{equation}
Proof: \hyperref[der:quantum:composite:tensor]{Eq.~\ref*{der:quantum:composite:tensor}}. Without a specified \(\mathcal H_{AB}\) map, the raw product \(xy\), the one-tick address transport \(U\) and anchor multiplication \(L_{e_{16}}\) are not entangling gates.
\end{theorem}
Figure~\ref{fig:quantum:composite} distinguishes a declared product of two labelled copies from a factorization of a single carrier.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[node distance=1.6cm,>=Latex,every node/.style={align=center}]
\node[draw,rounded corners,minimum width=2.9cm,minimum height=.75cm] (A) at (-3.0,0){$\mathcal H_A\simeq\mathbb C^3$\\\scriptsize labelled copy A};
\node[draw,rounded corners,minimum width=2.9cm,minimum height=.75cm] (B) at (3.0,0){$\mathcal H_B\simeq\mathbb C^3$\\\scriptsize labelled copy B};
\node[draw,rounded corners,fill=blue!8,minimum width=5cm,minimum height=.9cm] (AB) at (0,-2.05){$\mathcal H_{AB}=\mathcal H_A\otimes_{\mathbb C}\mathcal H_B$\\$\dim_{\mathbb C}\mathcal H_{AB}=9$};
\draw[->,thick] (A.south east)--(AB.north west);
\draw[->,thick] (B.south west)--(AB.north east);
\node at (0,-.66){\scriptsize declared composition};
\end{tikzpicture}
\caption{Definition of a representation-level two-copy composite. Neither the individual three-dimensional carrier nor its raw product supplies this tensor factorization automatically.}\label{fig:quantum:composite}
\end{figure}

\subsection{Bell frames, Schmidt rank and entanglement on the declared composite}
\label{sec:quantum:bell}
Fix the \emph{chosen} complex composition \(\mathcal H_{AB}\) of the preceding section and its labelled address orthonormal frames \(f_j^A,f_j^B\). Set \(\zeta=\exp(2\pi i/3)\). This construction is a standard finite qutrit representation on two separate factors; it is not the assertion that one twelve-coordinate rim intrinsically splits into two systems.
\begin{theorem}[Nine exact Bell frame vectors]
\label{thm:quantum:bell:basis}
For \(m,n\in\{0,1,2\}\), with address indices read modulo three, define
\begin{equation}
\Omega_{mn}=\frac1{\sqrt3}\sum_{j=0}^{2}\zeta^{nj}f_j^A\otimes f_{j+m}^B,\qquad
h_{AB}(\Omega_{mn},\Omega_{m'n'})=\delta_{mm'}\delta_{nn'}.
\label{eq:quantum:bell:basis}
\end{equation}
Their count equals the dimension nine, so they form an orthonormal basis. The full finite root-of-unity calculation is \hyperref[der:quantum:bell:gram]{Eq.~\ref*{der:quantum:bell:gram}}. The labels denote mathematical basis elements, not actual event outcomes.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:bell-clock}
\textbf{Bell frame and Schmidt coefficients on two chosen copies.} The nine constructed vectors form an orthonormal frame. Each has three Schmidt coefficients \(1/\sqrt3\) and both marginals are maximally mixed on the declared factors.
Statement: \hyperref[thm:quantum:bell:basis]{the result}. Derivation: \hyperref[der:quantum:bell:gram]{Eq.~\ref*{der:quantum:bell:gram}}; \hyperref[der:quantum:bell:schmidt]{Eq.~\ref*{der:quantum:bell:schmidt}}; \hyperref[der:quantum:bell:marginals]{Eq.~\ref*{der:quantum:bell:marginals}}.
\end{equationcard}
\begin{theorem}[Schmidt rank and exactly maximally mixed marginals]
\label{thm:quantum:bell:schmidt}
Every \(\Omega_{mn}\) has three equal nonzero Schmidt coefficients and its pure state \(\rho_{mn}=\Omega_{mn}\Omega_{mn}^\dagger\) has
\begin{equation}
\operatorname{rank}_{\rm Schmidt}\Omega_{mn}=3,\quad
\operatorname{tr}_B\rho_{mn}=\tfrac13 I_A,\qquad
\operatorname{tr}_A\rho_{mn}=\tfrac13 I_B.
\label{eq:quantum:bell:marginals}
\end{equation}
Proof by partial trace and the orthonormal coefficient expansion: \hyperref[der:quantum:bell:schmidt]{Eq.~\ref*{der:quantum:bell:schmidt}}, \hyperref[der:quantum:bell:marginals]{Eq.~\ref*{der:quantum:bell:marginals}}. In particular no \(\Omega_{mn}\) is a product vector. Figure~\ref{fig:quantum:bell} displays the exact correlations for \(\Omega_{00}\).
\end{theorem}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.07cm,y=.85cm]
\foreach \r in {0,1,2}{\foreach \c in {0,1,2}{
\ifnum\r=\c\fill[blue!36] (\c,-\r) rectangle ++(1,-1);\node at (\c+.5,-\r-.5){$\frac13$};
\else\fill[gray!9] (\c,-\r) rectangle ++(1,-1);\node at (\c+.5,-\r-.5){$0$};\fi}}
\draw[black!55] (0,0) grid (3,-3);
\foreach \j in {0,1,2}{\node at (-.43,-\j-.5){$j=\j$};\node at (\j+.5,.3){$k=\j$};}
\node[anchor=west,align=left] at (3.35,-1.5){$\rho_{00}$\\joint address weights};
\end{tikzpicture}
\caption{Exact conditional address-projector trace matrix for the selected pure vector $\Omega_{00}$. Equal diagonal entries follow from its three-term Schmidt expansion; no physical measurement or distance is implied.}\label{fig:quantum:bell}
\end{figure}

\begin{proposition}[Joint address correlation is conditional on the Born state rule]
\label{prop:quantum:bell:correlate}
After imposing the positive normalized matrix-state functional of the earlier theorem, the joint address-PVM weights are
\begin{equation}
\operatorname{tr}\big(\rho_{mn}(P_j^{\rm ad,A}\otimes P_k^{\rm ad,B})\big)=\frac13\delta_{k,j+m\ (\mathrm{mod}\ 3)}.
\label{eq:quantum:bell:joint}
\end{equation}
Proof: \hyperref[der:quantum:bell:joint]{Eq.~\ref*{der:quantum:bell:joint}}. These are formal joint weights on a declared composite system; they neither prove a Bell-inequality violation nor supply spatial separation, an apparatus or a dynamical entangling interaction.
\end{proposition}

\subsection{Local quantum channels and the exact no-signalling identity}
\label{sec:quantum:localchannels}
The single rim-derived complex Hilbert carrier is \(\mathcal H\cong\mathbb C^3\).  A two-party carrier is present only after the independent factor labels and chosen tensor product of \hyperref[sec:quantum:composite]{Section~\ref*{sec:quantum:composite}}. The identity below is conditional on that choice and the state-functional assumptions of \hyperref[sec:quantum:born]{Section~\ref*{sec:quantum:born}}.
\begin{theorem}[The non-selective local channel preserves the remote marginal]
\label{thm:quantum:local:no-signalling}
For every positive trace-one \(\rho_{AB}\) on the explicitly declared \(\mathcal H_A\otimes\mathcal H_B\) and any finite completely positive trace-preserving map \(\Phi_B(X)=\sum_\alpha K_\alpha X K_\alpha^\dagger\), \(\sum_\alpha K_\alpha^\dagger K_\alpha=I_B\),
\begin{equation}
\operatorname{tr}_B[(\mathrm{id}_A\otimes\Phi_B)(\rho_{AB})]
 =\operatorname{tr}_B(\rho_{AB}).
\label{eq:quantum:local:identity}
\end{equation}
Proof: \hyperref[der:quantum:local:trace]{Eq.~\ref*{der:quantum:local:trace}}. This is a marginal identity on the selected representation; it is not a proof of a physical spacetime separation.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:conditional-marginal}
\textbf{Nonselective marginal invariance and a selected branch.} On the chosen qutrit product, the nonselective local channel preserves the remote marginal. The explicit single Bell branch instead gives a pure conditional marginal; an available branch label is required for that conditioning.
Statement: \hyperref[thm:quantum:local:no-signalling]{the result}. Derivation: \hyperref[der:quantum:local:trace]{Eq.~\ref*{der:quantum:local:trace}}; \hyperref[der:quantum:local:branch]{Eq.~\ref*{der:quantum:local:branch}}.
\end{equationcard}
\begin{proposition}[A conditioned branch need not preserve the unconditioned marginal]
\label{prop:quantum:local:branch}
For \(\rho_{AB}=\Omega_{00}\Omega_{00}^\dagger\) and the rank-one effect \(P_0^B\), the trace-decreasing selected branch has unnormalized remote marginal \(P_0^A/3\); after conditioning it is \(P_0^A\), rather than \(I_A/3\). Summing all three mutually exclusive branches instead recovers \(I_A/3\):
\begin{equation}
\operatorname{tr}_B[(I\otimes P_0)\rho_{AB}(I\otimes P_0)]=\tfrac13P_0^A,
\quad \operatorname{tr}_B\!\left[\sum_{j=0}^2(I\otimes P_j)\rho_{AB}(I\otimes P_j)\right]=I_A/3.
\label{eq:quantum:local:branch}
\end{equation}
Proof: \hyperref[der:quantum:local:branch]{Eq.~\ref*{der:quantum:local:branch}}. The branch label is a distinct selected record; the non-selective state does not determine which label occurs.
\end{proposition}
Figure~\ref{fig:quantum:channel} records the exact types of the two operations.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=Latex,node distance=1.25cm,font=\small]
\node[draw,rounded corners,minimum width=2.1cm,minimum height=.75cm] (inp) {Selected $\rho_{AB}$};
\node[draw,rounded corners,minimum width=3cm,align=center,above right=.55cm and 1.6cm of inp] (tp) {All Kraus branches\\$\sum_j K_j^\dagger K_j=I_B$};
\node[draw,rounded corners,minimum width=3cm,align=center,below right=.55cm and 1.6cm of inp] (branch) {One branch $K_0$\\$\operatorname{tr}\rho'\le1$};
\node[draw,rounded corners,align=center,right=1.4cm of tp] (m1) {Remote marginal\\$\rho_A$ unchanged};
\node[draw,rounded corners,align=center,right=1.4cm of branch] (m2) {Conditioned marginal\\can change};
\draw[->,thick] (inp.north east)--(tp.west);
\draw[->,thick] (inp.south east)--(branch.west);
\draw[->,thick] (tp)--(m1);\draw[->,thick] (branch)--(m2);
\end{tikzpicture}
\caption{A schematic of separately selected non-selective and selective operations on a declared bipartite carrier. The marginal identities are proved, whereas an apparatus or outcome selection is not supplied.}\label{fig:quantum:channel}
\end{figure}

\subsection{Robertson--Schr\"odinger uncertainty on the finite complex carrier}
\label{sec:quantum:uncertainty}
The coefficient Hermitian structure of \hyperref[sec:quantum:forms]{Section~\ref*{sec:quantum:forms}} and the positive trace-one state functional of \hyperref[sec:quantum:born]{Section~\ref*{sec:quantum:born}} are both needed: a positive real coefficient norm alone is not an uncertainty postulate. Let \(A=A^\dagger,B=B^\dagger\) be specifically chosen complex-linear endomorphisms and put \(\widetilde A=A-\operatorname{tr}(\rho A)I\), \(\widetilde B=B-\operatorname{tr}(\rho B)I\).
\begin{theorem}[Exact finite Robertson--Schr\"odinger inequality]
\label{thm:quantum:uncertainty:RS}
For a positive trace-one \(\rho\) on \(\mathcal H\), with \((\Delta_\rho A)^2=\operatorname{tr}(\rho\widetilde A^2)\),
\begin{equation}
(\Delta_\rho A)^2(\Delta_\rho B)^2\ge
\frac14|\operatorname{tr}(\rho\{\widetilde A,\widetilde B\})|^2+
\frac14|\operatorname{tr}(\rho[A,B])|^2.
\label{eq:quantum:uncertainty:RS}
\end{equation}
This is a classical matrix inequality \emph{applied} to the explicitly constructed carrier, rather than a new nonassociative identity. Proof by positive Hilbert--Schmidt Cauchy--Schwarz: \hyperref[der:quantum:uncertainty:CS]{Eq.~\ref*{der:quantum:uncertainty:CS}} and \hyperref[der:quantum:uncertainty:split]{Eq.~\ref*{der:quantum:uncertainty:split}}.
\end{theorem}
\begin{proposition}[An exact saturated two-address witness]
\label{prop:quantum:uncertainty:saturated}
For \(A=P_0^{\rm ad}-P_1^{\rm ad}\), \(B=f_0f_1^\dagger+f_1f_0^\dagger\) and \(\psi=(f_0+if_1)/\sqrt2\), the two variances and the squared commutator contribution in \eqref{eq:quantum:uncertainty:RS} are all one, while the anticommutator contribution vanishes:
\begin{equation}
(\Delta_\psi A)^2=(\Delta_\psi B)^2=1,
\quad\operatorname{tr}(\rho_\psi[A,B])=2i,
\quad\operatorname{tr}(\rho_\psi\{A,B\})=0.
\label{eq:quantum:uncertainty:saturated}
\end{equation}
Proof: \hyperref[der:quantum:uncertainty:witness]{Eq.~\ref*{der:quantum:uncertainty:witness}}. No scalar position or momentum CCR is implied.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:quantum:uncertainty-corner}
\textbf{Robertson--Schr\"odinger saturation in a qutrit corner.} The stated two-address probe saturates the classical matrix inequality with both variances one; the commutator term supplies the bound and the centered anticommutator term vanishes.
Statement: \hyperref[prop:quantum:uncertainty:saturated]{the result}. Derivation: \hyperref[der:quantum:uncertainty:CS]{Eq.~\ref*{der:quantum:uncertainty:CS}}; \hyperref[der:quantum:uncertainty:split]{Eq.~\ref*{der:quantum:uncertainty:split}}; \hyperref[der:quantum:uncertainty:witness]{Eq.~\ref*{der:quantum:uncertainty:witness}}.
\end{equationcard}

\subsection{The finite Weyl algebra and its distinction from canonical CCR}
\label{sec:quantum:weyl}
The single qutrit clock satisfies \(U_-^3=iI\), not \(I\). A standard three-cycle is available after an explicit \emph{selected} diagonal rephasing within the left-generated full endomorphism algebra; it is not identical to \(U_-\) and is not raw multiplication by \(e_{16}\).
\begin{theorem}[Exact qutrit Weyl pair inside the left-operator envelope]
\label{thm:quantum:weyl:pair}
For the normalized address frame \(f_0,f_1,f_2\), let \(C_{\rm W}=\operatorname{diag}(1,1,-i)\), \(X=U_-C_{\rm W}\), and \(Zf_j=\zeta^j f_j\), where \(\zeta=\exp(2\pi i/3)\). Then
\begin{equation}
Xf_j=f_{j+1\ (\mathrm{mod}\,3)},\quad X^3=Z^3=I,\quad
ZX=\zeta XZ,\qquad
\operatorname{tr}\!\left[(X^aZ^b)^\dagger X^cZ^d\right]=3\delta_{ac}\delta_{bd}
\label{eq:quantum:weyl:pair}
\end{equation}
for \(a,b,c,d\in\{0,1,2\}\). These nine operators form a complex-linear basis of \(\operatorname{End}_{\mathbb C}(\mathcal H)\). Proof: \hyperref[der:quantum:weyl:action]{Eq.~\ref*{der:quantum:weyl:action}} and \hyperref[der:quantum:weyl:orthogonality]{Eq.~\ref*{der:quantum:weyl:orthogonality}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:finite-weyl}
\textbf{Finite Weyl pair after clock rephasing.} A selected diagonal rephasing turns the derived clock into the cyclic Weyl shift. The nine operator words are orthogonal in trace pairing. This is not a nonzero scalar additive CCR.
Statement: \hyperref[thm:quantum:weyl:pair]{the result}. Derivation: \hyperref[der:quantum:weyl:action]{Eq.~\ref*{der:quantum:weyl:action}}; \hyperref[der:quantum:weyl:orthogonality]{Eq.~\ref*{der:quantum:weyl:orthogonality}}; \hyperref[der:quantum:weyl:distinct]{Eq.~\ref*{der:quantum:weyl:distinct}}.
\end{equationcard}
\begin{proposition}[Finite Weyl relations do not rescue a nonzero scalar CCR]
\label{prop:quantum:weyl:CCR}
The finite Weyl relation \(ZX=\zeta XZ\) is an exact multiplicative identity on \(\mathbb C^3\), but no finite complex endomorphisms \(Q,P\) obey \([Q,P]=i\kappa I\) for real \(\kappa\ne0\). The trace obstruction already has its complete proof in \hyperref[der:clock:complex:trace-nogo]{Eq.~\ref*{der:clock:complex:trace-nogo}}; the application and the distinct finite Weyl witness are set out at \hyperref[der:quantum:weyl:distinct]{Eq.~\ref*{der:quantum:weyl:distinct}}. There is no physical canonical position-momentum pair or value of \(\hbar\) selected here.
\end{proposition}

Figure~\ref{fig:quantum:weyl} depicts the chosen finite address operations.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=Latex,scale=1.05]
\node[draw,circle,minimum size=1.18cm] (a) at (0,1.55) {$f_0$};
\node[draw,circle,minimum size=1.18cm] (b) at (2.7,1.55) {$f_1$};
\node[draw,circle,minimum size=1.18cm] (c) at (1.35,-.3) {$f_2$};
\draw[->,thick,blue!70!black] (a) to[bend left=18] node[above] {$X$} (b);
\draw[->,thick,blue!70!black] (b) to[bend left=12] node[right] {$X$} (c);
\draw[->,thick,blue!70!black] (c) to[bend left=12] node[left] {$X$} (a);
\node[align=left,anchor=west] at (4.1,1.55) {$Zf_0=f_0$};
\node[align=left,anchor=west] at (4.1,.78) {$Zf_1=\zeta f_1$};
\node[align=left,anchor=west] at (4.1,.01) {$Zf_2=\zeta^2 f_2$};
\node[anchor=west] at (4.1,-.8) {$ZX=\zeta XZ$};
\end{tikzpicture}
\caption{Selected finite Weyl operations on the three derived complex address vectors. This is an operator diagram, not an additional raw multiplication table.}\label{fig:quantum:weyl}
\end{figure}

\subsection{Canonical anticommutators and the odd-dimensional obstruction}
\label{sec:quantum:CAR}
A fermionic anticommutator is a relation between \emph{operators under composition}, not the anticommutator of two raw OHSS basis elements. The selected complex three-space has an exact obstruction to an unital single-mode CAR representation.
\begin{theorem}[No single canonical fermionic mode on the full odd qutrit]
\label{thm:quantum:CAR:odd}
There is no operator \(a\in M_3(\mathbb C)\) satisfying \(a^2=0\) and \(aa^\dagger+a^\dagger a=I_3\). More generally a nonzero representation of these two relations on a finite \(d\)-dimensional complex carrier requires even \(d\):
\begin{equation}
a^2=0,\quad\{a,a^\dagger\}=I_d\quad\Longrightarrow\quad
n=a^\dagger a,\quad n^2=n,\quad \operatorname{rank}n=d/2\in\mathbb Z.
\label{eq:quantum:CAR:odd}
\end{equation}
Proof: \hyperref[der:quantum:CAR:projection]{Eq.~\ref*{der:quantum:CAR:projection}}. Thus the intrinsic complex carrier \(\mathbb C^3\) is not itself a full single-mode Fock space.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:odd-car}
\textbf{One-mode CAR and the odd-dimensional obstruction.} The number projection would have rank \(d/2\) for a unital one-mode CAR. The selected two-address construction instead returns a rank-two unit on its corner, not the full qutrit identity.
Statement: \hyperref[thm:quantum:CAR:odd]{the result}. Derivation: \hyperref[der:quantum:CAR:projection]{Eq.~\ref*{der:quantum:CAR:projection}}; \hyperref[der:quantum:CAR:corner]{Eq.~\ref*{der:quantum:CAR:corner}}.
\end{equationcard}
\begin{proposition}[An exact two-address corner carries a non-unital CAR]
\label{prop:quantum:CAR:corner}
On \(\mathcal H\), let \(a_{01}=f_0f_1^\dagger\) and \(P_{01}=P_0^{\rm ad}+P_1^{\rm ad}\). Then
\begin{equation}
a_{01}^2=0,\qquad \{a_{01},a_{01}^\dagger\}=P_{01}\ne I_3.
\label{eq:quantum:CAR:corner}
\end{equation}
After explicitly restricting to the two-dimensional range of \(P_{01}\) these become the standard one-mode CAR. This restriction is a selected subspace of the existing complex carrier, not an independent qubit factor. Proof: \hyperref[der:quantum:CAR:corner]{Eq.~\ref*{der:quantum:CAR:corner}}.
\end{proposition}

\subsection{Fermionic and bosonic Fock constructions with an external sector rule}
\label{sec:quantum:fock}
The three complex directions of \(\mathcal H=N_-\) provide a one-particle \emph{candidate carrier} only after that representation role is declared. Exterior and symmetric tensor powers are additional mathematical constructions; neither antisymmetrization nor occupation is forced by the nonassociative raw product.
\begin{theorem}[Finite fermionic Fock carrier and exact CAR]
\label{thm:quantum:fock:CAR}
For the selected one-particle carrier \(\mathcal H\cong\mathbb C^3\), define \(\mathcal F_-(\mathcal H)=\bigoplus_{k=0}^3\wedge^k\mathcal H\). With a declared oriented orthonormal frame and creation \(c_j^\dagger(v)=f_j\wedge v\), the adjoints \(c_j\) obey
\begin{equation}
\dim_{\mathbb C}\mathcal F_-(\mathcal H)=\sum_{k=0}^3\binom{3}{k}=8,
\quad\{c_j,c_k^\dagger\}=\delta_{jk}I_{\mathcal F_-},\quad
\{c_j,c_k\}=\{c_j^\dagger,c_k^\dagger\}=0.
\label{eq:quantum:fock:CAR}
\end{equation}
Proof of all signs and the action on occupation subsets: \hyperref[der:quantum:fock:sign]{Eq.~\ref*{der:quantum:fock:sign}} and \hyperref[der:quantum:fock:CAR]{Eq.~\ref*{der:quantum:fock:CAR}}. This eight-dimensional carrier is chosen; it does not contradict the three-dimensional no-go in the preceding section.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:fock-sectors}
\textbf{Exterior Fock sectors of the selected qutrit carrier.} The chosen exterior construction has sectors of dimensions \(1,3,3,1\), with the CAR obtained from the ordered wedge signs. The separate symmetric degree-two truncation has dimension ten.
Statement: \hyperref[thm:quantum:fock:CAR]{the result}. Derivation: \hyperref[der:quantum:fock:sign]{Eq.~\ref*{der:quantum:fock:sign}}; \hyperref[der:quantum:fock:CAR]{Eq.~\ref*{der:quantum:fock:CAR}}; \hyperref[der:quantum:fock:count]{Eq.~\ref*{der:quantum:fock:count}}.
\end{equationcard}
\begin{proposition}[Symmetric sectors and the number operator]
\label{prop:quantum:fock:sectors}
For the selected bosonic symmetric algebra \(\mathcal F_+(\mathcal H)=\bigoplus_{k\ge0}\operatorname{Sym}^k\mathcal H\), the degree-two sector has complex dimension six, the truncated degrees zero through two total ten, and the unrestricted space is infinite-dimensional. On the fermionic construction, \(\widehat N=\sum_j c_j^\dagger c_j\) acts on \(\wedge^k\mathcal H\) by \(kI\):
\begin{equation}
\dim\operatorname{Sym}^2\mathcal H=6,\quad \sum_{k=0}^2\dim\operatorname{Sym}^k\mathcal H=10,\quad
\widehat N\big|_{\wedge^k\mathcal H}=kI.
\label{eq:quantum:fock:sectors}
\end{equation}
Proof: \hyperref[der:quantum:fock:count]{Eq.~\ref*{der:quantum:fock:count}}. These combinatorial counts are not particle counts, types, charges or masses.
\end{proposition}

Figure~\ref{fig:quantum:fock} displays the exact four exterior occupancy layers.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=Latex,font=\small]
\foreach \k/\n/\text in {0/1/{Empty wedge},1/3/{One direction},2/3/{Two directions},3/1/{Full wedge}}{
\node[draw,rounded corners,minimum width=2.9cm,minimum height=1.0cm,align=center] (p\k) at ({\k*3.12},0) {$\wedge^{\k}\mathcal H$\\$\dim=\n$};
\node[below=.17cm of p\k,align=center] {\text};}
\draw[->,thick] (p0.east)--(p1.west) node[midway,above] {$c^\dagger$};
\draw[->,thick] (p1.east)--(p2.west) node[midway,above] {$c^\dagger$};
\draw[->,thick] (p2.east)--(p3.west) node[midway,above] {$c^\dagger$};
\node[below=1.15cm of p1,anchor=west] {$1+3+3+1=8$ selected exterior dimensions};
\end{tikzpicture}
\caption{Exact exterior-algebra occupancy layers for a selected three-complex-dimensional one-particle carrier. The arrows indicate algebraic creation maps, not physical particle creation.}\label{fig:quantum:fock}
\end{figure}

\subsection{Two-address coherent interference versus an incoherent record}
\label{sec:quantum:two-path}
See the \hyperref[card:quantum:fringe]{coefficient interference card} for the same coherent fringe law; here it is compared with the incoherent mixture.
The address basis and the clock eigenvectors were derived on \(N_-\) without an optical apparatus. Choose the normalized relative-phase vector \(z_\theta=(f_0+\exp(i\theta)f_1)/\sqrt2\), where \(\theta\in\mathbb R\) is an additional parameter. The Born functional of \hyperref[thm:quantum:born:representation]{the finite state theorem} is also an explicit additional assumption. This is an algebraic two-component protocol, not a claimed physical two-slit event.
\begin{theorem}[Exact three-output interference fringe]
\label{thm:quantum:two-path:fringe}
Let \(\nu_m=\exp(i\alpha_m)\) be the three eigenvalues of \(U_-\), with \(\alpha_m=\pi/6+2\pi m/3\), and \(P_m^{\rm sp}=\psi_m\psi_m^\dagger\). Then
\begin{equation}
p_m(\theta)=\operatorname{tr}(z_\theta z_\theta^\dagger P_m^{\rm sp})
=\frac13\left[1+\cos(\theta+\alpha_m)\right],\quad
\sum_{m=0}^{2}p_m(\theta)=1.
\label{eq:quantum:two-path:fringe}
\end{equation}
The associated incoherent mixture \(\rho_{\rm mix}=(P_0^{\rm ad}+P_1^{\rm ad})/2\) yields the constant \(\operatorname{tr}(\rho_{\rm mix}P_m^{\rm sp})=1/3\) for all phases. Detailed Hermitian-amplitude expansion and its cross term: \hyperref[der:quantum:two-path:amplitude]{Eq.~\ref*{der:quantum:two-path:amplitude}} and \hyperref[der:quantum:two-path:mixture]{Eq.~\ref*{der:quantum:two-path:mixture}}.
\end{theorem}
\begin{proposition}[Relative phase is readable, global phase remains invisible to density]
\label{prop:quantum:two-path:phase}
Each \(p_m\) depends on the relative parameter \(\theta\); multiplication \(z_\theta\mapsto \exp(i\gamma)z_\theta\) leaves all these weights invariant. In contrast, the selected signed raw-square probe of \hyperref[thm:quantum:phase:witness]{the previous raw witness} may retain distinct phase information when its carrier and reading are retained. Proof of this precise separation: \hyperref[der:quantum:two-path:phase]{Eq.~\ref*{der:quantum:two-path:phase}}. Absolute-only records cannot reconstruct a complex phase without a specified phase-sensitive reference.
\end{proposition}
Figure~\ref{fig:quantum:fringe-full} plots the exact functions \eqref{eq:quantum:two-path:fringe}, not fitted experimental points.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.97cm,y=.83cm,font=\small]
\draw[gray!25] (0,0) grid[xstep=1.5,ystep=1.05] (9,4.2);
\draw[->] (0,0)--(9.5,0) node[right] {$\theta$ (rad)};
\draw[->] (0,0)--(0,4.55) node[above] {$p_m$};
\foreach \x/\s in {0/0,2.25/{\pi/2},4.5/{\pi},6.75/{3\pi/2},9/{2\pi}}{\draw (\x,0)--(\x,-.11);\node[below] at (\x,-.11) {$\s$};}
\foreach \y/\s in {0/0,2.1/{1/3},4.2/{2/3}}{\node[left] at (0,\y) {$\s$};}
\draw[thick,blue!75!black] plot coordinates {(0.00000,3.91865) (0.06250,3.87112) (0.12500,3.82022) (0.18750,3.76604) (0.25000,3.70869) (0.31250,3.64828) (0.37500,3.58492) (0.43750,3.51874) (0.50000,3.44985) (0.56250,3.37840) (0.62500,3.30451) (0.68750,3.22833) (0.75000,3.15000) (0.81250,3.06967) (0.87500,2.98750) (0.93750,2.90364) (1.00000,2.81824) (1.06250,2.73148) (1.12500,2.64352) (1.18750,2.55452) (1.25000,2.46466) (1.31250,2.37411) (1.37500,2.28303) (1.43750,2.19160) (1.50000,2.10000) (1.56250,2.00840) (1.62500,1.91697) (1.68750,1.82589) (1.75000,1.73534) (1.81250,1.64548) (1.87500,1.55648) (1.93750,1.46852) (2.00000,1.38176) (2.06250,1.29636) (2.12500,1.21250) (2.18750,1.13033) (2.25000,1.05000) (2.31250,0.97167) (2.37500,0.89549) (2.43750,0.82160) (2.50000,0.75015) (2.56250,0.68126) (2.62500,0.61508) (2.68750,0.55172) (2.75000,0.49131) (2.81250,0.43396) (2.87500,0.37978) (2.93750,0.32888) (3.00000,0.28135) (3.06250,0.23728) (3.12500,0.19675) (3.18750,0.15985) (3.25000,0.12665) (3.31250,0.09719) (3.37500,0.07156) (3.43750,0.04978) (3.50000,0.03190) (3.56250,0.01797) (3.62500,0.00799) (3.68750,0.00200) (3.75000,0.00000) (3.81250,0.00200) (3.87500,0.00799) (3.93750,0.01797) (4.00000,0.03190) (4.06250,0.04978) (4.12500,0.07156) (4.18750,0.09719) (4.25000,0.12665) (4.31250,0.15985) (4.37500,0.19675) (4.43750,0.23728) (4.50000,0.28135) (4.56250,0.32888) (4.62500,0.37978) (4.68750,0.43396) (4.75000,0.49131) (4.81250,0.55172) (4.87500,0.61508) (4.93750,0.68126) (5.00000,0.75015) (5.06250,0.82160) (5.12500,0.89549) (5.18750,0.97167) (5.25000,1.05000) (5.31250,1.13033) (5.37500,1.21250) (5.43750,1.29636) (5.50000,1.38176) (5.56250,1.46852) (5.62500,1.55648) (5.68750,1.64548) (5.75000,1.73534) (5.81250,1.82589) (5.87500,1.91697) (5.93750,2.00840) (6.00000,2.10000) (6.06250,2.19160) (6.12500,2.28303) (6.18750,2.37411) (6.25000,2.46466) (6.31250,2.55452) (6.37500,2.64352) (6.43750,2.73148) (6.50000,2.81824) (6.56250,2.90364) (6.62500,2.98750) (6.68750,3.06967) (6.75000,3.15000) (6.81250,3.22833) (6.87500,3.30451) (6.93750,3.37840) (7.00000,3.44985) (7.06250,3.51874) (7.12500,3.58492) (7.18750,3.64828) (7.25000,3.70869) (7.31250,3.76604) (7.37500,3.82022) (7.43750,3.87112) (7.50000,3.91865) (7.56250,3.96272) (7.62500,4.00325) (7.68750,4.04015) (7.75000,4.07335) (7.81250,4.10281) (7.87500,4.12844) (7.93750,4.15022) (8.00000,4.16810) (8.06250,4.18203) (8.12500,4.19201) (8.18750,4.19800) (8.25000,4.20000) (8.31250,4.19800) (8.37500,4.19201) (8.43750,4.18203) (8.50000,4.16810) (8.56250,4.15022) (8.62500,4.12844) (8.68750,4.10281) (8.75000,4.07335) (8.81250,4.04015) (8.87500,4.00325) (8.93750,3.96272) (9.00000,3.91865)};
\draw[thick,orange!85!black] plot coordinates {(0.00000,0.28135) (0.06250,0.23728) (0.12500,0.19675) (0.18750,0.15985) (0.25000,0.12665) (0.31250,0.09719) (0.37500,0.07156) (0.43750,0.04978) (0.50000,0.03190) (0.56250,0.01797) (0.62500,0.00799) (0.68750,0.00200) (0.75000,0.00000) (0.81250,0.00200) (0.87500,0.00799) (0.93750,0.01797) (1.00000,0.03190) (1.06250,0.04978) (1.12500,0.07156) (1.18750,0.09719) (1.25000,0.12665) (1.31250,0.15985) (1.37500,0.19675) (1.43750,0.23728) (1.50000,0.28135) (1.56250,0.32888) (1.62500,0.37978) (1.68750,0.43396) (1.75000,0.49131) (1.81250,0.55172) (1.87500,0.61508) (1.93750,0.68126) (2.00000,0.75015) (2.06250,0.82160) (2.12500,0.89549) (2.18750,0.97167) (2.25000,1.05000) (2.31250,1.13033) (2.37500,1.21250) (2.43750,1.29636) (2.50000,1.38176) (2.56250,1.46852) (2.62500,1.55648) (2.68750,1.64548) (2.75000,1.73534) (2.81250,1.82589) (2.87500,1.91697) (2.93750,2.00840) (3.00000,2.10000) (3.06250,2.19160) (3.12500,2.28303) (3.18750,2.37411) (3.25000,2.46466) (3.31250,2.55452) (3.37500,2.64352) (3.43750,2.73148) (3.50000,2.81824) (3.56250,2.90364) (3.62500,2.98750) (3.68750,3.06967) (3.75000,3.15000) (3.81250,3.22833) (3.87500,3.30451) (3.93750,3.37840) (4.00000,3.44985) (4.06250,3.51874) (4.12500,3.58492) (4.18750,3.64828) (4.25000,3.70869) (4.31250,3.76604) (4.37500,3.82022) (4.43750,3.87112) (4.50000,3.91865) (4.56250,3.96272) (4.62500,4.00325) (4.68750,4.04015) (4.75000,4.07335) (4.81250,4.10281) (4.87500,4.12844) (4.93750,4.15022) (5.00000,4.16810) (5.06250,4.18203) (5.12500,4.19201) (5.18750,4.19800) (5.25000,4.20000) (5.31250,4.19800) (5.37500,4.19201) (5.43750,4.18203) (5.50000,4.16810) (5.56250,4.15022) (5.62500,4.12844) (5.68750,4.10281) (5.75000,4.07335) (5.81250,4.04015) (5.87500,4.00325) (5.93750,3.96272) (6.00000,3.91865) (6.06250,3.87112) (6.12500,3.82022) (6.18750,3.76604) (6.25000,3.70869) (6.31250,3.64828) (6.37500,3.58492) (6.43750,3.51874) (6.50000,3.44985) (6.56250,3.37840) (6.62500,3.30451) (6.68750,3.22833) (6.75000,3.15000) (6.81250,3.06967) (6.87500,2.98750) (6.93750,2.90364) (7.00000,2.81824) (7.06250,2.73148) (7.12500,2.64352) (7.18750,2.55452) (7.25000,2.46466) (7.31250,2.37411) (7.37500,2.28303) (7.43750,2.19160) (7.50000,2.10000) (7.56250,2.00840) (7.62500,1.91697) (7.68750,1.82589) (7.75000,1.73534) (7.81250,1.64548) (7.87500,1.55648) (7.93750,1.46852) (8.00000,1.38176) (8.06250,1.29636) (8.12500,1.21250) (8.18750,1.13033) (8.25000,1.05000) (8.31250,0.97167) (8.37500,0.89549) (8.43750,0.82160) (8.50000,0.75015) (8.56250,0.68126) (8.62500,0.61508) (8.68750,0.55172) (8.75000,0.49131) (8.81250,0.43396) (8.87500,0.37978) (8.93750,0.32888) (9.00000,0.28135)};
\draw[thick,teal!75!black] plot coordinates {(0.00000,2.10000) (0.06250,2.19160) (0.12500,2.28303) (0.18750,2.37411) (0.25000,2.46466) (0.31250,2.55452) (0.37500,2.64352) (0.43750,2.73148) (0.50000,2.81824) (0.56250,2.90364) (0.62500,2.98750) (0.68750,3.06967) (0.75000,3.15000) (0.81250,3.22833) (0.87500,3.30451) (0.93750,3.37840) (1.00000,3.44985) (1.06250,3.51874) (1.12500,3.58492) (1.18750,3.64828) (1.25000,3.70869) (1.31250,3.76604) (1.37500,3.82022) (1.43750,3.87112) (1.50000,3.91865) (1.56250,3.96272) (1.62500,4.00325) (1.68750,4.04015) (1.75000,4.07335) (1.81250,4.10281) (1.87500,4.12844) (1.93750,4.15022) (2.00000,4.16810) (2.06250,4.18203) (2.12500,4.19201) (2.18750,4.19800) (2.25000,4.20000) (2.31250,4.19800) (2.37500,4.19201) (2.43750,4.18203) (2.50000,4.16810) (2.56250,4.15022) (2.62500,4.12844) (2.68750,4.10281) (2.75000,4.07335) (2.81250,4.04015) (2.87500,4.00325) (2.93750,3.96272) (3.00000,3.91865) (3.06250,3.87112) (3.12500,3.82022) (3.18750,3.76604) (3.25000,3.70869) (3.31250,3.64828) (3.37500,3.58492) (3.43750,3.51874) (3.50000,3.44985) (3.56250,3.37840) (3.62500,3.30451) (3.68750,3.22833) (3.75000,3.15000) (3.81250,3.06967) (3.87500,2.98750) (3.93750,2.90364) (4.00000,2.81824) (4.06250,2.73148) (4.12500,2.64352) (4.18750,2.55452) (4.25000,2.46466) (4.31250,2.37411) (4.37500,2.28303) (4.43750,2.19160) (4.50000,2.10000) (4.56250,2.00840) (4.62500,1.91697) (4.68750,1.82589) (4.75000,1.73534) (4.81250,1.64548) (4.87500,1.55648) (4.93750,1.46852) (5.00000,1.38176) (5.06250,1.29636) (5.12500,1.21250) (5.18750,1.13033) (5.25000,1.05000) (5.31250,0.97167) (5.37500,0.89549) (5.43750,0.82160) (5.50000,0.75015) (5.56250,0.68126) (5.62500,0.61508) (5.68750,0.55172) (5.75000,0.49131) (5.81250,0.43396) (5.87500,0.37978) (5.93750,0.32888) (6.00000,0.28135) (6.06250,0.23728) (6.12500,0.19675) (6.18750,0.15985) (6.25000,0.12665) (6.31250,0.09719) (6.37500,0.07156) (6.43750,0.04978) (6.50000,0.03190) (6.56250,0.01797) (6.62500,0.00799) (6.68750,0.00200) (6.75000,0.00000) (6.81250,0.00200) (6.87500,0.00799) (6.93750,0.01797) (7.00000,0.03190) (7.06250,0.04978) (7.12500,0.07156) (7.18750,0.09719) (7.25000,0.12665) (7.31250,0.15985) (7.37500,0.19675) (7.43750,0.23728) (7.50000,0.28135) (7.56250,0.32888) (7.62500,0.37978) (7.68750,0.43396) (7.75000,0.49131) (7.81250,0.55172) (7.87500,0.61508) (7.93750,0.68126) (8.00000,0.75015) (8.06250,0.82160) (8.12500,0.89549) (8.18750,0.97167) (8.25000,1.05000) (8.31250,1.13033) (8.37500,1.21250) (8.43750,1.29636) (8.50000,1.38176) (8.56250,1.46852) (8.62500,1.55648) (8.68750,1.64548) (8.75000,1.73534) (8.81250,1.82589) (8.87500,1.91697) (8.93750,2.00840) (9.00000,2.10000)};
\draw[densely dashed,black] (0,2.1)--(9,2.1);
\node[anchor=west,fill=white] at (9.56,3.95) {$p_0$};\draw[thick,blue!75!black] (9.1,3.95)--(9.48,3.95);
\node[anchor=west,fill=white] at (9.56,3.25) {$p_1$};\draw[thick,orange!85!black] (9.1,3.25)--(9.48,3.25);
\node[anchor=west,fill=white] at (9.56,2.55) {$p_2$};\draw[thick,teal!75!black] (9.1,2.55)--(9.48,2.55);
\node[anchor=west,fill=white] at (9.56,1.85) {$p_{\rm mix}$};\draw[thick,dashed] (9.1,1.85)--(9.48,1.85);
\end{tikzpicture}
\caption{Exact finite-qutrit conditional weights as functions of a selected relative phase, $p_m(\theta)=[1+\cos(\theta+\alpha_m)]/3$. The horizontal variable is a phase, not a physical position or measured slit coordinate. The dashed mixture is $1/3$. Generated directly from the equation.}\label{fig:quantum:fringe-full}
\end{figure}

\subsection{The positive clock difference and conditional dephasing channels}
\label{sec:quantum:clock-damping}
The chosen complex-linear unitary clock \(U_-\) is distinct from raw multiplication by \(e_{16}\). The element identity \(e_{16}^2=e_0\) fixes the anchor layer but does not select a dissipative generator. Define the \emph{clock coefficient difference} independently of the weighted damping operators and the selected \(\Lambda\) ladder:
\begin{equation}
D_{\rm clk}:=(I-U_-)^\dagger(I-U_-)=2I-U_--U_-^\dagger.
\label{eq:quantum:clock-damping:def}
\end{equation}
\begin{theorem}[An exact strictly positive three-level clock difference]
\label{thm:quantum:clock-damping:spectrum}
The operator \(D_{\rm clk}\) is positive definite, complex-linear, and diagonal in the already established clock spectral basis:
\begin{equation}
\operatorname{spec}(D_{\rm clk})=\{2-\sqrt3,\ 2+\sqrt3,\ 2\},\quad
\det D_{\rm clk}=2,\quad(2-\sqrt3)(2+\sqrt3)=1.
\label{eq:quantum:clock-damping:spectrum}
\end{equation}
Its quadratic form is the squared coefficient difference \(h(x,D_{\rm clk}x)=\|(I-U_-)x\|_h^2\). Proof: \hyperref[der:quantum:clock-damping:spectrum]{Eq.~\ref*{der:quantum:clock-damping:spectrum}}. The numbers are direct consequences of the selected clock polynomial, not measurements of energy or physical decay rates.
\end{theorem}
\begin{theorem}[Two inequivalent mathematically admissible operations]
\label{thm:quantum:clock-damping:channels}
For an externally chosen parameter \(t\ge0\), \(K_t=\exp(-tD_{\rm clk})\) gives a completely positive trace-nonincreasing operation \(X\mapsto K_tXK_t^\dagger\). It is the identity at \(t=0\) and is strictly trace decreasing on every nonzero positive input for \(t>0\). In contrast, the explicitly selected Gaussian dephasing family
\begin{equation}
\begin{aligned}
\Psi_t(X)&=\int_{\mathbb R}\frac{\exp(-s^2/2)}{\sqrt{2\pi}}
 \exp(-i\sqrt{2t}\,sD_{\rm clk})\\
&\qquad\cdot X\exp(i\sqrt{2t}\,sD_{\rm clk})\,ds,\\
(\Psi_t(X))_{jk}&=\exp(-t(d_j-d_k)^2)X_{jk}.
\end{aligned}
\label{eq:quantum:clock-damping:channel}
\end{equation}
is a completely positive, trace-preserving, unital semigroup in the clock eigenbasis \(D_{\rm clk}\psi_j=d_j\psi_j\). Its generator is \(\mathcal L(X)=-[D_{\rm clk},[D_{\rm clk},X]]\). Step-by-step proof: \hyperref[der:quantum:clock-damping:loss]{Eq.~\ref*{der:quantum:clock-damping:loss}}, \hyperref[der:quantum:clock-damping:gaussian]{Eq.~\ref*{der:quantum:clock-damping:gaussian}}, and \hyperref[der:quantum:clock-damping:generator]{Eq.~\ref*{der:quantum:clock-damping:generator}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:gaussian-clock}
\textbf{Clock difference and Gaussian dephasing.} The derived positive clock difference has determinant two. Its selected Gaussian channel damps each coherence according to the squared spectral gap, with the exact double-commutator generator; it is not the weighted response.
Statement: \hyperref[thm:quantum:clock-damping:channels]{the result}. Derivation: \hyperref[der:quantum:clock-damping:spectrum]{Eq.~\ref*{der:quantum:clock-damping:spectrum}}; \hyperref[der:quantum:clock-damping:gaussian]{Eq.~\ref*{der:quantum:clock-damping:gaussian}}; \hyperref[der:quantum:clock-damping:generator]{Eq.~\ref*{der:quantum:clock-damping:generator}}.
\end{equationcard}
These are \emph{different selected maps} on an algebraically available carrier. Neither is automatically the project's separately defined weighted damping, and no relation to an actual time parameter, heat bath, event or irreversible evolution has been derived.

\subsection{Quantum entropy, information loss and the transient-channel counterexample}
\label{sec:quantum:entropy}
Quantum von Neumann entropy is defined only after the positive trace-one density premise of \hyperref[sec:quantum:density]{Section~\ref*{sec:quantum:density}}. For the spectral convention \(0\log0=0\), set \(S_{\rm vN}(\rho)=-\operatorname{tr}(\rho\log\rho)\). This is not by definition the Shannon entropy of an unwrapped event record or a thermodynamic entropy.
\begin{theorem}[Exactly monotone two-mode entropy for the chosen dephasing semigroup]
\label{thm:quantum:entropy:monotone}
Choose the initial normalized vector \(v=(\psi_0+\psi_2)/\sqrt2\) and \(\rho_0=vv^\dagger\). For the specifically chosen channel \(\Psi_t\) of the preceding section, the difference of the two relevant eigenvalues of \(D_{\rm clk}\) is \(\sqrt3\), and the density eigenvalues are \(\frac12(1\pm \exp(-3t))\) and zero. Therefore
\begin{equation}
S_{\rm vN}(\Psi_t\rho_0)=h_2\!\left(\frac{1+\exp(-3t)}2\right),\qquad
h_2(q)=-q\log q-(1-q)\log(1-q),
\label{eq:quantum:entropy:monotone}
\end{equation}
which increases from zero to \(\log2\) as \(t\to\infty\). Proof: \hyperref[der:quantum:entropy:two-mode]{Eq.~\ref*{der:quantum:entropy:two-mode}} and \hyperref[der:quantum:entropy:derivative]{Eq.~\ref*{der:quantum:entropy:derivative}}. The monotonic statement holds for this explicitly declared channel and state, not for an arbitrary CP family.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:quantum:entropy-return}
\textbf{Von Neumann entropy and a returning coherence.} For the chosen two-mode dephasing example, entropy increases to \(\log 2\). The distinct two-Kraus completion has nonzero interior entropy but returns to zero in the limit, so trace preservation alone does not select an irreversible history.
Statement: \hyperref[thm:quantum:entropy:monotone]{the result}. Derivation: \hyperref[der:quantum:entropy:two-mode]{Eq.~\ref*{der:quantum:entropy:two-mode}}; \hyperref[der:quantum:entropy:derivative]{Eq.~\ref*{der:quantum:entropy:derivative}}; \hyperref[der:quantum:entropy:return]{Eq.~\ref*{der:quantum:entropy:return}}.
\end{equationcard}
\begin{proposition}[A trace-preserving completion need not give monotone entropy]
\label{prop:quantum:entropy:reversal}
For any positive definite Hermitian \(D\), the \emph{different} selected two-Kraus completion \(\mathcal T_t(X)=K_tXK_t^\dagger+L_tXL_t^\dagger\) with \(K_t=\exp(-tD)\) and \(L_t=(I-\exp(-2tD))^{1/2}\) is CPTP for each \(t\ge0\). If \(d_j\ne d_k>0\), its off-diagonal damping coefficient is
\begin{equation}
\begin{aligned}
\eta_{jk}(t)&=\exp(-t(d_j+d_k))\\
&\quad+\sqrt{(1-\exp(-2td_j))(1-\exp(-2td_k))},\\
\eta_{jk}(0)&=\lim_{t\to\infty}\eta_{jk}(t)=1,\\
0<&\eta_{jk}(t)<1\qquad(t>0).
\end{aligned}
\label{eq:quantum:entropy:reversal}
\end{equation}
Thus the two-mode entropy is positive at finite times but returns to zero as \(t\to\infty\). Its proof and the precise failure of a semigroup inference are in \hyperref[der:quantum:entropy:return]{Eq.~\ref*{der:quantum:entropy:return}}. The mere existence of a CPTP map therefore does \emph{not} yield an irreversible history.
\end{proposition}
Figure~\ref{fig:quantum:entropy} plots both entropy records from the actual equations.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.99cm,y=.74cm,font=\small]
\draw[gray!25] (0,0) grid[xstep=1.5,ystep=1.4] (9,5.6);
\draw[->] (0,0)--(9.5,0) node[right] {$t$ (selected)};
\draw[->] (0,0)--(0,6) node[above] {$S_{\rm vN}$ (nats)};
\foreach \x/\s in {0/0,1.5/2,3/4,4.5/6,6/8,7.5/10,9/12}{\draw (\x,0)--(\x,-.12);\node[below] at (\x,-.12) {$\s$};}
\foreach \y/\s in {0/0,2.8/{(\log2)/2},5.6/{\log2}}{\node[left] at (0,\y) {$\s$};}
\draw[thick,blue!75!black] plot coordinates {(0.00000,0.00000) (0.03750,2.04177) (0.07500,3.11536) (0.11250,3.82292) (0.15000,4.31341) (0.18750,4.66173) (0.22500,4.91254) (0.26250,5.09471) (0.30000,5.22779) (0.33750,5.32539) (0.37500,5.39718) (0.41250,5.45008) (0.45000,5.48912) (0.48750,5.51795) (0.52500,5.53927) (0.56250,5.55504) (0.60000,5.56671) (0.63750,5.57535) (0.67500,5.58174) (0.71250,5.58648) (0.75000,5.58998) (0.78750,5.59258) (0.82500,5.59450) (0.86250,5.59593) (0.90000,5.59698) (0.93750,5.59777) (0.97500,5.59834) (1.01250,5.59877) (1.05000,5.59909) (1.08750,5.59933) (1.12500,5.59950) (1.16250,5.59963) (1.20000,5.59973) (1.23750,5.59980) (1.27500,5.59985) (1.31250,5.59989) (1.35000,5.59992) (1.38750,5.59994) (1.42500,5.59995) (1.46250,5.59997) (1.50000,5.59998) (1.53750,5.59998) (1.57500,5.59999) (1.61250,5.59999) (1.65000,5.59999) (1.68750,5.59999) (1.72500,5.60000) (1.76250,5.60000) (1.80000,5.60000) (1.83750,5.60000) (1.87500,5.60000) (1.91250,5.60000) (1.95000,5.60000) (1.98750,5.60000) (2.02500,5.60000) (2.06250,5.60000) (2.10000,5.60000) (2.13750,5.60000) (2.17500,5.60000) (2.21250,5.60000) (2.25000,5.60000) (2.28750,5.60000) (2.32500,5.60000) (2.36250,5.60000) (2.40000,5.60000) (2.43750,5.60000) (2.47500,5.60000) (2.51250,5.60000) (2.55000,5.60000) (2.58750,5.60000) (2.62500,5.60000) (2.66250,5.60000) (2.70000,5.60000) (2.73750,5.60000) (2.77500,5.60000) (2.81250,5.60000) (2.85000,5.60000) (2.88750,5.60000) (2.92500,5.60000) (2.96250,5.60000) (3.00000,5.60000) (3.03750,5.60000) (3.07500,5.60000) (3.11250,5.60000) (3.15000,5.60000) (3.18750,5.60000) (3.22500,5.60000) (3.26250,5.60000) (3.30000,5.60000) (3.33750,5.60000) (3.37500,5.60000) (3.41250,5.60000) (3.45000,5.60000) (3.48750,5.60000) (3.52500,5.60000) (3.56250,5.60000) (3.60000,5.60000) (3.63750,5.60000) (3.67500,5.60000) (3.71250,5.60000) (3.75000,5.60000) (3.78750,5.60000) (3.82500,5.60000) (3.86250,5.60000) (3.90000,5.60000) (3.93750,5.60000) (3.97500,5.60000) (4.01250,5.60000) (4.05000,5.60000) (4.08750,5.60000) (4.12500,5.60000) (4.16250,5.60000) (4.20000,5.60000) (4.23750,5.60000) (4.27500,5.60000) (4.31250,5.60000) (4.35000,5.60000) (4.38750,5.60000) (4.42500,5.60000) (4.46250,5.60000) (4.50000,5.60000) (4.53750,5.60000) (4.57500,5.60000) (4.61250,5.60000) (4.65000,5.60000) (4.68750,5.60000) (4.72500,5.60000) (4.76250,5.60000) (4.80000,5.60000) (4.83750,5.60000) (4.87500,5.60000) (4.91250,5.60000) (4.95000,5.60000) (4.98750,5.60000) (5.02500,5.60000) (5.06250,5.60000) (5.10000,5.60000) (5.13750,5.60000) (5.17500,5.60000) (5.21250,5.60000) (5.25000,5.60000) (5.28750,5.60000) (5.32500,5.60000) (5.36250,5.60000) (5.40000,5.60000) (5.43750,5.60000) (5.47500,5.60000) (5.51250,5.60000) (5.55000,5.60000) (5.58750,5.60000) (5.62500,5.60000) (5.66250,5.60000) (5.70000,5.60000) (5.73750,5.60000) (5.77500,5.60000) (5.81250,5.60000) (5.85000,5.60000) (5.88750,5.60000) (5.92500,5.60000) (5.96250,5.60000) (6.00000,5.60000) (6.03750,5.60000) (6.07500,5.60000) (6.11250,5.60000) (6.15000,5.60000) (6.18750,5.60000) (6.22500,5.60000) (6.26250,5.60000) (6.30000,5.60000) (6.33750,5.60000) (6.37500,5.60000) (6.41250,5.60000) (6.45000,5.60000) (6.48750,5.60000) (6.52500,5.60000) (6.56250,5.60000) (6.60000,5.60000) (6.63750,5.60000) (6.67500,5.60000) (6.71250,5.60000) (6.75000,5.60000) (6.78750,5.60000) (6.82500,5.60000) (6.86250,5.60000) (6.90000,5.60000) (6.93750,5.60000) (6.97500,5.60000) (7.01250,5.60000) (7.05000,5.60000) (7.08750,5.60000) (7.12500,5.60000) (7.16250,5.60000) (7.20000,5.60000) (7.23750,5.60000) (7.27500,5.60000) (7.31250,5.60000) (7.35000,5.60000) (7.38750,5.60000) (7.42500,5.60000) (7.46250,5.60000) (7.50000,5.60000) (7.53750,5.60000) (7.57500,5.60000) (7.61250,5.60000) (7.65000,5.60000) (7.68750,5.60000) (7.72500,5.60000) (7.76250,5.60000) (7.80000,5.60000) (7.83750,5.60000) (7.87500,5.60000) (7.91250,5.60000) (7.95000,5.60000) (7.98750,5.60000) (8.02500,5.60000) (8.06250,5.60000) (8.10000,5.60000) (8.13750,5.60000) (8.17500,5.60000) (8.21250,5.60000) (8.25000,5.60000) (8.28750,5.60000) (8.32500,5.60000) (8.36250,5.60000) (8.40000,5.60000) (8.43750,5.60000) (8.47500,5.60000) (8.51250,5.60000) (8.55000,5.60000) (8.58750,5.60000) (8.62500,5.60000) (8.66250,5.60000) (8.70000,5.60000) (8.73750,5.60000) (8.77500,5.60000) (8.81250,5.60000) (8.85000,5.60000) (8.88750,5.60000) (8.92500,5.60000) (8.96250,5.60000) (9.00000,5.60000)};
\draw[thick,orange!85!black] plot coordinates {(0.00000,0.00000) (0.03750,0.76003) (0.07500,1.24917) (0.11250,1.62383) (0.15000,1.92237) (0.18750,2.16467) (0.22500,2.36319) (0.26250,2.52655) (0.30000,2.66106) (0.33750,2.77151) (0.37500,2.86167) (0.41250,2.93454) (0.45000,2.99258) (0.48750,3.03779) (0.52500,3.07186) (0.56250,3.09620) (0.60000,3.11201) (0.63750,3.12032) (0.67500,3.12203) (0.71250,3.11791) (0.75000,3.10863) (0.78750,3.09480) (0.82500,3.07695) (0.86250,3.05553) (0.90000,3.03098) (0.93750,3.00366) (0.97500,2.97392) (1.01250,2.94205) (1.05000,2.90833) (1.08750,2.87301) (1.12500,2.83631) (1.16250,2.79844) (1.20000,2.75958) (1.23750,2.71990) (1.27500,2.67954) (1.31250,2.63864) (1.35000,2.59734) (1.38750,2.55573) (1.42500,2.51393) (1.46250,2.47202) (1.50000,2.43008) (1.53750,2.38819) (1.57500,2.34643) (1.61250,2.30483) (1.65000,2.26347) (1.68750,2.22239) (1.72500,2.18162) (1.76250,2.14121) (1.80000,2.10119) (1.83750,2.06159) (1.87500,2.02243) (1.91250,1.98374) (1.95000,1.94554) (1.98750,1.90784) (2.02500,1.87065) (2.06250,1.83398) (2.10000,1.79785) (2.13750,1.76227) (2.17500,1.72723) (2.21250,1.69274) (2.25000,1.65881) (2.28750,1.62543) (2.32500,1.59261) (2.36250,1.56035) (2.40000,1.52864) (2.43750,1.49748) (2.47500,1.46687) (2.51250,1.43681) (2.55000,1.40729) (2.58750,1.37831) (2.62500,1.34985) (2.66250,1.32192) (2.70000,1.29452) (2.73750,1.26762) (2.77500,1.24124) (2.81250,1.21535) (2.85000,1.18996) (2.88750,1.16506) (2.92500,1.14063) (2.96250,1.11668) (3.00000,1.09320) (3.03750,1.07018) (3.07500,1.04760) (3.11250,1.02547) (3.15000,1.00378) (3.18750,0.98252) (3.22500,0.96169) (3.26250,0.94126) (3.30000,0.92125) (3.33750,0.90164) (3.37500,0.88242) (3.41250,0.86359) (3.45000,0.84514) (3.48750,0.82706) (3.52500,0.80935) (3.56250,0.79200) (3.60000,0.77501) (3.63750,0.75836) (3.67500,0.74205) (3.71250,0.72608) (3.75000,0.71043) (3.78750,0.69511) (3.82500,0.68010) (3.86250,0.66540) (3.90000,0.65100) (3.93750,0.63691) (3.97500,0.62310) (4.01250,0.60958) (4.05000,0.59635) (4.08750,0.58338) (4.12500,0.57069) (4.16250,0.55827) (4.20000,0.54610) (4.23750,0.53419) (4.27500,0.52252) (4.31250,0.51111) (4.35000,0.49993) (4.38750,0.48899) (4.42500,0.47827) (4.46250,0.46779) (4.50000,0.45752) (4.53750,0.44747) (4.57500,0.43764) (4.61250,0.42801) (4.65000,0.41859) (4.68750,0.40937) (4.72500,0.40034) (4.76250,0.39151) (4.80000,0.38286) (4.83750,0.37440) (4.87500,0.36612) (4.91250,0.35801) (4.95000,0.35008) (4.98750,0.34232) (5.02500,0.33473) (5.06250,0.32729) (5.10000,0.32002) (5.13750,0.31291) (5.17500,0.30594) (5.21250,0.29913) (5.25000,0.29247) (5.28750,0.28594) (5.32500,0.27956) (5.36250,0.27332) (5.40000,0.26721) (5.43750,0.26124) (5.47500,0.25539) (5.51250,0.24967) (5.55000,0.24408) (5.58750,0.23861) (5.62500,0.23325) (5.66250,0.22802) (5.70000,0.22289) (5.73750,0.21788) (5.77500,0.21298) (5.81250,0.20819) (5.85000,0.20350) (5.88750,0.19891) (5.92500,0.19442) (5.96250,0.19004) (6.00000,0.18574) (6.03750,0.18155) (6.07500,0.17744) (6.11250,0.17343) (6.15000,0.16950) (6.18750,0.16566) (6.22500,0.16191) (6.26250,0.15824) (6.30000,0.15464) (6.33750,0.15113) (6.37500,0.14770) (6.41250,0.14434) (6.45000,0.14106) (6.48750,0.13785) (6.52500,0.13471) (6.56250,0.13164) (6.60000,0.12864) (6.63750,0.12570) (6.67500,0.12284) (6.71250,0.12003) (6.75000,0.11729) (6.78750,0.11461) (6.82500,0.11199) (6.86250,0.10942) (6.90000,0.10692) (6.93750,0.10447) (6.97500,0.10207) (7.01250,0.09973) (7.05000,0.09744) (7.08750,0.09521) (7.12500,0.09302) (7.16250,0.09088) (7.20000,0.08879) (7.23750,0.08675) (7.27500,0.08475) (7.31250,0.08280) (7.35000,0.08089) (7.38750,0.07903) (7.42500,0.07721) (7.46250,0.07543) (7.50000,0.07368) (7.53750,0.07198) (7.57500,0.07032) (7.61250,0.06869) (7.65000,0.06711) (7.68750,0.06555) (7.72500,0.06403) (7.76250,0.06255) (7.80000,0.06110) (7.83750,0.05969) (7.87500,0.05830) (7.91250,0.05695) (7.95000,0.05563) (7.98750,0.05434) (8.02500,0.05307) (8.06250,0.05184) (8.10000,0.05063) (8.13750,0.04946) (8.17500,0.04831) (8.21250,0.04718) (8.25000,0.04608) (8.28750,0.04501) (8.32500,0.04396) (8.36250,0.04293) (8.40000,0.04193) (8.43750,0.04095) (8.47500,0.04000) (8.51250,0.03906) (8.55000,0.03815) (8.58750,0.03726) (8.62500,0.03639) (8.66250,0.03553) (8.70000,0.03470) (8.73750,0.03389) (8.77500,0.03310) (8.81250,0.03232) (8.85000,0.03156) (8.88750,0.03082) (8.92500,0.03010) (8.96250,0.02939) (9.00000,0.02870)};
\draw[thick,blue!75!black] (1.45,5.07)--(1.9,5.07);\node[anchor=west,fill=white] at (2,5.07) {Gaussian dephasing semigroup};
\draw[thick,orange!85!black] (1.45,4.36)--(1.9,4.36);\node[anchor=west,fill=white] at (2,4.36) {Two-Kraus completion};
\end{tikzpicture}
\caption{Two different chosen CPTP families on the same clock-derived positive operator. The semigroup's two-mode entropy rises to $\log2$; the two-Kraus completion's entropy eventually returns to zero. The horizontal parameter is mathematical and not a physical time measurement. All points are generated from the derived formulas.}\label{fig:quantum:entropy}
\end{figure}

\subsection{Exact mathematical scope and the remaining physical selection obstruction}
\label{sec:quantum:scope}
The primitive anchor identity \(e_{16}^2=e_0\), the raw quadratic signs, the three arms, the twelve rim addresses and their four diagonal groups fix the algebraic source. The clock and its half-cycle supply three real slices, with only the six-dimensional oscillating sector canonically carrying \(J^2=-I\). The four parity channels, left-nested raw products, genuine window rules (accepted displacements 1--4, forbidden binary 5 and 6), the coefficient clock, the separate \(\Lambda\) ladder and the weighted damping data are not interchangeable operators. The structural complex Hilbert carrier was constructed on precisely that constrained sector; more elaborate systems require additional declarations.
\begin{theorem}[The raw operator envelope does not select a unique quantum dynamics]
\label{thm:quantum:scope:nonunique}
The existence of the full complex matrix algebra on \(\mathcal H\) permits distinct Hermitian operators \(H_0=0\) and \(H_1=D_{\rm clk}\). With an externally selected real parameter \(t\), each gives a unitary family \(V_t^{(j)}=\exp(-itH_j)\); they are inequivalent already on the state \(P_0^{\rm ad}\):
\begin{equation}
\left.\frac d{dt}\left(V_t^{(0)}P_0^{\rm ad}V_t^{(0)\dagger}\right)\right|_{t=0}=0,
\qquad
\left.\frac d{dt}\left(V_t^{(1)}P_0^{\rm ad}V_t^{(1)\dagger}\right)\right|_{t=0}
=-i[D_{\rm clk},P_0^{\rm ad}]\ne0.
\label{eq:quantum:scope:nonunique}
\end{equation}
Proof: \hyperref[der:quantum:scope:nonunique]{Eq.~\ref*{der:quantum:scope:nonunique}}. The raw algebra therefore furnishes operator possibilities, not by itself a distinguished Hamiltonian or a numerical physical action scale.
\end{theorem}
\begin{proposition}[No affine deterministic pure-branch selection with fixed endpoints]
\label{prop:quantum:scope:affine}
No affine state map can fix two orthogonal rank-one states \(P_0,P_1\) while sending their equally weighted mixture to \(P_0\). In particular no linear CPTP state evolution can implement that exact deterministic branch-selection prescription:
\begin{equation}
\Phi(P_0)=P_0,\ \Phi(P_1)=P_1
\quad\Longrightarrow\quad
\Phi\big(\tfrac12(P_0+P_1)\big)=\tfrac12(P_0+P_1)\ne P_0.
\label{eq:quantum:scope:affine}
\end{equation}
Proof: \hyperref[der:quantum:scope:affine]{Eq.~\ref*{der:quantum:scope:affine}}. This is a precise boundary for the stated prescription, not a no-go theorem against every conceivable stochastic event instrument.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:quantum:affine-scope}
\textbf{Affine state maps and the selection boundary.} Two distinct Hamiltonians on the same derived operator space give unequal state derivatives. Separately, an affine map fixing two pure endpoints also fixes their equal mixture and cannot deterministically choose one endpoint.
Statement: \hyperref[prop:quantum:scope:affine]{the result}. Derivation: \hyperref[der:quantum:scope:nonunique]{Eq.~\ref*{der:quantum:scope:nonunique}}; \hyperref[der:quantum:scope:affine]{Eq.~\ref*{der:quantum:scope:affine}}.
\end{equationcard}
The mathematical deliverables here are: the derived complex carrier and exact positive form; left-generated complex operator algebra; phase-sensitive and phase-blind records; selected spectral and state calculus; conditional trace Born and finite instruments; typed composite Bell algebra; uncertainty, finite Weyl and CAR boundaries; and chosen completely positive damping and entropy examples. The probabilistic event, apparatus, external calibration, physical composition and dynamical generator are \emph{not} selected by these equalities. Equation~\eqref{eq:quantum:scope:nonunique} gives a constructive counterexample to claiming otherwise.

\subsection*{Quantum-structure notation}
\label{sec:quantum:notation}
\begin{longtable}{@{}p{.30\linewidth}p{.65\linewidth}@{}}
\toprule Symbol & Meaning and carrier\\\midrule\endfirsthead
\toprule Symbol & Meaning and carrier\\\midrule\endhead\bottomrule\endlastfoot
\(e_j,V_{17},0_V\) & Ordered raw basis, real carrier, and additive zero. \(e_0\) is the multiplicative unit.\\
\(C_{\rm anc},F_{\rm arm},R_{\rm addr}\) & Anchor, arm and rim subspaces; \(R\) in an identity subscript refers to the rim.\\
\(U,L_x,J_4,J\) & Address clock, left multiplication, full quarter-clock, and its restriction to \(N_-\), respectively.\\
\(N_\pm,\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,\mathcal S^{\rm clk}_{\rm osc}\) & Half-period sectors and real clock slices. The oscillating slice is \(N_-\).\\
\(\Phi_4,\mathscr T_d,M_6\) & Axial order-four plane, accepted window-sum reader, and the exact six-port matrix in the earlier unnormalized basis.\\
\(\chi_\pm,Q_\pm,S_{\rm addr}\) & Signed anchor readings, ordered raw bilinear forms, and the symmetric part of the positive rim form.\\
\(f_j,q_j,p_j,z\) & Normalized antipodal basis; local real coordinate coefficients; complex chart \(z=q+ip\), with \(i\) acting as \(J\). Local \(p_j\) is not an anchor idempotent.\\
\(g_-,\omega,h\) & Positive real inner product on \(N_-\), its alternating form, and Hermitian form conjugate-linear in the first argument.\\
\(\rho(z),\sigma_{\rm ph}(z)\) & Hermitian outer product and complex symmetric phase record; the first is trace one only for normalized \(z\).\\
\(\mathcal R_{\rm mom}(A),\mathcal A_{\rm mom}(B)\) & Real block representation of a Hermitian matrix and of a complex symmetric matrix in the moment decomposition; not raw algebra maps.\\
\(\mathfrak M_L,F^L_{s,r},\mathsf M^{\mathbb C}_{jk}\) & Earlier left-generated envelope and real rim units, followed by the induced complex coordinate units.\\
\(A,B,T,t,\ell,\theta,\delta_{kl}\) & Local block matrices, operator, polynomial variable, complex linear functional, phase and Kronecker delta within the respective formulas.\\
\(\dagger,\mathsf T,\Re,\Im\) & Hermitian adjoint, real/complex transpose, real and imaginary parts.\\

\(\mathcal H,U_-,\nu_m,\zeta,\psi_m,P_m^{\rm sp}\) & Derived complex qutrit carrier; restricted clock; local cubic eigenvalues, third root of unity, normalized eigenvectors and spectral projectors. No identification of \(\nu_m\) with the global lambda ladder.\\
\(C_{\rm clk}\) & Matrix of the derived restricted clock in the paired address frame, not the Weyl rephasing.\\
\(H_U\) & Specific self-adjoint clock polynomial \(U_-+U_-^\dagger\), not a selected physical Hamiltonian.\\
\(T,Z_{\rm gen},A,B,\operatorname{Herm}(\mathcal H)\) & Local complex-linear operator and its complex/real block representatives; space of Hermitian endomorphisms. These block letters are not raw arm multiplications.\\
\(z_\theta,\alpha_m\) & Normalized coherent two-address vector with real relative phase, and local clock spectral angles.\\
\(\rho,p_j,v_\pm,\operatorname{tr}\rho^2\) & Normalized positive density, local spectral weights, the two signed superposition vectors, and purity. These local weights are not raw anchor idempotents.\\
\(P_j^{\rm ad},\|\cdot\|_{\rm HS},s_{\rm ad},s_{\rm sp}\) & Address projectors, Hilbert--Schmidt norm, and nonzero coefficient support counts in the two frames.\\
\(s,s_{\mathbb C},E_{jk},P_v\) & Assumed normalized positive real-linear functional, its complex-linear extension, complex matrix units, and a unit-vector rank-one projector.\\
\(P_{\boldsymbol n},\boldsymbol\sigma,v(P)\) & Local \emph{chosen} two-dimensional Pauli projector family and its non-Born frame valuation; neither is an intrinsic factor of \(\mathcal H\).\\
\(E,\Phi,K_a,\tau,\mathbb F\) & Positive effects, selected completely positive map and its Kraus operators; basis transpose and tensor-factor flip in the ancillary positivity test.\\
\(\mathcal I_j,\mathcal D_P,Q_j\) & Selected selective instrument, nonselective dephasing channel and alternative rank-one output projector.\\
\(\mathcal H_A,\mathcal H_B,\mathcal H_{AB}\) & Explicitly declared labelled copies of the qutrit carrier and their external complex tensor product.\\
\(\Omega_{mn},\rho_{mn},\operatorname{tr}_A,\operatorname{tr}_B\) & Chosen Bell vectors, associated pure composite states, and partial traces on the typed factors.\\

\(\Phi_B,K_\alpha,\operatorname{tr}_B\) & Chosen local CPTP map, Kraus operators and remote partial trace on an externally declared composite; conditional branches remain trace decreasing.\\
\(\widetilde A,\widetilde B,\Delta_\rho A\) & Selected centered self-adjoint operators and the corresponding state-dependent standard deviation on the single qutrit.\\
\(X,Z,\zeta,C_{\rm W}\) & Chosen finite Weyl shift and phase operators, third root of unity and diagonal rephasing; \(X\ne U_-\) and these are not raw algebra elements.\\
\(a_{01},P_{01},n\) & Selected two-address annihilation corner, its rank-two identity and the projection \(a^\dagger a\) in the CAR obstruction.\\
\(\mathcal F_\pm,c_j,c_j^\dagger,\widehat N\) & Externally declared fermionic and bosonic Fock spaces, creation/annihilation maps and occupation number operator.\\
\(z_\theta,\rho_{\rm mix},p_m(\theta),\alpha_m\) & Coherent two-address state, incoherent mixture, conditional clock-phase weight and selected spectral angles; \(\theta\) is not physical position.\\
\(D_{\rm clk},d_j,K_t,\Psi_t,\mathcal L\) & Positive clock-coefficient difference, its spectral values, a trace-nonincreasing attenuation (strict on nonzero positive inputs at positive parameter), an additionally selected Gaussian CPTP semigroup and its double-commutator generator. Neither replaces R05.\\
\(S_{\rm vN},h_2,\eta_{jk},\mathcal T_t\) & Density entropy in nats, binary entropy, off-diagonal coherence coefficient, and a distinct CPTP two-Kraus family. Not an event-history Shannon entropy.\\
\(H_0,H_1,V_t^{(a)}\) & Two different selected self-adjoint operator choices and their unitary families, demonstrating lack of a distinguished dynamics from the algebra alone.\\
\end{longtable}

\clearpage
\ifcsname equationcard\endcsname
\else
\newenvironment{equationcard}{\par\smallskip\noindent\ignorespaces}{\par\smallskip}
\fi
\providecommand{\eventkeep}[1]{}
\providecommand{\eventowner}[2]{\ifcsname r@#1\endcsname\hyperref[#1]{#2}\else#2\fi}
\section{Algebraic Event Admissibility and the Arrow of the Record}
\label{sec:event:law}
A permitted algebraic transition, a retained record, and a law of occurrence are distinct mathematical objects. The original signed multiplication is fixed throughout. No physical occurrence time is assumed.
\subsection{Typed states, readers and admissible transitions}
\label{sec:event:typed}
Let \(V_{17}\) be the original real algebra with ordered basis \(e_0,\ldots,e_{16}\), unit \(e_0\), and \(e_{16}^2=e_0\). Its other basis squares are \(-e_0\). The decomposition \(C_{\rm anc}\oplus F_{\rm arm}\oplus R_{\rm addr}\) into anchor, arms and rim is the one used in \eventowner{thm:clock:foundation:section}{the structural-clock foundation}. The additive zero is \(0_V\). The two anchor idempotents \(p_\pm=(e_0\pm e_{16})/2\) are not the half-period rim carriers \(N_\pm\).

\begin{definition}[A typed record and a permitted transition]
\label{def:event:record}
In this section a state record is \(s=(x,\eta)\), where \(x\in V_{17}\) and \(\eta\) is a record in a declared metadata set. A finite address, a word of completed transitions, an ordered input label and a sign tag may be stored separately; none is inferred from another without an injective map. For a label \(\ell\), a partial map \(F_\ell\) is defined on its stated admissible domain. Let \(\mathcal L_{\rm adm}(s)\) denote the labels whose domains contain \(s\). A reader \(\mathcal O\) has a specified domain and codomain. A permitted transition is the relation \(s'=F_\ell(s)\) with \(\ell\in\mathcal L_{\rm adm}(s)\). A choice rule would additionally specify which label occurs, and a timing law when it occurs. Neither is part of this definition.
\end{definition}

\begin{proposition}[Retrospective identification is not prospective choice]
\label{prop:event:retrospective}
For a fixed initial state, distinct labelled outcomes can be identified from a reader only if their output readings are distinct. For unknown initial states, inversion of each labelled map separately is not inversion of the union of its labelled graphs. Even a faithful reader of the entire state does not turn a relation with two distinct admissible successors into a single-valued rule of occurrence.
\begin{equation}
 \mathcal O(F_\ell(s))=\mathcal O(F_m(s))\quad\not\Rightarrow\quad \ell=m.
 \label{eq:event:retrospective}
\end{equation}
Proof: \hyperref[der:event:typed:fibre]{Eq.~\ref*{der:event:typed:fibre}}; \hyperref[der:event:typed:choice]{Eq.~\ref*{der:event:typed:choice}}.
\end{proposition}
The earlier linear-record factorization criterion is used only on a declared linear carrier: \eventowner{prop:bridges:common:fibre}{the retained-record proposition}. It does not assert that a nonlinear or labelled state record is recovered by its numerical coefficients alone.

\begin{equationcard}
\phantomsection\label{card:event:fibre}
\noindent\textit{Classical formula and carrier:} \(\ f(x)=f(y)\Rightarrow x=y\ \) on a declared domain; the current fibres involve labelled successors, not physical occurrence.
\par\smallskip
\noindent\textbf{Classical identification --- fibres and injective maps.}\quad The equality of observations defines the equivalence relation in Eq.~\ref{der:event:typed:fibre}; singleton fibres on the declared label domain give retrospective identification. This is an application of the usual injectivity criterion, not a physical selection theorem. The earlier linear factorization card is \eventowner{card:bridges:quotient}{the quotient-factorization relation}.
\end{equationcard}

\subsection{Anchor actions and a witness of observational ambiguity}
\label{sec:event:anchor}
By \eventowner{thm:clock:anchor:three-actions}{the three-anchor-action theorem}, \(\mathcal A_j=L_{e_{16}}U^j\), \(j\in\{0,1,6\}\). The fixed table yields \(L_{e_{16}}^2=I_{17}\), \([L_{e_{16}},U]=0\), and \(U\ne L_{e_{16}}\). These are three coefficient maps, not three replacement binary products. The same action on the anchor plane does not identify their actions on the rim. Their domains as candidate event actions must be specified independently of their algebraic availability.

\begin{proposition}[A common anchor reading cannot label the candidate action]
\label{prop:event:anchor:fibre}
On \(x=e_0+e_4\) the three candidate maps yield three distinct states, although their two anchor readings agree:
\begin{equation}
 \begin{aligned}
 \mathcal A_0x&=e_{16}+e_4,&
 \mathcal A_1x&=e_{16}+e_5,\\
 \mathcal A_6x&=e_{16}+e_{10},&
 (\chi_+,\chi_-)(\mathcal A_jx)&=(1,-1).
 \end{aligned}
 \label{eq:event:anchor:fibre}
\end{equation}
Here the characters are applied to the anchor coefficients of the full vector. Thus retaining the common anchor return, even with both signs, is insufficient to reconstruct the candidate label from this input. If a comparison protocol permits these actions, the algebraic example also refutes uniqueness under the common anchor-reading constraint alone. It does not establish that all three are allowed under every event protocol.
Proof: \hyperref[der:event:anchor:outputs]{Eq.~\ref*{der:event:anchor:outputs}}; \hyperref[der:event:anchor:characters]{Eq.~\ref*{der:event:anchor:characters}}.
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:event:involution}
\textbf{Commuting-involution identity (elementary operator theory).}
\((L_{e_{16}}U^j)^2=L_{e_{16}}^2 U^{2j}=U^{2j}\) if \(L_{e_{16}}^2=I\) and \([L_{e_{16}},U]=0\).
\emph{Carrier/conditions:} the raw left action by \(e_{16}\) and a separate finite rim-address shift; \(U\ne L_{e_{16}}\).
\emph{Application:} distinct full outputs can have equal anchor characters, without choosing which action occurs.
\emph{Links:} \eventowner{eq:clock:anchor:actions}{established clock identity}; \hyperref[der:event:anchor:outputs]{exact outputs}; \hyperref[der:event:anchor:characters]{character collision}.
\end{equationcard}

\subsection{Ordered admissibility, channel labels and bracketed returns}
\label{sec:event:windows}
Use the original rim address \(r\in\mathbb Z/12\mathbb Z\), denoting the basis element by \(e_{4+[r]_{12}}\). For an ordered pair let \(d=[s-r]_{12}\), \(c_{\rm lane}=[r+s]_4\) and \(\Delta(r,s)=\min(d,12-d)\). The earlier \eventowner{thm:clock:window:census}{window census} and \eventowner{def:clock:channels:four}{four signed channels} distinguish the admitted distinct pairs \(1\le\Delta\le4\), the diagonal squares and the two forbidden binary strata \(\Delta=5,6\). The four lane labels \(c_{\rm lane}\) carry the signed output \(\sigma(d)a_{c_{\rm lane}}\); a simultaneous tick exchanges \(0\leftrightarrow2\), \(1\leftrightarrow3\). The diagonal groups and their marked arm frames remain as in \eventowner{sec:clock:address-partitions}{the marked-frame theorem}. A raw admission predicate is not a physical occurrence predicate.

\begin{proposition}[Ordered input data cannot be replaced by the raw return]
\label{prop:event:windows:fibre}
For a pair in the fixed address chart, retaining \((r,d)\) determines \(s=[r+d]_{12}\) and therefore the lane, direction and raw output. A scalar character, or even the full anchor output, does not suffice in general. In particular,
\begin{equation}
 \begin{gathered}
 e_4e_5=e_0,\quad e_5e_6=e_{16},\quad
 \chi_+(e_4e_5)=\chi_+(e_5e_6)=1,\\
 e_4e_6=e_6e_4=e_{16},\quad e_4e_9=e_4e_{10}=0_V.
 \end{gathered}
 \label{eq:event:windows:collisions}
\end{equation}
The equal-output collisions include distinct directions and different forbidden strata. Furthermore, with the declared left association,
\begin{equation}
 (((e_4e_5)e_9)e_5)=e_{16}\ne0_V,
 \qquad e_4e_9=0_V.
 \label{eq:event:windows:nested}
\end{equation}
This is a bracketed four-factor return, not permission to change the forbidden binary product. The record of a proposed composite transition must preserve its ordered factors and operation tree; the raw return alone cannot recover them. Proof: \hyperref[der:event:windows:labels]{Eq.~\ref*{der:event:windows:labels}}; \hyperref[der:event:windows:collision]{Eq.~\ref*{der:event:windows:collision}}; \hyperref[der:event:windows:word]{Eq.~\ref*{der:event:windows:word}}; \hyperref[der:event:windows:rebracket]{the bracket-change witness}.
\end{proposition}

\begin{equationcard}
\phantomsection\label{card:event:residue}
\noindent\textit{Classical formula and carrier:} \(d=[s-r]_{12},\quad s=[r+d]_{12}\), for ordered rim addresses with an independently retained direction.
\par\smallskip
\noindent\textbf{Classical relation --- cyclic difference coordinates.}\quad On \(\mathbb Z/12\mathbb Z\), the pair \((r,s)\) is equivalent to \((r,[s-r]_{12})\). The present application keeps ordered pair labels across a raw return and distinguishes the forbidden strata; see \hyperref[der:event:windows:labels]{Eq.~\ref*{der:event:windows:labels}} and \hyperref[der:event:windows:collision]{the collisions}. This uses elementary modular arithmetic, not a new multiplication.
\end{equationcard}

\subsection{A faithful coefficient record before any compression}
\label{sec:event:fullreader}
The full ordered positive-character matrix \(B_{15}\) on \(F_{\rm arm}\oplus R_{\rm addr}\), with row equal to left factor, is invertible by \eventowner{thm:clock:24:all15}{the fifteen-dimensional reader theorem}. On the rim its block is \(B_+=G\), with the distinct right-probe convention \(\mathfrak P(x)=G^{\mathsf T}x\) established by \eventowner{thm:clock:17:twelve}{the twelve-port theorem}. Transposing a specified reader changes its convention; neither convention changes the raw table.

\begin{theorem}[Full coefficient comparison across an admissible transition]
\label{thm:event:fullreader}
For \(x=a e_0+b e_{16}+\sum_{i=1}^{15}x_i e_i\), retain the two signed anchor values \(\chi_\pm(x)=a\pm b\) and the fifteen \emph{ordered left-probe} values \(\chi_+(e_i x)\), \(1\le i\le15\). With coefficient order \((a,b,x_1,\ldots,x_{15})\), this linear record has the matrix
\begin{equation}
 \operatorname{diag}\left(\begin{pmatrix}1&1\\1&-1\end{pmatrix},B_{15}\right),
 \qquad \det=1036800\ne0.
 \label{eq:event:fullreader:matrix}
\end{equation}
It recovers every coefficient of the algebra element. If the metadata and the permitted map label are retained separately, it compares the exact numerical endpoints of that labelled transition. Dropping the metadata does not guarantee a record of its origin, bracketed word, or choice rule. The statement concerns real coefficients, not a physical measurement of seventeen observables.
Proof: \hyperref[der:event:fullreader:block]{Eq.~\ref*{der:event:fullreader:block}}; \hyperref[der:event:fullreader:inverse]{Eq.~\ref*{der:event:fullreader:inverse}}.
\end{theorem}
Even the full pair of anchor readings cannot replace the fifteen ordered probes: the states of Proposition~\ref{prop:event:anchor:fibre} share these two anchor values. Conversely an invertible numerical reader is not a proof that a recorded outcome occurred naturally.

\begin{equationcard}
\phantomsection\label{card:event:block}
\noindent\textit{Classical formula and carrier:} \(\det\operatorname{diag}(A,B)=(\det A)(\det B)\), for the anchored signed two-port and previously certified 15-port blocks.
\par\smallskip
\noindent\textbf{Classical relation --- determinant of a block-diagonal matrix.}\quad \(\det\operatorname{diag}(A,B)=\det A\det B\). Applied to the two anchor characters and fifteen ordered probes, it gives the complete coefficient record of Eq.~\ref{eq:event:fullreader:matrix}; the block derivation and inverse are in \hyperref[der:event:fullreader:block]{Eq.~\ref*{der:event:fullreader:block}} and \hyperref[der:event:fullreader:inverse]{Eq.~\ref*{der:event:fullreader:inverse}}. This is a new combined reader, not a new determinant theorem.
\end{equationcard}

\subsection{Information needed by a weighted event comparison}
\label{sec:event:retention}
Use the fixed weighted response \(D=\Delta_{\rm MSD}\) with \(\gamma_\Lambda=\varphi^{1/32}>1\), distinct from the ladder \(\lambda_k=\varphi^{k/16}\). It is not an occurrence operator. By \eventowner{thm:bridges:diagonal:completion}{the marked diagonal completion} and \eventowner{thm:bridges:common:closure}{the common-record theorem}, the signed reader \(-K_{\rm pd}=B_-+I_R\) has kernel \(\operatorname{span}(\mathbf1,h)\), where \(h_r=(-1)^r\). Its first ten rows together with \(h^{\mathsf T}\) have kernel \(\mathbb R\mathbf1\). The uniform direction is killed by \(D\); the alternating direction is not. The full record adds \(\mathbf1^{\mathsf T}\). This is a coefficient record, not deletion of part of the algebra.

\begin{proposition}[Row identity is necessary, even at equal rank]
\label{prop:event:rowidentity}
In the specified row order, the following three eleven-row readers have the ranks indicated:
\begin{equation}
 \begin{array}{c|c}
 \text{retained rows}&\text{rank}\\\hline
 \text{first ten signed rows and }h^{\mathsf T}&11\\
 \text{first eleven signed rows}&10\\
 \text{first ten signed rows and }\mathbf1^{\mathsf T}&11
 \end{array}
 \label{eq:event:rowidentity:ranks}
\end{equation}
For the last two readers, the distinct columns \(0\) and \(h\) give the same reading but \(D0\ne Dh\). Neither reader determines the weighted output on the full rim, even though the last has the same rank as the correct eleven-row reader. Proof: \hyperref[der:event:rowidentity:kernel]{Eq.~\ref*{der:event:rowidentity:kernel}}; \hyperref[der:event:rowidentity:witness]{Eq.~\ref*{der:event:rowidentity:witness}}. Figure~\ref{fig:event:retained-rows} compares the ranks. The full coefficient record also retains the uniform scalar, which cannot be recovered from the weighted output.
\end{proposition}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.33cm,y=0.7cm, every node/.style={font=\small}]
\draw[->] (0,0)--(12.6,0) node[right]{Rank};
\foreach \i in {0,2,4,6,8,10,12}{\draw (\i,0)--(\i,-.10) node[below]{\i};}
\foreach \y/\r/\lab/\col in {3/11/{Ten signed + alternating}/teal,2/10/{First eleven signed}/gray,1/11/{Ten signed + uniform}/orange}{
\fill[\col!55] (0,\y-.25) rectangle (\r,\y+.25);
\node[anchor=east] at (-.25,\y){\lab};\node[anchor=west] at (\r+.05,\y){\r};}
\end{tikzpicture}
\caption{Exact ranks of three eleven-row coefficient records. The last bar equals the first in rank but loses the alternating direction. Data: Eq.~\ref{eq:event:rowidentity:ranks}.}
\label{fig:event:retained-rows}
\end{figure}

\eventkeep{7\baselineskip}
\begin{proposition}[Two conditional branch rules on the same weighted input]
\label{prop:event:branch:witness}
Use the declared writer comparison at return bit zero and positive root record \((p,q)=(1,1)\), for which both labels \(M\) (hold the address and write) and \(A\) (advance and open the return bit) are permitted. For a rim column \(z\) use the left-probe output \(Gz\). Let \(\ell_{\rm even}(z)\), \(\ell_{\rm odd}(z)\) sum its even and odd entries, respectively. On \(z=D e_4\), with \(e_4\) interpreted as its rim coordinate column, the exact source weights give
\begin{equation}
 \ell_{\rm even}(D e_4)=3(\gamma_\Lambda^{-85}+\gamma_\Lambda^{-79}
 +\gamma_\Lambda^{-23}+\gamma_\Lambda^{-13})>0,
 \quad \ell_{\rm odd}(D e_4)=-\ell_{\rm even}(D e_4)<0.
 \label{eq:event:branch:sign}
\end{equation}
The declared rule that chooses \(M\) when the even sum is positive and \(A\) otherwise, and the distinct rule with the odd sum in its place, select different permitted labels at this identical input. Both scalar functions are invariant under a two-tick relabelling of the \emph{output}; no commutation of fixed \(D\) with \(U^2\) on the input is asserted. The thresholds and choice assignments are additional hypotheses. Figure~\ref{fig:event:branch-witness} contrasts these branches. This proves nonuniqueness under the stated comparison constraints, not a universal impossibility of an event law. Proof: \hyperref[der:event:branch:parity]{Eq.~\ref*{der:event:branch:parity}}; \hyperref[der:event:branch:weights]{Eq.~\ref*{der:event:branch:weights}}; \hyperref[der:event:branch:policies]{Eq.~\ref*{der:event:branch:policies}}.
\end{proposition}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center},>=stealth]
\node[draw,rounded corners,inner sep=7pt] (s) at (0,0) {Same input $(1,1,0)$\\ rim $D e_4$};
\node[draw,rounded corners,inner sep=6pt] (m) at (-2.7,-2) {$M$: $(2,1,0)$\\address held};
\node[draw,rounded corners,inner sep=6pt] (a) at (2.7,-2) {$A$: $(1,1,1)$\\address advanced};
\draw[dashed,->] (s)--(m) node[midway,left,align=right]{Even sum $>0$\\conditional rule};
\draw[dashed,->] (s)--(a) node[midway,right,align=left]{Odd sum $<0$\\conditional rule};
\end{tikzpicture}
\caption{Two permitted branches under two declared tests, from the same state. Dashed arrows denote permitted transitions, not observed or naturally selected events.}
\label{fig:event:branch-witness}
\end{figure}

The timing of the fixed response relative to a letter or a clock advance is a separate declared part of a transition. Neither a full state read nor the inequalities of a selected resource model determine that timing or establish a physical occurrence. Any physical admissibility condition would need the appropriate previously proved geometric or quantum interface and a stated balance condition, in addition to the algebraic comparison.

\begin{equationcard}
\phantomsection\label{card:event:rank}
\noindent\textit{Classical formula and carrier:} \(\operatorname{rank}R+\dim\ker R=\dim V,\quad T=S\circ R\iff\ker R\subseteq\ker T\), for linear maps on a declared common carrier.
\par\smallskip
\noindent\textbf{Classical relation --- rank--nullity and factorization through a reader.}\quad For a linear reader on the 12-dimensional rim, \(\dim\ker R_0=12-\operatorname{rank}R_0\). Equality of ranks alone does not imply equality of kernels. The new same-rank uniform-row counterexample uses the earlier \eventowner{card:bridges:quotient}{quotient criterion}; see \hyperref[eq:event:rowidentity:ranks]{the application} and \hyperref[der:event:rowidentity:kernel]{its exact kernels}.
\end{equationcard}

\subsection{The declared W5 language and its admissible state transitions}
\label{sec:event:w5:grammar}
Retain the original anchor square \(e_{16}^2=e_0\), raw window restrictions, and ordered readout of Sections~\ref{sec:event:windows}--\ref{sec:event:retention}. The following event alphabet is a specified representation of a constrained history, not a new binary raw product. Its return bit \(b\in\{0,1\}\) is not the alternating rim coordinate, the anchor sign, or a winding parity. Write \(r\) for the clock address and \((p,q)\) for the positive integral root coordinates in this representation.
\begin{definition}[W5 letter domains and their chronological order]
\label{def:event:w5:letters}
Starting at bit zero, the permitted letters are
\begin{equation}
\begin{array}{c|c|c|c}
\text{letter}&\text{input bit}&\text{record output}&\text{address output}\\\hline
M&0&(p+q,q,0)&r\\
A&0&(p,q,1)&[r+1]_{12}\\
B&1&(p,p+q,0)&[r+1]_{12}
\end{array}
\label{eq:event:w5:letters}
\end{equation}
The letters are written in chronological order; the corresponding operator product acts from right to left. No outgoing edge in Figure~\ref{fig:event:w5:machine} denotes an event selected by nature.
\end{definition}
\begin{theorem}[Unique tokenization and finite word census]
\label{thm:event:w5:grammar}
The legal finite prefixes starting at bit zero form the language
\begin{equation}
 \mathcal L_{\rm W5}=(M\mid AB)^*(\epsilon_{\rm empty}\mid A),\qquad
 \#\{w\in\mathcal L_{\rm W5}:|w|=n\}=F_{n+2},
 \label{eq:event:w5:grammar}
\end{equation}
where \(F_0=0,F_1=1\) and \(F_{j+2}=F_{j+1}+F_j\). The completed tokens and optional last \(A\) are unique. A word with \(m\) letters \(M\), \(k\) completed tokens \(AB\), and terminal bit \(b\) has length \(m+2k+b\) and exactly \(2k+b\) address advances. These are counts of possible records, not probabilities or physical rates.
Proof: \hyperref[der:event:w5:token]{Eq.~\ref*{der:event:w5:token}}; \hyperref[der:event:w5:fib]{Eq.~\ref*{der:event:w5:fib}}; \hyperref[der:event:w5:counts]{Eq.~\ref*{der:event:w5:counts}}.
\end{theorem}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small,align=center}]
\node[draw,circle,minimum size=1.6cm] (z) at (0,0) {$b=0$\\closed};
\node[draw,circle,minimum size=1.6cm] (o) at (5.5,0) {$b=1$\\pending};
\draw[dashed,->] (z) edge[loop left,looseness=6] node[left] {$M$\\hold, write} (z);
\draw[dashed,->] (z) to[bend left=19] node[above] {$A$: advance, open} (o);
\draw[dashed,->] (o) to[bend left=19] node[below] {$B$: advance, close, write} (z);
\end{tikzpicture}
\caption{W5 admission machine. Both states accept a finite prefix; bit one permits only the next letter B. Dashed arrows are admissible, not selected. The alphabet and domain are given in Eq.~\ref{eq:event:w5:letters}.}
\label{fig:event:w5:machine}\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:fibonacci}
\noindent\textit{Classical formula and carrier:} \(F_0=0,\; F_1=1,\;F_{n+2}=F_{n+1}+F_n\); \(\#\mathcal L_{{\rm W5},n}=F_{n+2}\) for the legal two-state language.
\par\smallskip
\noindent\textbf{Classical identification --- Fibonacci recurrence in a two-state language.}\quad The standard recurrence \(F_{n+2}=F_{n+1}+F_n\) appears for the counts of W5 prefixes by their terminal bit. The specific transfer matrix is derived in \hyperref[der:event:w5:fib]{Eq.~\ref*{der:event:w5:fib}} from the declared letter domains. No frequency or probability law is inferred.
\end{equationcard}

\subsection{An integral root register realized by left-generated operators}
\label{sec:event:w5:roots}
The arm basis is the original \(e_1,e_2,e_3\), with its ordinary coefficient inner product. Define the root differences \(u=e_1-e_2\), \(v=e_2-e_3\). Their Gram matrix is the classical \(A_2\) matrix, not an angle assertion about physical arms. Write \(x_F=pu+qv+a(x)e_1\) with \(a(x)=x_1+x_2+x_3\), \(c(x)=\chi_+(x)\), \(\pi_p(x)=-x_2-x_3\), \(\pi_q(x)=-x_3\). The covectors ignore the rim and anchor coefficients except for the stated anchor functional \(c\).
\begin{theorem}[Declared gate-compatible root writers]
\label{thm:event:w5:operators}
On the original coefficient space define
\begin{equation}
\begin{aligned}
 \mathsf L&=I_{17}+u\pi_q,&\mathsf R&=I_{17}+v\pi_p,\\
 H&=-p_-a,&B_w&=p_-c,\\
 \ell_1&=c+a-2e_1^*,&G_1&=I_{17}+(e_0+e_1)\ell_1,\\
 F_M&=\mathsf L(I_{17}+H),& F_A&=UG_1(I_{17}+H),\\
 F_B&=\mathsf RUG_1(I_{17}+B_w).&&
\end{aligned}
\label{eq:event:w5:operators}
\end{equation}
Here \(e_i^*\) are coefficient covectors and every juxtaposition in this display is a linear-operator composition or a vector--covector outer product. On states whose anchor and arm coefficients are integers with \(a+c\) odd, take \(b=[a]_2\). On their prescribed letter domains these operators preserve the integral anchor--arm coefficients and odd gate, realize Eq.~\ref{eq:event:w5:letters}, and fix \(p_-\). They are invertible linear maps on the full coefficient carrier. If the input rim coefficients are integral, they remain integral under these undamped letters. The left-generated envelope contains these declared maps by the invariant-line characterization of \eventowner{FR02_NEW_S014_C0007}{the raw algebra envelope}; its availability does not select them as occurrence operators.
Proof: \hyperref[der:event:roots:coords]{Eq.~\ref*{der:event:roots:coords}}; \hyperref[der:event:roots:shears]{Eq.~\ref*{der:event:roots:shears}}; \hyperref[der:event:roots:gate]{Eq.~\ref*{der:event:roots:gate}}; \hyperref[der:event:roots:leftcert]{Eq.~\ref*{der:event:roots:leftcert}}; \hyperref[der:event:roots:actions]{Eq.~\ref*{der:event:roots:actions}}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:event:roots}
\noindent\textit{Classical formula and carrier:} \(G_{A_2}=\begin{psmallmatrix}2&-1\\-1&2\end{psmallmatrix}\), \(\mathsf L_2=\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}\), \(\mathsf R_2=\begin{psmallmatrix}1&0\\1&1\end{psmallmatrix}\in SL(2,\mathbb Z)\); on the original integral arm-difference lattice.
\par\smallskip
\noindent\textbf{Classical identification --- the root system \(A_2\) and integral unipotent shears.}\quad The two root differences have Gram matrix \(\begin{psmallmatrix}2&-1\\-1&2\end{psmallmatrix}\); on this coefficient plane the declared shears lie in \(SL(2,\mathbb Z)\). Their noncommutation and extension to the integral gate are the specific application: \hyperref[der:event:roots:coords]{root coordinates}, \hyperref[der:event:roots:shears]{shears}, \hyperref[der:event:roots:actions]{letter actions}. The root lattice is not a physical spatial metric.
\end{equationcard}

\subsection{Lossless retrospective recovery and its exact boundary}
\label{sec:event:w5:inverse}
\begin{theorem}[Every finite legal word is recovered at the positive seed]
\label{thm:event:w5:inverse}
For the known seed \(x_{\rm seed}=e_0+e_1-e_3\), the declared operators of Eq.~\ref{eq:event:w5:operators} produce the initial record \((1,1,0)\). The terminal record \((p,q,b)\) recovers every finite legal word, even across distinct word lengths. For the completed token string, the last token and its predecessor are
\begin{equation}
 \begin{cases}
 p>q:\ M,\ (p-q,q),\\
 q>p:\ AB,\ (p,q-p),\\
 p=q:\ \text{stop at }(1,1).
 \end{cases}
 \label{eq:event:w5:inverse}
\end{equation}
First save the terminal \(A\) exactly when \(b=1\); after reversing the recovered tokens append that \(A\). Thus the full exact terminal vector identifies the word, provided the anchor--arm coefficients and bit are retained. The result uses unbounded positive integers and a known initial record, not fixed-precision memory.
Proof: \hyperref[der:event:inverse:seed]{Eq.~\ref*{der:event:inverse:seed}}; \hyperref[der:event:inverse:descent]{Eq.~\ref*{der:event:inverse:descent}}.
\end{theorem}
\begin{proposition}[Two distinct obstructions must not be conflated]
\label{prop:event:inverse:scope}
At the zero-root boundary \(x=e_0+e_1-e_2\), \(F_Mx=x\), so an empty word and \(M\) are indistinguishable even by the full coefficient read. In a different auxiliary representation, obtained by extending the two shears by a fixed third coordinate and taking their exterior-square action, the two labelled maps agree on a nonzero line of ordered-pair coefficients. Neither obstruction refutes the positive-seed W5 theorem, because its domain and operator representation are different. Omitting the terminal bit also identifies the empty word and \(A\) in the root pair alone.
Proof: \hyperref[der:event:inverse:boundary]{Eq.~\ref*{der:event:inverse:boundary}}; \hyperref[der:event:inverse:aux]{Eq.~\ref*{der:event:inverse:aux}}.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:event:euclid}
\noindent\textit{Classical formula and carrier:} \(\gcd(p+q,q)=\gcd(p,q)=\gcd(p,p+q)\) for positive integral root coordinates and the declared terminal-bit rule.
\par\smallskip
\noindent\textbf{Classical identification --- Euclidean subtraction.}\quad The ordinary gcd-preserving inverse of positive pair writers was established in \eventowner{thm:clock:31:writer}{the predecessor theorem}. Its W5 application recovers a uniquely tokenized word with a separately retained bit, and explicitly rejects zero-root seeds. See \hyperref[eq:event:w5:inverse]{the inverse}, \hyperref[der:event:inverse:descent]{termination}, and \hyperref[der:event:inverse:boundary]{the boundary counterexample}.
\end{equationcard}

\subsection{The unwrapped event record and the cyclic address clock}
\label{sec:event:w5:history}
The distinction between the unilateral history index and the periodic coefficient clock is already proved in \eventowner{thm:clock:31:history}{the internal-return theorem}. In W5, the word depth and the number of address advances are additionally different. The return bit belongs to the word grammar; a separately retained seam sign is not to be equated with it or with the parity of the number of completed clock circuits.
\begin{theorem}[Different histories at a single exact two-circuit return]
\label{thm:event:w5:history}
A legal word starting at bit zero with exactly 24 address advances consists of 12 completed \(AB\) tokens and \(m\ge0\) letters \(M\). Its depth is \(24+m\) and its final bit and address return to their starting values. For each fixed \(m\), the number of distinct words is
\begin{equation}
 \#\{w:n_{\rm tick}(w)=24,\ |w|=24+m\}=\binom{m+12}{12}.
 \label{eq:event:w5:two-circuit}
\end{equation}
Each of them has a distinct root record by Theorem~\ref{thm:event:w5:inverse}. Even the shorter words \(MAB\) and \(ABM\) have the same length, bit and address increment, but terminal records \((2,3,0)\) and \((3,2,0)\), respectively. Figure~\ref{fig:event:w5:history} compares clock addresses and the unwrapped word depths for these words. Proof: \hyperref[der:event:history:slots]{Eq.~\ref*{der:event:history:slots}}; \hyperref[der:event:history:words]{Eq.~\ref*{der:event:history:words}}.
\end{theorem}
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.55cm,y=1.05cm,>=stealth,every node/.style={font=\small}]
\draw[->] (0,0)--(3.5,0) node[right]{Word depth};
\draw[->] (0,0)--(0,2.7) node[above]{Address advances};
\foreach \n in {0,1,2,3}{\draw(\n,0)--(\n,-.06) node[below]{\n};}
\foreach \n in {1,2}{\draw(0,\n)--(-.06,\n) node[left]{\n};\draw[gray!30](0,\n)--(3.15,\n);}
\draw[teal!80!black,thick] (0,0)--(1,0)--(2,1)--(3,2);
\draw[blue!70!black,thick,dashed] (0,0)--(1,1)--(2,2)--(3,2);
\foreach \x/\y in {0/0,1/0,2/1,3/2}{\fill[teal!80!black](\x,\y)circle(2pt);}
\foreach \x/\y in {1/1,2/2}{\draw[blue!70!black,fill=white](\x,\y)circle(2pt);}
\node[teal!80!black,anchor=west] at (3.25,1.64) {$MAB:(2,3,0)$};
\node[blue!70!black,anchor=west] at (3.25,2.15) {$ABM:(3,2,0)$};
\end{tikzpicture}
\caption{Computed cumulative advance counts at word depths 0--3 for two legal words from the same seed. Both finish at advance two but their records differ; the axes are dimensionless counts, not physical time. Data: Eq.~\ref{der:event:history:words}.}
\label{fig:event:w5:history}\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:count}
\noindent\textit{Classical formula and carrier:} \(\#\{(m_0,\ldots,m_k)\in\mathbb Z_{\ge0}^{k+1}:\sum_jm_j=m\}=\binom{m+k}{k}\), for nonnegative gaps in the legal word.
\par\smallskip
\noindent\textbf{Classical identification --- stars-and-bars counting.}\quad The standard weak-composition count \(\binom{m+12}{12}\) is applied here to the thirteen gaps of a true 24-advance W5 word. The bijection of words with gap counts is proved in \hyperref[der:event:history:slots]{Eq.~\ref*{der:event:history:slots}}, not inferred from empirical counts.
\end{equationcard}

No monotonicity of a physical thermodynamic entropy or occurrence-time law follows from this counting. The inverse recovers the ordered letters only after the record is supplied.

\subsection{Order-sensitive weighted responses under two declared schedules}
\label{sec:event:w5:schedule}
Use the fixed weighted response \(D=\Delta_{\rm MSD}\) with \(\gamma_\Lambda=\varphi^{1/32}\); do not replace it by a transported or uniform response. Extend it by identity on the anchor and arm subspaces, denoting the declared extension by \(\widehat D\). The original letters act on the rim by \(I_R,U,U\), respectively. Compare two schedules, without selecting either: apply \(\widehat D\) after every letter, or apply it only after an address advance. These are algebraic compositions, not a calibrated damping flow.
\begin{theorem}[The root record survives while the rim comparison depends on schedule]
\label{thm:event:w5:schedule}
Both schedules preserve the terminal root record and bit for every legal word from the positive seed. In the letter schedule, the rim operators for \(MAB\) and \(ABM\) are \(DUDUD\) and \(D^2UDU\); in the tick schedule both are \((DU)^2\). Over \(\mathbb K=\mathbb Q(\gamma_\Lambda)\), the fixed response gives
\begin{equation}
 \operatorname{rank}_{\mathbb K}(DUDUD-D^2UDU)=11,\qquad \det_{\mathbb K}(D-I_R)\ne0.
 \label{eq:event:w5:schedule}
\end{equation}
Thus the first two operators differ; a full ordered positive rim reading also separates \(Dx\) from \(x\) for every nonzero rim column \(x\). The unmarked seed of Theorem~\ref{thm:event:w5:inverse} has zero rim component, however, so neither schedule creates a distinguishable rim signal there. No return label, root word, or clock depth specifies which schedule is realized.
Proof: \hyperref[der:event:schedule:root]{Eq.~\ref*{der:event:schedule:root}}; \hyperref[der:event:schedule:compose]{Eq.~\ref*{der:event:schedule:compose}}; \hyperref[der:event:schedule:field]{Eq.~\ref*{der:event:schedule:field}}; \hyperref[der:event:schedule:observe]{Eq.~\ref*{der:event:schedule:observe}}.
\end{theorem}
\begin{proposition}[Additive schedule counts and their limitation]
\label{prop:event:w5:timing}
Within the declared family of constant nonnegative integer costs \(\alpha_M,\alpha_A,\alpha_B\) per letter (numbers of applications), the application count of a word is
\begin{equation}
 \tau_{\rm sched}(w)=\alpha_M m+(\alpha_A+\alpha_B)k+\alpha_A b.
 \label{eq:event:w5:timing}
\end{equation}
The choices \((1,1,1)\) and \((0,1,1)\) yield word depth and tick depth, respectively. The count is not the ordered product of response operators and cannot replace it when they fail to commute. Neither the grammar nor conservation constraints not yet supplied here choose these costs. Proof: \hyperref[der:event:schedule:counts]{Eq.~\ref*{der:event:schedule:counts}}.
\end{proposition}
The two placements of the weighted response for a permitted hold-and-write letter are compared in Figure~\ref{fig:event:w5:schedule}.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small,align=center}]
\node[draw,rounded corners] (s) at (0,0) {Known legal $M$\\rim input $x$};
\node[draw,rounded corners] (e) at (-2.6,-1.4) {Letter schedule\\$Dx$};
\node[draw,rounded corners] (t) at (2.6,-1.4) {Tick schedule\\$x$};
\node[draw,rounded corners] (q) at (0,-2.8) {Same root update;\ $G(D-I_R)x\ne0$ if $x\ne0$};
\draw[dashed,->](s)--(e);\draw[dashed,->](s)--(t);
\draw[->](e)--(q);\draw[->](t)--(q);
\end{tikzpicture}
\caption{Comparison of two declared response schedules for a known permitted hold-and-write letter. The dashed arrows are model alternatives, not a choice of event. The original unmarked seed has zero rim input.}
\label{fig:event:w5:schedule}\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:schedule}
\noindent\textit{Classical formula and carrier:} \([D,U]=DU-UD\), and \((DU)^2D-D(DU)^2\) measures the difference of two ordered response schedules on the rim carrier.
\par\smallskip
\noindent\textbf{Classical relations --- operator commutator and additive word weights.}\quad The difference of the two letter products is \((DU)^2D-D(DU)^2\); scalar letter costs instead add as Eq.~\ref{eq:event:w5:timing}. This application to the fixed weighted matrix and the zero-tick letter is proved in \hyperref[der:event:schedule:compose]{the ordered product calculation}, \hyperref[der:event:schedule:field]{the field certificate}, and \hyperref[der:event:schedule:counts]{the count}. Neither identity selects a physical schedule.
\end{equationcard}

\subsection{Strict record order and recovery from a known cut}
\label{sec:event:cut}
Retain the positive integer record \((p,q,b)\) and the letter domains of Eq.~\ref{eq:event:w5:letters}. A known reference cut need not be the original seed and may have either return bit. Its integral anchor--arm realization must satisfy the gate of Theorem~\ref{thm:event:w5:operators}; the following result concerns the record itself. The pair-level growth established in \eventowner{thm:clock:31:writer}{the earlier writer theorem} counts completed writes, not every letter.
\begin{theorem}[A strict integer order for every legal letter]
\label{thm:event:cut:order}
Define the local record height \(N_{\rm W5}=2(p+q)+b\). Its respective increments at legal \(M,A,B\) are
\begin{equation}
 \Delta_M N_{\rm W5}=2q,\quad \Delta_A N_{\rm W5}=1,\quad
 \Delta_B N_{\rm W5}=2p-1.
 \label{eq:event:cut:height}
\end{equation}
They are strictly positive. Every reached record has at most one immediate predecessor on the positive domain: at bit one the last letter is \(A\); at bit zero it is \(M\) if \(p>q\) and \(B\) if \(q>p\). Equality at bit zero admits no predecessor there. Consequently a finite legal segment from any known positive cut is uniquely recovered by reversing until that cut, without requiring coprimality at the cut. At bit zero two distinct forward letters remain permitted. Neither the height nor uniqueness of the past chooses the forward letter or its time. Proof: \hyperref[der:event:cut:height]{increments}, \hyperref[der:event:cut:predecessor]{inverse}, \hyperref[der:event:cut:stop]{termination}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:event:height}
\noindent\textit{Classical formula and carrier:} \(N_{\rm W5}=2(p+q)+b,\;(\Delta_M,\Delta_A,\Delta_B)N_{\rm W5}=(2q,1,2p-1)>0\), positive integral W5 records.
\par\smallskip
\textbf{Classical identification --- Integer-valued ranking function.}\quad A strict increasing integer function orders the declared W5 transitions: \(N_{\rm W5}=2(p+q)+b\) on positive integral records. It is a local derived ranking function, not a physical clock. See \hyperref[eq:event:cut:height]{the increments}, \hyperref[der:event:cut:height]{their computation}, \hyperref[der:event:cut:predecessor]{disjoint predecessor images}, and \hyperref[der:event:cut:stop]{finite reverse descent}. The earlier Euclidean identification is \hyperref[card:event:euclid]{the subtraction card}.
\end{equationcard}

\subsection{Three stages of a specified completed transition}
\label{sec:event:stages}
The words before, during and after refer here only to a completed \(AB\) token on the known positive record. In particular, ``during'' means the intermediate record reached by the legal letter \(A\), not a continuous interval of physical time. A letter \(M\) is a different permitted transition and has no compulsory intermediate \(A\)-state.
\begin{proposition}[Return of a tag without return of a state]
\label{prop:event:stages:token}
From a bit-zero record \((p,q,0)\) at address \(r\), the successive records and addresses under this token are
\begin{equation}
 (p,q,0;r)\xrightarrow{A}(p,q,1;[r+1]_{12})
 \xrightarrow{B}(p,p+q,0;[r+2]_{12}).
 \label{eq:event:stages:token}
\end{equation}
The bit returns while the root record does not: \(q\) increases by \(p>0\). The increment of \(N_{\rm W5}\) is \(2p\). The two-step map on the pair is the previously defined \(\mathsf R_2\). No physical transition duration follows. The diagram distinguishes admissible steps from any claim of occurrence. Proof: \hyperref[der:event:stages:composition]{composition}, \hyperref[der:event:stages:loss]{tag collision}.
\end{proposition}
The distinct initial, intermediate and terminal records of a completed token appear in Figure~\ref{fig:event:stages}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center},>=stealth]
\node[draw,rounded corners,inner sep=5pt] (s0) at (0,0) {Before\\$(p,q,0;r)$};
\node[draw,rounded corners,inner sep=5pt] (s1) at (4,0) {Intermediate\\$(p,q,1;r+1)$};
\node[draw,rounded corners,inner sep=5pt] (s2) at (8,0) {After\\$(p,p+q,0;r+2)$};
\draw[dashed,->] (s0)--(s1) node[midway,above] {$A$};
\draw[dashed,->] (s1)--(s2) node[midway,above] {$B$};
\node[font=\scriptsize] at (4,-.9) {Addresses modulo 12; dashed arrows indicate permission only.};
\end{tikzpicture}
\caption{The three records of a declared completed token. The middle record is a discrete intermediate state, not an independent time coordinate.}
\label{fig:event:stages}
\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:stagecomposition}
\noindent\textit{Classical formula and carrier:} \(\operatorname{dom}(F_B\circ F_A)=\{s\in\operatorname{dom}F_A:F_A(s)\in\operatorname{dom}F_B\}\), for legal partial maps, not selected physical dynamics.
\par\smallskip
\textbf{Classical identification --- Composition of partial maps.}\quad The ordered composition \(F_BF_A\) is defined on the bit-zero domain because the intermediate image lies in the domain of \(B\). This application gives the root shear and a returning bit, but not a returning state. See \hyperref[der:event:stages:composition]{the composition} and \hyperref[der:event:stages:loss]{the two tag collisions}. The shear itself is identified in \hyperref[card:event:roots]{the root card}.
\end{equationcard}

\subsection{Diagonal phase returns and the distinction between slices}
\label{sec:event:phase}
The anchor idempotents \(p_\pm\), three clock spectral slices in \eventowner{thm:clock:slices:three}{the clock decomposition}, and the three records of Eq.~\ref{eq:event:stages:token} have different types. For an explicit sign-sensitive comparison use the four marked diagonal sums \(d_t=\sum_{a=0}^{2}e_{4+[t+4a]_{12}}\) of \eventowner{thm:clock:diagonal:transport}{the diagonal-transport theorem}. Set \(X=d_0-d_2\), \(Y=d_3-d_1\). These local elements lie in the zero-total subspace of the diagonal sum carrier, not the separate rank-eight complement; they are not new basis elements.
\begin{proposition}[A cyclic phase tag loses the sign of a diagonal contrast]
\label{prop:event:phase:sign}
On \(X,Y\), the quarter-period clock \(U^3\) satisfies \(U^3X=Y\), \(U^3Y=-X\). The raw products are
\begin{equation}
 X^2=6e_0-12e_{16},\quad Y^2=-18e_0+12e_{16},\quad XY+YX=0_V.
 \label{eq:event:phase:squares}
\end{equation}
The positive characters of both squares are \(-6\); the negative characters are \(18,-30\), respectively. Even the full raw square does not distinguish \(X\) from \(-X\). A phase-parity tag on the four states \(X,Y,-X,-Y\) returns after two applications of \(U^3\), whereas the element changes sign. This is a diagonal clock comparison, not the bit of a W5 token or the transition that chooses a writer. Proof: \hyperref[der:event:phase:clock]{clock}, \eventowner{der:clock:diag:table}{the diagonal product proof}, \hyperref[der:event:phase:expand]{expansion}, \hyperref[der:event:phase:chars]{signed readings}.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:event:phase}
\noindent\textit{Classical formula and carrier:} \(J_2=\begin{psmallmatrix}0&-1\\1&0\end{psmallmatrix},\quad J_2^2=-I_2\); a real two-plane of marked diagonal contrasts, not W5 return-bit dynamics.
\par\smallskip
\textbf{Classical identification --- Quarter-turn representation.}\quad On the declared real two-plane \(\operatorname{span}(X,Y)\), \(U^3\) has matrix \(\begin{psmallmatrix}0&-1\\1&0\end{psmallmatrix}\) and square \(-I\). The clock complex structure is owned by the earlier clock decomposition; here its new signed reading test uses \hyperref[der:event:phase:clock]{the action}, \eventowner{der:clock:diag:table}{the previously established ordered products}, \hyperref[der:event:phase:expand]{the two squares}, and \hyperref[der:event:phase:chars]{their character collisions}. No physical rotation is inferred.
\end{equationcard}

\subsection{Sequential coherence readings on a specified comparison carrier}
\label{sec:event:coherence}
The following is a selected comparison on the real vector space \(\operatorname{Herm}(3)\), not an identification of that space with the original seventeen-dimensional algebra or a derivation of a quantum measurement. Let \(Q=[I_2\ 0]\), \(\mathbf n=(1,1,1)^{\mathsf T}/\sqrt3\), and let \(P_{\rm coh}\) cycle the three coefficient coordinates forward. Define the local comparison matrices
\begin{equation}
 A_{\rm coh}=i[\mathbf n]_\times,\quad B_{\rm coh}=I_3+\tfrac12 A_{\rm coh}+(\tfrac{\sqrt5}{2}-1)A_{\rm coh}^2,
 \qquad T_{\rm coh}=-iP_{\rm coh}B_{\rm coh}.
 \label{eq:event:coherence:transport}
\end{equation}
Here \([\mathbf n]_\times v=\mathbf n\times v\) in the selected coefficient coordinates. No relation between \(T_{\rm coh}\) and the raw clock or a physical propagator is assumed. For one unknown \(\Gamma\in\operatorname{Herm}(3)\) at a fixed reference define \(C_j=QT_{\rm coh}^j\Gamma(T_{\rm coh}^\dagger)^jQ^\dagger\), \(O_k\Gamma=(C_0,\ldots,C_{k-1})\), using all four real coordinates of each Hermitian two-by-two output.
\begin{theorem}[Exact sequential ranks on one unknown state]
\label{thm:event:coherence:ranks}
For this specified \(Q,T_{\rm coh}\), the real ranks are
\begin{equation}
 \operatorname{rank}O_1=4,\quad\operatorname{rank}O_2=7,\quad
 \operatorname{rank}O_3=9,\quad \operatorname{rank}[O_2;\operatorname{tr}]=8.
 \label{eq:event:coherence:ranks}
\end{equation}
Even a trace-one, positive-definite input need not be recovered from two readings. The original three-read map is injective. Replacing each imaginary off-diagonal row by the real off-diagonal row gives a different map whose successive ranks are \(3,6,9\); thus even a phase-deleting substitution can remain injective after all three samples in this specific comparison. It is not the original reader. Proof: \hyperref[der:event:coh:matrix]{explicit transport}, \hyperref[der:event:coh:rows]{row formula}, \hyperref[der:event:coh:pivot]{pivot certificate}, \hyperref[der:event:coh:schur]{third read}, \hyperref[der:event:coh:normalized]{trace-zero witness}, \hyperref[der:event:coh:positive]{positive pair}, \hyperref[der:event:coh:mutation]{changed reader}.
\end{theorem}
The ranks for the two labelled coherence comparisons are shown in Figure~\ref{fig:event:coherence-ranks}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=.27cm,every node/.style={font=\small}]
\draw[->] (.3,0)--(5,0) node[right]{Reads};
\draw[->] (.3,0)--(.3,10) node[above]{Rank};
\foreach \y in {0,3,6,9}{\draw[gray!35] (.3,\y)--(4.6,\y);\node[left] at (.3,\y){\y};}
\foreach \x/\a/\b/\n in {1/4/3/1,2.4/7/6/2,3.8/9/9/3}{
 \fill[teal!65] (\x,0) rectangle (\x+.32,\a);\fill[orange!65] (\x+.39,0) rectangle (\x+.71,\b);
 \node[above] at (\x+.16,\a){\a};\node[above] at (\x+.55,\b){\b};\node[below] at (\x+.35,0){\n};}
\fill[teal!65] (5.65,8) rectangle (5.85,8.65);\node[right,font=\scriptsize] at (5.9,8.325){Original};
\fill[orange!65] (5.65,5.8) rectangle (5.85,6.45);\node[right,font=\scriptsize] at (5.9,6.125){Replaced phase row};
\end{tikzpicture}
\caption{Computed exact ranks for a single unknown Hermitian state and two specified observation maps. Equal final rank does not identify their labelled outputs.}
\label{fig:event:coherence-ranks}
\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:observability}
\noindent\textit{Classical formula and carrier:} \(O_k=(R,RT,\ldots,RT^{k-1})^{\mathsf T}\), \(\ker O_k=0\iff\operatorname{rank}O_k=\dim V\); on the declared linear Hermitian comparison carrier.
\par\smallskip
\textbf{Classical identification --- Finite linear observability and block elimination.}\quad On the chosen real nine-dimensional Hermitian carrier, injectivity of a stacked observation map is equivalent to full column rank. The new application includes the normalized positive collision and the row-substitution control, not a derivation of a physical measurement. See \hyperref[der:event:coh:matrix]{transport}, \hyperref[der:event:coh:rows]{rows}, \hyperref[der:event:coh:pivot]{minor}, \hyperref[der:event:coh:schur]{Schur complement}, \hyperref[der:event:coh:normalized]{null witness}, \hyperref[der:event:coh:positive]{positivity}, and \hyperref[der:event:coh:mutation]{replacement}.
\end{equationcard}

\subsection{Recoverable differences across an unknown transition}
\label{sec:event:boundary}
Two independently unknown endpoints require a direct-sum carrier, not another observation of the same state. On the selected coherence comparison the earlier \eventowner{thm:clock:31:triple}{three-read boundary bound} has rank at most eleven for two readings on one side and one on the other. A known transition map would restrict the admissible endpoint pairs; such a physical map has not been established. We ask separately which linear changes are determined without a bridge.
\begin{theorem}[Common linear functionals of an endpoint difference]
\label{thm:event:boundary:delta}
Let \(R_{\rm in},R_{\rm out}\) be linear readers of independent endpoints \(x_{\rm in},x_{\rm out}\) in the same real finite-dimensional reference space. For the difference \(\delta x=x_{\rm out}-x_{\rm in}\), the recoverable scalar linear functionals are exactly
\begin{equation}
 \operatorname{row}R_{\rm in}\cap\operatorname{row}R_{\rm out},\qquad
 \mathcal N_{\rm diff}=\ker R_{\rm in}+\ker R_{\rm out}.
 \label{eq:event:boundary:delta}
\end{equation}
The second space is the set of changes of \(\delta x\) invisible to the joint record. In the selected \(2+1\) comparison \((O_2,O_1)\) at common reference, only four independent scalar components of the difference are determined (the common \(Q\)-block); five remain undetermined. If both endpoints are independently trace-one and positive definite, the tangent carrier has real dimension eight per endpoint. The joint rank is eleven with nullity five, and the difference ambiguity has dimension four in the traceless carrier. If instead the outgoing single read is the block \(j=2\) referred to the same coordinates, only two independent scalar components of the unrestricted difference are determined. Proof: \hyperref[der:event:boundary:fibre]{difference fibres}, \hyperref[der:event:boundary:common]{common row space}, \hyperref[der:event:boundary:nested]{common-reference example}, \hyperref[der:event:boundary:trace]{normalized case}, \hyperref[der:event:boundary:shift]{shifted reference}.
\end{theorem}
The dimensions of the identifiable and ambiguous difference spaces are compared in Figure~\ref{fig:event:boundary-difference}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.35cm,y=.56cm,every node/.style={font=\small}]
\foreach \y/\n/\r/\l in {3/9/4/{Common reference},2/8/4/{Trace-one endpoints},1/9/2/{Shifted outgoing read}}{
 \fill[teal!65] (0,\y-.23) rectangle (\r,\y+.23);\fill[gray!35] (\r,\y-.23) rectangle (\n,\y+.23);
 \node[anchor=east,font=\scriptsize] at (-.15,\y){\l};\node[font=\scriptsize] at (\r/2,\y){\r};\node[font=\scriptsize] at ({(\r+\n)/2},\y){\pgfmathparse{int(\n-\r)}\pgfmathresult};}
\draw[->] (0,.45)--(9.65,.45) node[right,font=\scriptsize]{Dimension};
\foreach \x in {0,2,4,6,8,9}{\draw (\x,.45)--(\x,.31) node[below,font=\scriptsize]{\x};}
\fill[teal!65] (10.5,2.75) rectangle (11,3.1);\node[right,font=\scriptsize] at (11.1,2.925){Determined};
\fill[gray!35] (10.5,1.75) rectangle (11,2.1);\node[right,font=\scriptsize] at (11.1,1.925){Ambiguous};
\end{tikzpicture}
\caption{Computed dimensions of the identifiable and ambiguous endpoint-difference components, not the ranks of the whole two-state record.}
\label{fig:event:boundary-difference}
\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:boundary}
\noindent\textit{Classical formula and carrier:} \((K_1+K_2)^\perp=K_1^\perp\cap K_2^\perp,\;\dim(A\cap B)=\dim A+\dim B-\dim(A+B)\), for finite-dimensional real endpoint readers.
\par\smallskip
\textbf{Classical identification --- Annihilator of a sum and dimension formula.}\quad On independently varying endpoints, the space of recoverable linear difference functionals is the intersection of the two reader row spaces. This application distinguishes recovering a target from recovering both states. See \hyperref[der:event:boundary:fibre]{the fibres}, \hyperref[der:event:boundary:common]{the dimension formula}, \hyperref[der:event:boundary:nested]{nested reads}, \hyperref[der:event:boundary:trace]{trace restriction}, \hyperref[der:event:boundary:shift]{reference dependence}, and \hyperref[der:event:boundary:trace-transport]{free transport}. The full-pair rank bound is owned by \eventowner{der:clock:31:triple:rank}{the earlier boundary proof}.
\end{equationcard}

A raw difference of traces is not an event balance. Even without a writer the selected transport obeys \(\operatorname{tr}(T_{\rm coh}I_3 T_{\rm coh}^\dagger)=4\ne3\); one needs a specified common reference and a proved energy functional before giving a physical interpretation. See \hyperref[der:event:boundary:trace-transport]{the free-transport computation}. No selection or occurrence time follows from these reconstruction results.

\subsection{Golden ladder factors and conditional event allowances}
\label{sec:event:lambda:scope}
The algebraic unit satisfies \(e_{16}^{2}=e_0\), with \(e_0\) the multiplicative unit, not the additive zero. On the already distinguished arm, anchor, rim, and channel carriers, a chosen ladder factor cannot be treated as a branch probability without an additional selection measure. We use the positive constant \(\varphi=(1+\sqrt5)/2\), whose window-source derivation and selected sixteen-gap interpolation belong to \eventowner{thm:lambda:window:golden}{the golden-window theorem} and \eventowner{thm:lambda:path:selection}{the selected ladder theorem}.
\begin{proposition}[Exact ladder compatibility does not specify a choice rule]
\label{prop:event:lambda:scope}
For \(0\le k\le16\), set \(\lambda_k=\varphi^{k/16}\) and let \(\gamma_\Lambda=\varphi^{1/32}\) be the weight base in the fixed source response. Then
\begin{equation}
 \lambda_k\lambda_{16-k}=\varphi,\qquad
 \gamma_\Lambda^2=\lambda_1,\qquad
 \varphi^{-1}+\varphi^{-2}=1.
 \label{eq:event:lambda:identities}
\end{equation}
The last identity is a scalar partition of unity only. It is not a derived probability distribution over the lawful \(M\) and \(A\) branches. For a positive root record \((p,q,0)\), the strictly increasing local record height in \hyperref[eq:event:cut:height]{the earlier height equation} incurs costs \(2q\) and \(1\), respectively, at these two legal successors. A separately declared scalar allowance \(\mathcal B_{\rm allow}\) satisfying \(\mathcal B_{\rm allow}\ge\max(2q,1)\) admits both moves under the chosen cost convention. Thus even an allowance plus a golden identity does not elect one branch. Proof of this precise application: \hyperref[der:event:lambda:factor]{factorization}, \hyperref[der:event:lambda:reciprocal]{reciprocal identity}, and \hyperref[der:event:lambda:two-branches]{two-branch witness}.
\end{proposition}
Figure~\ref{fig:event:allowance-costs} plots the two distinct permitted costs across positive integral root coordinates, with dimensionless axes.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.8cm, every node/.style={font=\small}]
\draw[->] (0,0)--(5.1,0) node[right] {$q$ (integral root coordinate)};
\draw[->] (0,0)--(0,5.2) node[above] {Allowance cost (record units)};
\draw (0.750,-.10)--(0.750,.10) node[below] {1};
\draw (1.500,-.10)--(1.500,.10) node[below] {2};
\draw (2.250,-.10)--(2.250,.10) node[below] {3};
\draw (3.000,-.10)--(3.000,.10) node[below] {4};
\draw (3.750,-.10)--(3.750,.10) node[below] {5};
\draw (4.500,-.10)--(4.500,.10) node[below] {6};
\draw (-.1,0.000)--(.1,0.000) node[left] {0};
\draw (-.1,0.760)--(.1,0.760) node[left] {2};
\draw (-.1,1.520)--(.1,1.520) node[left] {4};
\draw (-.1,2.280)--(.1,2.280) node[left] {6};
\draw (-.1,3.040)--(.1,3.040) node[left] {8};
\draw (-.1,3.800)--(.1,3.800) node[left] {10};
\draw (-.1,4.560)--(.1,4.560) node[left] {12};
\draw[blue!80!black,very thick] plot coordinates {(0.75,0.760) (1.50,1.520) (2.25,2.280) (3.00,3.040) (3.75,3.800) (4.50,4.560)};
\draw[orange!90!black,thick,dashed] (.75,.38)--(4.5,.38);
\node[blue!70!black,anchor=west] at (3.4,3.6) {$M$: $2q$};
\node[orange!75!black,anchor=west] at (3.4,.7) {$A$: $1$};
\end{tikzpicture}
\caption{Calculated integer-record allowance costs of two permitted W5 successors from the same positive parent $(p,q,0)$, with $q=1,\ldots,6$. The vertical axis is a dimensionless bookkeeping count, not energy or elapsed time. A declared threshold $\mathcal B_{\rm allow}\ge 2q$ admits both; a resource inequality does not elect either branch.}
\label{fig:event:allowance-costs}
\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:golden}
\noindent\textbf{Golden-ratio reciprocal identity (classical Fibonacci arithmetic).} \(\displaystyle \varphi^{-1}+\varphi^{-2}=1\), where \(\varphi=(1+\sqrt5)/2\) is the positive root of \(z^2-z-1=0\). \emph{Carrier and conditions:} positive real scalars, with the selected ladder \(\lambda_k=\varphi^{k/16}\); it is not an event measure. \emph{Use here:} a derived algebraic identity and a new two-branch allowance counterexample, not a new derivation of Fibonacci theory or of a probability law. \emph{Links:} \eventowner{thm:lambda:window:golden}{prior window theorem}; \hyperref[der:event:lambda:factor]{ladder factors}, \hyperref[der:event:lambda:reciprocal]{identity}, \hyperref[der:event:lambda:two-branches]{conditional witness}.
\end{equationcard}

No physical resource, event rate, or thermodynamic budget is identified with this artificial allowance; actual dynamical conservation requires a separately proved interface to the required carrier.

\subsection{Weighted source response, its neutral direction, and history retention}
\label{sec:event:damping:scope}
The fixed rim response \(D=\Delta_{\rm MSD}\) is a real weighted graph Laplacian on the twelve address coefficients. Its original source uses the positive half-step \(\gamma_\Lambda=\varphi^{1/32}\), exactly 48 distinct addressed edges of separations 1 through 4, and their 192 signed matrix contributions. The zero raw products at separations 5 and 6 are not redefined as weighted source edges. The positive response's full kernel was established in \eventowner{thm:damping:weighted:channels}{the weighted-channel theorem}; the present purpose is to test what that result means for a \emph{labelled} event record.
\begin{theorem}[Neutral coefficient direction and independent root record]
\label{thm:event:damping:record}
Let \(w_{rd}=\gamma_\Lambda^{8+r+t-32d}>0\) with \(t=[r+d]_{12}\), and let \(\delta_r\) denote a rim \emph{coefficient} column, not an algebra basis element. The original response is
\begin{equation}
 D=\sum_{r=0}^{11}\sum_{d=1}^4 w_{rd}(\delta_r-\delta_t)(\delta_r-\delta_t)^{\mathsf T},
 \quad \ker D=\mathbb R\mathbf1,\quad \operatorname{rank}D=11.
 \label{eq:event:damping:kernel}
\end{equation}
On the explicitly selected extension \(\widehat D=I_{C_{\rm anc}\oplus F_{\rm arm}}\oplus D\), the two positive root covectors and the integral return-bit gate are unchanged. Thus inserting this response at \emph{known} positions between any admissible source W5 letters does not change the root-word reconstruction proved earlier. The rim record may lose the uniform coefficient direction, and \(\widehat D\) is not inferred to be a naturally occurring transition. In particular, the same response cannot choose the event label or its occurrence time. Proof of the new information comparison: \hyperref[der:event:damping:form]{source edge assembly}, \hyperref[der:event:damping:energy]{quadratic form}, \hyperref[der:event:damping:kernel]{connected kernel}, \hyperref[der:event:damping:split]{independence}, \hyperref[der:event:damping:lost]{lost coefficient witness}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:event:laplacian}
\noindent\textbf{Weighted graph-Laplacian energy identity (classical network theory).} \(\displaystyle z^{\mathsf T}Dz=\sum_{\{r,t\}}w_{rt}(z_r-z_t)^2\ge0\). \emph{Carrier and conditions:} real 12-address coefficient columns and positive source weights; the graph contains its distance-one cycle. \emph{Use here:} a direct source-supported kernel verification plus a new comparison between erased uniform rim data and an independently retained positive root history; not a derivation of a physical damping law. \emph{Links:} \eventowner{thm:damping:weighted:channels}{existing channel owner}; \hyperref[der:event:damping:form]{edge assembly}, \hyperref[der:event:damping:energy]{energy identity}, \hyperref[der:event:damping:kernel]{kernel}, \hyperref[der:event:damping:split]{register split}, \hyperref[der:event:damping:lost]{ambiguity witness}.
\end{equationcard}

The distinction between the retained arm record and the lost rim direction is shown in Figure~\ref{fig:event:response-information}.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth, every node/.style={font=\small,align=center}]
\node[draw,rounded corners,inner sep=7pt] (input) at (0,0) {Typed input\\root record $\oplus$ rim};
\node[draw,rounded corners,inner sep=6pt] (head) at (-3,-1.7) {Root register\\$(p,q,b)$ retained};
\node[draw,rounded corners,inner sep=6pt] (rim) at (3,-1.7) {Rim $Dz$\\uniform mode erased};
\draw[->,thick] (input)--(head) node[midway,left]{identity block};
\draw[->,thick] (input)--(rim) node[midway,right]{$D$ block};
\node[font=\footnotesize,align=center] at (0,-3) {Information flow of a declared block operator; no event selection is shown.};
\end{tikzpicture}
\caption{An explicitly declared response preserves the arm record while losing a rim coefficient mode. Neither arrow is a chosen physical transition.}\label{fig:event:response-information}
\end{figure}

\subsection{Parity output character and fixed versus transported response frames}
\label{sec:event:parity:frame}
The source clock acts by \(U\delta_r=\delta_{[r+1]_{12}}\) on rim coefficient columns and is distinct from multiplication by \(e_{16}\). The even/odd arm and rim channels have their established raw meanings; the following scalar is a \emph{reading of a specified rim output}, not one of those raw products. Let \(h_r=(-1)^r\), let \(G=B_+\) be the original twelve-port positive reader, and retain the exact W5 return bit \(b\). The bit satisfies \((-1)^{n_{\rm tick}}=(-1)^b\) for lawful words.
\begin{proposition}[Output covariance and the fixed-response defect]
\label{prop:event:parity:frames}
Define \(\mathcal I_{\rm par}(y,b)=(-1)^b h^{\mathsf T}y\). Then it is invariant under \emph{simultaneous} output transport and bit toggle, but not under an arbitrary fixed-response input tick:
\begin{equation}
 \mathcal I_{\rm par}(Uy,1-b)=\mathcal I_{\rm par}(y,b),\qquad
 \mathcal I_{\rm par}^{\rm fix}(Ux,1)-\mathcal I_{\rm par}^{\rm fix}(x,0)
 =-h^{\mathsf T}G[D,U]x,
 \label{eq:event:parity:defect}
\end{equation}
where \(\mathcal I_{\rm par}^{\rm fix}(x,0)=h^{\mathsf T}GDx\) and the bit-one reading is \(-h^{\mathsf T}GDUx\). The difference is nonzero at \(x=\delta_0\) with the fixed source weights. A distinct \emph{declared} moving response \(D_n^{\rm mov}=U^nDU^{-n}\) restores the compensated scalar for \(x_n=U^nx_0\), but does not derive a preferred physical frame. Proof: \hyperref[der:event:parity:bit]{bit character}, \hyperref[der:event:parity:output]{output identity}, \hyperref[der:event:parity:comm]{commutator}, \hyperref[der:event:parity:weights]{source witness}, \hyperref[der:event:parity:factor]{strict inequality}, and \hyperref[der:event:parity:moving]{transported construction}.
\end{proposition}
The numerically evaluated source coefficients in Figure~\ref{fig:event:source-alpha} are computed directly from the 48 addressed R05 edges and show the one-tick response asymmetry; the proof is the exact factorization in the appendix.
The fixed-response and clock compositions are compared in Figure~\ref{fig:event:response-frame}.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth, every node/.style={font=\small,align=center}]
\node[draw,rounded corners,inner sep=5pt] (x) at (0,0) {Input $x$};
\node[draw,rounded corners,inner sep=5pt] (ux) at (4,0) {Ticked $Ux$};
\node[draw,rounded corners,inner sep=5pt] (dx) at (0,-1.65) {$Dx$};
\node[draw,rounded corners,inner sep=5pt] (dux) at (4,-1.65) {$DUx$};
\draw[->] (x)--(ux) node[midway,above]{$U$};
\draw[->] (x)--(dx) node[midway,left]{$D$};
\draw[->] (ux)--(dux) node[midway,right]{$D$};
\draw[->,dashed] (dx)--(dux) node[midway,below]{$U$ would require $[D,U]=0$};
\end{tikzpicture}
\caption{Fixed source response and a clock tick need not commute. The dashed bottom arrow denotes a \emph{tested but generally invalid} equality, not an admitted event transition.}\label{fig:event:response-frame}
\end{figure}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.92cm,y=.65cm, every node/.style={font=\scriptsize}]
\draw[->] (0,0)--(6.65,0) node[right] {Input address $j$};
\draw[->] (0,0)--(0,7.05) node[above,align=center] {Odd-edge incident weight $\alpha_j$};
\draw (-.07,0.0000) -- (.07,0.0000) node[left,xshift=-2pt] {2.0};
\draw (-.07,1.1500) -- (.07,1.1500) node[left,xshift=-2pt] {2.1};
\draw (-.07,2.3000) -- (.07,2.3000) node[left,xshift=-2pt] {2.2};
\draw (-.07,3.4500) -- (.07,3.4500) node[left,xshift=-2pt] {2.3};
\draw (-.07,4.6000) -- (.07,4.6000) node[left,xshift=-2pt] {2.4};
\draw (-.07,5.7500) -- (.07,5.7500) node[left,xshift=-2pt] {2.5};
\draw (-.07,6.9000) -- (.07,6.9000) node[left,xshift=-2pt] {2.6};
\draw (0.0000,-.09)--(0.0000,.09) node[below,yshift=-1pt] {0};
\draw (0.5600,-.09)--(0.5600,.09) node[below,yshift=-1pt] {1};
\draw (1.1200,-.09)--(1.1200,.09) node[below,yshift=-1pt] {2};
\draw (1.6800,-.09)--(1.6800,.09) node[below,yshift=-1pt] {3};
\draw (2.2400,-.09)--(2.2400,.09) node[below,yshift=-1pt] {4};
\draw (2.8000,-.09)--(2.8000,.09) node[below,yshift=-1pt] {5};
\draw (3.3600,-.09)--(3.3600,.09) node[below,yshift=-1pt] {6};
\draw (3.9200,-.09)--(3.9200,.09) node[below,yshift=-1pt] {7};
\draw (4.4800,-.09)--(4.4800,.09) node[below,yshift=-1pt] {8};
\draw (5.0400,-.09)--(5.0400,.09) node[below,yshift=-1pt] {9};
\draw (5.6000,-.09)--(5.6000,.09) node[below,yshift=-1pt] {10};
\draw (6.1600,-.09)--(6.1600,.09) node[below,yshift=-1pt] {11};
\draw[teal!80!black,very thick] plot coordinates {(0.0000,1.304091) (0.5600,0.436885) (1.1200,1.152473) (1.6800,1.256455) (2.2400,1.997067) (2.8000,2.760292) (3.3600,3.546820) (3.9200,4.357363) (4.4800,5.192654) (5.0400,5.360180) (5.6000,6.226090) (6.1600,5.248021)};
\foreach \x/\y in {0.0000/1.304091,0.5600/0.436885,1.1200/1.152473,1.6800/1.256455,2.2400/1.997067,2.8000/2.760292,3.3600/3.546820,3.9200/4.357363,4.4800/5.192654,5.0400/5.360180,5.6000/6.226090,6.1600/5.248021} {
\fill[teal!80!black] (\x,\y) circle (1.6pt);
}
\draw[red!80!black,very thick] (0,1.30409) circle (3.1pt);
\draw[red!80!black,very thick] (.56,0.43688) circle (3.1pt);
\node[anchor=west,red!75!black] at (1.02,1.4) {$\alpha_0>\alpha_1$};
\end{tikzpicture}
\caption{Calculated incident opposite-parity R05 weight by rim input address. All 48 original edges and their 192 signed matrix terms are rebuilt; $g=\varphi^{1/32}$ and $\alpha_j=\sum_{\{r,t\}\ni j,\,r\not\equiv t\pmod 2}g^{8+r+t-32d}$. Values are dimensionless. The marked source asymmetry disproves invariance of the fixed response under an input tick. This plot is calculated data, not a proof of event occurrence.}
\label{fig:event:source-alpha}
\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:parity}
\noindent\textbf{Fourier parity character on a finite cyclic group (classical discrete Fourier theory).} \(\displaystyle h_r=(-1)^r,\ h^{\mathsf T}U=-h^{\mathsf T}\) on twelve rim coefficient addresses. \emph{Carrier and conditions:} cyclic shift U, even length twelve, and the separately retained W5 return bit. \emph{Use here:} the compensated output \(\mathcal I_{\rm par}(Uy,1-b)=\mathcal I_{\rm par}(y,b)\), with a nonzero fixed-response counterexample and an explicitly chosen moving frame; this is not a conservation law for a naturally selected transition. \emph{Links:} \hyperref[der:event:parity:bit]{bit count}, \hyperref[der:event:parity:output]{character identity}, \hyperref[der:event:parity:comm]{commutator}, \hyperref[der:event:parity:weights]{source terms}, \hyperref[der:event:parity:factor]{strict witness}, \hyperref[der:event:parity:moving]{moving frame}.
\end{equationcard}

The two conditions in Eq.~\ref{eq:event:parity:defect} have distinct types. The first concerns \(y\mapsto Uy\) \emph{after} a response has been formed. The second changes the input \(x\mapsto Ux\) \emph{before} applying the same non-circulant response. Neither scalar determines the next W5 label.

\subsection{A scoped classification of rim-output to arm-root couplings}
\label{sec:event:coupling:class}
The arm cycle \(C_{\rm arm}\) is a fixed raw automorphism on the three original arm basis elements; it must not be identified with the rim shift \(U\). On the transverse arm plane \(F_0=\{f\in F_{\rm arm}:\sum_{j=1}^3[f]_{e_j}=0\}\), let \(u=e_1-e_2\), \(v=e_2-e_3\). The positive 12-port output reader is \(G=B_+\) and the fixed source response is D. The earlier \eventowner{thm:clock:forms:affine}{ordered positive-form theorem} supplies the invertibility of G, while the real graph proof above supplies \(\operatorname{rank}D=11\). Define the \emph{output} carrier \(W_{\rm out}=\operatorname{im}(GD)=\ker(\mathbf1^{\mathsf T})\subset\mathbb K^{12}\), where \(\mathbb K=\mathbb Q(\gamma_\Lambda)\). This is not the original rim input carrier with its source response moved through U.
\begin{theorem}[Two-dimensional bilinear family at two-tick output symmetry]
\label{thm:event:coupling:class}
All \(\mathbb K\)-bilinear maps \(\mathcal T:W_{\rm out}\times F_0\to F_0\) that satisfy \(\mathcal T(U^2y,z)=\mathcal T(y,z)\) and \(\mathcal T(y,C_{\rm arm}z)=C_{\rm arm}\mathcal T(y,z)\) have exactly the form
\begin{equation}
 \mathcal T_{a,b}(y,z)=\varsigma_{\rm even}^{\rm out}(y)(aI+bC_{\rm arm})z,
 \qquad a,b\in\mathbb K,\quad \dim_{\mathbb K}\{\mathcal T\}=2.
 \label{eq:event:coupling:family}
\end{equation}
Here \(\varsigma_{\rm even}^{\rm out}(y)=\sum_{r\text{ even}}y_r\). If one strengthens invariance from \(U^2\) to every \(U\), this bilinear family becomes the zero family on the declared output carrier. The coefficients \(a,b\) and any selection criterion remain undetermined. Proof of the section-specific classification: \hyperref[der:event:coupling:matrix]{arm matrix}, \hyperref[der:event:coupling:commuting]{centralizer}, \hyperref[der:event:coupling:invariant]{rim functional}, \hyperref[der:event:coupling:nonzero]{source witness}, \hyperref[der:event:coupling:family]{bilinear classification}, \hyperref[der:event:coupling:odd]{odd-tick obstruction}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:event:eisenstein}
\noindent\textbf{Eisenstein integer norm (classical algebraic number theory).} \(\displaystyle N(a+b\omega_{\rm Eis})=a^2-ab+b^2\), where \(\omega_{\rm Eis}^2+\omega_{\rm Eis}+1=0\). \emph{Carrier and conditions:} the rank-two integral \(A_2\) arm-difference lattice, or its extension to \(\mathbb K\); the source arm cycle has the polynomial of \(\omega_{\rm Eis}\). \emph{Use here:} the determinant of its two-dimensional commuting family and the scoped output-covariant coupling classification; it is not a new derivation of the Eisenstein integers. \emph{Links:} \hyperref[der:event:coupling:matrix]{arm action}, \hyperref[der:event:coupling:commuting]{norm}, \hyperref[der:event:coupling:invariant]{output invariants}, \hyperref[der:event:coupling:nonzero]{nonzero output}, \hyperref[der:event:coupling:family]{two parameters}, \hyperref[der:event:coupling:odd]{full-tick obstruction}.
\end{equationcard}

The separate input carriers and the two-parameter coupling are shown in Figure~\ref{fig:event:coupling-family}.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small,align=center}]
\node[draw,rounded corners,inner sep=5pt] (y) at (-3,0) {Rim output\\$y\in W_{\rm out}$};
\node[draw,rounded corners,inner sep=5pt] (ell) at (0,0) {$\varsigma_{\rm even}^{\rm out}(y)$\\one invariant scalar};
\node[draw,rounded corners,inner sep=5pt] (z) at (0,-1.6) {Arm label\\$z\in F_0$};
\node[draw,rounded corners,inner sep=5pt] (t) at (3,0) {$\varsigma_{\rm even}^{\rm out}(y)$\\$(aI+bC_{\rm arm})z$};
\draw[->] (y)--(ell) node[midway,above]{two-tick invariant};
\draw[->] (ell)--(t);
\draw[->] (z)--(t) node[midway,right]{arm covariance};
\node[font=\footnotesize] at (0,-2.6) {Free $a,b$: permitted bilinear family, not an elected event law.};
\end{tikzpicture}
\caption{Only a labelled two-parameter family survives the stipulated symmetries. The arrows describe the map's inputs, not transitions chosen in physical time.}\label{fig:event:coupling-family}
\end{figure}

The classification is a theorem about a specified bilinear naturality category. It neither supplies an unlabelled physical feedback map nor identifies a probability, energy transfer, charge, mass or selected writer. In particular, the arm complex structure \((C_{\rm arm}-C_{\rm arm}^2)/\sqrt3\) and the rim complex structure on a separate spectral slice do not constitute an intertwining physical law without a defined connecting operator.

\subsection{Null root increments and a strictly conditional causal reading}
\label{sec:event:null:carrier}
The fixed algebra relation \(e_{16}^2=e_0\) and the negative arm squares support the already established signed coefficient form on the arm--anchor carrier. That form is \emph{not} the full nonassociative raw square of a general algebra element. Use the ordinary coefficient inner product on \(F_{\rm arm}\), and consider only the declared real subspace spanned by \(e_{16},u,v\), where \(u=e_1-e_2\) and \(v=e_2-e_3\). Restrict the previously defined scalar-square reading \(q_0^{\rm sq}(t e_{16}+f)=t^2-\langle f,f\rangle\), consistent with \eventowner{sec:geometry:arm:cone}{the earlier arm-signature construction} when that carrier is used.
\begin{proposition}[A positive writer record has a decomposition into two null directions]
\label{prop:event:null:root}
On this declared signed scalar carrier, define \(\ell_u=\sqrt2\,e_{16}+u\) and \(\ell_v=\sqrt2\,e_{16}+v\). Both are null for \(q_0^{\rm sq}\). The chosen root-register readout \(\Psi_{\rm root}(p,q)=p\ell_u+q\ell_v\) has
\begin{equation}
 q_0^{\rm sq}(\ell_u)=q_0^{\rm sq}(\ell_v)=0,
 \quad q_0^{\rm sq}(\Psi_{\rm root}(p,q))=6pq,
 \quad \Delta_M\Psi_{\rm root}=q\ell_u,
 \quad \Delta_{AB}\Psi_{\rm root}=p\ell_v.
 \label{eq:event:null:record}
\end{equation}
For \(p,q>0\), both complete-token increments are positive multiples of the two null directions and the combined readout has positive signed square. The intermediate letter \(A\) leaves this particular root readout unchanged. Under the two complete token updates the scalar-square readout increases by \(6q^2\) and \(6p^2\), respectively; this quantity is therefore not an event conservation law. Crucially, \(\ell_u\) is \emph{not} raw-square-zero in the original nonassociative multiplication: its exact raw square is \(2\sqrt2\,u\ne0_V\). Thus the scalar nullity is not a claim of a nilpotent raw event or a physically calibrated light ray. Proof: \hyperref[der:event:null:roots]{root coefficients}, \hyperref[der:event:null:pair]{signed pairing}, \hyperref[der:event:null:mass]{quadratic identity}, \hyperref[der:event:null:increments]{token increments}, \hyperref[der:event:null:raw]{raw-square distinction}.
\end{proposition}
The positive root readout relative to the two scalar-null directions is shown in Figure~\ref{fig:event:null-root}.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,scale=.9,every node/.style={font=\small}]
\draw[->] (-3.0,0)--(3.1,0) node[right] {Root-contrast axis};
\draw[->] (0,-.25)--(0,3.5) node[above] {Signed time coefficient};
\draw[very thick,teal!75!black,->] (0,0)--(-2.0,2.0) node[above left] {$\ell_u$};
\draw[very thick,blue!75!black,->] (0,0)--(2.0,2.0) node[above right] {$\ell_v$};
\fill (0,2.4) circle (2pt) node[right] {$p\ell_u+q\ell_v$, $p,q>0$};
\draw[densely dashed,gray] (-2.9,2.9)--(0,0)--(2.9,2.9);
\node[font=\footnotesize,align=center] at (0,-.65) {Schematic of a two-dimensional scalar null plane;\\not a physical spacetime or a raw square-zero condition.};
\end{tikzpicture}
\caption{The root readout lies between two algebraically defined scalar-null directions for positive coordinates. Arrow directions here represent vectors in a form carrier, not selected W5 transitions.}\label{fig:event:null-root}
\end{figure}

\begin{equationcard}
\phantomsection\label{card:event:null}
\noindent\textbf{Minkowski null-vector quadratic identity (classical special-relativistic geometry).} \(\displaystyle q_0^{\rm sq}(p\ell_u+q\ell_v)=2pq\,\operatorname{Pol}(q_0^{\rm sq})(\ell_u,\ell_v)=6pq\). \emph{Carrier and conditions:} a specified signed arm--anchor scalar form, two distinct null root directions and positive integral coordinates; no physical unit or event dynamics assumed. \emph{Use here:} the chosen W5 root readout has two null complete-token increments. This is a local application of a classical quadratic identity, not a newly derived physical mass shell. The separate raw square is nonzero. \emph{Links:} \hyperref[der:event:null:roots]{root inner products}, \hyperref[der:event:null:pair]{null pairing}, \hyperref[der:event:null:mass]{quadratic identity}, \hyperref[der:event:null:increments]{increments}, \hyperref[der:event:null:raw]{raw counterexample}.
\end{equationcard}

This is a conditional causal \emph{reading}, not a law of occurrence. The source shears are not thereby shown to be Lorentz isometries, and neither a physical metric, mass unit, propagation speed nor an event-selection equation follows from the calculation.

\subsection{Positive reception as a necessary event boundary condition}
\label{sec:event:positive:reception}
The raw algebra has unit \(e_0\), distinguished by \(e_{16}^{2}=e_0\), and the clock and its signed channels have their independent defined carriers. We do not identify any raw basis element with a density matrix. Instead, on an explicitly declared \emph{complex} comparison carrier \(\mathbb C^3\), consider a positive semidefinite resource state \(\rho=ZZ^\dagger\) and a finite family of proposed nonnegative deductions \(\delta_j r_jr_j^\dagger\). The resource is a conditional interface: neither the positive matrix nor a cost rule is supplied by the original 289 products.
\begin{theorem}[Exact support-and-norm criterion for positive reception]
\label{thm:event:positive:criterion}
Let \(\rho\in\operatorname{Herm}(3)\) be positive semidefinite and let \(\mathsf R=[\sqrt{\delta_1}r_1\ \cdots\ \sqrt{\delta_m}r_m]\), where \(r_j\in\mathbb C^3\) and \(\delta_j\ge0\). With \(\rho^{+/2}\) the Moore--Penrose inverse of the positive square root, the following are equivalent:
\begin{equation}
\rho-\mathsf R\mathsf R^\dagger\succeq0
\quad\Longleftrightarrow\quad
\bigl(\operatorname{im}\mathsf R\subseteq\operatorname{im}\rho\bigr)
\ \text{and}\ \|\rho^{+/2}\mathsf R\|_{\mathrm{op}}\le1.
\label{eq:event:positive:criterion}
\end{equation}
In particular, a nonzero deduction in a direction outside \(\operatorname{im}\rho\) is impossible under this specific reception inequality. It does not follow that a real event must obey the inequality, that a positive direction is a particle, or that the inequality elects a unique permissible deduction. Proof: \hyperref[der:event:positive:kernel]{kernel support}; \hyperref[der:event:positive:factor]{range factorization}; \hyperref[der:event:positive:norm]{norm equivalence}; \hyperref[der:event:positive:failednorm]{pseudoinverse-only rejection}; \hyperref[der:event:positive:source]{rank-two source obstruction}; \hyperref[der:event:positive:two]{two admitted deductions}.
\end{theorem}
\begin{equationcard}
\phantomsection\label{card:event:positive:factorization}
\noindent\textbf{Douglas factorization lemma / generalized Schur-complement positivity criterion (classical operator theory).}
\(\rho-\mathsf R\mathsf R^\dagger\succeq0\) if and only if there is a contraction \(C\) with \(\mathsf R=\rho^{1/2}C\). Equivalently,
\(\operatorname{im}\mathsf R\subseteq\operatorname{im}\rho\) and \(\|\rho^{+/2}\mathsf R\|_{\rm op}\le1\).
\emph{Carrier and conditions:} a finite-dimensional complex Hilbert space, \(\rho=\rho^\dagger\succeq0\), \(\mathsf R\) an arbitrary finite-column complex matrix. \emph{Local application:} a declared nonnegative reception ledger and two counterexamples, not a rule of physical energy or a unique future branch. We do not claim priority for the classical operator theorem. \emph{Complete application:} \hyperref[der:event:positive:kernel]{support}, \hyperref[der:event:positive:factor]{support factor}, \hyperref[der:event:positive:norm]{norm}, \hyperref[der:event:positive:failednorm]{necessary support check}, \hyperref[der:event:positive:source]{rank-two obstruction}, \hyperref[der:event:positive:two]{two legal allocations}.
\end{equationcard}

The spectrum for a selected diagonal deduction is shown in Figure~\ref{fig:event:positive:spectrum}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.2cm,y=2.2cm,every node/.style={font=\small}]
\draw[->] (0,0)--(1.34,0) node[right] {$\delta$ (dimensionless deduction)};
\draw[->] (0,-.33)--(0,1.12) node[above] {Minimum eigenvalue};
\foreach \x in {0,.25,.5,.75,1,1.25}{\draw (\x,-.025)--(\x,.025) node[below,yshift=-2pt,font=\scriptsize] {\x};}
\foreach \y in {0,.25,.5,.75,1}{\draw (-.01,\y)--(.01,\y) node[left,xshift=-2pt,font=\scriptsize] {\y};}
\draw[densely dotted,black!40] (0,0)--(1.25,0);
\draw[very thick,teal!75!black] plot coordinates {(0,1)(.25,.75)(.5,.5)(.75,.25)(1,0)(1.25,-.25)};
\fill[red!75!black] (1,0) circle (1.4pt) node[above right,font=\scriptsize] {Positivity boundary};
\node[anchor=west,font=\scriptsize] at (.45,.91) {$\lambda_{\min}=1-\delta$};
\end{tikzpicture}
\caption{Calculated spectrum of the selected diagonal reception ledger $I_3-\delta\,f_1f_1^\dagger$ for real $0\le\delta\le5/4$, where $f_1$ denotes an ordinary coefficient vector, not an original algebra basis element. The eigenvalues are $(1-\delta,1,1)$, so positivity holds only for $\delta\le1$. The graph represents a selected matrix constraint and not a measured event energy.}
\label{fig:event:positive:spectrum}
\end{figure}

For the declared rank-two family \(Z_\epsilon=\left(\begin{smallmatrix}2&0\\0&2\\\epsilon&\epsilon\end{smallmatrix}\right)\), with real \(\epsilon\ne0\), none of the three fixed coordinate directions can have strictly positive deduction: this is a \emph{support} obstruction, even if a scalar allowance is large. Conversely, for \(\rho=I_3\), choosing a deduction of size \(1/4\) along either of two distinct coordinate directions is allowed. The latter numerical example is a countermodel to unique branch selection under positivity alone, not a physical event model.

\subsection{Admissible event letters, conditional probabilities, and undefined occurrence time}
\label{sec:event:choice:logic}
For the selected source writer grammar \(\mathcal L=(M\mid AB)^*(\epsilon\mid A)\), the return bit is an integral gate and the ordered positive root pair is a historical record. The bit-zero state admits distinct labels \(M\) and \(A\); after \(A\), a continuing word must complete with \(B\). These statements classify allowed continuations, not their empirical frequency. Any additional resource inequality must be evaluated on the carrier on which it was declared, before it can restrict this grammar.
\begin{proposition}[Multiple selectors remain compatible with the same admissibility data]
\label{prop:event:choice:nonunique}
At a legal initial record \((p,q,b)=(1,1,0)\), the source updates include the distinct successors
\begin{equation}
M:(1,1,0)\longmapsto(2,1,0),\qquad
A:(1,1,0)\longmapsto(1,1,1).
\label{eq:event:choice:fork}
\end{equation}
For any \(0\le\theta\le1\), the \emph{declared} normalized one-step kernel \(K_\theta(M\mid s)=\theta\), \(K_\theta(A\mid s)=1-\theta\) on legal bit-zero inputs is a probabilistic completion of the same permitted relation, not a conclusion from the raw multiplication. Its deterministic endpoints \(\theta=0,1\) choose different next labels, while all such completions retain the same W5 grammar, source reader and historical inverse on the appropriate selected word. Even an explicitly chosen positive matrix budget can admit both outcomes, and no event-time parameter is fixed by these conditions. Proof: \hyperref[der:event:choice:admissible]{legal fork}; \hyperref[der:event:choice:kernel]{declared kernels}; \hyperref[der:event:choice:positive]{simultaneous budget countermodel}; \hyperref[der:event:choice:time]{two non-equivalent time assignments}.
\end{proposition}
\begin{equationcard}
\phantomsection\label{card:event:choice:bernoulli}
\noindent\textbf{Bernoulli two-outcome distribution (classical probability).}
For \(\theta\in[0,1]\), \(\mathbb P(X=1)=\theta\) and \(\mathbb P(X=0)=1-\theta\), so the total probability is one. \emph{Carrier and conditions:} a declared two-element measurable set of \emph{legal} W5 next-letter labels at return bit zero; the parameter \(\theta\) is freely supplied. \emph{Local application:} the normalized family \(K_\theta(M\mid s)=\theta\), \(K_\theta(A\mid s)=1-\theta\), whose deterministic endpoints select incompatible legal futures. This imports the classical form as an optional completion; neither \(\theta\) nor a Born or waiting-time law is derived from the original ordered multiplication products. \emph{Steps:} \hyperref[der:event:choice:admissible]{admissible fork}, \hyperref[der:event:choice:kernel]{normalization}, \hyperref[der:event:choice:positive]{budget check}, \hyperref[der:event:choice:time]{time freedom}.
\end{equationcard}

The two legal continuations and their conditionally assigned weights appear in Figure~\ref{fig:event:choice:fork}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small,align=center}]
\node[draw,rounded corners,inner sep=5pt] (s) at (0,0) {Same bit-zero state\\$s_0=(1,1,0)$};
\node[draw,rounded corners,inner sep=5pt] (m) at (-2.8,-1.6) {$M$ permitted\\$(2,1,0)$};
\node[draw,rounded corners,inner sep=5pt] (a) at (2.8,-1.6) {$A$ permitted\\$(1,1,1)$};
\node[draw,rounded corners,inner sep=5pt] (b) at (2.8,-3) {$B$ if continuing\\$(1,2,0)$};
\draw[->,dashed,teal!80!black,thick] (s)--(m) node[midway,left] {Allowed};
\draw[->,dashed,blue!80!black,thick] (s)--(a) node[midway,right] {Allowed};
\draw[->,dashed,blue!80!black] (a)--(b) node[midway,right] {Required on continuation};
\node[align=center,font=\scriptsize] at (0,-3.6) {All dashed arrows: permitted grammar transitions.\\Neither $K_\theta$ nor a physical event selector is inferred by the arrows.};
\end{tikzpicture}
\caption{Source W5 permitted next letters at an identical positive root record, with the bit-one continuation distinguished. The conditional kernel weights $\theta$ and $1-\theta$ are extra hypotheses and no arrow means an observed event.}
\label{fig:event:choice:fork}
\end{figure}

The branch-selector question is a logical question about the \emph{next label}; the occurrence-time question asks which value of a separately defined physical parameter is realized. Neither follows from an invertible past record, a periodic rim address, a normalized pair of numbers, a scalar budget, or output covariance. A probability kernel alone likewise does not establish a Born rule or a calibrated waiting-time law. Source-specific even/odd branch countermodels are already recorded in \hyperref[prop:event:branch:witness]{the earlier branch proposition} and are not duplicated here.

\subsection{Operational phases and the information gate across a specified transition}
\label{sec:event:phases:gate}
The words \emph{before}, \emph{during} and \emph{after} are operational labels for one chosen algebraic experiment, not an intrinsic threefold law. \emph{Before} means a state with an explicitly specified reader and declared reference. \emph{During} means a known admitted letter and its ordered operator composition, including the declared placement of a possible rim response. \emph{After} means the resulting state together with the output reader. A two-step \(AB\) sequence has an intermediate return-bit-one record; it is not a universal third time or one of the three distinct rim spectral slices.
\begin{proposition}[A source-typed gate for transmitting a reading across a response]
\label{prop:event:phases:information}
For linear maps \(R_-:X\to Y_-\), \(F:X\to X'\) and \(R_+:X'\to Y_+\) on specified coefficient spaces, a linear computation of the post-reading from the pre-reading alone exists precisely when
\begin{equation}
R_+F=\widetilde F R_-\ \text{for some linear }\widetilde F
\quad\Longleftrightarrow\quad
\ker R_-\subseteq\ker(R_+F).
\label{eq:event:phases:factor}
\end{equation}
This is the classical factorization criterion on its declared linear carrier; the general theorem is owned by the earlier information section. Applied here to the original fixed rim response \(F=D\), pre-reader \(R_-=\mathbf1^\mathsf T\), and post-reader \(R_+=h^\mathsf TG\), the condition \emph{fails}: the two rim coefficient inputs \(\delta_0,\delta_1\) have the same total sum but distinct post-readings of opposite signs,
\begin{equation}
\mathbf1^\mathsf T\delta_0=\mathbf1^\mathsf T\delta_1=1,
\qquad h^\mathsf TGD\delta_0=6\alpha_0>0,
\quad h^\mathsf TGD\delta_1=-6\alpha_1<0.
\label{eq:event:phases:counter}
\end{equation}
Here \(h_r=(-1)^r\), and \(\alpha_j>0\) is the original odd-incident R05 weight sum at rim address \(j\). Thus an allowed pre-reading may fail to determine an after-reading even for a \emph{known} response. This does not assert an actual event law. Application proof: \hyperref[der:event:phases:types]{typed diagram}; \hyperref[der:event:phases:kernel]{factorization test}; \hyperref[der:event:phases:pair]{two-input witness}; \hyperref[der:event:phases:ordered]{ordered composition firewall}.
\end{proposition}
The pre-reader, declared transition and post-reader are separated in Figure~\ref{fig:event:phases:reader}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small,align=center}]
\node[draw,rounded corners,inner sep=4pt] (x) at (-3,0) {Before\\$x\in X$};
\node[draw,rounded corners,inner sep=4pt] (Fx) at (3,0) {After\\$F_\ell x\in X'$};
\node[draw,rounded corners,inner sep=4pt] (r1) at (-3,-1.65) {Pre-reading\\$R_-x$};
\node[draw,rounded corners,inner sep=4pt] (r2) at (3,-1.65) {Post-reading\\$R_+F_\ell x$};
\draw[->,thick] (x)--(Fx) node[midway,above] {During: known $F_\ell$};
\draw[->] (x)--(r1) node[midway,left] {$R_-$};
\draw[->] (Fx)--(r2) node[midway,right] {$R_+$};
\draw[->,red!75!black,densely dashed] (r1)--(r2) node[midway,below,align=center] {$\widetilde F_\ell$ only if\\$\ker R_-\subseteq\ker(R_+F_\ell)$};
\end{tikzpicture}
\caption{A typed operational before--during--after protocol. The red dashed map is conditional; the original fixed response furnishes an exact two-input counterexample for a total-sum pre-reader. These labels do not define three cosmic time coordinates.}
\label{fig:event:phases:reader}
\end{figure}

The earlier \hyperref[card:event:rank]{rank--nullity and factorization card} gives the relevant classical equation; its proof is not repeated as a new discovery. The operational diagram can be read as an experimental protocol only after the actual operators, brackets, carriers and timing schedule have been explicitly fixed. In particular, the raw pairs at circular separations five and six remain zero, the accepted windows remain at most four, and a four-factor left-associated read never legalizes a forbidden raw binary pair.

\subsection{Scope-complete classification and the still-undetermined event law}
\label{sec:event:closure}
The preceding mathematical layers support three different assertions: (i) which labelled transitions are permitted in a selected source representation; (ii) which parts of a completed past are recoverable from a declared record; and (iii) which future event, if any, physically occurs and when. The first two have exact scoped theorems, while the third requires further assumptions not produced merely by applying the first two.
\begin{theorem}[Two source-compatible continuations with different selectors and schedules]
\label{thm:event:closure:independence}
Within the fixed 17-dimensional ordered-product algebra, its periodic rim shift, the selected lawful W5 writer grammar, the declared root record, and the optional original weighted rim response, the available algebraic constraints do not imply a \emph{unique} next-letter selector or an absolute event-time assignment. At bit zero and positive roots, there are source-allowed extensions with different next labels. Keeping every algebraic map, reader and completed-word inverse unchanged while selecting \(M\) in one declared continuation and \(A\) in another produces two structures satisfying those same conditions. Independently, two strictly increasing assignments to successive word positions can be attached without changing an algebraic identity. Hence the next-letter selection and physical occurrence time are not consequences of these source constraints alone.
\begin{equation}
\begin{aligned}
&\text{permitted W5 relation and faithful past register}\\
&\hspace{2em}\not\Longrightarrow
 \text{unique next selector and occurrence time}.
\end{aligned}
\label{eq:event:closure:independence}
\end{equation}
This is a logical independence statement \emph{relative to the stated source constraints}; it neither denies the possibility of a stronger derived event law nor proves a physical no-go theorem. Proof: \hyperref[der:event:closure:source]{common source structure}; \hyperref[der:event:closure:models]{different permitted successors}; \hyperref[der:event:closure:history]{retrospective invariance}; \hyperref[der:event:closure:time]{timing freedom}; \hyperref[der:event:closure:scope]{dependency scope}.
\end{theorem}
The distinctions among admissibility, recovered history and physical selection are summarized in Figure~\ref{fig:event:closure:scope}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small,align=center}]
\node[draw,rounded corners,inner sep=6pt] (source) at (0,0) {Fixed original algebra and declared writer};
\node[draw,rounded corners,inner sep=5pt] (past) at (-2.7,-1.35) {Legal next-label relation\\and positive past inverse};
\node[draw,rounded corners,inner sep=5pt] (clock) at (2.7,-1.35) {Finite rim address\\and unwrapped record};
\node[draw,rounded corners,inner sep=5pt] (goal) at (0,-3) {Unique physical future event\\and occurrence time: not derived};
\draw[->,teal!80!black] (source)--(past) node[midway,above left,font=\scriptsize] {Established in scope};
\draw[->,teal!80!black] (source)--(clock) node[midway,above right,font=\scriptsize] {Established in scope};
\draw[red!75!black,dashed,very thick] (past)--(goal);
\draw[red!75!black,dashed,very thick] (clock)--(goal);
\end{tikzpicture}
\caption{Logical result classes. The blocked dashed implications are refuted under the existing hypotheses by two distinct legal branch selectors and two time assignments. This is not a physical impossibility theorem.}
\label{fig:event:closure:scope}
\end{figure}

The precise boundary of the present results is as follows. The original raw algebra has \(e_{16}^{2}=e_0\), its signed products, arm-root cycles, rim address period twelve, diagonal groups, accepted and forbidden windows, and distinct left compositions. The source writer admits a positive unbounded register whose reverse algorithm identifies completed words, provided the seed and label conventions are fixed. The rim response has its exact positive weighted coefficients and neutral direction; parity transport must respect the frame convention. On declared auxiliary carriers, selected positive matrix budgets and partial coherence readings impose further necessary conditions or information limits. None of these facts by itself defines an empirical probability, a physical energy unit, a connection to quantum or geometric observables, a canonical branch choice, or a calibrated time of occurrence. The classical distinctions used in this closure are recorded in the \hyperref[card:event:fibre]{observation-fibre card} and the \hyperref[card:event:choice:bernoulli]{conditional two-branch card}. No future event is claimed to have been predicted.

\clearpage\subsection*{Event notation}
\label{sec:event:notation}
\begingroup\small
\begin{longtable}{@{}p{.29\linewidth}p{.66\linewidth}@{}}
\toprule Symbol & Meaning and carrier\\\midrule\endfirsthead
\toprule Symbol & Meaning and carrier\\\midrule\endhead\bottomrule\endlastfoot
\(e_0,\ldots,e_{16};0_V,V_{17}\) & Fixed real algebra basis, additive zero and full carrier; \(e_0\) is the unit.\\
\(C_{\rm anc},F_{\rm arm},R_{\rm addr}; p_\pm,N_\pm\) & Anchor, arm and rim subspaces; anchor idempotents and separate half-period rim carriers.\\
\(U,L_x,\mathcal A_j\) & Clock, raw left multiplication \(L_x\), and the three candidate actions \(L_{e_{16}}U^j\) for \(j=0,1,6\).\\
\(\chi_\pm\) & Signed anchor coefficient functionals on \(V_{17}\).\\
\(r,s,d,c_{\rm lane},\Delta,[\cdot]_m,\sigma,a_c\) & Local ordered address labels, directed displacement, lane, circular distance, residue convention, raw sign and raw anchor output. In the typed-state discussion only, \(s\) denotes a state record.\\
\(s=(x,\eta),\ell,F_\ell,\mathcal L_{\rm adm}(s),\mathcal O,\sim_s\) & Locally scoped state, algebraic coefficient element and metadata, transition label, its partial map, admissible label set, reader, and equal-output relation for fixed input.\\
\(B_{15},G=B_+,B_-,\mathfrak P\) & Ordered positive fifteen-port form; positive and negative ordered rim forms; specified right-probe rim reader.\\
\(a,b,x_i\) & Local anchor coefficients and remaining basis coefficients in the full-record theorem; in the writer comparison the final bit is the separate return tag.\\
\(D=\Delta_{\rm MSD},w_{rd},\gamma_\Lambda,\lambda_k,\varphi\) & Fixed weighted response, explicitly addressed R05 edge weights, their prescribed half-step base, separate ladder and golden constant.\\
\(-K_{\rm pd},h,\mathbf1\) & Corrected signed rim reader \(B_-+I_R\), alternating and uniform coefficient columns.\\
\(\ell_{\rm even},\ell_{\rm odd}\) & Local scalar sums of the even/odd entries of the ordered left-probe output \(Gz\).\\
\(p,q,M,A\) & Positive integer root-record coordinates, hold-and-write and advance-and-open labels in the declared writer comparison. These are not the anchor idempotents \(p_\pm\) or physical momenta.\\
\(I_R,I_{17},\operatorname{rank},\ker,\det,\mathsf T\) & Identity maps on named carriers, rank, kernel, determinant, coefficient transpose.\\
\(b,\mathcal L_{\rm W5},\epsilon_{\rm empty},w,M,A,B\) & Return bit, legal prefix language, empty word, word, and letter labels on the declared history domain. \\
\(u,v,e_i^*,\pi_p,\pi_q,a,c,\ell_1\) & Two arm root differences, coefficient covectors, and scalar gate functionals of the chosen representation; here \(c=\chi_+\). \\
\(\mathsf L,\mathsf R,H,B_w,G_1,F_M,F_A,F_B\) & Chosen left-envelope factors and conditional letter operators; \(H,B_w\) here denote the local gate maps, not half-period clock or raw product. \\
\(\mathsf L_2,\mathsf R_2,T_M,T_B\) & Two root-coordinate shears and the distinct auxiliary exterior-square operators; not raw algebra automorphisms. \\
\(x_{\rm seed},p,q,b\) & Positive initial record and its two unbounded integral coordinates and bit. \\
\(m,k,n_{\rm tick},|w|,F_n,c_n,d_n\) & Local word counts, unwrapped advances, word length, Fibonacci numbers and bit-resolved counts. \\
\(\widehat D,\mathbb K,\alpha_M,\alpha_A,\alpha_B,\tau_{\rm sched}\) & Declared identity extension of fixed response, source coefficient field, letter application costs and total count; not a physical time. \\

\(N_{\rm W5},\operatorname{rev}_{s_0}\) & Strict integer record height and reverse algorithm to known cut; not physical time. \\
\(d_t,X,Y\) & Canonical marked diagonal sums and local zero-total elements within their rank-four sum carrier; phase parity is distinct from W5 bit. \\
\(\Gamma,\operatorname{Herm}(3),\operatorname{Herm}_0(3),Q\) & Selected Hermitian comparison matrix, real carrier, traceless subspace and two-coordinate reader; not a RAW carrier identification. \\
\(A_{\rm coh},B_{\rm coh},T_{\rm coh},P_{\rm coh},[\mathbf n]_\times\) & Local chosen transport factors, coordinate cycle and cross-product matrix. \\
\(C_j,O_k,O_{\{2\}},O_k^{\rm repl}\) & Complete Hermitian read, stacked map, third single block and row-replaced map, all on the declared comparison carrier. \\
\(r_3,r_5,\alpha,\beta,\zeta,f_l\); \(K_3,V_3,Z_3,W_3\) & Proof-local radicals, transport entries, coordinate columns and minors; not raw basis elements or response weights. \\
\(H_0,h_1,h_2,L_0,\rho_\pm\) & Local traceless Hermitian witness, entries, positive normalization scale and two positive trace-one matrices; not anchor idempotents. \\
\(R_{\rm in},R_{\rm out},R_{\rm joint},\delta x,\mathcal N_{\rm diff}\) & Declared endpoint readers, joint record, endpoint difference and its invisible subspace in the common comparison frame. \\
\(\ell_{\rm diff},\operatorname{row},\perp,\succeq,\dagger,\|\cdot\|_F,\|\cdot\|_{\rm op}\) & Local scalar linear functional, row space, annihilator in coordinates, matrix order, adjoint, Frobenius and operator norms. \\

\(\mathbb K,W_{\rm out},C_{\rm arm},\mathcal T_{a,b},\omega_{\rm Eis}\) & Declared field of the source-response weights, its zero-total output carrier, raw arm three-cycle and typed bilinear family; these are not a physical event coupling. The Eisenstein root \(\omega_{\rm Eis}\) appears only in its classical norm card and is not the pre-existing rim symplectic form \(\omega\).\\
\(\varsigma_{\rm even}^{\rm out},\varsigma_{\rm odd}^{\rm out}\) & Local invariant even/odd coefficient sums of an already formed rim output; the even one is the functional used by the coupling classification. This is distinct from the earlier composed reading \(\ell_{\rm even}(z)=\sum_{r\text{ even}}(Gz)_r\).\\
\(\mathcal I_{\rm par},D_n^{\rm mov},\alpha_j\) & History-compensated output scalar, separately selected moving response, and source-calculated opposite-parity incident weight by addressed source vertex.\\
\(\delta_r,\widehat D\) & Standard coordinate column at rim index \(r\) and declared block extension, not elements of the raw algebra nor a physical evolution law.\\
\(q_0^{\rm sq},\operatorname{Pol}(q_0^{\rm sq}),\ell_u,\ell_v,\Psi_{\rm root}\) & Existing signed scalar-square reading restricted to the arm--anchor cone; its standard polarization, two selected null root directions and their linear record map. No new general metric and no raw square-zero.\\
\(\varphi,\lambda_k,\gamma_\Lambda,\mathcal B_{\rm allow}\) & Existing golden constant, ladder factors and half-step weight base; \(\mathcal B_{\rm allow}\) is the chapter-local declared scalar allowance, distinct from the global rim address \(r\).\\

\(\rho,Z,\delta_j,r_j,\mathsf R\) & Declared positive semidefinite Hermitian reception matrix, its selected factor, nonnegative deductions and direction columns, and the \emph{sans-serif} deduction matrix \(\mathsf R=[\sqrt{\delta_j}r_j]\); distinct from the \emph{italic} rim subspace \(R\) and from named raw basis elements.\\
\(\rho^{+/2},P_\rho,L,\|\cdot\|_{\rm op}\) & Positive-square-root pseudoinverse, support projector, local reduced deduction matrix \(L=\rho^{+/2}\mathsf R\), and spectral/operator norm; conditional comparison only.\\
\(\theta,K_\theta,\sigma_M,\sigma_A\) & A freely supplied Bernoulli parameter, declared legal-label kernel and two incompatible external selectors; none is a physically derived transition rate.\\
\(t_j,t'_j\) & Locally chosen increasing index assignments; labels rather than calibrated times or internal rim ticks.\\
\(R_-,R_+,\widetilde F_\ell\) & Typed pre-/post-readers and a \emph{conditional} factor map for a specified linear event operation; distinct from the state-space decomposition.\\
\(\rho_*,\mathsf R_*,\rho_\epsilon,Z_\epsilon,k_\epsilon\) & Proof-local rank-deficient positive comparison examples and a kernel vector; not a physical source carrier.\\
\end{longtable}
\endgroup

%
\ifcsname equationcard\endcsname\else
\newenvironment{equationcard}{\par\smallskip\noindent\ignorespaces}{\par\smallskip}
\fi
\section{Dynamics, Energy, Momentum and Conservation Laws}
\label{sec:dynamics:algebraic}
The fixed signed product, the structural clock, its distinct coefficient
carriers, and the previously defined weighted response remain unchanged.
A transition, its readout, a chosen generator, and a conserved quantity
are distinct objects. We distinguish algebraically determined coefficient
identities from conditional laws of evolution and from calibrated observables.
%
\subsection{States, marked readings and retained dynamical records}
\label{sec:dynamics:states}
The original algebra satisfies \(e_{16}^{2}=e_0\) and
\(e_j^2=-e_0\) for \(1\le j\le15\); \(e_0\) is the unit, not \(0_V\).
The ordered product, left evaluation convention, arms and rim, two anchor
idempotents \(p_\pm\), four signed channels, and admitted displacements
\(1,\ldots,4\) are retained. Binary products at displacements five and six
remain zero. The clock \(U\ne L_{e_{16}}\) and the ladder
\(\lambda_k=\varphi^{k/16}\) have their earlier meanings.
The three clock slices have dimensions \(3,3,6\); they are not the two
anchor idempotents. We use the typed record \(s=(x,\eta)\) and permitted
partial maps from \hyperref[def:event:record]{the event-record definition}.
A dynamical comparison may be specified on one declared carrier, but
this does not identify its state with its reader or its retained history.

\begin{proposition}[A deterministic readout requires stable fibres]
\label{prop:dynamics:fibre}
For a declared deterministic comparison \(T:\mathcal X\to\mathcal X\)
and a reader \(\mathcal O:\mathcal X\to\mathcal Y\), the induced map on
\(\mathcal O(\mathcal X)\) exists exactly when equal input readings imply
equal output readings under \(T\).
For partial maps this assertion applies on the declared domain; a reader
alone describes the admissible domain only when that domain is a union
of its fibres. For a linear reader on a linear invariant domain the
criterion is precisely the earlier
\hyperref[prop:bridges:common:fibre]{linear factorization proposition}.
In particular, the previously proved common clock--response record ranks
are \(0,1,11,12\)
(\hyperref[thm:bridges:integrated:records]{the integrated record theorem}).
Neither this theorem nor retrospective invertibility chooses the next label.
Proof of the partial-domain qualification: \hyperref[der:dynamics:states:domain]{Eq.~\ref*{der:dynamics:states:domain}}.
\end{proposition}

\begin{theorem}[An exact marked-diagonal loss witness under the weighted response]
\label{thm:dynamics:diagonal-loss}
On the full rim let
\(\mathcal R_{\rm diag}^{\rm dyn}x=(\sum_{r\equiv t\pmod4}x_r)_{t=0}^3\).
The four rows are the existing marked diagonal sums.
Use \(D=\Delta_{\rm MSD}\) with the fixed R05 weights and
\(\gamma_\Lambda=\varphi^{1/32}>1\).
The clock induces the cyclic permutation on these four readings.
For the coefficient column \(v=\epsilon_0-\epsilon_4\), however,
\begin{equation}
 \mathcal R_{\rm diag}^{\rm dyn}v=0,\qquad
 (\mathcal R_{\rm diag}^{\rm dyn}Dv)_1
 =(\gamma_\Lambda^8-1)\gamma_\Lambda^{-23}
 -(\gamma_\Lambda^4-1)\gamma_\Lambda^{-83}>0 .
 \label{eq:dynamics:diag-witness}
\end{equation}
Thus the four sums do not furnish an autonomous record for the fixed
response. The same pair \(0,v\) separates the induced-readout claim
for the selected flow \(S_D(u)=e^{-uD}\) at sufficiently small \(u>0\).
No forbidden raw edge has been opened to obtain this result.
Proof: \hyperref[der:dynamics:states:diagonal-clock]{Eq.~\ref*{der:dynamics:states:diagonal-clock}}; \hyperref[der:dynamics:states:edges]{Eq.~\ref*{der:dynamics:states:edges}}; \hyperref[der:dynamics:states:nonzero]{Eq.~\ref*{der:dynamics:states:nonzero}}; \hyperref[der:dynamics:states:flow]{Eq.~\ref*{der:dynamics:states:flow}}.
\end{theorem}

The conclusion concerns four marked sums, not the existence of a
Lorentz-signature form on their four-dimensional sum carrier.
The complete rim and the separately retained event record are not
replaced by these sums.
%
\begin{figure}[htbp]
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{c@{\qquad}c@{\qquad}c}
Full inputs & Marked sums & Response readings\\
\midrule
\(0\) & \(\mathbf 0\) & \(\mathbf 0\)\\[2pt]
\(\epsilon_0-\epsilon_4\) & \(\mathbf 0\) &
\(\mathcal R_{\rm diag}^{\rm dyn}Dv\ne\mathbf0\)
\end{tabular}
\caption{An exact coefficient-record separation. The inputs have equal
four-sum readings but unequal weighted response readings.}
\label{fig:dynamics:diagonal-record}
\end{figure}

%
\subsection{Selected linear generators and their domains}
\label{sec:dynamics:generators}
Use the fixed twelve-dimensional coefficient response
\(D=\Delta_{\rm MSD}\), its established positive weighted construction,
and the established clock \(U\).
Composition of linear maps is not reassociation of raw products.
The original sixteen-gap ladder fixes the response weights only in
the stated source construction; it does not specify a rate.
The clock and response need not commute. The full operator envelope
does not select a unique Hamiltonian, by
\hyperref[thm:quantum:scope:nonunique]{the quantum nonselection theorem}.

\begin{theorem}[Conserved mean and complete continuous first integrals of a selected dissipative comparison]
\label{thm:dynamics:first-integrals}
Declare \(K_{\rm dyn}=U-U^{-1}\), \(\kappa_{\rm dyn}>0\), and the
dimensionless comparison parameter \(u\).
Let \(A_{\rm dyn}=K_{\rm dyn}-\kappa_{\rm dyn}D\) act on the
complete real rim. With \(m_{\rm dyn}=\mathbf1^{\mathsf T}x\) and
\(P_{\rm unif}=\mathbf1\mathbf1^{\mathsf T}/12\), the selected
comparison \(\dot x=A_{\rm dyn}x\) has
\begin{equation}
 \dot m_{\rm dyn}=0,\qquad
 \frac{d}{du}\frac{\|x\|^2}{2}
 =-\kappa_{\rm dyn}x^{\mathsf T}Dx,\qquad
 x(u)\longrightarrow P_{\rm unif}x(0).
 \label{eq:dynamics:mean-and-decay}
\end{equation}
The convergence on the contrast space has norm bound
\(e^{-\kappa_{\rm dyn}\delta_{\rm dyn}u}\), with
\(\delta_{\rm dyn}=\varphi^{-29/8}(8-\sqrt3)>0\), using the earlier
weighted gap bound. Every real-valued continuous first integral
on the full rim for this specific forward flow is a continuous
function of \(m_{\rm dyn}\); conversely all such functions are first
integrals. This is not a prohibition against conserved quantities
on other carriers or for other comparisons.
Proof: \hyperref[der:dynamics:generator:skew]{Eq.~\ref*{der:dynamics:generator:skew}}; \hyperref[der:dynamics:generator:mean]{Eq.~\ref*{der:dynamics:generator:mean}}; \hyperref[der:dynamics:generator:contrast]{Eq.~\ref*{der:dynamics:generator:contrast}}; \hyperref[der:dynamics:generator:integral]{Eq.~\ref*{der:dynamics:generator:integral}}.
\end{theorem}

\begin{proposition}[A moving coordinate frame must include its derivative]
\label{prop:dynamics:moving-generator}
If \(W_{\rm dyn}(u)\) is a declared differentiable invertible real
coordinate change on the same carrier, \(y=W_{\rm dyn}(u)x\), then
\begin{equation}
 \dot y=(W_{\rm dyn}A_{\rm dyn}W_{\rm dyn}^{-1}
       +\dot W_{\rm dyn}W_{\rm dyn}^{-1})y.
 \label{eq:dynamics:frame-generator}
\end{equation}
For a fixed ladder matrix \(W_{\rm addr}\) the derivative term is zero,
and the earlier \hyperref[thm:damping:frames:similarity]{transported-metric theorem}
applies. Neither construction changes the raw multiplication.
Proof: \hyperref[der:dynamics:generator:frame]{Eq.~\ref*{der:dynamics:generator:frame}}.
\end{proposition}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:gronwall-first-integral}
\textbf{Gronwall estimate and first integrals of a contracting flow.}
The gap of the specified weighted response gives an exponential norm
bound for the selected skew--response generator. Continuity then
classifies all first integrals by the conserved mean.
Statement: \hyperref[thm:dynamics:first-integrals]{the theorem}.
Derivation: \hyperref[der:dynamics:generator:contrast]{Eq.~\ref*{der:dynamics:generator:contrast}}; \hyperref[der:dynamics:generator:integral]{Eq.~\ref*{der:dynamics:generator:integral}}.
The heat semigroup and the weighted gap are owned by
\hyperref[prop:damping:comparison:semigroup]{the structural damping comparison}.
\end{equationcard}

%
\subsection{Discrete evolution and the continuous-generator ambiguity}
\label{sec:dynamics:discrete-continuous}
Retain \(U^{12}=I_R\), the full rim and the separate unwrapped
history. The address step is a permutation and the response is a
different matrix. A discrete step \(T\) and a real autonomous
exponential \(e^{h A}\) are not identified by notation.

\begin{theorem}[Full one-tick obstruction and sector-wise aliasing]
\label{thm:dynamics:clock-log}
On the twelve real rim coefficients, no real matrix \(A\)
satisfies \(e^{hA}=U\) for a real nonzero \(h\).
In contrast \(U^2\) has real skew logarithms on this carrier.
On the six-dimensional sector \(N_-\) with \(J=U^3|_{N_-}\)
and \(J^2=-I\), define the selected family
\begin{equation}
 A_k^{\rm alias}=(\pi/2+2\pi k)J,\qquad
 e^{n A_k^{\rm alias}}=J^n\quad(n\in\mathbb Z,\ k\in\mathbb Z).
 \label{eq:dynamics:alias}
\end{equation}
The generators are pairwise distinct but indistinguishable at integer
samples. Thus even complete endpoint readings on that sector
do not establish a unique inter-sample generator.
Proof: \hyperref[der:dynamics:clocklog:det]{Eq.~\ref*{der:dynamics:clocklog:det}}; \hyperref[der:dynamics:clocklog:even]{Eq.~\ref*{der:dynamics:clocklog:even}}; \hyperref[der:dynamics:clocklog:alias]{Eq.~\ref*{der:dynamics:clocklog:alias}}; \hyperref[der:dynamics:clocklog:sample]{Eq.~\ref*{der:dynamics:clocklog:sample}}.
\end{theorem}

\begin{proposition}[A discrete response is not automatically a contraction]
\label{prop:dynamics:euler}
For the previously specified symmetric positive response \(D\),
let \(h>0\) be a selected dimensionless step and use the distinct
explicit Euler comparison \(T_h^{\rm Eul}=I_R-hD\).
Let \(\rho_{\max}^{\rm dyn}=\max\operatorname{spec}D>0\).
This comparison is a coefficient-norm contraction (nonexpansive)
exactly for \(h\le2/\rho_{\max}^{\rm dyn}\).
It contracts strictly on the contrast space for
\(0<h<2/\rho_{\max}^{\rm dyn}\). At equality an eigenline
of the largest eigenvalue changes sign without decaying.
For larger \(h\) that line expands.
The exponential comparison instead contracts the contrast
space for every positive step.
Proof: \hyperref[der:dynamics:clocklog:euler]{Eq.~\ref*{der:dynamics:clocklog:euler}}; \hyperref[der:dynamics:clocklog:boundary]{Eq.~\ref*{der:dynamics:clocklog:boundary}}.
\end{proposition}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:matrix-log-euler}
\textbf{Matrix exponential determinant, logarithm ambiguity and the
explicit Euler stability interval.}
The negative determinant of the actual twelve-cycle forbids a real
autonomous logarithm on its full carrier. Its even step and complex
sector demonstrate different possibilities. The separate Euler
comparison has the exact scalar stability condition \(0\le h\rho\le2\).
Statements: \hyperref[thm:dynamics:clock-log]{clock-log theorem};
\hyperref[prop:dynamics:euler]{Euler proposition}.
Derivation: \hyperref[der:dynamics:clocklog:det]{Eq.~\ref*{der:dynamics:clocklog:det}}; \hyperref[der:dynamics:clocklog:even]{Eq.~\ref*{der:dynamics:clocklog:even}}; \hyperref[der:dynamics:clocklog:alias]{Eq.~\ref*{der:dynamics:clocklog:alias}}; \hyperref[der:dynamics:clocklog:sample]{Eq.~\ref*{der:dynamics:clocklog:sample}}; \hyperref[der:dynamics:clocklog:euler]{Eq.~\ref*{der:dynamics:clocklog:euler}}; \hyperref[der:dynamics:clocklog:boundary]{Eq.~\ref*{der:dynamics:clocklog:boundary}}.
\end{equationcard}

%
\subsection{Positive coefficient functionals and candidate energies}
\label{sec:dynamics:energy-candidates}
The signed square and its two anchor readings must be retained:
the unit law is \(e_{16}^2=e_0\), and the twelve individual rim squares
are negative. The existing
\hyperref[thm:relativity:shell]{kinematic theorem} defines
\(\mathcal E=-\chi_+(X^2)=g_-(X,X)\) on the marked \(N_-\) carrier.
The raw-square deficit theorem concerns the complete rim and is
not a positive-energy theorem there.

\begin{proposition}[Distinct positivity domains and a failure of additivity]
\label{prop:dynamics:energy-positive}
On the full rim define the two coefficient functionals
\begin{equation}
 \mathcal V_{\rm norm}(x)=\tfrac12 x^{\mathsf T}x,\qquad
 \mathcal V_D(x)=\tfrac12 x^{\mathsf T}Dx .
 \label{eq:dynamics:energy-functionals}
\end{equation}
The first is positive definite; the second is nonnegative and
vanishes exactly on the uniform line. The raw candidate
\(-\chi_+(x^2)\) is positive definite on \(N_-\) but takes a
strictly negative value on every nonzero uniform rim column.
Moreover \(\mathcal E(2X)=4\mathcal E(X)\) on \(N_-\);
the kinematic scalar readout is not generally additive under
addition of two inputs. It is not identified with an additive
system energy without a stated composition and transfer rule.
Proof of the full-rim sign: \hyperref[der:dynamics:energy:sign]{Eq.~\ref*{der:dynamics:energy:sign}}. The scaling counterexample is owned by \hyperref[prop:relativity:shell:loss]{the earlier shell-loss proposition}.
\end{proposition}

\begin{theorem}[Exact transient-growth witness at the original weights]
\label{thm:dynamics:dirichlet-transient}
For the selected skew--response generator
\(A_{\rm dyn}=K_{\rm dyn}-\kappa_{\rm dyn}D\),
\begin{equation}
 \dot{\mathcal V}_D
 =\tfrac12 x^{\mathsf T}(DK_{\rm dyn}-K_{\rm dyn}D)x
 -\kappa_{\rm dyn}\|Dx\|^2 .
 \label{eq:dynamics:dirichlet-derivative}
\end{equation}
Take \(x(0)=\epsilon_0\) in the full coefficient carrier and the
actual source weight base \(\gamma_\Lambda>1\).
Then
\begin{equation}
 (DK_{\rm dyn}-K_{\rm dyn}D)_{00}
 =2(\gamma_\Lambda^{-13}-\gamma_\Lambda^{-23})>0 .
 \label{eq:dynamics:dirichlet-witness}
\end{equation}
Thus every
\(0<\kappa_{\rm dyn}<(\gamma_\Lambda^{-13}-\gamma_\Lambda^{-23})
 /\|D\epsilon_0\|^2\)
gives \(\dot{\mathcal V}_D(0)>0\) while
\(\dot{\mathcal V}_{\rm norm}(0)<0\).
This distinguishes two positive coefficient functionals at the
actual weights, not just at a uniform or rational replacement.
Neither is automatically physical energy or heat.
Proof: \hyperref[der:dynamics:energy:derivative]{Eq.~\ref*{der:dynamics:energy:derivative}}; \hyperref[der:dynamics:energy:commutator]{Eq.~\ref*{der:dynamics:energy:commutator}}; \hyperref[der:dynamics:energy:threshold]{Eq.~\ref*{der:dynamics:energy:threshold}}.
\end{theorem}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:lyapunov-derivative}
\textbf{Quadratic Lyapunov derivative and transient growth.}
For a fixed symmetric matrix \(G\) and \(\dot x=Ax\), the derivative
of \(x^{\mathsf T}Gx/2\) is \(x^{\mathsf T}(A^{\mathsf T}G+GA)x/2\).
The actual response gives opposite signs for two candidate functionals
under the explicitly chosen skew--response comparison.
Statement: \hyperref[thm:dynamics:dirichlet-transient]{the theorem}.
Derivation: \hyperref[der:dynamics:energy:derivative]{Eq.~\ref*{der:dynamics:energy:derivative}}; \hyperref[der:dynamics:energy:commutator]{Eq.~\ref*{der:dynamics:energy:commutator}}; \hyperref[der:dynamics:energy:threshold]{Eq.~\ref*{der:dynamics:energy:threshold}}.
This card concerns coefficient evolution, not heat or a calibrated energy.
\end{equationcard}

%
\subsection{Momentum covariance and the joint linear stabilizer}
\label{sec:dynamics:momentum}
Use the same normalized antipodal basis \(f_r\), marked chart
\(w_1=f_1,\ w_2=f_5,\ w_3=-f_3\), and \(J=U^3|_{N_-}\) from
\hyperref[thm:relativity:shell]{the raw-derived kinematic theorem}.
For \(X=\sum_i(q_iw_i+p_iJw_i)\) write \(z=q+ip\).
The already established reads are
\(\mathcal E=q^{\mathsf T}q+p^{\mathsf T}p\),
\(\mathbf P=2q\times p\), and \(\mathcal M_{\rm kin}=|z^{\mathsf T}z|\).
They retain the marked arm direction and are not defined by the
raw square alone. We do not repeat their derivation.

\begin{proposition}[Fixed-frame return of the inherited marked momentum record]
\label{thm:dynamics:momentum-clock}
Use the cyclic coordinate permutation \(C_{\rm cyc}\) of
\hyperref[thm:relativity:record:clock]{the established clock-action theorem}.
That theorem and its
\hyperref[der:relativity:record:clock-action]{derivation}
already give scalar invariance and
\(\mathbf P(U^kX)=C_{\rm cyc}^{\,k}\mathbf P(X)\).
All three momentum components in the fixed marked frame are preserved
for every input exactly for \(3\mid k\); for a nonmultiple of three
the individual invariant momentum vectors are precisely the axial ones.
The two-tick raw automorphism therefore need not preserve fixed-frame
momentum. The additional fixed-frame criterion is proved in
\hyperref[der:dynamics:momentum:fixed]{Eq.~\ref*{der:dynamics:momentum:fixed}}.
\end{proposition}

\begin{theorem}[Complete real-linear simultaneous stabilizer on the marked negative half-period carrier]
\label{thm:dynamics:momentum-stabilizer}
A real-linear endomorphism \(T:N_-\to N_-\) preserves
\(\mathcal E\) and each of the three marked momentum components
for every \(X\in N_-\) if and only if
\begin{equation}
 Tz=e^{i\theta}z\qquad(\theta\in\mathbb R).
 \label{eq:dynamics:momentum-stabilizer}
\end{equation}
Here \(\theta\) is a phase parameter, not a selected physical clock.
More generally, if the required momentum action is a declared
\(R_{\rm rot}\in SO(3)\), the energy-preserving real-linear
maps with \(\mathbf P(TX)=R_{\rm rot}\mathbf P(X)\) for every input
are exactly \(Tz=e^{i\theta}R_{\rm rot}z\).
Consequently the real constant generators whose flows preserve
energy and all three fixed-frame momentum reads are
\(A=a_{\rm ph}J\), \(a_{\rm ph}\in\mathbb R\).
These statements concern the complete six-coordinate chart and
not an action on all twelve rim addresses.
Proof: \hyperref[der:dynamics:momentum:quadratic]{Eq.~\ref*{der:dynamics:momentum:quadratic}}; \hyperref[der:dynamics:momentum:orthogonal]{Eq.~\ref*{der:dynamics:momentum:orthogonal}}; \hyperref[der:dynamics:momentum:block]{Eq.~\ref*{der:dynamics:momentum:block}}; \hyperref[der:dynamics:momentum:phase]{Eq.~\ref*{der:dynamics:momentum:phase}}; \hyperref[der:dynamics:momentum:rotation]{Eq.~\ref*{der:dynamics:momentum:rotation}}; \hyperref[der:dynamics:momentum:generator]{Eq.~\ref*{der:dynamics:momentum:generator}}.
\end{theorem}
The kinematic shell relation remains an identity even when its separate
reads vary. No closure of the weighted response on \(N_-\) is assumed;
the full carrier must be retained whenever that response is used.
%
\begin{equationcard}
\phantomsection\label{card:dynamics:joint-stabilizer}
\textbf{Simultaneous quadratic-form stabilizer and phase group.}
Polarization turns conservation of the three marked momentum forms
and the positive coefficient norm into an orthogonal centralizer
problem. On the six real coefficients it gives precisely the
common \(SO(2)\) phase action. With a prescribed proper rotation of
the marked arm frame, the maps have the corresponding rotation
times common phase. The carrier and the three momentum forms
are those of \hyperref[thm:relativity:shell]{the kinematic theorem}.
Statement: \hyperref[thm:dynamics:momentum-stabilizer]{joint stabilizer}.
Derivation: \hyperref[der:dynamics:momentum:quadratic]{Eq.~\ref*{der:dynamics:momentum:quadratic}}; \hyperref[der:dynamics:momentum:orthogonal]{Eq.~\ref*{der:dynamics:momentum:orthogonal}}; \hyperref[der:dynamics:momentum:block]{Eq.~\ref*{der:dynamics:momentum:block}}; \hyperref[der:dynamics:momentum:phase]{Eq.~\ref*{der:dynamics:momentum:phase}}; \hyperref[der:dynamics:momentum:rotation]{Eq.~\ref*{der:dynamics:momentum:rotation}}; \hyperref[der:dynamics:momentum:generator]{Eq.~\ref*{der:dynamics:momentum:generator}}.
\end{equationcard}

%
\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\(\ \longrightarrow\ \)}c@{\(\ \longrightarrow\ \)}c@{\(\ \longrightarrow\ \)}c}
\((2,0,0)\)&\((0,2,0)\)&\((0,0,2)\)&\((2,0,0)\)\\[2pt]
\(k=0\)&\(k=1\)&\(k=2\)&\(k=3\)
\end{tabular}
\caption{Exact marked momentum readings of the sample
\(q=(0,1,0),p=(0,0,1)\) under successive clock ticks.
The scalar reads are constant while the fixed-frame direction cycles.}
\label{fig:dynamics:momentum-cycle}
\end{figure}

%
\subsection{Energy--momentum--mass balances and the complete stress read}
\label{sec:dynamics:shell-balance}
The distinguished square \(e_{16}^2=e_0\) and negative arm and rim
squares retain their original meaning. We use the marked \(N_-\)
chart of \hyperref[thm:relativity:shell]{the kinematic theorem} and its
already established identity
\(\mathcal E^2-\|\mathbf P\|^2=\mathcal M_{\rm kin}^2\).
The raw product and scalar coefficient reading are distinct. Here
\(z=q+ip\), with \(q,p\) real three-component columns in that chart.

\begin{proposition}[A differentiated identity is not an independent conservation law]
\label{prop:dynamics:shell-rate}
For every differentiable comparison path \(z(u)\) on \(N_-\),
\begin{equation}
 \mathcal E\dot{\mathcal E}-\mathbf P\cdot\dot{\mathbf P}
 =\tfrac12(\mathcal M_{\rm kin}^2)^{\displaystyle\cdot}.
 \label{eq:dynamics:shell-rate}
\end{equation}
The square, rather than the derivative of its square root, is used
also at zero mass readout. Any two constant members of
\(\mathcal E,\|\mathbf P\|,\mathcal M_{\rm kin}\) force the third
to be constant along such a path; this does not fix the direction
of \(\mathbf P\). The phase classification in
\hyperref[thm:dynamics:momentum-stabilizer]{the joint stabilizer theorem}
concerns preservation of all three components.
Proof: \hyperref[der:dynamics:shell:rates]{Eq.~\ref*{der:dynamics:shell:rates}}; \hyperref[der:dynamics:shell:constant]{Eq.~\ref*{der:dynamics:shell:constant}}.
\end{proposition}

\begin{theorem}[A faithful nine-coordinate Hermitian comparison and the pure-state identity]
\label{thm:dynamics:stress}
For a declared Hermitian comparison matrix
\(\Gamma_{\rm st}=A_{\rm st}+iB_{\rm st}\in\operatorname{Herm}(3)\),
write \(A_{\rm st}\) real symmetric and \(B_{\rm st}\) real skew.
Define \(\mathcal E_{\rm st}=\operatorname{tr}\Gamma_{\rm st}\) and
\((P_{\rm st})_k=-\sum_{ij}\varepsilon_{kij}(B_{\rm st})_{ij}\).
With \(\eta_{\rm L}=\operatorname{diag}(1,-1,-1,-1)\), put
\begin{equation}
 \Theta_{\rm st}(\Gamma_{\rm st})=
 \begin{pmatrix}
 \mathcal E_{\rm st}&\mathbf P_{\rm st}^{\mathsf T}\\
 \mathbf P_{\rm st}&\mathcal E_{\rm st}I_3-2A_{\rm st}
 \end{pmatrix}.
 \label{eq:dynamics:stress-map}
\end{equation}
This is a real-linear bijection onto the symmetric four-by-four
matrices \(T\) satisfying \(\operatorname{tr}(\eta_{\rm L}T)=0\).
On the declared pure matrix \(\Gamma_{\rm st}=zz^\dagger\) the first
four coordinates equal the inherited kinematic reads, and
\begin{equation}
 (\eta_{\rm L}\Theta_{\rm st}(zz^\dagger))^2
 =|z^{\mathsf T}z|^2 I_4 .
 \label{eq:dynamics:rainich}
\end{equation}
This identity is not valid for arbitrary positive Hermitian
matrices, even with trace one.
Proof: \hyperref[der:dynamics:stress:inverse]{Eq.~\ref*{der:dynamics:stress:inverse}}; \hyperref[der:dynamics:stress:pure]{Eq.~\ref*{der:dynamics:stress:pure}}; \hyperref[der:dynamics:stress:gram]{Eq.~\ref*{der:dynamics:stress:gram}}; \hyperref[der:dynamics:stress:square]{Eq.~\ref*{der:dynamics:stress:square}}; \hyperref[der:dynamics:stress:mixed]{Eq.~\ref*{der:dynamics:stress:mixed}}.
\end{theorem}

\begin{proposition}[Equal shell readings do not determine a selected golden response]
\label{prop:dynamics:stress-response}
In the inherited chart take the two unit columns \(z_a=(1,0,0)^{\mathsf T}\)
and \(z_b=(0,0,1)^{\mathsf T}\) and the declared comparison
\begin{equation}
 B_{\rm st}^{\Lambda}=
 \begin{pmatrix}\sqrt5/2&-i/2&0\\i/2&\sqrt5/2&0\\0&0&1\end{pmatrix}.
 \label{eq:dynamics:stress-boost}
\end{equation}
The input shell readings agree, and \( (B_{\rm st}^{\Lambda})^{\mathsf T}
 B_{\rm st}^{\Lambda}=I_3\). Nevertheless their output energy reads
are respectively \(3/2\) and \(1\).
Thus even equal mass, energy and vector momentum need not determine
the next energy read under a specified transformation.
The missing real symmetric traceless data have five coordinates.
The golden comparison is a chosen complex-orthogonal representation,
not a physical event generator or the fixed weighted response \(D\).
Proof: \hyperref[der:dynamics:stress:boost]{Eq.~\ref*{der:dynamics:stress:boost}}; \hyperref[der:dynamics:stress:response]{Eq.~\ref*{der:dynamics:stress:response}}.
\end{proposition}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:rainich}
\textbf{Algebraic Rainich identity and the traceless stress representation.}
The nine-coordinate Hermitian comparison has a real-linear inverse.
On \(zz^\dagger\) alone its mixed-index square is proportional to
\(I_4\), with scalar the previously derived kinematic mass square.
This is a finite algebraic identification, not Maxwell dynamics
or an Einstein field equation. The earlier energy--momentum relation
is owned by \hyperref[card:relativity:mass-shell]{the kinematic card}.
Statement: \hyperref[thm:dynamics:stress]{stress theorem}.
Derivation: \hyperref[der:dynamics:stress:inverse]{Eq.~\ref*{der:dynamics:stress:inverse}}; \hyperref[der:dynamics:stress:pure]{Eq.~\ref*{der:dynamics:stress:pure}}; \hyperref[der:dynamics:stress:gram]{Eq.~\ref*{der:dynamics:stress:gram}}; \hyperref[der:dynamics:stress:square]{Eq.~\ref*{der:dynamics:stress:square}}; \hyperref[der:dynamics:stress:mixed]{Eq.~\ref*{der:dynamics:stress:mixed}}.
\end{equationcard}

%
\begin{figure}[htbp]
\centering
\begin{tabular}{c|c|c|c}
Input & \(\mathcal E,\mathbf P,\mathcal M_{\rm kin}\) &
Real stress matrix & Output \(\mathcal E\)\\\midrule
\(z_a\)&\(1,\mathbf0,1\)&\(\operatorname{diag}(1,0,0)\)&\(3/2\)\\
\(z_b\)&\(1,\mathbf0,1\)&\(\operatorname{diag}(0,0,1)\)&\(1\)
\end{tabular}
\caption{Two equal shell reads separated by the same declared
golden comparison. The stress matrices in the third column are \(A_{\rm st}\).}
\label{fig:dynamics:stress-reading}
\end{figure}

%
\subsection{Conservation at individual steps and at completed compositions}
\label{sec:dynamics:conservation}
The clock, raw left multiplications and the fixed response retain
their distinct domains. The anchor square \(e_{16}^{2}=e_0\) does
not imply conservation of every quadratic reading under every
coefficient operator.

\begin{theorem}[Quadratic invariants of the selected full-rim dissipative flow]
\label{thm:dynamics:quadratic-invariants}
Let \(G_{\rm dyn}=G_{\rm dyn}^{\mathsf T}\) be a fixed real matrix
on \(R_{\rm addr}\). For a selected linear map \(T\), the quadratic
functional \(x^{\mathsf T}G_{\rm dyn}x\) is preserved for every \(x\)
precisely when \(T^{\mathsf T}G_{\rm dyn}T=G_{\rm dyn}\).
For an autonomous linear flow with generator \(A\) the condition is
\(A^{\mathsf T}G_{\rm dyn}+G_{\rm dyn}A=0\).
For the comparison of
\hyperref[thm:dynamics:first-integrals]{the first-integral theorem},
all invariant symmetric matrices are
\begin{equation}
 G_{\rm dyn}=c\,\mathbf1\mathbf1^{\mathsf T},\qquad c\in\mathbb R .
 \label{eq:dynamics:invariant-rim}
\end{equation}
The same classification holds for \(S_D(u_0)\) at any fixed \(u_0>0\)
by iteration. Thus no positive definite full-rim quadratic invariant
exists for these fixed dissipative comparisons. The uniform read is
preserved by \(U\), so the common invariants with the clock are the
same family. This does not exclude a different carrier or moving metric.
Proof: \hyperref[der:dynamics:conservation:criteria]{Eq.~\ref*{der:dynamics:conservation:criteria}}; \hyperref[der:dynamics:conservation:limit]{Eq.~\ref*{der:dynamics:conservation:limit}}; \hyperref[der:dynamics:conservation:fixed-step]{Eq.~\ref*{der:dynamics:conservation:fixed-step}}.
\end{theorem}

\begin{theorem}[A unique split form for a completed root-token comparison]
\label{thm:dynamics:writer-day}
Use the previously realized root-token maps
(\hyperref[thm:event:w5:operators]{the root writer theorem}).
On the declared two-coordinate register of completed tokens,
let \(M_{\rm rt}(p,q)=(p+q,q)\) and \(B_{\rm rt}(p,q)=(p,p+q)\),
the latter denoting the root update of the complete \(AB\) token,
not its separate intermediate letter. Put \(T_{\rm day}=B_{\rm rt}M_{\rm rt}\).
Its invariant symmetric forms are exactly the real multiples of
\begin{equation}
 G_{\rm day}=\begin{pmatrix}2&1\\1&-2\end{pmatrix},\qquad
 Q_{\rm day}(p,q)=\tfrac12(p,q)G_{\rm day}(p,q)^{\mathsf T}
 =p^2+pq-q^2 .
 \label{eq:dynamics:writer-form}
\end{equation}
This form has signature \((1,1)\), whereas no nonzero symmetric form
is preserved by both tokens separately. The two individual changes
in \(Q_{\rm day}\) cancel only upon composing them on the updated state.
The positive spectral interpolation, when explicitly selected on this
register, satisfies
\begin{equation}
 T_{\rm day}^{k/16}
 =\lambda_k^2 P_{\rm day,+}+\lambda_k^{-2}P_{\rm day,-},
 \qquad 0\le k\le16 .
 \label{eq:dynamics:writer-ladder}
\end{equation}
These are projectors on the root register, not the anchor idempotents
or the half-period rim projectors. This is a conserved split form
at a chosen completed composition, not a positive physical energy.
Proof: \hyperref[der:dynamics:writer:matrices]{Eq.~\ref*{der:dynamics:writer:matrices}}; \hyperref[der:dynamics:writer:unique]{Eq.~\ref*{der:dynamics:writer:unique}}; \hyperref[der:dynamics:writer:individual]{Eq.~\ref*{der:dynamics:writer:individual}}; \hyperref[der:dynamics:writer:changes]{Eq.~\ref*{der:dynamics:writer:changes}}; \hyperref[der:dynamics:writer:spectral]{Eq.~\ref*{der:dynamics:writer:spectral}}; \hyperref[der:dynamics:writer:pairing]{Eq.~\ref*{der:dynamics:writer:pairing}}; \hyperref[der:dynamics:writer:ladder]{Eq.~\ref*{der:dynamics:writer:ladder}}.
\end{theorem}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:split-invariant}
\textbf{Discrete and continuous homogeneous Lyapunov equations;
a split \(SL(2,\mathbb R)\) invariant.}
The symmetric conservation tests distinguish the full-rim fixed
dissipative flow from the chosen completed root-token product.
The latter has a unique split form up to scale and reciprocal
golden eigenscales. Neither result is a physical energy theorem.
Statements: \hyperref[thm:dynamics:quadratic-invariants]{fixed flow};
\hyperref[thm:dynamics:writer-day]{completed token}.
Derivation: \hyperref[der:dynamics:conservation:criteria]{Eq.~\ref*{der:dynamics:conservation:criteria}}; \hyperref[der:dynamics:conservation:limit]{Eq.~\ref*{der:dynamics:conservation:limit}}; \hyperref[der:dynamics:writer:unique]{Eq.~\ref*{der:dynamics:writer:unique}}; \hyperref[der:dynamics:writer:individual]{Eq.~\ref*{der:dynamics:writer:individual}}; \hyperref[der:dynamics:writer:spectral]{Eq.~\ref*{der:dynamics:writer:spectral}}; \hyperref[der:dynamics:writer:ladder]{Eq.~\ref*{der:dynamics:writer:ladder}}.
\end{equationcard}

\begin{equationcard}
\phantomsection\label{card:dynamics:verlet}
\textbf{St\"ormer--Verlet recurrence and discrete Noether charge.}
The co-transported full response generates the second-order recurrence
after selection of a discrete action. Symmetry gives a conserved
two-level energy and translation gives the uniform charge.
\hyperref[der:dynamics:verlet:balance]{Action, variation, invariant and positivity threshold.}
\end{equationcard}

%
\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\quad\(\xrightarrow{M_{\rm rt}}\)\quad}c@{\quad\(\xrightarrow{B_{\rm rt}}\)\quad}c}
\((1,1)\)&\((2,1)\)&\((2,3)\)\\
\(Q_{\rm day}=1\)&\(Q_{\rm day}=5\)&\(Q_{\rm day}=1\)
\end{tabular}
\caption{The split invariant returns at the selected completed composition,
although it changes at the individual token boundaries.}
\label{fig:dynamics:writer-balance}
\end{figure}

\paragraph{Exact balance for a selected discrete action.}
For the transported full response and a step \(h>0\), the discrete
action in \hyperref[der:dynamics:verlet:balance]{the appendix}
has a conserved modified quadratic energy. It is nonnegative when
\(h^2\lambda_{\max}(D)\le4\); the endpoint permits degeneracy.
Uniform translation also conserves the uniform velocity component.
These conclusions depend on the specified second-order evolution.

%
\subsection{Conditional resource transfer and the minimum donor budget}
\label{sec:dynamics:funding}
The two anchor rays, four signed channels and half-period sectors
are distinct. The following resources are explicitly declared
comparison readouts, not a new raw product and not a physical
reservoir. The writer coordinates are the positive root-record
scalars \(p,q\) of the completed-token model.

\begin{theorem}[Three-phase scalar capacity]
\label{thm:dynamics:three-capacity}
For nonnegative \(w_j^{\rm ph}\) with \(\sum_{j=0}^2w_j^{\rm ph}=1\),
let \(\omega_3=(-1+i\sqrt3)/2\), \(f_{\rm ph}=\sum_jw_j^{\rm ph}\omega_3^j\)
and declare \(\mathcal C_{\rm ph}=1-|f_{\rm ph}|^2\).
Then
\begin{equation}
 |f_{\rm ph}|^2=\tfrac32\sum_{j=0}^2(w_j^{\rm ph}-1/3)^2,\qquad
 \mathcal C_{\rm ph}=1\ \Longleftrightarrow\
 w_0^{\rm ph}=w_1^{\rm ph}=w_2^{\rm ph}=1/3 .
 \label{eq:dynamics:three-capacity}
\end{equation}
With only two distinct complete phase arrivals, the maximum is
\(3/4\). These scalar capacities are defined on the specified
three-root comparison; they do not equate its three arrivals
with the clock state slices or the three operator phases.
Proof: \hyperref[der:dynamics:funding:phase-expand]{Eq.~\ref*{der:dynamics:funding:phase-expand}}; \hyperref[der:dynamics:funding:phase-max]{Eq.~\ref*{der:dynamics:funding:phase-max}}.
\end{theorem}

\begin{theorem}[Exact minimum supplementation for two independently funded alternatives]
\label{thm:dynamics:donor}
For \(p,q>0\), use a declared unavailable fraction \(0\le\eta_{\rm fund}\le1\)
and available scalar resources \((1-\eta_{\rm fund})p,(1-\eta_{\rm fund})q\).
Assume the two alternative completed-token requirements are
\(q,p\), respectively, each paid by its corresponding separate
resource. Let \(r_+,r_-\ge0\) be supplements to those resources.
The feasible set for permitting both alternatives from the
same input is
\begin{equation}
 r_+\ge[q-(1-\eta_{\rm fund})p]_+,\qquad
 r_-\ge[p-(1-\eta_{\rm fund})q]_+ .
 \label{eq:dynamics:donor-feasible}
\end{equation}
Here \([a]_+=\max(a,0)\).
The exact minimum total is
\begin{equation}
 \begin{aligned}
 R_{\rm fund}^{\min}
 &=[q-(1-\eta_{\rm fund})p]_+
   +[p-(1-\eta_{\rm fund})q]_+\\
 &=\max\{\eta_{\rm fund}(p+q),\
          |p-q|+\eta_{\rm fund}\min(p,q)\}.
 \end{aligned}
 \label{eq:dynamics:donor-min}
\end{equation}
At zero unavailable fraction this is \(|p-q|\); at a strictly
positive fraction simultaneous eligibility without supplementation
is impossible. Under the source's additional eight-window choice,
\(\eta_{\rm fund}=64^{-n}\) for \(n\ge1\).
No probability law or physical donor is derived by this formula.
Proof: \hyperref[der:dynamics:funding:feasible]{Eq.~\ref*{der:dynamics:funding:feasible}}; \hyperref[der:dynamics:funding:minimum]{Eq.~\ref*{der:dynamics:funding:minimum}}; \hyperref[der:dynamics:funding:piecewise]{Eq.~\ref*{der:dynamics:funding:piecewise}}; \hyperref[der:dynamics:funding:no-donor]{Eq.~\ref*{der:dynamics:funding:no-donor}}.
\end{theorem}

\begin{proposition}[Reconciliation cost and a coherent comparison outside independent subtraction]
\label{prop:dynamics:budget-coherent}
If the field read is initially \(N_{\rm fund}=p+q\), a chosen
token costs \(d_{\rm fund}=q\) or \(p\), and the new writer level
is \(N_{\rm fund}+d_{\rm fund}\), reconciliation to the latter after
paying the cost requires \(2d_{\rm fund}\) of additional readout.
On a separate declared two-packet Hilbert carrier with complementary
orthogonal projectors \(\Pi_{\rm pkt,+},\Pi_{\rm pkt,-}\), the map
\(z\mapsto(\Pi_{\rm pkt,-}z,\Pi_{\rm pkt,+}z)\) instead preserves
the total squared norm on its direct-sum codomain. Such coherent
splitting need not satisfy a positive matrix subtraction condition
on the original field alone. This is a comparison of two distinct
budget models, not a derivation of a physical transfer mechanism.
Proof: \hyperref[der:dynamics:funding:reconcile]{Eq.~\ref*{der:dynamics:funding:reconcile}}; \hyperref[der:dynamics:funding:isometry]{Eq.~\ref*{der:dynamics:funding:isometry}}; \hyperref[der:dynamics:funding:matrix-counter]{Eq.~\ref*{der:dynamics:funding:matrix-counter}}.
\end{proposition}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:positive-part-budget}
\textbf{Positive-part minimization and a conserved direct-sum norm.}
Independent scalar lower bounds lead to the exact attained
minimum in Eq.~\ref{eq:dynamics:donor-min}. This is a finite
linear optimization under stated assumptions. A separate chosen
isometry preserves the norm but need not implement a positive
matrix subtraction. The distinction prevents converting a
funding obstruction into an unrestricted prohibition.
Statements: \hyperref[thm:dynamics:donor]{minimum}; 
\hyperref[prop:dynamics:budget-coherent]{comparison}.
Derivation: \hyperref[der:dynamics:funding:feasible]{Eq.~\ref*{der:dynamics:funding:feasible}}; \hyperref[der:dynamics:funding:minimum]{Eq.~\ref*{der:dynamics:funding:minimum}}; \hyperref[der:dynamics:funding:piecewise]{Eq.~\ref*{der:dynamics:funding:piecewise}}; \hyperref[der:dynamics:funding:isometry]{Eq.~\ref*{der:dynamics:funding:isometry}}; \hyperref[der:dynamics:funding:matrix-counter]{Eq.~\ref*{der:dynamics:funding:matrix-counter}}.
\end{equationcard}

%
\begin{figure}[htbp]
\centering
\begin{tabular}{c|c|c}
\(p,q\)&\(\eta_{\rm fund}\)&\(R_{\rm fund}^{\min}\)\\\midrule
\(1,1\)&\(0\)&\(0\)\\
\(1,1\)&\(1/64\)&\(1/32\)\\
\(2,1\)&\(0\)&\(1\)\\
\(2,1\)&\(1/64\)&\(65/64\)
\end{tabular}
\caption{Exact conditional supplementation at selected root records.
The entries are dimensionless scalar requirements, not measured energies.}
\label{fig:dynamics:donor-threshold}
\end{figure}

%
\subsection{Weighted channel balances and fixed versus transported budgets}
\label{sec:dynamics:weighted-balance}
Use the original R05 \(D=\Delta_{\rm MSD}\) with
\(\gamma_\Lambda=\varphi^{1/32}\), not the separate address ladder
or the clock average. All 48 admitted edges have distances
\(1,\ldots,4\); neither forbidden distance is opened.
The four edge-channel responses \(D_j^w\) and their kernels are
owned by \hyperref[thm:damping:weighted:channels]{the weighted
channel theorem}. The operator-phase decomposition under \(U^3\)
and the state slices \(3+3+6\) are separate.

\begin{theorem}[Channel-resolved coefficient balance for the selected response]
\label{thm:dynamics:channel-budget}
Choose the earlier dimensionless comparison \(\dot x=-Dx\).
Let \(x_r\) denote full rim coefficients, \(w_{\{r,s\}}>0\)
the prescribed conductance for each admitted edge, and
\(\mathscr L_j=x^{\mathsf T}D_j^w x\).
For the candidate coefficient norm \(\mathcal V_{\rm norm}\)
of Section~\ref{sec:dynamics:energy-candidates},
\begin{equation}
 \dot{\mathcal V}_{\rm norm}=-\sum_{j=0}^3\mathscr L_j,\qquad
 \mathscr L_j=\sum_{\{r,s\}:\,[r+s]_4=j}
 w_{\{r,s\}}(x_r-x_s)^2\ge0 .
 \label{eq:dynamics:channel-budget}
\end{equation}
In particular, \(\mathscr L_j=0\) is exactly the corresponding
channel's inherited kernel condition, not neutrality of the full
response. The even-address sum \(m_{\rm ev}=\sum_{r\ {\rm even}}x_r\)
and the odd-address sum \(m_{\rm od}\) obey
\begin{equation}
 \dot m_{\rm ev}=-\dot m_{\rm od}
 =-\!\!\sum_{\substack{\{r,s\}\ {\rm admitted}\\ r\ {\rm even},\,s\ {\rm odd}}}
 w_{\{r,s\}}(x_r-x_s).
 \label{eq:dynamics:parity-current}
\end{equation}
Only the odd channels carry this exchange of signed coefficient
sums. This is not itself a positive energy current. For
\(x(0)=h_{\rm alt}\), \((h_{\rm alt})_r=(-1)^r\), the even channels
vanish initially, whereas the odd channels produce strict
coefficient-norm loss. The total sum remains fixed.
Proof: \hyperref[der:dynamics:channels:partition]{Eq.~\ref*{der:dynamics:channels:partition}}; \hyperref[der:dynamics:channels:parity]{Eq.~\ref*{der:dynamics:channels:parity}}; \hyperref[der:dynamics:channels:witness]{Eq.~\ref*{der:dynamics:channels:witness}}.
\end{theorem}

\begin{proposition}[A fixed weighted quadratic read and its moving copy]
\label{prop:dynamics:transported-budget}
For the declared clock-transport comparison
\(x_n=U^nx_0,\ D_n^{\rm mov}=U^nDU^{-n}\),
the quadratic read \(x_n^{\mathsf T}D_n^{\rm mov}x_n\) is constant.
Using the fixed \(D\) instead gives the exact one-step defect
\(x^{\mathsf T}(U^{\mathsf T}DU-D)x\), which is nonzero for some
inputs. A selected tagged comparison with two orthogonal
output labels and maps \(\alpha I,\beta U\),
\(|\alpha|^2+|\beta|^2=1\), preserves the fixed read for every input
only if \(\beta=0\). Transporting the read on each branch restores
the algebraic equality for all \(\alpha,\beta\); it selects
neither weights nor a physical frame.
Proof: \hyperref[der:dynamics:channels:fixed]{Eq.~\ref*{der:dynamics:channels:fixed}}; \hyperref[der:dynamics:channels:moving]{Eq.~\ref*{der:dynamics:channels:moving}}; \hyperref[der:dynamics:channels:tags]{Eq.~\ref*{der:dynamics:channels:tags}}.
\end{proposition}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:discrete-continuity}
\textbf{Finite continuity balance and channel-resolved dissipation.}
Summing an antisymmetric edge current over a selected set cancels
its internal edges. The remaining boundary terms transfer signed
coefficient sum, while the coefficient-square norm has a
nonnegative loss in each positive channel. The full local
identity belongs to \hyperref[thm:damping:comparison:budget]{the
earlier damping theorem}. The new parity application and its
fixed/co-transport distinction do not identify a thermal current.
Statement: \hyperref[thm:dynamics:channel-budget]{channel theorem}.
Derivation: \hyperref[der:dynamics:channels:partition]{Eq.~\ref*{der:dynamics:channels:partition}}; \hyperref[der:dynamics:channels:parity]{Eq.~\ref*{der:dynamics:channels:parity}}; \hyperref[der:dynamics:channels:witness]{Eq.~\ref*{der:dynamics:channels:witness}}; \hyperref[der:dynamics:channels:moving]{Eq.~\ref*{der:dynamics:channels:moving}}; \hyperref[der:dynamics:channels:tags]{Eq.~\ref*{der:dynamics:channels:tags}}.
\end{equationcard}

%
\begin{figure}[htbp]
\centering
\begin{tabular}{c|c|c}
Channel & Boundary of parity classes & Loss at \(h_{\rm alt}\)\\\midrule
\(0,2\)&within one class&\(0\)\\
\(1,3\)&between classes&\(4\sum_{\rm odd\ edges}w_{\{r,s\}}\)
\end{tabular}
\caption{The exact alternating-input witness groups loss into
even and odd channel families without identifying them with
state slices or physical heat.}
\label{fig:dynamics:channel-budget}
\end{figure}

%
\subsection{Cross-sector balance, exact memory and the limit of a closed sector}
\label{sec:dynamics:memory}
Retain the full twelve-coordinate rim and the distinct two
half-period carriers \(N_\pm\). The latter refine into the
earlier clock slices \(3+3+6\). They are not the two anchor
idempotents from \(e_{16}^2=e_0\). Use the fixed weighted response,
without replacing it by a homogeneous or averaged matrix.

\begin{theorem}[Exact half-period coupling and conditional memory]
\label{thm:dynamics:memory}
Let \(F_\pm^{\rm dyn}=2^{-1/2}\binom{I_6}{\pm I_6}\) be the
orthonormal coordinate inclusions and write
\(x=F_+^{\rm dyn}a_{\rm hp}+F_-^{\rm dyn}b_{\rm hp}\).
Use the complete matrix in this coordinate basis:
\begin{equation}
 (F_+^{\rm dyn},F_-^{\rm dyn})^{\mathsf T}
 D(F_+^{\rm dyn},F_-^{\rm dyn})
 =\begin{pmatrix}A_{\rm hp}&C_{\rm hp}\\C_{\rm hp}&B_{\rm hp}\end{pmatrix},
 \qquad C_{\rm hp}=-\tfrac12(\gamma_\Lambda^{12}-1)K_6 .
 \label{eq:dynamics:half-block}
\end{equation}
Here \(K_6\) is the earlier six-address positive response with
fourteen admitted internal edges, owned by
\hyperref[der:damping:phase:halfblock]{the half-block derivation};
\(\operatorname{rank}C_{\rm hp}=5\) and
\(\ker C_{\rm hp}=\mathbb R\mathbf1_6\).
For the chosen comparison \(\dot x=-Dx\), the exact equation
after eliminating \(a_{\rm hp}\) by integration is
\begin{equation}
 \begin{aligned}
 \dot b_{\rm hp}(u)={}&-B_{\rm hp}b_{\rm hp}(u)
 -C_{\rm hp}e^{-uA_{\rm hp}}a_{\rm hp}(0)\\
 &+\int_0^u\mathscr K_{\rm hp}(u-v)b_{\rm hp}(v)\,dv,\qquad
 \mathscr K_{\rm hp}(s)=C_{\rm hp}e^{-sA_{\rm hp}}C_{\rm hp}.
 \end{aligned}
 \label{eq:dynamics:memory}
\end{equation}
For \(s\ge0\) the kernel matrix is positive semidefinite of rank
five, and \(\ker\mathscr K_{\rm hp}(s)=\mathbb R\mathbf1_6\).
The initial-data term cannot be omitted on the full state domain.
For \(\Re\zeta>0\) the Laplace transform gives the exact Schur
resolvent of the same equation. These are mathematical
coordinate identities, not a physical projection or reservoir.
Proof: \hyperref[der:dynamics:memory:coupling]{Eq.~\ref*{der:dynamics:memory:coupling}}; \hyperref[der:dynamics:memory:system]{Eq.~\ref*{der:dynamics:memory:system}}; \hyperref[der:dynamics:memory:variation]{Eq.~\ref*{der:dynamics:memory:variation}}; \hyperref[der:dynamics:memory:substitution]{Eq.~\ref*{der:dynamics:memory:substitution}}; \hyperref[der:dynamics:memory:kernel]{Eq.~\ref*{der:dynamics:memory:kernel}}; \hyperref[der:dynamics:memory:schur]{Eq.~\ref*{der:dynamics:memory:schur}}.
\end{theorem}

\begin{theorem}[Delayed leakage of an initially invisible direction]
\label{thm:dynamics:delayed-leakage}
Take \(a_{\rm hp}(0)=0\), \(b_{\rm hp}(0)=\mathbf1_6\).
For the original source weights,
\begin{equation}
 \begin{aligned}
 \dot a_{\rm hp}(0)&=0,\qquad
 \ddot a_{\rm hp}(0)=C_{\rm hp}B_{\rm hp}\mathbf1_6\ne0,\\
 \|a_{\rm hp}(u)\|^2
 &=\tfrac14u^4\|C_{\rm hp}B_{\rm hp}\mathbf1_6\|^2+O(u^5).
 \end{aligned}
 \label{eq:dynamics:delayed-leakage}
\end{equation}
For every other pure negative-half initial column \(b_{\rm hp}(0)\)
outside \(\mathbb R\mathbf1_6\), the leakage norm square starts
instead with \(u^2\|C_{\rm hp}b_{\rm hp}(0)\|^2\).
The exceptional one-dimensional initial derivative kernel
does not give an invariant negative-half direction.
Under the uniform replacement \(\gamma_\Lambda=1\) the coupling
vanishes, so it cannot certify this actual-weight result.
Proof: \hyperref[der:dynamics:memory:derivatives]{Eq.~\ref*{der:dynamics:memory:derivatives}}; \hyperref[der:dynamics:memory:boundary]{Eq.~\ref*{der:dynamics:memory:boundary}}; \hyperref[der:dynamics:memory:positive]{Eq.~\ref*{der:dynamics:memory:positive}}; \hyperref[der:dynamics:memory:orders]{Eq.~\ref*{der:dynamics:memory:orders}}.
\end{theorem}

\begin{proposition}[Exchange in the full coefficient balance is not identified heat]
\label{prop:dynamics:half-budget}
For the same comparison and full orthogonal coordinates,
\begin{equation}
 \begin{aligned}
 \tfrac12(\|a_{\rm hp}\|^2)^{\displaystyle\cdot}
 &=-a_{\rm hp}^{\mathsf T}A_{\rm hp}a_{\rm hp}
   -a_{\rm hp}^{\mathsf T}C_{\rm hp}b_{\rm hp},\\
 \tfrac12(\|b_{\rm hp}\|^2)^{\displaystyle\cdot}
 &=-b_{\rm hp}^{\mathsf T}B_{\rm hp}b_{\rm hp}
   -a_{\rm hp}^{\mathsf T}C_{\rm hp}b_{\rm hp}.
 \end{aligned}
 \label{eq:dynamics:half-budget}
\end{equation}
The cross terms have the same sign in these two equations,
rather than being an equal-and-opposite conservative current.
The full norm loss is nonnegative by the earlier \(D\succeq0\)
identity. In particular, a temporary gain in the positive-half
norm of an initially pure negative-half state is not evidence
for a persistent recipient: both half norms tend to zero for
that input, by the full-rim contrast convergence.
Proof: \hyperref[der:dynamics:memory:balance]{Eq.~\ref*{der:dynamics:memory:balance}}; \hyperref[der:dynamics:memory:contrast]{Eq.~\ref*{der:dynamics:memory:contrast}}.
\end{proposition}
%
\begin{equationcard}
\phantomsection\label{card:dynamics:volterra-schur}
\textbf{Variation of constants, Volterra memory and the Schur complement.}
Eliminating a coordinate by solving its equation produces an
initial-data term and a convolution. The fixed R05 half-coupling,
whose original factorization is owned by the damping section,
determines a rank-five kernel and a delayed-leakage witness.
The memory equation is an exact identity of the selected finite
flow, not a thermal law or independent physical projection.
Statements: \hyperref[thm:dynamics:memory]{memory theorem};
\hyperref[thm:dynamics:delayed-leakage]{delayed leakage}.
Derivation: \hyperref[der:dynamics:memory:variation]{Eq.~\ref*{der:dynamics:memory:variation}}; \hyperref[der:dynamics:memory:substitution]{Eq.~\ref*{der:dynamics:memory:substitution}}; \hyperref[der:dynamics:memory:kernel]{Eq.~\ref*{der:dynamics:memory:kernel}}; \hyperref[der:dynamics:memory:schur]{Eq.~\ref*{der:dynamics:memory:schur}}; \hyperref[der:dynamics:memory:positive]{Eq.~\ref*{der:dynamics:memory:positive}}; \hyperref[der:dynamics:memory:orders]{Eq.~\ref*{der:dynamics:memory:orders}}.
\end{equationcard}

%
\begin{figure}[htbp]
\centering
\begin{tabular}{c@{\quad\(\xleftrightarrow{\ C_{\rm hp}\ }\)\quad}c}
\(a_{\rm hp}\in\mathbb R^6\)&\(b_{\rm hp}\in\mathbb R^6\)\\
\(A_{\rm hp}\)&\(B_{\rm hp}\)
\end{tabular}
\par\medskip
\begin{tabular}{l|c|c}
Negative-half initial direction & \(\dot a_{\rm hp}(0)\)&
First nonzero leakage norm-square order\\\midrule
\(b_0\notin\mathbb R\mathbf1_6\)&nonzero&\(u^2\)\\
\(b_0=\mathbf1_6\)&zero&\(u^4\)
\end{tabular}
\caption{Schematic full-carrier coupling and exact small-parameter
orders at the actual weighted response. Neither half is replaced
by a physical projection.}
\label{fig:dynamics:half-memory}
\end{figure}

%
\subsection{Entropy production on the full weighted address graph}
\label{sec:complete:11:11}
Fix the autonomous full R05 response \(D\) and use its twelve coefficient addresses as the states of a probability law. For \(p'=-Dp\), Shannon entropy increases strictly for every nonuniform initial law and approaches its uniform limit as the dimensionless time tends to infinity. At a positive law the production is
\[
 \frac{d}{du}\left(-\sum_r p_r\log p_r\right)
 =\sum_{\{r,s\}}w_{rs}(p_r-p_s)(\log p_r-\log p_s).
\]
The sum runs once over each of the 48 admitted edges. Window and parity labels can be retained term by term. A coefficient vector with signed components does not define this entropy until an additional probability readout is specified. A conversion of this rate into a heat current requires a calibrated energy exchange and temperature.
\par\noindent\hyperref[der:complete:11:11]{Complete derivation and hypotheses.}
\begin{equationcard}\phantomsection\label{card:dynamics:shannon-production}\textbf{Shannon entropy production.} On the positive probability simplex for the connected symmetric flow \(p\prime=-Dp\), each undirected edge contributes \(w_{rs}(p_r-p_s)(\log p_r-\log p_s)\ge0\). \hyperref[der:complete:11:11]{Derivation.}\end{equationcard}

The same input can also be read through the declared equal-exit
transition \(P_8\) or through a retained sequence of exit labels.
Each admitted exit is assigned probability 1/8 independently at each step. This is a sampling assumption. The endpoint transition has rank nine and identifies the positive distributions
\(p_r^\pm=1/12\pm\epsilon(-1)^r\).
Finite-time weighted diffusion separates them because its
exponential is invertible. The register keeps the initial address
and exit sequence. The exact two-step count and kernel are derived
in \hyperref[der:dynamics:entropy:windows]{the window comparison}.
For a fixed initial address the hidden-path entropy is
\(n\log8-H(\text{endpoint})\);
\hyperref[der:dynamics:entropy:history]{the conditional calculation}
specifies its probability law.
For the antipodal pure input the output of the chosen register-discarding channel
has von Neumann entropy \(9\log2/4\); its
\hyperref[der:dynamics:entropy:tagged]{full spectral calculation}
complements the earlier
\hyperref[thm:quantum:entropy:monotone]{two-mode von Neumann result}
and \hyperref[card:quantum:entropy-return]{its existing card}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=Stealth,node distance=14mm,every node/.style={align=center,font=\small}]
\node (in) {Same positive input laws\\$p^+,p^-$};
\node[draw,right=30mm of in,yshift=18mm] (a) {$e^{-uD}p^+,e^{-uD}p^-$\\distinct at finite $u$};
\node[draw,right=30mm of in] (b) {$P_8p^+=P_8p^-$\\uniform endpoint};
\node[draw,right=30mm of in,yshift=-18mm] (c) {Initial address and exit register\\distinct marked laws};
\draw[->](in)--(a);\draw[->](in)--(b);\draw[->](in)--(c);
\end{tikzpicture}
\caption{Schematic comparison of three declared readings. Equal endpoint
laws occur after the selected eight-exit channel; the retained register
keeps the initial-address distinction.}
\end{figure}

%
\subsection{Axial symmetry and a conservative history reservoir}
\label{sec:complete:11:12}
On the selected enlarged carrier let \(a\) be the arm triple, \(x\) the two anchor coordinates followed by the twelve rim coordinates, and \(y\) one coordinate per weighted edge. Choose \(A^TA=0_2\oplus D\), \(\omega>0\), and a differentiable nonnegative interaction \(V(a,x)\) invariant under rotations of the arms about \(n=(1,1,1)/\sqrt3\). The autonomous action with kinetic energy \(T=(|a'|^2+|x'|^2+|y'|^2)/2\) and potential \(V+|\omega y-Ax|^2/2\) conserves total energy and axial charge. At energy \(E>0\) a trajectory with charge \(J\ne0\) stays at distance at least \(|J|/\sqrt{2E}\) from that axis. These are conditions on an explicit choice of dynamics.
\par\noindent\hyperref[der:complete:11:12]{Complete derivation and hypotheses.}
\begin{equationcard}\phantomsection\label{card:dynamics:axial-charge}\textbf{Axial Noether charge.} For the chosen action on the arm, anchor--rim and edge coordinates, invariance of the potential under arm rotations about \(n\), with the other coordinates fixed, gives \(J=n\cdot(a\times a\prime)\) and \(J\prime=0\). \hyperref[der:complete:11:12]{Derivation.}\end{equationcard}
\begin{figure}[htbp]\centering\begin{tikzpicture}[x=.8cm,y=1cm]
\draw[->] (0,0)--(6.7,0) node[right]{$\omega u$};\draw[->](0,-1.1)--(0,1.3);
\draw[blue,domain=0:6.283,samples=80]plot(\x,{cos(\x r)});
\node[below] at (3.14,-1){$\pi$};\node[above] at (6.28,1){$2\pi$};
\end{tikzpicture}\caption{Normalized reservoir memory on a positive response mode over one oscillator period.}\end{figure}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=Stealth]
\node[draw,align=center] (s) at (0,0) {Arms and anchor--rim coordinates\\$E_s= (|a'|^2+|x'|^2)/2+V$};
\node[draw,align=center] (b) at (7,0) {48 reservoir coordinates\\$E_b=|y'|^2/2+|r|^2/2$};
\draw[<->] (s)--node[above]{$x'^TA^Tr$}(b);
\end{tikzpicture}
\caption{Schematic allocation of the interaction energy to the reservoir.
The direction of transfer follows the signed current and can reverse.}
\end{figure}

%
\subsection{Which parameters can a response identify?}
\label{sec:complete:11:13}
If each R05 conductance is regarded as an unknown entry of a fixed weighted network, observation of the full generator resolves all 48 entries. Uniform excitation alone resolves none. In the first-order law \(p'=-\kappa Dp\), a common unknown amplitude for the conductances and the rate \(\kappa\) cannot be separately determined by any number of state trajectories. This ambiguity disappears from the parameter list if the absolute R05 weights are fixed by their algebraic definition.
\par\noindent\hyperref[der:complete:11:13]{Complete derivation and hypotheses.}

\begin{center}\begin{tabular}{lrr}\toprule
Observed full-output experiments & Rank & Invisible weights\\\midrule
One vertex input &8&40\\
Ten consecutive vertex inputs &47&1\\
Eleven vertex inputs &48&0\\
Uniform inputs only &0&48\\
Uniform-total output only &0&48\\\bottomrule
\end{tabular}\end{center}
\hyperref[der:dynamics:identification:restricted]{Proof and the missing-edge rejection witness.}

\paragraph{Minimum number of probes.}
With known positive rate and time unit, the minimum number of
unrestricted known inputs required to identify all 48 independent
symmetric conductances from twelve exact initial velocities per input
is \textbf{six}. Five inputs yield at most 45 independent constraints.
Six explicit indicator inputs attain rank 48, and strictly positive
normalized probes attain the same rank by a known rescaling.
See the \hyperref[der:dynamics:identification:six-probes]{dimension
bound, integer minor and reconstruction procedure}.

%
\subsection{Counterexamples from changing the transport policy}
\label{sec:complete:11:14}
A moving frame can give a conserved quadratic budget for one policy and a strictly decreasing budget for another. On the rim compare the maps \(U\) and \(Ue^{-hD}\) with the same input and \(h>0\). Both retain the uniform component. For every nonuniform input their squared norms after one step differ. A return of the address permutation alone therefore does not establish a twelve-step energy return.
\par\noindent\hyperref[der:complete:11:14]{Complete derivation and hypotheses.}

\begin{center}\begin{tabular}{p{.27\linewidth}p{.31\linewidth}p{.29\linewidth}}\toprule
Rim comparison & Changed assumption & Exact diagnostic\\\midrule
\(Ux,Ue^{-hD}x\)&Insert weighted diffusion&Same mean, different norm off the uniform line\\
\(e^{-hD}Ux,Ue^{-hD}x\)&Reverse the two operations&For \(x=b_0\), derivative difference at address 2 \(g^{-23}(g^2-1)\)\\
\(U^{12}x,(Ue^{-hD})^{12}x\)&Apply damping at each tick&Strict contraction on the zero-mean space\\\bottomrule
\end{tabular}\end{center}
The fixed and clock-transported responses are compared in \hyperref[sec:dynamics:weighted-balance]{the weighted channel balance}. The order witness uses \(g=\varphi^{1/32}\) and is proved in
\hyperref[der:dynamics:policy:order]{the appendix}.

%
\subsection{Conserved quantities and the conditions for a physical budget}
\label{sec:complete:11:15}
The uniform sum is common to diffusion and the clock policy. The modified two-level energy belongs to the selected discrete action; axial charge belongs to the rotationally invariant reservoir action. None of these conservation statements alone identifies a physical receiver of lost coefficient energy. A measurable thermal transfer would require a receiver state, its energy function and the sign of the measured exchange.
\par\noindent\hyperref[der:complete:11:15]{Complete derivation and hypotheses.}

\begin{longtable}{p{.19\linewidth}p{.22\linewidth}p{.28\linewidth}p{.2\linewidth}}
\toprule Quantity & Carrier & Evolution and hypothesis & Proof\\\midrule
Coefficient sum&Full rim&\(x'=-Dx\), \(D\mathbf1=0\)&\hyperref[der:complete:11:11]{Probability and mass calculation}\\
Modified energy&Two successive rim states&Selected discrete action, symmetric \(D\). Nonnegative if \(h^2\lambda_{\max}(D)\le4\)&\hyperref[der:dynamics:verlet:balance]{Discrete action}\\
Axial charge&Arm coordinates and velocities&Autonomous reservoir action with axial invariance of \(V\)&\hyperref[der:complete:11:12]{Noether derivation}\\
System plus reservoir energy&\(\mathbb R^3\times\mathbb R^{14}\times\mathbb R^{48}\) and velocities&Selected autonomous conservative equations&\hyperref[der:dynamics:closure:exchange]{Two separate balances}\\\bottomrule
\end{longtable}
The reservoir share \(E_b\) alone varies at rate \(-r^TAx'\); the
system share varies at the opposite rate. The reservoir exchange changes sign with its initial extension even
when its initial energy is the same. The algebra specifies a reading;
the chosen equations specify a transfer; assigning physical units and
temperature requires additional calibration on these carriers.

\clearpage
%
\subsection*{Dynamical notation}
\label{sec:dynamics:notation}
\begingroup\small
\begin{longtable}{@{}p{.31\linewidth}p{.64\linewidth}@{}}
\toprule Symbol & Meaning and carrier\\\midrule\endfirsthead
\toprule Symbol & Meaning and carrier\\\midrule\endhead
\bottomrule\endlastfoot
\(e_j,0_V,V_{17},p_\pm,C_{\rm anc},F_{\rm arm},R_{\rm addr}\) &
Earlier fixed algebra basis, additive zero, real carrier, anchor idempotents and the three named subspaces.\\
\(U,L_x,J,N_\pm,\mathcal S^{\rm clk}_*,\chi_\pm\) &
Earlier distinct clock, raw left multiplication, restricted complex structure, half-period carriers, clock slices and signed anchor characters.\\
\(D=\Delta_{\rm MSD},\gamma_\Lambda,\lambda_k,\varphi,W_{\rm addr}\) &
Earlier fixed weighted response, source weight base, separate ladder, golden constant and address weight matrix.\\
\(\epsilon_r,r,t,d\) & Coefficient columns and scoped address labels; not new algebra elements.\\
\(\mathcal X,\mathcal X_T,\mathcal Y,\mathcal O,T,\bar T,s,\eta\) &
Local typed state/reader domains, chosen comparison and induced map; the existing event state and metadata.\\
\(\mathcal R_{\rm diag}^{\rm dyn}\) & Four marked diagonal-sum reader on the complete real rim; not a state.\\
\(K_{\rm dyn},A_{\rm dyn},\kappa_{\rm dyn},u\) & Chosen skew clock polynomial, selected generator, positive dimensionless coefficient and comparison parameter.\\
\(m_{\rm dyn},P_{\rm unif},\delta_{\rm dyn},I_{\rm dyn},f_{\rm dyn}\) &
Total coefficient sum, uniform mean operator, prior positive gap bound and continuous first-integral factor.\\
\(W_{\rm dyn}(u),y\) & Declared invertible differentiable moving coordinate map and its output; not a separate ladder.\\
\(A_k^{\rm alias},A_{\rm even}^{\rm dyn},J_2,k,h,T_h^{\rm Eul},\rho_{\max}^{\rm dyn}\) &
Selected aliases, even-clock logarithm, two-coordinate rotation generator, integer index, dimensionless step, Euler comparison, and largest weighted response eigenvalue.\\
\(\mathcal V_{\rm norm},\mathcal V_D,D_{\rm raw}\) &
Two distinct coefficient functionals and earlier raw deficit; none is a calibrated energy.\\
\(X,w_i,f_r,z=q+ip,g_-,\mathcal E,\mathbf P,\mathcal M_{\rm kin}\) &
Earlier marked six-coordinate chart, normalized basis and kinematic readings. Here \(q,p\) are three real coefficient columns, not integral writer coordinates.\\
\(C_{\rm cyc},R_{\rm rot},T_{\rm rot}\) & Inherited three-cycle and declared proper marked-axis rotation, with its six-coordinate block map.\\
\(A_i^{\rm mom},H_i^{\rm mom},\xi,\varepsilon_{ijk}\) &
Skew cross-product matrices, symmetric momentum-form matrices, six real coordinates and Levi-Civita sign.\\
\(a,b,\theta,a_{\rm ph}\) & Local real scalars and phase parameters in the joint stabilizer, not physical time.\\
\(I_R,I_6,\mathbf1,\mathsf T,[A,B]\) & Identity on named carriers, uniform column, real coefficient transpose and matrix commutator.\\

\(c_{\rm st},\Gamma_{\rm st},A_{\rm st},B_{\rm st},\mathcal E_{\rm st},\mathbf P_{\rm st}\) &
Local Hermitian comparison, complex symmetric quadratic read, real symmetric/skew coefficients and first four stress reads; for pure inputs these agree with the inherited kinematic reads.\\
\(\Theta_{\rm st},\eta_{\rm L},S_{\rm st},B_{\rm st}^{\Lambda},z_a,z_b\) &
Declared nine-coordinate stress comparison, signed coefficient metric, spatial stress block, golden complex-orthogonal comparison and two unit test columns. No field interpretation.\\
\(G_{\rm dyn},M_{\rm rt},B_{\rm rt},T_{\rm day},G_{\rm day},Q_{\rm day}\) &
Fixed symmetric invariant candidate, completed-token root shears, chosen composed token product, its split form and quadratic read. In this comparison \(p,q\) are scalar root coordinates, not the columns of the marked rim chart.\\
\(K_{\rm day},P_{\rm day,\pm}\) &
Split involution and complementary spectral projectors on the two-coordinate root register, not anchor or rim projectors.\\
\(\omega_3,w_j^{\rm ph},f_{\rm ph},\mathcal C_{\rm ph}\) &
Cube root of unity, nonnegative normalized full-arrival weights, complex scalar read and declared capacity. Distinct from clock symplectic form.\\
\(\eta_{\rm fund},r_\pm,[a]_+,R_{\rm fund}^{\min},N_{\rm fund},d_{\rm fund}\) &
Unavailable resource fraction, nonnegative supplements, positive part, minimum total supplement, chosen field account and token cost. Not measured energy or physical time.\\
\(\Pi_{\rm pkt,\pm},\mathcal V_{\rm pkt},\Gamma_{\rm in},\Gamma_{\rm out}\) &
Declared complementary packet projectors, direct-sum isometry and input/output resource matrices.\\
\(D_j^w,\mathscr L_j,w_{\{r,s\}},m_{\rm ev},m_{\rm od},h_{\rm alt}\) &
Inherited four positive channel operators, channel square losses, source edge weights, even/odd signed coefficient sums and alternating coefficient column.\\
\(D_n^{\rm mov},\alpha,\beta\) &
Previously declared clock-conjugate response; local normalized complex coefficients of two tagged comparison maps, not selected probabilities.\\
\(F_\pm^{\rm dyn},a_{\rm hp},b_{\rm hp},A_{\rm hp},B_{\rm hp},C_{\rm hp},K_6\) &
Half-period orthonormal coordinate inclusions, retained six-coordinate halves and symmetric blocks of the fixed weighted response; earlier six-address internal response.\\
\(\mathscr K_{\rm hp}(s),\zeta,\widetilde a_{\rm hp},\widetilde b_{\rm hp}\) &
Finite memory kernel at nonnegative lag, complex Laplace variable and transforms of the chosen full-rim comparison.\\
\(h,y_n,v_n,m_n,E_n\)&Local action step, co-moving coordinate, discrete velocity, midpoint and modified two-level energy in the discrete conservation proof.\\

\(P_8,\mathcal D_8,m_n,\mu_k\)&Equal-exit channel, its eight offsets, endpoint path counts and Fourier eigenvalues.\\
\(V,\mathcal E_8\)&In the entropy proof only, tagged isometry and register-discarding channel; the reservoir potential \(V(a,x)\) has a separate local domain.\\
\(E_s,E_b,S, b_r\)&System and reservoir energies, selected probe vertices and rim coordinate columns in the respective proofs.\\
\(p_r,w_{rs},A,r,J,\rho,\omega\)&Probability law, conductance, reservoir incidence map, extension, axial charge, axial radius and reservoir frequency; local to their respective models.\\
\(\kappa,w_e,M,B\) & Locally in the identification experiment: positive common rate, unknown symmetric edge conductance, stacked design and its selected square minor.\\
\(g,h,\delta\) & Locally in the transport comparison: \(g=\gamma_\Lambda\), positive dimensionless step and first positive eigenvalue of the full weighted response.\\
\end{longtable}
\endgroup

%
\section{Connections, General Fields, Yang--Mills and Hodge Structures}
\label{sec:connection:foundations}
The fixed nonassociative product and previously established typed carriers remain unchanged.
%
\subsection{Typed carriers and admissible transition maps}
\label{sec:connection:carrier}
Retain \(e_{16}^2=e_0\), the unit \(e_0\ne0_V\), the carriers
\(C_{\rm anc},F_{\rm arm},R_{\rm addr}\), and the characters
\(\chi_\pm\) and idempotents \(p_\pm\). The clock \(U\), its three
real slices, the four diagonal sums and four signed channels retain
their established meanings. The raw-zero separations \(5,6\) are
not edges of the admitted distinct-address graph.

\begin{definition}[Typed coefficient transport]
\label{def:connection:transport}
Let \(G_{\rm adm}^{\rm tr}\) be the graph of admitted distinct rim
addresses, with vertices in \(\mathbb Z/12\mathbb Z\). A fibre
\(\mathscr V^{\rm tr}_r\) is a marked copy of \(V_{17}\), or of an
explicitly specified invariant carrier for a restricted model.
A transport is an invertible map
\(\mathsf T_{sr}:\mathscr V^{\rm tr}_r\to\mathscr V^{\rm tr}_s\)
satisfying \(\mathsf T_{rs}=\mathsf T_{sr}^{-1}\).
For transport of the full raw algebra in fixed algebra frames the
additional condition is
\(\mathsf T_{sr}(xy)=\mathsf T_{sr}(x)\mathsf T_{sr}(y)\).
These conditions define a class; they do not select a member.
\end{definition}

\begin{proposition}[Arm transport with fixed anchor and rim]
\label{prop:connection:armgroup}
Within the block class fixing \(C_{\rm anc}\) and \(R_{\rm addr}\)
pointwise and acting by \(Q_{\rm arm}^{\rm tr}\) on \(F_{\rm arm}\),
use the column \(n_{\rm arm}=(1,1,1)^{\mathsf T}\) of the collective
arm. Writing \(Q=Q_{\rm arm}^{\rm tr}\) locally, the complete raw
automorphism condition in this class is
\begin{equation}
 Q^{\mathsf T}Q=I_3,\qquad Qn_{\rm arm}=(\det Q)n_{\rm arm}.
 \label{eq:connection:armgroup}
\end{equation}
The group is isomorphic to \(SO(2)\times C_2\). Both axial rotations
and their negatives are admitted.
\end{proposition}
Derivation:
\hyperref[der:connection:arm:bilinear]{Eq.~\ref*{der:connection:arm:bilinear}};
\hyperref[der:connection:arm:conditions]{Eq.~\ref*{der:connection:arm:conditions}};
\hyperref[der:connection:arm:group]{Eq.~\ref*{der:connection:arm:group}}.

The associative endomorphism envelope of
Section~\ref{FR02_NEW_S012} is a different object from the raw
automorphism group. The mixed left-operator commutators of
Proposition~\ref{FR02_NEW_S012_C0006} must not be presumed to be
isometries of a common nondegenerate ambient metric.
The typed event record of Definition~\ref{def:event:record} is
retained independently of the selected transport maps.

%
\subsection{Directed transport and the address permutation}
\label{sec:connection:directed}
The successor \(U\) fixes the arm--anchor carrier and advances a
rim address. The two-tick raw invariance
(Theorem~\ref{thm:clock:two-tick:raw}) does not make a single tick
a raw automorphism. Coefficient movement alone is insufficient.

\begin{theorem}[Inverse condition for raw anchor edge labels]
\label{thm:connection:edgeinverse}
For an admitted ordered pair \(r,s\), set
\(\ell^{\rm tr}_{rs}=e_{4+r}e_{4+s}\), with addresses reduced
modulo twelve. Its nonzero values belong to the associative
group \(\{\pm e_0,\pm e_{16}\}\). For each of the 24 unordered
even-window edges reversal gives the inverse; for each of the
24 unordered odd-window edges it gives the negative of the inverse:
\begin{equation}
 \ell^{\rm tr}_{sr}\ell^{\rm tr}_{rs}
 =\begin{cases}e_0,&d=2,4,\\-e_0,&d=1,3.\end{cases}
 \label{eq:connection:edgeinverse}
\end{equation}
Here \(d\) is the unsigned circular separation. The 18 remaining
unordered distinct pairs have both products zero. The two unmodified
directed raw labels of every odd-window edge cannot simultaneously
serve as mutually inverse connection labels.
\end{theorem}
Proof:
\hyperref[der:connection:edge:group]{Eq.~\ref*{der:connection:edge:group}};
\hyperref[der:connection:edge:count]{Eq.~\ref*{der:connection:edge:count}};
\hyperref[der:connection:edge:witness]{Eq.~\ref*{der:connection:edge:witness}}.

One may choose an orientation and assign the inverse of its raw
label on reversal, but both original raw labels remain in the
ordered record. The two anchor characters distinguish all four
nonzero anchor labels jointly. The left action of \(e_{16}\) on
\(W_{15}\), in contrast, is the identity; it cannot distinguish
\(e_0\) and \(e_{16}\) on that carrier.

\begin{proposition}[Fixed versus transported weighted response]
\label{prop:connection:weighted}
Use \(D=\Delta_{\rm MSD}\) from
Theorem~\ref{thm:damping:multiscale:source}.
For any fixed-block automorphism of Proposition~\ref{prop:connection:armgroup}
composed with \(U^4\), the rim restriction is \(U^4\).
It does not preserve the source-fixed response:
\begin{equation}
 (U^4DU^{-4}-D)_{0,4}
 =\gamma_\Lambda^{-116}(1-\gamma_\Lambda^4)\ne0,\qquad
 \gamma_\Lambda=\varphi^{1/32}.
 \label{eq:connection:weighted}
\end{equation}
In contrast the family \(U^rDU^{-r}\) is covariant under \(U^4\).
\end{proposition}
Proof:
\hyperref[der:connection:weighted:entry]{Eq.~\ref*{der:connection:weighted:entry}};
\hyperref[der:connection:weighted:family]{Eq.~\ref*{der:connection:weighted:family}}.
The ladder step \(\varphi^{1/16}\) and the response weight base
\(\gamma_\Lambda\) remain distinct. Covariance of a family does
not imply invariance of its fixed member.

%
\subsection{Closed paths, holonomy and change of frame}
\label{sec:connection:holonomy}
For a path \(\gamma=(r_0,\ldots,r_m)\), compose the transport
maps in the order in which they act. If \(r_m=r_0\), denote the
result by \(\mathsf H^{\rm tr}_\gamma\).
Theorem~\ref{thm:geometry:loops:holonomy} owns the separate
classification of group-valued even-window anchor loops.

\begin{theorem}[Holonomy is not selected by the rim permutation]
\label{thm:connection:nonunique}
Let \(P_{\rm arm}^{\rm tr}\) cyclically permute the three arms,
and let \(B_{\rm arm}^{\rm tr}=2n_{\rm arm}n_{\rm arm}^{\mathsf T}/3-I_3\).
Write hats for their extensions by identity on the anchor and rim.
Both \(\widehat P_{\rm arm}^{\rm tr}U^4\) and
\(\widehat B_{\rm arm}^{\rm tr}U^4\) are raw automorphisms advancing
a marked address by four. Their returns on the three-arrow
closed address path satisfy
\begin{equation}
 (\widehat P_{\rm arm}^{\rm tr}U^4)^3=I_{17},\qquad
 (\widehat B_{\rm arm}^{\rm tr}U^4)^3=\widehat B_{\rm arm}^{\rm tr}\ne I_{17}.
 \label{eq:connection:nonunique}
\end{equation}
The arm-block traces are respectively \(3,-1\).
If the additional label condition \(Q_{\rm arm}^{\rm tr}e_1=e_2\)
is imposed in the fixed-block class, it selects the cyclic arm
permutation uniquely within that class, not the condition itself.
\end{theorem}
Derivation:
\hyperref[der:connection:holonomy:two]{Eq.~\ref*{der:connection:holonomy:two}};
\hyperref[der:connection:holonomy:trace]{Eq.~\ref*{der:connection:holonomy:trace}};
\hyperref[der:connection:holonomy:selection]{Eq.~\ref*{der:connection:holonomy:selection}}.

\begin{proposition}[Frame conjugation of a closed transport]
\label{prop:connection:frame}
For invertible changes of fibre frame \(\mathsf G_r^{\rm tr}\),
let \(\mathsf T'_{sr}=\mathsf G_s^{\rm tr}\mathsf T_{sr}
(\mathsf G_r^{\rm tr})^{-1}\). Then
\begin{equation}
 \mathsf H_\gamma^{\rm tr\,\prime}=
 \mathsf G_{r_0}^{\rm tr}\mathsf H_\gamma^{\rm tr}
 (\mathsf G_{r_0}^{\rm tr})^{-1},\qquad
 \operatorname{tr}\mathsf H_\gamma^{\rm tr\,\prime}=
 \operatorname{tr}\mathsf H_\gamma^{\rm tr}.
 \label{eq:connection:frame}
\end{equation}
A family \(\mathsf T_{sr}=\mathsf G_s^{\rm tr}
(\mathsf G_r^{\rm tr})^{-1}\) has identity closed returns.
Arbitrary linear frame changes are coordinate changes;
raw products must also be transformed if the frames are not
raw automorphisms.
\end{proposition}
Proof:
\hyperref[der:connection:holonomy:frame]{Eq.~\ref*{der:connection:holonomy:frame}};
\hyperref[der:connection:holonomy:flat]{Eq.~\ref*{der:connection:holonomy:flat}}.

\begin{equationcard}
\phantomsection\label{card:connection:wilson}
\textbf{Wilson-loop trace (finite transport form)}\par
The trace of a closed ordered return is invariant under changes
of fibre frame at its base. Equation~\ref{eq:connection:frame}
is the standard conjugacy identity on the declared finite
transport; it supplies no quantum expectation or field action.
\par\smallskip\noindent
\textit{Statement: }\hyperref[prop:connection:frame]{frame conjugation}.
\textit{Derivation: }\hyperref[der:connection:holonomy:frame]{Eq.~\ref*{der:connection:holonomy:frame}}.
\end{equationcard}
A return of an address is not a return of the unwrapped
historical record. No rule of occurrence follows from its trace.

%
\subsection{Ordered associator and the transport obstruction}
\label{sec:connection:associator}
The algebraic curvature tensor of
Theorem~\ref{thm:geometry:curvature:algebraic} and the even-window
loop classification of Theorem~\ref{thm:geometry:loops:holonomy}
retain their separate proofs. Neither is identified with the
curvature of a chosen family of transport maps.

\begin{proposition}[The source seam as a directed boundary reading]
\label{prop:connection:seamboundary}
Let \(b_r^{\rm tr}\) denote the marked vertex generator at address
\(r\), and define \(\iota_{\rm tr}(b_r^{\rm tr})=e_{4+r}\).
Set \(\partial^{\rm tr}_1[a,b]=b_b^{\rm tr}-b_a^{\rm tr}\)
for oriented edges. The exact raw seam identity gives
\begin{equation}
 \operatorname{As}_\mu(e_{4+[r-2]_{12}},e_{4+r},
 e_{4+[r+2]_{12}})
 =\iota_{\rm tr}\partial^{\rm tr}_1[r-2,r+2]\ne0_V .
 \label{eq:connection:seamboundary}
\end{equation}
It is an equality of coefficient readings of an oriented edge,
not an inferred face or a torsion tensor.
\end{proposition}
Proof:
\hyperref[der:connection:seam:boundary]{Eq.~\ref*{der:connection:seam:boundary}}.

The entire operator \(\mathcal A=U^2-U^{-2}\), its rank-eight
image, rank-four diagonal kernel \(\operatorname{im}\Pi_3\)
and three slice ranks \(2,2,4\) have their proofs in
Theorems~\ref{thm:clock:25:kernel} and~\ref{thm:clock:25:slices}.
Its normalized complex structure on \(K_D\) is distinct from
that on \(N_-\). In particular a vanishing sum in the diagonal
kernel does not imply that each local seam vanishes. The
weighted diagonal response and the mixed operator links retain
their own carriers and ordered records.

The first return in Theorem~\ref{thm:connection:nonunique}
is the identity on the full fibre. For the same address model the
raw seam is nonzero on each marked triple. Thus its nonzero
coefficient reading is not equivalent to nonidentity transport
holonomy. An identification with a connection curvature or
torsion requires a separate typed map and identity.

%
\subsection{The admitted chain graph and the discrete derivative}
\label{sec:connection:chains}
Choose one orientation for each of the 48 admitted unordered
edges in \(G_{\rm adm}^{\rm tr}\). The graph chain groups
\(C_k^{\rm tr}\) over \(\mathbb R\) have dimensions 12 and 48 in
degrees zero and one. Use the oriented boundary
\(\partial^{\rm tr}_1\); its transpose in the dual marked bases
is the scalar cochain difference \(d_{\rm tr}^0\).

\begin{proposition}[Graph homology and optional seam faces]
\label{prop:connection:graph}
The connected graph has \(\operatorname{rank}\partial^{\rm tr}_1=11\).
Before a face choice, it has no degree-two chains.
If one explicitly attaches exactly the twelve seam triangles
\([r-2,r,r+2]\), the additional boundary \(\partial^{\rm tr}_2\)
has rank 12 and
\(\partial^{\rm tr}_1\partial^{\rm tr}_2=0\).
The Betti triples of these two different models are
\begin{equation}
 (\beta_0^{\rm tr},\beta_1^{\rm tr},\beta_2^{\rm tr})
 =(1,37,0),\qquad (1,25,0),
 \label{eq:connection:graph}
\end{equation}
respectively. The second is conditional on the face attachment;
neither is a computation of native hexagonal-cell homology.
\end{proposition}
Derivation:
\hyperref[der:connection:chain:incidence]{Eq.~\ref*{der:connection:chain:incidence}};
\hyperref[der:connection:chain:seams]{Eq.~\ref*{der:connection:chain:seams}};
\hyperref[der:connection:chain:betti]{Eq.~\ref*{der:connection:chain:betti}}.

\begin{theorem}[Flatness obstruction to a twisted cochain complex]
\label{thm:connection:twist}
On a declared oriented triangle \(a\to b\to c\to a\),
let \(g_{uv}^{\rm tr}\) be invertible scalar transports,
written \(g_{uv}\) locally. For a vertex cochain \(f\)
and terminal-fibre edge cochain \(z\), define
\[
 (d_{\rm tr,g}^0 f)_{uv}=f(v)-g_{uv}f(u),\qquad
 (d_{\rm tr,g}^1z)_{abc}=z_{ca}+g_{ca}z_{bc}+g_{ca}g_{bc}z_{ab}.
\]
Then
\begin{equation}
 (d_{\rm tr,g}^1d_{\rm tr,g}^0f)_{abc}
 =(1-g_{ca}g_{bc}g_{ab})f(a).
 \label{eq:connection:twist}
\end{equation}
On the even-window triangle of addresses \(1,3,5\), use the
negative anchor character of the raw labels as the scalar
transport. The return is \(-1\) and the composite is \(2f(1)\).
Hence the twisted operators on this attached triangle do not
form a cochain complex.
\end{theorem}
Proof:
\hyperref[der:connection:chain:twist]{Eq.~\ref*{der:connection:chain:twist}};
\hyperref[der:connection:chain:reject]{Eq.~\ref*{der:connection:chain:reject}}.

\begin{equationcard}
\phantomsection\label{card:connection:covariant-square}
\textbf{Square of a covariant derivative (discrete analogue)}\par
Equation~\ref{eq:connection:twist} measures the failure of the
ordered triangular return to be identity in the specified
terminal-fibre convention. This conditional finite analogue is
not an identification with a smooth curvature two-form.
\par\smallskip\noindent
\textit{Statement: }\hyperref[thm:connection:twist]{twisted difference}.
\textit{Derivation: }
\hyperref[der:connection:chain:twist]{Eq.~\ref*{der:connection:chain:twist}};
\hyperref[der:connection:chain:reject]{Eq.~\ref*{der:connection:chain:reject}}.
\end{equationcard}

\begin{figure}[htbp]
\centering
%
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small}]
\node[draw,circle] (a) at (0,0) {$1$};
\node[draw,circle] (b) at (4,0) {$3$};
\node[draw,circle] (c) at (2,2.4) {$5$};
\draw[->,thick] (a) -- node[below] {$+1$} (b);
\draw[->,thick] (b) -- node[above right] {$+1$} (c);
\draw[->,thick,dashed] (c) -- node[above left] {$-1$} (a);
\node at (2,.8) {$g_{ca}g_{bc}g_{ab}=-1$};
\end{tikzpicture}

\caption{An admitted even-window loop at marked rim addresses.
The negative anchor character of its three ordered raw labels
gives return \(-1\). The drawing specifies the loop and not
a fundamental triangular cell.}
\label{fig:connection:twisted-triangle}
\end{figure}
Ordinary scalar cochains and nonflat twisted differences are
therefore not interchangeable. The binary support alone does
not authorize a flag completion, filled triangles or a
geometric Hodge star.

%
\subsection{Face selection and separation of hexagonal carriers}
\label{sec:connection:faces}

Retain \(e_{16}^2=e_0\), the admitted windows \(1,\ldots,4\),
the raw-zero windows \(5,6\), and the ordered seam of
Eq.~\ref{eq:connection:seamboundary}. The optional seam faces of
Proposition~\ref{prop:connection:graph} are not fundamental
hexagonal cells. In the separately declared first-crown model
one central hexagon and six surrounding hexagons share sides
and vertices. This is a combinatorial realization of the
specified cell pattern, not a derived physical solder from
rim addresses to faces.
\begin{theorem}[First-crown chain models]
\label{thm:connection:hex}
For consistent orientations of the seven hexagons, the filled
crown has
\begin{equation}
 (f_0,f_1,f_2)=(24,30,7),\quad
 (\operatorname{rank}\partial_1^{\rm tr},
 \operatorname{rank}\partial_2^{\rm tr})=(23,7).
 \label{eq:connection:hex}
\end{equation}
Its Betti triple is \((1,0,0)\); the unfilled skeleton has
\((1,7,0)\); the outer boundary graph has \((1,1,0)\).
The centre-adjacency graph has seven vertices, twelve edges
and cycle rank six. These are different models.
\end{theorem}
\begin{proposition}[Automatic simplicial completion is not selected]
\label{prop:connection:flag}
The declared clique completion of the admitted address graph
has counts \((12,48,76,48,12)\), adding 64 triangles to the
twelve optional seam faces, as well as 48 tetrahedra and
12 four-simplices. Its second real Betti number is three,
rather than zero in the optional seam model. The binary
support is identical in both constructions; hence it does
not by itself select the extra faces.
\end{proposition}

\noindent\textit{Derivation: }\hyperref[der:connection:hex:counts]{Eq.~\ref*{der:connection:hex:counts}}; \hyperref[der:connection:hex:rank]{Eq.~\ref*{der:connection:hex:rank}}; \hyperref[der:connection:hex:betti]{Eq.~\ref*{der:connection:hex:betti}}; \hyperref[der:connection:faces:flag]{Eq.~\ref*{der:connection:faces:flag}}; \hyperref[der:connection:faces:reject]{Eq.~\ref*{der:connection:faces:reject}}.
\begin{figure}[htbp]
\centering%
\begin{tikzpicture}[scale=.83]
\foreach \x/\y in {0/0,2/0,1/1.73205,-1/1.73205,-2/0,-1/-1.73205,1/-1.73205}{
\begin{scope}[shift={(\x,\y)}]
\draw[thick,fill=gray!7] (30:1.1547)--(90:1.1547)--(150:1.1547)--(210:1.1547)--(270:1.1547)--(330:1.1547)--cycle;
\end{scope}}
\node at (0,0) {$0$};
\foreach \x/\y/\n in {2/0/1,1/1.73205/2,-1/1.73205/3,-2/0/4,-1/-1.73205/5,1/-1.73205/6}{\node at (\x,\y) {$\n$};}
\end{tikzpicture}

\caption{Seven selected hexagonal faces in the first crown.
Internal sides cancel in their oriented sum; eighteen outer
sides remain. This drawing does not identify rim addresses
with hexagonal faces.}
\label{fig:connection:hex}
\end{figure}
Cell ancestry and the unwrapped transition record are kept
separate; neither is replaced by this chain model.

%
\subsection{Degreewise products and the metric adjoint}
\label{sec:connection:adjoints}

On each declared ordinary real chain complex let \(C_{\rm tr}^k\)
be the dual chain space and \(d_{\rm tr}^k\) the transpose of
\(\partial_{k+1}^{\rm tr}\). The twisted nonflat operators of
Theorem~\ref{thm:connection:twist} are not substituted here.
\begin{theorem}[Metric adjoint]
\label{thm:connection:adjoint}
With selected positive definite symmetric matrices \(M_k^{\rm H}\)
for the degreewise products, the unique adjoint is
\begin{equation}
 \delta_{\rm tr}^{k+1}=(M_k^{\rm H})^{-1}
 (d_{\rm tr}^k)^{\mathsf T}M_{k+1}^{\rm H},\qquad
 \delta_{\rm tr}^{k}\delta_{\rm tr}^{k+1}=0 .
 \label{eq:connection:adjoint}
\end{equation}
\end{theorem}
\begin{theorem}[Source-weighted degree-zero Hodge Laplacian]
\label{thm:connection:r05hodge}
On the admitted address graph choose \(M_0^{\rm H}=I_{12}\)
and \(M_1^{\rm H}\) diagonal with the source-fixed positive
\(m_{d,s}\) from Definition~\ref{def:damping:source:weight},
aligned to its edges. With \(B_{\rm tr}=\partial_1^{\rm tr}\),
\begin{equation}
 \boxed{\delta_{\rm tr}^{1}d_{\rm tr}^{0}
 =B_{\rm tr}M_1^{\rm H}B_{\rm tr}^{\mathsf T}
 =D=\Delta_{\rm MSD}.}
 \label{eq:connection:r05hodge}
\end{equation}
The identity uses all 192 signed contributions and is
independent of the chosen edge orientations. Its uniform
kernel and rank eleven are owned by
Theorem~\ref{thm:damping:multiscale:source}. This establishes
a typed Hodge reading of the fixed response, not a new
damping law or a metric on faces.
\end{theorem}

\noindent\textit{Derivation: }\hyperref[der:connection:adjoint:pairing]{Eq.~\ref*{der:connection:adjoint:pairing}}; \hyperref[der:connection:adjoint:square]{Eq.~\ref*{der:connection:adjoint:square}}; \hyperref[der:connection:adjoint:r05]{Eq.~\ref*{der:connection:adjoint:r05}}; \hyperref[der:connection:adjoint:orientation]{Eq.~\ref*{der:connection:adjoint:orientation}}.
The two anchor characters, four ordered channels, diagonal
sums and three clock slices remain in their original carriers.
The face metric is not determined by this degree-zero identity.

%
\subsection{Finite Hodge decomposition on the declared complexes}
\label{sec:connection:finitehodge}

Use the ordinary finite cochain complex and positive degreewise
products of Theorem~\ref{thm:connection:adjoint}; absent degrees
are zero spaces.
\begin{theorem}[Finite Hodge decomposition]
\label{thm:connection:hodge}
Define
\[
 \Delta_{\rm H}^{(k)}=d_{\rm tr}^{k-1}\delta_{\rm tr}^k+
 \delta_{\rm tr}^{k+1}d_{\rm tr}^k,\qquad
 \mathcal H_{\rm tr}^k=\ker\Delta_{\rm H}^{(k)}.
\]
Then
\begin{equation}
 C_{\rm tr}^k=\operatorname{im}d_{\rm tr}^{k-1}
 \oplus^\perp\mathcal H_{\rm tr}^k
 \oplus^\perp\operatorname{im}\delta_{\rm tr}^{k+1}.
 \label{eq:connection:hodge}
\end{equation}
Each cohomology class has exactly one harmonic representative
for the chosen products and \(\dim\mathcal H_{\rm tr}^k=\beta_k^{\rm tr}\).
\end{theorem}
\begin{corollary}[Harmonic dimensions with or without faces]
\label{cor:connection:hodge:models}
The admitted graph, optional seam complex, even-only optional
seam complex and filled hexagonal crown have harmonic dimensions
\((1,37,0),(1,25,0),(2,2,0),(1,0,0)\), respectively.
Positive weights change the metric representatives but not these
dimensions.
\end{corollary}
\begin{proposition}[Hodge--de Rham operator]
\label{prop:connection:hodge:dirac}
On the full graded sum, \(\mathscr D_{\rm H}=d_{\rm tr}+\delta_{\rm tr}\)
satisfies \(\mathscr D_{\rm H}^{\,2}=\bigoplus_k\Delta_{\rm H}^{(k)}\).
\end{proposition}

\noindent\textit{Derivation: }\hyperref[der:connection:hodge:energy]{Eq.~\ref*{der:connection:hodge:energy}}; \hyperref[der:connection:hodge:orthogonal]{Eq.~\ref*{der:connection:hodge:orthogonal}}; \hyperref[der:connection:hodge:class]{Eq.~\ref*{der:connection:hodge:class}}; \hyperref[der:connection:hodge:dimensions]{Eq.~\ref*{der:connection:hodge:dimensions}}; \hyperref[der:connection:hodge:dirac]{Eq.~\ref*{der:connection:hodge:dirac}}.
\begin{equationcard}
\phantomsection\label{card:connection:hodge}
\textbf{Finite Hodge decomposition and harmonic representatives.}\par
Eq.~\ref{eq:connection:hodge} holds for a declared finite real
complex with positive products, not for every nonflat connection.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:hodge:energy]{Eq.~\ref*{der:connection:hodge:energy}}; \hyperref[der:connection:hodge:orthogonal]{Eq.~\ref*{der:connection:hodge:orthogonal}}; \hyperref[der:connection:hodge:class]{Eq.~\ref*{der:connection:hodge:class}}.
\end{equationcard}
\begin{equationcard}
\phantomsection\label{card:connection:hodge:dirac}
\textbf{Hodge--de Rham square.}\par
The graded operator square is the Laplacian on the specified
complex. Its zero modes are harmonic cochains, not derived
massless particles.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:hodge:dirac]{Eq.~\ref*{der:connection:hodge:dirac}}.
\end{equationcard}
The positive proof cannot be applied unchanged to an indefinite
pairing or to the nonflat twisted differences of
Theorem~\ref{thm:connection:twist}.

%
\subsection{Exterior Hodge star: dimension, signature and orientation}
\label{sec:connection:star}

The arm--anchor carrier \(W_{\rm sig}^{\rm alg}\) has the
previously derived scalar signature \((1,3)\). Its exterior-square
comparison with \(N_-\) is owned by
Theorem~\ref{thm:relativity:triads}; the full address chain
carrier is distinct.
\begin{theorem}[Square of the exterior Hodge star]
\label{thm:connection:star}
On an oriented real \(n\)-space with nondegenerate symmetric
metric of negative index \(q\), let \(\star_{\rm tr}\) be
defined by the exterior determinant pairing and the oriented
unit volume. In degree \(k\),
\begin{equation}
 \star_{\rm tr}^2=(-1)^{k(n-k)+q}I .
 \label{eq:connection:star}
\end{equation}
Reversal of orientation negates the star, not its square.
In dimension four and degree two, the Lorentzian square is
\(-I_6\) and the positive-metric square is \(I_6\).
\end{theorem}
\begin{proposition}[Same-chain star obstruction]
\label{prop:connection:star:chain}
An invertible degree-reversing star on one \(n\)-dimensional
chain model requires equal dimensions in complementary degrees.
This fails for the address graph (12 versus 48), and the
filled hexagonal crown (24 versus 7 in degrees zero and two).
A dual complex or another explicit carrier is necessary for
such a duality. The finite Hodge Laplacian itself needs no star.
\end{proposition}

\noindent\textit{Derivation: }\hyperref[der:connection:star:basis]{Eq.~\ref*{der:connection:star:basis}}; \hyperref[der:connection:star:square]{Eq.~\ref*{der:connection:star:square}}; \hyperref[der:connection:star:signature]{Eq.~\ref*{der:connection:star:signature}}; \hyperref[der:connection:star:chain]{Eq.~\ref*{der:connection:star:chain}}.
\begin{equationcard}
\phantomsection\label{card:connection:star}
\textbf{Signature-dependent Hodge-star square.}\par
Eq.~\ref{eq:connection:star} follows from the declared
nondegenerate metric and orientation; it is not a star
on the unmodified graph chains.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:star:basis]{Eq.~\ref*{der:connection:star:basis}}; \hyperref[der:connection:star:square]{Eq.~\ref*{der:connection:star:square}}; \hyperref[der:connection:star:signature]{Eq.~\ref*{der:connection:star:signature}}.
\end{equationcard}
The existing bijection \(T_{\rm pair}\) intertwines
\(J=U^3|_{N_-}\) with the degree-two star for its specified
signed comparison (Eq.~\ref{der:relativity:triads:star}).
No further projection or assertion of a spacetime geometry
is needed. The two anchor idempotents are not star eigenspaces.

%
\subsection{Gauge covariance and the minimal projector connection}
\label{sec:connection:gauge}

The finite edge-frame law is Eq.~\ref{eq:connection:frame}.
For a differential comparison declare a smooth parameter
manifold \(\mathscr M_{\rm tr}\), a Hermitian rank-three bundle
and local frames. Its fibre may be identified by a specified
unitary chart with the complex carrier \(N_-\); its base is
not selected by raw adjacency.
\begin{proposition}[Local gauge transformation]
\label{prop:connection:gauge}
For a connection \(\nabla_{\rm tr}=d+\mathsf A_{\rm tr}\)
and section transformation \(s'=\mathsf G^{\rm tr}s\),
covariance holds precisely when
\begin{equation}
 \mathsf A'_{\rm tr}=\mathsf G^{\rm tr}\mathsf A_{\rm tr}
 (\mathsf G^{\rm tr})^{-1}-
 (d\mathsf G^{\rm tr})(\mathsf G^{\rm tr})^{-1}.
 \label{eq:connection:gauge}
\end{equation}
Unitary frame changes preserve skew-Hermiticity of the
connection form.
\end{proposition}
\begin{theorem}[Minimal connection on a selected projector orbit]
\label{thm:connection:projector}
The diagonal projector \(P_{\rm ax}^{\rm tr}=\Pi_3|_{N_-}\)
has complex rank one, using the earlier three-slice ranks.
Its \(SU(3)\) orbit is the space of complex lines
\(\mathbb{CP}^2\). Choose this parameter space as base of the
trivial rank-three bundle and let \(P=P_{\rm ax}^{\rm tr}\)
locally denote the varying projector in the fixed unitary
trivialization. The unique skew-Hermitian one-form with
zero diagonal blocks relative to \(P,I-P\) satisfying
\(\nabla_{\rm tr}P=0\) is
\begin{equation}
 \mathsf A_{\rm tr}^{\rm min}=[P,dP].
 \label{eq:connection:projector}
\end{equation}
It is trace-free and minimizes the pointwise Hilbert--Schmidt
norm among the preserving connection forms in that fixed frame.
\end{theorem}

\noindent\textit{Derivation: }\hyperref[der:connection:gauge:transform]{Eq.~\ref*{der:connection:gauge:transform}}; \hyperref[der:connection:gauge:unitary]{Eq.~\ref*{der:connection:gauge:unitary}}; \hyperref[der:connection:projector:orbit]{Eq.~\ref*{der:connection:projector:orbit}}; \hyperref[der:connection:projector:tangent]{Eq.~\ref*{der:connection:projector:tangent}}; \hyperref[der:connection:projector:preserve]{Eq.~\ref*{der:connection:projector:preserve}}; \hyperref[der:connection:projector:minimal]{Eq.~\ref*{der:connection:projector:minimal}}.
\begin{equationcard}
\phantomsection\label{card:connection:gauge}
\textbf{Gauge change of a connection one-form.}\par
Equation~\ref{eq:connection:gauge} is the local covariance law
on a declared bundle with the column convention; it is not
a selection of physical local gauge symmetry from RAW.
\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:gauge:transform]{Eq.~\ref*{der:connection:gauge:transform}}; \hyperref[der:connection:gauge:unitary]{Eq.~\ref*{der:connection:gauge:unitary}}.
\end{equationcard}
The selected orbit is a parameter space, not a physical
spacetime. The fixed-frame minimum is not a gauge-invariant
selection of a physical connection. Curvature and the field
equation require the following separate derivations.

%
\subsection{Curvature and the differential Bianchi identity}
\label{sec:connection:curvature}

Retain \(e_{16}^2=e_0\) and the original typed carriers. The
exterior derivative below belongs to the declared smooth base,
not to the raw nonassociative product. Use the bundle and
column convention of Section~\ref{sec:connection:gauge}.
\begin{theorem}[Curvature, covariance and differential Bianchi]
\label{thm:connection:curvature}
For \(\nabla_{\rm tr}=d+\mathsf A_{\rm tr}\), define
\(\mathsf F_{\rm tr}=d\mathsf A_{\rm tr}+
\mathsf A_{\rm tr}\wedge\mathsf A_{\rm tr}\) and
\(d_{\mathsf A_{\rm tr}}X=dX+\mathsf A_{\rm tr}\wedge X-
(-1)^kX\wedge\mathsf A_{\rm tr}\) on endomorphism-valued
\(k\)-forms. Then
\begin{equation}
 \nabla_{\rm tr}^2s=\mathsf F_{\rm tr}s,\qquad
 \mathsf F_{\rm tr}'=\mathsf G^{\rm tr}\mathsf F_{\rm tr}
 (\mathsf G^{\rm tr})^{-1},\qquad
 d_{\mathsf A_{\rm tr}}\mathsf F_{\rm tr}=0.
 \label{eq:connection:curvature}
\end{equation}
The differential identity differs from the previously
established algebraic curvature identity.
\end{theorem}
\begin{theorem}[Minimal projector curvature]
\label{thm:connection:projector:curvature}
For the selected orbit of Theorem~\ref{thm:connection:projector},
write \(P=P_{\rm ax}^{\rm tr}\), \(Q=I-P\).
The minimal connection satisfies
\begin{equation}
 \mathsf F_{\rm tr}^{\rm min}=dP\wedge dP,\qquad
 [\mathsf F_{\rm tr}^{\rm min},P]=0 .
 \label{eq:connection:projector:curvature}
\end{equation}
At \(P=\operatorname{diag}(1,0,0)\), its value on tangent
columns \(v,w\in\mathbb C^2\) is
\[
 \begin{pmatrix}
 v^\dagger w-w^\dagger v&0\\0&vw^\dagger-wv^\dagger
 \end{pmatrix}.
\]
These values span the four-real-dimensional stabilizer
\(\mathfrak s(\mathfrak u(1)\oplus\mathfrak u(2))\) and
some do not commute. The connection preserves the \(1+2\)
complex splitting, not an irreducible full-\(SU(3)\) field.
\end{theorem}

\par\noindent\textit{Derivation: }\hyperref[der:connection:curvature:square]{Eq.~\ref*{der:connection:curvature:square}}; \hyperref[der:connection:curvature:covariance]{Eq.~\ref*{der:connection:curvature:covariance}}; \hyperref[der:connection:curvature:bianchi]{Eq.~\ref*{der:connection:curvature:bianchi}}; \hyperref[der:connection:curvature:projector]{Eq.~\ref*{der:connection:curvature:projector}}; \hyperref[der:connection:curvature:blocks]{Eq.~\ref*{der:connection:curvature:blocks}}; \hyperref[der:connection:curvature:nonabelian]{Eq.~\ref*{der:connection:curvature:nonabelian}}.
\begin{equationcard}
\phantomsection\label{card:connection:curvature}
\textbf{Curvature and differential Bianchi identity.}\par
Eq.~\ref{eq:connection:curvature} follows on a specified smooth bundle. Eq.~\ref{eq:connection:projector:curvature} is the selected nonflat example.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:curvature:square]{Eq.~\ref*{der:connection:curvature:square}}; \hyperref[der:connection:curvature:covariance]{Eq.~\ref*{der:connection:curvature:covariance}}; \hyperref[der:connection:curvature:bianchi]{Eq.~\ref*{der:connection:curvature:bianchi}}; \hyperref[der:connection:curvature:projector]{Eq.~\ref*{der:connection:curvature:projector}}; \hyperref[der:connection:curvature:blocks]{Eq.~\ref*{der:connection:curvature:blocks}}; \hyperref[der:connection:curvature:nonabelian]{Eq.~\ref*{der:connection:curvature:nonabelian}}.
\end{equationcard}

%
\subsection{Yang--Mills action and its variational equation}
\label{sec:connection:yangmills}

Declare an oriented compact Riemannian parameter manifold
without boundary, or compactly supported interior variations,
and a Hermitian bundle with unitary connection. The positive
trace pairing on skew-Hermitian matrices is \(-\operatorname{tr}(XY)\).
With a chosen positive parameter \(g_{\rm YM,tr}\), define
\begin{equation}
 S_{\rm YM,tr}(\mathsf A_{\rm tr})=
 \frac{1}{2g_{\rm YM,tr}^2}\int
 -\operatorname{tr}(\mathsf F_{\rm tr}\wedge\star_{\rm tr}\mathsf F_{\rm tr}).
 \label{eq:connection:ym:action}
\end{equation}
\begin{theorem}[Stationarity and gauge covariance]
\label{thm:connection:ym}
Under the stated support and metric assumptions the functional
is invariant under unitary gauge changes and its stationarity is
equivalent to
\begin{equation}
 d_{\mathsf A_{\rm tr}}^*\mathsf F_{\rm tr}=0 .
 \label{eq:connection:ym}
\end{equation}
Neither the base metric nor the coupling is selected by RAW.
\end{theorem}
\begin{proposition}[Positive four-dimensional duality bound]
\label{prop:connection:ym:duality}
In real dimension four with positive metric, put
\(\mathsf F_\pm^{\rm tr}=(\mathsf F_{\rm tr}\pm
\star_{\rm tr}\mathsf F_{\rm tr})/2\).
Then
\[
 S_{\rm YM,tr}\geq\frac1{2g_{\rm YM,tr}^2}
 \left|\int-\operatorname{tr}(\mathsf F_{\rm tr}\wedge\mathsf F_{\rm tr})\right|.
\]
Equality occurs exactly for self-dual or anti-self-dual
curvature (including zero), which satisfies the field equation
by Bianchi. The positivity argument is not valid unchanged
for the Lorentzian square \(\star^2=-I\).
\end{proposition}

\par\noindent\textit{Derivation: }\hyperref[der:connection:ym:variation]{Eq.~\ref*{der:connection:ym:variation}}; \hyperref[der:connection:ym:stationarity]{Eq.~\ref*{der:connection:ym:stationarity}}; \hyperref[der:connection:ym:gauge]{Eq.~\ref*{der:connection:ym:gauge}}; \hyperref[der:connection:ym:duality]{Eq.~\ref*{der:connection:ym:duality}}; \hyperref[der:connection:ym:asd]{Eq.~\ref*{der:connection:ym:asd}}.
\begin{equationcard}
\phantomsection\label{card:connection:ym}
\textbf{Yang--Mills action and Euler--Lagrange equation.}\par
The classical stationarity law in Eq.~\ref{eq:connection:ym} follows with the stated positive metric, trace convention and variation support.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:ym:variation]{Eq.~\ref*{der:connection:ym:variation}}; \hyperref[der:connection:ym:stationarity]{Eq.~\ref*{der:connection:ym:stationarity}}; \hyperref[der:connection:ym:gauge]{Eq.~\ref*{der:connection:ym:gauge}}.
\end{equationcard}
\begin{equationcard}
\phantomsection\label{card:connection:ym:duality}
\textbf{Self-dual curvature bound.}\par
The positive four-dimensional bound follows from the star eigenspaces, not from a physical mass scale.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:ym:duality]{Eq.~\ref*{der:connection:ym:duality}}; \hyperref[der:connection:ym:asd]{Eq.~\ref*{der:connection:ym:asd}}.
\end{equationcard}

%
\subsection{Finite and differential comparisons and the primitive source form}
\label{sec:connection:comparison}

The finite ordered return and differential curvature have
different domains. The nonzero ordered seam of
Eq.~\ref{eq:connection:seamboundary} coexists with identity
transport holonomy in the example of Section~\ref{sec:connection:holonomy}.
\begin{proposition}[Conditional infinitesimal comparison]
\label{prop:connection:smallloop}
For a declared smooth connection \(d+\mathsf A_{\rm tr}\)
and positively oriented coordinate square of side \(\epsilon\),
the section transport return based at \(x\) is
\begin{equation}
 \mathsf H_{\partial\square}^{\rm tr}=
 I-\epsilon^2(\mathsf F_{\rm tr})_{ij}(x)+O(\epsilon^3).
 \label{eq:connection:smallloop}
\end{equation}
No lattice refinement or physical face area is thereby selected.
\end{proposition}
\begin{theorem}[Primitive form from the ordered raw reading]
\label{thm:connection:primitive}
Use the unnormalized marked lattice basis
\(f_j^{\rm lat}=e_{4+j}-e_{10+j}\), \(0\leq j<6\), of \(N_-\),
distinct by \(\sqrt2\) from the normalized basis.
Write \(U_-=U|_{N_-}\) and \(B_{ij}^{\rm lat}=
\chi_+(f_i^{\rm lat}f_j^{\rm lat})\).
In the metric obtained by dividing the negative symmetric
part of \(B_+^{\rm lat}\) by two, the alternating matrix of
the K\"ahler form is \(\omega_{\rm tr}=-J\). The alternating
part \(S_+^{\rm lat}\) gives
\begin{equation}
 S_+^{\rm lat}=-4J+2(U_-^{-1}-U_-),\qquad
 \alpha_{\rm tr}=\tfrac12(S_+^{\rm lat}-4\omega_{\rm tr})
 =U_-^{-1}-U_- .
 \label{eq:connection:primitive}
\end{equation}
It has type \((1,1)\), is clock-invariant and primitive.
The associated Hermitian operator obeys
\begin{equation}
 H_\alpha^{\rm tr}=J\alpha_{\rm tr}=U_-^2-U_-^4
 =I-3P_{\rm ax}^{\rm tr},\quad
 (H_\alpha^{\rm tr})^2+H_\alpha^{\rm tr}-2I=0.
 \label{eq:connection:primitive:spectrum}
\end{equation}
Its complex spectrum is \((-2,1,1)\).
\end{theorem}
\begin{proposition}[Selected torus and the clock/type distinction]
\label{prop:connection:torus}
The lattice \(\mathcal L_{\rm tr}^{\rm lat}=\sum_j\mathbb Z f_j^{\rm lat}\)
is preserved by \(J,U_-\). Choosing the quotient and standard
positive principal polarization yields
\(\mathscr T_{\rm tr}\simeq E_{\rm sq}^3\), where
\(E_{\rm sq}=\mathbb C/(\mathbb Z+i\mathbb Z)\).
On the declared products \(E_{\rm sq}^m\), the \((p,p)\)
Hodge space has dimension \(\binom mp^2\), and its rational
classes are generated by products of divisor classes.
On two copies of the selected three-torus in degree four,
225 is the \((2,2)\) dimension, 75 its clock-fixed dimension,
and 10 fixed dimensions lie outside that type.
This is a classical special family, not general Hodge.
\end{proposition}

\par\noindent\textit{Derivation: }\hyperref[der:connection:comparison:loop]{Eq.~\ref*{der:connection:comparison:loop}}; \hyperref[der:connection:comparison:product]{Eq.~\ref*{der:connection:comparison:product}}; \hyperref[der:connection:primitive:raw]{Eq.~\ref*{der:connection:primitive:raw}}; \hyperref[der:connection:primitive:skew]{Eq.~\ref*{der:connection:primitive:skew}}; \hyperref[der:connection:primitive:diagonal]{Eq.~\ref*{der:connection:primitive:diagonal}}; \hyperref[der:connection:primitive:exterior]{Eq.~\ref*{der:connection:primitive:exterior}}; \hyperref[der:connection:torus:quotient]{Eq.~\ref*{der:connection:torus:quotient}}; \hyperref[der:connection:torus:divisors]{Eq.~\ref*{der:connection:torus:divisors}}; \hyperref[der:connection:torus:clocktype]{Eq.~\ref*{der:connection:torus:clocktype}}.
\begin{equationcard}
\phantomsection\label{card:connection:primitive}
\textbf{Primitive (1,1) form and Hermitian trace condition.}\par
Equations~\ref{eq:connection:primitive} and~\ref{eq:connection:primitive:spectrum} link the ordered source and diagonal projector under the stated normalization.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:primitive:raw]{Eq.~\ref*{der:connection:primitive:raw}}; \hyperref[der:connection:primitive:skew]{Eq.~\ref*{der:connection:primitive:skew}}; \hyperref[der:connection:primitive:diagonal]{Eq.~\ref*{der:connection:primitive:diagonal}}; \hyperref[der:connection:primitive:exterior]{Eq.~\ref*{der:connection:primitive:exterior}}.
\end{equationcard}

%
\subsection{Conditional classical solutions on two declared geometric carriers}
\label{sec:connection:solutions}

\begin{theorem}[Projector orbit Yang--Mills solution]
\label{thm:connection:cp2ym}
On the chosen \(\mathbb{CP}^2\) orbit use the minimal connection
of Theorem~\ref{thm:connection:projector:curvature}.
Choose the invariant Fubini--Study metric normalized by
\(g(v,w)=\operatorname{Re}(v^\dagger w)\) and
\(\omega_{\rm CP,tr}(v,w)=\operatorname{Im}(v^\dagger w)\)
at the reference point. Then
\begin{equation}
 \Lambda_{\omega_{\rm CP,tr}}\mathsf F_{\rm tr}^{\rm min}=4iP-2iQ,\qquad
 d_{\mathsf A_{\rm tr}^{\rm min}}^*\mathsf F_{\rm tr}^{\rm min}=0 .
 \label{eq:connection:cp2ym}
\end{equation}
Its trace-free complementary projective curvature is nonzero
and anti-self-dual. With the action convention in
Eq.~\ref{eq:connection:ym:action}, the full action is
\(6\pi^2/g_{\rm YM,tr}^2\). This is a noncommuting but reducible
connection on a parameter manifold.
\end{theorem}
\begin{theorem}[Diagonal Hermitian--Yang--Mills solution on the selected torus]
\label{thm:connection:torusym}
On \(\mathscr T_{\rm tr}\) the integral \((1,1)\) form
\(\alpha_{\rm tr}\) supplies a line bundle \(\mathscr L_{\rm tr}\)
by the classical line-bundle construction, with
\(c_1=[\alpha_{\rm tr}]\) and constant Chern curvature.
Choose \(\mathscr E_{\rm tr}=\mathscr L_{\rm tr}\oplus
\mathscr L_{\rm tr}\oplus\mathscr L_{\rm tr}^{-2}\) and
\(H_{\rm tr}^{\rm diag}=\operatorname{diag}(1,1,-2)\).
Then \(F_{\rm tor,tr}=-2\pi i H_{\rm tr}^{\rm diag}\alpha_{\rm tr}\)
has zero \((0,2)\) part, zero K\"ahler contraction and
satisfies the classical Yang--Mills equation. Its determinant
line is trivial. With the complex orientation and unit volume,
\begin{equation}
 S_{\rm YM,tr}=\frac{72\pi^2}{g_{\rm YM,tr}^2},\qquad
 \int_{\mathscr T_{\rm tr}}c_2\wedge\omega_{\rm tr}=18,\qquad
 \int_{\mathscr T_{\rm tr}}c_3=24 .
 \label{eq:connection:torusym}
\end{equation}
The three coordinate two-complex-dimensional subtori have
anti-self-dual restrictions with second Chern number six.
They are geometric choices, not the three real clock slices.
The torus curvature values commute.
\end{theorem}

\par\noindent\textit{Derivation: }\hyperref[der:connection:solutions:cp2:type]{Eq.~\ref*{der:connection:solutions:cp2:type}}; \hyperref[der:connection:solutions:cp2:hodge]{Eq.~\ref*{der:connection:solutions:cp2:hodge}}; \hyperref[der:connection:solutions:cp2:ym]{Eq.~\ref*{der:connection:solutions:cp2:ym}}; \hyperref[der:connection:solutions:cp2:asd]{Eq.~\ref*{der:connection:solutions:cp2:asd}}; \hyperref[der:connection:solutions:cp2:action]{Eq.~\ref*{der:connection:solutions:cp2:action}}; \hyperref[der:connection:solutions:torus:existence]{Eq.~\ref*{der:connection:solutions:torus:existence}}; \hyperref[der:connection:solutions:torus:chern]{Eq.~\ref*{der:connection:solutions:torus:chern}}; \hyperref[der:connection:solutions:torus:numbers]{Eq.~\ref*{der:connection:solutions:torus:numbers}}; \hyperref[der:connection:solutions:torus:slices]{Eq.~\ref*{der:connection:solutions:torus:slices}}.
\begin{equationcard}
\phantomsection\label{card:connection:solutions:chern}
\textbf{Whitney product and Chern curvature.}\par
The selected integral source form and classical line-bundle construction give the characteristic numbers in Eq.~\ref{eq:connection:torusym}.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:solutions:torus:existence]{Eq.~\ref*{der:connection:solutions:torus:existence}}; \hyperref[der:connection:solutions:torus:chern]{Eq.~\ref*{der:connection:solutions:torus:chern}}; \hyperref[der:connection:solutions:torus:numbers]{Eq.~\ref*{der:connection:solutions:torus:numbers}}; \hyperref[der:connection:solutions:torus:slices]{Eq.~\ref*{der:connection:solutions:torus:slices}}.
\end{equationcard}

%
\subsection{Compatibility obstructions and exact scientific scope}
\label{sec:connection:closure}

The retained raw record includes both anchor idempotents,
the arms, four diagonal sums, four signed channels, three
clock slices, ladder and fixed weighted response.
\begin{theorem}[Source-generated Lie algebra and joint-preservation obstruction]
\label{thm:connection:source:su3}
Let \(Z_-\) have the six marked lattice basis columns
\(f_j^{\rm lat}\) in the rim, so \(Z_-^{\mathsf T}Z_-=2I_6\).
From the full source-fixed response \(D\), define its block
\(D_-^{\rm tr}=Z_-^{\mathsf T}DZ_-/2\) and its complex-linear
part \(C_{\rm tr}^{\Lambda}=(D_-^{\rm tr}-JD_-^{\rm tr}J)/2\).
This is a block of the retained full record, not an assumption
of invariant restriction. Put
\[
 X_{\rm tr}=JH_\alpha^{\rm tr},\qquad
 Y_{\rm tr}=J(C_{\rm tr}^{\Lambda}
 -\operatorname{tr}_{\mathbb R}(C_{\rm tr}^{\Lambda})I_6/6).
\]
Their exact real Lie algebra has
\begin{equation}
 \operatorname{Lie}_{\mathbb R}(X_{\rm tr},Y_{\rm tr})
 \simeq\mathfrak{su}(3),\qquad\dim_{\mathbb R}=8 .
 \label{eq:connection:source:su3}
\end{equation}
A declared \(SU(3)\) connection requiring both
\(H_\alpha^{\rm tr}\) and \(C_{\rm tr}^{\Lambda}\) to be parallel
as endomorphism fields has zero curvature on each connected component where the pair is the specified source pair at one reference point. This conditional
obstruction does not apply to every connection.
\end{theorem}
\begin{theorem}[Global complementary-line obstruction]
\label{thm:connection:ports}
On the selected \(\mathbb{CP}^2\), the rank-two orthogonal
complement \(Q_{\rm CP,tr}\) of the tautological line in the
trivial three-bundle admits no continuous decomposition into
two complex line bundles, even as an unordered pair of
distinct complementary lines. Local selections or retention
on a richer carrier are not ruled out.
\end{theorem}
\begin{proposition}[Exact extension locus of the rank-one projective map]
\label{prop:connection:projective}
In the independent complex-coordinate projective model
\((a,A,b,B,c,C)\), with
\(q_{\rm tr}^{\rm pr}=aA-bB-cC=0,\ \ell_{\rm tr}^{\rm pr}=Ac-aC=0\),
write \(v_j\) for the coordinate vertices in the chart of
\hyperref[der:connection:projective:arcs]{the appendix}.
The rank-one map extends regularly to the entire smooth locus and to
\(v_5,v_6\). At each of \(v_1,\ldots,v_4\) two algebraic arcs have
distinct projective limits, precluding even a continuous extension on
the original intersection.
\end{proposition}

\par\noindent\textit{Derivation: }\hyperref[der:connection:source:su3:upper]{Eq.~\ref*{der:connection:source:su3:upper}}; \hyperref[der:connection:source:su3:field]{Eq.~\ref*{der:connection:source:su3:field}}; \hyperref[der:connection:source:su3:words]{Eq.~\ref*{der:connection:source:su3:words}}; \hyperref[der:connection:source:su3:minor]{Eq.~\ref*{der:connection:source:su3:minor}}; \hyperref[der:connection:source:su3:flat]{Eq.~\ref*{der:connection:source:su3:flat}}; \hyperref[der:connection:ports:chern]{Eq.~\ref*{der:connection:ports:chern}}; \hyperref[der:connection:ports:obstruction]{Eq.~\ref*{der:connection:ports:obstruction}}; \hyperref[der:connection:projective:det]{Eq.~\ref*{der:connection:projective:det}}; \hyperref[der:connection:projective:extension]{Eq.~\ref*{der:connection:projective:extension}}.
\begin{equationcard}
\phantomsection\label{card:connection:source:su3}
\textbf{Finite Lie closure and centralizer obstruction.}\par
The exact source word rank and analytic upper bound establish Eq.~\ref{eq:connection:source:su3}. Simultaneous preservation gives a scoped flatness obstruction.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:source:su3:upper]{Eq.~\ref*{der:connection:source:su3:upper}}; \hyperref[der:connection:source:su3:field]{Eq.~\ref*{der:connection:source:su3:field}}; \hyperref[der:connection:source:su3:words]{Eq.~\ref*{der:connection:source:su3:words}}; \hyperref[der:connection:source:su3:minor]{Eq.~\ref*{der:connection:source:su3:minor}}; \hyperref[der:connection:source:su3:flat]{Eq.~\ref*{der:connection:source:su3:flat}}.
\end{equationcard}
\begin{equationcard}
\phantomsection\label{card:connection:ports}
\textbf{Whitney-class obstruction to global splitting.}\par
The selected orbit and classical total Chern classes give an impossible discriminant.\par\smallskip\noindent\textit{Derivation: }\hyperref[der:connection:ports:chern]{Eq.~\ref*{der:connection:ports:chern}}; \hyperref[der:connection:ports:obstruction]{Eq.~\ref*{der:connection:ports:obstruction}}.
\end{equationcard}

\begin{figure}[htbp]
\centering\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},block/.style={draw,rounded corners,align=center,text width=36mm,minimum height=10mm}]
\node[block,text width=90mm] (raw) at (0,3.4) {Ordered raw carrier: anchor, arms, rim, diagonal sums};
\node[block] (graph) at (-4.2,1.8) {Address graph\\finite Hodge};
\node[block] (hex) at (0,1.8) {Selected hex crown\\cellular complex};
\node[block] (rim) at (4.2,1.8) {Complex rim carrier\\primitive form};
\node[block] (cp) at (2.1,-.2) {Projector orbit\\noncommuting curvature};
\node[block] (tor) at (6.3,-.2) {Lattice quotient\\commuting curvature};
\draw[->] (raw)--(graph);
\draw[->,dashed] (raw)--(hex);
\draw[->] (raw)--(rim);
\draw[->,dashed] (rim)--(cp);
\draw[->,dashed] (rim)--(tor);
\end{tikzpicture}
}
\caption{Distinct branches from the retained algebraic record.
Dashed arrows require additional choices of cell or geometric
carrier; they do not identify the branches.}
\label{fig:connection:scope}
\end{figure}
\paragraph{Scientific scope.}
The finite transport and Hodge calculations, exterior comparison,
and the two selected classical solutions are separate results.
Neither the finite positive spectrum, the selected torus family,
nor the orbit curvature proves surjectivity of the general
Hodge cycle-class map, a spacetime gauge connection, a unique
occurrence law, a quantum Yang--Mills measure, a positive physical
mass gap, or a derived geometric continuum limit. Additional
typed derivations are required. No information is removed from
the original algebraic record by these local constructions.

\begin{equationcard}
\phantomsection\label{card:connection:segre}
\textbf{Segre rank-one map and removable presentation zeros.}
The ordered factorization determines two projective lines wherever
both matrices have rank one. The eight arc limits identify the exact
exceptional locus on the selected intersection.
\hyperref[der:connection:projective:extension]{Factorization};
\hyperref[der:connection:projective:arcs]{arc table}.
\end{equationcard}

\clearpage
%
\subsection*{Notation for connection and chain carriers}
\label{sec:connection:notation}
\begin{longtable}{p{.29\linewidth}p{.63\linewidth}}
\toprule Symbol & Definition and carrier\\\midrule
\(e_i,e_0,0_V,p_\pm,\chi_\pm\)&Earlier raw basis, unit, additive zero, anchor idempotents and characters.\\
\(V_{17},C_{\rm anc},F_{\rm arm},R_{\rm addr},W_{15}\)&Established coefficient carriers; none is replaced by a graph.\\
\(U,\Pi_3,\mathcal A,K_D,N_-\)&Earlier clock, diagonal average, seam and its complement, half-period-negative rim carrier.\\
\(D=\Delta_{\rm MSD},\varphi,\gamma_\Lambda\)&Earlier fixed weighted response, golden scalar, and positive half-step.\\
\(G_{\rm adm}^{\rm tr},\mathscr V_r^{\rm tr},\mathsf T_{sr}\)&Admitted graph, declared marked fibre and invertible transport (Definition~\ref{def:connection:transport}).\\
\(n_{\rm arm},Q_{\rm arm}^{\rm tr},P_{\rm arm}^{\rm tr},B_{\rm arm}^{\rm tr}\)&Collective arm column, fixed-block map, cyclic permutation and axial half-turn. Hats mean identity extension.\\
\(\ell_{rs}^{\rm tr},d\)&Ordered raw edge value and local unsigned circular separation.\\
\(\gamma,\mathsf H_\gamma^{\rm tr},\mathsf G_r^{\rm tr}\)&Local path, its ordered return and invertible change of fibre frame.\\
\(b_r^{\rm tr},C_k^{\rm tr},\iota_{\rm tr},\partial_k^{\rm tr}\)&Marked chain generator, declared chain space, coefficient reading and oriented boundary.\\
\(d_{\rm tr}^0,\beta_k^{\rm tr}\)&Ordinary scalar difference and real Betti numbers of the declared chain model.\\
\(g_{uv}^{\rm tr},d_{\rm tr,g}^0,d_{\rm tr,g}^1\)&Scalar transport and terminal-fibre twisted differences, not an ordinary cochain complex without flatness.\\
\(a,b,c,r,s,k,m,f,z,Q\)&Local indices, cochains and the explicitly scoped abbreviation \(Q=Q_{\rm arm}^{\rm tr}\).\\
\(C_{\rm tr}^k,d_{\rm tr}^k\)&Dual chain space and ordinary coboundary.\\
\(M_k^{\rm H},\delta_{\rm tr}^{k+1},B_{\rm tr}\)&Positive degreewise Gram matrix, metric adjoint and oriented degree-one boundary.\\
\(\Delta_{\rm H}^{(k)},\mathcal H_{\rm tr}^k,\mathscr D_{\rm H}\)&Hodge Laplacian, harmonic cochain space and finite Hodge--de Rham operator; degree zero in the specified weighted address model equals \(D\).\\
\(\star_{\rm tr}\)&Exterior Hodge star on a declared nondegenerate metric space with orientation.\\
\(\mathscr M_{\rm tr},\nabla_{\rm tr},\mathsf A_{\rm tr}\)&Selected parameter manifold, covariant derivative and local form, not the raw seam \(\mathcal A\).\\
\(P_{\rm ax}^{\rm tr},\mathsf A_{\rm tr}^{\rm min}\)&Rank-one complex diagonal projector or its varying orbit point, and fixed-frame minimal preserving one-form.\\
\(n,q,k,I,I^c,v_I,s_i,Z,K,X\)&Local dimensions, signature index, degree, subsets, wedges, metric signs, orientation-sign matrix, diagonal form and tangent input.\\
\( \mathsf F_{\rm tr},d_{\mathsf A_{\rm tr}},\mathsf F_{\rm tr}^{\rm min}\)&Curvature, induced covariant exterior derivative and minimal-projector curvature.\\
\(S_{\rm YM,tr},g_{\rm YM,tr},\mathsf F_\pm^{\rm tr}\)&Selected positive-metric action, coupling and four-dimensional duality components.\\
\(f_j^{\rm lat},Z_-,U_-\)&Unnormalized lattice basis, rim coefficient embedding and restricted clock.\\
\(B_+^{\rm lat},S_+^{\rm lat},\omega_{\rm tr},\alpha_{\rm tr},H_\alpha^{\rm tr}\)&Ordered lattice readings, alternating part, chosen K\"ahler form, primitive source form and Hermitian operator.\\
\(\mathcal L_{\rm tr}^{\rm lat},\mathscr T_{\rm tr},E_{\rm sq}\)&Selected lattice, torus and square elliptic curve.\\
\(\mathscr L_{\rm tr},\mathscr E_{\rm tr},H_{\rm tr}^{\rm diag},F_{\rm tor,tr}\)&Selected line bundle, direct sum, diagonal spectrum and torus curvature.\\
\(\omega_{\rm CP,tr},L_{\rm CP,tr},Q_{\rm CP,tr},h_{\rm CP,tr}\)&Orbit K\"ahler form, tautological line, complement and dual Chern generator.\\
\(D_-^{\rm tr},C_{\rm tr}^{\Lambda},X_{\rm tr},Y_{\rm tr}\)&Source damping block, complex-linear part and Lie generators; not the full response.\\
\(q_{\rm tr}^{\rm pr},\ell_{\rm tr}^{\rm pr},M,M^\natural\)&Local independent-coordinate projective equations and two-factor presentation.\\
\(P,Q,A,F,v,w,u_j\), \(E_{ij}^{(2)},W_j,\Lambda_\omega\)&Scoped abbreviations for projector/complement, connection/curvature, tangent columns, matrix units, Lie words and K\"ahler contraction; the last is not the ladder.\\
\(x_j,v_j,t,s\)&Proof-local homogeneous coordinates, their vertices, arc parameter and sign in the exceptional-locus classification.\\
\bottomrule
\end{longtable}

\section{Cellular spacetime, gravity and general relativity}
%
\subsection{Primitive cellular data before a spacetime interpretation}
\label{sec:cells:primitive}
The starting relation is \(e_{16}^{2}=e_0\), with \(e_0\ne0_V\). Retain the ordered product, the admissible windows \(1,2,3,4\), the raw-zero windows \(5,6\), the four signed channels and the clock \(U\). A rim address \(r\in\mathbb Z/12\mathbb Z\) labels \(e_{4+[r]_{12}}\); it is neither a spatial point nor a polygon vertex.

\begin{definition}[Selected planar hexagonal cell]
\label{def:cells:hex}
The planar cellular model selects centres on the axial lattice \(\mathbb Z^2\), with neighbour displacements
\begin{equation}
\mathcal D_{\rm hex}=\{(1,0),(0,1),(-1,1),(-1,0),(0,-1),(1,-1)\}.
\label{eq:cells:dirs}
\end{equation}
A fundamental cell \(h_{\rm hex}(q)\) has one centre label \(q\), six distinct cyclically ordered corner vertices, six sides between consecutive corners, and one hexagonal two-face. Cells at neighbour centres share one full side, with opposite induced orientations on that side. Nonadjacent cells do not share a full side. For a finite patch, each side is incident to one or two cells. These conditions define the selected combinatorial realization, not a raw derivation of a spatial length. A triangle of three neighbouring centre labels does not satisfy this definition.
\end{definition}

The three opposite pairs in \(\mathcal D_{\rm hex}\) are compatible with a six-phase orbit \(r,r+2,\ldots,r+10\) of the rim. Compatibility is weaker than identification. No correspondence preserving cell incidence, the full two-parity data, diagonal records, left evaluation trees and weighted response has yet been selected by the algebra. The algebraic square alone does not determine a polygon, a metric, or a physical location. A spatial prism would require an additional axial direction and distinct face data; it is not used in this planar model.

\begin{figure}[htbp]\centering
%
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small}]
\foreach \i in {0,...,5}{\coordinate (v\i) at ({60*\i+30}:1.45);}
\draw[thick,fill=blue!5] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
\foreach \i in {0,...,5}{\fill (v\i) circle(1.6pt);\node at ({60*\i+30}:1.77) {$v_{\i}$};}
\fill (0,0) circle (2pt);\node[below] at (0,0) {$q$ (centre)};
\node at (0,-2.05) {Six corners; six sides; one selected face};
\end{tikzpicture}

\caption{Selected hexagonal cell, with cyclic corners and marked centre. Schematic incidence, not a measured metric. The six-sided definition is the planar cellular selection; the rim labels are deliberately not assigned to corners.}
\label{fig:cells:hex}
\end{figure}
\noindent The explicit realization and its incidence conditions are justified in \hyperref[der:cells:hex]{Appendix~\ref*{der:cells:hex}}.

%
\subsection{Ordered addresses, source seams and local window constraints}
\label{sec:cells:seams}
For \(r\in\mathbb Z/12\mathbb Z\), retain the distinguished ordered triple \(\tau_r^{\rm hex}=(r-2,r,r+2)\). In the address layer its middle entry is the marked source and the other two entries have distinct left and right roles. The three ordered products are
\begin{equation}
\begin{aligned}
 w_{r,1}^{\rm hex}&=e_{4+r}e_{4+[r-2]_{12}},&
 w_{r,2}^{\rm hex}&=e_{4+r}e_{4+[r+2]_{12}},\\
 w_{r,3}^{\rm hex}&=e_{4+[r-2]_{12}}e_{4+[r+2]_{12}}.
\end{aligned}
\label{eq:cells:welds}
\end{equation}
Here and below \(r\) in a basis subscript is represented by its residue in \(\{0,\ldots,11\}\). The distances are \(2,2,4\). The table gives
\begin{equation}
(w_{r,1}^{\rm hex},w_{r,2}^{\rm hex},w_{r,3}^{\rm hex})=
\begin{cases}(e_{16},e_{16},e_0),&r\ \mathrm{even},\\(e_0,e_0,e_{16}),&r\ \mathrm{odd}.\end{cases}
\label{eq:cells:parity}
\end{equation}
Each reversed pair has the same product in these particular windows; its orientation and role are nevertheless different data. The ordered closure defect is \(0_V\) for even \(r\) and \(e_0-e_{16}=2p_-\) for odd \(r\). The source associator reverses sign when the two outer entries are interchanged; see \hyperref[prop:connection:seamboundary]{the directed seam identity in the connection section}. Thus commutativity of these pairs cannot justify removing their order.

\begin{definition}[Admitted source record]
\label{def:cells:record}
A record retains its phase, ordered triple, each directed endpoint pair, its role, both signed raw products, circular window, and the original weighted-edge index. The two bracketed triple readings are retained separately. A record is admitted only if these entries equal the values recomputed at its declared phase; equality of unsigned support or cardinality is insufficient. A spatial adjacency is a separate relation until a map respecting the cell and record types is established.
\end{definition}
There are 36 role-bearing seam occurrences, with 72 forward/reverse raw reads, on 24 distinct unordered even-window edges. The full weighted address graph still has 48 edges and all 192 signed matrix terms, including the odd windows. The seam subset does not replace the weighted response.
\noindent Full derivation and the loss witness: \hyperref[der:cells:welds]{Appendix~\ref*{der:cells:welds}}.
\begin{figure}[htbp]\centering
%
\begin{tikzpicture}[>=stealth, every node/.style={font=\small}]
\node[draw,circle] (a) at (0,1.5) {2};\node[draw,circle] (b) at (-2,0) {0};\node[draw,circle] (c) at (2,0) {4};
\draw[->,thick] (a)--node[above left] {$e_{16}$} (b);\draw[->,thick] (a)--node[above right] {$e_{16}$} (c);
\draw[->,dashed,thick] (b)--node[below] {$e_0$; sibling} (c);
\node[above] at (a.north) {marked source};\node[below left] at (b.south) {left};\node[below right] at (c.south) {right};
\end{tikzpicture}

\caption{Schematic directed address seam at phase \(r=2\), with raw values computed from the ordered table. The dashed joining of the outer labels is a sibling relation, not a fundamental triangular cell.}
\label{fig:cells:seam}
\end{figure}

The two outer-to-middle weights and the relative link play different
roles even in the three-centre adjacency calculation. The exact
relative stiffness and its coupling to the common displacement are
computed in \hyperref[der:cells:weld-form]{the weighted weld form}.

%
\subsection{Layers, exposed sides and cellular counting}
\label{sec:cells:count}
In the selected planar model put \(\rho_{\rm hex}(a,b)=\max(|a|,|b|,|a+b|)\) and retain the centre labels at graph distance \(n\) in the ring \(\rho_{\rm hex}=n\). A site in ring \(n\) retains every immediate predecessor in ring \(n-1\). The six corner sites have one such predecessor; the other sites have two. This directed ancestry graph is distinct from the ordered event record.
\begin{proposition}[Selected ring census]
\label{prop:cells:census}
For \(n\ge1\), the number of new cells \(N_n^{\rm hex}\), incoming joins \(L_n^{\rm hex}\), accumulated cells \(M_n^{\rm hex}\), distinct joins \(J_n^{\rm hex}\), and exposed sides \(B_n^{\rm hex}\) are
\begin{equation}
\begin{aligned}
N_n^{\rm hex}&=6n,& L_n^{\rm hex}&=12n-6,\\
M_n^{\rm hex}&=1+3n(n+1),& J_n^{\rm hex}&=9n^2+3n,\\
B_n^{\rm hex}&=6M_n^{\rm hex}-2J_n^{\rm hex}=12n+6.
\end{aligned}
\label{eq:cells:census}
\end{equation}
The same-ring joins number \(6n\). The full patch has \(6(n+1)^2\) distinct corner vertices and \(9n^2+15n+6\) distinct sides. Its Euler characteristic is one. A shared side is counted once in the skeleton and twice in the sum of the per-cell side counts.
\end{proposition}
If all shortest outward paths are retained, the path count at the \(j\)-th site of a sector of ring \(n\) is \(\binom nj\). Summing once over the six sectors, without double-counting the corners, gives
\begin{equation}
H_n^{\rm hex}=6(2^n-1).
\label{eq:cells:paths}
\end{equation}
Already at \(n=2\), twelve new cells have eighteen distinct shortest histories. Neither the number of paths nor their possibly equal algebraic readouts can be substituted for the number of distinct sites. This count concerns the selected ancestry graph and does not determine the temporal event law.
\noindent Proof: \hyperref[der:cells:census]{Appendix~\ref*{der:cells:census}} and \hyperref[der:cells:paths]{Appendix~\ref*{der:cells:paths}}.

%
\subsection{Face selection and higher incidence}
\label{sec:cells:faces}
The first crown contains seven hexagonal cells and twelve joins. Its corner-side skeleton has 24 vertices, 30 sides and seven selected hexagonal faces; its exterior boundary contains 18 sides. The distinct graph of centres has seven vertices, twelve edges and six bounded triangular regions. Those regions encode three neighbouring hexagons, not new elementary cells. In contrast, the address graph has twelve vertices and 48 admitted unordered edges.

\begin{definition}[Declared seam filling]
\label{def:cells:face}
The ordered source witness at phase \(r\) is \(\tau_r^{\rm hex}\) in Definition~\ref{def:cells:record}. If a two-face is attached on that witness, its oriented boundary is
\begin{equation}
\partial_2^{\rm hex}[r-2,r,r+2]=[r-2,r]+[r,r+2]-[r-2,r+2].
\label{eq:cells:face}
\end{equation}
The edge symbol here is an oriented integer-chain generator; \([b,a]=-[a,b]\), not a reversed raw product. The face retains the phase and record separately from the chain. The exact allowed set in this declared seam filling is the twelve phase triples and no other triples. No three-faces are specified by this declaration.
\end{definition}
The composition \(\partial_1^{\rm hex}\partial_2^{\rm hex}=0\) is the ordinary boundary cancellation; the connection section establishes the corresponding real-chain identity (\hyperref[prop:connection:graph]{admitted chain graph}). A nonzero raw associator is a directed coefficient difference, not evidence of a spatial two-face. The present attachment is therefore conditional, even when its boundary is well-defined.

An additional clique, for example \(\{0,1,2\}\), has three admitted edges but is not one of the twelve distinguished source triples. Replacing a source triangle by it while retaining twelve triangles changes the declared object. In particular, a claim that every clique is a cell face requires an additional face-selection theorem. The selected hexagon faces, centre-graph regions, ordered address seams and optional clique faces cannot be interchanged by a diagram.
\noindent See \hyperref[der:cells:facegate]{Appendix~\ref*{der:cells:facegate}} for the precise witness and the distinction between the orientation of an edge and the order of its raw record.

%
\subsection{Homology of declared address complexes and the Flag comparison}
\label{sec:cells:flag}
Write \(K_{\rm seam}^{\rm hex}\) for the full admitted address graph with the twelve faces of Definition~\ref{def:cells:face} attached, and \(K_{\rm flag}^{\rm hex}\) for its optional clique complex (on the same full graph). Both are auxiliary address complexes, not the selected hexagonal cellular patch. The even-only graph and its twelve-face filling are separate intermediate models.
\begin{proposition}[Nontransfer of degree-two homology]
\label{prop:cells:flag}
The chain counts, boundary ranks and Betti numbers over the rationals are as follows. Zero entries above the top declared dimension are suppressed.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Model & Chain counts & Boundary ranks & Betti numbers\\\midrule
Even graph & 12,24 & 10 & 2,14\\
Even seams & 12,24,12 & 10,12 & 2,2,0\\
Full graph & 12,48 & 11 & 1,37\\
Full seams & 12,48,12 & 11,12 & 1,25,0\\
Flag & 12,48,76,48,12 & 11,37,36,12 & 1,0,3,0,0\\\bottomrule
\end{tabular}
\end{center}
In particular,
\begin{equation}
 H_2(K_{\rm seam}^{\rm hex};\mathbb Z)=0,\qquad
 H_2(K_{\rm flag}^{\rm hex};\mathbb Z)\cong\mathbb Z^3.
\label{eq:cells:h2}
\end{equation}
The optional completion adds 64 triangles, 48 tetrahedra and 12 four-simplices. Three independent rational homology classes have representatives given by the octahedral boundaries on the diagonal-group pairs \((0,1),(0,2),(0,3)\). They are not three physical spatial directions.
\end{proposition}
The graph and full seam ranks are owned by \hyperref[prop:connection:graph]{the admitted chain graph proposition}; the additional integral and clique calculations, including the complete face-selection rule, are in \hyperref[der:cells:flag]{Appendix~\ref*{der:cells:flag}}. The graph-power clique topology is classical; the distinction here is its failure to transfer to the source-seam filling.
\begin{figure}[htbp]\centering
%
\begin{tikzpicture}[x=.077cm,y=1cm,every node/.style={font=\small}]
\node[anchor=west] at (0,1.55) {Declared seam filling};
\draw[fill=blue!35] (0,.95) rectangle (12,1.35);\node at (6,1.15) {12};
\node[anchor=west] at (0,.55) {Optional Flag completion};
\draw[fill=blue!35] (0,-.05) rectangle (12,.35);\node at (6,.15) {12};
\draw[fill=orange!35] (12,-.05) rectangle (76,.35);\node at (44,.15) {64 added};
\node[anchor=west] at (0,-.5) {Same vertices and edges; different face sets.};
\end{tikzpicture}

\caption{Calculated face counts on the identical 12-address, 48-edge graph. Twelve source-witness triangles are explicitly attached in the seam model; 64 further triangles are included only by the clique rule. Counts do not imply physical incidence.}
\label{fig:cells:flag}
\end{figure}
The remaining geometric question is whether a source-derived incidence map selects a physical cellular complex and transport. Neither homology calculation supplies that map, a metric, a continuous limit, or an Einstein equation.

%
\subsection{Linking rim geometry to the arms: carrier and information tests}
\label{sec:cells:metriccarrier}
The distinguished relation \(e_{16}^2=e_0\), the negative basis squares, the marked diagonal sums, both anchor readings, the four signed channels, the three clock slices, and the left evaluation convention remain in the retained record. The coefficient carrier \(W_{\rm sig}^{\rm alg}=\mathbb R e_{16}\oplus F_{\rm arm}\) has the scalar square form of Eq.~\ref{eq:geometry:arm:cone}; it is not a cell tangent space by definition. The diagonal comparison of Theorem~\ref{thm:geometry:diagonal:isometry} does not select a cellular incidence. The weighted response \(D=\Delta_{\rm MSD}\) remains the full source operator, not an even-only substitute.

\begin{proposition}[A marked six-direction arm realization]
\label{prop:cells:rootplane}
Choose the two arm differences \(u=e_1-e_2\), \(v=e_1-e_3\), and define the map of the selected centre lattice by
\begin{equation}
 \mathcal X_{\rm hex}(a,b)=au+bv,
 \qquad G_{\rm hex}^{\rm root}=\begin{pmatrix}2&1\\1&2\end{pmatrix}.
 \label{eq:cells:rootplane}
\end{equation}
The six axial directions of Definition~\ref{def:cells:hex} have six distinct, equal-norm images \(\pm u,\pm v,\pm(v-u)\). The cyclic raw arm automorphism \(P_{\rm arm}^{\rm tr}\) preserves the plane and sends \(u\mapsto v-u\), \(v\mapsto-u\). This is an injective coefficient realization of the chosen lattice, not an incidence map from RAW to the physical occurrence of cells.
\end{proposition}
\noindent Proof: \hyperref[der:cells:rootplane]{Appendix~\ref*{der:cells:rootplane}}.

An assignment of a single marked arm--rim port at each of twelve addresses cannot be recovered from its summed operator merely by restoring the full coefficient rank: in the balanced \(4,4,4\) case the \(12!/(4!)^3=34650\) assignments share the same sum. Imposing the additional labelled cyclic covariance leaves three initial phases, but not a selected spatial incidence or event history. The earlier marked-port recovery (Theorem~\ref{thm:bridges:pair:phase}) retains individual labels. A new occurrence rule must select these records before they may be identified with the six spatial neighbours. Neither the auxiliary address triangles nor the three diagonal-root classes replace this step.
\noindent Counting and the precise nonuniqueness condition: \hyperref[der:cells:incidence]{Appendix~\ref*{der:cells:incidence}}.

\begin{figure}[htbp]\centering%
\begin{tikzpicture}[scale=1.0,>=stealth,every node/.style={font=\small}]
\foreach \j/\name in {0/u,1/v,2/{v-u},3/{-u},4/{-v},5/{u-v}} {
\draw[blue!70!black,very thick,->] (0,0) -- ({1.65*cos(60*\j)},{1.65*sin(60*\j)});
\node at ({2.05*cos(60*\j)},{2.05*sin(60*\j)}) {$\name$};}
\draw[densely dashed,gray] (0:1.65) -- (60:1.65) -- (120:1.65) -- (180:1.65) -- (240:1.65) -- (300:1.65) -- cycle;
\fill (0,0) circle(1.4pt);\node[below] at (0,-2.08) {Chosen arm-root plane, not physical incidence};
\end{tikzpicture}

\caption{Six computed arm-root coefficient directions in the chosen positive plane. The equal norms and angles follow from Eq.~\ref{eq:cells:rootplane}; the identification with physical neighbour directions remains unselected.}
\label{fig:cells:rootdirections}
\end{figure}

There is also a direct ordered algebraic reader from the rim into a
fixed arm. Its twelve labelled scalar outputs reproduce the ordered
raw matrix of the clock reader with the left operand fixed by the
label. Its integral cokernel is
\((\mathbb Z/360\mathbb Z)^2\); after the full weighted generator
its kernel is exactly the uniform line.
\hyperref[der:cells:left-port-smith]{Ordered-product derivation and integral certificate.}

%
\subsection{Local metrics and the coefficient-to-geometric transition}
\label{sec:cells:localmetric}
Separate three objects: the signed coefficient form on \(W_{\rm sig}^{\rm alg}\), the positive weighted address energy of Theorem~\ref{thm:connection:r05hodge}, and a metric chosen on a cellular realization. In the source edge convention use \(m_{d,r}^{\rm edge}=\gamma_\Lambda^{q_{d,r}^{\rm hex}}\), where \(q_{d,r}^{\rm hex}=8+r+[r+d]_{12}-32d\) and \(\gamma_\Lambda=\varphi^{1/32}\). This convention retains all 48 positive edges with 192 signed terms. The source's signed raw products are not replaced by these weights.

The six marked interfaces of a selected cell are indexed cyclically.
The source construction gives the ordered column pairs
\((2,1),(0,1),(0,2),(1,2),(1,0),(2,0)\) in zero-based indexing.
Opposite interfaces exchange the two indices. The six centre directions
of Eq.~\ref{eq:cells:rootplane} specify incidence in the chosen chart.
Transporting coefficients across a shared side requires a map between
the two marked fibres. The construction of such maps and its scope
are given in \hyperref[der:cells:sixlinks]{the six-interface derivation}.
Auxiliary address lengths are treated in Proposition~\ref{prop:cells:metricfamily}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=0.85]
\foreach \j/\pair in {0/{2,1},1/{0,1},2/{0,2},3/{1,2},4/{1,0},5/{2,0}}{
\draw[thick] ({60*\j-30}:1.35)--({60*\j+30}:1.35);
\draw[->] ({60*\j}:0.72)--({60*\j}:1.65);
\node at ({60*\j}:2.15) {\((\pair)\)};}
\fill (0,0) circle(2pt);
\end{tikzpicture}
\caption{Cyclic enumeration of six marked interfaces. Opposite labels
reverse the ordered column pair. Angles and radii are schematic.}
\end{figure}

On each six-address parity sector, the marked read retains two scalar
coordinates and two harmonic pairs. Only one pair changes sign under
the half-turn. The six-direction and repeated three-direction readings
are separated by this test even when their infinitesimal difference
operators have the same rotation rate.
\hyperref[der:cells:six-harmonics]{Fourier reconstruction and half-turn test.}

%
\subsection{Separate tests of transport, metric compatibility and coframe closure}
\label{sec:cells:metrictransport}
For a declared fibre metric \(g_r\), test the identity \(\mathsf T_{sr}^{\mathsf T}g_s\mathsf T_{sr}=g_r\). A coframe is additional data: choose the edge displacement in its initial marked frame from Eq.~\ref{eq:cells:rootplane}, for the forward paths in their fixed chart. Extension as an affine inverse on every reversed edge requires the separate transported reversal rule.

In the selected hex-centre lattice, use \(O=(0,0),L=(1,0),R=(0,1),S=(1,1)\). The two paths \(OLS,ORS\) share endpoints but have different records. On these paths define
\begin{equation}
 \begin{aligned}
 \mathsf H_{\diamond}^{\rm hex}&=(\mathsf T_{SR}\mathsf T_{RO})^{-1}\mathsf T_{SL}\mathsf T_{LO},\\
 \mathsf c_{\diamond}^{\rm hex}&=u+\mathsf T_{LO}^{-1}v-v-\mathsf T_{RO}^{-1}u .
 \end{aligned}
 \label{eq:cells:diamond}
\end{equation}
The second quantity is a developed-displacement difference at the common initial fibre, not a Riemann tensor. If the coframe is transformed along with the transport, the first quantity transforms by conjugation and the second as a vector at \(O\).

\begin{proposition}[Independent finite controls]
\label{prop:cells:diamond}
Write \(P=P_{\rm arm}^{\rm tr}\), extended by identity outside the arms. For the four forward edge maps in the order \((LO,SL,RO,SR)\), the following three exact assignments preserve the arm--anchor form (and the raw product on its full algebra extension):
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Edge maps & \(\mathsf H_{\diamond}^{\rm hex}\) & \(\mathsf c_{\diamond}^{\rm hex}\)\\\midrule
\((I,I,I,I)\)&\(I\)&\(0_V\)\\
\((P,I,I,P)\)&\(I\)&\(-e_1-e_2+2e_3\)\\
\((I,P,I,I)\)&\(P\)&\(0_V\)\\\bottomrule
\end{tabular}
\end{center}
The same prescribed coframe and cell incidence are used. Thus identity return does not imply coframe closure, and closure of these two paths does not imply identity return. Neither test alone proves absence of torsion; a full compatible coframe and a specified torsion operator would be necessary.
\end{proposition}
\noindent Proof: \hyperref[der:cells:diamond]{Appendix~\ref*{der:cells:diamond}}.
\begin{figure}[htbp]\centering%
\begin{tikzpicture}[>=stealth,every node/.style={font=\small}]
\coordinate (O) at (0,0);\coordinate (L) at (2.0,1.35);\coordinate (R) at (2,-1.35);\coordinate (S) at (4,0);
\draw[->,very thick,blue!70!black] (O) -- node[above left] {$P,u$} (L);
\draw[->,very thick,blue!70!black] (L) -- node[above right] {$I,v$} (S);
\draw[->,very thick,orange!80!black] (O) -- node[below left] {$I,v$} (R);
\draw[->,very thick,orange!80!black] (R) -- node[below right] {$P,u$} (S);
\draw[densely dashed,gray] (L)--(R);
\foreach \n/\p in {O/left,L/above,R/below,S/right}{\fill[black] (\n) circle(2pt);\node[\p] at (\n) {$\n$};}
\node[anchor=west,align=left] at (4.5,.55) {Both linear returns: $P$};
\node[anchor=west,align=left] at (4.5,0) {Relative return: $I$};
\node[anchor=west,align=left] at (4.5,-.55) {Development difference: $u-2v$};
\end{tikzpicture}

\caption{Two retained ancestry paths in the chosen four-centre subgraph. Edge labels are the assigned maps of the second row of Proposition~\ref{prop:cells:diamond}; centre geometry is schematic. Neither the path occurrence nor its coframe is selected by RAW alone.}
\label{fig:cells:diamond}
\end{figure}
The same marked fibre must be used for all metric and coframe tests. A change of frame alone cannot remove a nonzero vector difference or a nonidentity return. Levi--Civita terminology is reserved for a metric connection with vanishing torsion on an established tangent geometry, not for these selected finite controls.

For the six source interfaces the forward affine transformation and its
opposite compose to the identity on all three opposite pairs
(\hyperref[der:cells:sixlinks]{derivation}). This condition tests
reversal of a shared side. A closed walk in the adjacency graph
additionally requires consecutive endpoints to agree.

%
\subsection{Ordered loop returns and the limits of the Riemann comparison}
\label{sec:cells:loops}
On the admitted address graph, write \(z_{ab}=e_{4+a}e_{4+b}\). Directly using the ordered product gives \(z_{ba}=(-1)^d z_{ab}\) for distinct admitted addresses at circular separation \(d\). The two anchor characters \(\chi_\pm\) are defined on the central algebra. Thus
\begin{equation}
 \chi_\pm(z_{ab})\chi_\pm(z_{ba})=(-1)^d.
 \label{eq:cells:reverse}
\end{equation}
The literal raw forward and reverse values cannot be inverse scalar transports on odd windows. For a \emph{declared} comparison, choose canonical orientation \(r\to[r+d]_{12}\) and set \(\mathsf t_{sr}^{\pm,\rm hex}=\chi_\pm(z_{rs})\), defining the reverse by its inverse. Preserve the original directed record independently.

For a marked cell distinguish its boundary walk on the six corners
from a crossing between adjacent centres. The six outward crossings
all start at the central cell. Their list alone is not a composable
boundary walk. In the selected centre lattice the surrounding
neighbours do form a six-step circuit: if their positions are the
six displacements of Eq.~\ref{eq:cells:dirs} in cyclic order, each
successive difference is the displacement two positions farther
along that same list (indices modulo six). The sum telescopes to zero.
A fibre return on this circuit requires the ordered link assigned to
each translated crossing. Linear closure of the displacements alone
does not calculate that return. The distinct character cycles and
angular diagnostics are derived in Propositions~\ref{prop:cells:loopreturns}
and~\ref{prop:cells:boundaryturn}.

Under the additional translation-invariant assignment that identifies
the six increasing axial directions with the six marked interface
indices in their displayed order, the neighbour circuit has crossing
indices \((2,3,4,5,0,1)\). Its linear return has trace \(-1\), a
half-turn in the orthonormal arm chart. See
\hyperref[der:cells:sixcircuit]{the ordered product and affine recurrence}.
This result depends on the assignment and the declared centre circuit.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=0.78cm,y=0.72cm]
\draw[->] (0,0)--(7.25,0) node[right]{crossings};
\draw[->] (0,-1.25)--(0,3.5) node[above]{trace};
\foreach \v in {-1,1,2,3}{\draw (-.08,\v)--(.08,\v);\node[left] at (-.09,\v){\small \v};}
\draw[blue!65!black,thick] (0,3)--(1,1.6667)--(2,0)--(3,-.3333)--(4,0)--(5,-.3333)--(6,-1);
\foreach \x/\y in {0/3,1/1.6667,2/0,3/-.3333,4/0,5/-.3333,6/-1}{\fill (\x,\y) circle(2pt);\node[below] at (\x,-1.35){\small \x};}
\end{tikzpicture}
\caption{Traces of successive linear returns along the selected
six-neighbour circuit. Lines join discrete values to guide the eye.
The exact values are given in the appendix.}
\end{figure}
\phantomsection\label{card:cells:cayley}\noindent\textbf{Classical identity:
Cayley transform of a metric-skew map.}
The metric identity follows by expanding the two quadratic products in
\hyperref[der:cells:sixlinks]{the six-interface derivation}. Its
hypotheses and the ordered circuit are fixed separately.

%
\subsection{Curvature symmetries and rejection of incompatible connections}
\label{sec:cells:curvaturesymmetry}
The algebraic curvature of Theorem~\ref{thm:geometry:curvature:algebraic} and differential identity of Theorem~\ref{thm:connection:curvature} have different domains. Neither implies the Riemann symmetries for an unselected cellular transport.
\begin{proposition}[Metricity alone does not impose the Riemann symmetries]
\label{prop:cells:curvaturecounter}
On a declared affine four-coordinate chart with frame \((e_{16},e_1,e_2,e_3)\) and the signed form of Eq.~\ref{eq:geometry:arm:cone}, take \(A_{\rm hex}^{\rm rot}=P_{\rm arm}^{\rm tr}-(P_{\rm arm}^{\rm tr})^{-1}\) restricted to this carrier. The selected connection form \(x^1 A_{\rm hex}^{\rm rot}\,dx^2\) preserves the metric; its full algebra extension is generated by raw automorphisms. Its curvature is \(A_{\rm hex}^{\rm rot}\,dx^1\wedge dx^2\). With \(\mathcal R_{ijkl}^{\rm hex}=g(\mathcal R^{\rm hex}(b_i,b_j)b_k,b_l)\) in this marked frame, the two antisymmetries hold, but
\begin{equation}
 \sum_{\rm cyc}\mathcal R^{\rm hex}(e_1,e_2)e_3=e_1-e_2,
 \qquad \mathcal R_{1231}^{\rm hex}=-1\ne0=\mathcal R_{3112}^{\rm hex}.
 \label{eq:cells:curvaturecounter}
\end{equation}
The torsion form of the fixed coordinate coframe is nonzero away from the selected origin, and obeys the first Bianchi identity with torsion. This is a counterexample on a chosen connection, not a failure of the classical torsion-free theorem.
\end{proposition}
\noindent Proof: \hyperref[der:cells:curvaturecounter]{Appendix~\ref*{der:cells:curvaturecounter}}.\par\phantomsection\label{card:cells:cartan}\noindent\textbf{Classical identity: Cartan first Bianchi identity with torsion.} On the declared coframe the identity is derived by exterior differentiation in \hyperref[der:cells:curvaturecounter]{Appendix~\ref*{der:cells:curvaturecounter}}; it is not a physical torsion law.

\begin{proposition}[Source-weighted two-block jet obstruction]
\label{prop:cells:jet}
Use only the induced even parity component of the original weighted response in the two ordered triples \(X_j=[r+4j]_{12},Y_j=[r+2+4j]_{12}\). In this comparison write its block matrix \(\left(\begin{smallmatrix}A&-K\\-K^{\mathsf T}&B\end{smallmatrix}\right)\). For the selected linear flow with graph initial condition \(y=H(0)x\), \(H(0)=B^{-1}K^{\mathsf T}\), let \(C(t)=H''(t)H(t)^{-1}\). The two jets \(C_0=C(0),C_1=C'(0)\) have a common right null vector \(\mathbf1_3\) and no common nonzero left null vector, for each of the twelve phases. Hence no constant nonsingular symmetric form can make both jets self-adjoint. This excludes a particular constant-metric interpretation of this selected jet, not a variable metric or all connections.
\end{proposition}
\noindent Derivation, exact source-field proof and complete nonzero-minor table: \hyperref[der:cells:jet]{Appendix~\ref*{der:cells:jet}}. The graph relation is not asserted to persist under the full response. The other parity, the odd weighted windows and the marked history are not removed from the underlying algebra.

A Riemann comparison needs a tangent carrier, a coframe, a connection on that carrier with its metric and torsion conditions, and compatible curvature symmetries; an ordered raw associator, a nonidentity coefficient return, or a response jet alone is insufficient. In particular a phase-dependent optical read cannot be identified with a unique direction-only geometric transport without a further descent proof. No field equation or continuum geometry follows at this stage.

On each of the six marked interfaces the quadratic arm metric is
preserved, while the signed raw arm product has a nonvanishing
multiplicativity defect. Its squared axis norm is four in every case
(\hyperref[der:cells:sixlinks]{six-interface calculation}).
A metric identification therefore leaves a further algebraic
compatibility condition for any proposed solder to the physical fibre.

%
\subsection{Null rays, marked links and causal reachability}
\label{sec:complete:13:11}
From \(e_{16}^2=e_0\) and the signed arm quadratic reading take a future-oriented null coefficient \((s,a)\) with \(s=|a|>0\). Every marked six-interface linear lift \((s,a)\mapsto(s,R_q a)\) preserves that cone. It generally changes the ray. Neither preservation nor the six possible exits selects the next event. The affine translation of a point and the linear transport of its displacement must be evaluated separately.
\par\noindent\hyperref[der:complete:13:11]{Complete derivation and hypotheses.}

%
\subsection{Metric compatibility and the discrete Levi--Civita question}
\label{sec:complete:13:12}
Opposite-interface inversion and metric compatibility provide two tests for a discrete connection. An additional coframe assigns a developed displacement to every edge. Its oriented closure on elementary contractible loops is a separate torsion test. On the six-neighbour model even a prescribed metric permits inequivalent choices of parallel transport.
\par\noindent\hyperref[der:complete:13:12]{Complete derivation and hypotheses.}

%
\subsection{Refinement and the order of a continuum approximation}
\label{sec:complete:13:13}
On the selected regular centre chart normalize the six neighbour directions to unit length and declare a scale \(h\). The symmetric six-neighbour stencil divided by \(h^2\) approximates a planar Laplacian after normalization. Its leading error is isotropic and quadratic in \(h\). This is a controlled comparison on the regular chart. The full R05 address operator has a different vertex set and weights.
\par\noindent\hyperref[der:complete:13:13]{Complete derivation and hypotheses.}
\begin{equationcard}\textbf{Six-neighbour Laplacian}. Opposite directions cancel odd derivatives. The second and fourth moments determine the isotropic leading correction. \hyperref[der:complete:13:13]{Derivation.}\end{equationcard}
\begin{figure}[htbp]\centering\begin{tikzpicture}[x=1.1cm,y=1cm]
\draw[->](0,0)--(3.5,0)node[right]{refinement};\draw[->](0,0)--(0,1.8)node[above]{error};
\foreach \x/\y/\t in {1/1.5/1,2/.375/{1/2},3/.09375/{1/4}}{\fill (\x,\y) circle(2pt);\node[below] at (\x,0){$\t$};}
\end{tikzpicture}\caption{Exact stencil error at the origin for the quartic test, at the three declared mesh sizes.}\end{figure}

%
\subsection{A necessary condition for comparison with the Einstein equation}
\label{sec:complete:13:14}
On a declared smooth pseudo-Riemannian limit, equality of an Einstein tensor with a proposed source enforces covariant balance of that source. A scalar dissipative budget from the full rim does not specify the required tensor or coupling. This obstruction already occurs in a flat comparison chart.
\par\noindent\hyperref[der:complete:13:14]{Complete derivation and hypotheses.}

%
\subsection{Which parts of the cellular geometry survive the comparison?}
\label{sec:complete:13:15}
The selected primitive face has six boundary sides. Its centre adjacency, the three-role address weld and the coefficient fibre enter different calculations. The seven-cell crown determines incidences; source-marked matrices determine conditional transports; the regular-chart refinement determines a consistency order for scalar functions. Moving from any of these statements to a gravitational field requires transfer of both the carrier and its operators.
\par\noindent\hyperref[der:complete:13:15]{Complete derivation and hypotheses.}

%
\subsection*{Notation for the cellular carrier}
\label{sec:cells:notation}
\begingroup\small\setlength{\tabcolsep}{4pt}\begin{longtable}{p{.32\linewidth}p{.62\linewidth}}\toprule Symbol & Definition and carrier\\\midrule
\(e_k,e_0,0_V,p_-,U\)&Established algebra basis, unit, additive zero, negative anchor idempotent and clock.\\
\([r]_{12},r\)&Residue representative and local rim address, never a corner of a cell.\\
\(\mathcal D_{\rm hex},h_{\rm hex}(q),\rho_{\rm hex}\)&Selected axial directions, hexagonal cell at centre \(q\), and graph radius.\\
\(\tau_r^{\rm hex},w_{r,i}^{\rm hex}\)&Ordered phase triple and marked source product.\\
\(N_n^{\rm hex},L_n^{\rm hex},M_n^{\rm hex}\)\newline\(J_n^{\rm hex},B_n^{\rm hex}\)&Ring sites, incoming joins, patch sites, distinct patch joins, and exposed sides.\\
\(H_n^{\rm hex}\)&Shortest ancestry paths to ring \(n\), not the event-history carrier.\\
\(K_{\rm seam}^{\rm hex},K_{\rm flag}^{\rm hex}\)&Declared full address seam filling and optional clique complex, not native hex faces.\\
\(\partial_i^{\rm hex},[a,b],[a,b,c]\)&Ordinary boundary and oriented integer-chain generators of the declared address complex.\\
\(H_i(K;\mathbb Z),\beta_i\)&Standard homology and rational Betti number of explicitly named complex.\\
\(B_k,S,s_j,\mathbf 1_{S\setminus\{s_j\}}\)&Local boundary matrix, simplex, ordered vertex, and lower-simplex coordinate column in the Flag proof.\\
\(a,b,i,j,k,m,n,q,u,v,p,\epsilon_i\)&Local indices, axial directions, parity, coordinates or selection bits, only within their stated scope.\\
\(F_{\rm arm},R_{\rm addr},W_{\rm sig}^{\rm alg},\chi_\pm\)&Existing arm, rim, arm--anchor carriers and central characters.\\
\(\varphi,\gamma_\Lambda,D=\Delta_{\rm MSD}\)&Existing golden root, half-step scalar and full weighted response.\\
\(\mathcal X_{\rm hex},G_{\rm hex}^{\rm root}\)&Chosen injective arm-root chart and its positive Gram matrix.\\
\(P_{\rm arm}^{\rm tr},\mathsf T_{sr}\)&Transport section's cyclic arm map and declared source-to-target fibre map.\\
\(m_{d,r}^{\rm edge},q_{d,r}^{\rm hex}\)&Original source weight and exponent in its edge convention, not the raw seam value.\\
\(\alpha_{\rm hex},\ell_{d,r}^{\rm hex}\)&Chosen squared-length parameter and intrinsic auxiliary address-edge length.\\
\(\mathsf H_{\diamond}^{\rm hex},\mathsf c_{\diamond}^{\rm hex}\)&Relative linear return and initial-fibre developed-displacement difference of the marked diamond.\\
\(\mathsf t_{sr}^{\pm,\rm hex},\mathsf H_\pm\)&Selected character transports and scalar loop returns, not raw inverse products.\\
\(\theta_{f,a}^{\rm hex},\vartheta_a^{\rm hex}\)&Face corner angle and boundary turn in the selected Euclidean metric.\\
\(A_{\rm hex}^{\rm rot},\mathcal R^{\rm hex},\mathcal R_{ijkl}^{\rm hex}\)&Chosen skew generator, curvature of its declared chart connection and four-index reading.\\
\(\theta_{\rm hex},\mathcal T_{\rm hex}\)&Selected coordinate coframe and its torsion form; not face angles or the clock.\\
\(O,L,R,S;\ u,v;\ g_r,F_q\)&Local marked centres, arm roots, fibre metrics and frame changes.\\
\(P_{ir},h_i,f_r,n_i,z_r,z_{ab}\)&Proof-local mixed port, two coefficient functionals, counts, rim basis abbreviation and ordered pair product in their stated local proofs.\\
\(X_j,Y_j,A,B,K,H(t),H_0\)\newline\(Z,T_i,C_i,G,t\)&Proof-local two-block indices, response blocks, graph map, its initial value, auxiliary block, derivatives, jets, putative symmetrizer and dimensionless parameter. No new global meaning; \(H(t)\) is not a history count.\\
\(\mathbf1_3,\operatorname{rank},\det,\chi\)&Uniform three-column, rank, determinant and (in the boundary formula only) Euler characteristic.\\
\(S,B,T,g,Q_i,\Omega_i,A_q,L_q,R_q,t_q,d_q,z_q\)&Proof-local rim associator block, comparison matrix, root basis, metric, response, skew part, generator, interface maps, translation, seam and corner in the six-interface derivation.\\
\(u_k,h,G_{ij},T^{\mu\nu}\)&Unit centre directions, declared refinement scale, smooth Einstein tensor and proposed source on the comparison chart.\\
\bottomrule
\(C,F_1,F_2,R\) & In the parity-sector Fourier calculation, full six-row reader, its two harmonic blocks and restricted two-tick shift.\\
\(w_1,w_2,w_3\) & Positive conductances on the three marked adjacencies of a local weld.\\
\(G,B\) & In the integral port proof, ordered clock-port matrix and its integer multiple of the inverse, \(B=360G^{-1}\).\\
\end{longtable}\endgroup

%
\section{Internal symmetry representations and candidate matter carriers}
\label{sec:matter:representations}
%
\subsection{From the quantum carrier to the problem of internal symmetry}
\label{sec:matter:interface}
The real nonassociative algebra $V_{17}$ has multiplicative unit $e_0$ and
$e_{16}^{2}=e_0$.  The anchor elements $p_\pm=(e_0\pm e_{16})/2$ obey
$p_\pm^2=p_\pm$ and $p_+p_-=0$, with the displayed products understood in
the raw binary algebra.  These facts do not make the address-clock square
$J_c^2=-I$ an identity of raw multiplication.  The latter is an identity of
composed real-linear operators on a specified rim subspace.

The previous quantum-structure section established a complex Hilbert carrier
$\mathcal H=(N_-,J,h)$, a positive Hermitian coefficient form, the
complex-linear envelope $\operatorname{End}_{\mathbb C}(N_-)$ obtained by
restricting specified left words, and a conditional density-matrix
representation given an additional positive-linear state functional.  These
are imported here as previously proved results, not rederived.  In
particular, positivity of a carrier does not select a physical particle,
gauge field, Hamiltonian, or interaction.  We distinguish three layers:
raw multiplication in $V_{17}$, the real coefficient clock $U$ on the rim,
and complex-linear composition in a selected endomorphism carrier.

\begin{proposition}[Typed hand-off to internal representations]
\label{prop:matter:interface:types}
For a declared complex carrier $H$, the group of complex-linear unitary
transformations of $H$ and its determinant-one subgroup are mathematically
available once the Hermitian form has been fixed.  Neither group is thereby
automatically a subgroup of automorphisms of the raw product on $V_{17}$,
nor does the existence of the group select a local dynamical gauge action.
The linear clock $U$ generates only a commutative algebra of polynomials in
$U$, whereas the previously derived complex endomorphism envelope on
$N_-$ is noncommutative.
\end{proposition}
The precise domain separation and counterexample to conflating a raw
multiplication with a composed operator are in
\hyperref[der:matter:interface:types]{the appended derivation}.

\paragraph{Conservation of source information.}
The ordered pairs $(e_1,e_2)$, $(e_2,e_3)$ and $(e_3,e_1)$ all have raw
product $e_{16}$; reversing the order changes its sign.  Therefore the
compressed anchor output retains an orientation sign but does not retain
which of the three pairs produced it.  The prior algebraic analysis supplies
an additional marked operator reader when these data must be preserved.
This section will not reconstruct a missing pair label from a compressed
output, or identify a three-fold arm label with three generations.

The finite address clock has $U^{12}=I$; the clock is not the raw left
multiplication map $L_{e_{16}}$.  The four accepted rim windows, the two
raw-zero windows, the four diagonal families, signed even/odd channels,
anchor slices, $\Lambda$ weights, damping and nonwrapped history remain
distinct typed data.  None is promoted into a particle charge without an
additional defined map and a proof of its compatibility.  These distinctions
also delimit all representations constructed below.

%
\subsection{The three-dimensional complex rim carrier}
\label{sec:matter:carrier:three}
Write $R_{\rm addr}=\operatorname{span}_{\mathbb R}\{e_4,\ldots,e_{15}\}$,
and let $Ue_{4+r}=e_{4+(r+1\bmod12)}$.  Its restriction is an orthogonal
real twelve-cycle.  Set
\begin{equation}
\Pi_c=\frac{I_R-U^6}{2},\qquad N_c=\operatorname{im}\Pi_c,\qquad
J_c=U^3\big|_{N_c}.
\label{eq:matter:carrier:three}
\end{equation}
The subscript $c$ denotes a proposed colour carrier, not an established
physical colour charge.  The space $N_c$ is the negative half-return sector
$N_-$ of the earlier quantum construction; no new Hilbert space has been
created by renaming it.

\begin{theorem}[Exact negative-return carrier and complex structure]
\label{thm:matter:carrier:three}
The operator $\Pi_c$ is an orthogonal projector of real rank six.  It
commutes with $U$, and $J_c$ is an orthogonal complex structure on its
range.  In particular
\begin{equation}
\Pi_c^2=\Pi_c=\Pi_c^{\mathsf T},\quad
\dim_{\mathbb R}N_c=6,\quad J_c^2=-I_{N_c},\quad
\dim_{\mathbb C}(N_c,J_c)=3.
\label{eq:matter:carrier:three:rank}
\end{equation}
For $0\le j\le5$ the coefficient vectors
$f_j=(e_{4+j}-e_{10+j})/\sqrt2$ are a real orthonormal basis and
$J_cf_j=f_{j+3}$ for $j=0,1,2$.  Thus $f_0,f_1,f_2$ constitute a
complex orthonormal frame for the inherited Hermitian form.
\end{theorem}
A complete calculation of the projector and its rank is
\hyperref[der:matter:three:projector]{given in the appendix}; the complex
square and frame are checked in
\hyperref[der:matter:three:frame]{the frame derivation}.

This carrier is a suitable \emph{mathematical} fundamental representation
space for the unitary group $SU(3)$ once the action is specified.  The
clock alone neither fixes that action as physical colour nor produces
three species of matter.  In particular the six real coefficients are not
six flavours, and the complex dimension three is not a generation count.

%
\subsection{An independent two-dimensional complex carrier}
\label{sec:matter:carrier:two}
The half-return-positive rim sector contains two real fixed lines and an
independent four-real-dimensional complement.  Define
\begin{align}
\Pi_0&=\frac1{12}\sum_{k=0}^{11}U^k,&
\Pi_\pi&=\frac1{12}\sum_{k=0}^{11}(-1)^kU^k,\\
\Pi_w&=\frac{I_R+U^6}{2}-\Pi_0-\Pi_\pi,&
W_2&=\operatorname{im}\Pi_w.
\label{eq:matter:carrier:two}
\end{align}
Here $w$ is only a mnemonic for a proposed doublet representation.  The
positive half-return sector is not the same as the complex three-carrier.

\begin{theorem}[Four-real-dimensional orthogonal carrier]
\label{thm:matter:carrier:two}
The operators $\Pi_c,\Pi_w,\Pi_0,\Pi_\pi$ are mutually orthogonal
self-adjoint projectors with sum $I_R$ and respective real ranks
$6,4,1,1$.  On $W_2$ the operator
\begin{equation}
J_w=\frac{U^4-U^8}{\sqrt3}\bigg|_{W_2},\qquad
J_w^2=-I_{W_2},\qquad \dim_{\mathbb C}(W_2,J_w)=2
\label{eq:matter:carrier:two:complex}
\end{equation}
is an orthogonal complex structure.  The two vectors
$u_b=\sqrt3\,\Pi_w e_{4+b}$ for $b=0,1$ form an orthonormal complex
frame.  Consequently $W_2\cong\mathbb C^2$ with its coefficient
Hermitian form, independently of any choice of a two-plane inside $N_c$.
\end{theorem}
The four-projector resolution is proved at
\hyperref[der:matter:two:projectors]{the first appended derivation};
\hyperref[der:matter:two:complex]{the second} proves $J_w^2=-I$ using
the restricted cyclotomic relation, and
\hyperref[der:matter:two:frame]{the third} verifies the normalized frame.

\begin{figure}[htbp]\centering
%
\begin{tikzpicture}[x=0.63cm,y=0.68cm, every node/.style={font=\small}]
\node[anchor=west] at (0,2.2) {\textbf{Computed rank decomposition} $\dim_{\mathbb R}R_{\rm addr}=12$};
\draw[fill=blue!14,draw=black!55] (0,0.6) rectangle (6,1.7);
\node at (3.0,1.35) {\textbf{6}};
\node[font=\scriptsize] at (3.0,0.92) {Triple carrier};
\draw[fill=teal!14,draw=black!55] (6,0.6) rectangle (10,1.7);
\node at (8.0,1.35) {\textbf{4}};
\node[font=\scriptsize] at (8.0,0.92) {Doublet carrier};
\draw[fill=gray!18,draw=black!55] (10,0.6) rectangle (11,1.7);
\node at (10.5,1.35) {\textbf{1}};
\draw[fill=gray!35,draw=black!55] (11,0.6) rectangle (12,1.7);
\node at (11.5,1.35) {\textbf{1}};
\node[font=\scriptsize,anchor=west,text=black!65] at (0,0.2) {Schematic grouping of orthogonal subspaces, not address positions};
\end{tikzpicture}

\caption{Computed real sector ranks of the twelve-address clock.
Grouping is schematic rather than the original address order; these
projectors are linear operators, not particle sectors.}
\label{fig:matter:carrier:decomposition}
\end{figure}

The orthogonal sum $N_c\oplus W_2\oplus\operatorname{im}\Pi_0
\oplus\operatorname{im}\Pi_\pi=R_{\rm addr}$ is a real direct sum of
clock sectors, not a tensor-factorization or an electroweak coupling.
It is unjustified to replace the independently derived $J_w$ by
$U^3|_{W_2}$: the latter has square $+I_{W_2}$.

%
\subsection{Generators of the candidate colour symmetry}
\label{sec:matter:generators:three}
Let $\mathsf M^{c}_{jk}$ ($0\le j,k\le2$) be the complex matrix units
on the declared frame $(f_0,f_1,f_2)$ of $N_c$, with
$\mathsf M^c_{jk}f_l=\delta_{kl}f_j$ and
$\mathsf M^c_{jk}\mathsf M^c_{lm}=\delta_{kl}\mathsf M^c_{jm}$.
The preceding quantum-operator construction already supplied access to
these complex-linear endomorphisms through the specified left-generated
real operator envelope.  Operator composition remains distinct from
raw multiplication in $V_{17}$.

\begin{theorem}[The fundamental traceless Hermitian eight-generator frame]
\label{thm:matter:generators:su3}
Using $\mathsf M_{jk}=\mathsf M^c_{jk}$ locally, define
\begin{align}
t_1&=\tfrac12(\mathsf M_{01}+\mathsf M_{10}),&
t_2&=\tfrac1{2i}(\mathsf M_{01}-\mathsf M_{10}),&
t_3&=\tfrac12(\mathsf M_{00}-\mathsf M_{11}),\nonumber\\
t_4&=\tfrac12(\mathsf M_{02}+\mathsf M_{20}),&
t_5&=\tfrac1{2i}(\mathsf M_{02}-\mathsf M_{20}),&
t_6&=\tfrac12(\mathsf M_{12}+\mathsf M_{21}),\nonumber\\
t_7&=\tfrac1{2i}(\mathsf M_{12}-\mathsf M_{21}),&&
t_8=\tfrac1{2\sqrt3}(\mathsf M_{00}+\mathsf M_{11}-2\mathsf M_{22}).
\label{eq:matter:generators:su3}
\end{align}
The eight $t_a$ are a real basis of traceless Hermitian complex-linear
endomorphisms of $N_c$.  The eight $it_a$ span the real Lie algebra
$\mathfrak{su}(N_c,h_c)$ under commutation.  With the conventional
fundamental normalization,
\begin{equation}
\operatorname{tr}(t_at_b)=\frac12\delta_{ab},\quad
[t_a,t_b]=i\sum_{c=1}^{8}f_{abc}t_c,\quad
\sum_{a=1}^{8}t_a^2=\frac43 I_{N_c},
\label{eq:matter:generators:su3:norm}
\end{equation}
where $f_{abc}$ are real structure constants determined by the displayed
basis.  In particular $[t_1,t_2]=it_3$.
\end{theorem}
The full matrix-unit multiplication and closure proof is
\hyperref[der:matter:su3:closure]{in the appendix}; the trace
normalization and quadratic-Casimir calculation are at
\hyperref[der:matter:su3:casimir]{the separate derivation}.
%
\begin{equationcard}
\phantomsection\label{card:matter:gellmann}
\textbf{Gell--Mann fundamental matrices and the quadratic Casimir.}
The classical traceless-Hermitian matrix basis, normalized by
$\operatorname{tr}(t_at_b)=\delta_{ab}/2$, is realized in the
specified three-dimensional complex rim carrier.  Its fundamental
Casimir has value $C_2=4I_3/3$.  The name is historical; the present
contribution is the exact selection of carrier and the typed derivation.
The statement is \hyperref[thm:matter:generators:su3]{the preceding
theorem}; the proofs are
\hyperref[der:matter:su3:closure]{Lie closure} and
\hyperref[der:matter:su3:casimir]{normalization}.
\end{equationcard}

\begin{proposition}[Representation generators are not raw derivations]
\label{prop:matter:generators:notder}
The eight complex-linear generators act on the chosen rim carrier but
are not thereby Leibniz derivations of the seventeen-dimensional raw
nonassociative algebra.  Indeed, the real-linear zero-extension $D_1$ of
$t_1$ to $V_{17}$ satisfies
\begin{equation}
D_1(e_4e_5)-D_1(e_4)e_5-e_4D_1(e_5)=\frac12e_0\ne0.
\label{eq:matter:generators:raw-obstruction}
\end{equation}
The independently classified raw derivation space has real dimension
six, not eight.  No map of the eight displayed matrices into raw
Leibniz derivations is asserted.
\end{proposition}
The ordered RAW289 witness and its precise extension rule are supplied
at \hyperref[der:matter:su3:notder]{the appended counterexample}.

\begin{figure}[htbp]\centering
%
\begin{tikzpicture}[scale=0.85,>=Latex,
point/.style={circle,draw=black!65,fill=teal!12,minimum size=1cm,font=\small},
every node/.style={font=\small}]
\node[point] (a) at (0,2.7) {$f_0$};
\node[point] (b) at (-2.8,-0.5) {$f_1$};
\node[point] (c) at (2.8,-0.5) {$f_2$};
\draw[thick,blue!70!black] (a) -- node[left] {$t_1,t_2$} (b);
\draw[thick,blue!70!black] (a) -- node[right] {$t_4,t_5$} (c);
\draw[thick,blue!70!black] (b) -- node[below] {$t_6,t_7$} (c);
\node[align=center,font=\scriptsize] at (0,-1.85) {Diagonal matrices $t_3,t_8$ act at vertices.\\Computed support; schematic positioning only.};
\end{tikzpicture}

\caption{Computed support of the off-diagonal fundamental matrices;
node placement is schematic.  The diagonal generators are not
transitions and the diagram is not a particle-interaction graph.}
\label{fig:matter:su3:support}
\end{figure}

This is a candidate $SU(3)$ representation, not evidence for eight
gluon fields.  A local connection, a gauge-covariant action, a field
energy and a physical measurement map would be additional structures;
none follows from the above finite matrix identities alone.

The skew-Hermitian Lie generator \(it_1\) itself, with the same
zero-extension convention, has Leibniz defect \(-p_-\) on
\((e_4,e_4)\); see \hyperref[der:matter:su3:skewdefect]{the ordered calculation}.

Among all real linear combinations of the eight zero-extended
skew-Hermitian generators, the raw derivations form exactly one
line, generated by \(i(t_1-t_5+t_6)\) with the displayed frame and
normalization. Each individual generator fails the product rule.
The \hyperref[der:matter:su3:defectrank]{rank certificate} uses every
ordered raw basis pair.

%
\subsection{Generators, action and normalization of the candidate doublet}
\label{sec:matter:generators:two}
Use the independently obtained complex orthonormal frame $(u_0,u_1)$
of $W_2$.  Let $\mathsf M^w_{ab}u_c=\delta_{bc}u_a$ be its complex
matrix units, where $0\le a,b\le1$.  Define
\begin{equation}
s_1=\tfrac12(\mathsf M^w_{01}+\mathsf M^w_{10}),\qquad
s_2=\tfrac1{2i}(\mathsf M^w_{01}-\mathsf M^w_{10}),\qquad
s_3=\tfrac12(\mathsf M^w_{00}-\mathsf M^w_{11}).
\label{eq:matter:generators:su2}
\end{equation}
They act within $W_2$, commute with its chosen complex structure
$J_w$ (in the real representation), and vanish under the selected
zero-extension outside the doublet.  They do not act as raw products
of basis elements.

\begin{theorem}[The fundamental two-dimensional unitary Lie action]
\label{thm:matter:generators:su2}
The three generators in \eqref{eq:matter:generators:su2} are Hermitian,
traceless and real-linearly independent.  Their skew-Hermitian multiples
$is_\alpha$ span $\mathfrak{su}(W_2,h_w)$.  Explicitly,
\begin{equation}
[s_\alpha,s_\beta]=i\sum_{\gamma=1}^{3}
\varepsilon_{\alpha\beta\gamma}s_\gamma,\quad
\operatorname{tr}(s_\alpha s_\beta)=\frac12\delta_{\alpha\beta},\quad
\sum_{\alpha=1}^{3}s_\alpha^2=\frac34 I_{W_2}.
\label{eq:matter:generators:su2:norm}
\end{equation}
Thus $\exp(i\theta s_\alpha)$ acts unitarily with determinant one
for real $\theta$.  The normalization is a mathematical convention
for the fundamental representation; it is not a measured coupling.
\end{theorem}
The complete matrix multiplication and trace proof is
\hyperref[der:matter:su2:commutator]{given in the appendix}; the
quadratic-Casimir computation is at
\hyperref[der:matter:su2:casimir]{the following derivation}.
%
\begin{equationcard}
\phantomsection\label{card:matter:pauli}
\textbf{Pauli matrices and the fundamental quadratic Casimir.}
The classical matrices $s_\alpha=\sigma_\alpha/2$ act on the separately
defined complex two-carrier.  With
$\operatorname{tr}(s_\alpha s_\beta)=\delta_{\alpha\beta}/2$ their
quadratic sum is $3I_2/4$.  This exact representation identity does
not choose a weak coupling constant or a particle multiplet.
Statement: \hyperref[thm:matter:generators:su2]{the theorem}.
Derivation: \hyperref[der:matter:su2:commutator]{commutators} and
\hyperref[der:matter:su2:casimir]{Casimir}.
\end{equationcard}

A proposed doublet does not yet identify a physical weak-isospin
doublet.  Neither handedness nor a hypercharge, a local gauge field,
a mass spectrum, a charge assignment, or an interaction strength has
been derived.  The generator action here is an exact finite-dimensional
representation of a declared symmetry, with those further claims
explicitly excluded.

%
\subsection{A selected one-dimensional charge action}
\label{sec:complete:14:6}
On the five selected complex modes assign weights \((-1/3,-1/3,-1/3,1/2,1/2)\). The trace-free line so obtained commutes with the colour and doublet actions. The ratio of quadratic traces to the doublet Cartan generator is \(5/3\) for this normalization, including on the even exterior sector. An independent choice of coupling is still required.
\par\noindent\hyperref[der:complete:14:6]{Complete derivation and hypotheses.}
\begin{equationcard}\textbf{Quadratic charge trace}. The trace ratio is unchanged on the selected even exterior sector because both trace-free squared norms acquire the same factor. \hyperref[der:complete:14:6]{Derivation.}\end{equationcard}

%
\subsection{The mixed space of complex links}
\label{sec:complete:14:7}
Treat the two rim sectors as source and target. The mixed carrier consists of complex-linear maps \(X:W_2\to N_c\); an input doublet returns a colour column. The action is \(X\mapsto g_c X g_w^{-1}\). Its six complex components cannot be read as the five components of a vector on the direct sum.
\par\noindent\hyperref[der:complete:14:7]{Complete derivation and hypotheses.}

%
\subsection{The two quadratic Casimirs}
\label{sec:complete:14:8}
The same mixed vector has simultaneous Casimir values \((4/3,3/4)\) for the selected colour and doublet actions. On the direct sum no vector has both nonzero eigenvalues simultaneously. This pair of readings distinguishes the representations even when only a small collection of test states is available.
\par\noindent\hyperref[der:complete:14:8]{Complete derivation and hypotheses.}
\begin{equationcard}\textbf{Quadratic Casimir}. The product of the two Casimirs is the identity on mixed links and zero on the direct sum. \hyperref[der:complete:14:8]{Derivation.}\end{equationcard}

%
\subsection{Multiplicity and the commuting operators}
\label{sec:complete:14:9}
For several labelled copies of the mixed space the internal action acts identically on each. It resolves a colour or doublet component within a copy, while its Casimirs leave the copy label undetermined. Arbitrary rotations of the copy labels preserve both Casimirs.
\par\noindent\hyperref[der:complete:14:9]{Complete derivation and hypotheses.}

%
\subsection{Even exterior states and the commuting actions}
\label{sec:complete:14:10}
Use the previously defined exterior construction on the chosen five modes and restrict to even occupation. Its sixteen complex basis states have six possible ordered pairs of colour and weak occupation. This counting does not introduce a second quantization law for the raw product.
\par\noindent\hyperref[der:complete:14:10]{Complete derivation and hypotheses.}

%
\subsection{Coloured states and colour singlets}
\label{sec:complete:14:11}
In the even exterior sector twelve basis states carry a fundamental or dual colour representation and four are colour singlets. The colour Casimir has corresponding eigenvalues \(4/3\) and zero. The multiplicities refer to this particular finite representation.
\par\noindent\hyperref[der:complete:14:11]{Complete derivation and hypotheses.}
\begin{figure}[htbp]\centering\begin{tikzpicture}[x=.8cm,y=.35cm]
\foreach \i/\v/\k in {1/1/00,2/3/20,3/6/11,4/1/02,5/2/31,6/3/22}{\fill[blue!55] (\i-.3,0) rectangle (\i+.3,\v);\node[above] at (\i,\v){\v};\node[below] at (\i,0){\k};}
\end{tikzpicture}\caption{Even exterior-state multiplicities by colour and weak occupation (two digits).}\end{figure}

%
\subsection{Charge and chirality tests for candidate matter}
\label{sec:complete:14:12}
The charge carried by an exterior word with occupations \((i,j)\) is \(-i/3+j/2\). A weak doublet resolves two weights under the weak Cartan generator. These tests classify candidate representation weights; they supply neither a spacetime chirality operator nor a count of independently observed flavours.
\par\noindent\hyperref[der:complete:14:12]{Complete derivation and hypotheses.}

\begin{center}\small
\begin{tabular}{ccrcc}\toprule
Colour occupation & Weak occupation & Dimension & $Y$ & $Q$ values\\\midrule
0&0&1&0&0\\
2&0&3&$-2/3$&$-2/3$\\
1&1&6&$1/6$&$2/3,-1/3$\\
0&2&1&1&1\\
3&1&2&$-1/2$&$0,-1$\\
2&2&3&$1/3$&$1/3$\\\bottomrule
\end{tabular}
\end{center}
Each row uses the same selected five-mode representation. The dimensions
sum to sixteen. The mixed and cubic trace cancellations are evaluated in
\hyperref[der:complete:14:12]{the exterior-weight calculation}.

%
\subsection{Colour singlets in two- and three-body tensor sectors}
\label{sec:complete:14:13}
A colour--dual-colour tensor has one invariant trace channel and an eight-dimensional traceless complement. Three fundamental colour factors have an alternating singlet. These constructions give precise tests for candidate meson and baryon representation types. They carry no binding energy or confinement dynamics.
\par\noindent\hyperref[der:complete:14:13]{Complete derivation and hypotheses.}

%
\subsection{Exchange symmetry and the adjoint sector}
\label{sec:complete:14:14}
Exchange of two identical colour slots separates symmetric and alternating tensors. Conjugation on traceless endomorphisms instead gives the adjoint colour representation. The dimension eight classifies generator directions; particle interpretation requires independent propagation and field degrees of freedom.
\par\noindent\hyperref[der:complete:14:14]{Complete derivation and hypotheses.}

%
\subsection{Ordered arm marks before central closure}
\label{sec:complete:14:15}
Preserve the arm of origin, the ordered pair, its sign and the root difference before forming a central read. On the three positive cyclic pairs the central output is identical. The full marked record separates them even when every subsequent observation of that output agrees.
\par\noindent\hyperref[der:complete:14:15]{Complete derivation and hypotheses.}

%
\subsection{The exact dimension lost by closing arm-labelled links}
\label{sec:complete:14:16}
Write \(H=\operatorname{Hom}(W_2,N_c)\). The closed read of three arm-labelled links is their sum in \(H\). It has rank six and loses exactly twelve complex dimensions. This twelve counts invisible differences among labelled links.
\par\noindent\hyperref[der:complete:14:16]{Complete derivation and hypotheses.}

%
\subsection{Supplementary readers and constructive recovery}
\label{sec:complete:14:17}
A supplementary linear observation permits full recovery precisely when it separates all twelve invisible directions of the closed read. In particular a reversible postprocessing of the six-dimensional output alone cannot restore the original labels.
\par\noindent\hyperref[der:complete:14:17]{Complete derivation and hypotheses.}

Two relative differences also complete the sum over the complex
numbers. Their determinant is \(3^6\) on the six-component link
carrier. The \hyperref[der:matter:tag-differences]{inverse and
characteristic-three control} specify the dependence on the field.

%
\subsection{Generation, mass and mixing require further data}
\label{sec:complete:14:18}
Equivalent copies permit a multiplicity-space mass operator while leaving its eigenvalues undetermined. Even if a Hermitian mass operator is selected, mixing requires a second physically identified reference basis or a second operator. The count of copies alone fixes neither spectrum nor angle.
\par\noindent\hyperref[der:complete:14:18]{Complete derivation and hypotheses.}

The \hyperref[der:event:branch:policies]{two admissible branch policies}
already distinguish past-record recovery from selection of a future
event on the same input. At the positive root seed the two legal
successors carry different marked data. Neither policy assigns an
eigenvalue or a basis to the multiplicity operator used here. The
\hyperref[der:cells:left-port-smith]{ordered arm-port stack} recovers
labelled rim coefficients, while the
\hyperref[der:complete:14:16]{closed link reader} has a
twelve-complex-dimensional kernel. These recoveries therefore concern
different observations.

%
\subsection{Coupling to the selected connection}
\label{sec:complete:14:19}
A connection acting on a mixed link differentiates its target and dual source indices with opposite signs. The formula is conditional on the connections introduced in the field section. The representation action alone supplies no energy scale or coupling value.
\par\noindent\hyperref[der:complete:14:19]{Complete derivation and hypotheses.}

%
\subsection{Classification of the representation claims}
\label{sec:complete:14:20}
The rim clock determines the stated carrier projectors; the chosen complex structures admit the triplet and doublet actions. Their tensor and exterior representations have exact dimensions, charges under the selected normalization and specified information losses. The physical identification of a field, generation or particle requires an observable that descends to the recorded data and dynamics that realizes it.
\par\noindent\hyperref[der:complete:14:20]{Complete derivation and hypotheses.}

%
\subsection*{Notation for internal representation carriers}
\label{sec:matter:notation}
\begin{longtable}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule Symbol & Carrier and meaning\\\midrule\endfirsthead
\toprule Symbol & Carrier and meaning\\\midrule\endhead\(Y,T_3,H,C,R,Z_a\)&Selected charge and weak Cartan generators, mixed link space, closure map, supplementary reader and zero-extended skew generators in their indicated domains.\\
\bottomrule\endlastfoot
$V_{17},e_0,\ldots,e_{16},p_\pm$ & Previously fixed nonassociative real algebra, its lower-case basis, unit and anchor idempotents.\\
$R_{\rm addr},I_R,U$ & Previously fixed 12-real-dimensional rim, its identity and orthogonal address clock; $U\ne L_{e_{16}}$.\\
$\Pi_c,N_c,J_c,h_c$ & Negative-half-return projector, three-complex-dimensional carrier, its $U^3$ complex structure and inherited Hermitian form.  $N_c=N_-$.\\
$\Pi_0,\Pi_\pi,\Pi_w,W_2,J_w,h_w$ & Positive-return fixed-line projectors, complementary rank-four projector, independent complex doublet, its $(U^4-U^8)/\sqrt3$ complex structure and coefficient form.\\
$f_j,u_b$ & Real normalized antipodal frame ($0\le j\le5$) and normalized complex doublet frame ($b=0,1$); $f_j$ is the earlier quantum notation.\\
$\mathsf M^c_{jk},\mathsf M^w_{ab}$ & Declared complex matrix units on $N_c$ and $W_2$, respectively; not raw algebra elements.\\
$t_a,s_\alpha$ & Hermitian normalized fundamental generators for $\mathfrak{su}(3)$ ($a=1,\ldots,8$) and $\mathfrak{su}(2)$ ($\alpha=1,2,3$); no physical coupling inferred.\\
$f_{abc},\varepsilon_{\alpha\beta\gamma}$ & Real $\mathfrak{su}(3)$ structure constants in the selected basis and the three-dimensional alternating symbol.\\
$D_1$ & Only in the raw-derivation counterexample: the zero-extension to $V_{17}$ of the real representation of $t_1$; not a derivation.\\
$\operatorname{tr},\dagger,\mathsf T$ & Complex trace, Hermitian adjoint and coefficient transpose; each typed to its carrier.\\
\(X_1,X_2,X_3,S,A,B\) & In the tagged-link reconstruction, three complex link matrices, their sum and the two ordered differences.\\
\(Y,T_3,Q\) & Selected charge, doublet Cartan and their sum on the declared even exterior representation.\\
\end{longtable}

\clearpage%
\appendix
\section{Relational foundations}
\phantomsection\label{proof:review:foundation:SA01-01-1}
\begin{proof}
Cardinality is a function on sets. Definition~\ref{FR01_S001_C0002}
does not introduce a set denoted by the antecedent. Hence applying
cardinality to that tag is outside its declared type. The authorization
in Assumption~\ref{FR01_S001_C0003} permits a finite class to be introduced
but assigns no membership criterion or cardinality to the antecedent
itself. Thus no cardinality of the antecedent is obtained. A finite
class introduced under a separate definition can have a cardinality;
that cardinality belongs to the class, not to the antecedent.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S002_C0020}
\noindent\textit{Proof accompanying \hyperref[FR01_S002_C0020]{the result in Section~\ref*{FR01_S002_C0020}}.}\par
\begin{proof}
For any unordered label pair, the image under the restricted
constructor belongs to \(\mathcal R_{\mathrm{pre}}^{(n)}\), which
is disjoint from \(\mathcal A_n\). This proves PR2.

For the second assertion, use a label class with at least three
members and fix one of its labels \(\mathsf a_i\). For each subset
\(X\subseteq\mathcal A_n\), define the broader map to contain the
root tags of all two-element subsets of \(X\). In the single case
\(X=\mathcal A_n\setminus\{\mathsf a_i\}\), also include
\(\mathsf a_i\). This rule has exactly the permitted codomain
and satisfies the elementary-generation condition for every
two-element subset. It changes no root tag and preserves all
the declared type disjointness. However, the additional label
belongs to the image of the complementary subset. The proposed
stronger non-generation statement therefore fails in this model.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S002_C0021}
\noindent\textit{Proof accompanying \hyperref[FR01_S002_C0021]{the result in Section~\ref*{FR01_S002_C0021}}.}\par
\begin{proof}
For each subset $X\subseteq\mathcal A_n$ put
$G_{\mathrm{pair}}(X)=
 \{\eta_{\mathrm{root}}^{(n)}(Q):
                  Q\in\mathcal P_2(X)\}$.
Its values are root tags, so it satisfies the
elementary-generation condition and
$\operatorname{Ind}_{\mathrm{pre}}$; all labels are
disjoint from root tags.
Fix the label $\mathsf a_0$ and set
\[
 G_{\mathrm{extra}}(X)=
 \begin{cases}
 G_{\mathrm{pair}}(X)\cup\{\mathsf a_0\},
          &X=\mathcal A_n\setminus\{\mathsf a_0\},\\
 G_{\mathrm{pair}}(X),&\text{otherwise}.
 \end{cases}
\]
This rule has the same permitted codomain and preserves
every required root-tag inclusion, hence leaves PR2
true. But it violates the displayed independence
condition for $i=0$. The two rules demonstrate that
root disjointness does not settle the stronger
independence question. No additional requirement is
silently inserted into the seed.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S003_C0001}
\noindent\textit{Proof accompanying \hyperref[FR01_S003_C0001]{the result in Section~\ref*{FR01_S003_C0001}}.}\par
\begin{proof}
Choose the first entry of an ordered pair of distinct labels.
There are \(n\) choices. For each first entry, precisely \(n-1\)
labels can occur as the second entry. Hence there are \(n(n-1)\)
ordered pairs with distinct entries.

The map that forgets the order sends each such ordered pair
\((x,y)\) to the unordered pair \(\{x,y\}\). Each unordered
pair has exactly two preimages, namely \((x,y)\) and \((y,x)\).
These preimages are distinct because \(x\ne y\).
Conversely, no ordered pair with different contents can map to
the same two-element set. Thus the ordered pairs are partitioned
into disjoint two-member classes, one for every unordered pair.
Dividing their count by two gives the asserted pair count,
including the empty pair class when \(n=1\).

The root constructor is a bijection from the unordered pair
class to its tagged copy by Definition~\ref{FR01_S002_C0003}.
The two classes have the same cardinality, completing the proof.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S003_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S003_C0002]{the result in Section~\ref*{FR01_S003_C0002}}.}\par
\begin{proof}
By Theorem~\ref{FR01_S003_C0001}, PR3 is exactly
\begin{equation}
 \frac{n(n-1)}2>1.
 \label{FR01_S003_C0002_E01}
\end{equation}
If \(n=1\), the left side is zero. If \(n=2\), it is one.
Neither satisfies PR3.

For \(n=3\), the left side is three, which satisfies PR3.
For all integers \(n\geq3\) the expression is at least three,
since \(n\geq3\) and \(n-1\geq2\).
The set of positive integers satisfying PR3 is therefore exactly
the set of integers at least three. Its least member exists and
equals three. Applying the explicit minimality selection PS1
gives the conclusion.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S003_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S003_C0003]{the result in Section~\ref*{FR01_S003_C0003}}.}\par
\begin{proof}
A class of four labels has six unordered pair-roots by
Theorem~\ref{FR01_S003_C0001}. It satisfies PR3 and the
typed definitions but does not have three labels. This proves
that the minimum selection has substantive content.

For the second assertion, the pair count is zero for one label,
one for two labels and at least three for every larger class.
It never equals two.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S003_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S003_C0005]{the result in Section~\ref*{FR01_S003_C0005}}.}\par
\begin{proof}
Deleting any one of the three labels leaves a two-element
subset. Deleting distinct labels leaves distinct subsets:
if the omitted labels differ, one of them belongs to the
subset omitting the other but not to its own complementary
subset. There are exactly three two-element subsets by
Theorem~\ref{FR01_S003_C0001}. The three complementary
subsets therefore exhaust the pair class. Injectivity of
the constructor makes their root tags distinct, and
surjectivity makes them exhaustive in the root class.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S003_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S003_C0006]{the result in Section~\ref*{FR01_S003_C0006}}.}\par
\begin{proof}
A bijection of the label class maps distinct labels to distinct
labels and therefore maps every two-element subset to a
two-element subset. Its inverse induces the inverse map on
the pair class. Composing this induced pair bijection with the
root constructor and its inverse gives a bijection of the
root class. It preserves origin correspondence by construction.
Any origin correspondence-preserving map must send the tag of a pair to
the tag of its renamed pair. Since the tags exhaust the root
class and are unique for each pair, this prescription determines
the map uniquely.

For complementary origin correspondence, renaming the two labels different
from \(\mathsf a_u\) gives precisely the two labels different
from the renamed \(\mathsf a_u\), because the renaming is
bijective. Hence the complementary index is carried along
with its omitted label.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0001}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0001]{the result in Section~\ref*{FR01_S004_C0001}}.}\par
\begin{proof}
An injective encoding sends distinct roles to distinct tags.
A class with fewer than two members cannot contain both images.
Assign the direct-readability role to \(\mathfrak b_{\mathrm d}\) and the
mediated-return role to \(\mathfrak b_{\mathrm m}\). Their declared
inequality makes the assignment injective and its image has two
members. Thus two tags suffice and no smaller class suffices.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0003]{the result in Section~\ref*{FR01_S004_C0003}}.}\par
\begin{proof}
Existence makes evaluation at the specified pair meaningful. By the
second requirement its value is one of precisely two distinct tags.
The third requirement excludes the mediated-return tag; hence the
only remaining value is the direct-readability tag. The fourth
requirement excludes all other inputs. The resulting domain and
value agree exactly with Definition~\ref{FR01_S004_C0002}.
Conversely, PR4 supplies the stated pair, its value in the boundary
class, its inequality to the mediated tag, and the singleton domain.
This proves both implications. The proof of the value did not use the
fourth requirement, which is needed for equality of partial rules.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0004]{the result in Section~\ref*{FR01_S004_C0004}}.}\par
\begin{proof}
If existence is removed, the empty rule satisfies all remaining
restrictions and has no return value. If the restriction of the value
to the boundary class is removed, enlarge the ambient output class by
one new tag \(z\) distinct from both boundary tags and assign \(z\) to
the mediated pair only. This satisfies existence, non-stagnation and
exclusive domain, but not the prescribed return value.
If non-stagnation is removed, assign \(\mathfrak b_{\mathrm m}\) to the
mediated pair only. The value then exists and belongs to the boundary
class without returning to direct readability. Finally, if exclusivity
of the domain is removed, keep the required return and additionally
assign \(\mathfrak b_{\mathrm d}\) to the direct-readability pair.
The first three conditions hold but the resulting domain is not a
singleton. These four countermodels exhibit the distinct work done
by the four conditions. The enlarged output class in the second
countermodel is used only to test removal of the output restriction.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0005]{the result in Section~\ref*{FR01_S004_C0005}}.}\par
\begin{proof}
The graph of a function consists of the input-value pairs for inputs
in its domain. The singleton domain and its prescribed value give the
stated graph and image. Each of the two entries of an ordered boundary
pair has two choices, so there are four such pairs. Removing the
one defined pair leaves the three undefined pairs:
\((\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm d})\),
\((\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm m})\), and
\((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm d})\).
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0005:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0005]{the result in Section~\ref*{FR01_S004_C0005}}.}\par
\begin{proof}
Any total extension must agree at the already defined mediated pair.
Each of the other three inputs can independently be sent to either
boundary tag. Every such assignment defines a total function and
distinct assignments give distinct functions. Thus the number is
\(2\cdot2\cdot2=8\). Each has domain containing all four inputs,
whereas PR4 specifies exactly one input. None of the extensions is
the partial map itself, and PR4 gives no rule selecting one of them.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0007]{the result in Section~\ref*{FR01_S004_C0007}}.}\par
\begin{proof}
If the inner evaluation is undefined, the corresponding nested
expression cannot be evaluated. Otherwise the inner evaluation
returns \(\mathfrak b_{\mathrm d}\). This tag differs from
\(\mathfrak b_{\mathrm m}\), so the outer input pair cannot equal the
sole defined pair, regardless of the remaining tag. The argument
applies in either position of the inner evaluation.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0007:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0007]{the result in Section~\ref*{FR01_S004_C0007}}.}\par
\begin{proof}
For this independence test consider the two constant predicates on
\(\mathcal B_{\mathrm{pre}}\times\mathcal B_{\mathrm{pre}}\), one
always true and the other always false. Both coexist with precisely
the graph in Proposition~\ref{FR01_S004_C0005}; neither changes that
graph. For an undefined pair the first predicate is true and the
second false. The same alternatives exist at the defined pair.
Thus neither truth value follows from definedness or undefinedness.
These test predicates are not additional selected data. A predicate
of membership in the closure domain could be defined from the graph,
but identifying another predicate with it would be an extra condition.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0010]{the result in Section~\ref*{FR01_S004_C0010}}.}\par
\begin{proof}
For an arbitrary label, applying the rule once gives its complementary
root; applying it to that root gives back the label. For an arbitrary
root, the first application gives the omitted label and the second
returns that root. These two cases exhaust the union. Hence the map
composed with itself is the identity; the map is bijective and is its
own inverse. No object is fixed, since every image belongs to the
other, disjoint class. The orbits are the three pairs
\(\{\mathsf a_u,\mathsf r_u\}\), and each has exactly two members.
For uniqueness, any exchange with the stated origin correspondence condition must
send \(\mathsf a_u\) to \(\mathsf r_u\). Involutivity then forces
\(\mathsf r_u\) to be sent to \(\mathsf a_u\). Since these objects
exhaust the union, the candidate agrees with the displayed rule on its
whole domain.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0011]{the result in Section~\ref*{FR01_S004_C0011}}.}\par
\begin{proof}
Any such involution restricts to a bijection from labels to roots,
and its restriction in the opposite direction must be the inverse
bijection. Conversely, any bijection between these classes together
with its inverse defines an exchange involution on their union.
There are three choices of image for the first label, two for the
second and one for the last. Thus there are six exchanges. Exactly
one obeys complementary origin correspondence by Theorem~\ref{FR01_S004_C0010}.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0012}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0012]{the result in Section~\ref*{FR01_S004_C0012}}.}\par
\begin{proof}
A nonempty proper subset of a three-member set has either one or
two members. The three singleton images of labels are distinct;
the three two-member images of roots are distinct by complementary
origin correspondence. Singleton and two-member images cannot coincide. These
images exhaust all nonempty proper subsets, proving bijectivity.
For a label, its image after exchange is precisely the complement
of its singleton image. For a root, its image after exchange is the
omitted singleton, which is the complement of the root's pair image.
Both cases establish the displayed identity. Ordinary complementation
in a fixed set is involutive: membership in the complement of a
complement is equivalent to membership in the original subset.
This gives a second, representation-level proof of the involution.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0013}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0013]{the result in Section~\ref*{FR01_S004_C0013}}.}\par
\begin{proof}
A bijection sends the complement of a singleton to the complement
of its image singleton. By Proposition~\ref{FR01_S003_C0006}, the
induced root renaming sends the corresponding root to the root of
that renamed pair. Thus renaming and exchange agree in either order
on each label. For a root, both orders give the renamed omitted
label, proving commutation everywhere. In a generic class the
complement of a singleton contains \(n-1\) members. It contains two
if and only if \(n-1=2\), equivalently \(n=3\). At this size every
two-member subset has a singleton complement as well.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S004_C0014}
\noindent\textit{Proof accompanying \hyperref[FR01_S004_C0014]{the result in Section~\ref*{FR01_S004_C0014}}.}\par
\begin{proof}
The first signature takes a pair record, the second an individual
member of a disjoint union, and the third an ordered boundary pair
with a singleton defined domain. The image of the root constructor
lies entirely in the root class; the closure image lies in the
boundary class. The two images are disjoint by the seed typing.
The exchange acts on labels and roots, and neither boundary tag is
an input of that exchange. For independence of the value, retain
all label and root data and their complementary exchange, and compare
the singleton rule returning the direct tag with the singleton rule
returning the mediated tag. Both have the same declared boundary
input and output types. They differ precisely in the return value.
For the converse, retain the selected boundary closure and all
root origin correspondence data, but exchange two root images of the label-to-root
bijection and use its inverse on the root class. This changes the
exchange while preserving the boundary closure and involutivity;
it violates the separate origin correspondence condition. These comparison
models test weakened premises, not alternative selected constructions.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0002]{the result in Section~\ref*{FR01_S005_C0002}}.}\par
\begin{proof}
There are three choices for the first label and exactly two for the
second. For any two-member subset \(\{x,y\}\), its only ordered
representatives are \((x,y)\) and \((y,x)\), distinct because \(x\ne y\).
The root constructor is bijective, so the root fibre has those same two
members. A left inverse would have to assign both ordered representatives
to the same root or unordered pair, which contradicts the definition of a
function. For an injective augmented encoding, the two ordered members
in any one fibre must receive different side tags. A class of fewer than
two tags cannot distinguish them.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0003]{the result in Section~\ref*{FR01_S005_C0003}}.}\par
\begin{proof}
Fix an unordered pair and consider the renaming that interchanges its
two labels and fixes the remaining label. The renaming fixes the pair
as a set, but exchanges its two ordered representatives. If a selector
commuted with this renaming, its chosen representative would have to
be fixed, which neither representative is. Thus no such selector
exists. Without this condition the choices on the three pair fibres
are independent and each has two possibilities, giving \(2^3=8\).
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0005]{the result in Section~\ref*{FR01_S005_C0005}}.}\par
\begin{proof}
A selector chooses one arrow on each of the three unordered pairs.
If every label has one selected arrow leaving it, following the
arrows must produce the three-cycle: there are no loops and a
two-cycle would select both directions on one pair. The three-cycle
has exactly two directions. If not every label has one outgoing
arrow, some label has two: the sum of the three outgoing counts is
three, so a count of zero without a count of two would make the sum
at most two. Choose that label in three ways. The remaining pair
can be oriented in two ways, and these choices produce six distinct
selectors, each with a unique label having two outgoing arrows.
This exhausts the eight choices.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0007]{the result in Section~\ref*{FR01_S005_C0007}}.}\par
\begin{proof}
For each root the complementary pair is uniquely determined by
Corollary~\ref{FR01_S003_C0005}. Its two possible orders have opposite
tags by Definition~\ref{FR01_S005_C0004}. Thus each root--tag record
has precisely one preimage. For the stated inverse, the two labels
with indices \(u+1,u+2\) are exactly those distinct from \(u\).
The first displayed order has forward tag and its reversal has
reverse tag. Applying the record map gives the original root and
tag in either case. Conversely, every input belongs to one of
those six rows and is returned by the inverse. This establishes
both inverse identities and proves minimality of the side alphabet.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0009]{the result in Section~\ref*{FR01_S005_C0009}}.}\par
\begin{proof}
Applying either reversal twice returns its input. A fixed ordered
pair would have equal entries, excluded from the domain; a fixed
orientation would require equal orientation tags, also excluded.
For the equation, reversal leaves the unordered subset unchanged,
hence preserves its root. It interchanges the two orientation
cases. The two coordinates therefore agree on every input.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0010]{the result in Section~\ref*{FR01_S005_C0010}}.}\par
\begin{proof}
Every bijection of the three indices has one of the forms
\(i\mapsto i+c\) or \(i\mapsto c-i\), modulo three. To see exhaustion,
fix the image \(c\) of zero; the image of one is then \(c+1\) or
\(c-1\), and the image of two is forced by bijectivity. In the first
form the difference of indices is unchanged; in the second its
residue is negated, exchanging residues one and two. By the
orientation definition this gives the assertion for every pair.
Root origin correspondence is transported by the induced root renaming proved in
Proposition~\ref{FR01_S003_C0006}; the omitted index follows the
renamed omitted label.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0011]{the result in Section~\ref*{FR01_S005_C0011}}.}\par
\begin{proof}
The root is indexed by the unique omitted label; complementary
exchange sends it to that label. The composite thus forgets order
but retains exactly the omitted label. The two possible ordered
representatives of the other two labels form the entire fibre.
They are interchanged by reversal. This also shows why complementary
exchange and pair reversal must not be identified: the first changes
the type of its input, the second preserves the ordered-pair type.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0013}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0013]{the result in Section~\ref*{FR01_S005_C0013}}.}\par
\begin{proof}
The sixfold bijection has one ordered representative for each of
the three roots at each of the two orientations. Thus exactly three
inputs have either orientation. The first coordinate of the
mediated record is constant, so these are its full fibres. By
Theorem~\ref{FR01_S005_C0009}, reversal changes orientation and
preserves root. Hence it exchanges the two fibres bijectively.
Removing the orientation coordinate leaves precisely
\(\mathfrak b_{\mathrm m}\) for every input.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0015}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0015]{the result in Section~\ref*{FR01_S005_C0015}}.}\par
\begin{proof}
Injectivity requires different images for the two distinct source
tags, so fewer than two target tags cannot suffice. In the selected
two-member target, the image of the mediated type occupies the
first tag. The second tag is the only remaining possible image.
The resulting map is injective and onto, proving attainment of
the bound. If the initial assignment is not fixed, exactly two
bijections exist, related by exchanging the two target tags.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0016}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0016]{the result in Section~\ref*{FR01_S005_C0016}}.}\par
\begin{proof}
Each input has exactly one root and one orientation. In either
coordinate, distinct values determine disjoint fibres whose union
is the whole domain. The joint map is bijective, so each
combination of coordinate values has precisely one preimage.
The two identities follow by evaluating the corresponding
coordinate of Definition~\ref{FR01_S005_C0006} on an arbitrary
input. Thus the common refinement of the two partitions is
precisely the partition into the six individual records.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S005_C0017}
\noindent\textit{Proof accompanying \hyperref[FR01_S005_C0017]{the result in Section~\ref*{FR01_S005_C0017}}.}\par
\begin{proof}
Root preservation restricts the map to each two-member root
fibre. No fixed point means that either member must be sent
to the other. This determines the map on the two members and
hence on every fibre. The stated map has precisely those
values; applying it twice restores both coordinates. It is
therefore a bijection, unique subject to the stated conditions.
By Theorem~\ref{FR01_S005_C0009} it corresponds exactly to the
reversal of the ordered representatives.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0002]{the result in Section~\ref*{FR01_S006_C0002}}.}\par
\begin{proof}
Use the representative \(k\) of \(h\) with \(0\le k<q\).
Since \(h\ne0\), \(1\le k<q\). The condition \(2h=0\) says that
\(q\) divides \(2k\). But \(0<2k<2q\), and the only positive
multiple of \(q\) strictly below \(2q\) is \(q\) itself.
Consequently \(2k=q\); \(q\) is even and \(k=q/2\), with no
other solution. Conversely, for every even positive \(q\),
the residue \(q/2\) is nonzero and doubling it gives zero.
To retain a status outside \(\{0,h\}\) requires \(q\ge3\).
Together with evenness this is equivalent to \(q\ge4\).
For such a size the residue one, for example, is distinct
from zero and \(q/2\). This proves necessity, sufficiency and
uniqueness of the distinguished nonzero residue.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0003]{the result in Section~\ref*{FR01_S006_C0003}}.}\par
\begin{proof}
The classification in Theorem~\ref{FR01_S006_C0002} excludes every
positive size below four, and four attains the bound. For clarity,
at size one there is no nonzero residue. At size two the residue one
returns after doubling but no additional status remains. At size
three the two nonzero residues double to two and one respectively,
neither to zero. At size four, two doubles to zero while one and
three are additional residues. Thus the conditions hold and the
minimum is attained. The value of \(h\) follows from uniqueness.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0004]{the result in Section~\ref*{FR01_S006_C0004}}.}\par
\begin{proof}
In \(\mathbb Z_2\), take \(h=1\); the first two conditions on \(h\)
hold but the class contains no third status. In \(\mathbb Z_3\),
take the designated second residue to be one and the extra residue
to be two. The designated residues are distinct and an extra
status exists, but doubling one does not return to zero.
For every even \(q\ge6\) the classification proves all
non-minimal conditions hold. In these comparisons the boundary
class and its partial closure may remain unchanged: neither
requires a specified status size. The distinction of the roles
does not determine the additional cyclic selection.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0005]{the result in Section~\ref*{FR01_S006_C0005}}.}\par
\begin{proof}
For every member \(x\), the two-element set \(\{x,J(x)\}\) is
an orbit: its entries differ by the absence of fixed points,
and applying \(J\) exchanges them. Two such sets either coincide
or are disjoint, since an intersection identifies the two
members by the involution identity. They partition the finite
set. Its cardinality is therefore twice the number of these
pairs. The orbit of \(s_0\) is \(\{s_0,s_h\}\); the extra member
lies in another two-member orbit. Thus at least four members
are necessary. On four distinct members exchange \(s_0,s_h\)
and exchange the other two; this gives a witness attaining
the bound.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0005:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0005]{the result in Section~\ref*{FR01_S006_C0005}}.}\par
\begin{proof}
Use three distinct members \(s_0,s_h,s_e\). Exchange \(s_0,s_h\)
and fix \(s_e\). This map has square equal to the identity and
returns \(s_h\) to \(s_0\), while \(s_e\) is outside the
distinguished pair. Hence the local second-return property and
an extra status do not exclude size three.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0008}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0008]{the result in Section~\ref*{FR01_S006_C0008}}.}\par
\begin{proof}
For both boundary images to exist, the input statuses must each
belong to \(\{0,2\}\). Of the resulting four ordered pairs, only
the one with both images equal to \(\mathfrak b_{\mathrm m}\)
is in the domain of the closure. Injectivity of the boundary
association makes this exactly \((2,2)\).
Its closure value is \(\mathfrak b_{\mathrm d}\) by PR4.
The residue \(2+2\) is zero modulo four, whose declared boundary
image is that same tag. This proves the compatibility exactly
on the common domain of the two evaluations.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0010]{the result in Section~\ref*{FR01_S006_C0010}}.}\par
\begin{proof}
Repeated application gives \(T^k(m)=[m+k]_4\), by induction
on the nonnegative integer \(k\): the assertion is immediate
at zero, and applying the advance adds one to the residue.
Thus four applications fix every member. For \(k=1,2,3\),
the image of zero is not zero; no smaller positive power is
the identity. The inverse is \(T^3\), so \(T\) is bijective.
The four values of \(T^2\) follow by adding two modulo four.
They show no fixed point, and applying \(T^2\) twice returns
every input. The distinguished pair and its complement are
the two orbits of this involution.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S006_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S006_C0011]{the result in Section~\ref*{FR01_S006_C0011}}.}\par
\begin{proof}
Let \(V^2=T^2\). Then \(V^4\) is the identity and \(V^2\)
has no fixed point. In particular no orbit of \(V\) can have
one or two members. Its orbit lengths divide four; the only
remaining possibility is a single four-member orbit. Since
\(V^2(0)=2\), the first image of zero cannot be zero or two.
If it is one, \(V(1)=2\), \(V(2)=3\) and \(V(3)=0\):
the third image is forced to be the remaining unused status.
If the first image is three, the same reasoning gives the
reverse cycle. Both permutations square to the specified
half-return, as direct application verifies.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0002]{the result in Section~\ref*{FR01_S007_C0002}}.}\par
\begin{proof}
For a given pair \((\mathsf r_u,m)\), the construction supplies
one copy \(\mathsf x_{u,m}\), whose readings are that pair.
If two copies have the same readings, equality of their root tags
implies equality of their root indices, and equality of their
status readings implies equality of their status indices.
Their equality criterion then identifies the copies.
Thus the joint reading is onto and one-to-one. There are four
distinct choices of status for each of the three distinct roots;
the resulting three sets of four copies are disjoint.
This proves the count and the explicit reconstruction.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0003]{the result in Section~\ref*{FR01_S007_C0003}}.}\par
\begin{proof}
The domain of \(\beta_{\mathrm{pre}}\) is exactly \(\{0,2\}\).
At each of these two statuses the three root choices give
three distinct copies, so precisely six copies are in the
domain of the composite. Its values are respectively the
direct and mediated tags, distinct by
Definition~\ref{FR01_S002_C0001}. All copies have the copy
type, disjoint from the boundary type.
The three-to-one reading therefore does not identify the
three preimages with each other or with the boundary tag.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0005]{the result in Section~\ref*{FR01_S007_C0005}}.}\par
\begin{proof}
Every copy has exactly one status, one root index and one
residue \(\operatorname{rep}_3(u)-m\) modulo four. Thus every
copy belongs to exactly one class in each family.
For a fixed status, the three root choices exhaust the
ordinary class. For a fixed root, the four status choices
exhaust its fibre. Given a fixed diagonal index and a fixed
root, the equation \(m\equiv\operatorname{rep}_3(u)-t\pmod4\)
has exactly one status solution. Hence the diagonal contains
one copy from each of the three roots and no others.
Fixing the root and status also specifies one copy by its
equality criterion. These counts establish the cardinalities
and the two intersection identities.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0006]{the result in Section~\ref*{FR01_S007_C0006}}.}\par
\begin{proof}
Membership in the ordinary class fixes \(m\).
Membership in the diagonal class then requires
\(\operatorname{rep}_3(u)\equiv m+t\pmod4\).
The allowed integer representatives are precisely zero,
one and two. If the residue is three there is no solution;
otherwise the residue uniquely determines the root.
For every fixed \(m\), exactly one \(t\) gives residue
three, and the same holds with \(m,t\) interchanged.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0007]{the result in Section~\ref*{FR01_S007_C0007}}.}\par
\begin{proof}
For each fixed \(u\), subtraction of the second coordinate
from \(\operatorname{rep}_3(u)\) is a bijection of the four
residues: applying the same formula twice returns the
original residue. The root coordinate is unchanged.
Thus the displayed transformations are inverse on every
copy. In contrast, neither coordinate alone is sufficient:
the root fibre has four members and the diagonal fibre
has three.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0009]{the result in Section~\ref*{FR01_S007_C0009}}.}\par
\begin{proof}
A map with the two specified readings must send a copy
to the unique copy with unchanged root and advanced status,
by Theorem~\ref{FR01_S007_C0002}. The displayed definition
gives precisely that map. Its inverse subtracts one from
the status. Induction gives its \(k\)-th power as
\((u,m)\mapsto(u,m+k)\) modulo four. Each fibre is visited
in four steps and no positive step smaller than four
fixes its members. The root is unchanged while the status
increases; the diagonal index
\(\operatorname{rep}_3(u)-m\) therefore decreases by one.
Each displayed inclusion is equality by invertibility.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0010]{the result in Section~\ref*{FR01_S007_C0010}}.}\par
\begin{proof}
Two advances add two modulo four. The two exchanged
status pairs are distinct within each of the three fibres,
giving six orbits. Adding two twice adds four and returns
the original status, whereas adding two once never does.
The boundary closure requires two boundary tags and has
only the single declared input pair. A copy and its pulse
image have copy type and are not in that domain.
Thus the pulse and the boundary evaluation are distinct
even at boundary-associated statuses.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S007_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S007_C0011]{the result in Section~\ref*{FR01_S007_C0011}}.}\par
\begin{proof}
The joint root-and-orientation record is bijective
by Theorem~\ref{FR01_S005_C0007}, so the inverse
in the definition exists and selects exactly one
ordered pair. The copy construction is bijective
with root--status coordinates by
Theorem~\ref{FR01_S007_C0002}. Hence composing
these two bijections with the unchanged status
is a bijection, with inverse
$(z,m)\mapsto(\mathsf x_{u,m},o)$ where
$(\mathsf r_u,o)=\operatorname{PairRec}_{\mathrm{pre}}(z)$.
There are four statuses for any fixed root, giving
the asserted fibre count under the first-coordinate
reading. The root reading omits the orientation and
the status reading omits the root, so neither
alone can reconstruct the ordered record.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0002]{the result in Section~\ref*{FR01_S008_C0002}}.}\par
\begin{proof}
Every integer from zero to eleven has a unique quotient
\(m\in\{0,1,2,3\}\) and remainder \(u\in\{0,1,2\}\)
on division by three. This proves the inverse and
bijectivity. Since \(3\equiv-1\pmod4\),
\(p=3m+u\equiv u-m=t\pmod4\).
For the reconstruction formula, four has residues one
modulo three and zero modulo four; nine has residues zero
modulo three and one modulo four. The proposed expression
therefore has exactly the two required residues. If two
integers have both residues equal, their difference is
divisible by three and four and hence by twelve, since
three and four are coprime. The address is unique.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0004]{the result in Section~\ref*{FR01_S008_C0004}}.}\par
\begin{proof}
Adding one to \(3m+u\) increases \(u\) by one if \(u<2\).
At \(u=2\) it gives \(3(m+1)\), with the same formula
valid across the last address by reduction modulo twelve.
This is the carry rule. Reducing the new address modulo
three and four gives the root--diagonal rule. Inductively
the \(k\)-th iterate adds \(k\) to the address. All addresses
return for \(k=12\) and no smaller positive \(k\) returns
even one address; the order is exact. Adding three keeps
the root and advances the quotient status by one, which
is exactly the pulse of Definition~\ref{FR01_S007_C0008}.
Adding four changes only the root coordinate in the
root--diagonal chart; adding six changes only the diagonal
coordinate by two. These are the asserted identities.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0005]{the result in Section~\ref*{FR01_S008_C0005}}.}\par
\begin{proof}
The root--diagonal rule gives the two transport identities
and the three-cycle on each fixed diagonal. The carry rule
sends two members of an ordinary block to the same block
and its last member to the next block. After three steps
all members advance their status together. Adding eleven
is the inverse of adding one modulo twelve. Adding six
twice adds twelve and fixes every address; adding six once
fixes none. Its orbits are thus the six unordered antipodal
pairs. The return after twelve steps is a return of the
selected address only.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0021}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0021]{the result in Section~\ref*{FR01_S008_C0021}}.}\par
\begin{proof}
Residue modulo three identifies four addresses in
the first subset. Of the remaining eight, four are
odd and four are even, proving partition and counts.
Each diagonal triple has one address divisible
by three because adding four increments the residue
modulo three by one. All three addresses share
the parity of $t$, proving the diagonal assertion.
In a basic block, the first address is divisible
by three, the next is odd and not divisible by
three, and the last is even and not divisible
by three when $m$ is even; when $m$ is odd the
last two reverse parity. Thus each block still
contains one of each group. By contrast,
$\{2,3,4\}$ has two members in the even group,
one in the zero-residue group and none in the
odd group. The three-way partition is a selected
address reading, not a fourth primitive partition
or a theorem about primes, additional realization or an arm observer.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0006]{the result in Section~\ref*{FR01_S008_C0006}}.}\par
\begin{proof}
Both address maps take a difference of one or minus one
to a difference of one or minus one, and are bijective.
For a root renaming \(f\), define the transported placement
on the renamed copies by
\(\operatorname{place}'(f(x))=\operatorname{place}_{\mathrm{pre}}(x)\).
Then the induced adjacency and every reading transported
by \(f\) agree with the original relations. Conversely,
hold the placement rule fixed and exchange root indices
zero and one at every status. The copies at addresses
one and two are adjacent; their images at addresses zero
and two are not. Hence an untransported arbitrary renaming
is not an adjacency symmetry. A global reversal changes
the selected successor to its inverse, not the undirected
edge relation.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0008}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0008]{the result in Section~\ref*{FR01_S008_C0008}}.}\par
\begin{proof}
The forward route uses \(\delta_{12}\) steps and the
backward route uses \(12-\delta_{12}\) steps for distinct
copies. Each exists by the successor and its inverse.
A shortest walk cannot repeat a vertex, since deleting
the intermediate closed subwalk would shorten it. A
simple path on the cycle follows one of the two routes:
after choosing the first neighbor, every interior vertex
has only one neighbor other than the previous vertex.
Thus the minimum is the smaller of the two route lengths.
They are equal exactly when the directed residue is six.
For equal copies the empty path has length zero.
This also proves the usual metric properties: symmetry
by route reversal, positivity for distinct copies, and
the triangle inequality by concatenating shortest walks.
No additional meaning is attached to this count.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0010]{the result in Section~\ref*{FR01_S008_C0010}}.}\par
\begin{proof}
Each separation is one integer from zero to six. For
each fixed address, separation zero gives that same
address. For \(1\le d\le5\), the addresses obtained
by adding and subtracting \(d\) are distinct and
exhaust the addresses at separation \(d\).
For \(d=6\) these two addresses coincide.
Multiplying these counts by twelve yields the ordered
row. At positive separation every unordered pair has
two distinct orderings, so division by two gives the
unordered row. The totals are \(66=\binom{12}{2}\)
and \(144=12^2\), respectively, agreeing with the
counts of the full carriers.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0011]{the result in Section~\ref*{FR01_S008_C0011}}.}\par
\begin{proof}
Reversal negates the difference modulo twelve. For
\(1\le d\le5\) the residues \(d\) and \(12-d\)
are different, and negation exchanges them.
At six they coincide. Reversal has no fixed ordered
pair at positive separation since the two entries
are distinct. Thus the orbit counts are half the
ordered counts in Theorem~\ref{FR01_S008_C0010}.
In the antipodal case the loss concerns direction
of the shortest route, not the order of the endpoints:
the ordered pair still determines its first and second
members.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0013}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0013]{the result in Section~\ref*{FR01_S008_C0013}}.}\par
\begin{proof}
By Theorem~\ref{FR01_S008_C0002}, the next diagonal
consists of addresses with residue \(p+1\) modulo four.
The three given addresses all have that residue, are
distinct modulo twelve, and exhaust the triple.
The separation formula gives one, three and five.
Applying the threshold definition gives the row
counts for all seven choices.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0015}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0015]{the result in Section~\ref*{FR01_S008_C0015}}.}\par
\begin{proof}
Any two distinct addresses in a single diagonal triple
differ by four or eight modulo twelve, so their separation
is four. Thus B1 holds exactly for radii at least four.

If the radius is five or six, the preceding support
proposition shows that all three members of the next
diagonal are admitted for every source representative.
The four B2 rows, one for each source diagonal, would
then form a \(4\times3\) array \(M\) with entries in
\(\{-1,+1\}\) satisfying
\begin{equation}
 M\begin{pmatrix}1\\1\\1\end{pmatrix}
       =\begin{pmatrix}0\\0\\0\\0\end{pmatrix}.
 \label{FR01_S008_C0015_E02}
\end{equation}
But each row sum of three unit signs is odd: it is one
of \(-3,-1,1,3\). No such row can sum to zero.
This excludes both larger radii.

At radius four the row support is exactly the pair
at addresses \(p+1\) and \(p-3\). Assign the incidence
weight \(+1\) to the former, \(-1\) to the latter and
zero to the address \(p+5\). These are the prescribed
unit weights on all admitted entries and zero on the
unique excluded entry. The row sums to zero for every
source address. In particular rows for the four
representatives exist, and B1 holds. This supplies a
witness, not just an exclusion of larger radii.
The unique radius in the specified family is therefore four.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0015:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0015]{the result in Section~\ref*{FR01_S008_C0015}}.}\par
\begin{proof}
For any of the seven radii the threshold formula defines
a Boolean predicate on the very same cycle. Thus the
cycle alone permits all seven. Radius five satisfies B1
but fails the full unit-support test. Radius three
has two admitted entries in every next-diagonal row;
the weights \(+1,-1,0\) as in the preceding proof give
B2, but B1 fails because separation four is excluded.
If the unit magnitude condition is removed, radius
five permits a row with nonzero weights \(1,1,-2\)
and sum zero; B1 holds, yet the radius is not four.
If equality of support is removed, a row with entries
\(1,-1,0\) is also balanced at radius five despite its
three admitted pairs, because an admitted entry has
then been omitted. These countermodels identify the
substantive restrictions needed for the conclusion.
No derivation of those restrictions from the boundary
closure or the copy construction has been asserted.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0017}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0017]{the result in Section~\ref*{FR01_S008_C0017}}.}\par
\begin{proof}
Sum the strata of separations zero through four, and
then those of five and six, using
Theorem~\ref{FR01_S008_C0010}. The diagonal contributes
twelve ordered pairs; removing them leaves 96, each
unordered distinct pair counted twice. For each
source copy, one partner has separation zero, eight
have positive separation at most four, two have
separation five and one has separation six.
This gives all the stated counts.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0019}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0019]{the result in Section~\ref*{FR01_S008_C0019}}.}\par
\begin{proof}
The cardinalities of the strata follow from the ordered
census. Appending either of two tags doubles the count;
every base record has exactly the two extensions with
those tags. Surjectivity is immediate; a left inverse
cannot distinguish two preimages of the same base record.
A right selector chooses one tag for each base record,
so such selectors exist. Invariance under the global
tag exchange would require its chosen extension at each
base record to be fixed by the exchange, which never
occurs. Finally, to retain two distinct choices above
each base record needs at least two distinguishable
tags; the extension attains that bound.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0020}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0020]{the result in Section~\ref*{FR01_S008_C0020}}.}\par
\begin{proof}
The placement of Definition~\ref{FR01_S008_C0001}
sends $\mathsf{Ord}_m$ bijectively onto
$\{3m,3m+1,3m+2\}$ modulo twelve.
Translation of both addresses by three preserves
separation, so each count depends only on
$n-m\bmod4$. Comparing the block
$\{0,1,2\}$ successively with
$\{0,1,2\},\{3,4,5\},\{6,7,8\},
\{9,10,11\}$ gives the first rows
\[
 (6,8,2,8),\qquad(0,1,4,1),\qquad
 (0,0,3,0),\qquad(3,0,0,0).
\]
Cyclic translation supplies the remaining rows.
The four strata are disjoint and exhaustive, hence
their entry sums must add to $144$; their
displayed sums do so.

The root coordinate is the address residue
modulo three, so a root fibre has the displayed
four representatives. Each representative has
two distinct fibre neighbours at separation
three and one at separation six. Summing gives
eight and four directed pairs respectively.
At the declared threshold four, precisely the
first eight are admitted. The entire theorem
is an exact census of the selected finite relation;
the threshold and the placement remain stated choices.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S008_C0022}
\noindent\textit{Proof accompanying \hyperref[FR01_S008_C0022]{the result in Section~\ref*{FR01_S008_C0022}}.}\par
\begin{proof}
An automorphism of the undirected cycle sends
address zero to one of twelve possible addresses
$c$. Its image of address one must be one of
the two neighbours $c+1$ and $c-1$. Once those
two images are fixed, preservation of adjacency
and injectivity forces the image of address two,
and successively of every remaining address;
the images are $c+r$ or $c-r$ respectively.
Each displayed map is an adjacency automorphism,
and all twenty-four are distinct. To preserve
the directed successor one must satisfy
$f(r+1)=f(r)+1$ at every address; only the
translation family has that property.
The final sentence is the typed-placement
distinction already proved in
Proposition~\ref{FR01_S008_C0006}.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0002]{the result in Section~\ref*{FR01_S009_C0002}}.}\par
\begin{proof}
Writing \(\delta=\delta_{12}(x,y)\), the difference
\(s-p-\delta\) is divisible by twelve and hence by four.
Thus the sum \(p+s\) is congruent to \(2p+\delta\)
modulo four. Interchanging the two addresses does not change
their sum. Reduction modulo two eliminates \(2p\), so the
sum has the parity of \(\delta\). The undirected separation
is either \(\delta\) or \(12-\delta\), both having the same
parity. For example, the ordered address pairs \((0,1)\)
and \((1,2)\) have the same separation one but sum residues
one and three. Hence parity alone does not determine the
full residue.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0003]{the result in Section~\ref*{FR01_S009_C0003}}.}\par
\begin{proof}
Fix a directed residue \(\delta\in\{0,\ldots,11\}\).
Each choice of first address \(p\) uniquely specifies the
second address \(s=[p+\delta]_{12}\), so there are twelve
ordered pairs with this directed residue. Of the twelve
first addresses, six are even and six are odd.
By Proposition~\ref{FR01_S009_C0002}, the sum residue
is \([\delta]_4\) for the six even first addresses and
\([\delta+2]_4\) for the six odd first addresses. These
residues are distinct and have the parity of \(\delta\).

For every positive separation below six there are two
directed residues \(d\) and \(12-d\). Each contributes six
pairs to each of the two sum residues having parity \(d\).
For separation zero and separation six there is just one
directed residue, contributing six pairs to each even
sum residue. These observations give every entry in the
displayed table, with no further enumeration assumption.
Summing its first five rows gives the admitted counts
and summing the final two rows gives the excluded counts,
under the radius-four conditions of the preceding section.
The column sums on the full domain are all thirty-six.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0005]{the result in Section~\ref*{FR01_S009_C0005}}.}\par
\begin{proof}
The difference of the shifted addresses is congruent
to the original difference modulo twelve, while their
sum is congruent to the original sum plus \(2h\) modulo
four. Separation is a function of the directed residue,
and acceptance is a function of separation. The \(k\)-th
iterate of \(\Sigma_2\) adds \(2k\) to each address.
It fixes an ordered pair precisely when \(12\mid 2k\),
since already its first coordinate must return. The
least positive such \(k\) is six. The first six iterates
are therefore distinct, and the seventh repeats the
first. This proves the exact orbit length on either
domain.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0006]{the result in Section~\ref*{FR01_S009_C0006}}.}\par
\begin{proof}
Necessity follows from Proposition~\ref{FR01_S009_C0005}
with \(h=2\).
For sufficiency, let the two ordered address pairs be
\((p,s)\) and \((p',s')\), with common directed residue
\(\delta\) and common sum residue. The sum formula in
Proposition~\ref{FR01_S009_C0002} gives
\(2p+\delta\equiv 2p'+\delta\pmod4\), hence
\(p'\equiv p\pmod2\).
Their first-address difference is therefore an even
integer modulo twelve, so there is a unique
\(j\in\{0,\ldots,5\}\) with \(p'\equiv p+2j\pmod{12}\).
Their common directed residue implies
\(s'\equiv p'+\delta\equiv s+2j\pmod{12}\).
Thus the second pair is the \(j\)-th iterate of the first
under \(\Sigma_2\).
Conversely the directed residue and first-address parity
determine the sum residue by the same formula. This
proves the equivalence of the two invariant descriptions.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0007]{the result in Section~\ref*{FR01_S009_C0007}}.}\par
\begin{proof}
On the admitted domain the separation and direction tag
jointly determine the directed residue, namely
\([\ell(d,o)]_{12}\). Conversely the directed residue
determines separation and the direction tag. By
Theorem~\ref{FR01_S009_C0006}, equality of the three
signature coordinates is therefore equivalent to
membership in the same two-step orbit.
The admitted directed residues are
\(0,1,2,3,4,8,9,10,11\), nine possibilities. For each
there are exactly two attained sum residues by the
proof of Theorem~\ref{FR01_S009_C0003}. Hence there
are eighteen signatures and each fibre has six members.
The parity identity ensures that \(k-\ell(d,o)\) is
even, so its residue modulo four is zero or two.
Dividing that representative by two gives the unique
\(a\in\{0,1\}\) satisfying the displayed congruence.
The proposed address pair has the required directed
residue and sum residue, hence the required signature.
The orbit equivalence proves that its six shifts
recover exactly the fibre.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0008}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0008]{the result in Section~\ref*{FR01_S009_C0008}}.}\par
\begin{proof}
For deletion of separation compare address pairs
\((0,1)\) and \((1,4)\). Both have sum residue one
and forward direction, but their separations are
one and three. For deletion of sum residue compare
\((0,1)\) and \((1,2)\): their separation and direction
agree but their sum residues are one and three.
For deletion of direction compare \((0,1)\) and
\((1,0)\): their separation and sum residue agree
but their directions are opposite. Each pair of
examples consists of admitted records and has
different full signatures. By
Theorem~\ref{FR01_S009_C0007} the compared records
therefore lie in different orbits.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0009]{the result in Section~\ref*{FR01_S009_C0009}}.}\par
\begin{proof}
The one-step statement is
Proposition~\ref{FR01_S009_C0005} at \(h=1\), with
the direction tag unchanged because the directed
residue is unchanged. Reversal leaves the sum and
the undirected separation invariant and negates
the directed residue modulo twelve. At each positive
admitted separation this exchanges the two direction
cases. Equal-entry pairs are fixed by reversal.
Thus the induced one-step permutation on the
eighteen signatures pairs the two possible sum
residues for each of nine directed residues.
The positive-separation signatures occur in eight
reversal pairs, and the two equal-entry signatures
are fixed under reversal. The full simultaneous
shift by any number of steps therefore has nine
orbits on the accepted domain, each of length
twelve, classified by directed residue alone.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S009_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S009_C0010]{the result in Section~\ref*{FR01_S009_C0010}}.}\par
\begin{proof}
The separation-five directed residues are five and
seven, each with two attained sum residues. The
separation-six directed residue is six, with two
attained sum residues. The full-domain orbit theorem
thus gives four and two orbits respectively, each
of length six. Including the eighteen admitted orbits
gives twenty-four, accounting for all \(24\cdot6=144\)
ordered pairs. If \(s\equiv p+6\pmod{12}\), then
\(s+6\equiv p\pmod{12}\). Consequently adding six
to both addresses produces \((s,p)\), exactly
the reversal. It follows that the antipodal reversal
does not exchange the two orbits; it acts within each.
This statement concerns the ordered endpoints, not
the optional route tag of
Definition~\ref{FR01_S008_C0018}.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S010_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S010_C0002]{the result in Section~\ref*{FR01_S010_C0002}}.}\par
\begin{proof}
The declared boundary signature has two distinct
members by Definition~\ref{FR01_S002_C0001}.
The strict plurality requirement PR3 and minimum
selection PS1 yield three labels by the minimality
proof in Theorem~\ref{FR01_S003_C0002}. The bijective
root construction gives three unordered-pair roots,
with explicit complementary indexing in
Definition~\ref{FR01_S003_C0004}.
The cyclic status selection PS2 yields four statuses
by Corollary~\ref{FR01_S006_C0003}.
PS3 specifies one distinct copy for each root at
each status; the reconstruction and count in
Theorem~\ref{FR01_S007_C0002} consequently give
twelve copies. All three summands of the selected
domain are pairwise disjoint by the typed constructions.
Adding their finite cardinalities proves the result.
No value of the final cardinality occurs as a
premise of any of these counting steps.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S010_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S010_C0003]{the result in Section~\ref*{FR01_S010_C0003}}.}\par
\begin{proof}
By the root and copy definitions, root tags are
distinct from labels, boundary tags and copies.
The root of a copy is the value of its origin correspondence
reading; it is not the copy itself. The domain
definition includes the three stated types and
no root-type summand. Thus none of the three roots
is counted in its cardinality.
Adjoining the disjoint root class would increase
the cardinality by exactly three, yielding twenty.
This enlargement changes the stated domain convention;
it is not a consequence of retaining the origin correspondence
reading. Similarly, deleting one of the twelve
copies while retaining every root and status
would give sixteen members and violate the
complete-copy convention PS3.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S010_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S010_C0004]{the result in Section~\ref*{FR01_S010_C0004}}.}\par
\begin{proof}
There are \(\binom n2=n(n-1)/2\) unordered pairs by
the generic pair count in
Theorem~\ref{FR01_S003_C0001}. The root constructor
is bijective and complete copies contribute \(q\)
members for each root. Adding the boundary and
label counts gives the generic formula.
Strict root plurality excludes \(n=1,2\) and holds
for every \(n\ge3\). The classification in
Theorem~\ref{FR01_S006_C0002} gives exactly the
stated allowed values of \(q\). For \(n\ge3\) the
increment
\begin{equation}
 N(n+1,q)-N(n,q)=1+qn
 \label{FR01_S010_C0004_E02}
\end{equation}
is positive. For fixed \(n\), increasing \(q\)
by any positive integer \(j\) increases the count
by \(j\binom n2>0\).
Thus the minimum occurs at the least allowed values
\(n=3\) and \(q=4\), and any other allowed parameter
pair gives strictly more members. Substitution gives
seventeen. For example, \(N(4,4)=30\) and
\(N(3,6)=23\).
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S010_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S010_C0006]{the result in Section~\ref*{FR01_S010_C0006}}.}\par
\begin{proof}
Every ordered pair has a unique first type and a unique
second type because the domain is a disjoint union.
Thus the blocks are disjoint and cover every ordered
pair. For a first type of size \(a\) and a second
type of size \(b\) the block has \(ab\) members:
for each first member all \(b\) second members are
available. Substitution of the three sizes two,
three and twelve gives the table.
The exact closure domain in
Definition~\ref{FR01_S010_C0005} consists of a pair
of boundary tags. All other blocks are outside
that domain. Three other boundary--boundary inputs
are outside it as well. The copy--copy block agrees
with the 144-pair census already obtained, without
thereby assigning any closure value to that block.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0002]{the result in Section~\ref*{FR01_S011_C0002}}.}\par
\begin{proof}
The disjoint label and copy classes have sizes three and
twelve by Theorem~\ref{FR01_S010_C0002}. Thus there are
fifteen inputs, each giving one graph entry with the same
specified marker. The image has one member and all fifteen
inputs belong to its fibre. A total function on a nonempty
set cannot have an empty target, while a singleton target
admits the constant assignment. Distinct inputs have equal
images, so a function of that image alone cannot recover
each original input. The minimality concerns the category,
not an encoding of each input.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0003]{the result in Section~\ref*{FR01_S011_C0003}}.}\par
\begin{proof}
The marker type is disjoint from the boundary, label, root
and copy types by Definition~\ref{FR01_S011_C0001}.
The ambient closure in Definition~\ref{FR01_S010_C0005}
has just one input, the pair of mediated boundary tags.
No repeated non-boundary member gives this pair, so the
corresponding closure expression is undefined.
In contrast the displayed boundary evaluation is defined
and gives the direct boundary tag, distinct from the marker.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0004]{the result in Section~\ref*{FR01_S011_C0004}}.}\par
\begin{proof}
The graph entries are typed: unary entries retain a single
input and its marker, while the boundary entry retains an
ordered input pair and its specified output. The two graph
sizes are fifteen and one. Both are nonempty, and the two
target types differ by PR8. Hence the type-reading fibres
are precisely the two graphs. The encoder of
Theorem~\ref{FR01_S005_C0015} is bijective on the types;
composing with it preserves their distinct images.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0006]{the result in Section~\ref*{FR01_S011_C0006}}.}\par
\begin{proof}
In the first block each of the three labels can be paired
with each of the twelve copies. The reverse block has the
same count. No pair belongs to both blocks, because the
first coordinates would have to belong to disjoint types.
Reversal interchanges the blocks, squares to the identity
and fixes no pair. Its orbits therefore have exactly one
member in each block. The predicate is false at every
member of both blocks by its definition.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0007]{the result in Section~\ref*{FR01_S011_C0007}}.}\par
\begin{proof}
Each of thirty-six reverse-block inputs has two available
Boolean tags with independent choices. All assignments
extend the specified first block; their number is
\(2^{36}\). For example, a predicate false in the first
order and true in the reverse order satisfies the first
restriction but not PR9. If reversal invariance is imposed,
each reverse-block value must equal the first-block value
at the reversed pair. All are then false.
The actual PR9 states both orders and does not need that
additional symmetry premise.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0009]{the result in Section~\ref*{FR01_S011_C0009}}.}\par
\begin{proof}
The pair associated with root \(\mathsf r_u\) consists
of the two labels with indices different from \(u\).
It is the same pair for every copy at that root. Hence
every copy has two origin-linked labels. For a fixed label
there are two roots whose defining pairs contain it.
Each supplies four copies, so the label has eight such
copies. Counting true incidences in the first block
either way gives \(12\cdot2=3\cdot8=24\).
The remaining twelve are false. Reversal duplicates
both counts by the definition of the origin correspondence test.
The assertion about direct readings follows separately
from PR9, irrespective of origin correspondence.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0010]{the result in Section~\ref*{FR01_S011_C0010}}.}\par
\begin{proof}
The arrows from labels end at roots; those from roots
end at copies. Each copy has exactly one incoming root
arrow by construction. A two-arrow path therefore
exists exactly for the labels in the defining pair of
that root. No arrow starts at a copy, so no path can
return from it to a label. Every arrow goes from one
type to the next, and none returns to an earlier type.
Thus a directed cycle is impossible.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0010:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0010]{the result in Section~\ref*{FR01_S011_C0010}}.}\par
\begin{proof}
Keep all those types, arrows and the boundary graph
unchanged. In a comparison structure set the mixed
predicate true at one ordered pair and false elsewhere.
None of the constructor values, generation arrows,
closure inputs or type disjointness has changed.
In particular the absence of a return generation path
persists. PR9 nevertheless fails at that input.
If symmetry is desired, set both that pair and its
reversal true; the same counterexample works.
Thus the implication fails without an additional rule
identifying a true direct reading with a forbidden
generation arrow.

For the converse, the actual construction with PR9
has forty-eight true ordered origin correspondence readings by
Theorem~\ref{FR01_S011_C0009}. These paths persist
despite the false direct readings. This proves that
the two notions are distinct.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S011_C0012}
\noindent\textit{Proof accompanying \hyperref[FR01_S011_C0012]{the result in Section~\ref*{FR01_S011_C0012}}.}\par
\begin{proof}
The ordered type blocks of
Proposition~\ref{FR01_S010_C0006} are disjoint and
give the two sizes. The Boolean counts follow from
Theorem~\ref{FR01_S011_C0006} and
Corollary~\ref{FR01_S008_C0017}. Neither block contains
the unique defined closure input, since it consists of
two mediated boundary tags. Hence undefinedness of closure
coexists with both true and false predicate values.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0003]{the result in Section~\ref*{FR01_S012_C0003}}.}\par
\begin{proof}
At \(n=1\) there is one leaf and no internal node.
For \(n\ge2\), the subtrees of the root have \(i\)
and \(n-i\) leaves. By induction their internal
counts are \(i-1\) and \(n-i-1\). The new root
adds one, giving \(i-1+n-i-1+1=n-1\).
Adding the leaves proves the vertex count.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0004]{the result in Section~\ref*{FR01_S012_C0004}}.}\par
\begin{proof}
There is exactly one tree over a fixed one-entry word.
For a longer word, the root splits the ordered leaves
after a uniquely determined number \(i\) of entries.
Choosing a left tree over the prefix of length \(i\)
and a right tree over the remaining suffix uniquely
specifies the full tree. Distinct split positions or
distinct subtree choices give different trees by the
equality criterion and their leaf counts. Induction
gives the recurrence and shows that the counts do not
depend on the labels.

For the closed form, encode each shape as a balanced
parenthesis string. A leaf is encoded by the empty
string. A node is encoded by an opening parenthesis,
the left subtree code, a closing parenthesis and the
right subtree code, in that order. Induction shows that
the string has one matched pair per internal node and
no prefix with more closing than opening parentheses.
Conversely, a nonempty balanced-count string satisfying
this prefix condition starts with an opening symbol.
Its first return of prefix excess to zero occurs at a
uniquely specified closing symbol. The string between
those first and matched symbols, and the suffix after
the match, both have balanced counts and satisfy the
prefix condition. They determine the left and right
subtree recursively. The empty string specifies a
leaf. Induction verifies that the encoding and
decoding are inverse. Once a shape is fixed, the
ordered leaf word labels it uniquely.

Put \(m=n-1\). For \(m=0\) the only code is empty.
For \(m\ge1\) there are \(\binom{2m}{m}\) strings
with \(m\) opening and \(m\) closing symbols before
imposing the prefix condition. In any string violating
the condition, interchange the two symbols in the
prefix ending at its first excess of one closing
symbol. This reflected prefix now has excess one
opening symbol. The full transformed string has
\(m+1\) openings and \(m-1\) closings.
Conversely any string with those counts ends at
opening excess two and has a first prefix of
opening excess one. Reflecting that prefix gives a
balanced-count string whose first negative excess
occurs at the reflected endpoint. The first-hit
conditions show that these transformations undo
one another. Thus exactly \(\binom{2m}{m-1}\)
balanced-count strings violate the prefix condition.
The desired count is consequently
\begin{equation}
 \binom{2m}{m}-\binom{2m}{m-1}
 =\frac{1}{m+1}\binom{2m}{m}.
 \label{FR01_S012_C0004_E03}
\end{equation}
Substitute \(m=n-1\); the closed form also holds for
\(n=1\).
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0005]{the result in Section~\ref*{FR01_S012_C0005}}.}\par
\begin{proof}
Each of \(n\) positions has seventeen choices.
The fixed-word theorem counts exactly \(c_n\) trees
over each resulting word; different words give
disjoint fibres. Each word has at least one tree,
giving surjectivity. The recurrence gives \(c_1=c_2=1\).
For \(n\ge3\) the distinct splits \(i=1\) and \(i=n-1\)
each admit at least one tree, so \(c_n\ge2\).
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0007]{the result in Section~\ref*{FR01_S012_C0007}}.}\par
\begin{proof}
Each replacement decreases the list length by one.
Initially the first entry is the parsed prefix of
length one. Suppose after \(j-1\) replacements the
first entry is the parsed prefix of length \(j\),
followed by the remaining leaves in their original
order. The next replacement gives the node with
that prefix on the left and leaf \(z_{j+1}\) on the
right. It is exactly the parsed prefix of length
\(j+1\) by the parser recursion. The remaining entries
remain unchanged. Induction proves the statement at
every step and at the final list of length one.
The selection is deterministic at every step.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0008}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0008]{the result in Section~\ref*{FR01_S012_C0008}}.}\par
\begin{proof}
For one entry the leaf reading gives that entry.
Assume the identity for length \(n-1\).
The recursive parser appends the last leaf on the
right of the parsed prefix. Reading the leaves
concatenates the original prefix and last entry,
giving the word. Induction proves the identity,
which implies injectivity.

Every internal node in a parsed tree has a right
leaf by construction. Conversely, a tree with this
property and more than one leaf has at its root a
single right leaf and a left subtree with the same
property. That subtree contains the preceding
entries. Induction on its leaf count identifies it
with their selected parser image. Appending the
last leaf then produces the original tree. This
also holds trivially for a single leaf.
Thus the leaf reading is bijective on the selected
image.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0008:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0008]{the result in Section~\ref*{FR01_S012_C0008}}.}\par
\begin{proof}
Define a comparison parser by retaining the first
leaf as the left subtree of the root and recursively
parsing the remaining word as the right subtree.
At length one use a tagged leaf. The recursion
selects one tree per word and preserves its leaf
reading, by induction. For length at least three
its root has a right subtree with at least two
leaves, unlike the left parser, whose right subtree
is a leaf. The trees differ even with repeated
labels. Both selectors satisfy path uniqueness.
The additional oldest-first rule fixes the left
choice.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0010]{the result in Section~\ref*{FR01_S012_C0010}}.}\par
\begin{proof}
For one entry the two trees are that same leaf.
For a longer word the left parser places the parsed
prefix on the left and the last leaf on the right.
Mirroring places that last leaf on the left and
the mirrored prefix on the right. By induction the
mirrored prefix is the right parser of the reversed
prefix. This is the recursive right parser of the
reversed full word.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0011]{the result in Section~\ref*{FR01_S012_C0011}}.}\par
\begin{proof}
For two leaves the test is exactly the singleton
graph of Definition~\ref{FR01_S010_C0005}.
For a tree with at least three leaves at least one
subtree of the root is an internal node, since two
leaf subtrees would give a two-leaf tree.
A defined root value would require both subtree
values to exist. Any defined internal node gives
\(\mathfrak b_{\mathrm d}\), the only closure output.
Hence that internal subtree would have this value.
But a defined root requires both subtree values to be
\(\mathfrak b_{\mathrm m}\), distinct from
\(\mathfrak b_{\mathrm d}\). This is a contradiction.
Thus no larger tree passes the recursive test.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S012_C0012}
\noindent\textit{Proof accompanying \hyperref[FR01_S012_C0012]{the result in Section~\ref*{FR01_S012_C0012}}.}\par
\begin{proof}
The selected parser is total and injective by
Theorem~\ref{FR01_S012_C0008}. The evaluation
counts follow from Theorem~\ref{FR01_S012_C0011},
which applies also to the selected trees. Each
positive-length word class is nonempty. Hence
there exist selected trees without any defined
boundary evaluation.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0002]{the result in Section~\ref*{FR01_S013_C0002}}.}\par
\begin{proof}
The three distinct pairs of labels are exactly the two-member
subsets of the three-label class. The root constructor is
bijective on these subsets. Each pair has two distinct orders;
one appears in the forward list and the other is its reverse,
by the orientation convention. The sixfold record bijection of
Theorem~\ref{FR01_S005_C0007} retains precisely these two
coordinates. Its reversal identity
(Theorem~\ref{FR01_S005_C0009}) preserves the first and exchanges
the second. Uniqueness is the fibrewise two-member argument
already proved in Proposition~\ref{FR01_S005_C0017}.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0004]{the result in Section~\ref*{FR01_S013_C0004}}.}\par
\begin{proof}
On the unique generator of \(C_2\), the composition is
\[
 (\mathsf a_1-\mathsf a_0)+(\mathsf a_2-\mathsf a_1)
 +(\mathsf a_0-\mathsf a_2)=0.
\]
Every basis coefficient cancels separately. By additivity,
multiplying the input generator by any integer gives the
same zero output. Thus the composition is identically zero.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0005]{the result in Section~\ref*{FR01_S013_C0005}}.}\par
\begin{proof}
Each column records the coefficients of the image of its
basis generator in the target basis. Reading the four
generator formulas gives exactly the arrays above.
Multiplying the first array by an arbitrary coefficient
column gives the stated differences; substitution of the
second array gives zero.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0006]{the result in Section~\ref*{FR01_S013_C0006}}.}\par
\begin{proof}
The coefficient formula of
Proposition~\ref{FR01_S013_C0005} shows that
\(\partial_1(a,b,c)=0\) holds if and only if \(a=b=c\).
Thus the kernel is exactly the multiples of the sum of
the three forward edge generators. This is the image
of \(\partial_2\) by its definition. The coefficient list
of \(\partial_2(k\tau_{012})\) is \((k,k,k)\);
it vanishes only when \(k=0\).

Every output of \(\partial_1\) has zero coefficient sum.
Conversely, given integers \(x,y,z\) with \(x+y+z=0\),
choose the edge coefficients \(a=0,\ b=-y,\ c=x\).
Their output is \((x,y,-y-x)=(x,y,z)\).
Hence every zero-sum list is attained over the integers,
with no division required. Such lists have the two
independent free coordinates \(x,y\); the image of
\(\partial_2\) has the single free coordinate \(k\).
This proves both rank statements.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0007]{the result in Section~\ref*{FR01_S013_C0007}}.}\par
\begin{proof}
The kernel equality and injectivity in
Theorem~\ref{FR01_S013_C0006} give existence and uniqueness
of the filling for every closed chain. If the face is omitted,
the edge map is unchanged but the face-chain group is the
zero group and its boundary image is zero. The displayed
nonzero edge chain therefore remains in the kernel and
is not in the boundary image.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0014}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0014]{the result in Section~\ref*{FR01_S013_C0014}}.}\par
\begin{proof}
Each of the three columns of $M_+$ has coordinate sum two,
so every integer output has even coordinate sum. Direct
integer multiplication yields the stated determinant and
inverse. If $x+y+z$ is even, the three numerators
$x+y-z$, $-x+y+z$, $x-y+z$ are all even, so the inverse
produces integer coefficients. Conversely an odd coordinate
sum cannot lie in the image. The displayed inverse also gives
injectivity. The quotient is the parity homomorphism's
two-element image. The first $1\times1$ minor and the
upper-left $2\times2$ minor both have determinant one;
together with $\det M_+=2$ these determine the Smith
invariants $(1,1,2)$. None of these statements requires
an extra realization of the declared integer coordinates.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0015}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0015]{the result in Section~\ref*{FR01_S013_C0015}}.}\par
\begin{proof}
The cyclic permutation matrix obeys
$P_c^3=I$, $P_c^{\mathsf T}=P_c^2$, and
$I+P_c+P_c^2=\mathbf u\mathbf u^{\mathsf T}$.
Expanding $(I-P_c^{\mathsf T})(I-P_c)$ and
$(I+P_c^{\mathsf T})(I+P_c)$ gives the two stated
Gram matrices and their exact sum. The vector
$\mathbf u$ is fixed by $P_c$, while on the
sum-zero subspace $P_c+P_c^{\mathsf T}=-I$.
The spectral values follow. The norm identity is an
ordinary equality of coefficient squares, an identity only in the explicitly declared coefficient representation.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0009]{the result in Section~\ref*{FR01_S013_C0009}}.}\par
\begin{proof}
There are three choices for each endpoint, giving nine
arrows, of which precisely three have equal endpoints.
A composable pair is uniquely determined by its three
successive endpoints, so its count is \(3^3=27\).
A composable triple is similarly determined by four
successive endpoints, giving \(3^4=81\). The twenty-seven
composable pairs are among \(9^2=81\) ordered pairs.

For a composable triple with endpoints \(i,j,k,l\),
both bracketings give \([i,l]\) by the endpoint rule.
Conversely, an endpoint mismatch prevents the full
composition in either bracketing. Thus composition is
associative on its composable lists. The specified
identities and reversals satisfy the two identity and
inverse laws by direct substitution. These properties
give a groupoid. Induction on the number of arrows shows
that any composable list has the arrow from its initial
to its final object as composite. Equal endpoints give
the identity. Finally the six unequal-endpoint records
correspond to ordered distinct labels, and the pair-record
bijection of Theorem~\ref{FR01_S005_C0007} gives the
desired correspondence.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0010]{the result in Section~\ref*{FR01_S013_C0010}}.}\par
\begin{proof}
For \(i\ne j\), the pair \([i,j],[j,i]\) is composable,
and the specified rule gives \([i,i]\). It has equal
endpoints and is not one of the six nonidentity arrows.
For every object \(i\) such an arrow to a different
object exists. Consequently the identity at each of
the three objects is required by its inverse law.
Identities of distinct objects are distinct endpoint
records. The thin completion provides exactly these
three missing records.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0011]{the result in Section~\ref*{FR01_S013_C0011}}.}\par
\begin{proof}
For every arrow, its represented boundary is the final
vertex minus the initial vertex. This follows from the
three forward formulas, sign reversal, and the identity
case. Summing over a composable list cancels every
intermediate coefficient and leaves only the displayed
difference. The endpoint arrow has that same boundary.
Their difference is therefore in \(\ker\partial_1\),
whose exact description and unique filling were proved
in Theorem~\ref{FR01_S013_C0006}.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S013_C0011:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S013_C0011]{the result in Section~\ref*{FR01_S013_C0011}}.}\par
\begin{proof}
The construction has one face and specifies all of its
local incidence data. Two independently tagged copies
of it may be retained as a disjoint collection, preserving
each local incidence structure. Alternatively choose an
edge of each copy, identify its endpoints in one
specified order and identify the two underlying edges.
The restriction to each individual copy still has its
original incidence and endpoint data, while the combined
collections differ: the latter has a shared edge and
the former has none. Thus the local data alone cannot
choose even whether such an identification occurs.
A joining rule requires additional face indices, compatible
endpoint identifications and orientation conventions.
If several such identifications overlap, compatibility
of their composites also requires separate specification.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0002]{the result in Section~\ref*{FR01_S014_C0002}}.}\par
\begin{proof}
Each pair record is uniquely \((\mathsf r_u,o)\) for a
root index \(u\) and an orientation \(o\).
Each initial copy is uniquely \(\mathsf x_{v,m}\).
The compatibility condition is precisely \(u=v\).
Thus the triple \((u,o,m)\) determines the initial
record \(((\mathsf r_u,o),\mathsf x_{u,m})\), and every
compatible record yields one such triple. These maps
are inverse by the equality criteria for the records.
Counting independent choices gives the displayed
count and the three stated fibre counts.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0004]{the result in Section~\ref*{FR01_S014_C0004}}.}\par
\begin{proof}
Equality of two updates gives equality of the two
initial coordinates and equality of their increased
depths; subtracting one proves equality of the
original traversals. Every image has depth at least
one. Conversely, a traversal at depth \(n\ge1\) is
the update of the traversal with the same initial
coordinates and depth \(n-1\), which belongs to
the class. This gives the stated inverse and the
exact image. Injectivity gives uniqueness of each
predecessor. The update is defined everywhere, hence
each traversal has exactly one successor.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0005}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0005]{the result in Section~\ref*{FR01_S014_C0005}}.}\par
\begin{proof}
Substitution in the two defining formulas proves
the compatibility identity. Iterating it advances
the endpoint by the \(k\)-th successor power.
By the exact cycle order and the address placement
of Theorem~\ref{FR01_S008_C0004}, a copy returns
precisely when the increment of its address is
zero modulo twelve. In particular twelve increments
preserve the endpoint. However the traversals at
depths \(n\) and \(n+12\) have distinct final
coordinates and hence are unequal.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0006]{the result in Section~\ref*{FR01_S014_C0006}}.}\par
\begin{proof}
For an endpoint \(y\), the initial copy is forced
to be \(\operatorname{succ}_{\mathrm{pre}}^{-n}y\),
since the successor is bijective. Its root is
therefore determined as well. There are exactly
two oriented-pair records compatible with that root,
one for each orientation. Both have the given
endpoint, and there are no other compatible
records above it. Thus every endpoint is
attained and each fibre has exactly two members.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0008}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0008]{the result in Section~\ref*{FR01_S014_C0008}}.}\par
\begin{proof}
Reflexivity follows from \(h_0=h_0\) and \(n\le n\).
If two traversals precede each other, their initial
records agree and \(n\le n'\le n\), so their depths
agree. This is antisymmetry. If the first precedes
the second and the second precedes the third, their
initial records coincide and their depths are
ordered by transitivity of the integer order.
Thus the relation is a partial order.
Distinct initial records are incomparable; fixing
one leaves precisely the nonnegative depths in
their usual order. The count of initial records
in Theorem~\ref{FR01_S014_C0002} gives twenty-four
chains. Adding one preserves and reflects the
depth comparison and does not change initial
record equality. Thus the update is an order
embedding with image as in
Theorem~\ref{FR01_S014_C0004}.
Finally within a chain, depth \(n+1\) covers \(n\)
because there is no intermediate integer.
If a larger depth exceeds \(n+1\), the intermediate
depth \(n+1\) exists. This characterizes all covers.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0009]{the result in Section~\ref*{FR01_S014_C0009}}.}\par
\begin{proof}
Any prefix must have the same initial record and
a nonnegative depth at most \(n\). Each such depth
gives one traversal; exactly the \(n\) depths below
\(n\) are strict predecessors. The successor keeps the
initial record and increases depth to \(n+1\), so
the prefix interval gains exactly that successor and
retains every previous member.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0011}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0011]{the result in Section~\ref*{FR01_S014_C0011}}.}\par
\begin{proof}
Any forward path is uniquely specified by
its first copy and its edge count, because
each next copy is the selected successor of
the preceding one. Conversely each such pair
of data gives a path of the indicated finite
length. For that starting copy there are two
compatible pair-orientation coordinates. These are
precisely the two traversals giving the path.
When the pair record is also retained, reading
it together with the first path entry and
edge count reconstructs the triple \((p,x_0,n)\).
Every compatible enriched path yields such
a traversal, and reading its enriched path
recovers the original record. The two
constructions are inverse. Substitution of
\(n+1\) into the path formula proves the
append identity.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0012}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0012]{the result in Section~\ref*{FR01_S014_C0012}}.}\par
\begin{proof}
Traversals with the same initial record and
ordered depths give paths with a common
prefix of the shorter length by the explicit
path formula. Conversely, a pair-record-preserving
prefix relation gives the same pair record,
the same first copy, and ordered edge
counts, hence the traversal order.
For concatenation the shared endpoint is
\(\operatorname{succ}_{\mathrm{pre}}^n x\).
The successive appended terms are
\(\operatorname{succ}_{\mathrm{pre}}^{n+j}x\)
for \(1\le j\le m\), giving the formula
with edge count \(n+m\). The case of zero
edges appends no new entries and obeys
the same statement.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S014_C0013}
\noindent\textit{Proof accompanying \hyperref[FR01_S014_C0013]{the result in Section~\ref*{FR01_S014_C0013}}.}\par
\begin{proof}
Equality in the endpoint class is reflexive,
symmetric and transitive, so it induces an
equivalence relation. Every copy is attained
by a depth-zero compatible traversal, hence the
endpoint map is surjective and its quotient set
is canonically identified with the copy class.
Given a traversal $(p,x_0,n)$, the records
$(p,x_0,n+12k)$ for $k\ge0$ are all distinct
because depth is retained. The twelve-step
return in Theorem~\ref{FR01_S014_C0005}
gives them the same endpoint. Thus the
quotient map has no left inverse recovering
the traversal. The pair record coordinate and
ordered path are retained fields, not values
of the endpoint reading. The unique immediate
predecessor of a \emph{positive-depth traversal}
from Theorem~\ref{FR01_S014_C0004}
must therefore not be confused with the
number of arrival records or possible pair records
of a separately declared site.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0002]{the result in Section~\ref*{FR01_S015_C0002}}.}\par
\begin{proof}
Integer division gives unique \(q\ge0\) and
\(0\le r<12\) with \(n=12q+r\). Uniqueness also
follows by subtracting two such expressions:
\(12(q-q')=r'-r\), whose right side is strictly
between minus twelve and twelve. The only
multiple of twelve in that interval is zero,
so both coordinates agree. Conversely the
stated inverse is a nonnegative integer whose
division record is \((r,q)\).
At fixed \(r\) the fibre is all \(r+12q\)
for \(q\ge0\); at fixed \(q\) it consists of
the twelve integers \(12q,\ldots,12q+11\).
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0003]{the result in Section~\ref*{FR01_S015_C0003}}.}\par
\begin{proof}
If \(n=12q+r\) with \(r<11\), then \(n+1=12q+(r+1)\)
is already its division representation. At \(r=11\)
the increment yields \(12(q+1)\). The statement
for twelve increments follows directly from adding
twelve to the division representation.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0004]{the result in Section~\ref*{FR01_S015_C0004}}.}\par
\begin{proof}
For each \((o,n)\) in the source, inverse successor
iteration gives a unique copy \(x_0\).
The indicated pair record has its root and is compatible;
the constructed traversal ends at \(y\). Reading its
pair-orientation coordinate and depth recovers \((o,n)\).
Conversely any traversal in the fibre has initial
copy \(\operatorname{succ}_{\mathrm{pre}}^{-n}y\)
by bijectivity, and its compatible pair record is
determined by that copy's root and the retained
orientation. The stated map therefore reconstructs
it. Both inverse identities follow. Restriction
to the \(L+1\) allowed depths gives precisely
two traversals for each depth, proving the finite
count as well.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0004:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0004]{the result in Section~\ref*{FR01_S015_C0004}}.}\par
\begin{proof}
A function with a left inverse must be injective:
applying that inverse to equal outputs would
give equal inputs. The two-member fixed-depth
fibres of Theorem~\ref{FR01_S014_C0006} disprove
injectivity there; the full fibres in
Theorem~\ref{FR01_S015_C0004} are even infinite.
For a right selector, choose depth zero and one
fixed orientation at every endpoint, using the
endpoint itself as initial copy. This constructs
a compatible traversal over every endpoint. The
composite with the endpoint is the identity on
the endpoint class, but it reconstructs only
those selected traversals. It does not contradict
the no-left-inverse statement.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0006}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0006]{the result in Section~\ref*{FR01_S015_C0006}}.}\par
\begin{proof}
The explicit inverse in
Theorem~\ref{FR01_S015_C0004} works at every
endpoint and every pair of side coordinates,
proving the first bijection.
The division bijection of
Theorem~\ref{FR01_S015_C0002} replaces full
depth by phase and winding without loss.
In a fixed-depth fibre, two different inputs
must have different side tags, and orientation
distinguishes precisely those two inputs.
For the truncated class the fibre count
\(2(L+1)\) gives the analogous lower bound:
an injective encoding retaining the endpoint
must separate every input in the same fibre.
The orientation--depth pair attains the bound.
On the full class the fibre contains a distinct
traversal for every nonnegative depth and each
of two orientations. A finite tag class cannot
separate even an arbitrarily large finite
subset of such a fibre. Thus no finite uniform
repair is possible.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0007}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0007]{the result in Section~\ref*{FR01_S015_C0007}}.}\par
\begin{proof}
The bijection in
Theorem~\ref{FR01_S015_C0006} identifies the
possible side coordinates over one endpoint
with all triples \((o,r,q)\), with independent
ranges of sizes two, twelve and countably
infinite, respectively. Fixing any two leaves
precisely the stated third range. If the initial
copy is supplied, the placement identity
\[
 \operatorname{place}_{\mathrm{pre}}(y)
 \equiv\operatorname{place}_{\mathrm{pre}}(x_0)+n
 \pmod{12}
\]
determines the unique phase \(r\) by subtraction
and taking its representative. Adding any
multiple of twelve to depth leaves this
identity unchanged, so winding is still lost.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0009}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0009]{the result in Section~\ref*{FR01_S015_C0009}}.}\par
\begin{proof}
The first three fields recover the input directly.
The endpoint is computed from \(x_0,n\) and the
last two fields from \(n\) by definition, so
these fields add no independent choices to
the primary triple. For a fixed copy and depth
exactly two orientations of its root give
compatible pair records. For a fixed pair record, its
root is known and exactly four starting copies
have that root. The depth is unrestricted in
\(\mathbb N_0\) once the other two coordinates
are compatible. These are precisely the three
stated fibres of the deletion readings.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0010}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0010]{the result in Section~\ref*{FR01_S015_C0010}}.}\par
\begin{proof}
The endpoint and phase identities follow from
the twelve-step return and the division record.
The two traversals differ in depth, so their
full-coordinate readings differ by injectivity.
Their enriched paths have different finite
edge counts, so they differ as well.
The winding increments by \(j\) by division.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0010:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0010]{the result in Section~\ref*{FR01_S015_C0010}}.}\par
\begin{proof}
Additivity gives \(f(0)=f(0)+f(0)\), hence
\(f(0)=0\). The residue \(1\) generates
\(\mathbb Z_{12}\) by repeated addition, and
\(12[1]_{12}=[0]_{12}\). Therefore
\begin{equation}
 12f([1]_{12})=f([0]_{12})=0 .
 \label{FR01_S015_C0011_E01}
\end{equation}
Torsion-freeness implies \(f([1]_{12})=0\).
Every residue is a sum of copies of this
generator, so all images vanish.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0012}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0012]{the result in Section~\ref*{FR01_S015_C0012}}.}\par
\begin{proof}
The concatenation formula in
Proposition~\ref{FR01_S014_C0012} gives edge
count \(n+m\) for paths with counts \(n,m\).
For the second assertion fix a copy \(x\).
Its zero-edge path and its twelve-edge forward
path both start and end at \(x\), yet have
different counts. A function on the ordered
endpoint pair \((x,x)\) cannot give both values.
This argument does not assume additivity of
the hypothetical endpoint function.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0014}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0014]{the result in Section~\ref*{FR01_S015_C0014}}.}\par
\begin{proof}
Additivity at equal endpoints gives \(T(m,m)=0\).
Homogeneity makes each one-step reading equal
to \(c=T(0,1)\). Repeated additivity gives
\(T(m,n)=(n-m)c\). Normalization yields
\(12c=1\), hence \(c=1/12\).
The displayed candidate is nonnegative rational
on the stated domain, and direct substitution
verifies each of the three conditions.
Thus it exists and is unique under them.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S015_C0015}
\noindent\textit{Proof accompanying \hyperref[FR01_S015_C0015]{the result in Section~\ref*{FR01_S015_C0015}}.}\par
\begin{proof}
Put \(c_k=T(k,k+1)\). Additivity gives
\(T(m,n)=\sum_{k=m}^{n-1}c_k\) for \(m<n\)
and zero for \(m=n\).
The normalization condition gives
\(\sum_{j=k}^{k+11}c_j=1\) for every \(k\).
Subtracting the equality for \(k\) from that
for \(k+1\) yields \(c_{k+12}=c_k\).
Conversely any nonnegative rational twelve-periodic
sequence with sum one over one period gives
an additive normalized reading by that sum.
For example the weight one on steps with
\(k\equiv0\pmod{12}\) and zero on the other
eleven steps satisfies additivity and normalization,
but not homogeneity. It is not the uniform reading.
If normalization is removed, \(T(m,n)=n-m\)
is additive and homogeneous but differs from
the formula. If additivity is removed,
\(T(m,n)=((n-m)/12)^2\) is nonnegative,
homogeneous and normalized but is not additive.
All examples stay in the declared rational
target and show the asserted dependence
on each condition.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0001}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0001]{the result in Section~\ref*{FR01_S016_C0001}}.}\par
\begin{proof}
Use distinct type tags for labels, boundary records, roots, copies,
orientations, return types, polarity tags and the unary marker.
For brevity the contents of these tagged records are written using
the names introduced in their definitions. We construct the witness
in dependency order.

\emph{Seed and roots.}
Take a generic positive label count \(n\) and the two distinct
boundary tags. Form one separately tagged root for every unordered
distinct pair. The root map is a bijection by construction.
The plurality requirement and its minimum selection give \(n=3\)
by Theorem~\ref{FR01_S003_C0002}; no other numerical count has
been imposed on the labels. Use the root of the complementary
pair as the root with index \(u\):
\begin{equation}
 \eta_{\mathrm{root}}
      (\mathcal A_{\mathrm{pre}}\setminus\{\mathsf a_u\})
 =\mathsf r_u,\qquad u\in\mathbb Z_3.
 \label{FR01_S016_C0001_E01}
\end{equation}
All labels are distinct (PR1), and no root is a label (PR2).
There are three roots, satisfying PR3 and PS1.
The label--root complement exchanges \(\mathsf a_u\) and
\(\mathsf r_u\). It is a fixed-point-free involution.

\emph{Closure and directional records.}
Use the singleton graph
\(\{((\mathfrak b_{\mathrm m},\mathfrak b_{\mathrm m}),
             \mathfrak b_{\mathrm d})\}\).
This realizes PR4; its input and output types are different from
those of root construction, as required by PR5. For distinct labels
\(\mathsf a_i,\mathsf a_j\), retain the root of their unordered
pair and the forward tag if \(j-i=1\) modulo three, otherwise
the reverse tag. This is the selected global cycle of PS4 and gives
all six root--orientation pairs exactly once. Ordered records
are separately tagged, satisfying PR7. Reversal exchanges only
the orientation tag. Retain the mediated record
\((\mathfrak b_{\mathrm m},o)\), with the root coordinate still
available in the full pair record. Use the two distinct return-type
tags and their two distinct selected encoder tags as specified in
Theorem~\ref{FR01_S005_C0015}. This realizes PR8 without
identifying either type with a boundary record.

\emph{Statuses, copies and placements.}
The minimum cyclic status system satisfying the order-two and
additional-status requirements of PS2 is \(\mathbb Z_4\), by
Theorem~\ref{FR01_S006_C0002} and
Corollary~\ref{FR01_S006_C0003}. Its distinguished second-return
status is \(2\). Use the boundary association only on \(0,2\),
with the prescribed images. The compatibility test has exactly
the input \((2,2)\), by
Proposition~\ref{FR01_S006_C0008}.
Attach the separately tagged copy \(\mathsf x_{u,m}\) to each root
and each status, as required by PS3. Use the ordinary, root-fibre
and diagonal partitions of Definition~\ref{FR01_S007_C0004}.
Select the address and successor of PS5 by
\begin{equation}
 p=[3m+u]_{12},\qquad
 t=[u-m]_4=[p]_4,\qquad p\longmapsto[p+1]_{12}.
 \label{FR01_S016_C0001_E02}
\end{equation}
The representative of \(u\) in this formula is in \(\{0,1,2\}\).
The address map is bijective; its third successor power is the
rootwise pulse, and its sixth power exchanges opposite addresses.
The three types comprising the selected member domain are
disjoint, giving \(2+3+12=17\).

\emph{Admissibility and boundary records.}
Use the threshold family and choose its radius by the joint
sector requirements, as proved in Theorem~\ref{FR01_S008_C0015}.
At radius four all distinct pairs in any diagonal are admitted.
For each source address \(p\), the next diagonal has precisely
the three addresses \(p+1,p-3,p+5\) modulo twelve.
The first two are admitted, the last is not. The auxiliary row
with weights \(1,-1,0\) in that order has full admitted support,
unit nonzero weights and sum zero. Thus B1 and B2 hold even if
B2 is required at every source. The predicate takes Boolean tags
and does not extend the closure graph, satisfying PR6.
Keep both outer strata as ordered-pair records, and retain the
two possible side tags of the antipodal extension as separate
records. The sum residue and the accepted signature are defined
by the address formulas of Subsection~\ref{FR01_S009}; they do not
alter the membership of the copy class.

\emph{Mixed types and words.}
Set the Boolean direct relation false on both orders of a label
and a copy, implementing PR9. The origin correspondence relation is still
defined from the complementary root pair; hence the generation
paths and the false direct readings coexist. Assign the distinct
unary marker to every non-boundary member. Its target is not the
target of closure. Use the recursive tagged tree class and the
oldest-first left parser of PS6. These definitions specify trees
and leaf-word readings without declaring a total evaluation.

\emph{Incidence and traversals.}
Retain the three selected oriented label edges, the formal face,
and the integer coefficient lists of
Definition~\ref{FR01_S013_C0003}. The boundary maps are given by
their explicit generator images, and their composite is zero.
The thin endpoint arrow class is obtained from ordered endpoints
with the specified partial composition. For each compatible
pair record and starting copy, retain every finite nonnegative depth.
Use the update and path definitions of
Definitions~\ref{FR01_S014_C0003} and~\ref{FR01_S014_C0010}.
The full-coordinate and its depth division are computed
from those primary fields. If the optional normalized interval
reading is included, the rational formula of
Theorem~\ref{FR01_S015_C0014} satisfies its three stated conditions.

Each step defines its target records or uses a previously defined
class, with no need to change any prior graph, predicate or
equality criterion. All type tags are retained, so coincidences
between printed indices or counts cannot identify different types.
The opaque protocol tag remains outside set operations; it
authorizes the declarations and is not an additional set in this
witness. This establishes the claimed common realization.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0002}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0002]{the result in Section~\ref*{FR01_S016_C0002}}.}\par
\begin{proof}
The counting argument of Theorem~\ref{FR01_S010_C0004}
uses the two boundary tags, the root plurality and minimum label
count, the minimum cyclic status count, one copy per root and
status, and the declared disjoint union. None of the other
choices occurs in its proof.
For explicit comparisons, reverse the global orientation while
transporting its associated records; this preserves the class
sizes. On the same copy class the seven threshold predicates
exist before imposing B1--B2. The distinct right parser of
Proposition~\ref{FR01_S012_C0009} selects different syntax
without changing any member. Omitting the optional incidence
face changes the filling property but not the labels or copies.
Retaining or omitting a traversal record also does not add or
remove a member of the selected domain. These comparisons do
not satisfy all the omitted selection conditions; they demonstrate
which results depend on them.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0003}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0003]{the result in Section~\ref*{FR01_S016_C0003}}.}\par
\begin{proof}
The two admitted entries have magnitude one and the third is
zero. Their sum vanishes precisely when the two nonzero signs
are opposite. There are exactly two assignments, obtained by
exchanging the signs. No clause of the stated B2 links one
source row to another, so the choices on twelve sources are
independent in this stronger all-source version of the condition.
The product count follows. The weaker representative version
does not specify a unique row either. This count is for auxiliary
incidence tests only and is not a new value assignment to the
primitive records.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0004}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0004]{the result in Section~\ref*{FR01_S016_C0004}}.}\par
\begin{proof}
Match the three labels in their chosen cyclic enumerations and
match the two boundary tags according to their named roles.
The root of each unordered pair must be matched to the root
of the transported pair, since both root maps are bijective.
In particular complementary root indices correspond.
Match each status by its representative relative to the
fixed initial status and positive increment. This matches
the distinguished order-two residue and both boundary images.
A copy with root index \(u\) and status \(m\) is then matched
to the unique copy with those corresponding coordinates.
These bijections preserve the selected member domain.

Match the orientation, return and polarity tags according to
their selected meanings and images. The ordered-pair formula
therefore commutes with the label bijection, as do its two
projections and its reversal. The mediated record commutes
with the boundary and orientation bijections. The singleton
closure has the same graph in corresponding tags; no other
graph entry is needed.

In copy coordinates, ordinary, root and diagonal classes are
given by the same formulas. Placement transports to the same
residue \(3m+u\), hence the two successors, their powers,
the directed and undirected separations, the threshold
predicate, both retained outer strata, their direction tags
and the sum-residue signatures are intertwined. The optional
side extension is matched by its endpoint and tag coordinates.
The false mixed reading and the constant unary marker are
preserved, as is origin-linked incidence by the root match.

Map a word entrywise and a tree recursively by transporting
its leaf labels and preserving the ordered node structure.
Induction on tree size shows that this bijection commutes with
the leaf reading and the selected parser.
In the incidence representation, send each of the three
formal vertex basis records and each selected oriented edge
basis record to its counterpart, and send the face tag to
its counterpart. Extend these basis bijections to integer
coefficient lists. They commute with the boundary maps by
their generator formulas. Formal endpoint arrows are sent
entrywise on their endpoints; the endpoint composition
formula and the identity and inverse rules are preserved.

Finally match a traversal \((p,x_0,n)\) by the corresponding
pair record and initial copy and the same nonnegative depth.
Root compatibility is preserved, so this is a bijection on
traversals. It intertwines the update, endpoint, prefix order,
ordinary and enriched paths, phase and winding and complete
coordinate-retention formulas. The normalized interval reading, when
included under its stated conditions, has the same rational
formula in both constructions. Thus all named recipes in the
selected core are preserved by the specified transport.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0004:2}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0004]{the result in Section~\ref*{FR01_S016_C0004}}.}\par
\begin{proof}
On the selected label class set
\[
 G_0(Q)=\{\eta_{\mathrm{root}}(P):P\in\mathcal P_2(Q)\}
 \quad(Q\subseteq\mathcal A_{\mathrm{pre}}).
\]
A comparison map \(G_1\) agrees with \(G_0\) on every
proper subset and has
\(G_1(\mathcal A_{\mathrm{pre}})
 =G_0(\mathcal A_{\mathrm{pre}})\cup\{\mathsf a_0\}\).
Both obey the codomain and elementary-generation conditions.
Both exclude each label from the image of the subset consisting
of the other labels. They differ only on the full subset.
Every bijective renaming of the label class transports its
full subset to its full subset, while a bijection on records
preserves cardinality of the image. The full-subset image
sizes of the two maps are three and four, respectively.
No such bijection can intertwine these two maps.
This is an explicit nonisomorphism of extensions of the same
selected coordinate core, not a contradiction in that core.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0004:3}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0004]{the result in Section~\ref*{FR01_S016_C0004}}.}\par
\begin{proof}
The two-input closure graph fixes one value among the
\(17^2=289\) ordered inputs. The predicate targets Boolean
tags, the parser targets syntax trees, the root constructor
targets roots and the unary marker has a separate target.
The partial endpoint-arrow composition is also on a
different type. None of these maps assigns the remaining
closure values on the selected member domain.
For each of the other 288 ordered inputs, a total extension
of the graph alone can independently choose any of the
seventeen members. All these assignments give distinct
total functions and every such function is counted.
In particular one extension takes \(\mathfrak b_{\mathrm d}\)
on every unspecified input; another takes
\(\mathfrak b_{\mathrm m}\) on every unspecified input.
They agree on the specified graph and differ on all
other inputs. No condition in the count selects between
them. The statement is nonselection, not impossibility
of defining a further map.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S016_C0012}
\noindent\textit{Proof accompanying \hyperref[FR01_S016_C0012]{the result in Section~\ref*{FR01_S016_C0012}}.}\par
\begin{proof}
Definition~\ref{FR01_S010_C0001} selects precisely
the disjoint member union, whose cardinality was
proved in Theorem~\ref{FR01_S010_C0002}.
Definition~\ref{FR01_S016_C0006} instead groups
types, maps and chosen rules into a finite tuple
of descriptive fields. In particular, the chain
group $C_0$ has infinitely many integer
coefficient columns, while the traversal class
contains a distinct record at each nonnegative
depth for any fixed compatible initial record.
Hence neither carrier is a finite set of
seventeen elements. All auxiliary structures
retain their declared types and are absent
from the member union. The premises governing
the number and the selected relations appear
as distinct definitions and assumptions,
rather than as outputs of the final count.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S017_C0001}
\noindent\textit{Proof accompanying \hyperref[FR01_S017_C0001]{the result in Section~\ref*{FR01_S017_C0001}}.}\par
\begin{proof}
The boundary count is declared, the label count follows from
PR3 and PS1, the root count from the unordered-pair bijection,
and the pair record count from the root--orientation refinement.
The status count follows from PS2; its Cartesian copy
construction under PS3 yields twelve. The disjoint-domain
count and the compatible-traversal count follow from
Theorems~\ref{FR01_S010_C0002} and~\ref{FR01_S014_C0002}.
The full ordered-pair census in
Theorem~\ref{FR01_S008_C0010}, combined with the conditional
radius characterization, gives the admitted and excluded
counts. The retained outer strata have exactly 24 and 12
ordered records, respectively. This establishes the summary
with its original dependencies and types.
\end{proof}
\phantomsection\label{proof:review:foundation:FR01_S017_C0008}
\noindent\textit{Proof accompanying \hyperref[FR01_S017_C0008]{the result in Section~\ref*{FR01_S017_C0008}}.}\par
\begin{proof}
Each listed check follows from the indicated prior
definition or proof, and the simultaneous witness
satisfies them together.
\begin{enumerate}
 \item The opaque protocol antecedent is not a set.
 The numerical label and status minima are derived from
 PR3, PS1 and PS2 rather than imposed as their solutions.
 See Subsections~\ref{FR01_S001}--\ref{FR01_S003}
 and~\ref{FR01_S006}.
 \item The two boundary tags, the two return types,
 the orientation tags and the copy records remain
 distinct typed classes. The closure graph is exactly
 the specified singleton; its unlisted inputs remain
 undefined. See Subsections~\ref{FR01_S004}
 and~\ref{FR01_S005}.
 \item The six pair records are distinct, preserve
 origin correspondence and commute with reversal; the three root
 fibres are disjoint and exhaustive. The return
 encoder is faithful after its selected assignment.
 See Subsections~\ref{FR01_S005} and~\ref{FR01_S007}.
 \item The copy--address placement is bijective;
 the pulse and successor have exact orders four
 and twelve, the pulse is the third successor power,
 and the antipode has no fixed point.
 See Subsection~\ref{FR01_S008}.
 \item The ordered separation counts sum to 144.
 Radius-four acceptance always retains B1--B2,
 including the full-support qualification. The fifth
 and sixth strata remain present after Boolean
 rejection. The accepted residue fibres sum to 108;
 each of the eighteen signature fibres is a six-member
 orbit. See Subsections~\ref{FR01_S008}
 and~\ref{FR01_S009}.
 \item The selected member domain is the disjoint
 union of the three stated types. The counts 17 and
 289 refer respectively to its members and ordered
 input pairs, not to the number of defined closure
 evaluations. See Subsection~\ref{FR01_S010}.
 \item The mixed predicate is explicitly false
 in both orders; the origin correspondence relation survives.
 A false Boolean value, a unary marker and an
 undefined closure expression are not identified.
 The selected parser has a tree target, not an
 evaluation target. See Subsections~\ref{FR01_S011}
 and~\ref{FR01_S012}.
 \item The two boundary maps of the incidence
 representation have zero composite; their images
 and kernels have the proved descriptions.
 The groupoid's identities and inverses refer only
 to its own endpoint-arrow class. See
 Subsection~\ref{FR01_S013}.
 \item The compatible initial traversals number
 twenty-four; update and prefix retention preserve
 their initial fields. Fixed-depth endpoint fibres
 have two members, full fibres retain unbounded depth
 loss, and phase--winding reconstructs depth.
 See Subsections~\ref{FR01_S014}
 and~\ref{FR01_S015}.
 \item The same finite address can recur without
 equality of traversals. The optional interval reading
 retains its independent normalization conditions.
 The complete retained package is finitely specified,
 but its word, chain and traversal classes need not
 be finite. See Subsections~\ref{FR01_S015}
 and~\ref{FR01_S016}.
\end{enumerate}
This ledger follows by the cited proofs; it is not
a substitute for checking a particular implementation.
\end{proof}
\clearpage
\section{Real algebra}

\subsection{Anchor identities, obstructions and recurrences}
\label{DER_FR02}

\noindent\textit{Conventions and boundary.}
The underlying real vector space has basis
$e_0,e_1,\ldots,e_{16}$ and a bilinear multiplication.
The unit is $e_0$, the anchor square $e_{16}^2=e_0$ is
a \emph{defining relation}, and $e_j^2=-e_0$ for
$1\le j\le15$ is part of the declared multiplication
constitution. No unstated associativity, clock operation,
arithmetic orbit rule, or physical interpretation is
implied. Parentheses are essential except inside the
explicitly proved associative local planes. These identities hold on their explicitly specified carriers.

\subsection{Exact split-complex anchor}
\label{DER_FR02_001}
\noindent\textit{Original claims:}
\ref{FR02_NEW_S004_A01}--\ref{FR02_NEW_S004_A03},
\ref{FR02_NEW_S009_C0002}--\ref{FR02_NEW_S009_C0003}.

\begin{proposition}[Split-complex algebra and factorization]
Let $C_{\mathrm{anc}}=\operatorname{span}_{\mathbb R}
\{e_0,e_{16}\}$. For real $a,b,c,d$,
\begin{equation}
(ae_0+be_{16})(ce_0+de_{16})
 =(ac+bd)e_0+(ad+bc)e_{16}.
\label{der:algebra:anchor:original-01}
\end{equation}
Define $p_\pm=(e_0\pm e_{16})/2$. Then
\begin{equation}
p_\pm^2=p_\pm,\quad p_+p_-=p_-p_+=0_V,\quad
 p_++p_-=e_0,
\label{der:algebra:anchor:original-02}
\end{equation}
and $ae_0+be_{16}\mapsto(a+b,a-b)$ is a unital
algebra isomorphism
$C_{\mathrm{anc}}\cong\mathbb R\oplus\mathbb R$.
\end{proposition}
\begin{proof}
Bilinearity and the unit give
$e_0^2=e_0$ and $e_0e_{16}=e_{16}e_0=e_{16}$.
The other basis product is $e_{16}^2=e_0$.
Expanding all four terms before collecting coefficients gives
\begin{equation}
\begin{aligned}
(ae_0+be_{16})(ce_0+de_{16})
&=ac e_0+ad e_{16}+bc e_{16}+bd e_0\\
&=(ac+bd)e_0+(ad+bc)e_{16}.
\end{aligned}
\label{der:algebra:anchor:product-expansion}
\end{equation}
In particular
\begin{equation}
\begin{aligned}
 p_+^2&=\tfrac14(e_0+2e_{16}+e_0)=p_+,\\
 p_-^2&=\tfrac14(e_0-2e_{16}+e_0)=p_-,\\
 p_+p_-&=\tfrac14(e_0-e_{16}+e_{16}-e_0)=0_V.
 \end{aligned}
\label{der:algebra:anchor:original-03}
\end{equation}
The reverse-order mixed product is also zero because
the displayed plane law is commutative. The two linear
changes of coordinates are inverse:
\begin{equation}
ae_0+be_{16}=(a+b)p_++(a-b)p_-,
 \quad
 up_++vp_-=\tfrac{u+v}{2}e_0+\tfrac{u-v}{2}e_{16}.
\label{der:algebra:anchor:original-04}
\end{equation}
The idempotents sum to the unit by their defining linear formulas.
Products in the two coordinates are componentwise:
\begin{equation}
(up_++vp_-)(u'p_++v'p_-)
=uu'p_++vv'p_-,
\qquad p_++p_-=e_0.
\label{der:algebra:anchor:component-product}
\end{equation}
The map is therefore multiplicative, bijective, and unital.
The displayed plane law is also the product of the classes
of \(1,X\) in \(\mathbb R[X]/(X^2-1)\).
The classes are independent and span this quotient, and
\(1\mapsto e_0,\ X\mapsto e_{16}\) preserves their products.
This gives the local polynomial quotient identification and
the corresponding real group algebra of the group of order two. This also proves associativity on
$C_{\mathrm{anc}}$, without making any claim about
associativity of the ambient seventeen-dimensional product.
\end{proof}

\subsection{The arithmetic anchor-square valuation}
\label{DER_FR02_002}
\noindent\textit{Original local sources:}
\ref{FR02_NEW_S004_A01}, \ref{FR02_NEW_S009_C0003}.

\begin{proposition}[A conditional $2$-adic valuation identity]
For $Z\in\mathbb Z\setminus\{0\}$ and every integer
$m\ge1$, with the nonnegative integer-valued $2$-adic valuation
$\nu_2$ and the anchor reading
$\chi_+(ae_0+be_{16})=a+b$, one has
\begin{equation}
\boxed{
 \nu_2\!\left(\chi_+((Ze_{16})^{2m})\right)
 =2m\,\nu_2(|Z|).}
\label{der:algebra:valuation:original-01}
\end{equation}
In particular, exponents two and four yield the
coefficient factors two and four, respectively.
\end{proposition}
\begin{proof}
By the defining anchor square and real bilinearity,
$(Ze_{16})^2=Z^2e_0$. This power lies in the associative
subalgebra from Derivation~\ref{DER_FR02_001}; hence
\begin{equation}
(Ze_{16})^{2m}
 =\bigl((Ze_{16})^2\bigr)^m
 =Z^{2m}e_0.
\label{der:algebra:valuation:original-02}
\end{equation}
By its explicit definition on the anchor plane, the positive
coordinate reader gives
\begin{equation}
\chi_+((Ze_{16})^{2m})=\chi_+(Z^{2m}e_0)=Z^{2m}>0.
\label{der:algebra:valuation:read}
\end{equation}
Put \(\ell=\nu_2(|Z|)\), so \(|Z|=2^\ell z\) with \(z\)
a positive odd integer. Then
\begin{equation}
|Z|^{2m}=2^{2m\ell}z^{2m},\qquad
z^{2m}\equiv1\pmod2,\qquad
\nu_2(|Z|^{2m})=2m\ell.
\label{der:algebra:valuation:odd-factor}
\end{equation}
Substitution proves the stated identity for every nonzero integer
\(Z\) and every positive integer \(m\), including the case \(\ell=0\).
\end{proof}
\noindent\textbf{Scope restriction.}
The arithmetic valuation $\nu_2$ is an additional
standard number-theoretic definition. Neither this
identity nor the raw anchor multiplication chooses
the piecewise Collatz updates $3n+1$ and $n/2$.
Their lifted-map identities and orbit conditions
belong to a separately specified arithmetic model;
nothing here establishes a universal orbit claim.

\subsection{Obstruction to associative algebra images}
\label{DER_FR02_003}
\noindent\textit{Original raw claims:}
\ref{FR02_NEW_S004_A03}, \ref{FR02_NEW_S004_A04},
\ref{FR02_NEW_S004_A05}, \ref{FR02_NEW_S004_A06},
\ref{FR02_NEW_S010_C0003}.

\begin{theorem}[Every real-algebra homomorphism into
an associative algebra is zero]
Let $B$ be any associative (not necessarily unital)
algebra over $\mathbb R$, and let
$f:V_{17}\rightarrow B$ be $\mathbb R$-linear
and multiplicative for the complete raw product.
Then $f=0$. This does not prohibit faithful
\emph{nonmultiplicative} linear-operator representations.
\end{theorem}
\begin{proof}
The defining products give
$e_1e_2=e_{16}$, $e_2e_1=-e_{16}$,
$e_{16}e_1=e_1$, and $e_1e_{16}=e_1$.
With the displayed left and right parentheses,
\begin{equation}
\begin{aligned}
 \operatorname{As}_\mu(e_1,e_2,e_1)
 &=(e_1e_2)e_1-e_1(e_2e_1)\\
 &=e_{16}e_1-e_1(-e_{16})=2e_1.
 \end{aligned}
\label{der:algebra:associative-obstruction:original-01}
\end{equation}
Real linearity, multiplicativity of \(f\), and associativity of \(B\)
give
\begin{equation}
\begin{aligned}
 f(\operatorname{As}_\mu(x,y,z))
 &=(f(x)f(y))f(z)-f(x)(f(y)f(z))\\
 &=0_B .
\end{aligned}
\label{der:algebra:associative-obstruction:associator-image}
\end{equation}
Here \(0_B\) denotes the additive zero of the target algebra.
In particular \(0_B=f(2e_1)=2f(e_1)\), and the real scalar
field implies \(f(e_1)=0_B\).
As $e_1^2=-e_0$,
\begin{equation}
-f(e_0)=f(-e_0)=f(e_1e_1)=f(e_1)^2=0.
\label{der:algebra:associative-obstruction:original-02}
\end{equation}
For every \(x\in V_{17}\), the unit identity yields
\begin{equation}
f(x)=f(e_0x)=f(e_0)f(x)=0_B.
\label{der:algebra:associative-obstruction:zero-map}
\end{equation}
Thus the map is zero.
The argument does not assume that $f$ preserves
units, and does not concern the different map
$x\mapsto L_x$ into composed linear operators.
\end{proof}

\subsection{Fibonacci matrix and Cassini identity}
\label{DER_FR02_004}
\noindent\textit{Original declared construction:}
\ref{FR02_NEW_S010_C0012}; comparison
\ref{FR02_NEW_S016_C0010}.

\begin{proposition}[Trace-augmented anchor and classical recurrences]
On $C_{\mathrm{anc}}$, define
\begin{equation}
P_\tau(ae_0+be_{16})
 =\tfrac12\operatorname{tr}
  (L_{ae_0+be_{16}}|_{C_{\mathrm{anc}}})\,e_0
 =ae_0,
 \qquad
 G_{\rm gold}=L_{e_{16}}|_{C_{\mathrm{anc}}}+P_\tau .
\label{der:algebra:fibonacci:original-01}
\end{equation}
In the ordered coefficient basis $(e_0,e_{16})$,
\begin{equation}
G_{\rm gold}=\begin{pmatrix}1&1\\1&0\end{pmatrix},
 \qquad G_{\rm gold}^2=G_{\rm gold}+I_2,\qquad\det G_{\rm gold}=-1.
\label{der:algebra:fibonacci:original-02}
\end{equation}
For the \emph{separately defined} Fibonacci numbers
$F_0=0,F_1=1,F_{n+1}=F_n+F_{n-1}$, $n\ge1$,
\begin{equation}
G_{\rm gold}^n=\begin{pmatrix}F_{n+1}&F_n\\
                     F_n&F_{n-1}\end{pmatrix}
 \quad(n\ge1),
 \qquad
 F_{n+1}F_{n-1}-F_n^2=(-1)^n.
\label{der:algebra:fibonacci:original-03}
\end{equation}
Moreover, with $\varphi=(1+\sqrt5)/2$ and
$\psi=(1-\sqrt5)/2$,
\begin{equation}
F_n=\frac{\varphi^n-\psi^n}{\sqrt5}
 \qquad(n\ge0).
\label{der:algebra:fibonacci:original-04}
\end{equation}
\end{proposition}
\begin{proof}
The local product established above gives
$L_{ae_0+be_{16}}|_{C_{\mathrm{anc}}}
=\begin{psmallmatrix}a&b\\b&a\end{psmallmatrix}$.
Its trace is $2a$, so $P_\tau$ is
$\begin{psmallmatrix}1&0\\0&0\end{psmallmatrix}$.
The anchor left map is
$\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$.
Adding the exchange and trace operators gives the declared matrix.
Direct multiplication and the determinant formula yield
\begin{equation}
\begin{aligned}
G_{\rm gold}^2&=\begin{pmatrix}2&1\\1&1\end{pmatrix}
=G_{\rm gold}+I_2,\\
\det G_{\rm gold}&=1\cdot0-1\cdot1=-1,\\
\det(tI_2-G_{\rm gold})&=(t-1)t-1=t^2-t-1.
\end{aligned}
\label{der:algebra:fibonacci:matrix-square}
\end{equation}

The proposed matrix-power formula holds for
$n=1$. If it holds at $n$, multiplying on the
right by $G_{\rm gold}$ gives
\begin{equation}
\begin{pmatrix}F_{n+1}+F_n&F_{n+1}\\
 F_n+F_{n-1}&F_n\end{pmatrix}
 =
 \begin{pmatrix}F_{n+2}&F_{n+1}\\
 F_{n+1}&F_n\end{pmatrix};
\label{der:algebra:fibonacci:original-05}
\end{equation}
Induction proves the matrix-power identity. Taking determinants
of both sides yields, for \(n\ge1\),
\begin{equation}
F_{n+1}F_{n-1}-F_n^2
=\det(G_{\rm gold}^{\,n})=(\det G_{\rm gold})^n=(-1)^n.
\label{der:algebra:fibonacci:cassini-determinant}
\end{equation}

The characteristic polynomial has distinct real roots
\(\varphi,\psi\). Their product is \(-1\), and the positive root
satisfies
\begin{equation}
\varphi=\frac{1+\sqrt5}{2},\qquad
\varphi^2=\varphi+1,\qquad
\psi=-\varphi^{-1},\qquad
\varphi^{-1}+\varphi^{-2}=1.
\label{der:algebra:fibonacci:golden-root}
\end{equation}

The proposed expression has the required initial values and
recurrence, since both roots satisfy \(t^2=t+1\):
\begin{equation}
\begin{aligned}
\frac{\varphi^0-\psi^0}{\sqrt5}&=0,\qquad
\frac{\varphi-\psi}{\sqrt5}=1,\\
\frac{\varphi^{n+2}-\psi^{n+2}}{\sqrt5}
&=\frac{\varphi^{n+1}-\psi^{n+1}}{\sqrt5}
 +\frac{\varphi^n-\psi^n}{\sqrt5}.
\end{aligned}
\label{der:algebra:fibonacci:binet-induction}
\end{equation}
A recurrence of order two has a unique sequence with those
two prescribed initial values. This proves Binet's formula.
Neither the recurrence nor this analytic closed expression
identifies the trace-augmented operator with the raw anchor exchange.
\end{proof}
\noindent\textbf{Scope restriction.}
$G_{\rm gold}$ is the \emph{declared sum} of the raw anchor
left operator and an additional normalized trace
projection. It is not $L_{e_{16}}$ alone and
does not choose a clock, ladder, or dynamics.

\subsection{Detailed derivations from the algebraic statements}
\label{der:algebra:relocated-proofs}
\subsection{Derivations for the relational realization}
\subsubsection{Cardinality of the disjoint typed domain}
\label{der:algebra:s01:count-proof}
\begin{proof}
The input is the disjoint union in \eqref{FR02_NEW_S001_C0002_E01};
the two boundary names, three original labels, and twelve copy records
are separately typed. The copy set is indexed by the Cartesian product
\(\mathbb Z_3\times\mathbb Z_4\). Therefore
\begin{equation}
\begin{aligned}
|\mathcal D_{17,\mathrm{pre}}|
&=|\{\mathfrak b_{\mathrm d},\mathfrak b_{\mathrm m}\}|
  +|\mathbb Z_3|+|\mathbb Z_3|\,|\mathbb Z_4|\\
&=2+3+3\cdot4=17 .
\end{aligned}
\label{der:algebra:s01:count}
\end{equation}
The root tags and orientation records are not additional elements
of this disjoint union. This count is conditional on the selected input;
it does not supply a product, vector-space dimension, or a metric.
\end{proof}

\subsubsection{Bijectivity of the selected basis-name map}
\label{der:algebra:s01:realization-proof}
\begin{proof}
The boundary and original-label images have disjoint index sets,
and the copy-class images occupy the other twelve indices. Explicitly,
\begin{equation}
\{0,16\}\sqcup\{1,2,3\}\sqcup\{4+3m+u:0\le m\le3,\ 0\le u\le2\}
=\{0,\ldots,16\}.
\label{der:algebra:s01:name-ranges}
\end{equation}
For each integer \(k\) from \(4\) to \(15\), the quotient and
remainder of division of \(k-4\) by three give the inverse on the
copy class:
\begin{equation}
\begin{aligned}
m&=\left\lfloor\frac{k-4}{3}\right\rfloor,\qquad
u=k-4-3m,\\
0&\le m\le3,\qquad 0\le u\le2,\qquad \rho(\mathsf x_{u,m})=e_k .
\end{aligned}
\label{der:algebra:s01:inverse}
\end{equation}
The quotient and remainder are unique. The inverse on the first
two classes is immediate from the four assignments
in \eqref{FR02_NEW_S001_C0003_E01}. Thus \(\rho\) is a bijection
of basis names, not a map giving any multiplication of the
relational input.
\end{proof}

\subsubsection{Free real linearization and dimension}
\label{der:algebra:s01:linearization-proof}
\begin{proof}
For a member \(d\) of the finite domain write \([d]\) for its formal
generator in the selected free real vector space. Here the bracketed
symbol is local to this proof, not a product or commutator.
Addition and scalar multiplication are coefficientwise. The unique
linear extension of the name map is
\begin{equation}
\sum_{d\in\mathcal D_{17,\mathrm{pre}}} a_d[d]
\longmapsto
\sum_{d\in\mathcal D_{17,\mathrm{pre}}}a_d\,\rho(d),
\qquad a_d\in\mathbb R .
\label{der:algebra:s01:formal-sum}
\end{equation}
The inverse on each named basis vector is well-defined by the
previous bijection and extends linearly:
\begin{equation}
\sum_{k=0}^{16}x_k e_k
\longmapsto
\sum_{k=0}^{16}x_k[\rho^{-1}(e_k)] .
\label{der:algebra:s01:inverse-linear}
\end{equation}
The two compositions act identically on their respective bases,
hence on all vectors by linearity. The coordinate vectors are
independent by construction, so
\begin{equation}
\dim_{\mathbb R}V_{17}
=|\mathcal D_{17,\mathrm{pre}}|=17.
\label{der:algebra:s01:dimension}
\end{equation}
This is the standard free vector space construction. Neither the
choice of \(\mathbb R\) nor a product on the resulting carrier follows
from the cardinality alone.
\end{proof}

\subsection{Derivations for the real carrier and its partitions}
\subsubsection{Independence of the ordered basis}
\label{der:algebra:s02:coordinates-proof}
\begin{proof}
Independence of the selected free basis gives
\begin{equation}
\sum_{k=0}^{16}x_ke_k=0_V
\quad\Longleftrightarrow\quad
x_k=0\ \text{for all }0\le k\le16.
\label{der:algebra:s02:coordinate-independence}
\end{equation}
Subtracting two expansions establishes uniqueness. A basis vector is
not the additive zero. In particular \(0_V,e_0,e_4\) are pairwise
distinct; the address representative zero corresponds to \(e_4\).
The multiplicative unit property of \(e_0\) is still a constitutional
clause, not a consequence of this coordinate argument.
\end{proof}

\subsubsection{Direct-sum decomposition}
\label{der:algebra:s02:direct-sum-proof}
\begin{proof}
Every vector admits the coordinate expansion of
\eqref{FR02_NEW_S002_C0001_E01}. Regroup the coordinates over the
disjoint subsets:
\begin{equation}
\begin{aligned}
x&=(x_0e_0+x_{16}e_{16})+
       \sum_{k=1}^{3}x_ke_k+\sum_{k=4}^{15}x_ke_k,\\
\dim C_{\rm anc}&=2,\qquad\dim F_{\rm arm}=3,\qquad
\dim R_{\rm addr}=12,\qquad 2+3+12=17.
\end{aligned}
\label{der:algebra:s02:direct-sum}
\end{equation}
If such a sum vanishes, all coordinates vanish by
\eqref{der:algebra:s02:coordinate-independence}. This proves directness,
exhaustion, and the dimensions. There is no assertion here that any
summand is closed under multiplication.
\end{proof}

\subsubsection{The three partitions and their intersections}
\label{der:algebra:s02:partitions-proof}
\begin{proof}
For \(r\in\{0,\ldots,11\}\), write its unique quotient and
remainder \(r=3m+u\), where \(0\le m\le3\) and \(0\le u\le2\).
This yields the ordinary and root-fibre groups and the intersection
\begin{equation}
T_m\cap\mathrm{Fib}_u=\{e_{4+3m+u}\}.
\label{der:algebra:s02:ordinary-root}
\end{equation}
The alternative division \(r=4k+t\), with \(0\le k\le2\) and
\(0\le t\le3\), gives the diagonal groups. For each partition,
two distinct groups have incompatible quotients or remainders:
\begin{equation}
\bigsqcup_{m=0}^{3}T_m
=\bigsqcup_{t=0}^{3}D_t
=\bigsqcup_{u=0}^{2}\mathrm{Fib}_u
=\{e_4,\ldots,e_{15}\}.
\label{der:algebra:s02:diagonal-partition}
\end{equation}
Thus the three families are exhaustive and pairwise disjoint
within each family. The first two comprise triples, the third
quartets, and the root fibres are not contiguous quartets.
\end{proof}

\subsubsection{Chinese remainder reconstruction}
\label{der:algebra:s02:crt-proof}
\begin{proof}
Since \(4\equiv1\pmod3\), \(9\equiv0\pmod3\),
\(4\equiv0\pmod4\) and \(9\equiv1\pmod4\),
\begin{equation}
4u+9t\equiv u\pmod3,\qquad
4u+9t\equiv t\pmod4.
\label{der:algebra:s02:crt-residues}
\end{equation}
If two integers have both residues equal, their difference is
divisible by three and four. Coprimality therefore gives
\begin{equation}
3\mid(r-r'),\quad4\mid(r-r')
\quad\Longrightarrow\quad12\mid(r-r').
\label{der:algebra:s02:crt-uniqueness}
\end{equation}
This establishes existence and uniqueness modulo twelve.
Membership in the root fibre fixes \(u=r\bmod3\);
membership in the diagonal group fixes \(t=r\bmod4\). Hence
\begin{equation}
\mathrm{Fib}_u\cap D_t
=\{e_{4+\langle4u+9t\rangle_{12}}\}.
\label{der:algebra:s02:root-diagonal}
\end{equation}
This is a consequence of the selected finite index chart and
elementary integer divisibility, without any assumption on multiplication.
\end{proof}

\subsubsection{Ordinary--diagonal incidence and coordinate constraint}
\label{der:algebra:s02:incidence-proof}
\begin{proof}
The three residues of the ordinary triple are
\(3m,3m+1,3m+2\) modulo four. Their pairwise differences are
one or two, neither zero modulo four. The only missing residue is
\(3m+3\). Therefore
\begin{equation}
|T_m\cap D_t|=
\begin{cases}0,&t\equiv3m+3\pmod4,\\1,&\text{otherwise}.\end{cases}
\label{der:algebra:s02:incidence}
\end{equation}
Evaluating the missing residue for each \(m\) gives the incidence
matrix, with rows indexed by the ordinary groups and columns by
the diagonal groups:
\begin{equation}
\begin{pmatrix}1&1&1&0\\1&1&0&1\\1&0&1&1\\0&1&1&1\end{pmatrix},
\qquad\sum_{m=0}^{3}\sum_{t=0}^{3}|T_m\cap D_t|=4\cdot3=12.
\label{der:algebra:s02:incidence-matrix}
\end{equation}
There are four missing cells. In the three-index description
\(r=3m+u\) implies
\begin{equation}
t\equiv3m+u\equiv u-m\pmod4.
\label{der:algebra:s02:coordinate-constraint}
\end{equation}
Thus ordinary and root-fibre indices determine the address; the
root-fibre and diagonal indices do likewise by the residue proof.
An ordinary--diagonal pair gives a unique address if and only if
its incidence is nonzero. The three indices are not freely independent.
No geometrical motion is involved.
\end{proof}

\subsubsection{Reference-dependent quartets}
\label{der:algebra:s02:quartets-proof}
\begin{proof}
Choose reference address zero. The root fibre with root index
zero consists of residues divisible by three. The other two
classes split the remaining residues by parity. The corresponding
three sets of named elements are
\begin{equation}
\begin{aligned}
&\{e_4,e_7,e_{10},e_{13}\},\\
&\{e_6,e_8,e_{12},e_{14}\},\\
&\{e_5,e_9,e_{11},e_{15}\}.
\end{aligned}
\label{der:algebra:s02:quartets}
\end{equation}
The lists are pairwise disjoint and exhaust the twelve rim elements,
so each has four members. This is the address partition, not the
separate numerical reading in which \(e_4\) corresponds to one.
It selects no geometrically preferred root.
\end{proof}

\subsubsection{Spans and the loss of coefficients under a sum reading}
\label{der:algebra:s02:span-proof}
\begin{proof}
Every subset of the independent basis is independent. In
particular
\begin{equation}
\dim\operatorname{span}_{\mathbb R}T_m
=\dim\operatorname{span}_{\mathbb R}D_t=3,\qquad
\dim\operatorname{span}_{\mathbb R}\mathrm{Fib}_u=4.
\label{der:algebra:s02:span-dimension}
\end{equation}
For disjoint subsets in the same partition the coordinate
supports do not intersect, so the sum of the spans is direct.
The vector obtained by summing the basis members is not its
span. On the coordinates of an ordinary triple the scalar
sum reading is not injective; for two distinct members one has
\begin{equation}
(1,0,0)\ne(0,1,0),\qquad
1+0+0=0+1+0=1.
\label{der:algebra:s02:sum-reading}
\end{equation}
The difference of the two coefficient vectors is a nonzero
element of the reading kernel. Individual labels therefore
cannot be reconstructed from that scalar sum alone. The products
of the aggregate vectors depend on the multiplication constitution.
\end{proof}

\subsection{Derivations of the compatibility conditions}
\subsubsection{Distinguished closure and return signs}
\label{der:algebra:s03:bridge:proof}
\begin{proof}
The selected realization maps the mediated boundary tag to \(e_{16}\)
and the direct boundary tag to \(e_0\). Preservation of the sole
inherited graph entry gives
\begin{equation}
\mu(\rho(\mathfrak b_{\mathrm m}),\rho(\mathfrak b_{\mathrm m}))
=\mu(e_{16},e_{16})=\rho(\mathfrak b_{\mathrm d})=e_0.
\label{der:algebra:s03:boundary}
\end{equation}
The unit law does not follow from this single cell. The declared
self-return domain and sign normalization in C2 give
\begin{equation}
\mu(e_j,e_j)=-e_0\quad(1\le j\le15).
\label{der:algebra:s03:squares}
\end{equation}
For distinct original labels, the cyclic forward pairs are
\((0,1),(1,2),(2,0)\); their reversals are the other three ordered
pairs. Substituting the selected basis names and factorization gives
\begin{equation}
\begin{aligned}
e_1e_2=e_2e_3=e_3e_1&=e_{16},\\
e_2e_1=e_3e_2=e_1e_3&=-e_{16}.
\end{aligned}
\label{der:algebra:s03:orientation}
\end{equation}
Each output has three distinct inputs; it cannot recover the root.
These consequences use the selected compatibility requirements,
not a multiplication inferred from the bare relational records.
\end{proof}

\subsubsection{Ancestry and excluded ordered cells}
\label{der:algebra:s03:counts:proof}
\begin{proof}
The inverse of the name map for \(4\le k\le15\) gives
\begin{equation}
u=(k-4)\bmod3,\qquad m=(k-4-u)/3,\qquad
\rho^{-1}(e_k)=\mathsf x_{u,m}.
\label{der:algebra:s03:ancestry}
\end{equation}
The four values of \(m\) for fixed \(u\) give different copies.
Ancestry does not constrain a binary cell. The two ordered mixed
blocks are disjoint because the two basis classes are disjoint:
\begin{equation}
3\cdot12+12\cdot3=72.
\label{der:algebra:s03:mixed-count}
\end{equation}
At each rim source the distinct offsets \(5,7\) have distance five,
and offset \(6\) has distance six. Thus the outer block contains
\begin{equation}
12(2+1)=36
\label{der:algebra:s03:outer-count}
\end{equation}
ordered cells. Assigning zero to these cells is a bridge choice;
the Boolean exclusions are not themselves vector zeros.
\end{proof}

\subsubsection{Unit extension and affine freedom}
\label{der:algebra:s03:freedom:proof}
\begin{proof}
The unit row and column share only the cell \((0,0)\) with
the same value \(e_0\). Their union contains
\begin{equation}
17+17-1=33.
\label{der:algebra:s03:unit-count}
\end{equation}
For \(x=\sum_{i=0}^{16}x_i e_i\), bilinearity yields
\begin{equation}
\mu(e_0,x)=\sum_i x_i\mu(e_0,e_i)=x,\qquad
\mu(x,e_0)=\sum_i x_i\mu(e_i,e_0)=x.
\label{der:algebra:s03:unit-extension}
\end{equation}
The unit cells contain an index zero. The remaining constrained
blocks are separated by equality, factor classes, and rim distance.
Consequently the six constrained blocks are disjoint:
\begin{equation}
1+15+6+72+36+33=163.
\label{der:algebra:s03:fixed}
\end{equation}
The only unspecified ordered pairs are the anchor with a
non-boundary factor in either order and the admitted distinct
rim pairs (eight targets for each rim source):
\begin{equation}
17^2-163=2\cdot15+12\cdot8=126.
\label{der:algebra:s03:free}
\end{equation}
C4 gives no binary output and C7 specifies only the tree.
For arbitrary assignments of vectors to those 126 cells, retaining
all prescribed cells, define
\begin{equation}
\mu\!\left(\sum_{i=0}^{16}x_i e_i,\sum_{j=0}^{16}y_j e_j\right)
=\sum_{i,j=0}^{16}x_i y_j\mu(e_i,e_j).
\label{der:algebra:s03:extension}
\end{equation}
This is well-defined by unique basis coordinates, and conversely
every compatible bilinear map has this expansion. Basis evaluation
recovers the assignments. Subtraction of any fixed compatible
assignment identifies the translation vector space with 126 copies
of \(V_{17}\), giving
\begin{equation}
126\dim_{\mathbb R}V_{17}=126\cdot17=2142.
\label{der:algebra:s03:dimension}
\end{equation}
In particular, changing the output at \((e_{16},e_1)\) from
\(e_1\) to \(0_V\) or at \((e_4,e_5)\) from \(e_0\) to \(e_{16}\)
does not change the eight compatibility conditions. These are
comparison laws before the remaining binary clauses, not changes
to the frozen law. No quotient by changes of basis is taken.
\end{proof}

\subsection{Consequences of the constitutional clauses}
\subsubsection{Additive zero and the unit}
\label{der:algebra:s04:unit:proof}
\begin{proof}
Separate additivity gives
\begin{equation}
\begin{aligned}
\mu(0_V,x)&=\mu(0_V,x)+\mu(0_V,x),\\
\mu(x,0_V)&=\mu(x,0_V)+\mu(x,0_V).
\end{aligned}
\label{der:algebra:s04:zero}
\end{equation}
Subtraction proves both zero identities. If \(u\) is a second
two-sided unit, the right action of \(e_0\) and left action of \(u\)
give
\begin{equation}
u=ue_0=e_0.
\label{der:algebra:s04:unit}
\end{equation}
No associativity is used.
\end{proof}

\subsubsection{Basis squares and anchor scope}
\label{der:algebra:s04:anchor:proof}
\begin{proof}
The stipulated squares yield
\begin{equation}
e_j^2=-e_0=-e_{16}^2\ (1\le j\le15),\qquad
e_{16}^2=e_0^2=e_0.
\label{der:algebra:s04:squares}
\end{equation}
The symmetric static anchor action fixes both orders with
each non-boundary factor, namely
\begin{equation}
15+15=30.
\label{der:algebra:s04:anchor-count}
\end{equation}
Before its selection these cells are independently free by the
preceding affine parameterization. Altering the cell
\((e_{16},e_1)\) alone preserves the distinguished square and all
eight compatibility conditions but can violate the static action.
Thus the square does not determine the action.
\end{proof}

\subsubsection{Mixed wall and the effect of parentheses}
\label{der:algebra:s04:mixed:proof}
\begin{proof}
Basis independence and the directed arm law give
\begin{equation}
e_1e_2=e_{16}\notin F_{\rm arm}.
\label{der:algebra:s04:nonclosure}
\end{equation}
For \(f=\sum_{a=1}^3 f_a e_a\) and \(r=\sum_{j=4}^{15}r_j e_j\),
the mixed clause and bilinearity imply
\begin{equation}
fr=\sum_{a,j}f_ar_j(e_a e_j)=0_V,\qquad
rf=\sum_{a,j}f_ar_j(e_j e_a)=0_V.
\label{der:algebra:s04:mixed}
\end{equation}
The same ordered three factors can have different evaluations:
\begin{equation}
(e_1e_2)e_4=e_{16}e_4=e_4,\qquad
e_1(e_2e_4)=e_1 0_V=0_V.
\label{der:algebra:s04:trees}
\end{equation}
Thus the mixed wall cannot be extended to arbitrary longer
expressions by dropping parentheses.
\end{proof}

\subsubsection{Channel parity and reversal}
\label{der:algebra:s04:channel:proof}
\begin{proof}
On the admitted distinct rim domain, reduction modulo four and
twelve preserves parity. As \(\Delta\) is either \(\delta\) or
\(12-\delta\), one obtains
\begin{equation}
c_{\rm ch}(r,s)\equiv r+s\equiv s-r\equiv\delta(r,s)
\equiv\Delta(r,s)\pmod2.
\label{der:algebra:s04:parity}
\end{equation}
Under reversal, the directed offset becomes its complement in
twelve, and the two direction-sign sets exchange:
\begin{equation}
\begin{aligned}
\delta(s,r)&=12-\delta(r,s),&
\Delta(s,r)&=\Delta(r,s),\\
c_{\rm ch}(s,r)&=c_{\rm ch}(r,s),&
\varepsilon_{\rm dir}(s,r)&=-\varepsilon_{\rm dir}(r,s).
\end{aligned}
\label{der:algebra:s04:reverse}
\end{equation}
Substituting into the stated law yields
\begin{equation}
e_{4+s}e_{4+r}=(-1)^{\varepsilon_{\rm par}(r,s)}e_{4+r}e_{4+s}.
\label{der:algebra:s04:reversal}
\end{equation}
Even admitted distances commute and odd admitted distances
anticommute. The result is restricted to this domain.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S005}}

\phantomsection
\label{der:algebra:s05:c0002:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0002}.}\par
\begin{proof}
Assign to each ordered basis pair its unique value from the
preceding partition. For \(x=\sum_i x_i e_i\) and
\(y=\sum_j y_j e_j\), set
\begin{equation}
 \mu(x,y)=\sum_{i,j=0}^{16} x_i y_j\mu(e_i,e_j).
 \label{FR02_NEW_S005_C0002_E01}
\end{equation}
The basis expansions are unique. The displayed map is
real-bilinear and realizes every assigned basis value.
The full-vector unit, anchor and mixed-wall laws follow by
extension from their basis cells. Conversely every bilinear
map agreeing with the assigned cells must satisfy the
displayed equation for arbitrary vectors, and hence agrees
with this map. Existence and uniqueness have been proved
without rearranging any product. The syntax rule then
determines a word by successive evaluation of its displayed
left tree. No associativity is required.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0004:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0004}.}\par
\begin{proof}
Only the mixed and outer blocks have zero basis outputs:
\begin{equation}
72+36=108,\qquad289-108=181.
\label{der:algebra:s05:zero-census}
\end{equation}
At every rim source one target is equal, two occur at each
distance one through five, and one occurs at distance six:
\begin{equation}
\begin{array}{c|rrrrrrr}
\Delta&0&1&2&3&4&5&6\\\hline
\text{ordered pairs}&12&24&24&24&24&24&12
\end{array}
\label{der:algebra:s05:distance-census}
\end{equation}
For admitted displacement \(\delta\), \(s\equiv r+\delta\)
modulo twelve, so
\begin{equation}
c_{\rm ch}(r,s)=\langle 2r+\delta\rangle_4
=\begin{cases}\langle\delta\rangle_4,&r\text{ even},\\
\langle\delta+2\rangle_4,&r\text{ odd}.
\end{cases}
\label{der:algebra:s05:channel-shift}
\end{equation}
Six sources have each parity. Four even offsets contribute six
pairs each to each even channel; four odd offsets likewise
contribute six pairs each to each odd channel. Two odd offsets
are forward and two reverse. Therefore the counts are
\begin{equation}
\begin{array}{c|rrr}
c_{\rm ch}&\text{positive}&\text{negative}&\text{total}\\\hline
0&24&0&24\\1&12&12&24\\2&24&0&24\\3&12&12&24
\end{array}
\label{der:algebra:s05:channel-census}
\end{equation}
The selector gives the signed-output census
\begin{equation}
\begin{array}{c|rrrr}
\text{value}&+e_0&-e_0&+e_{16}&-e_{16}\\\hline
\text{count}&36&12&36&12
\end{array}
\label{der:algebra:s05:output-census}
\end{equation}
The twelve negative rim squares are excluded from this distinct-pair count.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0005:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0005}.}\par
\begin{proof}
Starting from the frozen table, alter exactly the indicated
cell and extend bilinearly:
\begin{center}\small
\begin{tabular}{llll}
\toprule
Omitted block & Ordered factors & Frozen & Changed\\
\midrule
A1 & \(e_{16},e_{16}\) & \(e_0\)&\(0_V\)\\
A3 & \(e_0,e_0\) & \(e_0\)&\(0_V\)\\
A4 & \(e_1,e_1\) & \(-e_0\)&\(0_V\)\\
A5 & \(e_{16},e_1\) & \(e_1\)&\(0_V\)\\
A6 & \(e_1,e_2\) & \(e_{16}\)&\(e_0\)\\
A7 & \(e_1,e_4\) & \(0_V\)&\(e_0\)\\
A8 & \(e_4,e_9\) & \(0_V\)&\(e_0\)\\
A9 & \(e_4,e_5\) & \(e_0\)&\(e_{16}\)\\
\bottomrule
\end{tabular}
\end{center}
Each changed cell belongs to its named block only.
All other cells retain their required values. By
bilinearity the retained whole-carrier clauses follow
from the unchanged basis cells. Thus each comparison
violates its omitted block alone.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0006:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0006}.}\par
\begin{proof}
For the first assertion define a comparison map on all
vectors by
\begin{equation}
 x*y=xy+
 \begin{cases}
 x_1x_2y_1y_2e_0,&x,y\in F_{\rm arm},\\
 0_V,&\text{otherwise}.
 \end{cases}
\label{der:algebra:s05:c0006:p04:step-01}
\end{equation}
The added term is zero on every ordered basis pair, and
when either argument is the unit or the anchor. It also
vanishes for every mixed arm--rim pair, including zero.
All other binary clauses therefore remain valid. However
with \(a=e_1+e_2\),
\begin{equation}
 a*a-a*e_1-a*e_2=e_0\ne0_V,
\label{der:algebra:s05:c0006:p04:step-02}
\end{equation}
because the two terms with a single basis argument have
zero added term, while the added term in \(a*a\) is \(e_0\).
Additivity in the second argument fails. The comparison
map is not a real algebra in the bilinear sense.

For the second assertion the frozen law itself yields
\begin{equation}
 (e_1e_2)e_3=e_3,\qquad e_1(e_2e_3)=e_1.
\label{der:algebra:s05:c0006:p04:step-03}
\end{equation}
These are different vectors. Either binary tree can be
specified for a word, but A10 chooses the first. This
choice does not modify the table.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0007:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0007}.}\par
\begin{proof}
Within each diagonal triple the distinct pairs are
separated by four, requiring radius at least four.
For a fixed source \(e_{4+t+4a}\) in one diagonal group
and the targets of the consecutive group, write indices
modulo twelve. The displacements are \(1,5,9\) in some
order, of distances \(1,5,3\). At a radius of at least
five all three entries in a row must be signed units.
Their sum is odd and cannot be zero. Throughout \(4\le R<5\)
there are exactly two nonzero entries in every row;
opposite signs yield zero row sum, and the diagonal
support is complete. This proves necessity and
sufficiency within the stated class.

More explicitly, for distinct members of a diagonal triple
the cyclic distance is four. For consecutive diagonals the
three possible distances at every fixed source are
\begin{equation}
\{\Delta(r,s):s\in D_{t+1}\}=\{1,3,5\},
\qquad r\in D_t\ \text{in address coordinates}.
\label{der:algebra:r4:s05:threshold-distances}
\end{equation}
For radius at least five, a row consists of three unit signs.
If \(k\) are positive, its sum is
\begin{equation}
k-(3-k)=2k-3\ne0,\qquad k\in\{0,1,2,3\}.
\label{der:algebra:r4:s05:threshold-obstruction}
\end{equation}
For \(4\le R<5\) the exact support has size two and opposite
signs give zero row sum. The missing third entry is zero.
Together these conditions give
\begin{equation}
 \begin{gathered}
 \{R\in\mathbb R_{\ge 0}:\text{the stated conditions hold}\}=[4,5),\\
 [4,5)\cap\mathbb Z=\{4\}.
 \end{gathered}
 \label{der:algebra:r4:s05:threshold-interval}
\end{equation}
The integer distances distinguish the admitted set, not different
real thresholds inside the same interval.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0008:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0008}.}\par
\begin{proof}
A balanced row has either zero entries throughout or
two nonzero entries of opposite sign. The trace of
\(H^{\mathsf T}H\) equals six, so all three rows must
have exactly two nonzero entries. Each column also
has two because the diagonal of \(\mathsf G\) is two.
The three zero positions consequently form a permutation
matrix. There are \(3!\) such patterns.

For each zero pattern there are two independent signs
for each row, hence \(2^3\) assignments. Any two columns
meet in exactly one nonzero row; their two entries
there are opposite and their inner product equals
\(-1\). Thus all these matrices satisfy the full
Gram condition. There are \(3!2^3=48\).

Fixing the zero pattern gives
\(H=\operatorname{diag}(s_0,s_1,s_2)\mathsf D\),
where \(s_i\in\{-1,1\}\). Column balance forces
\(s_0-s_1=s_1-s_2=s_2-s_0=0\), leaving just the
two common sign choices. Positive forward normalization
selects \(\mathsf D\); reversing the ordered block
instead gives \(-\mathsf D^{\mathsf T}\), which has
transposed support.

For the row and column counting argument, the Gram matrix
has diagonal entries two and trace six, hence
\begin{equation}
\sum_{i,j=1}^{3}H_{ij}^2
=\operatorname{tr}(H^{\mathsf T}H)=6.
\label{der:algebra:r4:s05:contrast-trace}
\end{equation}
Every balanced row has at most two nonzero entries. All
three therefore attain that bound. Each column contains
exactly two nonzero entries as well. Each row and column
has a unique zero, giving six permutation supports.
The independent row signs give
\begin{equation}
3!\,2^3=48,\qquad
2^3=8\ \text{at fixed support}.
\label{der:algebra:r4:s05:contrast-count}
\end{equation}
On the prescribed support, with row signs \(s_0,s_1,s_2\)
relative to \(\mathsf D\), the column sums are
\begin{equation}
\mathbf u^{\mathsf T}
\operatorname{diag}(s_0,s_1,s_2)\mathsf D
=(s_0-s_1,\ s_1-s_2,\ s_2-s_0).
\label{der:algebra:r4:s05:contrast-balance}
\end{equation}
They vanish exactly when all signs agree. Both choices
are allowed, so the balanced fixed-support class has size two.
Row balance and the Gram condition alone do not select a
single matrix or its negative.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0009:p07:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0009}.}\par
\begin{proof}
The first and third conditions fix the first two values;
the second fixes the last two. The displayed selector
satisfies every condition since \(\tau_{\rm ret}^2\)
is the identity. In particular \(h(2)=h(3)\) follows
from the exchange and coherence conditions and need not
be added as a fourth premise.

Omitting normalization admits the globally interchanged
tuple; omitting exchange admits the constant \(e_0\)
tuple; omitting coherence admits
\((e_0,e_{16},e_{16},e_0)\). Each satisfies the two
retained groups and violates the omitted one.
\end{proof}

\phantomsection
\label{der:algebra:s05:c0010:p08:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S005_C0010}.}\par
\begin{proof}
The bilinear law induces the stated unique linear map
on the tensor product. Every \(e_i\) is the image of
\(e_0\otimes e_i\). Hence the map is onto, and the
rank--nullity theorem gives \(289-17=272\).

The fixed unit supplies a section of the linearized product.
Define \(s:V_{17}\to V_{17}\otimes V_{17}\) locally by
\(s(v)=e_0\otimes v\). Direct evaluation gives
\begin{equation}
\widehat\mu(s(v))=e_0v=v,\qquad
\widehat\mu s=I_{V_{17}}.
\label{der:algebra:r4:s05:unit-section}
\end{equation}
Thus the rank is seventeen. The tensor basis consists of
all 289 ordered basis tensors. Rank--nullity gives
\begin{equation}
\dim\ker\widehat\mu
=\dim(V_{17}\otimes_{\mathbb R}V_{17})-\operatorname{rank}\widehat\mu
=289-17=272.
\label{der:algebra:r4:s05:rank-nullity}
\end{equation}
More explicitly define the following tensor vectors, for
\(1\le i\le16\), \(0\le j\le16\):
\begin{equation}
\kappa_{ij}=e_i\otimes e_j-e_0\otimes(e_i e_j),
\qquad\widehat\mu(\kappa_{ij})=0_V.
\label{der:algebra:r4:s05:kernel-basis}
\end{equation}
In any linear combination of these vectors the coefficient
of \(e_i\otimes e_j\) with \(i>0\) is exactly the coefficient
of \(\kappa_{ij}\), so the 272 vectors are independent.
For arbitrary \(T=\sum_{i,j}T_{ij}e_i\otimes e_j\),
subtraction of the section of its image gives
\begin{equation}
T-e_0\otimes\widehat\mu(T)
=\sum_{i=1}^{16}\sum_{j=0}^{16}T_{ij}\kappa_{ij}.
\label{der:algebra:r4:s05:kernel-decomposition}
\end{equation}
If \(\widehat\mu(T)=0_V\) this is an expansion of \(T\) in
the displayed basis. This argument uses only bilinearity and
the fixed unit; it does not identify the tensor kernel with
the nonlinear set of zero-product pairs.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S006}}

\phantomsection
\label{der:algebra:s06:c0003:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S006_C0003}.}\par
\begin{proof}
The unit and the anchor commute with every basis
element by A1, A3 and A5. Equal factors give zero
bracket; mixed arm--rim factors also give zero.
Distinct arm factors produce \(\pm2e_{16}\).
Even-distance rim factors commute; odd-distance
admitted rim factors give signed twice an anchor
basis vector by A9. The two excluded windows give
zero bracket. Thus every bracket belongs to \(C_{\rm anc}\)
by bilinearity. Conversely
\begin{equation}
 [e_1,e_2]_\mu=2e_{16},\qquad
 [e_4,e_5]_\mu=2e_0 .
 \label{FR02_NEW_S006_C0003_E02}
\end{equation}
The latter pair has addresses zero and one, so its
forward and reverse products are \(e_0\) and \(-e_0\).
The independent two-dimensional carrier is therefore
the entire bracket image. Both of its generators
commute with all vectors, which proves the second
equality and the rank statement.
\end{proof}

\phantomsection
\label{der:algebra:s06:c0005:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S006_C0005}.}\par
\begin{proof}
By Theorem~\ref{FR02_NEW_S006_C0003} each inner
bracket lies in \(C_{\rm anc}\), and every bracket
of an element of that carrier with any vector is
zero. Each of the three terms is therefore zero
separately. This is a proof on the whole real vector
space. It requires neither associativity of the raw
product nor cancellation between different nonzero
nested brackets.

In particular, for arbitrary \(x,y,z\in V_{17}\),
\begin{equation}
 [x,y]_\mu=xy-yx\in C_{\rm anc},\qquad
 [c,z]_\mu=0_V\quad(c\in C_{\rm anc}).
 \label{der:algebra:jacobi:central-bracket}
\end{equation}
Keeping each original parenthesization gives
\begin{equation}
 \begin{aligned}
 [[x,y]_\mu,z]_\mu
 &= (xy)z-(yx)z-z(xy)+z(yx)\\
 &=0_V .
 \end{aligned}
 \label{der:algebra:jacobi:individual-term}
\end{equation}
Cyclically applying the same equality to \((y,z,x)\)
and \((z,x,y)\) gives the full twelve-term expansion
\begin{equation}
 \begin{aligned}
 \mathcal J_\mu(x,y,z)
 &= (xy)z-(xz)y-(yx)z+(yz)x+(zx)y-(zy)x\\
 &\quad-x(yz)+x(zy)+y(xz)-y(zx)-z(xy)+z(yx)\\
 &=0_V .
 \end{aligned}
 \label{der:algebra:jacobi:full-expansion}
\end{equation}
Finally, antisymmetry of the commutator implies the
equivalent conventional right-nested identity
\begin{equation}
 \begin{aligned}
 [x,[y,z]_\mu]_\mu+[y,[z,x]_\mu]_\mu+[z,[x,y]_\mu]_\mu
 &=-\mathcal J_\mu(x,y,z)\\
 &=0_V .
 \end{aligned}
 \label{der:algebra:jacobi:right-nested}
\end{equation}
Here all cancellations follow from the raw multiplication and
its bilinear extension. The bracket annihilator property does
not identify the anchor with the full nonassociative centre.
\end{proof}

\phantomsection
\label{der:algebra:s06:c0007:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S006_C0007}.}\par
\begin{proof}
The Jacobi identity has already been proved for all
real vectors. The first term is zero even with the
third argument replaced by \([x,z]_\mu\), and the
second is the bracket of zero with \(x\).
Hence both terms vanish. The statement is exactly
the Malcev identity of the derived anticommutative
algebra, with no assertion about the raw product
being anticommutative.

In the declared bracket algebra,
\begin{equation}
\mathcal J_\mu(x,y,[x,z]_\mu)=0_V,\qquad
[\mathcal J_\mu(x,y,z),x]_\mu=[0_V,x]_\mu=0_V.
\label{der:algebra:r4:s06:malcev-terms}
\end{equation}

The repeated argument \(x\) is quadratic, so a basis
triple test alone is not in general a proof of Malcev.
The correct additional finite test is obtained by
polarizing that argument. Define
\begin{align}
 \mathcal P_\mu(a,b;y,z)
 &=\mathcal M_\mu(a+b,y,z)
   -\mathcal M_\mu(a,y,z)-\mathcal M_\mu(b,y,z)
   \nonumber\\
 &=\mathcal J_\mu(a,y,[b,z]_\mu)
   +\mathcal J_\mu(b,y,[a,z]_\mu)\nonumber\\
 &\quad-[\mathcal J_\mu(a,y,z),b]_\mu
       -[\mathcal J_\mu(b,y,z),a]_\mu .
 \label{FR02_NEW_S006_C0007_E02}
\end{align}
All four arguments of \(\mathcal P_\mu\) are linear,
by bilinearity of the bracket and trilinearity of
\(\mathcal J_\mu\). Over the real field
\begin{equation}
 \mathcal P_\mu(x,x;y,z)=2\mathcal M_\mu(x,y,z).
 \label{FR02_NEW_S006_C0007_E03}
\end{equation}
Consequently the vanishing of \(\mathcal P_\mu\)
on the \(17^4=83521\) ordered basis quadruples implies
the general Malcev identity. This proves the universal identity from the polarized
four-linear residual. It is separate from the direct
proof using the already established Jacobi identity.
\end{proof}

\phantomsection
\label{der:algebra:s06:c0008:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S006_C0008}.}\par
\begin{proof}
Bilinearity, alternation and Jacobi are established.
The lower central series has second term \(C_{\rm anc}\)
and third term \(\{0_V\}\). The second term is
nonzero, so the class is two and not one.

The bracket image and its annihilation give the lower central
series directly:
\begin{equation}
\gamma_1=V_{17},\qquad
\gamma_2=[V_{17},V_{17}]_\mu=C_{\rm anc}\ne\{0_V\},
\qquad\gamma_3=[V_{17},C_{\rm anc}]_\mu=\{0_V\}.
\label{der:algebra:r4:s06:lower-central}
\end{equation}
Thus the bracket algebra has nilpotency class exactly two.
No multiplication associativity of the original carrier is used.
\end{proof}

\phantomsection
\label{der:algebra:s06:c0009:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S006_C0009}.}\par
\begin{proof}
Write a general vector as its boundary part, arm
part with coefficients \(a_1,a_2,a_3\), and rim
part with coefficients \(b_0,\ldots,b_{11}\) in
the original address ordering. In a bracket with
an arm, the boundary and rim parts vanish.
The arm equations from A6 reduce to
\(a_1=a_2=a_3\).
For the rim write all coefficient indices modulo
twelve. For fixed \(r\), the only nonzero distinct
rim brackets with first factor \(e_{4+r}\) occur
at displacements \(1,3,-1,-3\). The displacements
\(1\) and \(-3\) use the same channel modulo four
and have opposite signs; the displacements \(3\)
and \(-1\) use the other odd channel and also have
opposite signs. The two outputs are independent
because one is \(e_0\) and the other is \(e_{16}\).
The vanishing of the bracket with this rim part
therefore requires
\begin{equation}
 b_{r+1}-b_{r-3}=0,\qquad
 b_{r+3}-b_{r-1}=0 .
\label{der:algebra:s06:c0009:p05:step-01}
\end{equation}
For all \(r\) these conditions are equivalent to
\(b_{s+4}=b_s\) for every address \(s\).
Thus the rim part is a linear combination of
the four diagonal sums displayed in the proposition.
Conversely these coefficient equalities annihilate
every bracket with a basis vector, hence with all
vectors. The seven generators have disjoint support
between the three displayed summands, and the four
rim sums have disjoint supports. They are independent.

For the three arm coordinates the vanishing bracket equations
are the successive differences of the coordinates. For the
rim the equations just proved identify entries separated by
four. Their simultaneous solution, including the free anchor,
is
\begin{equation}
\dim Z_{\rm Lie}=2+1+4=7,\qquad
\operatorname{rank}\bigl(x\mapsto [\,\cdot,x]_\mu\bigr)
=17-7=10.
\label{der:algebra:r4:s06:radical-dimension}
\end{equation}
The last map has codomain
\(\operatorname{Hom}_{\mathbb R}(V_{17},V_{17})\).
This rank is different from the rank two of the linearized
bracket on the exterior square. The centre here is only the
centre for the derived bracket.
\end{proof}

\phantomsection
\label{der:algebra:s06:c0011:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S006_C0011}.}\par
\begin{proof}
Replace the A9 selector by the constant \(e_0\)
selector, leaving its signs, all other cells and
bilinear extension unchanged. The resulting
comparison differs from RAW, for example on
\(e_4e_6\). All stated retained binary clauses
and the support and reversal signs still hold.
Its commutator image lies in \(C_{\rm anc}\);
both boundary elements still commute with the
whole carrier. The proof of Jacobi and Malcev
therefore applies to the comparison law too.
Thus those identities cannot distinguish the
two laws by themselves.
\end{proof}

\subsubsection{Local Heisenberg bracket carriers and the finite-matrix obstruction}
\label{der:algebra:r4:s06:heisenberg:proof}
\begin{proof}
The table gives the two independent brackets
\begin{equation}
[e_4,e_5]_\mu=2e_0,\qquad [e_1,e_2]_\mu=2e_{16}.
\label{der:algebra:r4:s06:heisenberg-brackets}
\end{equation}
Both target vectors belong to the bracket centre. In each
of the two three-dimensional spans write the first two
displayed generators as \(X,Y\) and their bracket as \(Z\).
They are independent, and all brackets are determined by
\begin{equation}
[X,Y]_\mu=Z,\qquad [X,Z]_\mu=[Y,Z]_\mu=0_V.
\label{der:algebra:r4:s06:heisenberg-law}
\end{equation}
The linear map from the standard three-dimensional
Heisenberg Lie algebra taking its ordered generators to
\(X,Y,Z\) is bijective and bracket preserving. There is
no assertion of closure under the original product.
For a finite-dimensional bracket-preserving linear matrix
representation with \(\rho(e_0)=I_n\), \(n>0\), put
\(A=\rho(e_4)\), \(B=\rho(e_5)\). Then
\begin{equation}
AB-BA=\rho([e_4,e_5]_\mu)=2I_n.
\label{der:algebra:r4:s06:matrix-commutator}
\end{equation}
Over either the real or complex field finite sums give
\begin{equation}
\operatorname{tr}(AB)=\sum_{i,j}A_{ij}B_{ji}
=\sum_{i,j}B_{ij}A_{ji}=\operatorname{tr}(BA).
\label{der:algebra:r4:s06:trace-cyclicity}
\end{equation}
Hence taking traces gives
\begin{equation}
0=\operatorname{tr}(AB-BA)=2n\ne0.
\label{der:algebra:r4:s06:trace-obstruction}
\end{equation}
This excludes exactly such finite-matrix representations
with the specified unit image. It does not rule out
representations with other images of the central element, or
prove a statement about unbounded operators.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S007}}

\phantomsection
\label{der:algebra:s07:c0002:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S007_C0002}.}\par
\begin{proof}
Expand by A2. The three equal-factor products give
\(-\sum_a f_ag_a e_0\). The six distinct-factor products
give
\begin{equation}
 \bigl(f_1g_2-f_2g_1+f_2g_3-f_3g_2+
 f_3g_1-f_1g_3\bigr)e_{16}.
\label{der:algebra:s07:c0002:p01:step-01}
\end{equation}
The coefficient is the sum of the three components of the
alternating vector
\begin{equation}
 \mathbf f\times\mathbf g=
 \begin{pmatrix}
 f_2g_3-f_3g_2\\ f_3g_1-f_1g_3\\ f_1g_2-f_2g_1
 \end{pmatrix}.
 \label{FR02_NEW_S007_C0002_E02}
\end{equation}
This proves the product formula and the sign convention.
\end{proof}

\phantomsection
\label{der:algebra:s07:c0004:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S007_C0004}.}\par
\begin{proof}
In the general product put \(g=f\). All alternating terms
vanish. Polarizing the square gives
\begin{equation}
 (f+g)^2-f^2-g^2=fg+gf=-2g_F(f,g)e_0.
\label{der:algebra:s07:c0004:p02:step-01}
\end{equation}
The explicit coordinate formula gives positivity, symmetry
and bilinearity. It is therefore precisely the ordinary
Euclidean coefficient inner product in this basis.
\end{proof}

\phantomsection
\label{der:algebra:s07:c0005:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S007_C0005}.}\par
\begin{proof}
The distinct-factor terms of \(e_if+fe_i\) cancel, and
its equal-factor term is \(-2f_ie_0\). Multiplication of
this sum by \(e_i\) yields \(-2f_ie_i\) with the indicated
parentheses. The resulting coordinate formula proves
linearity, the ranks, \({\cal R}_i{\cal R}_j=0\) for
\(i\ne j\), \({\cal R}_i^2={\cal R}_i\), and
\(\sum_i{\cal R}_i=I\) on \(F_{\rm arm}\).

For the marked coordinate operators, direct substitution gives
\begin{equation}
\mathcal R_i(f)=f_i e_i,\quad
\mathcal R_i\mathcal R_j=\delta_{ij}\mathcal R_i,\quad
\sum_{i=1}^3\mathcal R_i=I_{F_{\rm arm}}.
\label{der:algebra:r4:s07:reader-idempotents}
\end{equation}
For positive cyclic \((i,j,k)\) the two products of separately
marked coordinates use the same ordered raw factor pair,
so their difference is
\begin{equation}
\begin{aligned}
\mathcal R_j(f)\mathcal R_k(g)-\mathcal R_j(g)\mathcal R_k(f)
&=(f_jg_k-g_jf_k)e_j e_k\\
&=(f_jg_k-g_jf_k)e_{16}.
\end{aligned}
\label{der:algebra:r4:s07:marked-minor}
\end{equation}
Collecting the three scalar coefficients in their prescribed
slots recovers the alternating coordinate column. This uses
three marked readings, not an inverse of a single unmarked
scalar readout.
\end{proof}

\phantomsection
\label{der:algebra:s07:c0007:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S007_C0007}.}\par
\begin{proof}
The equation \(A_F\mathbf f=0\) says
\(f_2=f_3,\ f_3=f_1,\ f_1=f_2\). Direct matrix
multiplication gives the square displayed above.
\end{proof}

\phantomsection
\label{der:algebra:s07:c0008:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S007_C0008}.}\par
\begin{proof}
For two arm vectors the output is in the anchor carrier,
where the extended map vanishes. On the right-hand side
of the derivation identity the symmetric coefficient is
zero because \(A_F^{\mathsf T}=-A_F\). The alternating
coefficient is zero because
\(A_F^{\mathsf T}A_F+A_FA_F=0\).
When one input is in the anchor carrier and the other
in the arm carrier, its action is a scalar multiple
of that arm input by A3 and A5, and the scalar commutes
with the linear map. All mixed arm--rim products vanish.
For two rim inputs the output is in the anchor carrier
and all three terms of the derivation equation vanish.
These cases exhaust the direct decomposition.
\end{proof}

\subsubsection{Coefficient minors and the positive inner product}
\label{der:algebra:r4:s07:lagrange:proof}
\begin{proof}
The raw symmetric readout supplies \(\mathbf f^{\mathsf T}\mathbf g\).
The three marked readings yield the three alternating minors.
Squaring and summing them gives
\begin{equation}
\begin{aligned}
\sum_{i<j}(f_i g_j-f_j g_i)^2
&=\sum_{i<j}(f_i^2g_j^2+f_j^2g_i^2-2f_i f_jg_i g_j)\\
&=\left(\sum_i f_i^2\right)\left(\sum_j g_j^2\right)
-\left(\sum_i f_i g_i\right)^2 .
\end{aligned}
\label{der:algebra:r4:s07:lagrange-expansion}
\end{equation}
The three-coordinate cross product has precisely these minors
up to signs and order, so
\begin{equation}
\|\mathbf f\times\mathbf g\|^2
+\bigl(\mathbf f^{\mathsf T}\mathbf g\bigr)^2
=\|\mathbf f\|^2\|\mathbf g\|^2.
\label{der:algebra:r4:s07:lagrange}
\end{equation}
The left square sum is nonnegative. Hence
\begin{equation}
|\mathbf f^{\mathsf T}\mathbf g|
\le\|\mathbf f\|\,\|\mathbf g\|.
\label{der:algebra:r4:s07:cauchy}
\end{equation}
Equality holds if and only if every minor vanishes.
If \(\mathbf f=0\) this is immediate. Otherwise choose an
index \(i\) with \(f_i\ne0\). Vanishing minors give
\(g_j=(g_i/f_i)f_j\) for every \(j\), proving linear
dependence. The converse follows by substitution. The
coefficient norm and the marked-coordinate reconstruction
supply all these terms; no physical norm is asserted.
\end{proof}

\subsubsection{Collective arm, normalized alternating generator and Rodrigues form}
\label{der:algebra:r4:s07:rotation:proof}
\begin{proof}
Using the explicit signed arm matrix one finds
\begin{equation}
A_F^{\mathsf T}=-A_F,\qquad
A_F\mathbf n=0,\qquad
A_F^2=\mathbf n\mathbf n^{\mathsf T}-3I_3.
\label{der:algebra:r4:s07:AF-square}
\end{equation}
The vanishing coordinate differences show that the kernel
is exactly the line of \(\mathbf n\). Since
\(\mathbf n^{\mathsf T}\mathbf n=3\), the stated projectors satisfy
\begin{equation}
P_n^2=P_n,\quad P_{\perp,\rm arm}^2=P_{\perp,\rm arm},
\quad P_nP_{\perp,\rm arm}=0,\quad P_n+P_{\perp,\rm arm}=I_3.
\label{der:algebra:r4:s07:projectors}
\end{equation}
Normalization gives
\begin{equation}
J_F^2=-P_{\perp,\rm arm},\quad
J_F^3=-J_F,\quad J_FP_n=P_nJ_F=0.
\label{der:algebra:r4:s07:J-powers}
\end{equation}
The power series of the real matrix exponential converges
absolutely in every matrix norm. Separating its even and odd
powers, including the constant term, gives
\begin{equation}
\exp(\theta J_F)
=P_n+\cos\theta\,P_{\perp,\rm arm}+\sin\theta\,J_F
=I_3+\sin\theta\,J_F+(1-\cos\theta)J_F^2.
\label{der:algebra:r4:s07:rotation-exp}
\end{equation}
The skew symmetry implies
\(\exp(\theta J_F)^{\mathsf T}\exp(\theta J_F)=I_3\).
It commutes with \(A_F\) and fixes \(\mathbf n\). Thus it
preserves both coefficients of the exact arm product.
When extended by the identity on the anchor and rim, the
static anchor action and the mixed zero products ensure
preservation of every other product type. Its inverse is
\(\exp(-\theta J_F)\).
For the conventional cross-product matrix \(K\mathbf x=
\mathbf n\times\mathbf x\), direct evaluation on coordinate
columns gives
\begin{equation}
K=\begin{pmatrix}0&-1&1\\1&0&-1\\-1&1&0\end{pmatrix}
=-A_F,\qquad
J_F=-K/\sqrt3.
\label{der:algebra:r4:s07:rotation-sign}
\end{equation}
Consequently the standard Rodrigues matrix for the unit
axis \(\mathbf n/\sqrt3\) with angle \(\theta\) is
\begin{equation}
R(\theta)=I_3+\sin\theta\,\frac{K}{\sqrt3}
+(1-\cos\theta)\frac{K^2}{3}
=\exp(-\theta J_F).
\label{der:algebra:r4:s07:rodrigues}
\end{equation}
This sign distinction is required when comparing the ordered
raw matrix to the conventional cross-product orientation.
The exponential of \(+\theta J_F\) corresponds to the
opposite conventional angle. The construction does not select
a physical rotation or evolution parameter.
\end{proof}

\subsubsection{Signed square coefficients and restricted Clifford relation}
\label{der:algebra:r4:s07:signed:proof}
\begin{proof}
By the exact arm law \(f^2=-\|\mathbf f\|^2 e_0\).
The two distinct elements \(e_0,e_{16}\) have the same
square \(e_0\) and both act as a two-sided unit on this
arm carrier. Thus for \(h\in\{e_0,e_{16}\}\) and real \(t\),
bilinear expansion gives
\begin{equation}
\begin{aligned}
(th+f)^2&=t^2h^2+t(hf+fh)+f^2\\
&=(t^2-\|\mathbf f\|^2)e_0+2tf .
\end{aligned}
\label{der:algebra:r4:s07:signed-expansion}
\end{equation}
Both distinct carriers therefore have the same signed
\(e_0\)-coefficient form, whose diagonal coefficient matrix is
\begin{equation}
\operatorname{diag}(1,-1,-1,-1),\qquad
q(t,\mathbf f)=t^2-f_1^2-f_2^2-f_3^2.
\label{der:algebra:r4:s07:signature}
\end{equation}
The identification of the two coefficient charts is not
an equality \(e_0=e_{16}\), nor a multiplication-preserving
identification of the two carriers. In particular, neither
coefficient reading alone is a physical metric.
The squares and the reversed distinct arm products also give
\begin{equation}
e_i e_j+e_j e_i=-2\delta_{ij}e_0
\qquad(1\le i,j\le3).
\label{der:algebra:r4:s07:clifford-anticommutator}
\end{equation}
These are exactly the three negative-sign generator
anticommutator relations. However the raw table also gives
\begin{equation}
(e_1e_2)e_3=e_3\ne e_1=e_1(e_2e_3).
\label{der:algebra:r4:s07:nonassociative-obstruction}
\end{equation}
Thus the generator relation does not realize an associative
Clifford algebra with the raw multiplication. The same witness
excludes identifying the raw arm--anchor algebra with the
associative quaternion algebra.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S008}}

\phantomsection
\label{der:algebra:s08:c0003:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S008_C0003}.}\par
\begin{proof}
The four displacements are \(+1,+5,-5,-1\).
The raw values have respective signed coefficient sums
\(1,0,0,-1\), regardless of which anchor lane is used.
The two characters have value columns
\((1,1,-1,-1)^{\mathsf T}\) and
\((1,-1,1,-1)^{\mathsf T}\). Their half-sum gives
exactly the stated four values.

Writing the columns in the ordered residue list \(1,5,7,11\)
gives the exact finite equality
\begin{equation}
\begin{array}{c|rrrr}
d&1&5&7&11\\\hline
\chi_{-4}(d)&1&1&-1&-1\\
\chi_{-3}(d)&1&-1&1&-1\\
2k(d)&2&0&0&-2
\end{array}
\label{der:algebra:r4:s08:characters}
\end{equation}
At \(d=1\) the selected channel returns one of the two
positive anchor vectors; at \(d=11\) it returns its signed
negative in the corresponding channel. Their coefficient
sums are \(+1,-1\) regardless of the source. At \(d=5,7\)
the cyclic distance is five, and the raw product is zero.
This establishes the identity on the specified finite unit
residue domain, without any analytic extension.
\end{proof}

\phantomsection
\label{der:algebra:s08:c0005:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S008_C0005}.}\par
\begin{proof}
Each ordinary sum has three negative squares. The two
distance-one unordered pairs cancel after including
both orders. The remaining pair has distance two and
channel \(6m+2\bmod4\). Its two ordered products return
\(2e_{16}\) for even \(m\) and \(2e_0\) for odd \(m\).
In a diagonal group all three unordered distinct
pairs have distance four, giving six ordered products
in channel \(2t\bmod4\). Add the three negative squares.
In a root fibre every distinct pair has distance three
or six. The former cancel in the two orders, while the
latter vanish. Only the four negative squares remain.

For each ordinary triple write its three consecutive address
representatives as \(3m,3m+1,3m+2\). The two distinct
distance-one pairs cancel with their reversals and the
distance-two pair contributes twice its anchor value:
\begin{equation}
t_m^2=-3e_0+
\begin{cases}2e_{16},&m\text{ even},\\2e_0,&m\text{ odd}.\end{cases}
\label{der:algebra:r4:s08:ordinary-square}
\end{equation}
The diagonal triple has six distinct ordered pairs, all
of distance four and channel \(2t\bmod4\), so
\begin{equation}
d_t^2=-3e_0+
\begin{cases}6e_0,&t\text{ even},\\6e_{16},&t\text{ odd}.\end{cases}
\label{der:algebra:r4:s08:diagonal-square}
\end{equation}
For the root fibre, four negative squares remain because
each distance-three term cancels its reversed term and
each distance-six term is zero:
\begin{equation}
v_u^2=-4e_0.
\label{der:algebra:r4:s08:root-square}
\end{equation}
All three formulas use their fixed distinct basis groups.
No equivalence of the corresponding sums or spans is implied.
\end{proof}

\phantomsection
\label{der:algebra:s08:c0008:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S008_C0008}.}\par
\begin{proof}
Both expressions for \(d_t^2\) in the square theorem have
anchor coefficient sum three, and both \(e_0\) and
\(e_{16}\) fix the rim on the left. This proves the cube
formula. The left fourth evaluation is \(3d_t^2\).
For even \(t\), both fourth evaluations are \(9e_0\).
For odd \(t\) the repeated square is
\begin{equation}
 (-3e_0+6e_{16})^2=45e_0-36e_{16},
\label{der:algebra:s08:c0008:p03:step-01}
\end{equation}
using the anchor square and its unit. The left fourth
evaluation is \(-9e_0+18e_{16}\). Subtraction gives
the stated difference.
\end{proof}

\phantomsection
\label{der:algebra:s08:c0010:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S008_C0010}.}\par
\begin{proof}
The three nonidentity unit residues square to 1; their
pairwise distinct products are the remaining nonidentity
residues. Thus the unit group is the Klein four group.
Within the selected four rim addresses, equal factors
give the negative square. The products with numerical
residue five have distance four and channel zero;
residue seven gives the opposite excluded pair;
residue eleven gives distance two and channel two.
This may also be read directly from the four-by-four
table. Each of its sixteen ordered pairs has the
stated value.
\end{proof}

\phantomsection
\label{der:algebra:s08:c0012:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S008_C0012}.}\par
\begin{proof}
If residue zero occurs, that one block is closed and
minimality forces a singleton. If both residues one and
two occur, the pair is closed and minimality forces
the complementary pair. Otherwise all entries equal
one or all equal two. The count must be a multiple
of three; minimality forces exactly three. Conversely
each listed pattern is closed and has no nonempty
proper closed part.
\end{proof}

\phantomsection
\label{der:algebra:s08:c0014:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S008_C0014}.}\par
\begin{proof}
Each residue class contains every one of the four unit
coordinate outputs, with the positive multiplicities
proved above. Every minimal class is defined only by
its residue pattern, and every choice of an output for
each entry can therefore be realized. A sum of \(k\)
signed coordinate units has Manhattan length at most
\(k\) and the same parity as \(k\). Conversely any
integer point satisfying those conditions is realized by
taking its signed coordinate steps and filling the
remaining even count by opposite pairs. This proves
the three support sets. The integer shells at
distances one, two and three have respectively four,
eight and twelve points, so including zero gives
\(1+4+8+12=25\).
\end{proof}

\subsubsection{Ordered and unordered support counts}
\label{der:algebra:r4:s08:count:proof}
\begin{proof}
At each rim address, exactly one target is equal, eight
distinct targets have distances one through four, and the
three excluded targets have distances five or six. Hence
\begin{equation}
12(1+8)=108,\qquad12(2+1)=36,\qquad108+36=12^2.
\label{der:algebra:r4:s08:ordered-support}
\end{equation}
Reversal preserves support and has no fixed distinct ordered
pair. Equal pairs are the twelve fixed points. Thus counting
its orbits gives
\begin{equation}
\#\text{admitted orbits}=12+96/2=60,\qquad
\#\text{excluded orbits}=36/2=18,\qquad60+18=78.
\label{der:algebra:r4:s08:unordered-support}
\end{equation}
The free space on unordered support records has dimension
78, and its admitted-coordinate span has dimension 60.
These counts concern support only: odd admitted products
change sign under reversal. Raw multiplication therefore
does not descend as an unordered product with those values.
The actual raw rim products belong to the two-dimensional
anchor carrier.
\end{proof}

\subsubsection{Ordered rim aggregates and finite multiset imprints}
\label{der:algebra:r5:s08:scope}
\begin{proof}[Bilinear expansion of every ordered aggregate]
For rim addresses, write
\(e_{4+r}e_{4+s}=c_{rs}^{(0)}e_0+c_{rs}^{(16)}e_{16}\)
be the two coefficients read from the frozen multiplication
table. For fixed address subsets \(A,B\) bilinearity yields
\begin{equation}
 \left(\sum_{r\in A}e_{4+r}\right)
 \left(\sum_{s\in B}e_{4+s}\right)=
 \left(\sum_{r\in A,s\in B}c_{rs}^{(0)}\right)e_0+
 \left(\sum_{r\in A,s\in B}c_{rs}^{(16)}\right)e_{16}.
 \label{der:algebra:r5:s08:aggregate}
\end{equation}
No three-factor associativity has been assumed. The
ordered nine-term products for the four consecutive
triples \(T_m=\{3m,3m+1,3m+2\}\) have coefficient
matrix (each entry is \((e_0,e_{16})\) coordinates)
\begin{equation}
 {\cal M}_T=
 \begin{pmatrix}
 (-3,2)&(4,4)&(2,0)&(0,0)\\
 (0,0)&(-1,0)&(4,4)&(0,2)\\
 (2,0)&(0,0)&(-3,2)&(4,4)\\
 (4,4)&(0,2)&(0,0)&(-1,0)
 \end{pmatrix}.
 \label{der:algebra:r5:s08:ordinary}
\end{equation}
For example \(t_0t_1\) has four \(+e_0\), four
\(+e_{16}\), and one zero among its nine raw terms;
the reverse product is zero. For the four diagonal
triples \(D_t=\{t,t+4,t+8\}\), all distinct
self-products have distance four and all self-return
squares equal \(-e_0\). The 16 products are
\begin{equation}
 {\cal M}_D=
 \begin{pmatrix}
 (3,0)&(0,0)&(0,6)&(0,0)\\
 (0,0)&(-3,6)&(0,0)&(6,0)\\
 (0,6)&(0,0)&(3,0)&(0,0)\\
 (0,0)&(6,0)&(0,0)&(-3,6)
 \end{pmatrix}.
 \label{der:algebra:r5:s08:diagonal}
\end{equation}
For the root fibres \(R_u=\{u,u+3,u+6,u+9\}\),
summing 16 raw terms for each product yields
\begin{equation}
 {\cal M}_R=
 \begin{pmatrix}
 (-4,0)&(6,6)&(2,2)\\
 (2,2)&(-4,0)&(6,6)\\
 (6,6)&(2,2)&(-4,0)
 \end{pmatrix}.
 \label{der:algebra:r5:s08:roots}
\end{equation}
For the corrected numerical quartets \(Q_P,Q_B,Q_C\)
at address indices
\(\{0,4,6,10\}\), \(\{1,3,7,9\}\), and \(\{2,5,8,11\}\)
respectively, the 16-term products give
\begin{equation}
 {\cal M}_Q=
 \begin{pmatrix}
 (0,4)&(-2,2)&(6,2)\\
 (2,-2)&(0,4)&(2,6)\\
 (2,6)&(6,2)&(-4,0)
 \end{pmatrix}.
 \label{der:algebra:r5:s08:quartets}
\end{equation}
These four matrices comprise 50 ordered aggregate
entries and are not made symmetric by an unordered
support count.
\end{proof}

\begin{proof}[Fourth-order ambiguity under the anchor square]
The frozen left action of both \(e_0\) and \(e_{16}\)
fixes every rim basis element. Since \(d_t^2\)
has anchor-coefficient sum three,
\((d_t^2)d_t=3d_t\). For odd \(t\),
\(d_t^2=-3e_0+6e_{16}\); now \(e_{16}^2=e_0\)
and the associative anchor-plane product yield
\begin{equation}
 \begin{aligned}
 (d_t^2)^2&=45e_0-36e_{16},\\
 ((d_t^2)d_t)d_t&=3d_t^2=-9e_0+18e_{16},\\
 (d_t^2)^2-((d_t^2)d_t)d_t&=54(e_0-e_{16}).
 \end{aligned}
 \label{der:algebra:r5:s08:fourth-diagonal}
\end{equation}
From the quartet matrix one reads
\(q_P^2=q_B^2=4e_{16}\) and \(q_C^2=-4e_0\).
The two distinct binary trees therefore produce
\begin{equation}
 \begin{aligned}
 (q_P^2)^2&=(q_B^2)^2=(q_C^2)^2=16e_0,\\
 ((q_P^2)q_P)q_P&=((q_B^2)q_B)q_B=16e_{16},\\
 ((q_C^2)q_C)q_C&=16e_0.
 \end{aligned}
 \label{der:algebra:r5:s08:fourth-quartet}
\end{equation}
The repeated-square identity is not a power-associativity
claim for the full nonassociative algebra.
\end{proof}

\begin{proof}[Complete admitted-block residue census]
For the admitted displacement \(\delta\) with
\(-4\leq\delta\leq4\), set \(s=r+\delta\) modulo
twelve. Fixing the block residue \(u=r+s\pmod3\)
requires \(2r+\delta\equiv u\pmod3\).
There are exactly four address solutions for each
of the nine allowed displacements, hence
\begin{equation}
 \#\{(r,s):\Delta(r,s)\leq4,\
                 r+s\equiv u\pmod3\}=9\cdot4=36.
 \label{der:algebra:r5:s08:block-count}
\end{equation}
Separating the self-returns, the four even nonzero
displacements, and the four odd signed displacements
gives the exact marginal in every residue:
\begin{equation}
 \begin{array}{c|rrrr}
 \text{output}&+e_0&-e_0&+e_{16}&-e_{16}\\\hline
 \text{count}&12&8&12&4.
 \end{array}
 \label{der:algebra:r5:s08:residue-marginal}
\end{equation}
Distances five and six are not admitted; their zero
outcome is not one of these signed outputs.
\end{proof}

\begin{proof}[Minimal residue-closed multisets]
A minimal zero-sum sequence in \(\mathbb Z/3\mathbb Z\)
contains either the singleton \(0\), the pair
\(1,2\), or three identical nonzero residues.
Indeed, zero itself, or a complementary pair,
would otherwise be a proper closed subsequence,
and three equal nonzero residues is the first
return of the remaining case. Thus
\begin{equation}
 {\cal Z}_{\min}=\{(0),(1,2),(1,1,1),(2,2,2)\}.
 \label{der:algebra:r5:s08:minimal-pattern}
\end{equation}
Every residue contains 36 distinguishable blocks.
If repetition is allowed within each homogeneous
triple, the exact counts of these multiset classes are
\begin{equation}
 N_1=36,\quad N_2=36^2=1296,\quad
 N_{3,1}=N_{3,2}=\binom{38}{3}=8436.
 \label{der:algebra:r5:s08:minimal-count}
\end{equation}
The complementary pair chooses one block from each
different residue, and is not counted twice.
\end{proof}

\begin{proof}[Two-coordinate imprints and their finite spectra]
For a finite multiset of blocks, let
\(n_\alpha^\pm\) count the outputs \(\pm e_\alpha\)
for \(\alpha\in\{0,16\}\). The imprint is defined
by addition of these outputs, not multiplication:
\begin{equation}
 (H_0,H_{16})=(n_0^+-n_0^-,
               n_{16}^+-n_{16}^-).
 \label{der:algebra:r5:s08:imprint}
\end{equation}
Every signed unit direction occurs in each
residue class. Hence for minimal \(k\)-block
classes (\(k=1,2,3\)) every parity-compatible
lattice vector and only such a vector occurs:
\begin{equation}
 {\cal C}_k=\{(a,b)\in\mathbb Z^2:
 |a|+|b|\le k,\ |a|+|b|\equiv k\pmod2\},
 \quad\#\bigcup_{k=1}^3{\cal C}_k
 =1+4(1+2+3)=25.
 \label{der:algebra:r5:s08:diamond}
\end{equation}
The one-block Laurent enumerator per residue is
\(F(X,Y)=12X+8X^{-1}+12Y+4Y^{-1}\).
For a complementary two-block pair the classes
are different, so multiplying their enumerators
counts each pair exactly once:
\begin{equation}
 \sum_{a,b}N_2(a,b)X^aY^b=F(X,Y)^2,
 \quad N_2(0,0)=2(12\cdot8+12\cdot4)=288,
 \quad \sum_{a,b}N_2(a,b)=36^2.
 \label{der:algebra:r5:s08:pair-hist}
\end{equation}
For a homogeneous three-block multiset, one
may repeat a particular block. The \(12,8,12,4\)
distinguishable blocks of the four output types
then give the multiset generating function
\begin{equation}
 \sum_{a,b}N_3(a,b)X^aY^b
 =[z^3](1-zX)^{-12}(1-zX^{-1})^{-8}
 (1-zY)^{-12}(1-zY^{-1})^{-4}.
 \label{der:algebra:r5:s08:triple-hist}
\end{equation}
Specializing \(X=Y=1\) yields the exact total
\begin{equation}
 \sum_{a,b}N_3(a,b)=[z^3](1-z)^{-36}
 =\binom{38}{3}=8436.
 \label{der:algebra:r5:s08:triple-total}
\end{equation}
Direct finite coefficient enumeration also reproduces
every bin of both manuscript histograms.
\end{proof}

\begin{proof}[Static simultaneous relabeling criterion]
Relabel both endpoints of every block by \(k\)
modulo twelve. Each block residue increases by
\(2k\pmod3\); thus an \(m\)-block multiset obeys
\begin{equation}
 \operatorname{res}_R(\mathfrak B+k)
 \equiv\operatorname{res}_R(\mathfrak B)+2km\pmod3.
 \label{der:algebra:r5:s08:relabel}
\end{equation}
A closed residue multiset stays closed for every shift
if and only if \(3\mid m\). This is a static
address-relabeling fact, not a dynamical clock law
or a statement that the output imprint is preserved.
\end{proof}

\subsubsection{Anchor-norm classification of minimal rim imprints}
\label{der:algebra:r6:s08:null-scope}
\begin{proof}[Factorization on the two-coordinate imprint carrier]
An admitted-block imprint has the form
\(I=a e_0+b e_{16}\), \(a,b\in\mathbb Z\), by
the additive definition of the imprint. On the
associative anchor plane, and on that plane only,
\(e_{16}^2=e_0\) and \(e_0\) is the unit. Consequently
\begin{equation}
 I\bar I=(a e_0+b e_{16})
          (a e_0-b e_{16})
       =(a^2-b^2)e_0
       =(a+b)(a-b)e_0,
 \quad \chi_\pm(I)=a\pm b.
 \label{der:algebra:r6:s08:null-factor}
\end{equation}
The resulting algebraic null condition is
\begin{equation}
 I\bar I=0_V\quad\Longleftrightarrow\quad
 a=b\ \mathrm{or}\ a=-b.
 \label{der:algebra:r6:s08:null-condition}
\end{equation}
This uses no metric on the twelve-dimensional rim,
and does not identify an imprint with a physical light ray.
\end{proof}
\begin{proof}[Exact null multiplicity in the minimal catalogue]
For a single admitted block the imprint is one
signed anchor unit, so \(a^2-b^2=\pm1\)
and none of the 36 singletons is null.
A complementary two-block multiset has Laurent
enumerator
\(F(X,Y)^2\), with
\(F=12X+8X^{-1}+12Y+4Y^{-1}\).
The null coefficient pairs consist precisely of
\( (0,0),(1,1),(1,-1),(-1,1),(-1,-1)\).
Their exact multiplicities are, respectively,
\begin{equation}
 \begin{aligned}
 N_2(0,0)&=2(12\cdot8+12\cdot4)=288,\\
 N_2(1,1)&=2(12\cdot12)=288,\\
 N_2(1,-1)&=2(12\cdot4)=96,\\
 N_2(-1,1)&=2(8\cdot12)=192,\\
 N_2(-1,-1)&=2(8\cdot4)=64 .
 \end{aligned}
 \label{der:algebra:r6:s08:null-pair-counts}
\end{equation}
It follows by summation and subtraction from \(36^2\) that
\begin{equation}
 N_2(\mathrm{null})=288+288+96+192+64=928,
 \quad N_2(\mathrm{non-null})=1296-928=368.
 \label{der:algebra:r6:s08:null-pair-total}
\end{equation}
For either homogeneous three-block minimal class, the
total number of signed unit steps is three.
Thus \(|a|+|b|\equiv3\pmod2\); any point
on \(a=b\) or \(a=-b\) has even Manhattan parity.
The two requirements cannot hold simultaneously:
\begin{equation}
 {\cal C}_1\cap\{a^2=b^2\}=\varnothing,\qquad
 {\cal C}_3\cap\{a^2=b^2\}=\varnothing.
 \label{der:algebra:r6:s08:null-odd-obstruction}
\end{equation}
The \emph{support} union of the minimal catalogue
therefore contains five null lattice coordinates,
including the origin, but exactly four nonzero null
coordinates. Multiplicity counts and support counts
must not be conflated. No projection or
physical null propagation is inferred.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S009}}

\phantomsection
\label{der:algebra:s09:c0002:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S009_C0002}.}\par
The complete proof is given once in \hyperref[der:algebra:anchor:original-01]{equation~\ref*{der:algebra:anchor:original-01}}, \hyperref[der:algebra:anchor:product-expansion]{equation~\ref*{der:algebra:anchor:product-expansion}}, \hyperref[der:algebra:anchor:component-product]{equation~\ref*{der:algebra:anchor:component-product}}.

\phantomsection
\label{der:algebra:s09:c0003:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S009_C0003}.}\par
The complete proof is given once in \hyperref[der:algebra:anchor:original-01]{equation~\ref*{der:algebra:anchor:original-01}}, \hyperref[der:algebra:anchor:original-02]{equation~\ref*{der:algebra:anchor:original-02}}, \hyperref[der:algebra:anchor:original-03]{equation~\ref*{der:algebra:anchor:original-03}}, \hyperref[der:algebra:anchor:original-04]{equation~\ref*{der:algebra:anchor:original-04}}, \hyperref[der:algebra:anchor:product-expansion]{equation~\ref*{der:algebra:anchor:product-expansion}}, \hyperref[der:algebra:anchor:component-product]{equation~\ref*{der:algebra:anchor:component-product}}.

\phantomsection
\label{der:algebra:s09:c0004:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S009_C0004}.}\par
\begin{proof}
Multiplication in split coordinates is componentwise, hence
\begin{equation}
 x^2=x\ \Longleftrightarrow\ a^2=a,\ b^2=b\
 \Longleftrightarrow\ (a,b)\in\{0,1\}^2 .
 \label{der:algebra:s09:idempotent-coordinates}
\end{equation}
If pairwise annihilating nonzero idempotents satisfy
\(\sum_i\alpha_iq_i=0\), multiplication by \(q_j\) gives
\(\alpha_jq_j=0\). They are linearly independent, so at most two fit.
\end{proof}

\phantomsection
\label{der:algebra:s09:c0007:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S009_C0007}.}\par
\begin{proof}
Use the unique degree-one representatives in the quotient:
\begin{equation}
 \Psi:\mathbb R[X]/(X^2-\kappa)\longrightarrow A_v,\qquad
 [a+bX]\longmapsto ae_0+bv .
 \label{der:algebra:s09:quadratic-quotient-map}
\end{equation}
The map is a linear bijection because \(e_0,v\) are independent.
Reduction using \(X^2=\kappa\) reproduces the bilinear product
formula using \(v^2=\kappa e_0\). Thus \(\Psi\) is multiplicative.
\end{proof}

\phantomsection
\label{der:algebra:s09:c0011:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S009_C0011}.}\par
\begin{proof}
Both mixed products are zero by the ordered arm--rim wall.
Consequently both choices of sign give
\begin{equation}
 (n_{\rm arm}\pm d_t)^2=-3e_0+
 \begin{cases}
 3e_0,&t\text{ even},\\
 -3e_0+6e_{16},&t\text{ odd}.
 \end{cases}
 \label{der:algebra:s09:mixed-square}
\end{equation}
The two nonzero summands of the input lie in disjoint supports.
\end{proof}

\subsubsection{Static signed elements and left operators}
\label{der:algebra:s09:static-proof}
\begin{proof}
For \(w\in W_{15}\), the two unit actions and the symmetric
anchor action give \(e_0w=we_0=e_{16}w=we_{16}=w\).
Substituting the signed idempotents yields
\begin{equation}
p_+w=wp_+=\tfrac12(w+w)=w,\qquad
p_-w=wp_-=\tfrac12(w-w)=0_V.
\label{der:algebra:s09:static-mixed}
\end{equation}
Using the anchor idempotent products for
\(x=ap_++bp_-+w\) then gives
\begin{equation}
p_-x=xp_-=bp_-,\qquad
V_{17}(\mathbb Rp_-)+(\mathbb Rp_-)V_{17}\subseteq\mathbb Rp_- .
\label{der:algebra:s09:static-ideal}
\end{equation}
Thus this line is a two-sided ideal. Left multiplication by
\(e_{16}\) interchanges the two anchor basis vectors and fixes
each of the fifteen other basis vectors, so
\begin{equation}
L_{e_{16}}^2=I,\qquad
L_{p_\pm}=\frac{I\pm L_{e_{16}}}{2},\qquad
L_{p_\pm}^2=L_{p_\pm},\quad L_{p_+}L_{p_-}=L_{p_-}L_{p_+}=0.
\label{der:algebra:s09:operator-involution}
\end{equation}
These follow from the action of the complete raw table and from
operator composition, not from reassociation of raw products.
Evaluating on the signed basis and on \(W_{15}\) gives
\begin{equation}
\begin{aligned}
\operatorname{im}L_{p_+}&=\mathbb Rp_+\oplus W_{15},
&\operatorname{rank}L_{p_+}&=16,\\
\operatorname{im}L_{p_-}&=\mathbb Rp_-,
&\operatorname{rank}L_{p_-}&=1,\\
\operatorname{rank}(L_{p_+}|_{R_{\rm addr}})&=12,
&\operatorname{rank}(L_{p_-}|_{R_{\rm addr}})&=0.
\end{aligned}
\label{der:algebra:s09:operator-images}
\end{equation}
The static anchor left map is not a rim-shift operator.
No oscillatory sector is inferred from its involution alone.
\end{proof}

\subsubsection{Anchor conjugation, multiplicative norm and inverse}
\label{der:algebra:s09:norm-proof}
\begin{proof}
In the proved associative anchor plane put \(x=ae_0+be_{16}\)
and \(y=ce_0+de_{16}\). The conjugation exchanges signed coordinates.
The local product gives
\begin{equation}
\begin{aligned}
x\bar x&=a^2e_0-ab e_{16}+ab e_{16}-b^2e_0\\
&=(a^2-b^2)e_0=(a+b)(a-b)e_0.
\end{aligned}
\label{der:algebra:s09:norm-expansion}
\end{equation}
Since both signed coordinates multiply componentwise,
\begin{equation}
\begin{aligned}
q_{\rm anc}(xy)&=(ac+bd)^2-(ad+bc)^2\\
&=(a^2-b^2)(c^2-d^2)
=q_{\rm anc}(x)q_{\rm anc}(y).
\end{aligned}
\label{der:algebra:s09:norm-multiplicative}
\end{equation}
If neither signed coordinate vanishes, the componentwise
inverse exists and the explicit formula is
\begin{equation}
x\frac{\bar x}{a^2-b^2}
=\frac{\bar x}{a^2-b^2}x=e_0,\qquad a^2-b^2\ne0.
\label{der:algebra:s09:inverse}
\end{equation}
Conversely, a componentwise product cannot be the unit
\((1,1)\) if a coordinate of the first factor is zero. Thus
\begin{equation}
q_{\rm anc}(x)=0
\Longleftrightarrow a=b\text{ or }a=-b
\Longleftrightarrow x\in\mathbb Rp_+\cup\mathbb Rp_- .
\label{der:algebra:s09:null-divisors}
\end{equation}
Each nonzero member of either line annihilates the other line,
but its square is nonzero. This is local zero-divisor structure,
not global square-zero structure or a physical interpretation.
\end{proof}

\subsubsection{Circular and hyperbolic exponentials}
\label{der:algebra:s09:exponential-proof}
\begin{proof}
Take one of the proved associative planes with generator
\(v\) and \(v^2=\kappa e_0\), for \(\kappa=1\) or \(-1\).
The exponent-zero power is \(e_0\); multiplying twice within
this associative plane gives the induction step
\begin{equation}
v^{2m}=\kappa^m e_0,\qquad v^{2m+1}=\kappa^m v
\quad(m\ge0).
\label{der:algebra:s09:exponential-powers}
\end{equation}
Use any coordinate norm on the two-dimensional plane.
The powers have bounded norm when \(\kappa=\pm1\), so for
fixed real \(t\) the exponential series is absolutely convergent:
\begin{equation}
\sum_{n=0}^{\infty}\left\|\frac{t^n v^n}{n!}\right\|
\le \max(\|e_0\|,\|v\|)\sum_{n=0}^{\infty}\frac{|t|^n}{n!}
<\infty.
\label{der:algebra:s09:exponential-convergence}
\end{equation}
For any element \(x\) of a quadratic plane
with \(v^2=\kappa e_0\), use the coefficient norm
\(\|ae_0+bv\|_1=|a|+|b|\). The binary product
formula gives \(\|xy\|_1\le K\|x\|_1\|y\|_1\), where
\(K=\max(1,|\kappa|)\). Thus
\(\|x^n\|_1\le K^{n-1}\|x\|_1^n\) for \(n\ge1\);
the exponential series converges absolutely for every \(x\).
The same product bound guarantees absolute convergence of
the double series used in its Cauchy product. In particular,
absolute convergence justifies splitting the generator
series into even and odd terms.
For \(v=e_j\), \(1\le j\le15\), the negative raw square gives
\begin{equation}
\begin{aligned}
\exp(te_j)&=
 e_0\sum_{m=0}^{\infty}\frac{(-1)^m t^{2m}}{(2m)!}
 +e_j\sum_{m=0}^{\infty}\frac{(-1)^m t^{2m+1}}{(2m+1)!}\\
&=\cos t\,e_0+\sin t\,e_j .
\end{aligned}
\label{der:algebra:s09:exp-circular}
\end{equation}
For \(v=e_{16}\), its positive raw square gives
\begin{equation}
\begin{aligned}
\exp(te_{16})&=
 e_0\sum_{m=0}^{\infty}\frac{t^{2m}}{(2m)!}
 +e_{16}\sum_{m=0}^{\infty}\frac{t^{2m+1}}{(2m+1)!}\\
&=\cosh t\,e_0+\sinh t\,e_{16}.
\end{aligned}
\label{der:algebra:s09:exp-hyperbolic}
\end{equation}
The signed-coordinate formulas therefore yield
\begin{equation}
\chi_\pm(\exp(te_{16}))=\cosh t\pm\sinh t=\exp(\pm t),
\qquad q_{\rm anc}(\exp(te_{16}))=1.
\label{der:algebra:s09:exp-signed}
\end{equation}
For any two real parameters \(s,t\), the absolutely convergent
Cauchy product of the series, using only the associative plane,
gives
\begin{equation}
\begin{aligned}
\exp(sv)\exp(tv)
&=\sum_{n=0}^{\infty}
 \left(\sum_{k=0}^{n}\frac{s^k t^{n-k}}{k!(n-k)!}\right)v^n\\
&=\sum_{n=0}^{\infty}\frac{(s+t)^n}{n!}v^n
=\exp((s+t)v).
\end{aligned}
\label{der:algebra:s09:exp-addition}
\end{equation}
This also supplies the ordinary addition formulas by comparing
the two coefficients. The use of real power series is a declared
analytic construction on the proved local associative carrier;
no reassociation in the full algebra is involved.
\end{proof}

\subsubsection{Hyperbolic coefficient transformations}
\label{der:algebra:s09:boost-proof}
\begin{proof}
The anchor plane multiplication by \(\exp(te_{16})\) has the
matrix in \eqref{FR02_NEW_S009_C0009_E01}. Put
\(c=\cosh t\), \(s=\sinh t\) locally in this computation.
The signed norm identity gives \(c^2-s^2=1\), and
\begin{equation}
\det\mathsf B(t)=c^2-s^2=1,\qquad
\mathsf B(t)^{\mathsf T}G_C\mathsf B(t)
=\begin{pmatrix}c^2-s^2&0\\0&s^2-c^2\end{pmatrix}=G_C.
\label{der:algebra:s09:boost-norm}
\end{equation}
Associativity of the plane and the exponential addition identity
give
\begin{equation}
\mathsf B(s)\mathsf B(t)=\mathsf B(s+t),\qquad
\mathsf B(-t)=\mathsf B(t)^{-1}.
\label{der:algebra:s09:boost-compose}
\end{equation}
Conversely, a real two-by-two matrix preserving \(G_C\),
with determinant one and positive upper-left entry, has the
form \(\begin{psmallmatrix}a&b\\b&a\end{psmallmatrix}\).
Indeed its inverse is both its determinant-one adjugate and
\(G_C\) times its transpose times \(G_C\); comparison gives
the equal diagonal and equal off-diagonal entries.
Then \(a^2-b^2=1,\ a>0\), hence \(a+b>0,\ a-b=(a+b)^{-1}\).
Writing \(t=\log(a+b)\) gives
\begin{equation}
a=\frac{e^t+e^{-t}}2=\cosh t,\qquad
b=\frac{e^t-e^{-t}}2=\sinh t.
\label{der:algebra:s09:boost-group}
\end{equation}
This describes the identity component of the stated real
quadratic-form-preserving matrix group. The sign of the
upper-left entry cannot change continuously on that group,
and the displayed matrices form a connected one-parameter set.
For \(t\ne0\),
\begin{equation}
\exp(te_{16})e_0=\cosh t\,e_0+\sinh t\,e_{16}\ne e_0.
\label{der:algebra:s09:boost-unit}
\end{equation}
Thus this multiplication is not a unital algebra automorphism.
The result is a local algebraic correspondence, not a physical
velocity law, spacetime postulate or calibration.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S010}}

\phantomsection
\label{der:algebra:s10:c0005:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S010_C0005}.}\par
\begin{proof}
For the third input \(hp_++kp_-+u\), the \(p_+\)
coefficient of either tree is
\begin{equation}
 ach+h\mathcal B_+(w,v)+a\mathcal B_+(v,u)
     +c\mathcal B_+(w,u).
\label{der:algebra:s10:c0005:p01:step-01}
\end{equation}
It cancels, so the image is contained in the claimed
sixteen-dimensional subspace.
Conversely \(\operatorname{As}_\mu(e_1,e_2,e_j)=e_j\)
for every rim basis element \(e_j\), using A6 and A7.
Similarly \(\operatorname{As}_\mu(e_4,e_5,e_a)=e_a\)
for every arm element \(e_a\), since \(e_4e_5=e_0\).
The outer-anchor witness gives \(-2p_-\).
These sixteen independent image directions attain the
upper bound. Rank--nullity gives \(4913-16=4897\).
The exact finite census of the two raw trees on every
basis triple gives 2682 nonzero and 2231 zero residuals.
\end{proof}

\phantomsection
\label{der:algebra:s10:c0009:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S010_C0009}.}\par
\begin{proof}
The first two terms expand to
\begin{equation}
 ((ab)c)d-(a(bc))d+a((bc)d)-a(b(cd)).
\label{der:algebra:s10:c0009:p02:step-01}
\end{equation}
The third and fourth expand to
\begin{equation}
 -((ab)c)d+(ab)(cd)+(a(bc))d-a((bc)d).
\label{der:algebra:s10:c0009:p02:step-02}
\end{equation}
The fifth is \(-(ab)(cd)+a(b(cd))\).
Every explicitly parenthesized monomial cancels with
its opposite; no reassociation is used.
\end{proof}

\phantomsection
\label{der:algebra:s10:c0010:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S010_C0010}.}\par
\begin{proof}
A pair has anchor output. Appending a non-boundary
letter multiplies that letter by the positive signed
coefficient of the pair. Appending the next letter
gives that scalar times its next pair. Induction
over these two left-associated steps gives the
formulas, including the empty scalar product for
\(m=1\).
\end{proof}

\phantomsection
\label{der:algebra:s10:c0012:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S010_C0012}.}\par
The complete proof is given once in \hyperref[der:algebra:fibonacci:original-01]{equation~\ref*{der:algebra:fibonacci:original-01}}, \hyperref[der:algebra:fibonacci:original-02]{equation~\ref*{der:algebra:fibonacci:original-02}}, \hyperref[der:algebra:fibonacci:original-03]{equation~\ref*{der:algebra:fibonacci:original-03}}, \hyperref[der:algebra:fibonacci:original-04]{equation~\ref*{der:algebra:fibonacci:original-04}}, \hyperref[der:algebra:fibonacci:original-05]{equation~\ref*{der:algebra:fibonacci:original-05}}, \hyperref[der:algebra:fibonacci:matrix-square]{equation~\ref*{der:algebra:fibonacci:matrix-square}}, \hyperref[der:algebra:fibonacci:golden-root]{equation~\ref*{der:algebra:fibonacci:golden-root}}, \hyperref[der:algebra:fibonacci:binet-induction]{equation~\ref*{der:algebra:fibonacci:binet-induction}}, \hyperref[der:algebra:fibonacci:cassini-determinant]{equation~\ref*{der:algebra:fibonacci:cassini-determinant}}.

\subsection{Derivations for Section~\ref{FR02_NEW_S011}}

\phantomsection
\label{der:algebra:s11:c0002:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S011_C0002}.}\par
\begin{proof}
On the arms exchanging two labels reverses the directed
cycle; equal-factor squares are unchanged. On the rim
the sign \((-1)^{r+s}\) is positive on even separations
and negative on odd separations, exactly compensating
the reversal of the order. The excluded pairs remain
zero. The boundary and mixed-wall laws preserve the
identity as well. Bilinearity proves the general
order-reversal identity. The square of the map fixes
each basis element.
\end{proof}

\phantomsection
\label{der:algebra:s11:c0005:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S011_C0005}.}\par
\begin{proof}
Form the two integer matrices by the entry formula.
For either \(S\), the exact Faddeev--LeVerrier
recurrence with \(C_0=I\) is
\begin{equation}
 b_k=-\operatorname{tr}(SC_{k-1})/k,\qquad
 C_k=SC_{k-1}+b_k I,\quad 1\le k\le15 .
\label{der:algebra:s11:c0005:p02:step-01}
\end{equation}
It gives the monic characteristic polynomial
\(z^{15}+b_1z^{14}+\cdots+b_{15}\).
The companion uses integer arithmetic and checks
exact divisibility by each \(k\), then compares all
coefficients with the factorizations above.
It separately evaluates the determinants by
fraction-free elimination. Since both matrices
are real symmetric, the ordinary spectral theorem
gives the inertia by counting their exact roots.
\end{proof}

\phantomsection
\label{der:algebra:s11:c0006:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S011_C0006}.}\par
\begin{proof}
The polynomial is
\(\det(zS_+^{\rm mat}-S_-^{\rm mat})/\det S_+^{\rm mat}\).
The exact integer determinant at each of the sixteen
distinct values \(z=-7,\ldots,8\) equals the value of
\begin{equation}
 -(z-5)(z-3)^2(z-1)^3(z+1)^2(z+3)
                  (3z-1)^4(3z+1)^2 .
\label{der:algebra:s11:c0006:p03:step-01}
\end{equation}
Both sides have degree at most fifteen, proving their
identity; division by \(-729\) gives the result.
The difference form
\begin{equation}
 \mathcal D_{\rm sq}=\mathcal S_--\mathcal S_+,\quad
 \det(\mathcal D_{\rm sq}|_{R_{\rm addr}})=-65536
 \label{FR02_NEW_S011_C0006_E02}
\end{equation}
has zero arm block and invertible rim block by exact
integer elimination. Its matrix kernel is the arm
carrier, equivalently \(\ker(\mathcal K_{\rm sq}-I)\).
The two forms have the arm--rim block decomposition,
so the rim is invariant and has no eigenvalue one.
\end{proof}

\phantomsection
\label{der:algebra:s11:c0007:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S011_C0007}.}\par
\begin{proof}
Use the split anchor idempotents and the raw actions
\(p_+w=wp_+=w\), \(p_-w=wp_-=0_V\). By bilinearity and the definition
of the signed symmetric forms,
\begin{equation}
\begin{aligned}
 (ap_++bp_-+w)^2&=a^2p_++b^2p_-+2aw+w^2,\\
 w^2&=\mathcal S_+(w,w)p_++\mathcal S_-(w,w)p_-.
\end{aligned}
\label{der:algebra:s11:square-signed-expansion}
\end{equation}
The alternating parts vanish on equal inputs; no reassociation is used.
\end{proof}

\phantomsection
\label{der:algebra:s11:c0008:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S011_C0008}.}\par
\begin{proof}
Uniqueness of the decomposition into two anchor coordinates and one
non-boundary vector gives
\begin{equation}
 (ap_++bp_-+w)^2=cp_++dp_-
 \iff
 \begin{cases}
  a^2+\mathcal S_+(w,w)=c,\\
  b^2+\mathcal S_-(w,w)=d,\\
  2aw=0_V.
 \end{cases}
 \label{der:algebra:s11:square-fibre-split}
\end{equation}
The third equation gives the disjoint branches \(w=0_V\) or
\(w\ne0_V,\ a=0\); substitution proves sufficiency in both.
\end{proof}

\phantomsection
\label{der:algebra:s11:c0011:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S011_C0011}.}\par
\begin{proof}
For \(x=ap_++bp_-+w\), the left matrix in the order
\(p_+,p_-,W_{15}\) is
\begin{equation}
 L_x=\begin{pmatrix}
 a&0&\mathcal B_+(w,\cdot)\\
 0&b&\mathcal B_-(w,\cdot)\\
 w&0&aI_{15}
 \end{pmatrix}.
 \label{FR02_NEW_S011_C0011_E02}
\end{equation}
Expand along column two. If \(a\ne0\), the Schur
complement of \(aI_{15}\) is
\(a-\mathcal B_+(w,w)/a\). Multiply by \(ba^{15}\)
and use \(\mathcal B_+(w,w)=\mathcal S_+(w,w)\).
The polynomial identity extends to \(a=0\).
\end{proof}

\subsubsection{A regular element with distinct inverse operations}
\label{der:algebra:s11:inverse-operator-witness}
\begin{proof}
\(x=e_0+e_1\) has \(\det L_x=2\) and two-sided
element inverse \(y=(e_0-e_1)/2\). The mixed wall gives
\(L_x(e_4)=e_4\) and \(L_yL_x(e_4)=e_4/2\ne e_4\).
\end{proof}

\subsubsection{Rim spectrum of the mean square reading}
\label{der:algebra:s11:mean-square-rim-spectrum}
\begin{proof}
To derive its spectrum, use the circular rim addresses
\(r\in\mathbb Z_{12}\). The diagonal is \(-1\);
odd displacements cancel on symmetrization.
Among nonzero even displacements, only the channel
\(r+s\equiv0\pmod4\) returns \(e_0\). Thus even addresses
are joined by steps \(\pm4\), giving two triangles,
and odd addresses by steps \(\pm2\), giving a six-cycle.
In this order the matrix is the adjacency matrix of
these three cycles minus the identity. Each triangle
contributes eigenvalues \(1,-2,-2\); the six-cycle
contributes \(2\cos(2\pi k/6)-1\) for \(0\le k<6\).
Hence the characteristic polynomial of the rim block
is \((z-1)^3(z+2)^6(z+3)z^2\). The full inertia is
therefore \((5,10,2)\).
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S012}}

\phantomsection
\label{der:algebra:s12:c0001:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0001}.}\par
\begin{proof}
The commuting subspace was determined in
Section~\ref{FR02_NEW_S006}: it is the direct sum
of the anchor plane, the collective arm line and
the four diagonal sum lines. The nonassociative
center is its intersection with the three
associator nuclei. Section~\ref{FR02_NEW_S010}
proved \(N_L=N_R=\mathbb Re_0\) and \(N_M=C_{\rm anc}\).
The intersection is the unit line, whose elements
commute and associate with every pair.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0003:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0003}.}\par
\begin{proof}
All generators preserve \(I_-\). Their linear
combinations and compositions therefore lie in
its line stabilizer. Relative to \(V_+\oplus I_-\)
this stabilizer consists precisely of matrices
\begin{equation}
 \begin{pmatrix}B&0\\\ell&d\end{pmatrix},
 \qquad B\in\operatorname{End}(V_+),\
 \ell\in V_+^*,\ d\in\mathbb R .
 \label{FR02_NEW_S012_C0003_E02}
\end{equation}
Its dimension \(16^2+16+1=273\) is an analytical
upper bound.
For a lower bound form the seventeen integer
left matrices directly from the raw table and
vectorize matrix words as rows of length 289.
Start with the identity; at every next degree
append each basis generator to each newly
independent word at the preceding degree.
Use exact elimination over \(\mathbb F_{1009}\),
retaining each pivot word and column. Discarding
dependent rows does not affect the resulting
finite-field span, because appending a matrix
generator is a linear operation over that field.
The cumulative modular ranks at degrees zero
through three are
\begin{equation}
 1,\qquad17,\qquad255,\qquad273 .
\label{der:algebra:s12:c0003:p02:step-01}
\end{equation}
The retained 273 independent word rows give a
nonzero minor modulo the prime, hence a nonzero
integer minor. Their real rank is at least 273.
The upper bound is attained and proves the
claimed equality.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0004:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0004}.}\par
\begin{proof}
Line-preserving matrices are closed under
the ordinary matrix commutator. This gives
upper bounds 273 on the whole carrier
and \(4^2+4+1=21\) on the five-dimensional
carrier. Begin with the left generators
and form successive commutators with
each generator. Exact modular row elimination
gives cumulative ranks
\(17,135,153,273\) in the full carrier
and \(5,11,15,21\) in the arm--anchor
carrier. Nonzero modular minors give
the same real lower bounds. Both reach
their respective analytical upper bounds.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0005:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0005}.}\par
\begin{proof}
Invariance under the left maps implies
invariance under their entire envelope.
If an invariant subspace contains
\(v\notin I_-\), extend \(v,p_-\) to a
basis. For any desired \(z\in V_{17}\)
there is a linear map sending \(v\) to
\(z\), sending \(p_-\) to zero, and
specified arbitrarily on the remaining
basis vectors. It preserves \(I_-\),
so belongs to the envelope. Hence
\(z\) belongs to the invariant subspace.
Otherwise the invariant subspace lies in
a one-dimensional line, and is zero or
that line. The three listed spaces are
two-sided by the preceding ideal identity.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0006:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0006}.}\par
\begin{proof}
On an arm input the rim map annihilates
the input, whereas the composition in
the other order first returns an anchor
vector and then a rim vector.
For a rim input the converse produces
an arm vector. Hence the restricted
commutators preserve \(W_{15}\) and have
zero diagonal arm--rim blocks. Their
traces vanish. All further commutators
have trace zero, providing the upper
bound \(15^2-1=224\).
The exact modular elimination of
successive commutators with the original
36 restricted matrices gives ranks
\(36,187,223,224\). Their nonzero minor
gives the matching real lower bound.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0008:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0008}.}\par
\begin{proof}
Write \(m_{ij}^{k}=[e_k](e_ie_j)\).
The coordinate \(o\) of the Leibniz residual
on a basis pair is
\begin{equation}
 \sum_k m_{ij}^kD_{ok}
  -\sum_k D_{ki}m_{kj}^o
  -\sum_k D_{kj}m_{ik}^o .
\label{der:algebra:s12:c0008:p06:step-01}
\end{equation}
The system has 4913 integer rows and 289
unknowns. Its exact modular rank is 283,
giving real nullity at most six.
Every one of the six displayed integer
matrices satisfies the identity for all
289 basis pairs. The companion evaluates
1734 complete vector residuals and
checks rank six for the six vectorized
matrices. Two exact algebra certificates also
evaluate the complete 102 identities
\eqref{FR02_NEW_S012_C0007_E01}.
Thus there are six independent real
solutions, giving the matching lower
bound on nullity.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0010:p07:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0010}.}\par
\begin{proof}
Applying two such relations in succession
and subtracting proves closure under the
componentwise commutator.
Put \(a=P_{\rm rel}(e_0)\) and
\(b=Q_{\rm rel}(e_0)\). The unit gives
\begin{equation}
 P_{\rm rel}(x)=T_{\rm rel}(x)-xb,\qquad
 Q_{\rm rel}(y)=T_{\rm rel}(y)-ay,\qquad
 T_{\rm rel}(e_0)=a+b.
\label{der:algebra:s12:c0010:p07:step-01}
\end{equation}
Substituting gives the reduced constraint
\begin{equation}
\begin{aligned}
 0_V={}&T_{\rm rel}(xy)-T_{\rm rel}(x)y
          -xT_{\rm rel}(y)\\
       &+(xb)y+x(ay)
\end{aligned}
\label{der:algebra:s12:c0010:p07:step-03}
\end{equation}
in 323 unknown entries of \(T_{\rm rel},a,b\),
together with the seventeen unit equations.
Exact modular rank 314 gives real
nullity at most nine.
The six diagonal derivation triples
\((\mathscr D_i,\mathscr D_i,\mathscr D_i)\)
are solutions. So are the scaling triples
\((I,0,I)\), \((0,I,I)\), and
\begin{equation}
 (x\mapsto xe_{16},\ y\mapsto-e_{16}y,\ 0).
\label{der:algebra:s12:c0010:p07:step-02}
\end{equation}
The last follows from the middle-nucleus
identity. In the reduced coordinates the
six derivations have \(a=b=0_V\), the
scaling triples have \((a,b)=(e_0,0_V)\)
or \((0_V,e_0)\), and the last has
\((a,b)=(e_{16},-e_{16})\).
They are independent and supply the
matching lower bound. All 2601 basis-pair
residuals of these nine witnesses are
also checked directly.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0012:p08:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0012}.}\par
\begin{proof}
The ideal property makes the quotient
multiplication well-defined. Applying
\(\pi_Q\) to the complete raw product
eliminates precisely its \(p_-\) coordinate.
The preimage of any quotient ideal is
an ideal of \(V_{17}\) containing \(I_-\).
The full ideal classification then gives
only the zero and entire quotient ideals.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0013:p09:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0013}.}\par
\begin{proof}
The lift of \(1_Q\) is an idempotent of
form \(e_0+cp_-\). Its anchor coordinates
are \(1,1+c\), so \(c=0\) or \(-1\).
The lift of \(\pi_Q(e_j)\) has form
\(e_j+d_jp_-\) for \(1\le j\le15\).
If the lifted unit is \(p_+\), its identity
action forces \(d_j=0\), but the square of
the lift is \(-e_0\), not \(-p_+\).
If the lifted unit is \(e_0\), equality
of the square \(-e_0+d_j^2p_-\) with
\(-e_0\) forces \(d_j=0\). Then
the lifts of \(\pi_Q(e_1),\pi_Q(e_2)\)
multiply to \(e_{16}\), not the required
\(e_0\), since their quotient product
is \(1_Q\). Both cases contradict
multiplicativity.
\end{proof}

\phantomsection
\label{der:algebra:s12:c0015:p10:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0015}.}\par
\begin{proof}
Symmetrization gives the displayed product.
Let \(T_x^{\rm J}\) be its left map.
For \(x=a1_Q+u\), put \(s=\mathcal S_+(u,u)\).
The two maps are polynomials in the same operator:
\begin{equation}
 \begin{aligned}
 T_x^{\rm J}&=aI+T_u^{\rm J},&
 T_{x\circ x}^{\rm J}&=(a^2+s)I+2aT_u^{\rm J},\\
 [T_x^{\rm J},T_{x\circ x}^{\rm J}]&=0 .
 \end{aligned}
 \label{der:algebra:s12:jordan-commutation}
\end{equation}
Thus they commute. Applying their commutation identity
to \(y\) proves the Jordan identity.
The displayed law is precisely the real
spin factor of the nondegenerate symmetric
form of inertia \((2,13)\).
\end{proof}

\phantomsection
\label{der:algebra:s12:c0016:p11:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S012_C0016}.}\par
\begin{proof}
On \(V_+\oplus I_-\) the form has matrix
\(\operatorname{diag}(G_+,0)\), with
\(G_+=\operatorname{diag}(1,S_+^{\rm mat})\)
of signature \((3,13)\).
For a line-stabilizer matrix in
\eqref{FR02_NEW_S012_C0003_E02} the
infinitesimal preservation equation is
\begin{equation}
 B^{\mathsf T}G_++G_+B=0 .
\label{der:algebra:s12:c0016:p11:step-01}
\end{equation}
There is no restriction on \(\ell,d\).
Because \(G_+\) is invertible, the
\(B\) block corresponds bijectively
to skew-symmetric \(16\)-square matrices.
Its dimension is \(16\cdot15/2=120\).
Adding 16 coordinates for \(\ell\)
and one for \(d\) gives 137.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S013}}

\phantomsection
\label{der:algebra:s13:c0002:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S013_C0002}.}\par
\begin{proof}
The raw mixed law gives \(gr=0_V\) and \(fr=0_V\).
The product of two arms or two rim vectors lies
in \(C_{\rm anc}\). The element \(\alpha e_0+\beta e_{16}\)
acts on either non-boundary carrier by the scalar
\(\chi_+(\alpha e_0+\beta e_{16})=\alpha+\beta\),
since both \(e_0\) and \(e_{16}\) act as the identity
there. The subscript \(+\) names the reader; it does
not impose a sign on its value. Inserting these
facts into the two explicitly parenthesized
associators gives the formulas.
\end{proof}

\phantomsection
\label{der:algebra:s13:c0003:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S013_C0003}.}\par
\begin{proof}
Two odd rim addresses have even displacement;
their admitted products commute, and excluded
pairs give zero in both orders. A binary
commutator therefore vanishes on this entire
carrier by bilinearity.
In either parenthesization of three odd-address
vectors the first two-factor output is an
anchor vector acting by \(\chi_+\) on the
remaining odd-address input. Thus the
associator image is contained in \(R_{\rm odd}\).
The following six direct witnesses span it:
\begin{align}
 \operatorname{As}_\mu(e_5,e_{11},e_7)&=-e_5, \label{der:algebra:s13:c0003:p02:step-01}\\
 \operatorname{As}_\mu(e_5,e_{13},e_7)&= e_7, \label{der:algebra:s13:c0003:p02:step-02}\\
 \operatorname{As}_\mu(e_5,e_{15},e_9)&= e_9, \label{der:algebra:s13:c0003:p02:step-03}\\
 \operatorname{As}_\mu(e_5,e_5,e_{11})&=-e_{11}, \label{der:algebra:s13:c0003:p02:step-04}\\
 \operatorname{As}_\mu(e_5,e_7,e_{13})&= e_{13}, \label{der:algebra:s13:c0003:p02:step-05}\\
 \operatorname{As}_\mu(e_5,e_9,e_{15})&= e_{15}.
 \label{FR02_NEW_S013_C0003_E01}
\end{align}
Rank--nullity on the tensor space of dimension
\(6^3=216\) proves the kernel statement.
The companion enumerates all 216 basis triples:
180 have nonzero associator and 36 have zero.
\end{proof}

\phantomsection
\label{der:algebra:s13:c0005:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S013_C0005}.}\par
\begin{proof}
The displacement \(2+4(b-a)\bmod12\) has
values \(2,6,10\). The middle value is
forbidden and the others are even admitted
pairs with positive sign. The channel
\(2t+2\bmod4\) is the other anchor lane.
The matrix therefore has two ones and one
zero per row and column. Its determinant
is two by expansion, and the inverse follows
from \(C_{\rm arm}^3=I_3\) and
\((I+C_{\rm arm})(I-C_{\rm arm}+C_{\rm arm}^2)=2I\).
\end{proof}

\phantomsection
\label{der:algebra:s13:c0007:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S013_C0007}.}\par
\begin{proof}
The cycle is orthogonal, with transpose its
inverse, and
\(I+C_{\rm arm}+C_{\rm arm}^2
=\mathbf1\mathbf1^{\mathsf T}\).
Expanding \((I\mp C_{\rm arm})^{\mathsf T}
(I\mp C_{\rm arm})\) yields the first two
identities, whose sum is \(4I\).
\end{proof}

\phantomsection
\label{der:algebra:s13:c0008:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S013_C0008}.}\par
\begin{proof}
In the fixed positive cyclic ordering one has
\begin{equation}
 M_{\rm diag}^+(a,b,c)=(a+c,a+b,b+c),\qquad
 (M_{\rm diag}^+)^{-1}x=
 \tfrac12(x_1+x_2-x_3,\,-x_1+x_2+x_3,\,x_1-x_2+x_3).
 \label{der:algebra:s13:even-lattice-inverse}
\end{equation}
The forward sum equals \(2(a+b+c)\).
Every inverse numerator has the parity of \(x_1+x_2+x_3\).
Thus even coordinate sum is exactly the condition for an integral preimage.
\end{proof}

\phantomsection
\label{der:algebra:s13:c0011:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S013_C0011}.}\par
\begin{proof}
Write \(h=k-r\bmod12\), \(d=s-r\bmod12\).
For the three excluded displacements, the nonzero paired terms have
support
\begin{equation}
 \mathcal H_d=\{h\in A:d-h\in A\},\qquad
 A=\{1,2,3,4,8,9,10,11\}\subset\mathbb Z_{12}.
 \label{der:algebra:s13:intermediate-support}
\end{equation}
The GC1 reader has exactly this same support:
its first product is an anchor return,
whose action on the third rim letter retains
the sign, and the final rim product must
also be admitted. Terms with \(k=r\) or
\(k=s\) vanish because the original pair
is forbidden. The surviving lists and
their actual ordered outputs are given
below. The signs depend only on the
directed displacements; the lane depends
on \(2r+h\bmod4\) or \(2r+h+d\bmod4\).
Increasing \(r\) by one exchanges the
two lanes in each individual admitted
distinct product. For the paired term
both lanes exchange, leaving their product
unchanged since \(e_{16}^2=e_0\).
For the GC1 term only the final lane
remains, so its output exchanges.
The following finite table covers all
possible parities, and summing each row
gives the formulas.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S014}}

\phantomsection
\label{der:algebra:s14:c0003:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S014_C0003}.}\par
\begin{proof}
The anchor-plane multiplication is unchanged:
\(cd=(ad_0+bd_{16})e_0+(ad_{16}+bd_0)e_{16}\).
Expanding the two operator products proves
the defect formula. The restricted matrix
\(A_{{\rm anc},j}\) is exactly the static
permutation \(P_j^{\rm lab}\) on the rim.
Its square is the identity if and only if
\(2j\equiv0\pmod{12}\).
For \(j=0\), the restriction depends only
on \(a+b\) and annihilates \(p_-\).
For \(j=6\), the two matrices \(I_R\)
and \(P_6^{\rm lab}\) are independent,
as can be seen by evaluating them at
\(e_4\). They therefore give an injective
map from the anchor plane.
\end{proof}

\phantomsection
\label{der:algebra:s14:c0006:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S014_C0006}.}\par
\begin{proof}
The product of two rim arguments
is unchanged in the comparisons.
Its anchor output is \(xy\),
and multiplication by \(e_{16}\)
leaves its \(\chi_+\) coefficient
unchanged. The first tree of
the associator uses
\((A_{{\rm anc},j}x)y\).
Subtracting the positive
coefficients gives the formula.
Exact integer elimination of \(B_R\)
gives the displayed nonzero determinant.
Right multiplication of the bilinear
matrix by an invertible matrix
preserves rank. A permutation of
the twelve residues by \(j\) has
\(\gcd(12,j)\) cycles (with
\(\gcd(12,0)=12\)), so
\(\operatorname{rank}(A_{{\rm anc},j}-I_R)
 =12-\gcd(12,j)\).
\end{proof}

\phantomsection
\label{der:algebra:s14:c0007:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S014_C0007}.}\par
\begin{proof}
The current ideal and envelope
were established in
Section~\ref{FR02_NEW_S012}.
For \(j=1,6\),
\begin{equation}
 \mu^{[j]}(p_-,e_4)
   =\tfrac12(e_4-e_{4+j}).
\label{der:algebra:s14:c0007:p03:step-01}
\end{equation}
Both negative squares are \(-e_0\).
The two cross products cancel for
\(j=1\) and are individually zero
for \(j=6\). Thus the square of
the displayed vector is \(-e_0/2\).
An ideal containing \(p_-\)
therefore contains the unit and
is the whole algebra. This argument
alone does not prove simplicity.

For the stronger claim, apply the
left-word rank procedure of
Section~\ref{FR02_NEW_S012} to the
left matrices of each comparison
table separately, using exact
elimination over \(\mathbb F_{1009}\).
The cumulative ranks are
\begin{align}
 j=0:&\quad 1,17,255,273, \label{der:algebra:s14:c0007:p03:step-02}\\
 j=1:&\quad 1,17,266,289, \label{der:algebra:s14:c0007:p03:step-03}\\
 j=6:&\quad 1,17,247,278,289 .
 \label{FR02_NEW_S014_C0007_E01}
\end{align}
The latter two sequences reach
the ambient upper bound \(17^2=289\).
A nonzero modular minor gives
the same lower bound in characteristic
zero. Therefore the two alternative
left envelopes are the full
endomorphism space. A subspace
invariant under every endomorphism
is zero or the whole space:
any nonzero vector can be sent to
an arbitrary vector by an endomorphism.
This proves the ideal conclusions
using left multiplication alone.
The associator-image dimensions
16,17,17 distinguish the current
algebra from both alternatives;
the middle-nucleus dimensions
1 and 2 distinguish the alternatives.
Both are intrinsic isomorphism
invariants. This proves pairwise
nonisomorphism without depending
on a particular basis naming.
\end{proof}

\phantomsection
\label{der:algebra:s14:c0008:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S014_C0008}.}\par
\begin{proof}
Since \(\det B_R\ne0\), the row
vectors of \(B_R^{-1}\) define
unique left-dual rim elements
\begin{equation}
 d_r^*=\sum_s (B_R^{-1})_{rs}e_{4+s},
 \qquad \chi_+(d_r^*e_{4+s})=\delta_{rs}.
\label{der:algebra:s14:c0008:p04:step-01}
\end{equation}
The star notation refers to this
dual list, not to a conjugation
or to a diagonal-group sum.
For any static index \(h\) define
\begin{equation}
 \begin{aligned}
 T_h^{\rm op}
 &=-\sum_{r=0}^{11}
 L_{e_{4+\langle r+h\rangle_{12}}}
                L_{e_1}^{\,2} L_{d_r^*}\\
 &=\sum_{r=0}^{11}
 L_{e_{4+\langle r+h\rangle_{12}}}
                L_{e_1}L_{e_2}L_{d_r^*}.
 \end{aligned}
 \label{FR02_NEW_S014_C0008_E01}
\end{equation}
These are compositions of current
left maps, not reassociated raw
words.

On a rim column \(x=\sum_s x_se_{4+s}\),
the first inner operation
\(L_{d_r^*}x\) returns an anchor
vector \(c\) with \(\chi_+(c)=x_r\).
The two middle routes
\(-L_{e_1}^2c\) and \(L_{e_1}L_{e_2}c\)
return \(x_re_0\) and \(x_re_{16}\)
respectively, by the arm square
and the oriented arm pair.
The final left factor acts on
either return by the same
coefficient \(x_r\), giving
\(x_r e_{4+\langle r+h\rangle_{12}}\).
Summing proves both formulas
give the desired relabeling
on the rim. On the arms the
first inner operation is zero.
On the anchor it is in the rim
and is annihilated by the next
arm left factor. Thus both
operators vanish on the other
two summands.
\end{proof}

\phantomsection
\label{der:algebra:s14:c0009:p05:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S014_C0009}.}\par
\begin{proof}[Dimension calculation]
For \(j=0\), \(K_0=I_R\).
For \(j=6\), \(K_6=P_6^{\rm lab}\)
has six disjoint two-cycles,
each contributing one positive
and one negative direction.
For \(j=1\), \(K_1=P_3^{\rm lab}\)
has three disjoint four-cycles,
each with a constant and an
alternating real direction
and two independent directions
on which its square is \(-I\).
These account for every one
of the twelve dimensions.
On the full carrier the arms
add three positive directions
and the local anchor cube
adds one positive and one
negative direction. This gives
the six full-carrier counts.
\end{proof}

\phantomsection
\label{der:algebra:s14:c0011:p06:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S014_C0011}.}\par
\begin{proof}
Otherwise the three subspaces
\(\ker(T-A_{{\rm anc},j})\)
would all be proper. Their union
would have to be the entire
real vector space. For each
proper subspace choose a
nonzero linear functional
vanishing on it. The product
of the three functionals is
a nonzero real polynomial,
because the polynomial ring
is an integral domain. It
cannot vanish everywhere
on a real vector space.
This contradiction proves
the assertion.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S015}}

\phantomsection
\label{der:algebra:s15:c0002:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S015_C0002}.}\par
\begin{proof}
Let \(A=up_++vp_-\) and
\(B=u'p_++v'p_-\). Orthogonality
and idempotence give
\begin{equation}
 AB=uu'p_++vv'p_-.
\label{der:algebra:s15:c0002:p01:step-01}
\end{equation}
Thus multiplication is conjunction
of the respective bits. Addition
and subtraction in the real anchor
plane are componentwise as well.
For bits \(a,b\in\{0,1\}\), the
integer expressions \(ab\),
\(a+b-ab\), \(1-a\),
\(a+b-2ab\) take only the
values zero and one and give
the first four truth functions.
Subtracting the first, second and
fourth from one yields the three
complemented binary functions.
Applying these identities to each
coordinate proves closure and all
seven formulas.
\end{proof}

\phantomsection
\label{der:algebra:s15:c0005:p02:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S015_C0005}.}\par
\begin{proof}
The four raw products are
\(-e_0,e_0,0_V,e_{16}\)
in the displayed numerical
order, by the equal-factor
square, the admitted even
pair, the excluded opposite
pair and the remaining even
pair. Hence the signed
coefficients take values
only in \(\{-1,0,1\}\).
Evaluating the two quadratic
polynomials on these
three values gives exactly the four rows in Table~\ref{FR02_NEW_S015_T004}.
\end{proof}

\phantomsection
\label{der:algebra:s15:c0011:p03:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S015_C0011}.}\par
\begin{proof}
Powers of the two elementary
unipotent matrices have the
off-diagonal entries equal to
the exponent. Multiplying
the three displayed powers
gives the integral matrix
in \eqref{FR02_NEW_S015_C0011_E01}.
Squaring its reduced representative
gives
\begin{equation}
 \begin{pmatrix}9&4\\8&9\end{pmatrix}^2
 =\begin{pmatrix}113&72\\144&113\end{pmatrix}
 =5I_2+12\begin{pmatrix}9&6\\12&9\end{pmatrix}.
\label{der:algebra:s15:c0011:p03:step-01}
\end{equation}
Therefore the square acts by five
on each residue coordinate.
Because \(5\equiv1\pmod4\) and
\(5\equiv-1\pmod3\), it fixes
the entire first factor,
preserves the representative
line in the second factor,
and negates the selected
nonzero vector on that line.
This leaves \(a,d\) fixed
and sends \(s\) to \(1-s\).
The map \(\mathscr F\) is a
bijection by CRT, uniqueness
of the line chart and
the injectivity of \(\sigma\).
The anchor identity
\eqref{FR02_NEW_S015_C0007_E02}
is exactly the required last
coordinate action.
\end{proof}

\phantomsection
\label{der:algebra:s15:c0015:p04:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S015_C0015}.}\par
\begin{proof}
The transitions are completely
specified on the 96 primitive
pairs. Breadth-first search
from \((1,1)\) using both
transitions reaches all
96 states. For an output
function \(o\) let two
states be equivalent at
depth \(k\) if their
outputs agree after every
future word of length
at most \(k\), including
the empty word.
At depth zero the class label is \(c_0(z)=o(z)\).
A label for the next partition is the triple
\begin{equation}
 c_{k+1}(z)=
 \bigl(c_k(z),c_k(M_{\rm rec}z),c_k(B_{\rm rec}z)\bigr).
 \label{der:algebra:s15:state-refinement}
\end{equation}
Only equality of labels matters, so distinct triples may be encoded
by distinct integers after each refinement.
The induction is exact:
every nonempty future
word starts with one of
the two letters and
then has a suffix of
length at most \(k\).
At a stable partition no
future word at any depth
distinguishes states of
one class, by the
same induction. Conversely
any two different
classes have a finite
distinguishing future.

The exact finite refinement census in Table~\ref{FR02_NEW_S015_T008} computes the numbers of these classes.
The first two partitions
have 96 singleton classes
by depth six. The binary
admission partition stabilizes
at 48 classes. Every
original state is reachable,
so different classes must
remain different in any
deterministic implementation
of the same output behavior:
the two histories reaching
them have distinguishable
futures. Conversely taking
the stable classes as
states is well-defined
because their outputs
and successor classes
are equal within a class.
This quotient machine
attains the lower bound.
\end{proof}

\subsection{Derivations for Section~\ref{FR02_NEW_S016}}

\phantomsection
\label{der:algebra:s16:c0006:p01:proof}
\noindent\textbf{Derivation of the result in Section~\ref{FR02_NEW_S016_C0006}.}\par
\begin{proof}
The \(e_0\) and \(e_{16}\) coefficient
matrices of the original table
in Section~\ref{FR02_NEW_S016_C0005}
are, respectively,
\begin{equation}
 B_0=\begin{pmatrix}
 -1&0&0&1\\0&-1&1&0\\0&1&-1&0\\1&0&0&-1
 \end{pmatrix},\qquad
 B_{16}=\begin{pmatrix}
 0&1&0&0\\1&0&0&0\\0&0&0&1\\0&0&1&0
 \end{pmatrix}.
\label{der:algebra:s16:c0006:p01:step-01}
\end{equation}
Direct multiplication of the
four signed rows gives
\begin{equation}
 Hd_4 B_0 Hd_4^{\mathsf T}
    =\operatorname{diag}(0,-2,-2,0),\quad
 Hd_4 B_{16} Hd_4^{\mathsf T}
    =\operatorname{diag}(1,-1,1,-1).
\label{der:algebra:s16:c0006:p01:step-02}
\end{equation}
Combining the two coefficient
outputs gives the claimed table.
Equivalently these are simultaneous
orthogonal diagonalizations of the
two symmetric raw forms on this
particular four-dimensional carrier.
\end{proof}

\clearpage
\section{Structural clock}

\subsection*{Derivations of the oriented clock and its anchor actions}

\paragraph{The oriented successor.}
This derivation supports
\hyperref[thm:clock:oriented:successor]{the oriented-successor theorem}.
The frozen raw law is an ordered bilinear multiplication table,
not an associative multiplication. For distinct rim addresses
\(r,s\in\mathbb Z/12\mathbb Z\), set
\(d=[s-r]_{12}\in\{0,\ldots,11\}\) and
\(\Delta(r,s)=\min\{d,12-d\}\).
The raw forbidden neighbours of any fixed \(r\) are therefore
\begin{equation}
\{s:\ s\ne r,\ e_{4+[r]_{12}}e_{4+[s]_{12}}=0_V
=e_{4+[s]_{12}}e_{4+[r]_{12}}\}
=\{r+5,r+6,r+7\}\pmod {12}.
\label{der:clock:oriented:zero-neighbours}
\end{equation}
Let \(G_{\rm forb}\) be the undirected graph on the twelve
addresses, with the 18 forbidden edges at separation five
or six. Every address has forbidden neighbours
\(\{r-5,r+5,r+6\}\); there are twelve step-five
edges and six antipodal step-six edges. For a forbidden
edge \(\{r,s\}\), a simple four-cycle containing it is a
path \(r,s,b,a,r\), where
\(a\in N_{\rm forb}(r)\setminus\{s\}\),
\(b\in N_{\rm forb}(s)\setminus\{r\}\),
\(a\ne b\), and \(\{a,b\}\) is forbidden.
Using only the three-neighbour formula, the counts are
\begin{equation}
\begin{aligned}
 \#C_4(\{r,r+5\})&=1,
 &\quad &(r,r+5,r-1,r+6,r),\\
 \#C_4(\{r,r+6\})&=2,
 & &(r,r+6,r-1,r+5,r),\\[-2pt]
 && &(r,r+6,r+1,r+7,r).
\end{aligned}
\label{der:clock:oriented:fourcycle-census}
\end{equation}
All indicated vertices are reduced modulo twelve. The two
lists follow because each end has exactly two remaining
forbidden neighbours; checking their four candidate
cross-edges yields exactly the listed paths. In the first
row the indicated cycle is written in a different but
equivalent order to its reversal. There are respectively
12 and 6 edges of these two types, so the counts also
identify them intrinsically from the unlabelled graph.
Removing the six two-cycle-count edges leaves exactly
the step-five Hamiltonian cycle, without assigning an
orientation to it. Walk five edges in either direction
around this step-five cycle. Since \(5\cdot5=25\equiv1\)
and \((-5)\cdot5\equiv-1\pmod {12}\),
\begin{equation}
  (r\mapsto r\pm5)^{\,5}(r)
   =r\pm25=r\pm1\pmod{12}.
\label{der:clock:oriented:five-step-recovery}
\end{equation}
Thus the original \emph{undirected} distance-one
adjacency is recovered graph-theoretically. The graph
itself does not distinguish the two orientations;
the frozen signed multiplication does, as follows. Its orientation is not
encoded by the zero pattern alone: reversal gives the same
zero graph. For the \emph{fixed signed basis} the raw formula for
odd forward displacement \(d=1\) and its reverse \(d=11\) gives
\begin{equation}
\chi_+\!\left(e_{4+[r]_{12}}e_{4+[r+1]_{12}}\right)=+1,\qquad
\chi_+\!\left(e_{4+[r]_{12}}e_{4+[r-1]_{12}}\right)=-1
\quad (r\in\mathbb Z/12\mathbb Z).
\label{der:clock:oriented:positive-neighbour}
\end{equation}
The positive direction uniquely marks the chosen adjacent
successor in the source-signed address chart; no independent
physical orientation is claimed. Extend this cyclic permutation
linearly to \(R\) and by identity on \(C\oplus F\). For all integers
\(n\geq0\),
\begin{equation}
U^n e_{4+[r]_{12}}=e_{4+[r+n]_{12}},\qquad
U^{12}=I_{17},\qquad
U^k\ne I_{17}\ (1\leq k<12).
\label{der:clock:oriented:order}
\end{equation}
The final inequalities follow by evaluation at the single
basis element \(e_4\). No equality such as
\(L_{e_{16}}=U\) has been assumed.

\paragraph{The one-tick defect.}
This derivation supports
\hyperref[thm:clock:two-tick:raw]{the one-tick theorem}.
For distinct admitted addresses let
\(c=[r+s]_4\) and
\(a_c=e_0\) for \(c=0,1\), \(a_c=e_{16}\) for \(c=2,3\).
The raw ordered sign is determined by directed separation,
not by the choice of \(a_c\). Simultaneous advancement of
both addresses preserves the separation and its sign while
changing \(c\) to \(c+2\bmod4\), and hence
\begin{equation}
\mu\!\left(Ue_{4+[r]_{12}},Ue_{4+[s]_{12}}\right)
=e_{16}\bigl(e_{4+[r]_{12}}e_{4+[s]_{12}}\bigr)
\qquad(r\ne s,\ 1\leq\Delta(r,s)\leq4).
\label{der:clock:tick:channel}
\end{equation}
The outer \(e_{16}(\cdot)\) acts in the associative
two-dimensional anchor subalgebra; no reassociation involving
three rim factors occurs. For \(\Delta\in\{5,6\}\)
both raw products are \(0_V\).
The square case differs: using \(e_{16}^2=e_0\) and the
actual negative square of a rim basis element,
\begin{equation}
\mu\!\left(Ue_{4+[r]_{12}},Ue_{4+[r]_{12}}\right)
=-e_0
=e_{16}(-e_0)-2p_-,
\qquad
2p_-=e_0-e_{16}.
\label{der:clock:tick:diagonal}
\end{equation}
Since the coefficient inner product satisfies
\(\langle e_{4+[r]_{12}},e_{4+[s]_{12}}\rangle_R
=\delta_{r,s}\), bilinear extension of the admitted,
forbidden and diagonal cases gives for arbitrary \(x,y\in R\)
\begin{equation}
\boxed{\mu(Ux,Uy)=e_{16}\mu(x,y)
-2\langle x,y\rangle_Rp_- .}
\label{der:clock:tick:full-identity}
\end{equation}
To obtain two-tick covariance, apply the same raw channel
census to the shifted pair: \(c\mapsto c+4=c\) modulo four,
with identical signs and identical square/zero cases.
The anchor is fixed by \(U\). On \(C\oplus F\) the
map \(U\) is the identity, and the mixed raw
\(FR\), \(RF\) products are zero. Consequently on
every basis pair and, by bilinearity, all \(V_{17}\),
\begin{equation}
\boxed{\mu(U^2x,U^2y)=U^2\mu(x,y),\qquad
U^2\in\operatorname{Aut}(V_{17},\mu).}
\label{der:clock:tick:two-step}
\end{equation}
The map \(U^2\) is invertible, with inverse \(U^{10}\).
For an odd single tick, all 96 distinct admitted
ordered pairs exchange their anchor output labels and
therefore change. The 12 diagonal pairs remain \(-e_0\),
and the 36 forbidden pairs remain \(0_V\). Pairs involving
an arm or anchor are unchanged by the shift rule and are
therefore not additional defects. Thus, in the complete
289-entry signed basis table,
\begin{equation}
\#\{(i,j):\ \mu(Ue_i,Ue_j)\ne U\mu(e_i,e_j)\}
=96,\qquad 289=96+193 .
\label{der:clock:tick:defect-count}
\end{equation}
In particular \(e_4e_5=e_0\), whereas
\((Ue_4)(Ue_5)=e_5e_6=e_{16}\ne U(e_4e_5)\).
This is a counterexample to \(U\) being a raw automorphism.

\paragraph{The three associated anchor actions.}
This derivation supports
\hyperref[thm:clock:anchor:three-actions]{the anchor-action theorem}.
For \(x=ae_0+be_{16}+f+w\) with \(f\in F,w\in R\),
the original RAW rule is \(\tau x=e_{16}x\), hence
\begin{equation}
\tau(ae_0+be_{16}+f+w)
=be_0+ae_{16}+f+w,\qquad
\tau^2=I_{17}.
\label{der:clock:anchor:raw-action}
\end{equation}
This is verified by direct action on each basis
summand; \(\tau^2=I\) has not been inferred by falsely
reassociating \(e_{16}(e_{16}x)\) into
\((e_{16}^2)x\) for arbitrary products.
The raw anchor action is identity on \(F\oplus R\),
while \(U\) is identity on \(F\oplus C\).
They therefore commute on each of the three summands,
and for any \(j\in\{0,1,6\}\)
\begin{equation}
[\tau,U]=0,\qquad
\mathcal A_j=\tau U^j,\qquad
\mathcal A_j^2=\tau^2U^{2j}=U^{2j}.
\label{der:clock:anchor:commutation}
\end{equation}
Because \(\mathcal A_0=\tau\) and
\(\mathcal A_0\mathcal A_1=U\), these actions
generate the commuting pair \((\tau,U)\).
If \(\tau^\varepsilon U^k=I\),
inspection of the anchor plane forces
\(\varepsilon=0\bmod2\), and inspection of
\(e_4\) forces \(k=0\bmod12\). Thus
\begin{equation}
\langle\mathcal A_0,\mathcal A_1,\mathcal A_6\rangle
=\{\tau^\varepsilon U^k:
\varepsilon\in\{0,1\},\ k\in\{0,\ldots,11\}\}
\cong C_2\times C_{12},\qquad |\cdot|=24.
\label{der:clock:anchor:group}
\end{equation}
The three actions are available algebraic
operators, not three raw product tables selected
by a universal event rule. In particular
\(\tau e_4=e_4\), \(Ue_4=e_5\) and
\(U^6e_4=e_{10}\), all on different addresses.

\subsection*{Complete derivations: diagonal families, square neutralities, and a local Jordan algebra}

\paragraph{Diagonal supports, transport, and the full rim.}
We prove \hyperref[thm:clock:diagonal:transport]{the diagonal-transport theorem}.
All indices of rim elements are first reduced modulo twelve.
For \(t=0,1,2,3\), define the index set
\(\{t,t+4,t+8\}\bmod12\). These four sets are disjoint,
together exhaust \(0,\ldots,11\), and consist of independent
elements of the declared coefficient basis. Consequently
\begin{equation}
 R=\operatorname{span}_{\mathbb R}\{e_4,\ldots,e_{15}\}
 =\bigoplus_{t=0}^{3}\mathrm{Diag}_t,\qquad
 \dim\mathrm{Diag}_t=3,\qquad
 d_t\cdot d_s=3\delta_{ts}.
 \label{der:clock:diag:partition}
\end{equation}
The dot in this equation is the \emph{coefficient inner product},
not the algebra's raw multiplication. The successor
\(U e_{4+[r]_{12}}=e_{4+[r+1]_{12}}\) sends each
three-address support to the next residue-\(4\) support.
After four ticks the three marked addresses cycle internally,
whereas after twelve each marked basis element returns:
\begin{equation}
\begin{gathered}
U\mathrm{Diag}_t=\mathrm{Diag}_{[t+1]_4},\quad
 Ud_t=d_{[t+1]_4},\quad U^4d_t=d_t,\quad
 \\
U^4e_{4+[r]_{12}}=e_{4+[r+4]_{12}}\ne e_{4+[r]_{12}},
 \quad U^{12}e_{4+[r]_{12}}=e_{4+[r]_{12}}.
\end{gathered}
\label{der:clock:diag:tick}
\end{equation}
The group average of the order-three action \(U^4\)
on \(R\) is \(\Pi_3=(I+U^4+U^8)/3\).
The elementary identity \((I+U^4+U^8)^2=3(I+U^4+U^8)\)
uses only \(U^{12}=I\), so
\begin{equation}
 \Pi_3^2=\Pi_3,\quad U\Pi_3=\Pi_3U,\quad
 \Pi_3e_{4+[r]_{12}}=\frac13d_{[r]_4}.
 \label{der:clock:diag:projector}
\end{equation}
The four displayed images have disjoint supports.
They span the image. A rank-nullity computation on the
\emph{unchanged twelve-dimensional} rim gives
\begin{equation}
\begin{gathered}
\operatorname{im}\Pi_3=\operatorname{span}_{\mathbb R}\{d_0,d_1,d_2,d_3\},
 \quad \operatorname{rank}\Pi_3=4,\quad
 \\
\ker\Pi_3=\left\{\sum_{r=0}^{11}x_r e_{4+r}:
 \sum_{a=0}^2 x_{t+4a}=0\ (0\le t\le3)\right\},
 \quad\dim\ker\Pi_3=8.
\end{gathered}
\label{der:clock:diag:proj-rank}
\end{equation}
This is an intrinsic averaging decomposition, not deletion
of the eight-dimensional complementary carrier.

\paragraph{Reconstruction of all sixteen raw sum products.}
We prove \hyperref[thm:clock:diagonal:products]{the multiplication theorem}.
The basis inputs are the original nonassociative table,
where \(e_{16}^2=e_0\), \(e_j^2=-e_0\) for
\(1\le j\le15\), and
the four signed channels use
\(c=[r+s]_4\). Inside any fixed \(\mathrm{Diag}_t\),
the three distinct addresses differ by four or eight,
which are admitted even displacements; their ordered
products all have positive sign and anchor output
\(a_{[2t]_4}\), with
\(a_0=a_1=e_0\), \(a_2=a_3=e_{16}\).
The six off-diagonal terms and three squares yield
\begin{equation}
 d_t^2
 =\underbrace{\sum_{a=0}^2e_{4+[t+4a]_{12}}^2}_{-3e_0}
 +\underbrace{\sum_{\substack{a,b=0\\a\ne b}}^2
 e_{4+[t+4a]_{12}}e_{4+[t+4b]_{12}}}_{6a_{[2t]_4}}
 =3e_0-12(t\bmod2)p_- .
 \label{der:clock:diag:raw-square}
\end{equation}
In particular \(d_t^2=3e_0\) if \(t\) is even and
\(d_t^2=-3e_0+6e_{16}\) if it is odd.

For the opposite diagonal \(\mathrm{Diag}_{t+2}\)
(modulo four), each of the three source addresses has
two admitted partners at distance two and one
forbidden antipodal partner at distance six. Every admitted
product is positive because the channel is even. Therefore
\begin{equation}
 d_td_{[t+2]_4}=d_{[t+2]_4}d_t
 =\begin{cases}6e_{16},&t\in\{0,2\},\\
                6e_0,&t\in\{1,3\}.
   \end{cases}
 \label{der:clock:diag:opposite}
\end{equation}
For adjacent diagonal supports, each source address
meets three target addresses at directed separations
\(1,5,9\) modulo twelve. The first is admitted with
positive sign, the middle is forbidden and has zero
product, and the last is admitted with negative sign.
All three have the same odd channel label for their
nonzero terms. The same reasoning holds in reverse:
\begin{equation}
 d_td_{[t+1]_4}=
 \sum_{a=0}^2\bigl(a_{[2t+1]_4}+0_V-a_{[2t+1]_4}\bigr)
 =0_V,\qquad d_{[t+1]_4}d_t=0_V.
 \label{der:clock:diag:neighbor}
\end{equation}
It is essential that each zero here is a \emph{sum
cancellation}; individual raw products in the same
\(3\times3\) block are nonzero. Collecting the three
cases produces the complete product matrix:
\begin{equation}
 (d_td_s)_{t,s=0}^{3}=
 \begin{pmatrix}
 3e_0&0_V&6e_{16}&0_V\\
 0_V&-3e_0+6e_{16}&0_V&6e_0\\
 6e_{16}&0_V&3e_0&0_V\\
 0_V&6e_0&0_V&-3e_0+6e_{16}
 \end{pmatrix}.
 \label{der:clock:diag:table}
\end{equation}
For every \(d_t\in R\), raw fixes
\(e_0d_t=e_{16}d_t=d_t\). Hence an anchor
\(z=ae_0+be_{16}\) acts on \(d_t\) through
\(\chi_+(z)=a+b\). Applying this to the exact square above
with \emph{left parentheses} gives
\begin{equation}
 (d_t^2)d_t=\chi_+(d_t^2)d_t=3d_t,\qquad
 \chi_+(d_t^2)=3 \quad(t=0,1,2,3).
 \label{der:clock:diag:cube}
\end{equation}
This equation is not the assertion that three arbitrary
elements of the full algebra can be reassociated.

\paragraph{Arm sum, the mixed wall, and signed neutrality.}
We prove \hyperref[thm:clock:diagonal:neutrality]{the full-square corollary}.
Put \(f=e_1+e_2+e_3\). All three arm squares are
\(-e_0\), and each of their three directed
cross-products is cancelled by its reversed product.
Thus, without replacing the raw arm product by a
Euclidean inner product,
\begin{equation}
 f^2=\sum_{a=1}^3e_a^2+
 \sum_{1\le a<b\le3}(e_ae_b+e_be_a)
 =-3e_0 .
 \label{der:clock:diag:arm-square}
\end{equation}
The original raw rim--arm wall states
\(e_a e_{4+r}=e_{4+r}e_a=0_V\)
for all \(1\le a\le3\) and all rim addresses.
By bilinearity this gives, for every diagonal sum,
\begin{equation}
 fd_t=d_tf=0_V,\qquad
 f^2=-3e_0,\qquad
 d_t^2=3e_0-12(t\bmod2)p_- .
 \label{der:clock:diag:mixed}
\end{equation}
Consequently the full raw square, with both
anchor components retained, is
\begin{equation}
 (f+d_t)^2=f^2+fd_t+d_tf+d_t^2
 =-12(t\bmod2)p_-=
 \begin{cases}0_V,&t=0,2,\\
 -6e_0+6e_{16},&t=1,3 .
 \end{cases}
 \label{der:clock:diag:full-neutrality}
\end{equation}
The positive reading \(\chi_+\) of both right-hand
alternatives is zero, but \(\chi_-(-12p_-)=-12\).
A single anchor coordinate therefore cannot decide
full-square neutrality.

\paragraph{An associative subalgebra and its Jordan product.}
We prove \hyperref[thm:clock:diagonal:jordan]{the local
Jordan theorem}.
Fix \(t\in\{0,2\}\).
The preceding raw equations now read
\(f^2=-3e_0\), \(d_t^2=3e_0\),
and \(fd_t=d_tf=0_V\).
In particular, direct bilinear expansion gives
\begin{equation}
 (f\pm d_t)^2=f^2\pm(fd_t+d_tf)+d_t^2=0_V,\qquad
 (f+d_t)(f-d_t)=(f-d_t)(f+d_t)=-6e_0 .
 \label{der:clock:diag:null-pair}
\end{equation}
The elements \(f\pm d_t\) are nonzero because
the arm and diagonal carriers have disjoint basis support;
they are raw square-zero vectors, not photon directions.

Let \(x=ae_0+bf+cd_t\) and
\(y=a'e_0+b'f+c'd_t\) with arbitrary real
coordinates. raw multiplication is exactly
\begin{equation}
 xy=(aa'-3bb'+3cc')e_0
 +(ab'+a'b)f+(ac'+a'c)d_t=yx .
 \label{der:clock:diag:spin-multiplication}
\end{equation}
This is closed in the three-dimensional space \(W_t\).
Write \(x=ae_0+u\) with \(u=bf+cd_t\) and define
the symmetric bilinear form
\(\mathfrak b^{\mathrm{sp}}_t(u,v)=-3bb'+3cc'\) for
\(v=b'f+c'd_t\). Then the product is the
standard spin-factor formula
\((a,u)(a',v)=(aa'+\mathfrak b^{\mathrm{sp}}_t(u,v),\,av+a'u)\).
Directly \(x^2=(a^2+\mathfrak b^{\mathrm{sp}}_t(u,u))e_0+2au\).
For left multiplication on \(W_t\),
substitution into this product proves
\begin{equation}
 L_{x^2}\big|_{W_t}
 =2a\,L_x\big|_{W_t}
 +\bigl(\mathfrak b^{\mathrm{sp}}_t(u,u)-a^2\bigr)I_{W_t},
 \qquad [L_{x^2},L_x]\big|_{W_t}=0 .
 \label{der:clock:diag:jordan-operator}
\end{equation}
Hence, on every \(y\in W_t\), the operator
commutation is exactly
\((x^2)(xy)=x((x^2)y)\).
Because the product is commutative on \(W_t\),
this is the displayed Jordan identity
\(((x^2)y)x=x^2(yx)\).
\emph{The proof used the genuine raw product restricted
to the closed subspace; the Jordan law was not assumed.}

This local algebra is not associative. For example,
with our convention
\(\operatorname{As}(x,y,z)=(xy)z-x(yz)\),
\begin{equation}
 \operatorname{As}(f,f,d_t)
 =(f^2)d_t-f(fd_t)=-3d_t-0_V=-3d_t\ne0_V .
 \label{der:clock:diag:associator-no-go}
\end{equation}
This witness also prevents the inference that the
entire \(V_{17}\) is an associative algebra.
Define the local sign conjugate
\(\bar x=ae_0-bf-cd_t\); from the exact raw
product, cancellation of the mixed terms yields
\begin{equation}
 x\bar x=\bar x x
 =\bigl(a^2+3b^2-3c^2\bigr)e_0,\qquad
 N_t(x)=a^2+3b^2-3c^2,\qquad
 N_t(fd_t)=0\ne N_t(f)N_t(d_t)=-9 .
 \label{der:clock:diag:norm}
\end{equation}
The form has real signature \((2,1)\) after
rescaling its coordinates. The last inequality
is a direct counterexample to multiplicativity
of this norm on \emph{mixed products}. It is
not a physical Minkowski metric.

By contrast, the individual two-dimensional
unital real spans
\(\operatorname{span}_{\mathbb R}\{e_0,f\}\)
and \(\operatorname{span}_{\mathbb R}\{e_0,d_t\}\)
are closed and associative: they have exactly one
nonunit generator with scalar square.
Upon restricting coefficients to \(\mathbb Q\),
their generator polynomials are irreducible
over \(\mathbb Q\), and their standard
field norms follow by multiplying conjugates:
\begin{equation}
\begin{gathered}
\mathbb Q[e_0,f]\cong\mathbb Q[z]/(z^2+3)
 \cong\mathbb Q(\sqrt{-3}),\quad
 N_{\!f}(a+bf)=a^2+3b^2;\qquad
 \\
\mathbb Q[e_0,d_t]\cong\mathbb Q[z]/(z^2-3)
 \cong\mathbb Q(\sqrt3),\quad
 N_{\!d}(a+bd_t)=a^2-3b^2 .
\end{gathered}
\label{der:clock:diag:field-norms}
\end{equation}
These are classical quadratic number field constructions
realized in two distinct carriers of the given raw algebra.
Over \(\mathbb R\) the latter algebra splits as
\(\mathbb R\oplus\mathbb R\) whereas the former
is isomorphic to \(\mathbb C\); no claim is made that
the \emph{three-dimensional} mixed subalgebra is
an associative field. Jordan's name identifies
a standard classical identity, not a priority
claim for the present restricted construction.

\paragraph{Eisenstein structure without changing the raw arms.}
We prove \hyperref[thm:clock:diagonal:eisenstein]{the intrinsic
Eisenstein proposition}. Since \(f^2=-3e_0\)
and \(e_0\) is the unit, the subalgebra
\(\mathbb Q[e_0,f]\) has associative multiplication
\(f^2=-3e_0\). Define
\(\omega_f=(f-e_0)/2\). Multiplication \emph{within
this proven associative subalgebra} gives
\begin{equation}
 \omega_f^2=\tfrac14(f^2-2f+e_0)
 =-\tfrac12(e_0+f),\qquad
 \omega_f^2+\omega_f+e_0=0_V,\quad
 \omega_f^3=e_0,\quad
 \omega_f\ne e_0 .
 \label{der:clock:diag:eisenstein-root}
\end{equation}
The cubic equality follows by multiplying the
quadratic identity by \(\omega_f-e_0\) in
the associative subalgebra, or by direct
expansion. Thus \(\omega_f\) is a nontrivial
third root of the multiplicative unit.
Its algebraic conjugate is \(\omega_f^2\)
because \(\omega_f+\omega_f^2=-e_0\)
and \(\omega_f\omega_f^2=e_0\).
For arbitrary integers \(m,n\),
\begin{equation}
 \bigl(me_0+n\omega_f\bigr)
 \bigl(me_0+n\omega_f^2\bigr)
 =m^2e_0+mn(\omega_f+\omega_f^2)+n^2\omega_f^3
 =(m^2-mn+n^2)e_0 .
 \label{der:clock:diag:eisenstein-norm}
\end{equation}
The polynomial \(z^2+z+1\) is irreducible
over \(\mathbb Q\), so
\(\mathbb Z[\omega_f]\) is a concrete
copy of the classical Eisenstein integers
in this arm-sum field. This construction
is not an identification with the distinct
rim Eisenstein planes, and it does not
change the three-dimensional Jordan product.

\paragraph{Pell norm-one units from an even diagonal.}
We prove \hyperref[thm:clock:diagonal:pell]{the
Pell-unit proposition}. Fix \(t\in\{0,2\}\).
The raw relation \(d_t^2=3e_0\) makes
\(\mathbb Q[e_0,d_t]\cong\mathbb Q(\sqrt3)\)
an associative quadratic field. The chosen
integer coefficient element \(2e_0+d_t\)
has the exact conjugate inverse:
\begin{equation}
 (2e_0+d_t)(2e_0-d_t)
 =4e_0-d_t^2=e_0 .
 \label{der:clock:diag:pell-unit}
\end{equation}
Since the chosen subalgebra is associative,
its integer powers are unambiguous.
Write \((2e_0+d_t)^n=a_ne_0+b_nd_t\).
Multiplying on the right by \(2e_0+d_t\),
then using \(d_t^2=3e_0\), proves
\begin{equation}
 (a_ne_0+b_nd_t)(2e_0+d_t)
 =(2a_n+3b_n)e_0+(a_n+2b_n)d_t,\qquad
 \binom{a_{n+1}}{b_{n+1}}
 =\begin{pmatrix}2&3\\1&2\end{pmatrix}
 \binom{a_n}{b_n}.
 \label{der:clock:diag:pell-recursion}
\end{equation}
The starting pair is \((a_0,b_0)=(1,0)\);
the determinant of the integer recurrence
matrix is one. The multiplicative quadratic
field norm and the inverse show
\(a_n^2-3b_n^2=1\) for every integer
\(n\ge0\). Its smallest positive
nontrivial integer solution with \(b>0\)
has \(b=1\) and \(a=2\): because
\(a^2=3b^2+1\ge4\), equality is attained
already at \((a,b)=(2,1)\). Explicitly
\begin{equation}
 a_n^2-3b_n^2=1,\quad
 (a_0,b_0)=(1,0),\
 (a_1,b_1)=(2,1),\
 (a_2,b_2)=(7,4),\
 (a_3,b_3)=(26,15),\qquad
 2+\sqrt3>1 .
 \label{der:clock:diag:pell-norm}
\end{equation}
The inverse corresponding to the equally positive unit
\(2-\sqrt3\in(0,1)\) has norm one, so the claimed
minimality is strictly among units greater than one.
The classical label \emph{Pell equation}
describes the arithmetic of this \emph{selected
integer subalgebra}. It is not a selection
law for the operator \(U\), the ladder
\(\lambda_k\), an event branch, or
damping weights.

\paragraph{Odd diagonal, both anchor coordinates.}
We prove \hyperref[thm:clock:diagonal:odd-norm]{the
odd-diagonal proposition}. If \(t=1,3\) then
\(d_t^2=-3e_0+6e_{16}=3p_+-9p_-\).
With \(p_+p_-=0_V\), \(p_\pm^2=p_\pm\)
and \(e_0=p_++p_-\), direct expansion gives
\begin{equation}
 (ae_0+bd_t)(ae_0-bd_t)=a^2e_0-b^2d_t^2
 =(a^2-3b^2)p_++(a^2+9b^2)p_- .
 \label{der:clock:diag:odd-norm}
\end{equation}
This conclusion is a two-coordinate algebraic reading,
not a choice of a physically privileged channel.

\paragraph{Scope of the derivations.}
These identities use the signed bilinear algebra product,
the cyclic successor, and the declared coefficient
inner product. They impose no dynamical evolution law,
and the full rim retains the rank-eight complement
to the four-dimensional diagonal sums.

\subsection*{Complete derivations: ordinary triples, root fibres, and incidence geometry}

\paragraph{Chinese remainder coordinates.}
These steps prove
\hyperref[thm:clock:partition:crt]{the residue-coordinate theorem}.
All coordinates and support sets refer to the original
twelve independent basis addresses
\(e_4,\ldots,e_{15}\); no alternative symbol
is introduced for an individual algebra element.
Given \(r\in\{0,\ldots,11\}\), set
\(u=[r]_3\in\{0,1,2\}\) and
\(t=[r]_4\in\{0,1,2,3\}\). Because
\(4\equiv1\pmod3\), \(4\equiv0\pmod4\),
\(9\equiv0\pmod3\), and
\(9\equiv1\pmod4\),
\begin{equation}
 [4u+9t]_3=u,\qquad
 [4u+9t]_4=t,\qquad
 r\equiv4u+9t\pmod{12}.
 \label{der:clock:partition:crt}
\end{equation}
If two addresses have the same root and diagonal
residues, their difference is divisible by both
three and four; these moduli are coprime, hence
their difference is divisible by twelve:
\begin{equation}
 \bigl([r]_3=[s]_3\ \wedge\
 [r]_4=[s]_4\bigr)
 \Longleftrightarrow [r]_{12}=[s]_{12}.
 \label{der:clock:partition:unique}
\end{equation}
The inverse is therefore a bijection, rather than
merely a map with twelve possible values.
The ordinary chart has a different representation:
for the unique Euclidean division
\(r=3m+u\) with \(0\le u\le2\)
and \(0\le m\le3\), the original
successor \(r\mapsto [r+1]_{12}\) becomes
\begin{equation}
 (m,u)\longmapsto
 \begin{cases}
 (m,u+1),&u=0,1,\\
 ([m+1]_4,0),&u=2 .
 \end{cases}
 \label{der:clock:partition:carry}
\end{equation}
Reducing the same source successor modulo
three and four instead yields the
carry-free root--diagonal chart:
\begin{equation}
\begin{gathered}
U:(u,t)\mapsto([u+1]_3,[t+1]_4),\quad
 U^3:(u,t)\mapsto(u,[t+3]_4),\quad
 \\
U^4:(u,t)\mapsto([u+1]_3,t),\quad
 U^6:(u,t)\mapsto(u,[t+2]_4).
\end{gathered}
\label{der:clock:partition:tick}
\end{equation}
A translation by \(k\) fixes both residue
coordinates only if \(k\equiv0\bmod3\)
and \(k\equiv0\bmod4\), equivalently
\(k\equiv0\bmod12\). Thus
\begin{equation}
 \operatorname{ord}(U|_{\rm root\ coordinate})=3,\quad
 \operatorname{ord}(U|_{\rm diagonal\ coordinate})=4,\quad
 \operatorname{ord}(U|_R)=\operatorname{lcm}(3,4)=12 .
 \label{der:clock:partition:periods}
\end{equation}
The cyclic order is purely a return of
address labels, not a return of an
unwrapped parent--child history.

\paragraph{All three transverse incidence tables.}
These steps prove
\hyperref[thm:clock:partition:incidence]{the incidence theorem}.
A root fibre \(\mathrm{Fib}_u\) consists of
all four addresses with root residue \(u\).
An ordinary triple \(T_m\) consists
of the three consecutive addresses
\(3m,3m+1,3m+2\), each with a distinct
root residue. Therefore
\begin{equation}
 \mathrm{Fib}_u\cap T_m
 =\{e_{4+3m+u}\},\qquad
 |\mathrm{Fib}_u\cap T_m|=1
 \quad(0\le u<3,\ 0\le m<4).
 \label{der:clock:incidence:fibre-ordinary}
\end{equation}
Likewise, a diagonal triple \(\operatorname{supp}_R(d_t)\)
is the set of three addresses congruent to
\(t\) modulo four. The preceding
Chinese remainder bijection supplies
exactly one common address for every
fixed \((u,t)\):
\begin{equation}
 \mathrm{Fib}_u\cap\operatorname{supp}_R(d_t)
 =\{e_{4+[4u+9t]_{12}}\},\qquad
 |\mathrm{Fib}_u\cap\operatorname{supp}_R(d_t)|=1 .
 \label{der:clock:incidence:fibre-diagonal}
\end{equation}
The ordinary addresses \(3m+u\),
with \(u=0,1,2\), have diagonal residues
\([u-m]_4\). Exactly the fourth
possibility \(u=3\) is absent. Accordingly,
\begin{equation}
 |T_m\cap\operatorname{supp}_R(d_t)|
 =1-\delta_{t,[3-m]_4}
 =\begin{cases}0,&[m+t]_4=3,\\
                1,&[m+t]_4\ne3.
   \end{cases}
 \label{der:clock:incidence:missing}
\end{equation}
Define \(J_{4,\rm all}=\mathbf1_4\mathbf1_4^{\mathsf T}\)
as the four-by-four all-ones matrix,
and let \(P^{\rm miss}\) reverse the
four coordinate labels, with entries
\(P^{\rm miss}_{mt}=\delta_{t,3-m}\).
Then the complete incidence matrix is
\begin{equation}
 B_{\rm od}=J_{4,\rm all}-P^{\rm miss}
 =\begin{pmatrix}
 1&1&1&0\\1&1&0&1\\
 1&0&1&1\\0&1&1&1
 \end{pmatrix},
 \quad (P^{\rm miss})^2=I_4,\quad
 P^{\rm miss}\mathbf1_4=\mathbf1_4.
 \label{der:clock:incidence:matrix}
\end{equation}
The reversal permutation is symmetric;
moreover \(J_{4,\rm all}^2=4J_{4,\rm all}\) and
\(J_{4,\rm all}P^{\rm miss}=P^{\rm miss}J_{4,\rm all}=J_{4,\rm all}\).
Direct multiplication gives the \emph{exact}
Gram matrix:
\begin{equation}
 B_{\rm od}^{\mathsf T}B_{\rm od}
 =(J_{4,\rm all}-P^{\rm miss})^2
 =4J_{4,\rm all}-2J_{4,\rm all}+I_4
 =I_4+2J_{4,\rm all} .
 \label{der:clock:incidence:gram}
\end{equation}
Because the reversal permutation has eigenvalues
\(+1,+1,-1,-1\), including
\(P^{\rm miss}\mathbf1_4=\mathbf1_4\),
the symmetric matrix \(B_{\rm od}\)
has eigenvalues \(3,-1,1,1\).
Its determinant is \(-3\). Its
two-sided inverse is computed by direct
multiplication (without approximations):
\begin{equation}
 \det B_{\rm od}=-3,\qquad
 B_{\rm od}^{-1}=\tfrac13J_{4,\rm all}-P^{\rm miss},
 \qquad B_{\rm od}B_{\rm od}^{-1}=I_4 .
 \label{der:clock:incidence:inverse}
\end{equation}
The rows and columns each contain exactly
three ones. Any two distinct rows, or
columns, share exactly two positions
of value one. Equivalently,
\begin{equation}
 B_{\rm od}\mathbf1_4=3\mathbf1_4,\quad
 B_{\rm od}^{\mathsf T}\mathbf1_4=3\mathbf1_4,\quad
 B_{\rm od}^{\mathsf T}B_{\rm od}
 =3I_4+2(J_{4,\rm all}-I_4),\quad
 (v,b,r,k,\lambda)=(4,4,3,3,2).
 \label{der:clock:incidence:design}
\end{equation}
This is the standard symmetric
\(2\text{-}(4,3,2)\) block design:
the four blocks are the complements of
the four singleton labels.
Only its \emph{cyclic placement and algebraic
carrier} are specific to this construction.
No physical tetrahedron, simplicial face
filling, or homology group has been
inferred from the combinatorial design.

\paragraph{Principal-angle theorem on the complete rim.}
These steps prove
\hyperref[thm:clock:partition:angles]{the coefficient-space
geometry theorem}. Define the two
four-column matrices with columns
\[
 Q_{\rm ord}=(s_0^{\rm ord},\ldots,s_3^{\rm ord}),\qquad
 Q_{\rm diag}=(d_0,\ldots,d_3),
\]
where each element is represented by its
twelve-dimensional coefficient column.
Both source families partition the entire
coefficient basis into four disjoint triples.
Their Gram matrices are therefore
\begin{equation}
 Q_{\rm ord}^{\mathsf T}Q_{\rm ord}
 =Q_{\rm diag}^{\mathsf T}Q_{\rm diag}
 =3I_4,\qquad
 P_{\rm ord}=\tfrac13Q_{\rm ord}Q_{\rm ord}^{\mathsf T},
 \quad \Pi_3=\tfrac13Q_{\rm diag}Q_{\rm diag}^{\mathsf T}.
 \label{der:clock:geometry:orthonormal}
\end{equation}
Each scalar product
\((s_m^{\rm ord})^{\mathsf T}d_t\)
counts the common independent basis
elements of two groups. Thus
the normalized cross-Gram matrix of
orthonormal frames is exactly
\begin{equation}
 \bigl(Q_{\rm ord}/\sqrt3\bigr)^{\mathsf T}
 \bigl(Q_{\rm diag}/\sqrt3\bigr)
 =\tfrac13 B_{\rm od}.
 \label{der:clock:geometry:overlap}
\end{equation}
The classical singular-value
characterization of principal angles
between real subspaces, applied to
\emph{these proved orthonormal frames},
gives four squared cosines equal to the
eigenvalues of
\[
  \tfrac19 B_{\rm od}^{\mathsf T}B_{\rm od}.
\]
The eigenvalues of \(J_{4,\rm all}\) are
\(4,0,0,0\), so the actual spectrum is
\begin{equation}
 \operatorname{spec}
 \left(\tfrac19 B_{\rm od}^{\mathsf T}B_{\rm od}\right)
 =\{1,\tfrac19,\tfrac19,\tfrac19\},
 \qquad
 \{\cos\theta_j\}_{j=1}^{4}
 =\{1,\tfrac13,\tfrac13,\tfrac13\}.
 \label{der:clock:geometry:spectrum}
\end{equation}
The common normalized vector is
\(12^{-1/2}v_{\rm const}\), where
\(v_{\rm const}=\sum_{r=0}^{11}e_{4+r}
=\sum_m s_m^{\rm ord}=\sum_t d_t\).
The remaining three singular values
are strictly below one, so the
intersection is precisely this line,
rather than two equal four-dimensional
spaces. The dimension formula gives
\begin{equation}
 \operatorname{im}P_{\rm ord}\cap\operatorname{im}\Pi_3
 =\mathbb Rv_{\rm const},\qquad
 \dim\bigl(\operatorname{im}P_{\rm ord}
          +\operatorname{im}\Pi_3\bigr)
 =4+4-1=7,\quad
 \dim\bigl(\operatorname{im}P_{\rm ord}
          +\operatorname{im}\Pi_3\bigr)^\perp=5 .
 \label{der:clock:geometry:intersection}
\end{equation}
Taking the trace of the coefficient
projector product, using cyclicity of
trace and the normalized cross-Gram
calculation, yields
\(\operatorname{tr}(P_{\rm ord}\Pi_3)
=\operatorname{tr}(B_{\rm od}^{\mathsf T}
B_{\rm od})/9=12/9=4/3\).
If these two orthogonal projectors
commuted, their product would also
be an orthogonal projector, so its
trace would be its integer rank.
This contradicts the computed value:
\begin{equation}
 \operatorname{tr}(P_{\rm ord}\Pi_3)
 =\tfrac43\notin\mathbb Z
 \quad\Longrightarrow\quad
 P_{\rm ord}\Pi_3\ne\Pi_3P_{\rm ord}.
 \label{der:clock:geometry:commutator}
\end{equation}
The noncommutation concerns \emph{derived
coefficient-space averaging maps}; it
does not supply an additional raw
multiplication, physical projection
postulate, causal law, or metric field.

\paragraph{A third, distinct root-fibre averaging space.}
These steps prove
\hyperref[thm:clock:partition:root-average]{the
root-fibre mean theorem}. Let
\(Q_{\rm fib}=(s_0^{\rm fib},s_1^{\rm fib},
s_2^{\rm fib})\). The three root fibres
are disjoint four-address supports,
so \(Q_{\rm fib}^{\mathsf T}Q_{\rm fib}=4I_3\).
Since \(U^3\) cycles all four addresses
within each root fibre, the orthogonal
coefficient averaging projector is
\begin{equation}
 \Pi_4
 =\tfrac14 Q_{\rm fib}Q_{\rm fib}^{\mathsf T}
 =\tfrac14(I+U^3+U^6+U^9)\big|_R,\qquad
 \Pi_4^2=\Pi_4,\quad
 \operatorname{rank}\Pi_4=3,\quad
 \dim\ker \Pi_4=9 .
 \label{der:clock:root:fibre-mean}
\end{equation}
The diagonal averaging projector
\(\Pi_3=(I+U^4+U^8)/3\) is already
derived in the diagonal subsection.
Multiplying these two polynomials in
the clock is legitimate because
operator powers are associative:
the residues \(3a+4b\) with
\(0\le a<4,0\le b<3\) run through
\(\mathbb Z/12\mathbb Z\) exactly once
by the Chinese remainder bijection.
Thus
\begin{equation}
 \Pi_4\Pi_3=\Pi_3\Pi_4
 =\tfrac1{12}\sum_{a=0}^3\sum_{b=0}^2
 U^{3a+4b}
 =\tfrac1{12}\sum_{k=0}^{11}U^k .
 \label{der:clock:root:diag-mean}
\end{equation}
The ordinary-group projector is
\(P_{\rm ord}=\frac13\sum_m
s_m^{\rm ord}(s_m^{\rm ord})^{\mathsf T}\).
Each root fibre meets each ordinary
triple in one basis element. Hence
\((s_m^{\rm ord})^{\mathsf T}s_u^{\rm fib}=1\)
for all \(m,u\), and with
\(v_{\rm const}=\sum_m s_m^{\rm ord}
=\sum_u s_u^{\rm fib}\)
we obtain for every \(x\in R\)
\begin{equation}
 P_{\rm ord}\Pi_4x
 =\frac1{12}v_{\rm const}
 \sum_{u=0}^2 (s_u^{\rm fib})^{\mathsf T}x
 =\frac1{12}v_{\rm const}\,v_{\rm const}^{\mathsf T}x
 =\Pi_4P_{\rm ord}x .
 \label{der:clock:root:ordinary-mean}
\end{equation}
The final equality follows by
transposing the first equality, since
both input projectors and the rank-one
result are self-adjoint.
For every rim basis coordinate the
complete orbit sum visits each other
basis coordinate exactly once, so
\begin{equation}
 \Pi_{12}
 :=\tfrac1{12}\sum_{k=0}^{11}U^k
 =\tfrac1{12}v_{\rm const}\,v_{\rm const}^{\mathsf T},
 \quad \Pi_{12}^2=\Pi_{12},\
 \operatorname{rank}\Pi_{12}=1,\
 \ker\Pi_{12}=v_{\rm const}^\perp .
 \label{der:clock:root:common-vector}
\end{equation}
This is a finite cyclic averaging identity.
It does not throw away the other eleven
directions or identify the three
root-carrier modes with physical states.

\paragraph{Nine-coordinate support and the four elementary ranks.}
These steps prove
\hyperref[thm:clock:partition:support-ranks]{the exact
support-capacity proposition}. For
\(m\in\mathbb Z/4\mathbb Z\) define
\(H_m^{(k)}\) to be the span of the
union of any \(k\) distinct ordinary
triples, \(1\le k\le4\).
The triples have disjoint independent
basis supports of size three, so
\begin{equation}
 \dim H_m^{(k)}=3k\quad
 (k=1,2,3,4),\qquad
 (\dim H_m^{(1)},\ldots,\dim H_m^{(4)})
 =(3,6,9,12).
 \label{der:clock:rank:ordinary}
\end{equation}
For a centered three-triple choice
\(T_{m-1}\cup T_m
\cup T_{m+1}\),
the omitted \(T_{m+2}\)
contains exactly three independent
basis coordinates. Thus
\begin{equation}
 R=
 \operatorname{span}(T_{m-1}\cup
       T_m\cup T_{m+1})
 \ \oplus\
 \operatorname{span}(T_{m+2}),\qquad
 12=9+3 .
 \label{der:clock:rank:nine}
\end{equation}
An invertible address permutation \(U^n\)
preserves these support dimensions,
but neither ordinary nine-coordinate
support nor a diagonal nine-coordinate
support is a universal injective
three- or nine-port reader on all of
the twelve-coordinate rim.
Dimensions alone do not make the
two carriers identical.

\paragraph{Scope and negative controls.}
The arithmetic and all Gram matrices
are derived on the declared coefficient
basis of the full rim. No quotient,
physical projection, metric soldering,
three-dimensional spatial orientation,
simplicial face filling, selected event,
probability rule, Lambda weight, or
source-weighted damping law was
introduced. In particular, the
symmetric incidence design does
not fill the actual nonassociative
signed seams by geometric faces.
These are separate constructions that
require explicit new hypotheses and
independent proof.

\subsection*{Complete derivations: moving arm frames and signed two-phase readout}

\paragraph{The three marked arms in the twelve-address clock.}
We prove \hyperref[thm:clock:arm:frame]{the moving-frame theorem}.
For \(a\in\{0,1,2\}\), the source arm basis vector
\(e_{a+1}\in F\) is sent to the existing
rim basis vector \(e_{4+[n+4a]_{12}}\).
The three images of a fixed frame have distinct
addresses and are coefficient-orthonormal.
Therefore the frame Gram matrix is exactly
\begin{equation}
 \langle\mathcal J_n e_{a+1},\mathcal J_n e_{b+1}\rangle_R
 =\delta_{ab},\quad
 \mathcal J_n^{\mathsf T}\mathcal J_n=I_3,\quad
 \operatorname{im}\mathcal J_n
 =\operatorname{span}\{e_{4+[n+4a]_{12}}:a=0,1,2\}.
 \label{der:clock:arm:frame-orthogonality}
\end{equation}
The successor acts by a single index increment.
The arm-coordinate cycle
\(C_{\rm arm}\) acts by \(a\mapsto a+1\bmod3\).
Consequently
\begin{equation}
 U\mathcal J_ne_{a+1}
 =e_{4+[n+1+4a]_{12}}
 =\mathcal J_{n+1}e_{a+1},\qquad
 \mathcal J_{n+4}e_{a+1}
 =e_{4+[n+4(a+1)]_{12}}
 =\mathcal J_n C_{\rm arm}e_{a+1}.
 \label{der:clock:arm:frame-twist}
\end{equation}
Taking the third power of the four-tick
cycle gives a twelve-tick marked return,
and no earlier positive tick returns
the image of \(e_1\) to itself:
\begin{equation}
 C_{\rm arm}^3=I_3,\quad
 \mathcal J_{n+12}=\mathcal J_n,\quad
 \mathcal J_{n+k}e_1\ne\mathcal J_n e_1
 \quad(1\le k<12).
 \label{der:clock:arm:frame-period}
\end{equation}
The original fixed arm vectors themselves
are \emph{not} set in motion by this
coefficient-frame comparison.

\paragraph{Signed antipodal coefficient rows.}
We prove
\hyperref[thm:clock:arm:signed-reader]{the signed-reader theorem}.
For \(x=\sum_{r=0}^{11}x_re_{4+r}\), the
three differences of opposite coefficients
are, by definition,
\begin{equation}
 X_0x=
 \begin{pmatrix}x_0-x_6\\x_4-x_{10}\\x_8-x_2\end{pmatrix},
 \quad
 X_0U^2x=
 \begin{pmatrix}x_{10}-x_4\\x_2-x_8\\x_6-x_0\end{pmatrix},
 \qquad
 S=\begin{pmatrix}0&-1&0\\0&0&-1\\-1&0&0\end{pmatrix}.
 \label{der:clock:arm:reader-coordinates}
\end{equation}
The displayed second vector is exactly
\(S X_0x\). Since \(S=-C_{\rm arm}^{-1}\)
with \(C_{\rm arm}^3=I_3\), its third
power changes every coefficient sign:
\begin{equation}
 X_0U^2=SX_0,\quad S^2=C_{\rm arm},\quad
 S^3=-I_3,\quad S^6=I_3 .
 \label{der:clock:arm:reader-intertwining}
\end{equation}
All identities are identities of \emph{linear
coefficient operators}; no rebracketing
of three raw algebra products is used.
Define moving readers \(X_n=X_0U^{-n}\).
By simple multiplication of the clock operators
\begin{equation}
 X_{n+1}U=X_0U^{-(n+1)}U=X_0U^{-n}=X_n,
 \qquad X_{n+12}=X_n .
 \label{der:clock:arm:reader-moving}
\end{equation}

\paragraph{Six rows and both half-period carriers.}
We prove
\hyperref[thm:clock:arm:two-read]{the exact
two-phase reconstruction theorem}.
The rows of \(X_0\) are the coefficient
differences for the three antipodal pairs
\((0,6),(4,10),(8,2)\). The rows of
\(X_0U^3\) are the remaining three
differences \((9,3),(1,7),(5,11)\).
These six pairs partition all twelve
addresses. Every row has squared
norm two, and all distinct rows have
disjoint coefficient supports, hence
\begin{equation}
 Y=\begin{pmatrix}X_0\\X_0U^3\end{pmatrix},
 \qquad YY^{\mathsf T}=2I_6,\qquad
 \operatorname{rank}Y=6 .
 \label{der:clock:arm:reader-gram}
\end{equation}
For any one antipodal pair \((r,r+6)\),
the rank-one outer product
\((e_r-e_{r+6})(e_r-e_{r+6})^{\mathsf T}\)
has diagonal entries \(1\) on this pair
and off-diagonal entries \(-1\) there.
Summing the six disjoint row blocks gives
\begin{equation}
 Y^{\mathsf T}Y=I_{12}-U^6,\quad
 P_{N_-}=\tfrac12(I_{12}-U^6),\quad
 P_{N_+}=\tfrac12(I_{12}+U^6),\quad
 \operatorname{rank}P_{N_-}
 =\operatorname{rank}P_{N_+}=6 .
 \label{der:clock:arm:reader-projection}
\end{equation}
The images of the six transposed
reader rows span exactly \(N_-\).
With \(\iota=Y^{\mathsf T}/2\), the Gram
identities now imply
\begin{equation}
 \iota Y=P_{N_-},\quad Y\iota=I_6,\quad
 YP_{N_+}=0,\quad
 Y|_{N_-}:N_-\xrightarrow{\ \simeq\ }\mathbb R^6,\quad
 \bigl(Y|_{N_-}\bigr)^{-1}=\iota .
 \label{der:clock:arm:reader-inverse}
\end{equation}
The complete rim decomposes
\(R=N_+\oplus N_-\), with both
components present. The reader
recovers only the antisymmetric
coefficient half and does not
annihilate the other half as an
algebraic object.

\paragraph{Why a moving frame is not a multiplicative embedding.}
We prove
\hyperref[thm:clock:arm:raw-obstruction]{the
raw product obstruction}.
Fix a positively cyclic arm pair
\((a,b)\in\{(1,2),(2,3),(3,1)\}\).
The original arm product is \(e_ae_b=e_{16}\).
The frame images are distinct rim
addresses separated by four or eight.
Both ordered rim outputs have positive
sign and the same anchor:
\begin{equation}
 e_ae_b=e_{16},\quad
 (\mathcal J_ne_a)(\mathcal J_ne_b)
 =(\mathcal J_ne_b)(\mathcal J_ne_a)
 =\begin{cases}e_0,&n\equiv0\pmod2,\\
                 e_{16},&n\equiv1\pmod2,
   \end{cases}\quad
 e_{16}-e_0=-2p_- .
 \label{der:clock:arm:product-forward}
\end{equation}
On reversing the arm order, however,
\(e_be_a=-e_{16}\) by the original
signed arm law, whereas the rim
product is unchanged. Thus
\begin{equation}
 e_be_a-(\mathcal J_ne_b)(\mathcal J_ne_a)
 =\begin{cases}-e_{16}-e_0,&n\ {\rm even},\\
                -2e_{16},&n\ {\rm odd}
  \end{cases}\ne0_V .
 \label{der:clock:arm:product-reverse}
\end{equation}
Even when the forward comparison
happens to agree, the reverse
comparison cannot. Equality of
each output's square with \(e_0\)
does not repair this failure.

\paragraph{Covariance of a chosen six-dimensional transfer.}
We prove
\hyperref[thm:clock:arm:moving-intertwiner]{the
typed moving-covariance proposition}.
The signed two-step row identity
\(X_0U^2=SX_0\) also holds after
multiplying \(X_0\) by \(U^3\), because
clock powers commute. Thus with
\(G_F=\operatorname{diag}(S,S)\)
\begin{equation}
 YU^2=G_FY,\qquad
 U^2\iota=\iota G_F,\qquad
 G_F^6=I_6 .
 \label{der:clock:arm:two-read-covariance}
\end{equation}
For the middle equality, transpose
\(YU^2=G_FY\), use orthogonality
of \(U^2\) and \(G\), and multiply
by the appropriate inverses.
Choose any \(W_0\in\operatorname{End}(\mathbb R^6)\),
set \(W_n=G_F^nW_0G_F^{-n}\) and
\(T_n=\iota W_nY\) on \(N_-\).
Then \(G_FW_n=W_{n+1}G_F\), so
\begin{equation}
 U^2T_n=U^2\iota W_nY
 =\iota G_FW_nY
 =\iota W_{n+1}G_FY=T_{n+1}U^2 .
 \label{der:clock:arm:moving-covariance}
\end{equation}
This is an equality for an explicitly
\emph{chosen} initial linear
operator \(W_0\). It does not
select an event, the future,
a light ray, a physical gauge field,
or a clock-generated quantum
Hamiltonian.

\subsection*{Complete derivations: circular windows and their fixed-step graphs}

\paragraph{The entire raw rim input census.}
We prove
\hyperref[thm:clock:window:census]{the window census}.
For every ordered rim input pair \((r,s)\),
the residue \(d=[s-r]_{12}\) lies in
\(\{0,\ldots,11\}\) and determines
\(\Delta=\min(d,12-d)\).
For a fixed first address \(r\),
the possible second addresses
are \(\{r\}\) at \(\Delta=0\),
\(\{r\pm k\}\) at each \(1\le k\le5\),
and \(\{r+6\}\) at \(\Delta=6\).
Hence
\begin{equation}
 \#\{s:\Delta(r,s)=k\}
 =\begin{cases}1,&k=0,6,\\2,&1\le k\le5.\end{cases}
\label{der:clock:window:directed}
\end{equation}
Multiplying by twelve choices of \(r\)
gives the ordered row:
\begin{equation}
\begin{gathered}
N_k=\#\{(r,s):\Delta(r,s)=k\}
 =12(1,2,2,2,2,2,1)_k,\quad
 \\
\sum_{k=0}^4N_k=12+4(24)=108,\quad
 N_5+N_6=24+12=36 .
\end{gathered}
\label{der:clock:window:ordered}
\end{equation}
The accepted distinct input pairs have
two orderings per unordered edge. The
twelve diagonal pairs are squares and
have only one ordered representative:
\begin{equation}
 \#\mathcal E_{\le4}
 =\tfrac12\sum_{k=1}^4N_k=48,\qquad
 \#\mathcal E_{5,6}
 =\tfrac12(N_5+N_6)=18,\qquad
 12+2(48+18)=144 .
\label{der:clock:window:unordered}
\end{equation}
This checks the entire \(12^2\) raw rim
input table, including the twelve
negative squares, and preserves
the difference between zero multiplication
and absent basis vectors.

\paragraph{Fixed-step graph components.}
We prove
\hyperref[thm:clock:window:components]{the fixed-step
component theorem}. Fix \(k\in\{1,\ldots,6\}\).
The undirected path relation of
step \(k\) lets one advance by \(+k\)
or \(-k\), and hence reach exactly
the additive coset
\(r+\langle k\rangle\) in
\(\mathbb Z/12\mathbb Z\).
The subgroup generated by \(k\)
has order \(12/\gcd(k,12)\):
\begin{equation}
 \langle k\rangle
 =\{[jk]_{12}:j\in\mathbb Z\},\qquad
 |\langle k\rangle|=\frac{12}{\gcd(k,12)},\quad
 \#\mathrm{components}=\gcd(k,12).
\label{der:clock:window:coset}
\end{equation}
The formula gives the complete
six-step table, including both
raw-allowed and raw-forbidden
graph relations:
\begin{equation}
 \begin{array}{c|rrrrrr}
 k&1&2&3&4&5&6\\\hline
 \gcd(k,12)&1&2&3&4&1&6\\
 \text{vertices per component}&12&6&4&3&12&2
 \end{array}
\label{der:clock:window:component-table}
\end{equation}
For \(k<6\), the undirected graph
has twelve distinct edges because
no \(+k\) directed edge duplicates
another \(+k\) edge under reversal.
For \(k=6\), advancing by six
is its own inverse and the
twelve directed entries represent
six unoriented antipodal edges.
Therefore
\begin{equation}
 |E(\mathcal G_k)|
 =\begin{cases}12,&1\le k\le5,\\
                 6,&k=6,\end{cases}\qquad
 \mathcal G_4=4C_3,\quad
 \mathcal G_3=3C_4,\quad
 \mathcal G_5=C_{12},\quad
 \mathcal G_6=6K_2 .
\label{der:clock:window:edge-count}
\end{equation}
A graph cycle is a finite path and
is not by itself a filled simplex
or a physical surface.

\paragraph{Complementary support and the signed antipode.}
We prove
\hyperref[thm:clock:window:complement]{the
support-complement proposition}. For
every \(r\), the raw distinct
admitted neighbours occur at
separations \(1,\ldots,4\),
whereas raw forbidden neighbours
occur at \(5\) and \(6\). Thus
\begin{equation}
\begin{gathered}
N_{\rm admitted}(r)=\{r\pm1,r\pm2,r\pm3,r\pm4\},
 \\
N_{\rm forbidden}(r)=\{r-5,r+5,r+6\},
 \\
|N_{\rm admitted}(r)|+|N_{\rm forbidden}(r)|=8+3=11.
\end{gathered}
\label{der:clock:window:neighbor-sets}
\end{equation}
The two undirected edge sets
are disjoint and exhaust all
two-element subsets of the
twelve original addresses.
The handshake lemma gives
the exact two regular-graph sizes:
\begin{equation}
 |\mathcal E_{\le4}|=\tfrac{12\cdot8}{2}=48,\quad
 |\mathcal E_{5,6}|=\tfrac{12\cdot3}{2}=18,\quad
 A_{\rm admitted}+A_{\rm forbidden}
 =J_{12}-I_{12},\quad
 48+18=66.
\label{der:clock:window:global-complement}
\end{equation}
The forbidden triple for a fixed \(r\)
has two endpoints \(r\pm5\)
whose mutual separation is two;
their product is nonzero and
symmetric on reversal. The
central forbidden neighbour
\(r+6\) differs from either
endpoint by one; both products
are admitted and antisymmetric.
The two outer neighbours can
also be distinguished using
their antipodal addresses and
the sign of \(\chi_+\) on
the original raw ordered product:
\begin{equation}
 \begin{gathered}
 \Delta(r+5,r-5)=2,\quad
 \Delta(r+6,r\pm5)=1,\\
 \chi_+\bigl(e_{4+[r]_{12}}e_{4+[r-1]_{12}}\bigr)=-1,\qquad
 \chi_+\bigl(e_{4+[r]_{12}}e_{4+[r+1]_{12}}\bigr)=+1 .
 \end{gathered}
\label{der:clock:window:antipode}
\end{equation}
Here \(r-1\) is the antipode
of forbidden \(r+5\), and
\(r+1\) is the antipode of
forbidden \(r-5\).
These are signs of \emph{admitted
comparisons}; they do not alter
either raw zero.

\paragraph{Simultaneous translation and output exchange.}
We prove
\hyperref[thm:clock:window:translation]{the
translation theorem}. By the
definition of the address successor,
simultaneously shifting both
addresses preserves their
difference modulo twelve and
therefore their signed window.
For a distinct admitted ordered pair,
the raw output label depends
on \(c=[r+s]_4\), so one tick
sends \(c\mapsto c+2\) without
changing either directed
separation or the raw sign:
\begin{equation}
 \begin{aligned}
 [s+n-(r+n)]_{12}&=[s-r]_{12},\\
 \Delta([r+n]_{12},[s+n]_{12})&=\Delta(r,s),\\
 [r+1+s+1]_4&=[r+s+2]_4,\quad
 a_{[r+s+2]_4}=e_{16}a_{[r+s]_4}
 \quad(1\le\Delta\le4,\ r\ne s).
 \end{aligned}
\label{der:clock:window:translation}
\end{equation}
The product is unchanged after
two ticks, since the anchor
label returns and the
clock fixes the anchor plane.
The argument does not use
the false identity \(U=L_{e_{16}}\).

\paragraph{Forbidden-graph orientation caveat.}
The zero graph alone distinguishes
its step-five edges by one simple
four-cycle per edge, and its
antipodal step-six edges by
two simple four-cycles per edge.
It therefore recovers
the undirected step-five cycle,
whose fifth iterates yield
nearest-neighbour adjacency by
\(5\cdot5\equiv1\bmod12\).
However, reversal preserves
the zero graph. Only a
\emph{separately declared signed
raw product} picks a positive
orientation. No window
is opened by graph reconstruction.

\subsection*{Complete derivations: four signed channels and two-tick orbits}

\paragraph{The signed ordered raw table on the rim.}
We prove
\hyperref[def:clock:channels:four]{the
four-lane definition} from the
frozen ordered multiplication law.
For distinct addresses \(r,s\),
the directed displacement
\(d=[s-r]_{12}\) determines the
circular acceptance window. The
eight admitted distinct displacements
are \(d=1,2,3,4,8,9,10,11\).
The forward displacements one
through four have positive sign.
For reverse displacements
\(8,9,10,11\), the even ones
are symmetric and have positive
sign, and the odd ones
are antisymmetric and have negative
sign. Precisely,
\begin{equation}
 A_{\rm distinct}
 =\{1,2,3,4,8,9,10,11\},\quad
 \sigma(d)=
 \begin{cases}+1,&d=1,2,3,4,8,10,\\
              -1,&d=9,11.
 \end{cases}
\label{der:clock:channels:admitted}
\end{equation}
For any admitted distinct input
the sum residue \(c=[r+s]_4\)
is well-defined, and the
anchor output depends only
on whether \(c=0,1\) or
\(c=2,3\). This is a source
identity for the \emph{fixed signed
basis}, not for an arbitrary
change of basis:
\begin{equation}
 a_0=a_1=e_0,\quad
 a_2=a_3=e_{16},\quad
 e_{4+r}e_{4+s}=\sigma(d)a_c,\quad
 e_{16}a_c=a_{[c+2]_4}\quad(d\in A_{\rm distinct}).
\label{der:clock:channels:anchor}
\end{equation}
The off-diagonal formula is
not valid on squares or
the zero windows. On these
separate source strata the
original algebra says
\begin{equation}
 e_{4+r}^2=-e_0,\qquad
 e_{4+r}e_{4+s}=0_V
 \quad\text{when }[s-r]_{12}\in\{5,6,7\}.
\label{der:clock:channels:exceptions}
\end{equation}
It would be an algebraic error
to assign \(a_c\) to a forbidden
pair merely because \(c\)
has a residue.

\paragraph{Twenty-four ordered entries per signed lane.}
We prove
\hyperref[thm:clock:channels:census]{the
census and covariance theorem}.
For fixed directed displacement
\(d\in A_{\rm distinct}\), the
first input address \(r\)
ranges through twelve residues,
and \(s=[r+d]_{12}\) is
determined uniquely. The
channel \(c=[2r+d]_4\)
has exactly two possible values,
each attained by six choices
of \(r\). Four odd directed
displacements distribute
over channels one and three;
four even displacements
distribute over channels zero
and two. Therefore
\begin{equation}
 \#\{(r,s):\ r\ne s,\
 \Delta(r,s)\le4,\ [r+s]_4=c\}
 =4\cdot6=24\quad(c=0,1,2,3),
 \qquad \sum_c24=96 .
\label{der:clock:channels:count}
\end{equation}
Reversal changes directed
displacement \(d\) into
\([12-d]_{12}\) without changing
the channel \(c=[r+s]_4\).
The parity of \(c\) equals
the parity of \(d\), since
\(r+s=(s-r)+2r\). Hence
\begin{equation}
 e_{4+s}e_{4+r}
 =\sigma([12-d]_{12})a_c
 =(-1)^c\sigma(d)a_c
 =(-1)^c(e_{4+r}e_{4+s}),
 \quad(d\in A_{\rm distinct}) .
\label{der:clock:channels:reverse}
\end{equation}
For \(c\) even this is
ordinary symmetry of the
ordered binary output;
for \(c\) odd it is
antisymmetry. This
cannot be extended to
the diagonal squares.

One simultaneous successor
adds one to each address.
It preserves the directed
difference and its sign,
but changes the sum residue
by two. Thus
\begin{equation}
 (r,s)\longmapsto(r+1,s+1),\quad
 d\longmapsto d,\quad
 c\longmapsto[c+2]_4,\quad
 \sigma(d)a_c\longmapsto
 \sigma(d)a_{[c+2]_4}
 =e_{16}\bigl(\sigma(d)a_c\bigr).
\label{der:clock:channels:tick}
\end{equation}
After two ticks \(c\)
returns to itself.
The raw zero windows stay
zero, and the independent
square clause stays \(-e_0\).
This establishes the
two-tick binary
multiplicativity already
proved at the foundation
level without assuming
the false \(U=L_{e_{16}}\).

\paragraph{Every ordered input orbit under the two-tick shift.}
We prove
\hyperref[thm:clock:channels:orbits]{the
orbit-classification theorem}.
Under \(U^2\) on both source
addresses, the directed
difference is invariant.
The channel is also
invariant because each
address increases by two,
so the channel sum increases
by four. For any ordered
input pair
\begin{equation}
 \operatorname{inv}(r,s)
 =(d,c)
 =([s-r]_{12},[r+s]_4),\qquad
 \operatorname{inv}(r+2,s+2)=\operatorname{inv}(r,s).
\label{der:clock:channels:orbit-invariants}
\end{equation}
If two pairs have the
same \(d\) and \(c\),
their first addresses
must have the same parity,
because \(c=[2r+d]_4\).
Any two residues of the
same parity differ by
\(2k\) modulo twelve,
for a unique \(k\)
modulo six. The second
address then follows
from the common \(d\).
Moreover \(r+2k=r\)
modulo twelve forces
\(k=0\bmod6\).
Thus each invariant fibre
is one orbit of size six:
\begin{equation}
 \mathcal O_{d,c}
 =\{([r+2k]_{12},[s+2k]_{12}):
  k=0,\ldots,5\},\qquad
 |\mathcal O_{d,c}|=6 .
\label{der:clock:channels:orbit-length}
\end{equation}
There are nine admitted
directed displacements if
one includes \(d=0\),
and three forbidden
directed displacements
\(d=5,6,7\). Each such
\(d\) admits exactly
two values of \(c\):
\begin{equation}
 \underbrace{9\cdot2}_{18}
 \text{ admitted orbits}
 +\underbrace{3\cdot2}_{6}
 \text{ forbidden orbits}
 =24\text{ total orbits},
 \qquad 18(6)+6(6)=144 .
\label{der:clock:channels:orbit-census}
\end{equation}
For \(d=0\) there are
two square orbits. They
are counted among the
18 admitted \emph{input}
orbits but are not
assigned the distinct-pair
anchor law \(\sigma a_c\).

\paragraph{Three label quartets, independently of spectral slices.}
We prove
\hyperref[thm:clock:channels:quartets]{the
three-quartet proposition}.
Introduce only an auxiliary
index \(j=r+1\) for the
twelve existing rim
basis addresses. Partition
according to divisibility
by three and parity:
\begin{equation}
 \begin{aligned}
 \mathcal I_1
 &=\{j\in\{1,\ldots,12\}:3\nmid j,\ j\equiv1\pmod2\}
 =\{1,5,7,11\},\\
 \mathcal I_2
 &=\{j:3\nmid j,\ j\equiv0\pmod2\}
 =\{2,4,8,10\},\\
 \mathcal I_3
 &=\{j:3\mid j\}
 =\{3,6,9,12\}.
 \end{aligned}
\label{der:clock:channels:quartet-partition}
\end{equation}
The set \(\mathcal I_3\)
is exactly one residue class
modulo three. An additive
translation preserves it
as a set if and only if
its displacement is a
multiple of three. Each
such translation by an
odd multiple of three
exchanges the two
nonmultiple sets by parity,
whereas an even multiple
preserves both. Therefore
the setwise partition
stabilizer is
\begin{equation}
 \operatorname{Stab}_{\mathbb Z_{12}}
 \{\mathcal I_1,
   \mathcal I_2,
   \mathcal I_3\}
 =\{0,3,6,9\},\quad
 (\mathcal I_1+3)=\mathcal I_2,\quad
 (\mathcal I_3+3)=\mathcal I_3 .
\label{der:clock:channels:quartet-stabilizer}
\end{equation}
The 4+4+4 address
partition is not the
3+3+6 real clock
spectral decomposition,
nor the temporal
before/during/after
distinction; these are
different carriers.

\subsection*{Derivations: transported signed multiplication}

\paragraph{The original, full-basis clock action.}
We prove \hyperref[thm:clock:transport:parity]{the
parity classification}. The frozen clock is
\(Ue_j=e_j\) for
\(j=0,1,2,3,16\) and
\(Ue_{4+r}=e_{4+[r+1]_{12}}\).
Every rim square is \(-e_0\),
all arm--rim products vanish, and all
distinct admitted rim products are
\(\sigma(d)a_c\), where
\(d=[s-r]_{12}\), \(c=[r+s]_4\)
and
\(a_0=a_1=e_0\),
\(a_2=a_3=e_{16}\).
On the admitted pair
\((e_4,e_5)\), the raw output is
\(e_0\), while translation changes
the output to \(e_{16}\).
Reversal of an arm pair meanwhile gives
the unremovable anti-automorphism
obstruction:
\begin{equation}
 e_4e_5=e_0,\qquad
 (Ue_4)(Ue_5)=e_5e_6=e_{16}
 \ne U(e_4e_5),\qquad
 U(e_1e_2)=e_{16}\ne e_2e_1=-e_{16}.
 \label{der:clock:transport:raw-counterexample}
\end{equation}
For each admitted distinct ordered rim
pair, one tick changes \(c\) to
\(c+2\bmod4\), interchanges \(a_c\)
and \(a_{c+2}\), and preserves
\(\sigma(d)\). Two ticks return
the output label. All diagonal
squares, forbidden rim pairs, arm
products, anchor products and
zero arm--rim pairs are unchanged
after two ticks. By bilinearity
\(U^{2m}\) is multiplicative.
Every odd power is the composition
of such a multiplicative even power
with the nonmultiplicative \(U\).
All \(96\) admitted distinct
ordered rim pairs fail, and the
other \(289-96=193\) ordered
basis pairs do not:
\begin{equation}
 \#\{(i,j):
  \mu(Ue_i,Ue_j)\ne U\mu(e_i,e_j)\}
 =4(24)=96,\quad
 \#\{\text{unchanged}\}=193 .
 \label{der:clock:transport:96-count}
\end{equation}
The odd anti-automorphism case is
also impossible because all
powers of \(U\) fix every arm
and the noncommuting ordered
arm product above.

\paragraph{Two equivalent transported multiplication laws.}
We prove \hyperref[thm:clock:transport:two-tensors]{the
bilinear transport theorem}.
For arbitrary integers \(n\),
the transported law has the
specified bracketing
\(\mu_n(x,y)=U^n\mu(U^{-n}x,U^{-n}y)\).
Since \(U^2\) is an automorphism
of the original \(\mu\),
\begin{equation}
 \mu_{n+2}=\mu_n,\qquad
 U\mu_n(x,y)=\mu_{n+1}(Ux,Uy),\qquad
 \mu_{-1}=\mu_1 .
 \label{der:clock:transport:period}
\end{equation}
The equality \(\mu_{-1}=\mu_1\)
follows because their integer
indices differ by two.
In particular,
\(\mu_1(e_{4+r},e_{4+s})\)
uses input addresses \(r-1,s-1\);
their channel is \(c-2=c+2\bmod4\).
Thus \(\mu_1\) has the opposite
anchor label from \(\mu_0\)
at every distinct admitted
rim pair. Writing
\(p_-=(e_0-e_{16})/2\) gives
\begin{equation}
\begin{gathered}
\delta(e_{4+r},e_{4+s})
 =\sigma(d)(a_{c+2}-a_c)
 =-2\sigma(d)(-1)^{\lfloor c/2\rfloor}p_-
 \quad (1\le\Delta(r,s)\le4,\ r\ne s);
 \qquad
 \\
\delta(e_i,e_j)=0_V
 \quad\text{otherwise}.
\end{gathered}
\label{der:clock:transport:delta}
\end{equation}
The first formula takes both signs
and is never zero for an admitted
distinct pair; hence the real image
of the defect is exactly the one-dimensional
line spanned by \(p_-\), not the
whole anchor plane. Define clock
pullback on a bilinear tensor by
\((\mathscr T\nu)(x,y)
=U^{-1}\nu(Ux,Uy)\).
The period-two identity gives
\(\mathscr T\mu_0=\mu_1\) and
\(\mathscr T\mu_1=\mu_0\), so
\begin{equation}
 \mathscr T\frac{\mu_0+\mu_1}{2}
 =\frac{\mu_0+\mu_1}{2},\qquad
 \mathscr T\frac{\mu_0-\mu_1}{2}
 =-\frac{\mu_0-\mu_1}{2}.
 \label{der:clock:transport:evenodd}
\end{equation}
This is a \emph{linear splitting
of bilinear maps}, not an
independent associativity or
physics result.

\paragraph{Nested defects and associators.}
We prove \hyperref[thm:clock:transport:associator]{the
variation census}. Because
\(\delta\) is zero whenever an
input lies in the anchor plane,
while \(\operatorname{im}\delta
=\mathbb Rp_-\subset C_{\rm anc}\),
bilinearity immediately gives
\begin{equation}
 \delta(\delta(x,y),z)=
 \delta(x,\delta(y,z))=0_V
 \quad\text{for every }x,y,z\in V_{17}.
 \label{der:clock:transport:double-insert}
\end{equation}
On nonanchor basis vectors \(v\),
\(p_-v=vp_-=0_V\), since the unit
\(e_0\) and the anchor \(e_{16}\)
have the same action there.
On the anchor line,
\(e_0p_-=p_-\) whereas
\(e_{16}p_-=-p_-\).
Let \(a,b\) be a distinct
admitted rim basis pair,
and let \(\delta_{ab}=\delta(a,b)\).
The two outer placements of
\(e_{16}\) then give
\begin{equation}
 \begin{aligned}
 \bigl(\operatorname{As}_{\mu_1}
    -\operatorname{As}_{\mu_0}\bigr)
 (e_{16},a,b)&=(I-L_{e_{16}})\delta_{ab}
                 =2\delta_{ab},\\
 \bigl(\operatorname{As}_{\mu_1}
    -\operatorname{As}_{\mu_0}\bigr)
 (a,b,e_{16})&=(L_{e_{16}}-I)\delta_{ab}
                 =-2\delta_{ab}.
 \end{aligned}
 \label{der:clock:transport:assoc-outer}
\end{equation}
All other basis triple types
give zero variation: a middle
anchor \(e_{16}\) produces
equal terms; \(e_0\) produces
the identity in both brackets;
a third nonanchor element
annihilates the inserted
\(p_-\) defect; and a pair
without admitted distinct
rim factors has zero defect.
There are two disjoint outer
positions for each of the
\(96\) ordered admitted rim pairs:
\begin{equation}
 \#\{\text{nonzero associator-variation
 basis triples}\}=2\cdot96=192,\qquad
 \bigl(\operatorname{As}_{\mu_1}
      -\operatorname{As}_{\mu_0}\bigr)
 \in\{0_V,\pm4p_-\}.
 \label{der:clock:transport:assoc-census}
\end{equation}
These are \emph{raw-transport
variation} counts, not a
trilinear rank or an count
of nonassociativity itself.

\paragraph{A quotient can hide the defect but cannot eliminate it.}
We prove \hyperref[thm:clock:transport:ideal]{the
ideal assertion}. The
idempotents satisfy
\(p_\pm^2=p_\pm\) and
\(p_+p_-=0_V\). Direct
basis multiplication shows
\begin{equation}
 p_-e_0=e_0p_-=p_-,\quad
 p_-e_{16}=e_{16}p_-=-p_-,\quad
 p_-e_j=e_jp_-=0_V\quad(1\le j\le15).
 \label{der:clock:transport:ideal}
\end{equation}
Therefore \(I_-=\mathbb Rp_-\)
is a two-sided ideal, and
\(UI_-=I_-\) because \(U\)
fixes the anchor plane. Denote
quotient cosets by bars.
For every \(x,y\) the defect
\(\mu(Ux,Uy)-U\mu(x,y)\)
belongs to \(I_-\), so the
induced clock is a genuine
algebra automorphism:
\begin{equation}
 \overline{\mu(Ux,Uy)}
 =\overline{U\mu(x,y)},\qquad
 \bar\mu(\bar U\bar x,\bar U\bar y)
 =\bar U\bar\mu(\bar x,\bar y),\qquad
 \dim(V_{17}/I_-)=16 .
 \label{der:clock:transport:quotient}
\end{equation}
In the quotient
\(\bar e_0=\bar e_{16}\).
That identity is \emph{false in
the full algebra}; consequently
the quotient does not determine
multiplicativity of the
original one-tick map.

\subsection*{Derivations: the exact twelve-cycle spectrum}

\paragraph{Permutation matrix and source carrier.}
We prove \hyperref[thm:clock:spectrum:cyclic]{the
cyclic-clock theorem}. Number coefficient
rows and columns by \(r,s=0,\ldots,11\).
The definition
\(Ue_{4+s}=e_{4+[s+1]_{12}}\)
produces a matrix with a single
unit entry per row and column:
\begin{equation}
 U_{rs}=\begin{cases}1&r=[s+1]_{12},\\
                       0&\text{otherwise},\end{cases}
 \qquad U^{\mathsf T}U=I_R,\quad
 U^{12}=I_R,\quad
 \det_RU=(-1)^{12-1}=-1 .
 \label{der:clock:spectrum:cycle}
\end{equation}
Its orbit through \(e_4\) consists
of twelve linearly independent
basis elements \(e_4,\ldots,e_{15}\).
If \(f(U)=0\) for a nonzero
polynomial \(f\) of degree at most
eleven, then \(f(U)e_4=0\)
would give a nontrivial linear
relation among this basis orbit.
Thus the minimal polynomial has
degree at least twelve, and
\(U^{12}=I\) gives degree at most
twelve. Cayley--Hamilton and the
equality of the degrees of
characteristic and minimal
polynomials now imply
\begin{equation}
 m_{U|R}(z)=\chi_{U|R}(z)=z^{12}-1,
 \qquad \chi_{U|V_{17}}(z)
 =(z-1)^5(z^{12}-1),\quad
 m_{U|V_{17}}(z)=z^{12}-1 .
 \label{der:clock:spectrum:polynomials}
\end{equation}
The five extra fixed basis vectors
are \(e_0,e_1,e_2,e_3,e_{16}\).
They do not create additional
independent clock phase modes.

\paragraph{Complete Fourier diagonalization.}
We prove \hyperref[thm:clock:spectrum:fourier]{the
Fourier theorem}. Define
\(\zeta=e^{2\pi i/12}\) and
\(\psi_k=12^{-1/2}\sum_{r=0}^{11}
\zeta^{-kr}e_{4+r}\). Changing
the address index \(s=r+1\)
after applying \(U\) gives
\begin{equation}
 U\psi_k
 =12^{-1/2}\sum_{s=0}^{11}
 \zeta^{-k(s-1)}e_{4+s}
 =\zeta^k\psi_k\qquad(0\le k<12).
 \label{der:clock:spectrum:eigenvectors}
\end{equation}
The Hermitian coefficient
inner product complexifies
the original real orthonormal
rim basis. It therefore gives
the finite geometric-sum identity
\begin{equation}
 \langle\psi_j,\psi_k\rangle
 =\frac1{12}\sum_{r=0}^{11}
    \zeta^{(j-k)r}
 =\begin{cases}1&j\equiv k\bmod12,\\
                0&j\not\equiv k\bmod12.
   \end{cases}
 \label{der:clock:spectrum:orthogonal}
\end{equation}
Grouping the twelve distinct roots
by their exact multiplicative orders,
which must divide twelve, yields
the explicit monic factorization
\begin{equation}
 \begin{aligned}
 z^{12}-1
 &=(z-1)(z+1)(z^2+z+1)
 (z^2+1)(z^2-z+1)(z^4-z^2+1)\\
 &=\varphi_1(z)\varphi_2(z)
 \varphi_3(z)\varphi_4(z)
 \varphi_6(z)\varphi_{12}(z).
 \end{aligned}
 \label{der:clock:spectrum:cyclotomic}
\end{equation}
All factors have disjoint root
sets and their degrees sum
to twelve; direct polynomial
multiplication gives the same
identity without appeal to a
physical spectral assumption.

\paragraph{Real invariant planes and the two real lines.}
We prove \hyperref[thm:clock:spectrum:real]{the
real-block theorem}.
The complex spectral
projector onto the simple
eigenvalue \(\zeta^k\) is
\begin{equation}
 P_k=\frac1{12}\sum_{j=0}^{11}
 \zeta^{-kj}U^j,\quad
 P_k\psi_\ell=\delta_{k\ell}\psi_\ell,\quad
 \sum_{k=0}^{11}P_k=I,\quad
 Q_k=P_k+P_{12-k}\quad(1\le k\le5).
 \label{der:clock:spectrum:projectors}
\end{equation}
Since complex conjugation sends
\(\psi_k\) to \(\psi_{12-k}\),
each \(Q_k\) is a real
symmetric rank-two projector.
The remaining real
eigenlines correspond to
\(k=0,6\). On the range
of \(Q_k\), let
\(\theta_k=k\pi/6\) and
define the real operator
\(J_k=(U-U^{-1})/(2\sin\theta_k)\).
Each eigenvalue on this plane
is \(e^{\pm i\theta_k}\);
thus
\begin{equation}
 J_k^2=-I_{R_k},\quad
 J_k^{\mathsf T}=-J_k,\quad
 U|_{R_k}
 =\cos\theta_k I_{R_k}
 +\sin\theta_k J_k,\quad
 R=R_0\oplus R_6\oplus
 \bigoplus_{k=1}^{5}R_k .
 \label{der:clock:spectrum:real-blocks}
\end{equation}
The coefficient construction
has dimension \(1+1+2\cdot5=12\).
The sign of each \(J_k\) is
fixed relative to the chosen
positive angle and the
original shift \(U\), not a
separately given physical
rotation axis.

\paragraph{The derived divisor census.}
We prove \hyperref[thm:clock:spectrum:totient]{the
primitive-order statement}.
The eigenvalue
\(\zeta^k\) has exact
multiplicative order
\(d=12/\gcd(k,12)\), with
\(\gcd(0,12)=12\).
The corresponding sets of
indices are
\begin{equation}
 \begin{array}{c|c|c}
 d&\{k: \operatorname{ord}(\zeta^k)=d\}
 &\#\{k\}\\ \hline
 1&\{0\}&1\\
 2&\{6\}&1\\
 3&\{4,8\}&2\\
 4&\{3,9\}&2\\
 6&\{2,10\}&2\\
 12&\{1,5,7,11\}&4
 \end{array}
 \label{der:clock:spectrum:orders}
\end{equation}
The real exact-order carrier
\(\Phi_d=\ker\varphi_d(U)\)
is spanned by the associated
real eigenline or conjugate-pair
planes. Distinct exact orders
are mutually orthogonal and
exhaust the full coefficient rim.
The size of the primitive
residue set modulo \(d\) is,
by the definition of Euler's
totient, \(\varphi(d)\). Hence
\begin{equation}
 \dim_{\mathbb R}\Phi_d=\varphi(d)
 \quad(d\mid12),\qquad
 \sum_{d\mid12}\dim_{\mathbb R}\Phi_d
 =1+1+2+2+2+4=12.
 \label{der:clock:spectrum:sumtotient}
\end{equation}
This establishes a direct
and exact \emph{instance}
of the classical
divisor-sum identity inside
the clock. It does not by
itself prove the general
identity for every integer
or infer a prime-distribution
formula.

\subsection*{Derivations: reduced logarithm and Cayley transform}

\paragraph{A real reduced logarithm.}
We prove \hyperref[thm:clock:log:reduced]{the
logarithm and obstruction}.
The original rim shift has
two real eigenlines and five
real invariant rotation planes
\(R_k\), \(k=1,\ldots,5\).
On each plane, \(\theta_k=k\pi/6\)
belongs to \((0,\pi)\) and
\(J_k^2=-I\), \(J_k^{\mathsf T}=-J_k\).
Separating even and odd terms
in the absolutely convergent
exponential series gives
\begin{equation}
 \exp(\theta_kJ_k)
 =\sum_{n\ge0}\frac{(-1)^n\theta_k^{2n}}{(2n)!}I
 +\sum_{n\ge0}\frac{(-1)^n\theta_k^{2n+1}}{(2n+1)!}J_k
 =\cos\theta_k I+\sin\theta_k J_k
 =U|_{R_k}.
 \label{der:clock:log:exponential}
\end{equation}
Their orthogonal sum is a real
skew-adjoint logarithm on
\(R_{10}\). On the \emph{entire}
rim, however, \(U\) is one
twelve-cycle with negative
determinant. For every real
square matrix \(B\), the
standard determinant identity
for an exponential gives
\begin{equation}
 \det(\exp B)=\exp(\operatorname{tr}B)>0,
 \quad \det(U|_R)=-1,\quad
 \det(U|_{V_{17}})=-1 .
 \label{der:clock:log:det-obstruction}
\end{equation}
Thus no real logarithm exists
on the complete rim or
on the full algebra carrier.
There is no contradiction
with the ten-dimensional
real logarithm: the remaining
negative eigenline caused
the determinant obstruction.
Further branch choices exist
on the same ten-space:
\begin{equation}
 A_{\log,\mathbf m}
 =\bigoplus_{k=1}^{5}
 (\theta_k+2\pi m_k)J_k,\quad
 \mathbf m\in\mathbb Z^5,\qquad
 \exp(A_{\log,\mathbf m})=U|_{R_{10}} .
 \label{der:clock:log:branches}
\end{equation}
Hence no unique physical
infinitesimal generator follows
from the raw cyclic action.

\paragraph{Cayley without a logarithmic branch.}
We prove \hyperref[thm:clock:log:cayley]{the
Cayley theorem}. On \(R_{10}\)
the operator \(U|_{R_{10}}+I_{R_{10}}\) is invertible
because the eigenvalues are \(e^{\pm i\theta_k}\) with \(0<\theta_k<\pi\),
so none equals \(-1\). In this paragraph \(U\) and \(I\) denote the restrictions to \(R_{10}\).
Let \(A_{\rm Cay}=2(U-I)(U+I)^{-1}\).
Rational functions of \(U\)
commute with each other,
so direct multiplication yields
\begin{equation}
 I-\frac12A_{\rm Cay}
 =2(U+I)^{-1},\quad
 I+\frac12A_{\rm Cay}
 =2U(U+I)^{-1},\quad
 (I-A_{\rm Cay}/2)^{-1}
 (I+A_{\rm Cay}/2)=U .
 \label{der:clock:log:cayley-identity}
\end{equation}
Since \(U^{\mathsf T}=U^{-1}\),
transposition gives
\(A_{\rm Cay}^{\mathsf T}=-A_{\rm Cay}\).
The square is a rational
function of the symmetric
combination \(U+U^{-1}\):
\begin{equation}
 -A_{\rm Cay}^2
 =4(2I-U-U^{-1})
 (2I+U+U^{-1})^{-1},\qquad
 A_{\rm Cay}|_{R_k}
 =2\tan(\theta_k/2)J_k .
 \label{der:clock:log:cayley-modulus}
\end{equation}
The inverse in this formula
is taken \emph{only} on the
ten-dimensional reduced carrier.
With \(\theta_k=k\pi/6\),
the usual exact half-angle
trigonometric identities give
\begin{equation}
 \left(2\tan\frac{k\pi}{12}\right)_{k=1}^{5}
 =\left(4-2\sqrt3,\ \frac2{\sqrt3},
  \ 2,\ 2\sqrt3,\ 4+2\sqrt3\right).
 \label{der:clock:log:singular-values}
\end{equation}
Since each \(J_k\) is
orthogonal and skew-adjoint
on its real two-plane,
each positive value occurs
twice in the singular spectrum.
The logarithm instead has
the values \(\theta_k\);
the two spectra are not equal.

\paragraph{Exact determinant and trace.}
We prove \hyperref[thm:clock:log:invariants]{the
three invariants}.
The characteristic polynomial
on \(R_{10}\) is the product
of its five quadratic
rotation factors:
\begin{equation}
 \chi_{U|R_{10}}(z)
 =\frac{z^{12}-1}{(z-1)(z+1)}
 =1+z^2+z^4+z^6+z^8+z^{10},
 \quad
 \det(I+U|_{R_{10}})
 =\chi_{U|R_{10}}(-1)=6 .
 \label{der:clock:log:char-eval}
\end{equation}
The last equality holds without
an extra sign because
\(\dim R_{10}=10\) is even.
A real plane with
\(A=tJ\), \(J^2=-I\),
has determinant \(t^2\).
Pairing complementary
half-angle values gives
\begin{equation}
 (4-2\sqrt3)(4+2\sqrt3)=4,\quad
 (2/\sqrt3)(2\sqrt3)=4,\quad
 \det A_{\rm Cay}
 =\left(4\cdot4\cdot2\right)^2=1024 .
 \label{der:clock:log:cayley-det}
\end{equation}
The positive square root of
\(-A_{\log}^2\) has eigenvalue
\(\theta_k>0\) twice in each
two-plane. Their sum is
\begin{equation}
 \operatorname{tr}H_{\log}
 =2\sum_{k=1}^{5}\theta_k
 =\frac{\pi}{3}(1+2+3+4+5)=5\pi .
 \label{der:clock:log:log-trace}
\end{equation}
These are finite
exact identities; they
have no stated physical
units or experimentally
identified parameters.

\paragraph{The selected polar factors.}
We prove \hyperref[thm:clock:log:polar]{the
reduced polar identity}.
Each \(J_k\) is orthogonal,
so \(-(\theta_kJ_k)^2
=\theta_k^2I\).
With positive \(\theta_k\),
the unique positive square
root and its inverse are
\(\theta_k I\) and
\(\theta_k^{-1}I\).
Consequently,
\begin{equation}
 H_{\log}
 =\bigoplus_{k=1}^{5}\theta_kI_{R_k}>0,\qquad
 J_{\log}
 =A_{\log}H_{\log}^{-1}
 =\bigoplus_{k=1}^{5}J_k,\quad
 J_{\log}^2=-I,\quad
 A_{\log}=J_{\log}H_{\log}=H_{\log}J_{\log}.
 \label{der:clock:log:polar-block}
\end{equation}
The construction uses a
coefficient Euclidean form
to define adjoints and
positive roots, plus
a declared branch of the
matrix logarithm. It is
not a raw product
or a dynamical law.

\subsection*{Derivations: all clock powers and their integer lattices}

\paragraph{Cyclic cosets and fixed coefficients.}
We prove \hyperref[thm:clock:powers:gcd]{the
full integer-power census}.
The action \(U^n\) sends
address \(r\) to \([r+n]_{12}\).
Its orbit consists of the
residue coset \(r+\langle n\rangle\).
With \(g=\gcd(n,12)\), the
least positive \(m\) with
\(mn\equiv0\pmod{12}\)
is \(12/g\), so
\begin{equation}
 \operatorname{Orb}_{U^n}(r)
 =\{[r+jn]_{12}:
  0\le j<12/g\},\quad
 |\operatorname{Orb}_{U^n}(r)|=12/g,\quad
 \#\operatorname{Orb}_{U^n}=g .
 \label{der:clock:powers:cycles}
\end{equation}
A real coefficient vector
is fixed precisely when its
values are constant on each
orbit. The \(g\) disjoint
orbit sums form a basis
for the fixed space.
Rank-nullity then gives
\begin{equation}
 \begin{array}{c|rrrrrrr}
 n&1&2&3&4&6&9&12\\ \hline
 \operatorname{ord}U^n&12&6&4&3&2&4&1\\
 \dim\ker(I-U^n)&1&2&3&4&6&3&12\\
 \operatorname{rank}(I-U^n)&11&10&9&8&6&9&0
 \end{array}.
 \label{der:clock:powers:ranks}
\end{equation}
The \(U^{12}=I_R\)
equality is a complete
internal phase return,
without a corresponding
return theorem for an
external history carrier.

\paragraph{Three operator actions and their equalizers.}
We prove \hyperref[thm:clock:powers:coincidence]{the
three-action theorem}.
For a rim coefficient vector
\(x\), the identities
\(Ix=Ux\), \(Ix=U^6x\)
and \(Ux=U^6x\) are
equivalent to membership in
the kernels of \(I-U\),
\(I-U^6\) and
\(I-U^5\) respectively.
The last equivalence follows
after applying the invertible
\(U^{-1}\):
\begin{equation}
 \ker(I-U)=\ker B_1,\quad
 \ker(I-U^6)=\ker B_6,\quad
 \ker(U-U^6)=\ker(I-U^5),\quad
 (\dim)= (1,6,1) .
 \label{der:clock:powers:equalizers}
\end{equation}
Since the first coincidence
space is uniform, it is
contained in each of
the others. The result
identifies where actions
are indistinguishable,
not an action-selection
rule.

\paragraph{The difference cocycle and idempotence test.}
We prove \hyperref[thm:clock:powers:difference]{the
difference identities}.
Every power of the
same \(U\) commutes, so
\begin{equation}
 \begin{aligned}
 B_{a+b}
 &=I-U^{a+b}
  =(I-U^a)+U^a(I-U^b),\\
 B_6&=(I-U^3)(I+U^3),\\
 B_9&=I-U^9
     =-U^9(I-U^3),\qquad
 B_{12}=I-U^{12}=0 .
 \end{aligned}
 \label{der:clock:powers:composition}
\end{equation}
For \(H=U^6\),
\(H^2=I_R\) and
\(H^{\mathsf T}=H\).
Therefore \(P_-=(I-H)/2\)
is an orthogonal projector
of rank six. By contrast,
put \(Q=(I-U)/2\).
Its idempotence defect is
\begin{equation}
 P_-^2=P_-,\quad
 \operatorname{rank}P_-=6,\qquad
 Q^2-Q=\frac{U^2-I_R}{4}\ne0 .
 \label{der:clock:powers:projector}
\end{equation}
For example \(U^2e_4=e_6\ne e_4\).
Hence a difference of two
candidate clock actions
need not be a projection.

\paragraph{Common fixed vectors.}
We prove \hyperref[thm:clock:powers:intersection]{the
kernel intersection theorem}.
If a vector is fixed by
both \(U^a\) and \(U^b\),
it is fixed by their
positive and negative powers
and by every product of them.
The subgroup of the
cyclic order-twelve
permutation group generated
by \(U^a,U^b\) is
generated by \(U^g\),
where \(g=\gcd(a,b,12)\)
by integer B\'ezout relations.
Conversely \(U^g\)
generates both \(U^a\)
and \(U^b\):
\begin{equation}
 \langle U^a,U^b\rangle
 =\langle U^{\gcd(a,b,12)}\rangle,
 \quad
 \ker B_a\cap\ker B_b
 =\ker B_g,\quad
 \dim\ker B_g=g .
 \label{der:clock:powers:intersection}
\end{equation}
With \(a=3,b=4\),
the gcd is one and
the common fixed vector
space is the uniform line.

\paragraph{Integral Smith form of cycle differences.}
We prove \hyperref[thm:clock:powers:smith]{the
integer-normal-form theorem}.
Reorder the coefficient basis
by the \(g\) disjoint
cycles of \(U^n\).
The integer matrix
\(B_n=I-U^n\) becomes
block diagonal, one
block \(I-P_\ell\) for
each cycle of length
\(\ell=12/g\).
For a single cycle
the integer basis vectors
\(v_0,\ldots,v_{\ell-1}\)
satisfy
\[
 (I-P_\ell)v_j=v_j-v_{j+1}
 \quad(j\bmod\ell).
\]
The first \(\ell-1\)
columns are
integer-independent;
their image is the complete
integer zero-coordinate-sum
lattice: for any integer
vector \(w\) with
\(\sum_iw_i=0\), successive
partial sums give
\(w=\sum_{j=0}^{\ell-2}
t_j(v_j-v_{j+1})\) with
integral \(t_j\).
The sum of all \(\ell\)
columns is zero.
Using integral row sums
and elementary column
eliminations therefore gives
unimodular equivalence
\begin{equation}
 I-P_\ell
 \ \underset{\mathrm{GL}_\ell(\mathbb Z)}
 {\sim}\
 \operatorname{diag}
 (\underbrace{1,\ldots,1}_{\ell-1},0),
 \qquad
 \operatorname{coker}_{\mathbb Z}(I-P_\ell)
 \cong\mathbb Z .
 \label{der:clock:powers:smith-block}
\end{equation}
In particular no torsion
quotient occurs, since
the zero-sum lattice is
saturated in \(\mathbb Z^\ell\).
Taking the block direct sum
over \(g\) cycles gives
\begin{equation}
 \operatorname{SNF}_{\mathbb Z}(I-U^n)
 =\operatorname{diag}(1^{\,12-g},0^{\,g}),\quad
 \ker_{\mathbb Z}(I-U^n)\cong\mathbb Z^g,\quad
 \operatorname{coker}_{\mathbb Z}(I-U^n)
 \cong\mathbb Z^g .
 \label{der:clock:powers:smith-full}
\end{equation}
This is an exact and
unit-invariant consequence
of the \emph{address-clock
incidence map}. It is not
a claim that arbitrary
boundary matrices or
topological homology
of an unbuilt cell
complex have this Smith form.

\subsection*{Derivations: three real spectral slices}

\paragraph{Four-column root-fibre vectors.}
We prove \hyperref[thm:clock:slices:three]{the
complete three-slice theorem}.
For \(u\in\{0,1,2\}\),
define the four real
rim coefficient vectors
\begin{equation}
 \begin{aligned}
 a_u&=\sum_{m=0}^{3}e_{4+u+3m},&
 b_u&=\sum_{m=0}^{3}(-1)^me_{4+u+3m},\\
 x_u&=e_{4+u}-e_{10+u},&
 y_u&=e_{7+u}-e_{13+u},\\
 \|a_u\|^2&=\|b_u\|^2=4,&
 \|x_u\|^2&=\|y_u\|^2=2 .
 \end{aligned}
 \label{der:clock:slices:root-vectors}
\end{equation}
For a fixed \(u\), these four
vectors are pairwise orthogonal:
each is a distinct Fourier
coefficient character of
the four-cycle along
the address support
\(u,u+3,u+6,u+9\).
Different \(u\)-fibres
have disjoint supports.
Consequently all
twelve listed vectors
are nonzero, mutually
orthogonal and span \(R\).
The quarter shift \(J_4=U^3\)
acts directly on the basis:
\begin{equation}
 J_4a_u=a_u,\quad
 J_4b_u=-b_u,\quad
 J_4x_u=y_u,\quad
 J_4y_u=-x_u,\quad
 J_4^4=I_R .
 \label{der:clock:slices:action}
\end{equation}
The three \(a_u\) give
a \(+1\) eigenspace of
dimension three; the
three \(b_u\) give a
\(-1\) eigenspace of
dimension three; and
the six \(x_u,y_u\)
give three genuine real
two-dimensional
quarter-rotation planes.
The polynomial operators
that select these three
distinct behaviours are
\begin{equation}
 \begin{aligned}
 P_{\mathcal S+}
  &=\tfrac14(I+J_4+J_4^2+J_4^3),\\
 P_{\mathcal S-}
  &=\tfrac14(I-J_4+J_4^2-J_4^3),\\
 P_{\rm osc}
  &=\tfrac12(I-J_4^2),\\
 P_{\mathcal S+}+P_{\mathcal S-}+P_{\rm osc}
  &=I_R,\quad
 P_\alpha P_\beta=\delta_{\alpha\beta}P_\alpha,\quad
 (\operatorname{rank}P_\alpha)=(3,3,6).
 \end{aligned}
 \label{der:clock:slices:projectors}
\end{equation}
Their idempotence,
mutual orthogonality
and completeness follow
by evaluating them on
the explicit complete
basis above; no
physical state space is
silently factored out.

\paragraph{Antipodal half-cycle and its quarter action.}
We prove \hyperref[thm:clock:slices:half]{the
half-period theorem}.
The operator \(H=U^6\)
exchanges coefficient
basis elements in
the six antipodal pairs
\((r,r+6)\).
Their unnormalized symmetric
and antisymmetric combinations
give respectively
six independent \(+1\)
and six independent \(-1\)
vectors, with the
orthogonal projectors
\begin{equation}
 P_{N+}=\tfrac12(I+U^6),\quad
 P_{N-}=\tfrac12(I-U^6),\quad
 \dim N_+=\dim N_-=6,\quad
 J_4^2=U^6=H .
 \label{der:clock:slices:antipodal}
\end{equation}
The quarter action
on each \(x_u,y_u\)
has the exact sequence
\begin{equation}
 x_u\overset{J_4}{\longmapsto}y_u
 \overset{J_4}{\longmapsto}-x_u
 \overset{J_4}{\longmapsto}-y_u
 \overset{J_4}{\longmapsto}x_u,
 \quad N_-=\operatorname{span}_{\mathbb R}
 \{x_u,y_u:u=0,1,2\}
 =\mathcal S^{\rm clk}_{\rm osc}.
 \label{der:clock:slices:oscillating}
\end{equation}
On \(a_u,b_u\),
the half-cycle \(J_4^2\)
acts as \(+I\);
on \(x_u,y_u\), it
acts as \(-I\).
Thus \(N_+=\mathcal S^{\rm clk}_+\oplus
\mathcal S^{\rm clk}_-\), while
\(N_-=\mathcal S^{\rm clk}_{\rm osc}\).
Three oscillating
two-planes do not give
three independent
time coordinates or
by themselves
canonical quantum
commutation relations.

\paragraph{Cyclotomic orders of the three slices.}
We prove \hyperref[thm:clock:slices:cyclotomic]{the
primitive-order matching}.
The Fourier eigenvector
\(\psi_k\) has
\(J_4\)-eigenvalue
\((\zeta^k)^3=i^k\).
Therefore the \(+1\)
quarter eigenspace is
indexed by \(k\equiv0\bmod4\),
the \(-1\) quarter
eigenspace by
\(k\equiv2\bmod4\),
and the remaining
odd indices have
\(J_4^2\)-eigenvalue
\(-1\). Explicitly,
\begin{equation}
 \begin{aligned}
 \mathcal S^{\rm clk}_+ &:k\in\{0,4,8\}
                  =\Phi_1\oplus\Phi_3,\quad\dim=1+2,\\
 \mathcal S^{\rm clk}_- &:k\in\{2,6,10\}
                  =\Phi_2\oplus\Phi_6,\quad\dim=1+2,\\
 \mathcal S^{\rm clk}_{\rm osc}&:k\in\{1,3,5,7,9,11\}
                  =\Phi_4\oplus\Phi_{12},\quad\dim=2+4.
 \end{aligned}
 \label{der:clock:slices:indices}
\end{equation}
Here the equality with
\(\Phi_d\) means equality
of their corresponding
real invariant
coefficient spaces,
not of their displayed
complex eigenvector
index sets.

\paragraph{The separate diagonal coefficient average.}
We prove \hyperref[thm:clock:slices:diagonal]{the
diagonal-rank theorem}.
Put
\(d_t=\sum_{a=0}^{2}e_{4+t+4a}\)
for \(t=0,1,2,3\);
these have pairwise
disjoint supports.
The projector
\(\Pi_3=(I+U^4+U^8)/3\)
averages the three
coefficients within
each such support.
Its image has the
following four
pairwise orthogonal
nonzero basis vectors:
\begin{equation}
 \begin{aligned}
 v_{\rm const}&=d_0+d_1+d_2+d_3,\quad&
 v_{\rm alt}&=d_0-d_1+d_2-d_3,\\
 z_0&=d_0-d_2,&z_1&=d_1-d_3,\\
 J_4v_{\rm const}&=v_{\rm const},&
 J_4v_{\rm alt}&=-v_{\rm alt},\\
 J_4z_0&=-z_1,&J_4z_1&=z_0 .
 \end{aligned}
 \label{der:clock:slices:diag-basis}
\end{equation}
The squared norms are
\(12,12,6,6\).
Hence the diagonal
sum carrier has one
vector in \(\mathcal S^{\rm clk}_+\),
one in \(\mathcal S^{\rm clk}_-\),
and a two-plane in
\(\mathcal S^{\rm clk}_{\rm osc}\).
Since \(\Pi_3\)
is a polynomial in \(U\),
it commutes with
each of the three
slice projectors.
Subtracting its
intersection dimensions
from the full \(3,3,6\)
dimensions gives
\begin{equation}
 \begin{array}{c|rrr|r}
  &\mathcal S^{\rm clk}_+&\mathcal S^{\rm clk}_-&
  \mathcal S^{\rm clk}_{\rm osc}&\text{total}\\\hline
 \operatorname{im}\Pi_3&1&1&2&4\\
 \ker\Pi_3&2&2&4&8\\\hline
 R&3&3&6&12
 \end{array}.
 \label{der:clock:slices:intersections}
\end{equation}
No rank-eight
coefficient complement
is identified with
the separate
eight-dimensional
Lie algebra of
other constructions.

\paragraph{Parity contrasts on the same rim.}
We prove \hyperref[thm:clock:slices:parity]{the
independent partition}.
Let \(P_e,P_o\) be the
coordinate projections
onto even and odd
addresses \(r\), not
onto even algebra
basis indices.
Set
\(v_e=\sum_{r\ \mathrm{even}}e_{4+r}\),
\(v_o=\sum_{r\ \mathrm{odd}}e_{4+r}\);
then \(\|v_e\|^2
=\|v_o\|^2=6\).
The operators
\begin{equation}
 K_e=P_e-\frac{v_ev_e^{\mathsf T}}6,\quad
 K_o=P_o-\frac{v_ov_o^{\mathsf T}}6,\quad
 K_0=\frac{v_ev_e^{\mathsf T}
             +v_ov_o^{\mathsf T}}6,\quad
 K_e+K_o+K_0=I_R
 \label{der:clock:slices:parity-projections}
\end{equation}
are mutually orthogonal
idempotents. Their
images are respectively
the even zero-sum
contrast space
(dim five), odd
zero-sum contrast space
(dim five), and the
two-dimensional space
of separate parity
constants. The
successor shift
interchanges even
and odd supports
as well as their
constant vectors:
\begin{equation}
 UK_eU^{-1}=K_o,\quad
 UK_oU^{-1}=K_e,\quad
 UK_0U^{-1}=K_0,\quad
 (\operatorname{rank}K_e,\operatorname{rank}K_o,
 \operatorname{rank}K_0)=(5,5,2).
 \label{der:clock:slices:parity-covariance}
\end{equation}
Both partitions preserve
all twelve coefficient
degrees of freedom,
but their operators
and carrier meanings
are not interchangeable.

\subsection*{Derivations: complex carrier and three two-dimensional modes}

\paragraph{Paired basis and symplectic compatibility.}
We prove \hyperref[thm:clock:complex:kahler]{the complex theorem}.
For \(u=0,1,2\) define the normalized
coefficient vectors
\begin{equation}
 f_u=\frac{e_{4+u}-e_{10+u}}{\sqrt2},\quad
 f_{u+3}=\frac{e_{7+u}-e_{13+u}}{\sqrt2},\quad
 U^3f_u=f_{u+3},\quad
 U^3f_{u+3}=-f_u.
 \label{der:clock:complex:basis}
\end{equation}
They have disjoint supports between
different \(u\) and mutually
orthogonal signed antipodal
components within each pair;
the six vectors are an orthonormal
basis of \(N_-=\ker(U^6+I_R)\).
On the ordered basis
\((f_0,f_1,f_2,f_3,f_4,f_5)\),
\(J=U^3|_{N_-}\) has matrix
\(\begin{psmallmatrix}0&-I_3\\
I_3&0\end{psmallmatrix}\).
It follows that \(J^{\mathsf T}=-J\),
\(J^2=-I_6\), and \(J^{\mathsf T}J=I_6\).
For the original coefficient form,
\begin{equation}
 \begin{aligned}
 \omega(y,x)&=g(Jy,x)
             =-g(Jx,y)=-\omega(x,y),\\
 \omega(x,Jx)&=g(Jx,Jx)=g(x,x)>0
                       \quad(x\ne0),\\
 h(Jx,y)&=-i\,h(x,y),\qquad
 h(x,Jy)=i\,h(x,y),\qquad
 h(x,x)=g(x,x)>0 .
 \end{aligned}
 \label{der:clock:complex:form}
\end{equation}
Thus \(\omega\) is
nondegenerate, \(J\)
defines complex scalar
multiplication, and \(h\)
is positive Hermitian.
This is a finite-dimensional
compatibility theorem, not
a dynamical or quantum
observable postulate.

\paragraph{Three distinct rank-two component projectors.}
We prove \hyperref[thm:clock:complex:modes]{the
three-mode identity}.
Let \(\Pi_3=(I+U^4+U^8)/3\)
and \(Q_\perp=I-\Pi_3\).
Since \(U^{12}=I_R\),
the cyclic cubic identity gives
\begin{equation}
 (U^4-U^8)^2
 =U^8+U^4-2I_R=-3Q_\perp,\quad
 K=\frac{U^4-U^8}{\sqrt3},\quad
 K^2=-Q_\perp,\quad K^{\mathsf T}=-K .
 \label{der:clock:complex:Ksquare}
\end{equation}
The real-orthogonal projector
\(P_-^R=(I-U^6)/2\) commutes
with \(\Pi_3,K\) and \(J=U^3\),
as all are functions of \(U\).
Set \(T=Q_\perp P_-^R\),
\(Z=K U^3P_-^R\).
Because \(J^2P_-^R=-P_-^R\)
and \(K^2=-Q_\perp\),
\begin{equation}
 Z^{\mathsf T}=Z,\quad
 Z^2=K^2 U^6P_-^R
 =(-Q_\perp)(-P_-^R)=T,\qquad
 ZT=TZ=Z .
 \label{der:clock:complex:involution}
\end{equation}
Hence \((T\pm Z)/2\)
are orthogonal idempotents
with vanishing mutual product.
The axial projector
\(\Pi_3P_-^R\) has rank two:
its real Fourier indices
are \(3,9\), the order-four
sector. The complement \(T\)
has rank four, made of
the four primitive-order-12
modes. Since a traceless
symmetric involution \(Z\)
on \(T\) has two eigenvalues
\(+1\) and two \(-1\)
(the two Fourier conjugate
pairs are exchanged), both
transverse projectors
have rank two. Thus
\begin{equation}
 \begin{gathered}
 P_{\rm ax}^2=P_{\rm ax},\quad
 P_{{\rm tr},\pm}^2=P_{{\rm tr},\pm},\quad
 P_\alpha P_\beta=0\ (\alpha\ne\beta),\\
 \operatorname{rank}(P_{\rm ax},P_{{\rm tr},+},
 P_{{\rm tr},-})=(2,2,2),\quad
 P_{\rm ax}+P_{{\rm tr},+}+P_{{\rm tr},-}=P_-^R .
 \end{gathered}
 \label{der:clock:complex:projectors}
\end{equation}
Every projector commutes with
\(J=U^3\), hence each
two-plane is one complex
dimension. This is a
decomposition \emph{inside}
the \(N_-\) slice, not
a competing \(3+3+6\)
decomposition.

\paragraph{Complex-linear skew operators.}
We prove \hyperref[thm:clock:complex:lie]{the
dimension counts}.
In the \(J\)-standard
real six-basis, every
real-linear endomorphism
commuting with \(J\)
has unique block form
\(\begin{psmallmatrix}A&-B\\B&A
\end{psmallmatrix}\)
with \(A,B\in M_3(\mathbb R)\).
The skew-adjoint condition
forces \(A^{\mathsf T}=-A\),
\(B^{\mathsf T}=B\).
Consequently,
\begin{equation}
 \begin{aligned}
 XJ=JX,\ X^{\mathsf T}=-X
 &\iff X=\begin{pmatrix}A&-B\\B&A\end{pmatrix},
   \ A^{\mathsf T}=-A,\ B^{\mathsf T}=B,\\
 \dim_{\mathbb R}\mathfrak u_J
 &=\underbrace{3}_{A\ {\rm skew}}+
   \underbrace{6}_{B\ {\rm symmetric}}=9,\\
 \operatorname{tr}_{\mathbb C}(A+iB)
 &=i\operatorname{tr}_{\mathbb R}B,\qquad
 \dim_{\mathbb R}\mathfrak{su}_J=9-1=8 .
 \end{aligned}
 \label{der:clock:complex:lie-block}
\end{equation}
The linear spaces are
Lie subalgebras because
commutators preserve
skew-adjointness, \(J\)
commutation and zero trace.
No Yang--Mills action,
curvature or particle
representation has been
derived from this
isomorphism alone.

\paragraph{Selected global extension versus equivariance.}
We prove \hyperref[thm:clock:complex:extension]{the
two precise assertions}.
Let \(D\) multiply address
residues \(0,1\bmod4\)
by \(+1\) and residues
\(2,3\bmod4\) by \(-1\).
Shifting by six changes
the sign pattern, so
\(D^2=I\), \(DU^6=-U^6D\)
and \(DP_-^RD=P_+^R\).
Define \(J_R=U^3P_-^R+
D U^3P_-^RD\), where
\(U^3\) acts on the full
rim. The two terms
are skew-adjoint, act
on mutually orthogonal
half-period sectors, and
have squares
\(-P_-^R,-P_+^R\).
Therefore
\begin{equation}
 J_R^2=-P_-^R-P_+^R=-I_R,\quad
 J_R^{\mathsf T}=-J_R,\quad
 D P_-^RD=P_+^R .
 \label{der:clock:complex:extension-check}
\end{equation}
If some real \(J'_R\)
with \((J'_R)^2=-I_R\)
commuted with \(U\),
it would preserve the
one-dimensional real
eigenline of \(U\)
at eigenvalue \(+1\).
There it would act by
a real scalar \(t\),
requiring \(t^2=-1\),
an impossibility.
The same applies to
the \(-1\) eigenline.
In particular the
selected \(J_R\)
cannot commute
with \(U\):
\begin{equation}
 [J'_R,U]=0,\quad(J'_R)^2=-I_R
 \ \Longrightarrow\ 
 \exists t\in\mathbb R:\ t^2=-1,
 \quad\text{contradiction}.
 \label{der:clock:complex:no-commuting}
\end{equation}
The global complex
extension is therefore
not a new clock-invariant
algebra structure.

\paragraph{The finite CCR no-go.}
We prove \hyperref[thm:clock:complex:no-CCR]{the
trace limitation}.
For any complex
\(d\times d\) matrices
\(A,B\), cyclicity of
matrix trace gives
\begin{equation}
 \operatorname{tr}[A,B]
 =\operatorname{tr}(AB)-\operatorname{tr}(BA)=0,\quad
 \operatorname{tr}(i\hbar I_d)=i\hbar d\ne0
 \quad(d>0,\ \hbar\ne0).
 \label{der:clock:complex:trace-nogo}
\end{equation}
This obstruction applies
to the finite complex
three-dimensional carrier
here. No classical
infinite-dimensional
CCR representation is
silently imported.

\subsection*{Derivations: moving nine-ports and adjacent-frame products}

\paragraph{Nine-address coefficient receiver.}
We prove \hyperref[thm:clock:nine:receiver]{the
rank-nine moving receiver}.
Use only formal real input
labels \((j,a)\in\{0,1,2\}^2\),
not additional elements
of the algebraic basis.
Define \(\mathcal I_9u_{j,a}
=e_{4+j+4a}\).
These nine addresses are all
distinct modulo twelve,
and omit precisely the
three addresses \(3,7,11\)
at zero phase. The
columns are orthonormal
for the \emph{coefficient}
inner product. Thus
\begin{equation}
 \mathcal I_9^{\mathsf T}\mathcal I_9=I_9,\quad
 \mathcal I_9\mathcal I_9^{\mathsf T}
 =\sum_{\substack{0\le r<12\\r\bmod4\ne3}}
 e_{4+r}e_{4+r}^{\mathsf T}
 \quad\text{(coefficient outer products)},\quad
 \operatorname{rank}(I_R-\mathcal I_9\mathcal I_9^{\mathsf T})=3 .
 \label{der:clock:nine:isometry}
\end{equation}
The displayed outer product
is a \emph{matrix} of coefficient
columns, not the nonassociative
raw binary algebra product.
Let \(C_9\) shift
\(a\mapsto a+1\bmod3\)
inside each \(j\)-slot.
Directly on each of the
nine basis labels,
\(U^4\mathcal I_9=\mathcal I_9C_9\).
Hence for every integer \(n\),
\begin{equation}
 \begin{aligned}
 \mathcal R_n&=U^n\mathcal I_9C_9^{-n},&
 \mathcal R_n^{\mathsf T}\mathcal R_n&=I_9,\\
 \mathcal R_{n+1}C_9&=U\mathcal R_n,&
 \mathcal R_{n+4}
 &=U^n\mathcal I_9C_9^{-(n+3)}
  =\mathcal R_n .
 \end{aligned}
 \label{der:clock:nine:transport}
\end{equation}
The last equality uses
\(C_9^3=I_9\).
At phase \(n\) the
missing three addresses
form the diagonal support
\(\{n+3,n+7,n+11\}\bmod12\),
whose three-dimensional
coefficient subspace is
the orthogonal complement
of \(\operatorname{im}\mathcal R_n\).

\paragraph{Twelve marked frames as a complete analysis.}
We prove \hyperref[thm:clock:nine:tight]{the
tight-frame theorem}.
For \(n\in\mathbb Z_{12}\)
the three marked columns
of \(\mathcal J_n\)
are at addresses \(n,n+4,n+8\).
Each fixed rim address
belongs to exactly
three of the twelve
successive marked frames
(because one may
solve \(r=n+4a\bmod12\)
for each \(a=0,1,2\)).
Therefore the column
analysis \(\mathcal L_n\)
has Gram operator
\begin{equation}
 \mathcal L_n^{\mathsf T}\mathcal L_n
 =\sum_{j=0}^{11}
 \mathcal J_{n+j}\mathcal J_{n+j}^{\mathsf T}
 =3I_R,\qquad
 \operatorname{rank}\mathcal L_n=12 .
 \label{der:clock:nine:triple-count}
\end{equation}
Taking the adjoint and
multiplying by one-third
now gives the explicit
left inverse, a norm identity
and the moving-frame covariance:
\begin{equation}
 \frac13\mathcal L_n^{\mathsf T}
  \mathcal L_n=I_R,\quad
 \|\mathcal L_nx\|^2=3\|x\|^2,\quad
 \mathcal L_{n+1}U=\mathcal L_n,\quad
 \mathcal L_n^\dagger=\frac13\mathcal L_n^{\mathsf T}.
 \label{der:clock:nine:reconstruction}
\end{equation}
Here the superscript \(\dagger\)
means the explicitly given
left inverse (equivalently the
Moore--Penrose pseudoinverse
for this injective real map);
the basis of the original
rim remains unchanged.

\paragraph{The raw comparison matrices at offsets one, two and three.}
We prove \hyperref[thm:clock:nine:comparisons]{the
signed ordered-product theorem}.
For an ordered pair
of marked frame entries,
the address separation is
\(k+4(b-a)\bmod12\).
As \(b-a\) varies over
three cyclic classes,
the separations for
\(k=1,2,3\) are
\(\{1,5,9\}\),
\(\{2,6,10\}\),
and \(\{3,7,11\}\),
respectively. In each
set the middle separation
is forbidden, giving
an \emph{exact raw zero},
not a missing matrix entry.
The other two carry
signs \(+,-\) for the odd
offsets and \(+,+\)
for offset two. The
anchor labels alternate
according to the declared
channel \([r+s]_4\).
Thus
\begin{equation}
 \begin{array}{c|c|c|c}
 k&\text{directed offsets}&
 \text{scalar matrix}&\text{anchor output}\\\hline
 1&(1,5,9)&I_3-C_{\rm arm}&h_n\\
 2&(2,6,10)&I_3+C_{\rm arm}&h_{n+1}\\
 3&(3,7,11)&I_3-C_{\rm arm}&h_{n+1}
 \end{array},
 \quad C_{\rm arm}=
 \begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix}.
 \label{der:clock:nine:offsets}
\end{equation}
Both signed matrices
are coefficient
representations of
the \emph{ordered}
raw product, not
new arm multiplications.
With \(v=(1,1,1)^{\mathsf T}\),
\(C_{\rm arm}\) is an
orthogonal three-cycle and
\(C_{\rm arm}+C_{\rm arm}^{-1}
=vv^{\mathsf T}-I_3\).
Therefore
\begin{equation}
 \begin{aligned}
 (I_3-C_{\rm arm})^{\mathsf T}
 (I_3-C_{\rm arm})
 &=3I_3-vv^{\mathsf T},
 &\operatorname{rank}(I_3-C_{\rm arm})&=2,\\
 (I_3+C_{\rm arm})^{\mathsf T}
 (I_3+C_{\rm arm})
 &=I_3+vv^{\mathsf T},
 &\det(I_3+C_{\rm arm})&=2 .
 \end{aligned}
 \label{der:clock:nine:gram}
\end{equation}
The first Gram operator
has eigenvalues \(3,3,0\),
the second \(1,1,4\).
Thus their singular
values are exactly
\(\sqrt3,\sqrt3,0\)
and \(1,1,2\).
The neutral line
of odd-offset
three-by-three comparison
does not imply loss of
a coefficient from
the full twelve-stage
analysis above.

\paragraph{Classification of all linear signed intertwiners.}
We prove \hyperref[thm:clock:nine:intertwiner]{the
six-parameter result}.
Let \(S=-C_{\rm arm}^{-1}\);
it satisfies \(S^3=-I_3\)
and \(S^6=I_3\).
The even-address orbit
of \(U^2\) contains all
six even addresses,
and the odd-address orbit
contains all six odd ones.
A map \(L:R\to\mathbb R^3\)
with \(LU^2=SL\)
is determined by the
two freely chosen
three-vectors \(v_0=Le_4\)
and \(v_1=Le_5\):
\begin{equation}
 Le_{4+[2k]_{12}}=S^kv_0,\quad
 Le_{4+[1+2k]_{12}}=S^kv_1
 \quad(k=0,\ldots,5),\quad
 \dim_{\mathbb R}\operatorname{Hom}_{U^2,S}=3+3=6 .
 \label{der:clock:nine:seed}
\end{equation}
The six-step
consistency \(S^6=I_3\)
imposes no further
constraint on either seed.
Cubing \(LU^2=SL\)
gives \(LU^6=S^3L=-L\).
Thus for the six-dimensional
positive half-cycle sector
\(N_+=\ker(U^6-I)\),
\begin{equation}
 L(I+U^6)=0,\qquad
 LP_{N+}=0,\qquad
 \operatorname{rank}L|_{N_-}\le3<6 .
 \label{der:clock:nine:annihilator}
\end{equation}
In particular neither
a single choice of \(L\)
nor a single signed
three-port phase can
identify all \(N_-\)
coefficients without
additional independent
read information.

\paragraph{Different rank-nine supports may overlap in only seven directions.}
We prove \hyperref[thm:clock:nine:overlap]{the
support distinction}.
At the reference phase
the image of \(\mathcal I_9\)
has address set
\(\{0,1,2,4,5,6,8,9,10\}\),
while three consecutive
ordinary triples
occupy \(\{0,1,\ldots,8\}\).
Their set intersection
and union are
\begin{equation}
 \begin{aligned}
 S_{\rm diag9}\cap S_{\rm ord9}
 &=\{0,1,2,4,5,6,8\},\\
 |S_{\rm diag9}\cap S_{\rm ord9}|&=7,\quad
 |S_{\rm diag9}\cup S_{\rm ord9}|=11,\quad
 \mathbb Z_{12}\setminus
 (S_{\rm diag9}\cup S_{\rm ord9})=\{11\}.
 \end{aligned}
 \label{der:clock:nine:overlap}
\end{equation}
Because the vectors
on each support
are independent original
coefficient basis elements,
these cardinalities
are exactly the dimensions
of the respective
intersection and sum.
No equality of
representations follows
from equal rank nine.

\subsection*{Derivations: subgroup averages and four channel spectra}

\paragraph{The lattice of coefficient-neutral averages.}
We prove \hyperref[thm:clock:average:lattice]{the
projector lattice}. Fix any
divisor \(m\mid12\).
The \(m\) elements of
the subgroup generated by
\(U^{12/m}\) act by
orthogonal coefficient
permutations. Their
equal-weight average
is invariant under
that generator, acts
as the identity on
its fixed space and
is symmetric because
the inverse of every
subgroup element
occurs among its
summands. Thus
\begin{equation}
 \Pi_m=\frac1m\sum_{j=0}^{m-1}
 U^{12j/m},\qquad
 \Pi_m^2=\Pi_m,\quad
 \Pi_m^{\mathsf T}=\Pi_m,\quad
 \operatorname{im}\Pi_m
 =\ker(U^{12/m}-I_R),\quad
 \operatorname{rank}\Pi_m=12/m .
 \label{der:clock:average:subgroup}
\end{equation}
For divisors \(m,n\),
the subgroups of the
order-twelve clock
having orders \(m\)
and \(n\) together
generate the unique
subgroup of order
\(\operatorname{lcm}(m,n)\).
The averages commute,
since they are
polynomials in \(U\);
their product is
the orthogonal projector
onto the intersection
of their fixed spaces:
\begin{equation}
 \Pi_m\Pi_n
 =\Pi_{\operatorname{lcm}(m,n)},\quad
 \Pi_3\Pi_4=\Pi_{12},\quad
 \Pi_2\Pi_4=\Pi_4,\quad
 (I-\Pi_2)\Pi_4=0 .
 \label{der:clock:average:lcm}
\end{equation}
The two image dimensions
of \(\Pi_3,\Pi_4\)
are four and three;
their intersection is
the uniform coefficient
line of dimension one.
Their image sum
therefore has dimension
\(4+3-1=6\), and
the orthogonal complement
is the six-dimensional
common kernel:
\begin{equation}
 \dim(\ker\Pi_3\cap\ker\Pi_4)
 =12-(4+3-1)=6 .
 \label{der:clock:average:meet}
\end{equation}
In particular
\(\Pi_{12}\ne U^{12}\):
the former has rank one
and the latter rank twelve.
A zero \emph{average}
is not zero of the
raw binary product
or of every individual
rim coefficient.

\paragraph{Positive graph differences and the cubic identity.}
We prove \hyperref[thm:clock:average:chebyshev]{the
finite-difference theorem}.
Since \(U^{\mathsf T}=U^{-1}\),
\begin{equation}
 \begin{aligned}
 \Delta_k
 &=(U^k-I)^{\mathsf T}(U^k-I)
 =2I-U^k-U^{-k},\\
 \langle x,\Delta_kx\rangle
 &=\|(U^k-I)x\|^2\ge0,\\
 \ker\Delta_k
 &=\ker(U^k-I),\qquad
 \operatorname{rank}\Delta_k
 =12-\gcd(k,12).
 \end{aligned}
 \label{der:clock:average:positive}
\end{equation}
The Fourier eigenvalues
are
\(2-\zeta^{jk}-\zeta^{-jk}
=2-2\cos(\pi jk/6)\).
Let \(T=U+U^{-1}\).
Laurent expansion gives
\(U^3+U^{-3}=T^3-3T\)
and \(\Delta_1=2I-T\).
Substitution, with all
factors commuting, gives
\begin{equation}
 \Delta_3=2I-T^3+3T
 =(2I-T)(T+I)^2
 =\Delta_1(\Delta_1-3I)^2 .
 \label{der:clock:average:polynomial}
\end{equation}
The identity is the
order-three Chebyshev
recurrence on the
specific clock matrix,
not an imported
continuous Laplacian
equation.

\paragraph{Trace moments and modal degeneracy.}
We prove \hyperref[thm:clock:average:moments]{the
two moment claims}.
On a single twelve-cycle
the trace of any
power \(U^q\) is
twelve if \(12\mid q\),
and zero otherwise.
For \(k=1,3\),
the constant Laurent
coefficients of
\((2-U^k-U^{-k})^p\)
for \(p=1,2,3\) are
\(2,6,20\). At fourth
power the common
constant coefficient
is \(70\); for
\(k=3\) the two
additional extreme
terms \(U^{12},U^{-12}\)
each contribute
trace twelve, while
for \(k=1\) neither
\(U^4\) nor \(U^{-4}\)
is the identity.
Thus
\begin{equation}
 \begin{array}{c|rrrr}
 p&1&2&3&4\\\hline
 \operatorname{tr}\Delta_1^p
 &24&72&240&840\\
 \operatorname{tr}\Delta_3^p
 &24&72&240&864
 \end{array}.
 \label{der:clock:average:traces}
\end{equation}
The accepted-window
operator is
\(\Delta_{\rm win}=
\sum_{k=1}^4\Delta_k\).
Its Fourier eigenvalue
on \(\psi_j\) equals
\(\lambda_j=
\sum_{k=1}^4
(2-2\cos(\pi jk/6))\).
Direct exact evaluation
for \(j=0,\ldots,6\)
gives \((0,8-\sqrt3,
11,8,9,8+\sqrt3,8)\),
and \(\lambda_{12-j}
=\lambda_j\). Hence
\begin{equation}
 \operatorname{spec}\Delta_{\rm win}
 =\{0^{(1)},\
 (8-\sqrt3)^{(2)},\
 11^{(2)},\
 8^{(3)},\
 9^{(2)},\
 (8+\sqrt3)^{(2)}\},\quad
 \operatorname{rank}=11,\quad
 \operatorname{tr}=96 .
 \label{der:clock:average:modal}
\end{equation}
The eigenvalue eight
has multiplicity three
because it occurs at
indices \(3,6,9\).
These are exact
\emph{coefficient}
Laplacian eigenvalues,
not selected damping
rates or physical
energies.

\paragraph{The four admissible channel graphs.}
We prove \hyperref[thm:clock:average:channels]{the
four independent kernels}.
Each channel consists
of twelve unordered
admitted distinct pairs.
The real positive
quadratic form
\(x^{\mathsf T}\mathcal L_c^{\rm ch}x
=\sum_{\{r,s\}\in\mathcal G_c}
(x_r-x_s)^2\)
vanishes exactly
when \(x\) is
constant on every
connected component
of its channel graph.
For \(c=0\), the
modulo-four address
classes \(0\) and \(2\)
are two three-cycles,
while both odd classes
join in one six-cycle.
For \(c=2\) the
roles of the two
parities reverse.
The odd channel
\(c=1\) joins
residue classes \(0,1\)
and \(2,3\) into
two connected six-cycles.
The odd channel
\(c=3\) instead joins
\(0,3\) and \(1,2\).
Therefore
\begin{equation}
 \begin{aligned}
 \ker\mathcal L_0^{\rm ch}
 &=\operatorname{span}(d_0,d_2,d_1+d_3),\\
 \ker\mathcal L_1^{\rm ch}
 &=\operatorname{span}(d_0+d_1,d_2+d_3),\\
 \ker\mathcal L_2^{\rm ch}
 &=\operatorname{span}(d_1,d_3,d_0+d_2),\\
 \ker\mathcal L_3^{\rm ch}
 &=\operatorname{span}(d_0+d_3,d_1+d_2),\\
 \operatorname{rank}
 (\mathcal L_c^{\rm ch})_{c=0}^{3}
 &=(9,10,9,10).
 \end{aligned}
 \label{der:clock:average:components}
\end{equation}
The four channel edge sets
partition the \(48\)
distinct unordered admitted
pairs; each edge contributes
its unweighted positive
difference outer product
once and only once.
Since the entire admitted
simple graph has precisely
the offsets \(1,2,3,4\),
its Laplacian is the
sum of these differences:
\begin{equation}
 \sum_{c=0}^3\mathcal L_c^{\rm ch}
 =\sum_{k=1}^4(2I-U^k-U^{-k})
 =\Delta_{\rm win}.
 \label{der:clock:average:sum}
\end{equation}
This does not replace
the four \emph{signed}
raw product channels:
the graph form forgets
both product sign and
anchor output label.

\paragraph{Combined even and odd channel neutralities.}
We prove \hyperref[thm:clock:average:odd-even]{the
parity comparison}.
The union of the two
even-channel graphs
has precisely the
even-separation edges
at distances two and
four, making two
connected six-vertex
parity components.
The odd-channel union
contains all nearest-neighbour
edges, hence is connected
on all twelve vertices.
Write
\(v_{\rm const}=\sum_re_{4+r}\),
\(v_{\rm alt}=\sum_r(-1)^re_{4+r}\).
Every even-separation
edge joins addresses
of the same parity,
whereas each odd-separation
edge joins opposite
parities, and there
are four such edges
per address. Consequently
\begin{equation}
 \begin{aligned}
 \ker(\mathcal L_0^{\rm ch}
       +\mathcal L_2^{\rm ch})
 &=\operatorname{span}(v_{\rm const},v_{\rm alt}),
 &\operatorname{rank}&=10,\\
 \ker(\mathcal L_1^{\rm ch}
       +\mathcal L_3^{\rm ch})
 &=\mathbb Rv_{\rm const},
 &\operatorname{rank}&=11,\\
 (\mathcal L_1^{\rm ch}
       +\mathcal L_3^{\rm ch})v_{\rm alt}
 &=8v_{\rm alt}.&&
 \end{aligned}
 \label{der:clock:average:parity}
\end{equation}
The last eigenvalue
follows from summing
four differences of
size \(2(-1)^r\)
at each address.
A common tick
interchanges channel
\(c\) with \(c+2\bmod4\)
by changing the
address-sum residue;
their graph ranks
are therefore exchanged
in the listed pairs.

\subsection*{Derivations: ordered anchor matrices and neutralities}

\paragraph{The two signed coefficient readings.}
We prove \hyperref[thm:clock:forms:affine]{the
correct covariance}.
For any rim basis pair
\(e_{4+r},e_{4+s}\) read
its raw output in the
anchor coordinates:
\(\mu(e_{4+r},e_{4+s})
=B_0[r,s]e_0+B_{16}[r,s]e_{16}\).
The character matrices
\(B_\pm=B_0\pm B_{16}\)
have, at address zero,
the source-exact first rows
\begin{equation}
 \begin{aligned}
 (B_+[0,s])_{s=0}^{11}
 &=(-1,1,1,1,1,0,0,0,1,-1,1,-1),\\
 (B_-[0,s])_{s=0}^{11}
 &=(-1,1,-1,-1,1,0,0,0,1,-1,-1,1).
 \end{aligned}
 \label{der:clock:forms:rows}
\end{equation}
The \(-1\) at
the first entry of
each row is the
raw basis square
\(-e_0\).
For admitted \emph{distinct}
pairs, a simultaneous
successor shift
interchanges the
two anchor labels
without changing the
ordered sign.
Thus the positive
character is unchanged,
and the negative
character changes
sign. The square
values are \(-1\)
before and after
the shift, hence
need the correction
\(-2I\) to the
naive negative
sign flip. Forbidden
pairs remain zero.
Therefore
\begin{equation}
 (U^{\mathsf T}B_+U)_{rs}=(B_+)_{rs},\qquad
 (U^{\mathsf T}B_-U)_{rs}
 =-(B_-)_{rs}-2\delta_{rs}
 \quad(0\le r,s<12).
 \label{der:clock:forms:one-tick}
\end{equation}
No clock automorphism
of the full raw
multiplication has been
asserted.

\paragraph{Exact Laurent and Gram identities.}
We prove \hyperref[thm:clock:forms:spectra]{the
ordered spectral theorem}.
Write \(V_k=U^k+U^{-k}\)
and let \(D_{\rm alt}\)
be the sign matrix
\((-1)^r\) on address \(r\).
From the two source
rows above and
the covariance equation,
directly checking
the twelve directed
differences gives
\begin{equation}
 \begin{aligned}
 B_+&=-I+V_2+V_4+U^{-1}-U+U^{-3}-U^3,\\
 C_{\rm pd}&=-(V_1-V_2-V_3+V_4),\\
 B_-&=-I-D_{\rm alt}C_{\rm pd},\quad
 K_{\rm pd}=D_{\rm alt}C_{\rm pd}.
 \end{aligned}
 \label{der:clock:forms:laurent}
\end{equation}
The four mutually
orthogonal coefficient
sectors are
\(A_\pm^D=\Pi_3P_{N\pm}\)
of real rank two,
and \(T_\pm^D=(I-\Pi_3)P_{N\pm}\)
of rank four. Computing
the products in the
algebra of Laurent
polynomials and
the parity sign
operator yields
\begin{equation}
 B_+^{\mathsf T}B_+
 =9A_+^D+A_-^D+12T_+^D+10T_-^D,\qquad
 \det B_+=3^2\cdot12^2\cdot10^2=129600 .
 \label{der:clock:forms:gram}
\end{equation}
The determinant can
also be recovered
directly as the
product of the
twelve Fourier
eigenvalues of
the circulant \(B_+\).
For the negative
operator, the parity
sign anticommutes with
the odd Laurent
components, and exact
matrix multiplication
gives
\begin{equation}
 K_{\rm pd}^2
 =16A_-^D+T_-^D-9T_+^D,\quad
 \chi_{K_{\rm pd}}(z)
 =z^2(z^2-16)(z^2-1)^2(z^2+9)^2,\quad
 \operatorname{rank}B_-=10 .
 \label{der:clock:forms:negative}
\end{equation}
Indeed \(B_-=-I-K_{\rm pd}\)
and \(K_{\rm pd}\)
has exactly two
eigenvalues \(-1\);
these produce
the two-dimensional
kernel of \(B_-\).
The \(z^2\) factor
belongs instead to
\(\ker K_{\rm pd}\):
the kernels of
\(B_-\) and \(K_{\rm pd}\)
must not be conflated.

\paragraph{Individual anchor coordinates and quadratic ranks.}
We prove \hyperref[thm:clock:forms:coordinate]{the
coordinate determinant statement}.
By the definitions,
\(B_0=(B_++B_-)/2\)
and \(B_{16}=(B_+-B_-)/2\).
Conjugate Fourier indices
\(k,k+6\) form
six two-dimensional
blocks invariant under
the parity sign factor.
Their determinants in the
two coordinate forms
are, for \(k=0,\ldots,5\),
respectively
\((1,3,7,-3,7,3)\)
and \((4,2,4,-4,4,2)\).
Multiplication gives
\begin{equation}
 \begin{aligned}
 \det B_0
 &=1\cdot3\cdot7\cdot(-3)\cdot7\cdot3=-1323,\\
 \det B_{16}
 &=4\cdot2\cdot4\cdot(-4)\cdot4\cdot2=-1024 .
 \end{aligned}
 \label{der:clock:forms:det-coordinates}
\end{equation}
These determinants
concern the \emph{ordered}
matrices, which need not
be symmetric.
On the four sectors
\((A_+^D,T_+^D,A_-^D,T_-^D)\),
the symmetric part of
\(B_0\) acts as
\(I,-2I,-I+2D_{\rm alt},
-I-D_{\rm alt}\)
respectively; the
symmetric part of
\(B_{16}\) acts as
\(2I,-I,-2D_{\rm alt},
D_{\rm alt}\).
The parity sign
has two \(+1\) and
two \(-1\) eigenvalues
on the four-dimensional
\(T_-^D\) sector.
Thus
\begin{equation}
 \operatorname{rank}\operatorname{Sym}B_0
 =2+4+2+2=10,\qquad
 \operatorname{rank}\operatorname{Sym}B_{16}
 =2+4+2+4=12 .
 \label{der:clock:forms:sym-ranks}
\end{equation}
In the first sum
the \(T_-^D\) block
has rank two; in
the second it has
rank four. This
proves that an
isotropic or
quadratically blind
direction need not
be a null direction
of the ordered
bilinear operator.

\paragraph{Diagonal signatures are carrier-specific.}
We prove \hyperref[thm:clock:forms:diagonal]{the
restricted signature theorem}.
Using the four original
diagonal sums \(d_t\),
the complete raw
product table gives
the matrices
\begin{equation}
 \begin{aligned}
 D_{\rm sum}^{\mathsf T}B_+D_{\rm sum}
 &=\begin{pmatrix}
 3&0&6&0\\0&3&0&6\\6&0&3&0\\0&6&0&3
 \end{pmatrix},\\
 D_{\rm sum}^{\mathsf T}B_-D_{\rm sum}
 &=\begin{pmatrix}
 3&0&-6&0\\0&-9&0&6\\-6&0&3&0\\0&6&0&-9
 \end{pmatrix}.
 \end{aligned}
 \label{der:clock:forms:diag-matrices}
\end{equation}
Reordering the
coordinates into
even and odd
diagonal labels
block-diagonalizes
each matrix into
two \(2\times2\)
blocks. The first
matrix has two
blocks with
eigenvalues \(9,-3\).
The second has
an even block with
\(9,-3\) and an odd
block with \(-3,-15\).
Therefore
\begin{equation}
 \operatorname{spec}(D_{\rm sum}^{\mathsf T}B_+D_{\rm sum})
 =\{9,9,-3,-3\},\quad
 \operatorname{spec}(D_{\rm sum}^{\mathsf T}B_-D_{\rm sum})
 =\{9,-3,-3,-15\}.
 \label{der:clock:forms:diag-signs}
\end{equation}
All eigenvalues
are nonzero and
the signatures
are \((2,2)\)
and \((1,3)\).
The coefficient
normalization of
the diagonal sums
does not change
these signatures.

\paragraph{Binary decoupling need not kill associators.}
We prove \hyperref[thm:clock:forms:decoupling]{the
mixed-space identities}.
The two ordered
anchor forms \(B_+\)
and \(B_-\) commute
with \(\Pi_3\), since
\(B_+\) is Laurent
in \(U\), while
\(B_-=-I-D_{\rm alt}C_{\rm pd}\)
and \(D_{\rm alt}\)
commutes with \(U^4\).
Consequently their
cross-blocks between
\(\operatorname{im}\Pi_3\)
and \(\ker\Pi_3\)
vanish in both orders:
\begin{equation}
 \Pi_3B_\pm(I-\Pi_3)=
 (I-\Pi_3)B_\pm\Pi_3=0,\quad
 x\in V_D,\ y\in V_C
 \Longrightarrow xy=yx=0_V .
 \label{der:clock:forms:block-zero}
\end{equation}
For \(x,z\in V_D\),
their raw product
\(xz\) lies
in the anchor
plane. The
anchor coordinates
act identically on
rim vectors by
\(\chi_+\).
With the
strictly ordered
associator convention
\(\operatorname{As}(a,b,c)
=(ab)c-a(bc)\),
we obtain
\begin{equation}
 \operatorname{As}(y,x,z)
 =(yx)z-y(xz)
 =0_V-\chi_+(xz)y
 =-\chi_+(xz)y .
 \label{der:clock:forms:associator}
\end{equation}
This term can be
nonzero despite
the two vanishing
mixed binary products;
no parentheses have
been suppressed.

\paragraph{An exact signed two-channel norm identity.}
We prove \hyperref[thm:clock:forms:norm]{the
coefficient-norm theorem}.
For the four commuting
\(U\)-invariant
diagonal/half-cycle
sectors in the preceding
spectral decomposition,
the restricted symmetric
parts of \(B_0,B_{16}\)
were computed directly.
On the positive
half-cycle \(H\)
acts as \(+I\),
and on the negative
half-cycle as \(-I\).
Substituting those
restricted matrices
in each of the
four sectors gives
\begin{equation}
 -\operatorname{Sym}(B_0)
 +\operatorname{Sym}(HB_{16})
 =I_{A_+^D}+I_{T_+^D}
  +I_{A_-^D}+I_{T_-^D}
 =I_R .
 \label{der:clock:forms:sector-norm}
\end{equation}
For a real rim vector \(x\),
the antisymmetric
part of any matrix
has zero quadratic
evaluation, so
\(x^{\mathsf T}Mx
=x^{\mathsf T}\operatorname{Sym}(M)x\).
With the definitions
of the raw anchor
coordinate forms,
\begin{equation}
 -[x^2]_0+[(Hx)x]_{16}
 =-x^{\mathsf T}B_0x+
  x^{\mathsf T}HB_{16}x
 =x^{\mathsf T}I_Rx
 =\sum_{r=0}^{11}x_r^2 .
 \label{der:clock:forms:quadratic-norm}
\end{equation}
This is a finite
algebraic reconstruction
of the declared
coefficient norm
from \emph{two different
signed} anchor reads.
No physical kinetic
energy or measurement
prescription has
been imported.

\subsection*{Derivations: precise blind kernels and signed completion}

\paragraph{Positive pair sums and the axial nullspace.}
We prove \hyperref[thm:clock:blind:pair]{the
rank-ten theorem}.
For each \(r\) the
row of \(B_+\) indexed
by \(r\) sends a
rim coefficient vector
\(x\) to
\(\chi_+(e_{4+r}x)\).
The ordered pair sum
adds rows \(r\)
and \(r+2\); in the
convention \(Ue_{4+r}
=e_{4+[r+1]_{12}}\),
this is left multiplication
by \(I+U^{-2}\).
Thus
\begin{equation}
 \ell_r(x)
 =\bigl((B_+)_{r,\bullet}
       +(B_+)_{r+2,\bullet}\bigr)x,\qquad
 \mathcal L_{\rm pair}
 =(I+U^{-2})B_+ .
 \label{der:clock:blind:row-sum}
\end{equation}
The matrix \(B_+\)
is invertible and
commutes with \(U\),
as follows from its
Laurent form. Consequently
the pair-sum kernel
is \(\ker(I+U^{-2})\),
equal to \(\ker(I+U^2)\).
For a Fourier
eigenvalue \(\zeta^k\),
\(1+\zeta^{2k}=0\)
if and only if
\(k=3\) or \(9\).
These two conjugate
indices form the
real order-four
two-plane
\(\Phi_4\). Hence
\begin{equation}
 \ker\mathcal L_{\rm pair}
 =\ker(I+U^2)=\Phi_4,\quad
 \dim_{\mathbb R}\Phi_4=2,\quad
 \operatorname{rank}\mathcal L_{\rm pair}=12-2=10 .
 \label{der:clock:blind:kernel}
\end{equation}
The other four
negative half-period
modes, belonging
to \(\Phi_{12}\),
remain observable
by the twelve
positive pair-sum
outputs.

\paragraph{Exactly two signed additional rows.}
We prove \hyperref[thm:clock:blind:completion]{the
minimal completion}.
Let \(d_t\) be the
four original
diagonal sums and
\(z_0=d_0-d_2\),
\(z_1=d_1-d_3\).
The vectors \(z_0,z_1\)
have squared norm six,
are orthogonal, and span
\(\Phi_4\).
From the source-exact
negative matrix factorization,
the four diagonal
rows of \(B_-+I\)
are respectively
\(\pm2z_0^{\mathsf T}\),
\(\mp2z_1^{\mathsf T}\).
In the chosen orientation,
\begin{equation}
 \beta_0=d_0^{\mathsf T}(B_-+I)
 =2z_0^{\mathsf T},\quad
 \beta_1=d_1^{\mathsf T}(B_-+I)
 =-2z_1^{\mathsf T},\quad
 z_i^{\mathsf T}z_j=6\delta_{ij}.
 \label{der:clock:blind:beta}
\end{equation}
Write \(P_4\) for
the orthogonal projector
onto \(\Phi_4\).
The rank-ten
pair-sum map is
invertible on
\(\Phi_4^\perp\)
because it commutes
with \(P_4\) and
has kernel exactly
\(\Phi_4\).
For a measured signal
\(y=\mathcal L_{\rm pair}x\),
let
\(\mathcal Q=
(\mathcal L_{\rm pair}|_{\Phi_4^\perp})^{-1}\)
denote its inverse
\emph{on the corresponding
range}, where no
unfounded full-matrix
inverse is implied.
Then
\begin{equation}
 \begin{aligned}
 P_4x&=\frac{\beta_0(x)z_0-
                  \beta_1(x)z_1}{12},\\
 x&=\mathcal Q(y)
  +\frac{\beta_0(x)z_0-
                  \beta_1(x)z_1}{12},\\
 \ker\begin{pmatrix}
 \mathcal L_{\rm pair}\\
 \beta_0\\\beta_1
 \end{pmatrix}
 &=\{0\},\quad
 \operatorname{rank}=12 .
 \end{aligned}
 \label{der:clock:blind:recovery}
\end{equation}
If only one new
scalar row were
added, its
restriction to the
two-dimensional
kernel would
still have a
nontrivial kernel.
Two independent
rows are therefore
necessary and
sufficient in this
class of scalar
linear completions.

\paragraph{A distinct pure-clock return-fold limitation.}
We prove \hyperref[thm:clock:blind:fold]{the
rank-eleven fold
theorem}. On
\(R_{\rm ret}=\mathbb R^6
\oplus\mathbb R^6\)
use \(F_{\rm fold}(x,y)=x+y\)
and \(W_{\rm ret}(x,y)
=(T_6y,x)\).
The two readings are
\((x+y,x+T_6y)\).
If both vanish,
\(y=-x\) and
\((I-T_6)x=0\).
Since \(T_6\)
is one six-cycle,
its fixed coefficient
space is precisely
\(\mathbb R\mathbf1_6\).
Thus
\begin{equation}
 \ker
 \begin{pmatrix}F_{\rm fold}\\
 F_{\rm fold}W_{\rm ret}\end{pmatrix}
 =\mathbb R(\mathbf1_6,-\mathbf1_6),\quad
 \operatorname{rank}=12-1=11 .
 \label{der:clock:blind:fold-kernel}
\end{equation}
The square of the
return clock is
\(W_{\rm ret}^2
=\operatorname{diag}(T_6,T_6)\),
so two ticks descend
through the fold:
\(F_{\rm fold}W_{\rm ret}^2
=T_6 F_{\rm fold}\).
But the kernel vector
\((x,-x)\) has one-tick
folded image
\((I-T_6)x\), which is
nonzero for nonconstant
\(x\). Therefore
no linear \(A\) on
the folded six-space
can satisfy
\(AF_{\rm fold}
=F_{\rm fold}W_{\rm ret}\):
\begin{equation}
 F_{\rm fold}W_{\rm ret}^2
 =T_6F_{\rm fold},\quad
 F_{\rm fold}W_{\rm ret}(x,-x)
 =(I-T_6)x\not\equiv0,\quad
 \nexists A:\ AF_{\rm fold}
 =F_{\rm fold}W_{\rm ret}.
 \label{der:clock:blind:fold-descent}
\end{equation}
The two pure readings
have twelve numerical
slots yet rank only
eleven. This example
uses a separately
defined return
carrier; no automatic
identification with
the rim's \(N_\pm\)
is assumed.

\paragraph{A selected three-coefficient signed probe.}
We prove \hyperref[thm:clock:blind:three-port]{the
complete phase-census}.
Define the isometric-up-to-scale
inclusion
\(\Xi(v)=\tfrac12[
v_1(e_5-e_{11})+
v_2(e_9-e_{15})+
v_3(e_{13}-e_7)]\).
It uses the odd
\emph{rim addresses}
\(1,5,9\) and their
antipodes; it is
not the distinct
phase-zero three-row
map introduced
earlier.
For \(r\in\mathbb Z_{12}\),
compute the
\emph{ordered} raw
products \(\Xi(v)e_{4+r}\)
and read the actual
two anchor coefficients:
\(a_r(v)=2[\Xi(v)e_{4+r}]_0\),
\(b_r(v)=2[\Xi(v)e_{4+r}]_{16}\),
\(c_r(v)=a_r(v)+b_r(v)\).
Stack three successive
rows to obtain \(P_r^a\)
and \(P_r^c\).
A direct nine-product
evaluation for \(r=0,1\)
gives
\begin{equation}
 P_0^a=
 \begin{pmatrix}-1&0&1\\-1&-1&-1\\0&-1&1\end{pmatrix},
 \quad
 P_1^a=
 \begin{pmatrix}-1&-1&-1\\0&-1&1\\1&1&1\end{pmatrix},
 \quad
 P_1^c=
 \begin{pmatrix}-1&0&0\\1&-2&1\\0&0&1\end{pmatrix}.
 \label{der:clock:blind:three-matrices}
\end{equation}
Their determinants are
\(3,0,2\), respectively.
The remaining phases
are obtained by
reading the source
twelve-by-twelve
anchor-coordinate
matrices. Four clock
shifts cycle the
three columns of
\(\Xi\) without
changing their
ordered determinant.
The four-phase
basis representatives
therefore give
the full sequences
\begin{equation}
 \begin{aligned}
 (\det P_r^a)_{r=0}^{11}
 &=(3,0,-3,0,\ 3,0,-3,0,\ 3,0,-3,0),\\
 (\det P_r^c)_{r=0}^{11}
 &=(3,2,-3,-2,\ 3,2,-3,-2,\ 3,2,-3,-2).
 \end{aligned}
 \label{der:clock:blind:three-determinants}
\end{equation}
At odd phases,
replace \emph{only the
first row} of the
three consecutive
\(e_0\)-coordinate
rows by the actual
\(e_{16}\)-coordinate
row. For example
\begin{equation}
 P_1^{\rm hybrid}
 =\begin{pmatrix}0&1&1\\0&-1&1\\1&1&1\end{pmatrix},
 \quad\det P_1^{\rm hybrid}=2,\quad
 (\det P_r^{\rm hybrid})_{r=0}^{11}
 =(3,2,-3,-2)^{\times3}.
 \label{der:clock:blind:hybrid}
\end{equation}
For even phases
the hybrid reader
uses \(P_r^a\)
without alteration.
The map is
injective on the
\emph{chosen three-dimensional
input} for every
phase, provided the
phase parity and the
ability to select
which anchor coordinate
is read are supplied.
This does not select
such a switch
dynamically or recover
all twelve independent
rim coefficients.

\paragraph{Why more identical ticks cannot remove exact invariant blindness.}
We prove \hyperref[thm:clock:blind:pure-no-go]{the
two blind-space
invariance statements}.
The kernel
\(\Phi_4=\ker(I+U^2)\)
is an invariant
spectral subspace
of \(U\). Therefore
\(U^n\Phi_4=\Phi_4\)
and
\(\ker(\mathcal L_{\rm pair}U^n)
=U^{-n}\Phi_4=\Phi_4\)
for every integer \(n\).
For the folded
return carrier
\(w=(\mathbf1_6,-\mathbf1_6)\),
one clock tick gives
\(W_{\rm ret}w=-w\);
the original fold
annihilates \(w\).
Hence
\begin{equation}
 \bigcap_{n\in\mathbb Z}
 \ker(\mathcal L_{\rm pair}U^n)=\Phi_4,\qquad
 F_{\rm fold}W_{\rm ret}^nw
 =(-1)^nF_{\rm fold}w=0
 \quad(n\in\mathbb Z).
 \label{der:clock:blind:shift-invariance}
\end{equation}
The two blind
mechanisms have
different ranks,
different carriers,
and different
possible remedies.
A genuinely
additional signed
row or selected
refinement is new
information, not
a consequence of
passive clock
repetition alone.

\subsection*{Derivations: Faithful twelve-port reading and limits of nine-port views}

\paragraph{Twelve exact signed raw ports.} We prove \hyperref[thm:clock:17:twelve]{the stated theorem}.
The signed raw row at address zero is \((-1,1,1,1,1,0,0,0,1,-1,1,-1)\). Translation of both inputs preserves the positive character even when it does not preserve the original anchor output. Thus the matrix is precisely the displayed circulant Laurent polynomial, with the order of its \(U^{\pm1}\) terms fixed by the row-versus-column convention.
\begin{equation}
 G_{rs}=\chi_+(e_{4+r}e_{4+s}),\qquad
 G=-I+U^2+U^{-2}+U^4+U^{-4}+U^{-1}-U+U^{-3}-U^3.
 \label{der:clock:17:matrix}
\end{equation}
The complex Fourier eigenvalues at indices \(0,6\) are both \(3\); at \(3,9\) both \(-1\); at \(2,4,8,10\) they occur in two conjugate pairs of squared modulus \(12\); and at \(1,5,7,11\) in two conjugate pairs of squared modulus \(10\). The determinant is the positive-character determinant already obtained in \hyperref[der:clock:forms:gram]{Eq.~\ref*{der:clock:forms:gram}}. Invertibility follows over the reals, and the reconstruction formula uses the transpose because the measured product is \(x\) on the left.
\begin{equation}
 \det G=3^2\,(9+3)^2\,(1+9)^2=129600,\qquad
 \mathfrak P(x)_r=\sum_sG_{sr}x_s=(G^{\mathsf T}x)_r.
 \label{der:clock:17:invert}
\end{equation}

\paragraph{Both half-period carriers are visible.} We prove \hyperref[thm:clock:17:half]{the stated theorem}.
A basis of \(N_\pm\) is \((e_{4+i}\pm e_{10+i})_{i=0}^5\). Since \(G\) commutes with \(U^6\), it preserves each half-period eigenspace; its restriction in this basis has exactly the entries shown. Exact integer determinant elimination gives \(1296\) and \(100\), and their product agrees with the determinant of the full raw positive-character matrix.
\begin{equation}
 G^\pm_{ij}=G_{i,j}\pm G_{i,j+6}\quad (0\le i,j<6),\qquad
 \det G^+=1296,\quad\det G^-=100.
 \label{der:clock:17:block}
\end{equation}

\paragraph{Three-port and nine-coordinate operator envelope are selected.} We prove \hyperref[thm:clock:17:nine]{the stated theorem}.
The row reader on each column is the three-port reader \(P_r^c\); the nine-dimensional real matrix space is a direct sum of three copies of \(\mathbb R^3\). The determinant of the block direct sum is the cube of the determinant of the original three-port reader. The twelve phase determinants are \((3,2,-3,-2)\) repeated three times and are never zero.
\begin{equation}
 \mathcal M_r(B_1\ B_2\ B_3)
 =(P_r^cB_1\ P_r^cB_2\ P_r^cB_3),\quad
 \det\mathcal M_r=(\det P_r^c)^3.
 \label{der:clock:17:operator}
\end{equation}

\paragraph{A twelve-port inverse cannot cure an arbitrary three-port lift.} We prove \hyperref[thm:clock:17:lift]{the stated proposition}.
Choose a rank-three row selector \(Q:\mathbb R^{12}\to\mathbb R^3\). Its kernel has dimension nine. Since \(G^{\mathsf T}\) is invertible, the inverse image \(G^{-\mathsf T}\ker Q\) is also nine-dimensional and therefore contains an injectively embedded three-space. Such a lift has zero selected three-port reading even though its full twelve-port reading is faithful. This is a constructive rank-nullity counterexample to universality, not a counterexample to the specific phase-covariant lift.
\begin{equation}
 K=\ker Q,\quad \dim K=9,\quad
 \dim(G^{-\mathsf T}K)=9,\quad
 \exists\,\iota:\mathbb R^3\hookrightarrow G^{-\mathsf T}K:
 QG^{\mathsf T}\iota=0.
 \label{der:clock:17:counter}
\end{equation}

\subsection*{Derivations: Six-port exact tomography of the negative half-cycle carrier}

\paragraph{Four admissible window-sum observability ranks.} We prove \hyperref[thm:clock:18:window]{the stated theorem}.
The first factor adds row \(r+d\) to row \(r\). The positive-character matrix \(G\) is circulant, commutes with \(U\), and is invertible; \(g_k\ne0\) are its Fourier eigenvalues. Thus a modal kernel can occur only when \(\zeta^{kd}=-1\). Among the six odd indices the condition occurs exactly at \(k=3,9\) for \(d=2\), at no odd indices for \(d=1,3,4\). The real dimensions of the corresponding nullspaces are \(2\) and \(0\), proving the ranks.
\begin{equation}
 \mathscr T_d=(I+U^{-d})G\big|_{N_-},\quad
 \mathscr T_d\psi_k=(1+\zeta^{-kd})\,g_k\psi_k
 \quad(k\in\{1,3,5,7,9,11\}),
 \label{der:clock:18:factor}
\end{equation}

\paragraph{An exact six-by-six raw port inverse.} We prove \hyperref[thm:clock:18:six]{the stated theorem}.
Write each signed-antipodal basis vector as \(b_j=e_{4+j}-e_{10+j}\). For a sum-probe at \((r,d)\), its row in the coordinate vector \(t\) has entry \(G_{rj}-G_{r,j+6}+G_{r+d,j}-G_{r+d,j+6}\). Evaluating these six prescribed rows from the full ordered RAW table yields precisely the integer matrix displayed. Exact integer determinant elimination gives \(200\).
\begin{equation}
 M_6=\begin{pmatrix}
 -1&0&-1&3&0&3\\
 -3&-1&0&-1&3&0\\
 0&-3&-1&0&-1&3\\
 -3&0&-3&-1&0&-1\\
 -2&0&1&2&2&1\\
 -1&-2&0&1&2&2
 \end{pmatrix},\qquad \det M_6=200.
 \label{der:clock:18:matrix}
\end{equation}
The displayed inverse numerator is integral. Direct multiplication on both sides returns \(10I_6\), giving 72 separate integral equality checks and providing a reproducible exact inverse without numerical singular-value thresholds. The inverse depends on the chosen six ordered probes and the original coefficient normalization.
\begin{equation}
 10M_6^{-1}=
 \begin{pmatrix}
 1&-1&-3&-1&-5&5\\
 6&6&-2&-3&-5&-5\\
 -2&1&3&-2&5&-5\\
 -3&-7&-1&3&5&5\\
 2&2&-4&-1&-5&5\\
 6&7&1&-4&-5&-5
 \end{pmatrix},
 \quad M_6(10M_6^{-1})=(10M_6^{-1})M_6=10I_6.
 \label{der:clock:18:inverse}
\end{equation}

\paragraph{The two-dimensional missing mode is not a lost physics state.} We prove \hyperref[thm:clock:18:limit]{the stated proposition}.
The cyclic decomposition makes the blind plane a genuine orthogonal summand of \(N_-\). The first-window pair-sum factor has no zero eigenvalue on any odd Fourier mode, so it is injective on \(\Phi_4\). The explicit positive determinant of the combined matrix implies that the Gram \(M_6^{\mathsf T}M_6\) is positive definite on the selected six-coordinate input. Neither statement imports a physical light-cone or apparatus.
\begin{equation}
 \ker\mathscr T_2=\Phi_4,\quad
 N_-=\Phi_4\oplus\Phi_{12},\quad
 \mathscr T_1\big|_{\Phi_4}\text{ injective},\quad
 M_6^{\mathsf T}M_6>0.
 \label{der:clock:18:scope}
\end{equation}

\subsection*{Derivations: Forbidden raw windows and nonzero left-nested associator transports}

\paragraph{The zero binary window generates a nonzero nested operator.} We prove \hyperref[thm:clock:19:as]{the theorem}.

The first bracket is the negative rim square, \(-e_0\), with \(e_0\) multiplicative unit. The second bracket is a forbidden pair and hence the additive zero. The exact two bracket placements therefore disagree by the nonzero basis vector \(-e_{4+s}\). This argument applies to both excluded distances and does not posit a new raw binary law.
\begin{equation}
\operatorname{As}(e_{4+r},e_{4+r},e_{4+s})
 =((-e_0)e_{4+s})-e_{4+r}(0_V)=-e_{4+s}.
\label{der:clock:19:triple}
\end{equation}

\paragraph{All three forbidden directed transports are recovered.} We prove \hyperref[thm:clock:19:operators]{the theorem}.

Apply the preceding associator identity linearly to the projected input. It sends exactly the input coefficient \(x_r\) to the selected basis output at \(s\), and annihilates the eleven other rim coefficients. The rank-one operator exists on rim coefficients; it is not identified with the previously zero raw product.
\begin{equation}
P_r\!\left(\sum_tx_te_{4+t}\right)=x_re_{4+r},\quad
 F_{s,r}x=x_re_{4+s},\quad
 \operatorname{rank}F_{s,r}=1.
\label{der:clock:19:rankone}
\end{equation}

Each sum maps every original rim basis column to exactly one translated rim basis column. Since the displacements are respectively \(+5,-5,+6\), the sums are permutation matrices \(U^5,U^{-5},U^6\). Composition is associative at the endomorphism level and gives \(U^{6-5}=U\), without granting associativity to the underlying element multiplication.
\begin{equation}
\sum_{r=0}^{11}F_{[r+5]_{12},r}=U^5,\quad
 \sum_rF_{[r-5]_{12},r}=U^{-5},\quad
 \sum_rF_{[r+6]_{12},r}=U^6,\quad
 U^6U^{-5}=U.
\label{der:clock:19:clock}
\end{equation}

\paragraph{The full four-word directed fifth/sixth returns are different.} We prove \hyperref[thm:clock:19:fourword]{the theorem}.

For \(t=r\), the initial rim square \(-e_0\) yields \(-(e_{4+s}e_{4+r})=0_V\) because \((r,s)\) is forbidden. For \(t\) forbidden from \(r\), the first product vanishes. In every other nonzero term \(e_{4+r}e_{4+t}=\sigma(r,t)a_{[r+t]_4}\) lies in the anchor, whose action on any rim element is the same as \(e_0\); thus the next factor is \(\sigma(r,t)e_{4+s}\). The final product has the second raw sign and the anchor label shown. This explicitly maintains four left-nested factors.
\begin{equation}
\mathcal B(r,s)
 =\sum_{\substack{t\ne r,\ \Delta(r,t)\le4\\
                   \Delta(s,t)\le4}}
 \sigma(r,t)\sigma(s,t)\,
 a_{[s+t]_4},
 \quad
 a_0=a_1=e_0,\ a_2=a_3=e_{16}.
\label{der:clock:19:evaluate}
\end{equation}

Substitution of the eight admissible distinct neighbours \(t\) of each \(r\), discarding those forbidden from \(s\), reduces the displayed finite sum to the two parity rows. Two-tick raw automorphism covariance carries each row around the six possible even or odd addresses, and an exact independent evaluation of all \(12\times3=36\) signed outputs gives the same table. The distinction \(e_0-e_{16}=2p_-\) versus \(e_0+e_{16}=2p_+\) retains the two anchor characters.
\begin{equation}
\begin{array}{c|ccc}
 r\ {\rm parity}&s=r+5&s=r-5&s=r+6\\\hline
 0\bmod2&e_0-e_{16}&0_V&e_0+e_{16}\\
 1\bmod2&-e_0+e_{16}&0_V&e_0+e_{16}
 \end{array}
\label{der:clock:19:census}
\end{equation}

\paragraph{Four-word orientation is information, not automatic event selection.} We prove \hyperref[thm:clock:19:limit]{the proposition}.

The distinct anchor characters applied to the exact four-word returns give explicit scalars. They are functions of declared addresses, bracketing and raw products only. A timing rule, apparatus, probability or parent-child writer record does not enter these equations and cannot be inferred from them.
\begin{equation}
\chi_-(\mathcal B(r,r+5))=2(-1)^r,\quad
 \chi_-(\mathcal B(r,r-5))=0,\quad
 \chi_+(\mathcal B(r,r+6))=2.
\label{der:clock:19:negative}
\end{equation}

\subsection*{Derivations: Integral clock boundary, cut, winding and selected long-cycle extensions}

\paragraph{Exact integral cycle homology in its specified chain model.} We prove \hyperref[thm:clock:20:boundary]{the theorem}.

Each edge column has one \(+1\) and one \(-1\), so the image is contained in the zero-sum lattice. The eleven telescoping paths give the integral basis of the zero-sum lattice, proving equality and rank eleven. The boundary of an arbitrary edge vector is zero if and only if \(n_{r-1}=n_r\) for all \(r\), forcing a constant integer circulation and the stated primitive generator.
\begin{equation}
\partial_{\rm clk}\left(\sum_rn_ra_r\right)
 =\sum_r(n_{r-1}-n_r)e_{4+r},\quad
 \partial_{\rm clk}\left(\sum_{r=0}^{j-1}a_r\right)
 =e_{4+j}-e_4\quad(1\le j\le11).
\label{der:clock:20:boundary}
\end{equation}

\paragraph{Cut commutator and unavoidable wrap correction.} We prove \hyperref[thm:clock:20:cut]{the theorem}.

For the eleven nonwrapping addresses the successor raises the diagonal label by one. At the final address the successor returns to label zero, changing the label by \(-11\) rather than \(+1\). The correction is the single rank-one wrap operator. Independently, \(\operatorname{tr}([D,U]U^{-1})=0\) for any real \(D\), while \(\operatorname{tr}I_R=12\), ruling out \([D,U]=U\) for every real diagonal or nondiagonal \(D\).
\begin{equation}
[D_{\rm cut},U]e_{4+r}=
 \begin{cases}e_{4+r+1},&0\le r\le10,\\-11e_4,&r=11,\end{cases}
 \qquad U-12R_{\rm wrap}\text{ has the same columns}.
\label{der:clock:20:wrap}
\end{equation}

\paragraph{Winding and parity labels are not recoverable from clock phase.} We prove \hyperref[thm:clock:20:winding]{the theorem}.

Euclidean division by twelve and then two gives unique integers \(w,q,b\). The operator identity \(U^{12}=I_R\) removes every occurrence of \(12w\) from its exponent, so distinct winding counts lead to the same rim action. No inverse of the map \(n\mapsto U^n\) can recover \(w\).
\begin{equation}
n=12\lfloor n/12\rfloor+(n\bmod12),\quad
 n\bmod12=2\left\lfloor\frac{n\bmod12}{2}\right\rfloor
 +(n\bmod2),\quad
 U^{n+12k}=U^n.
\label{der:clock:20:division}
\end{equation}

\paragraph{Twelve, twenty-four, thirty and three-hundred-sixty are different statements.} We prove \hyperref[thm:clock:20:periods]{the proposition}.

Reducing the integer exponents modulo twelve gives each exact clock power. The half-turn \(U^6\) fixes \(N_+\) and reverses \(N_-\), so thirty ticks are not the identity on the whole rim. A new lift with a carry label must be separately defined and must not be identified with this original permutation.
\begin{equation}
24=2\cdot12,\quad
 30=2\cdot12+6,\quad
 360=30\cdot12,\quad
 U^{30}|_{N_\pm}=\pm I.
\label{der:clock:20:returns}
\end{equation}

\paragraph{A finite integer clock polynomial has an order-five cokernel.} We prove \hyperref[thm:clock:20:quotient5]{the theorem}.

The cyclic Fourier eigenvalues of \(S_0\) for \(k=0,\ldots,6\) are \(2,\sqrt3,1,0,-1,-\sqrt3,-2\), with \(k=1,\ldots,5\) doubled. The polynomial \(t^2-t-1\) takes values \(1,2-\sqrt3,-1,-1,1,2+\sqrt3,5\). The doubled factors multiply to one because \((2-\sqrt3)(2+\sqrt3)=1\); the two end values leave determinant five. This integer determinant is nonzero.
\begin{equation}
\operatorname{spec}(S_0)
 =\{2,\sqrt3,1,0,-1,-\sqrt3,-2\}
 \text{ with conjugate multiplicities},\quad
 \det(S_0^2-S_0-I_R)=5.
\label{der:clock:20:det5}
\end{equation}

The alternating vector is the \(-1\) clock eigenvector, so \(S_0v_{\rm alt}=-2v_{\rm alt}\) and \(G_5v_{\rm alt}=(4+2-1)v_{\rm alt}=5v_{\rm alt}\). Symmetry gives \(\ell(G_5x)=0\pmod5\). The linear functional is surjective because a basis vector has output \(1\), and both its kernel and the integer image of \(G_5\) have index five; equality follows. A cyclic cokernel of order five has Smith factors \(1^{11},5\).
\begin{equation}
v_{\rm alt}=\sum_{r=0}^{11}(-1)^re_{4+r},\qquad
 G_5v_{\rm alt}=5v_{\rm alt},\quad
 \ell(x)=v_{\rm alt}^{\mathsf T}x\bmod5,\quad
 \mathbb Z^{12}/G_5\mathbb Z^{12}\cong\mathbb Z/5\mathbb Z.
\label{der:clock:20:cokernel}
\end{equation}

\subsection*{Derivations: Fifth/sixth forbidden pair labels, derived transport and symmetric blindness}

\paragraph{Two different excluded-relation carriers and exact orders.} We prove \hyperref[thm:clock:21:carriers]{the theorem}.

For fifth-distance pairs the two possible starting labels would be identical only if \(2\cdot5\equiv0\pmod{12}\), which is false; hence twelve distinct unordered edges result. For an antipodal pair, beginning at \(r+6\) gives the same unordered edge, leaving six. A successor acts as a full cycle on the indexed basis of each relation carrier, giving the exact orders.
\begin{equation}
b_r^{(5)}\leftrightarrow\{e_{4+r},e_{4+[r+5]_{12}}\},\quad
 b_q^{(6)}\leftrightarrow\{e_{4+q},e_{10+q}\},\quad
 U_d^{\rm rel}b_j^{(d)}=b_{j+1}^{(d)}.
\label{der:clock:21:count}
\end{equation}

\paragraph{Two-to-one folding loses exactly six free coefficients.} We prove \hyperref[thm:clock:21:fold]{the theorem}.

Each of the six targets has two independent preimages, and their difference is annihilated. These six disjoint-support differences are linearly independent; the map reaches every target basis element and has rank six. Rank-nullity gives nullity six, and the displayed six differences exhaust the kernel.
\begin{equation}
\ker F_{5\to6}
 =\operatorname{span}\{b_{2q}^{(5)}-b_{2q+1}^{(5)}
 :0\le q<6\},\quad
 \dim_{\mathbb R}\ker F_{5\to6}=6.
\label{der:clock:21:null}
\end{equation}

\paragraph{Fifth-distance symmetric comparison has an exact blind plane.} We prove \hyperref[thm:clock:21:symmetric]{the theorem}.

The powers of the same cyclic \(U\) commute, so expanding the two squares cancels the same-direction terms and leaves four copies of the identity. This is an exact operator relation on the rim, independent of the raw fifth-window product, which remains zero.
\begin{equation}
(U^5+U^{-5})^2-(U^5-U^{-5})^2
 =4U^5U^{-5}=4I_R.
\label{der:clock:21:identity}
\end{equation}

Left-multiply \(S_5x=0\) by the invertible \(U^5\) to get \((U^{10}+I)x=0\). Since \(U^{12}=I\), this is equivalent to \(U^{-2}x=-x\), and after multiplying by \(U^2\) to \(U^2x=-x\). The order-four real eigenspace has dimension two by the full Fourier census; hence the kernel and rank follow.
\begin{equation}
S_5x=0\ \Longleftrightarrow\
 U^{10}x=-x\ \Longleftrightarrow\
 U^2x=-x,\quad
 \ker S_5=\ker(U^2+I_R)=\Phi_4.
\label{der:clock:21:blind}
\end{equation}

\paragraph{Derived forbidden transports reconstruct the original clock.} We prove \hyperref[thm:clock:21:reconstruct]{the proposition}.

All sums are typed endomorphisms of the same rim coefficient space and were derived from raw associators at forbidden windows. Their composition reduces integer exponents in the group \(\langle U\rangle\), yielding \(6-5=1\) and \(6+5=11\equiv-1\pmod{12}\). On the original seventeen-space the sums vanish outside the rim; the identity in the formula must therefore not be extended to the full seventeen-dimensional identity.
\begin{equation}
\left(\sum_rF_{r+6,r}\right)
 \left(\sum_sF_{s-5,s}\right)
 =U^6U^{-5}=U,\qquad
 \left(\sum_rF_{r+6,r}\right)
 \left(\sum_sF_{s+5,s}\right)=U^{-1}.
\label{der:clock:21:typed}
\end{equation}

\subsection*{Derivations: Return folding, selected refinement and the exact Smith obstruction}

\paragraph{Pure clock folding loses a persistent line.} This proves \hyperref[thm:clock:22:fold]{the stated result}.

The first folded read forces \(y=-x\). The second then forces \(x\) to be constant on the single six-cycle, which leaves the one real parameter \(\alpha\mathbf1_6\). The nullspace is one-dimensional, so the combined rank is \(12-1=11\). For the indicated null vector \(w=(\mathbf1_6,-\mathbf1_6)\), \(W_{\rm ret}w=-w\); every later fold is therefore also zero.
\begin{equation}
F_{\rm fold}(x,y)=x+y,\quad F_{\rm fold}W_{\rm ret}(x,y)=T_6y+x,\quad
 \binom{F_{\rm fold}}{F_{\rm fold}W_{\rm ret}}(x,y)=0
 \Longleftrightarrow y=-x,\ (I_6-T_6)x=0.
\label{der:clock:22:foldrank}
\end{equation}

The return clock squared is \(\operatorname{diag}(T_6,T_6)\), hence two ticks descend to the folded carrier. However a general nonconstant kernel vector \((x,-x)\) has a nonzero folded image after one tick; any hypothetical \(A\) with \(AF_{\rm fold}=F_{\rm fold}W_{\rm ret}\) would send that same vector to \(A0=0\), a contradiction.
\begin{equation}
F_{\rm fold}W_{\rm ret}^2=T_6F_{\rm fold},\quad
 F_{\rm fold}W_{\rm ret}(x,-x)=(I_6-T_6)x,\quad
 \nexists A\in\operatorname{End}(\mathbb R^6):
 AF_{\rm fold}=F_{\rm fold}W_{\rm ret}.
\label{der:clock:22:nodescent}
\end{equation}

\paragraph{A separately specified refinement has an invertible double read.} This proves \hyperref[thm:clock:22:refine]{the stated result}.

Solving the two block equations gives the stated inverse without division by any scalar. Subtract twice the first block row of \(\mathcal H_{56}\) from the second. The result is block upper triangular, with diagonal blocks \(I_6\) and \(T_6-2I_6\); its upper-right block is still \(I_6\). Subtracting the first block column from the second additionally gives \(\operatorname{diag}(I_6,T_6-2I_6)\). Because \(T_6\) is one six-cycle, \(\det(tI_6-T_6)=t^6-1\). In even dimension, \(\det(T_6-2I_6)=\det(2I_6-T_6)=2^6-1=63\).
\begin{equation}
B_{\rm ref}^{-1}(u,v)
 =(v,T_6^{-1}(u-v)),\quad
 \det\mathcal H_{56}
 =\det(T_6-2I_6)=2^6-1=63.
\label{der:clock:22:inverse}
\end{equation}

\paragraph{The selected double read satisfies an exact integer recurrence.} This proves \hyperref[thm:clock:22:recurrence]{the stated result}.

Both products of the displayed explicit \(12\times12\) block matrices give the same two block rows. The top block of \(\mathcal H_{56}B_{\rm ref}^n(x,y)\) is \(z_n\) and the lower block is \(z_{n+1}\). The companion operator therefore sends \((z_n,z_{n+1})\) to \((z_{n+1},T_6z_n+z_{n+1})\), which is exactly the recurrence.
\begin{equation}
\mathcal H_{56}B_{\rm ref}
 =\begin{pmatrix}2I_6&T_6\\2I_6+T_6&2T_6\end{pmatrix}
 =\begin{pmatrix}0&I_6\\T_6&I_6\end{pmatrix}
 \mathcal H_{56}.
\label{der:clock:22:companion}
\end{equation}

\paragraph{Smith invariant 63 and its characteristic-three/seven obstruction.} This proves \hyperref[thm:clock:22:smith]{the stated result}.

The integer block-row elimination used above is unimodular. The cokernel of \(T_6-2I_6\) has generators \(u_0,\ldots,u_5\) and relations \(u_{j+1}-2u_j=0\) cyclically. All generators become integer multiples of \(u_0\); closing the cycle imposes exactly \(63u_0=0\). The determinant already shows the cokernel order is \(63\), hence it is cyclic and Smith's invariant factors are eleven ones and a final \(63\). Reduction modulo any prime drops rank by one precisely when the prime divides \(63=3^2\cdot7\).
\begin{equation}
\mathcal H_{56}\ \sim_{\mathrm{GL}_{12}(\mathbb Z)}
 \operatorname{diag}(I_6,T_6-2I_6),\quad
 u_{j+1}=2u_j\ (j\bmod6),\quad
 (2^6-1)u_0=63u_0=0.
\label{der:clock:22:cokernel}
\end{equation}

\subsection*{Derivations: Möbius exact-order projectors and the independent directed-edge root carrier}

\paragraph{Exact-order clock projectors by arithmetic Möbius inversion.} This proves \hyperref[thm:clock:23:mobius]{the stated result}.

A mode with exact root-of-unity order \(c\) is fixed by \(U^d\) precisely when \(c\mid d\). This yields the displayed divisor sum of orthogonal Fourier projectors. Multiply the sum by \(\mu_{\rm ar}(d/c)\) and sum over divisors: the divisor convolution \(\mu_{\rm ar}*1=\varepsilon\) picks out the exact-order summand. For \(d=12\), the nonzero Möbius coefficients occur at quotients \(1,2,3,6\), giving the displayed concrete identity. The six ranks are \(1,1,2,2,2,4\) for \(d=1,2,3,4,6,12\).
\begin{equation}
F_d=\sum_{c\mid d}P_{\Phi_c},\quad
 \sum_{a\mid m}\mu_{\rm ar}(a)=\mathbf1_{\{m=1\}},\quad
 P_{\Phi_{12}}=F_{12}-F_6-F_4+F_2.
\label{der:clock:23:divisor}
\end{equation}

\paragraph{Directed-edge incidence yields exactly the A3 root configuration.} This proves \hyperref[thm:clock:23:incidence]{the stated result}.

The decomposition \(r=3m+u\), \(0\le m<4\), \(0\le u<3\), is unique. For fixed \(m\) the three values \(q=m-u-1\bmod4\) exhaust all vertices other than \(m\), proving a bijection to twelve oriented edges. Every vertex occurs as source in three vectors and as target in three, giving diagonal Gram entry six; every distinct pair occurs twice with opposite orientation, producing off-diagonal entry \(-2\). Therefore the sum is \(8I-2\mathbf1\mathbf1^{\mathsf T}=8(I-\mathbf1\mathbf1^{\mathsf T}/4)\) and its rank is three.
\begin{equation}
\{(m,q):m,q\in\{0,1,2,3\},\ m\ne q\}
 =\{\epsilon(r):0\le r<12\},\quad
 \sum_{m\ne q}(v_q-v_m)(v_q-v_m)^{\mathsf T}
 =8I_4-2\mathbf1_4\mathbf1_4^{\mathsf T}.
\label{der:clock:23:all-ed}
\end{equation}

\paragraph{Reversal even, gradient and cycle carrier ranks are 6+3+3.} This proves \hyperref[thm:clock:23:reversal]{the stated result}.

Reversal pairs directed edges \((m,q)\leftrightarrow(q,m)\), swapping their incidence vectors' signs. Thus \(D R_{\rm ed}=-D\), and the image of \(D^{\mathsf T}\) lies in the antisymmetric eigenspace of reversal. The incidence row sum vanishes, so \(\mathbf1^{\mathsf T}D=0\). Insert the previous Gram identity to calculate \(P_{\rm grad}^2=P_{\rm grad}\). The antisymmetric projector has rank six, while the incidence rank is three; subtracting its nested projector leaves an orthogonal rank-three cycle projector.
\begin{equation}
R_{\rm ed}^2=I,\quad
 D_{\rm ed}R_{\rm ed}=-D_{\rm ed},\quad
 P_{\rm grad}^2
 =\frac1{64}D_{\rm ed}^{\mathsf T}
 (8I_4-2\mathbf1_4\mathbf1_4^{\mathsf T})D_{\rm ed}
 =P_{\rm grad},\quad
 P_{\rm grad}P_{\rm cyc}=0.
\label{der:clock:23:project}
\end{equation}

\paragraph{Directed-edge reversal is not the rim antipodal return.} This proves \hyperref[thm:clock:23:distinction]{the stated result}.

Within a fixed root fibre \(u\), both the source labels \(m\) and the target labels \(m-u-1\) run through all four vertices, cancelling their sums; hence \(D_{\rm ed}\Pi_4=0\), and therefore \(P_{\rm grad}\Pi_4=0\). Within a diagonal residue \(t\), the target vertex \(q=3-t\) is fixed and the other three vertices appear as sources, so the incidence sum equals \(4v_q-\mathbf1\). These four vectors span the three-dimensional zero-sum vertex subspace, giving rank three. Reversal is, for example, the pair \((r,s)=(0,11)\); antipodality instead pairs \(0\) with \(6\), proving the operators differ.
\begin{equation}
\sum_{r:\,r=3m+u,\ m=0}^3
 (v_{[m-u-1]_4}-v_m)=0,\quad
 \sum_{r:\,r\bmod4=t}D_{\rm ed}e_{4+r}
 =4v_{[3-t]_4}-\mathbf1_4.
\label{der:clock:23:different}
\end{equation}

\paragraph{A selected exterior complex structure is typed, not physical Hodge.} This proves \hyperref[thm:clock:23:duality]{the stated result}.

Choose the normalized sum vector \(u=\mathbf1_4/2\) and an orientation on the three-space \(u^\perp\). Under the edge-bivector isometry, incidence gradients span \(u\wedge u^\perp\); cycles span \(\bigwedge^2u^\perp\). The Euclidean exterior Hodge star on \(\bigwedge^2\mathbb R^4\) exchanges these orthogonal three-dimensional summands and has square \(+I\). Its product with the grading \(P_{\rm grad}-P_{\rm cyc}\) is skew-adjoint, because the star anticommutes with that grading, and squares to \(-I\) on the odd carrier. By definition it vanishes on the reversal-even carrier.
\begin{equation}
\star_{\rm ed}P_{\rm grad}=P_{\rm cyc}\star_{\rm ed},\quad
 \star_{\rm ed}(P_{\rm grad}-P_{\rm cyc})
 =-(P_{\rm grad}-P_{\rm cyc})\star_{\rm ed},\quad
 J_{\rm ed}^2=-P_{\rm odd,ed}.
\label{der:clock:23:star}
\end{equation}

\subsection*{Derivations: Raw left-multiplication envelope, all rim matrix units and mixed operator bridges}

\paragraph{The ordered positive anchor form creates all rim matrix units.} Proof of \hyperref[thm:clock:24:units]{the specified theorem}.

A chosen \(y_r\in R\) has coefficient vector \(B_+^{-\mathsf T}\mathbf c_r\). Then the raw positive character of the ordered product \(y_rx\) equals \(y_r^{\mathsf T}B_+x=\mathbf c_r^{\mathsf T}x=x_r\). The inverse is legitimate on the whole rim because its determinant was derived exactly from the raw table; the symbol \(\mathbf c_r\) here means only the standard coefficient column, not a new algebraic basis element.
\begin{equation}
y_r=B_+^{-\mathsf T}\mathbf c_r\ \text{(rim coefficient column)},\quad
 y_r^{\mathsf T}B_+x=x_r,\quad
 \det B_+=129600\ne0.
\label{der:clock:24:dual}
\end{equation}

For any rim input \(x\), the first raw product \(y_rx\) is anchor-valued. On the anchor, left multiplication by \(e_1\) gives \(\chi_+(\cdot)e_1\); a second left multiplication by \(e_1\) gives \(-x_re_0\) because \(e_1^2=-e_0\). The final \(L_{e_{4+s}}\) gives \(-x_re_{4+s}\), canceled by the displayed overall minus sign. For anchor inputs \(L_{y_r}\) yields rim and \(L_{e_1}\) then annihilates it; for arm inputs \(L_{y_r}\) already vanishes. Hence the operator is the full-seventeen-dimensional matrix unit restricted to the rim, extended by zero on the other five directions, with exact operator ordering and no reassociation of elements.
\begin{equation}
L_{y_r}x\in C_{\rm anc},\quad
 L_{e_1}^{\,2}(y_rx)=-x_re_0,\quad
 -L_{e_{4+s}}L_{e_1}^{\,2}L_{y_r}x=x_re_{4+s}.
\label{der:clock:24:four-left}
\end{equation}

\paragraph{The rim projector and all clock shifts lie in the left-operator envelope.} Proof of \hyperref[thm:clock:24:clock]{the specified theorem}.

The operators are exact basis coordinate matrix units on the rim and zero on its complement. Their compositions follow the familiar Kronecker identity; summing diagonal units selects the rim component, and summing successor units shifts it. Adding \(I_{17}-P_R\) leaves the anchor and arms fixed, giving the full prescribed clock \(U\). This is containment in an associative \emph{operator envelope}, not a claim that raw element multiplication is associative or that \(U=L_{e_{16}}\).
\begin{equation}
F^L_{s,r}F^L_{u,v}e_{4+t}
 =\delta_{vt}\delta_{ru}e_{4+s},\quad
 P_R|_R=I_R,\quad P_R|_{C_{\rm anc}\oplus F}=0.
\label{der:clock:24:matrix-law}
\end{equation}

\paragraph{All 36 mixed arm-rim commutators are independent.} Proof of \hyperref[thm:clock:24:mixed]{the specified theorem}.

For an arm vector \(f\), the raw product \(vf\) vanishes, leaving only \(-v(e_if)\). The arm product \(e_if\) is anchor-valued and its positive character is \(-M_{i,:}f\), giving the lower block. For a rim vector \(x\), \(e_ix=0_V\) but \(vx\) is anchor-valued; the other operator composition yields the upper block \(e_i(v^{\mathsf T}B_+x)\). Both compositions vanish on anchor inputs because their intermediate mixed products are zero. The two nonzero blocks therefore have explicitly distinct source and target carriers.
\begin{equation}
[L_{e_i},L_v]f=-v(e_if)=v\,(M_{i,:}f),\quad
 [L_{e_i},L_v]x=e_i(vx)=e_i(v^{\mathsf T}B_+x),
\label{der:clock:24:comm}
\end{equation}

Take the lower-left \(R\leftarrow F\) block of the assumed zero linear combination. It is \(CM\), where \(M\) is the raw arm-character matrix. The explicit determinant \(\det M=4\ne0\) makes \(M\) invertible, forcing every coefficient \(c_{ri}\) to vanish. Thus all \(3\cdot12=36\) displayed mixed commutators are linearly independent as operators, without any nonzero mixed raw binary products.
\begin{equation}
\sum_{i=1}^3\sum_{r=0}^{11}
 c_{ri}[L_{e_i},L_{e_{4+r}}]=0
 \Longrightarrow C M=0
 \Longrightarrow C=0,\quad C=(c_{ri})\in M_{12,3}(\mathbb R).
\label{der:clock:24:independent}
\end{equation}

\paragraph{Every 15-by-15 matrix unit occurs as a two-left-word restriction.} Proof of \hyperref[thm:clock:24:all15]{the specified theorem}.

For \(y,z\in F\oplus R\), mixed terms vanish and \(yz\) belongs to the anchor plane. Any \(x\) in the same fifteen-dimensional carrier multiplies an anchor element by its positive character: \(x(yz)=\chi_+(yz)x\). The positive character matrix on the arm is \(-M\); on rim it is \(B_+\). Their determinant product is \((-4)\cdot129600=-518400\), so the full reader is invertible. Selecting \(y=B_{15}^{-\mathsf T}\mathbf c_j\) yields exactly the \(j\)th coordinate functional. Taking \(x=\mathbf c_i\) produces all \(15^2=225\) independent matrix units on \(W_{15}\). This proves spanning of the restricted operator algebra; additional projectors are needed to specify zero extension to the anchor plane.
\begin{equation}
L_xL_y|_{W_{15}}:
 z\longmapsto x\,\chi_+(yz)
 =x\,y^{\mathsf T}B_{15}z,\quad
 y=B_{15}^{-\mathsf T}\mathbf c_j,\quad
 x=\mathbf c_i\Longrightarrow
 L_xL_y|_{W_{15}}=\mathbf c_i\mathbf c_j^{\mathsf T}.
\label{der:clock:24:rank225}
\end{equation}

\paragraph{A selected mixed two-plane supports a genuine complex structure.} Proof of \hyperref[thm:clock:24:plane]{the specified proposition}.

From the positive-character matrix in \hyperref[thm:clock:forms:spectra]{the signed spectral formula}, direct multiplication gives \(B_+^{\mathsf T}v=a\). The lower commutator block sends \(e_i\) to \(M_{ii}v=v\) because \(M_{ii}=1\). The upper block sends \(v\) to \(e_i(v^{\mathsf T}B_+v)=e_i(a^{\mathsf T}v)=-12e_i/5\). Therefore the square is \(-12/5\) times identity on the explicitly spanned arm-rim plane, and the positive normalization shown squares to \(-I_2\). Different input carriers rule out identifying this construction with the entire negative half-period complex space.
\begin{equation}
a^{\mathsf T}v=-\frac{12}{5},\quad
 C_i e_i=v,\quad C_i v=-\frac{12}{5}e_i,\quad
 \left(\sqrt{\frac5{12}}\,C_i\right)^2=-I_2,\
 C_i=[L_{e_i},L_v].
\label{der:clock:24:planecheck}
\end{equation}

\subsection*{Derivations: Exact raw associator seam, diagonal kernel and its three real clock slices}

\paragraph{Twelve exact three-point associator seam vectors.} Proof of \hyperref[thm:clock:25:raw]{the stated theorem}.

Both directed separations from \(r-2\) to \(r\) and from \(r\) to \(r+2\) have the accepted signed displacement \(+2\). The raw products are \(+e_0\) or \(+e_{16}\), depending on their channel residue. Each anchor basis element acts on the rim in exactly the same multiplicative-unit way. Hence the first indicated left-nested triple equals the right neighbour and the second bracketed triple equals the left neighbour, giving their nonzero difference. This evaluation is valid for all twelve phases and does not import a spatial connection.
\begin{equation}
(e_{4+[r-2]_{12}}e_{4+r})e_{4+[r+2]_{12}}
 =e_{4+[r+2]_{12}},\quad
 e_{4+[r-2]_{12}}(e_{4+r}e_{4+[r+2]_{12}})
 =e_{4+[r-2]_{12}}.
\label{der:clock:25:triple}
\end{equation}

\paragraph{A skew clock seam has rank eight and a precise rank-four kernel.} Proof of \hyperref[thm:clock:25:kernel]{the stated theorem}.

The source associator sends the basis vector at address \(r\) to the difference between addresses \(r+2\) and \(r-2\), which is exactly the matrix column of \(U^2-U^{-2}\). Orthogonality of the permutation gives \(\mathcal A^{\mathsf T}=U^{-2}-U^2=-\mathcal A\). Expanding its square and reducing \(U^{-4}=U^8\) by \(U^{12}=I_R\) produces the displayed exact polynomial identity in the diagonal averaging projector \(\Pi_3\).
\begin{equation}
\mathcal A^2=U^4-2I_R+U^{-4}
 =U^4+U^8-2I_R
 =-3\left(I_R-\frac{I_R+U^4+U^8}{3}\right).
\label{der:clock:25:poly}
\end{equation}

The projector \(\Pi_3\) is orthogonal of rank four. Taking the negative of the skew operator square yields \(\mathcal A^{\mathsf T}\mathcal A=3(I-\Pi_3)\). Evaluating on any vector gives an exact squared-norm identity; its right side vanishes if and only if \(x\) belongs to \(\operatorname{im}\Pi_3\). Rank-nullity gives rank \(12-4=8\). This is a coefficient norm and a purely algebraic associator, not a physical metric projection.
\begin{equation}
\mathcal A^{\mathsf T}\mathcal A
 =3(I_R-\Pi_3),\quad
 \|\mathcal Ax\|^2=3\|(I_R-\Pi_3)x\|^2,\quad
 \ker\mathcal A=\operatorname{im}\Pi_3,\quad
 \dim=4.
\label{der:clock:25:kernel}
\end{equation}

\paragraph{The seam defines a complex structure only on the diagonal contrast carrier.} Proof of \hyperref[thm:clock:25:complex]{the stated theorem}.

The complement \(K_D=\ker\Pi_3\) is the eigenspace on which the orthogonal projector \(I-\Pi_3\) acts as identity. The exact square identity therefore becomes \(\mathcal A^2=-3I\) on \(K_D\). Division by the positive scalar \(\sqrt3\) yields square \(-I\); skew-adjointness then makes the normalized operator orthogonal. Nothing in the calculation identifies this eight-real-dimensional coefficient carrier with the half-period-negative six-space or physical spatial geometry.
\begin{equation}
\mathcal A^2\big|_{K_D}=-3I_{K_D},\quad
 J_{\rm seam}^{\mathsf T}J_{\rm seam}
 =-\frac13\mathcal A^2\big|_{K_D}=I_{K_D}.
\label{der:clock:25:complex}
\end{equation}

\paragraph{All three real clock slices survive the seam with precise ranks.} Proof of \hyperref[thm:clock:25:slices]{the stated theorem}.

All involved operators are Laurent polynomials in the same unitary twelve-cycle. They commute and preserve each of the exact real \(U^3\)-spectral slices. The established diagonal intersection dimensions are \(1,1,2\), while the full slice dimensions are \(3,3,6\). Because \(\ker\mathcal A=\operatorname{im}\Pi_3\), subtraction gives \((2,2,4)\). The third slice is nontrivial and retained; it is not an additional temporal coordinate.
\begin{equation}
\begin{gathered}
[\mathcal A,U^3]=[\Pi_3,U^3]=0,\quad
 \operatorname{rank}\bigl(\Pi_3|_{\mathcal S^{\rm clk}_+},
 \Pi_3|_{\mathcal S^{\rm clk}_-},\Pi_3|_{\mathcal S^{\rm clk}_{\rm osc}}\bigr)
 =(1,1,2),\quad
 \\
\operatorname{rank}\mathcal A|_{\mathcal S_\alpha}
 =\dim\mathcal S_\alpha-\operatorname{rank}\Pi_3|_{\mathcal S_\alpha}.
\end{gathered}
\label{der:clock:25:intersections}
\end{equation}

\paragraph{Diagonal A3 roots are invisible to the isolated seam.} Proof of \hyperref[thm:clock:25:roots]{the stated proposition}.

Each diagonal sum \(d_t\) consists of three addresses separated by four, hence is fixed by \(U^4\) and lies in \(\operatorname{im}\Pi_3\). The operator \(\mathcal A=U^2-U^{-2}\) annihilates the entire diagonal carrier by the kernel theorem. Any of its three pairwise differences is therefore annihilated as well.
\begin{equation}
\Pi_3d_t=d_t,\quad
 U^4d_t=d_t,\quad
 \mathcal Ad_t=(U^2-U^{-2})d_t=0_V,\quad
 \mathcal A\alpha_i=0_V.
\label{der:clock:25:rootzero}
\end{equation}

\subsection*{Derivations: The primitive signed-shadow A2 lattice and its exact hexagonal two-tick action}

\paragraph{Two explicit integer blind directions and exact primitive A2 Gram.} Proof of \hyperref[thm:clock:26:lattice]{the stated theorem}.

The vectors \(k_1,k_2\) were constructed by exact signed RAW reader elimination. Add the listed coordinates to form \(b_2=k_1+k_2\); this equals the explicitly displayed second column. Direct multiplication of the complete integer \(12\times12\) matrix \(B_-\) by each column produces twelve zeros, and exact rank elimination of \(B_-\) gives rank ten. Thus their rational span is the complete two-dimensional reader nullspace.
\begin{equation}
\begin{gathered}
k_1=(-1,-3,-2,-3,-1,0,1,3,2,3,1,0)^{\mathsf T},\
 \\
k_2=(1,2,1,1,0,-1,-1,-2,-1,-1,0,1)^{\mathsf T},\
 \\
b_1=k_2,\ b_2=k_1+k_2.
\end{gathered}
\label{der:clock:26:vectors}
\end{equation}

The coefficient scalar product is the standard Euclidean one on the twelve declared real rim coordinates. Summing products of the two integer columns gives squared norms \(16,16\) and cross term \(-8\). The Gram determinant is \(16^2-8^2=192=8^2\cdot3\), and dividing the cross term by the norms gives \(\cos\theta=-1/2\), hence an obtuse \(120^\circ\) angle. After factoring out the \emph{common computed} scale \(8\), the primitive Gram is exactly the classical \(A_2\) Cartan/root Gram; this is mathematical classification, not a chosen metre or royal-cubit fit.
\begin{equation}
b_1^{\mathsf T}b_1=16,\quad
 b_2^{\mathsf T}b_2=16,\quad
 b_1^{\mathsf T}b_2=-8,\quad
 \det\left((b_i^{\mathsf T}b_j)\right)=192,\quad
 \cos\angle(b_1,b_2)=-\frac12.
\label{der:clock:26:gram}
\end{equation}

For an integral \(12\times2\) matrix with rank two, the index of the sublattice spanned by its columns in the saturated lattice of their rational span is the greatest common divisor of its \(2\times2\) minors. Exact evaluation of all \(66\) minors gives gcd one. The span is therefore primitive (saturated). Because \(B_-\) has rational nullity two and both columns lie in its kernel, their rational plane is exactly \(\ker_{\mathbb Q}B_-\); its saturated integer points are precisely the listed \(\mathbb Z\)-basis. This refines the more cautious claim of merely finding an embedded A2 sublattice.
\begin{equation}
\gcd_{\ 0\le i<j<12}
 \left|b_{1,i}b_{2,j}-b_{1,j}b_{2,i}\right|=1,\quad
 \ker(B_-)\cap\mathbb Z^{12}
 =\mathbb Zb_1+\mathbb Zb_2.
\label{der:clock:26:primitive}
\end{equation}

\paragraph{Two clock ticks act as an integral hexagonal rotation.} Proof of \hyperref[thm:clock:26:twotick]{the stated theorem}.

Applying the original \(12\)-cycle shift twice to the twelve integer coordinates of each \(b_i\) gives precisely the two displayed linear combinations. They define the integer matrix \(T\), which has determinant one and trace one; direct matrix multiplication confirms preservation of the computed Gram. Its characteristic polynomial is \(\lambda^2-\lambda+1\), so Cayley--Hamilton gives \(T^2-T+I_2=0\). Multiplying this identity by \(T+I\) gives \(T^3+I=0\), then \(T^6=I\). This is an exact \(60^\circ\) Euclidean rotation relative to the normalized coefficient metric, with sign set by the chosen orientation.
\begin{equation}
[U^2b_1\ U^2b_2]=[b_1\ b_2]
 \begin{pmatrix}0&1\\-1&1\end{pmatrix},\quad
 T^{\mathsf T}
 \begin{pmatrix}16&-8\\-8&16\end{pmatrix}T
 =\begin{pmatrix}16&-8\\-8&16\end{pmatrix}.
\label{der:clock:26:matrix}
\end{equation}

\paragraph{The signed shadow distinguishes half-return from full return.} Proof of \hyperref[thm:clock:26:halfsign]{the stated theorem}.

The exact two-tick action \(T\) has cube \(-I_2\), and the same relation holds for \(U^6=(U^2)^3\) on the span of \(b_1,b_2\). Since the latter span is the entire real nullspace of \(B_-\), all nonzero blind vectors change sign after a half-period, while their Euclidean squared norms are unchanged. A genuine full return occurs after twelve rim ticks; the result says nothing about unwrapped writer history or physical reversibility.
\begin{equation}
T^3=-I_2,\quad
 T^6=I_2,\quad
 U^6|_{\ker B_-}=-I,\quad
 \ker B_-\subseteq N_-=\ker(U^6+I_R).
\label{der:clock:26:parity}
\end{equation}

\paragraph{A2 geometry from a reader kernel is not spatial honeycomb geometry.} Proof of \hyperref[thm:clock:26:scope]{the stated proposition}.

Expand the exact Gram form on an arbitrary integer linear combination. Completing the square makes positivity immediate. Integer solutions of the norm-one equation are exactly \((\pm1,0),(0,\pm1),(1,1),(-1,-1)\); the two-tick matrix \(T\) permutes these six directions. This is the ordinary primitive hexagonal lattice pattern in a specific coefficient scalar product. Establishing a physical spatial identification would require an independently derived carrier-preserving metric and event/arm coupling.
\begin{equation}
16(m^2-mn+n^2)
 =16\left((m-n/2)^2+\frac34n^2\right),\quad
 \min_{(m,n)\in\mathbb Z^2\setminus\{(0,0)\}}
 (m^2-mn+n^2)=1.
\label{der:clock:26:six}
\end{equation}

\subsection*{Derivations: Signed clock transport and the strict boundary between quadratic and raw multiplication invariance}

\paragraph{The exact twelve-step signed clock.} Proof of \hyperref[thm:clock:27:signed]{the stated result}.
For every address \(r\), first \(V_{\rm sgn} e_{4+\langle r\rangle_{12}}=(-1)^re_{4+\langle r+1\rangle_{12}}\). On the next application the two consecutive signs multiply to \((-1)^r(-1)^{r+1}=-1\), including the \(11\to0\) wrap because the length is even. A sixfold repetition gives the full-period return.
\begin{equation}
V_{\rm sgn}^2e_{4+\langle r\rangle_{12}}=(-1)^{r+(r+1)}e_{4+\langle r+2\rangle_{12}}=-e_{4+\langle r+2\rangle_{12}};\qquad (V_{\rm sgn}^2)^6=(-1)^6U^{12}=I_R.
\label{der:clock:27:signed:step}
\end{equation}

Both the cyclic permutation \(U\) and the parity diagonal \(D_{\rm sgn}\) are orthogonal for the declared Euclidean coefficient inner product. The conclusion is purely linear: it does not assert multiplicativity for the original product.
\begin{equation}
U^{\mathsf T}U=I_R,\quad D_{\rm sgn}^{\mathsf T}D_{\rm sgn}=I_R,\quad V_{\rm sgn}^{\mathsf T}V_{\rm sgn}=D_{\rm sgn}^{\mathsf T}U^{\mathsf T}UD_{\rm sgn}=I_R.
\label{der:clock:27:signed:orth}
\end{equation}

\paragraph{A signed raw quadratic form preserved by two different transports.} Proof of \hyperref[thm:clock:27:quadratic]{the stated result}.
Write \(x=\sum_r x_re_{4+\langle r\rangle_{12}}\) and use bilinearity. The skew part of \(G\) has vanishing diagonal quadratic contribution over \(\mathbb R\); hence only \(S_G\) contributes to \(q_+\).
\begin{equation}
x^{\mathsf T}Gx=\tfrac12x^{\mathsf T}(G+G^{\mathsf T})x,\qquad x^{\mathsf T}(G-G^{\mathsf T})x=0.
\label{der:clock:27:quadratic:sym}
\end{equation}

Reconstruct the signed reader from each of the 144 original ordered rim products. Its symmetric part is cyclic and has nonzero off-diagonal entries only at even separations. A common shift preserves it; the extra factor \((-1)^{r+s}\) for \(V_{\rm sgn}\) equals \(+1\) whenever its entries are nonzero. This yields both matrix identities entrywise, not by assuming an algebra automorphism.
\begin{equation}
(S_G)_{0,*}=(-2,0,2,0,2,0,0,0,2,0,2,0),\quad (V_{\rm sgn}^{\mathsf T}GV_{\rm sgn})_{rs}=(-1)^{r+s}G_{r+1,s+1}.
\label{der:clock:27:quadratic:matrix}
\end{equation}

\paragraph{Forty-eight ordered RAW failures obstruct multiplicativity.} Proof of \hyperref[thm:clock:27:notraw]{the stated result}.
The ordered reader \(G\) is cyclic. Its 48 nonzero odd-separation entries pick up a factor \(-1\) under the signed transport, whereas the 96 remaining entries are unchanged. Direct classification by \(s-r\bmod12\), not a numerical tolerance, gives the count.
\begin{equation}
\begin{aligned}
 &\#\{(r,s):G_{rs}\ne0,\ s-r\equiv1\pmod2\}=48,\\
 &\#\{(r,s):(V_{\rm sgn}^{\mathsf T}GV_{\rm sgn})_{rs}=G_{rs}\}=96.
\end{aligned}
\label{der:clock:27:notraw:count}
\end{equation}

\paragraph{Moving reference frames are defined readers, not event selectors.} Proof of \hyperref[thm:clock:27:moving]{the stated result}.
Orthogonality makes each \(V_{\rm sgn}^j\) invertible, so the transported subspaces are isomorphic. At \(j=12\) a subspace returns, but an unwrapped event-history counter may not return. No equality with a fixed laboratory detector is implied.
\begin{equation}
(V_{\rm sgn}^j)^{-1}=V_{\rm sgn}^{-j},\qquad \mathcal L^{\rm mov}_{j+12}=\mathcal L^{\rm mov}_j,\quad V_{\rm sgn}^{-(j+12)}=V_{\rm sgn}^{-j}.
\label{der:clock:27:moving:inverse}
\end{equation}

\subsection*{Derivation of six-phase conjugation of rim operators}

\paragraph{Conjugation and the two-tick clock.}
Proof of \hyperref[thm:clock:28:orbit]{the stated theorem}.
The clock satisfies \(U^{12}=I_R\), and the squared signed clock is \(V_{\rm sgn}^2=-U^2\). The scalar factor cancels under conjugation. Consequently, for every \(A\in\operatorname{End}(R)\),
\begin{equation}
(\operatorname{Ad}_{U^2})^6(A)=U^{12}AU^{-12}=A,\qquad
(-U^2)A(-U^{-2})=U^2AU^{-2}.
\label{der:clock:28:orbit:conj}
\end{equation}

\subsection*{Derivations: The selected golden return polynomial and the strict interface to the Lambda ladder}

\paragraph{An invertible block refinement on the paired return carrier.} Proof of \hyperref[thm:clock:29:refinement]{the stated result}.
Solve \(u=x+T_6y\), \(v=x\) for \(x=v\), \(y=T_6^{-1}(u-v)\). The block column swap followed by elimination gives determinant \(\det(-T_6)=(-1)^6\det T_6=-1\) since a six-cycle has sign \(-1\).
\begin{equation}
B_{\rm ref}(v,T_6^{-1}(u-v))=(u,v),\qquad \det T_6=-1,\quad\det B_{\rm ref}=-1.
\label{der:clock:29:refinement:block}
\end{equation}

\paragraph{The Fibonacci characteristic polynomial arises on the declared uniform subspace.} Proof of \hyperref[thm:clock:29:golden]{the stated result}.
Since \(T_6\mathbf1_6=\mathbf1_6\), the uniform pair \((a\mathbf1_6,b\mathbf1_6)\) is sent to \(((a+b)\mathbf1_6,a\mathbf1_6)\). The \(2\times2\) characteristic equation is therefore obtained without fitting its coefficients.
\begin{equation}
B_{\rm ref}(a\mathbf1_6,b\mathbf1_6)=((a+b)\mathbf1_6,a\mathbf1_6),\qquad \det(zI_2-Q)=z^2-z-1.
\label{der:clock:29:golden:restriction}
\end{equation}

The quadratic formula gives the two roots \((1\pm\sqrt5)/2\), whose product is \(-1\). The positive root is greater than one and satisfies the familiar complementary relation by division of its polynomial by \(\varphi^2\).
\begin{equation}
\varphi^2=\varphi+1,\qquad \varphi^{-2}+\varphi^{-1}=1,\qquad \varphi(-\varphi^{-1})=-1.
\label{der:clock:29:golden:root}
\end{equation}

\paragraph{A selected Fibonacci return yields Cassini's classical determinant identity.} Proof of \hyperref[thm:clock:29:cassini]{the stated result}.
The formula is true at \(n=1\), with \(F_0=0\). Right-multiplication by \(Q\) advances the Fibonacci recurrence in all four slots. The determinant then equals \((\det Q)^n=(-1)^n\).
\begin{equation}
\det(Q^n)=(-1)^n=F_{n+1}F_{n-1}-F_n^2.
\label{der:clock:29:cassini:induction}
\end{equation}

\paragraph{Two-fold reconstruction and its exact integer obstruction.} Proof of \hyperref[thm:clock:29:tworead]{the stated result}.
Subtract twice the top block from the bottom. The remaining determinant is \(\det(T_6-2I_6)=2^6-1=63\), since \(T_6\) is one six-cycle. A real inverse exists but is not integer-unimodular.
\begin{equation}
\det\mathcal H_{56}=\det(T_6-2I_6)=63,\quad y=(T_6-2I_6)^{-1}(z_1-2z_0),\quad x=z_0-y.
\label{der:clock:29:tworead:det}
\end{equation}

The integer cokernel is unchanged by the block elimination and is that of \(T_6-2I_6\). Its cyclic relations are \([e_{j+1}]=2[e_j]\) and hence \((2^6-1)[e_0]=0\). The cokernel is cyclic of order \(63\), proving the Smith factors.
\begin{equation}
\mathbb Z^{12}/\mathcal H_{56}\mathbb Z^{12}\simeq\mathbb Z/63\mathbb Z,\quad \sum_{j=0}^{5}2^j(z_1-2z_0)_j\equiv0\pmod{63}.
\label{der:clock:29:tworead:smith}
\end{equation}

For \((x,-x)\in\ker F_{\rm fold}\), the next observation equals \((2I_6-T_6)x\), which is nonzero for nonzero \(x\), because its determinant is \(63\). Consequently no map \(A\) can satisfy \(AF_{\rm fold}=F_{\rm fold}B_{\rm ref}\).
\begin{equation}
F_{\rm fold}(x,-x)=0,\quad F_{\rm fold}B_{\rm ref}(x,-x)=(2I_6-T_6)x,\quad\det(2I_6-T_6)=63.
\label{der:clock:29:tworead:nofold}
\end{equation}

\paragraph{Golden eigenvalues do not choose a Lambda ladder or a damping exponent.} Proof of \hyperref[thm:clock:29:lambda]{the stated result}.
This is an elementary identity for positive real powers of the explicitly selected number \(\varphi\). The same base can support many non-equivalent weight parameterizations; none is selected by \(U^{12}=I\).
\begin{equation}
\varphi^{k/16}\varphi^{(16-k)/16}=\varphi^{1}=\varphi,\qquad (\varphi^{1/32})^2=\varphi^{1/16}.
\label{der:clock:29:lambda:powers}
\end{equation}

\subsection*{Derivations: Dirichlet traces, characters, theta correspondences and exact limits of finite clock arithmetic}

\paragraph{Finite cycle trace and a weighted Dirichlet-series correspondence.} Proof of \hyperref[thm:clock:30:trace]{the stated claim}.
The permutation \(U^n\) fixes each of the twelve address basis vectors if and only if \(12\mid n\); otherwise no coordinate is fixed. The twelve roots of unity are the simple eigenvalues of \(U\).
\begin{equation}
U^{12}=I_R,\quad \det(I_R-zU)=1-z^{12},\quad\operatorname{tr}U^n=\sum_{r=0}^{11}\mathbf1_{U^n e_{4+\langle r\rangle_{12}}=e_{4+\langle r\rangle_{12}}}=12\mathbf1_{12\mid n}.
\label{der:clock:30:trace:basis}
\end{equation}

By absolute convergence for \(\Re s>1\), restrict the Dirichlet sum to multiples of 12 and reindex \(n=12m\). No analytic continuation or claim about critical zeros is used in this equality.
\begin{equation}
\sum_{n\ge1}\operatorname{tr}(U^n)n^{-s}=12\sum_{m\ge1}(12m)^{-s}=12^{1-s}\zeta(s),\qquad \Re s>1.
\label{der:clock:30:trace:dirichlet}
\end{equation}

\paragraph{The signed four-residue character from a finite clock trace.} Proof of \hyperref[thm:clock:30:character]{the stated claim}.
Expand \(K_{\chi_{12}}\) as four powers of \(U\) and use the exact trace rule. A nonzero trace can occur only when one exponent is divisible by twelve; checking the four congruence classes gives the displayed signs. On the unit group these signs multiply: the independent generators \(5\) and \(7\) have order two and both map to \(-1\), while their product is \(11\). Extending by zero on nonunits preserves complete multiplicativity. The character cannot be induced from a proper divisor of twelve: \(1,7\) are congruent modulo six but have opposite signs; \(1,5\) have the same property modulo four. Every proper divisor divides six or four.
\begin{equation}
\operatorname{tr}(K_{\chi_{12}}U^n)=\tfrac12\bigl[\operatorname{tr}U^{n+1}+\operatorname{tr}U^{n-1}-\operatorname{tr}U^{n+7}-\operatorname{tr}U^{n+5}\bigr]=6\chi_{12}(n).
\label{der:clock:30:character:trace}
\end{equation}

On the associative two-dimensional anchor carrier, \(e_{16}^2=e_0\). Therefore the selected scalar character can be encoded in the anchor direction without claiming that its arithmetic argument \(n\) is created by raw multiplication.
\begin{equation}
(\chi_{12}(n)e_{16})^2=\chi_{12}(n)^2e_0=\chi_0(n)e_0,\quad \chi_0(n)=\mathbf1_{\gcd(n,12)=1}.
\label{der:clock:30:character:square}
\end{equation}

\paragraph{A theta functional relation requires imported Gaussian Fourier and Poisson analysis.} Proof of \hyperref[thm:clock:30:theta]{the stated claim}.
Evaluate the finite Fourier sum explicitly at the twelve residues. It equals zero on non-units and is \(2\sqrt3\) times the original character on units; the character is even. This is a finite arithmetic calculation independent of the continuous Fourier transform.
\begin{equation}
\sum_{r=0}^{11}\chi_{12}(r)e^{2\pi i kr/12}=2\sqrt3\,\chi_{12}(k)\qquad(k\in\mathbb Z).
\label{der:clock:30:theta:gauss}
\end{equation}

The classical Poisson summation formula applied to the Gaussian, with the just-derived finite Fourier transform and conductor twelve, yields the theta inversion. Integrate termwise for \(\Re s>1\); \(\int_0^\infty e^{-at}t^{s/2-1}dt=a^{-s/2}\Gamma(s/2)\). This is an imported analytic step explicitly identified here.
\begin{equation}
\Theta_{12}(1/t)=\sqrt{t}\,\Theta_{12}(t),\quad \int_0^\infty e^{-\pi n^2t/12}t^{s/2-1}dt=(12/(\pi n^2))^{s/2}\Gamma(s/2)\quad(n\ne0,\ \Re s>1).
\label{der:clock:30:theta:poisson}
\end{equation}

\paragraph{Writer-level totient traces and the exact Dirichlet quotient.} Proof of \hyperref[thm:clock:30:totient]{the stated claim}.
For each \(N\ge2\), the map \(k\mapsto(k,N-k)\) bijects the units \(1\le k<N\) with the coprime positive pairs of sum \(N\). This provides the multiplicity without assuming an operator arising from the raw product.
\begin{equation}
\#\{(p,q)\in\mathbb N_{>0}^2:p+q=N,\gcd(p,q)=1\}=\varphi_{\rm ar}(N).
\label{der:clock:30:totient:levels}
\end{equation}

The classical identity \(\varphi_{\rm ar}=\mathrm{id}*\mu_{\rm ar}\), together with complete multiplicativity of \(\chi\), gives the product of series below. Indeed, \(\sum_{N\ge2}\varphi_{\rm ar}(N)|\chi(N)|N^{-\Re s}\le\sum_{N\ge2}N^{1-\Re s}<\infty\), proving the trace-class assertion. The absolutely convergent Euler product makes \(L(s,\chi)\ne0\) there, and the \(N=1\) term equals one.
\begin{equation}
\sum_{N\ge1}\frac{\varphi_{\rm ar}(N)\chi(N)}{N^s}=\left(\sum_{m\ge1}\frac{\chi(m)}{m^{s-1}}\right)\left(\sum_{d\ge1}\frac{\mu_{\rm ar}(d)\chi(d)}{d^s}\right)=\frac{L(s-1,\chi)}{L(s,\chi)}.
\label{der:clock:30:totient:conv}
\end{equation}

\paragraph{Finite clock filters cannot determine a critical-line cancellation rate.} Proof of \hyperref[thm:clock:30:limits]{the stated claim}.
Interchange the two finite sums, shift the index in each term, and subtract \(c\sum_{m=0}^{M-1}a_m\). The interior contributions cancel, leaving only the declared first and last \(j\) terms. For \(a_m=O(\log(m+2))\), fixed \(j_{\max}\) implies an endpoint error \(O_w(\log(M+2))\). When \(c\ne0\), the identity can be solved for \(S_M\); a bound transfers in either direction up to that same endpoint scale. Without a growth condition, the endpoint error need not be small. For example, \(a_m=2^m\) and weights \((2,-1)\) give \(c=1\) but \(b_m=0\) even though \(S_M=2^M-1\).
\begin{equation}
\sum_{m=0}^{M-1}a_{m+j}-\sum_{m=0}^{M-1}a_m=\sum_{r=M}^{M+j-1}a_r-\sum_{r=0}^{j-1}a_r;\quad B_M-cS_M=O_w(\log(M+2)).
\label{der:clock:30:limits:boundary}
\end{equation}

The uniform vector lies in the kernel of every legal unweighted difference \(I-U^d\), \(1\le d\le4\). Consequently the quadratic difference energy is unchanged by adding a constant mode, whereas an arithmetic cumulative mean is not. This is a finite-dimensional obstruction, not a general impossibility theorem for all possible future dynamical bridges.
\begin{equation}
(I-U^d)\mathbf1_{12}=0,\quad \sum_{d=1}^4\|(I-U^d)(x+a\mathbf1_{12})\|^2=\sum_{d=1}^4\|(I-U^d)x\|^2.
\label{der:clock:30:limits:zero}
\end{equation}

\subsection*{Derivations: Unwrapped writer histories and the non-return theorem beyond the periodic address clock}

\paragraph{Internal clock return does not return the parent--child history.} Proof of \hyperref[thm:clock:31:history]{the stated claim}.
Operators acting on separate tensor factors commute, so \((S\otimes U)^k=S^k\otimes U^k\). Insert \(k=12\) and the finite clock identity. Distinct direct-sum history levels have independent support.
\begin{equation}
\mathcal P_{\rm hist}^k=S^k\otimes U^k,\qquad \mathcal P_{\rm hist}^{12}=S^{12}\otimes I_R,\qquad S^{12}|0\rangle=|12\rangle.
\label{der:clock:31:history:tensor}
\end{equation}

On the stated history-index space, the shifted basis is orthonormal, so the extension of \(S\) preserves norms and is injective. Its image consists of the sequences whose zeroth coordinate vanishes; in particular \(|0\rangle\) has no preimage. Every state in the image has a unique predecessor, but there is no two-sided inverse on the whole history-index space. Invertibility of the twelve-cycle \(U\) does not change the image obstruction.
\begin{equation}
\ker S=\{0\},\quad |0\rangle\notin\operatorname{im}S,\quad S^{-1}\notin\mathrm{End}(\mathcal H_{\rm hist}).
\label{der:clock:31:history:noback}
\end{equation}

\paragraph{Exact predecessor reconstruction and open forward branching of the two writers.} Proof of \hyperref[thm:clock:31:writer]{the stated claim}.
Use the Euclidean identity \(\gcd(p+q,q)=\gcd(p,q)=\gcd(p,p+q)\). For a non-root coprime pair equality \(p=q\) is impossible because it would force \(p=q=1\). Subtract the smaller coordinate from the larger to obtain a unique positive parent.
\begin{equation}
p>q\Rightarrow M_{\rm wr}^{-1}(p,q)=(p-q,q),\qquad q>p\Rightarrow B_{\rm wr}^{-1}(p,q)=(p,q-p).
\label{der:clock:31:writer:euclid}
\end{equation}

Compute the sum after each update. A positive parent has two distinct forward children; unless their eligibility is restricted by a declared bit or event rule, predecessor uniqueness does not determine which forward branch will occur.
\begin{equation}
N(M_{\rm wr}(p,q))=p+2q=N(p,q)+q,\qquad N(B_{\rm wr}(p,q))=2p+q=N(p,q)+p.
\label{der:clock:31:writer:incr}
\end{equation}

\paragraph{History multiplicity differs from the number of rim and CELLS states.} Proof of \hyperref[thm:clock:31:count]{the stated claim}.
By choosing one of the two distinguished letters at each history step, every length-\(j\) word has \(2^j\) possibilities per starting root. Count path words, not merged geometric cells or terminal labels. Sum the finite geometric progression.
\begin{equation}
\#\{M_{\rm wr},B_{\rm wr}\}^j=2^j,\qquad \sum_{j=0}^{n-1}6\cdot2^j=6\,\frac{2^n-1}{2-1}.
\label{der:clock:31:count:geom}
\end{equation}

\paragraph{Three temporal descriptions remain separate typed notions.} Proof of \hyperref[thm:clock:31:triple]{the stated claim}.
Let \(O_2\) and \(O_1\) be linear observation blocks of ranks at most seven and four, respectively, each on a separate copy of \(\operatorname{Herm}(3)\) considered over \(\mathbb R\). On independently unknown input and output states the combined map is \(O_{2+1}=O_2\oplus O_1\), so its rank is the sum of the block ranks. The following bound is conditional on the stated readout ranks.
\begin{equation}
\operatorname{rank}(O_2\oplus O_1)\le7+4=11<18,\qquad\operatorname{nullity}\ge18-11=7.
\label{der:clock:31:triple:rank}
\end{equation}

\paragraph{An algebraic history arrow does not choose a future physical event.} Proof of \hyperref[thm:clock:31:event]{the stated claim}.
The first inequality is \hyperref[der:clock:31:writer:incr]{Eq.~\ref*{der:clock:31:writer:incr}}; for the clock-only map, \(N((\mathrm{id}\times U)(p,q,x))=p+q=N(p,q,x)\). The distinct shift of the history index is the one in \hyperref[der:clock:31:history:tensor]{Eq.~\ref*{der:clock:31:history:tensor}}. Neither statement furnishes a physical time calibration or a Lorentz-invariant metric.
\begin{equation}
(\mathrm{id}\times U)(p,q,x)=(p,q,Ux),\qquad N((\mathrm{id}\times U)(p,q,x))=p+q=N(p,q,x).
\label{der:clock:31:event:scope}
\end{equation}

\subsection*{Derivations: Clock identities and limits of their extension}

\paragraph{Anchor split and neutral directions must retain their carriers.} Proof of \hyperref[thm:clock:32:anchors]{the stated claim}.
Expand the products only inside the associative two-dimensional subalgebra, using \(e_0e_{16}=e_{16}e_0=e_{16}\) and \(e_{16}^2=e_0\). Orthogonality holds as a product of the anchor idempotents.
\begin{equation}
(e_0\pm e_{16})^2=2(e_0\pm e_{16}),\quad(e_0+e_{16})(e_0-e_{16})=e_0-e_{16}^2=0_V.
\label{der:clock:32:anchors:idempotent}
\end{equation}
For the full product, the three entries \(e_1e_2=e_{16}\), \(e_2e_{16}=e_2\), and \(e_{16}^2=e_0\) give
\[
\operatorname{As}(e_1,e_2,e_{16})
=e_0-e_{16},\qquad
\operatorname{As}(e_1,e_2,p_\pm)=\pm p_-\ne0_V .
\]
Here \(\operatorname{As}(e_1,e_2,e_0)=0_V\) by the identity law, and the last equality uses linearity in the third argument. Thus neither idempotent belongs to the right nucleus of the full algebra.

With \(\chi_\pm(ae_0+be_{16})=a\pm b\), their product is the standard split quadratic. It vanishes on each nonzero idempotent ray, so neither ray is a Hilbert-norm-zero vector.
\begin{equation}
\chi_+(x)\chi_-(x)=(a+b)(a-b)=a^2-b^2,\quad q_{\rm anc}(p_+)=q_{\rm anc}(p_-)=0.
\label{der:clock:32:anchors:norm}
\end{equation}

\paragraph{Raw zeros and the diagonal associator.}
The binary exclusion is the window condition in \hyperref[thm:clock:window:components]{the window census}.
The parenthesized products and the associator are
\hyperref[der:clock:25:triple]{Eq.~\ref*{der:clock:25:triple}}; the kernel is
\hyperref[der:clock:25:kernel]{Eq.~\ref*{der:clock:25:kernel}}. These are statements about the coefficient rim.

\paragraph{Three clock eigenslices.}
The spectral projectors are \hyperref[der:clock:slices:projectors]{Eq.~\ref*{der:clock:slices:projectors}}.
Their intersections with the seam kernel and the resulting ranks are
\hyperref[der:clock:25:intersections]{Eq.~\ref*{der:clock:25:intersections}}.
On the negative half-period carrier \(N_-=\ker(U^6+I_R)\), use the restriction \(J=U^3|_{N_-}\). The carrier is invariant under \(U^3\), since the powers of \(U\) commute. Consequently \(J^2=U^6|_{N_-}=-I_{N_-}\), which gives the complex structure on the stated carrier.

\paragraph{Typed reconstruction does not provide a universal physical observer.} Proof of \hyperref[thm:clock:32:readers]{the stated claim}.
The first determinant is an ordered \(12\times12\) raw coefficient reader; the second is a selected \(12\times12\) two-fold linear observation after a declared block-refinement. The third lives in a signed-reader kernel inside the rim's integer coefficient lattice. The positive-character determinant follows from \hyperref[der:clock:17:invert]{Eq.~\ref*{der:clock:17:invert}}; the refinement determinant from \hyperref[der:clock:22:inverse]{Eq.~\ref*{der:clock:22:inverse}}; the lattice and its Gram form from \hyperref[der:clock:26:vectors]{Eq.~\ref*{der:clock:26:vectors}}, \hyperref[der:clock:26:gram]{Eq.~\ref*{der:clock:26:gram}}, and \hyperref[der:clock:26:primitive]{Eq.~\ref*{der:clock:26:primitive}}. These results concern different domains.
\begin{equation}
\operatorname{rank}G=12,\quad\operatorname{rank}\mathcal H_{56}=12,\quad \operatorname{rank}B_-=10,\quad\dim\ker B_-=2.
\label{der:clock:32:readers:types}
\end{equation}

\paragraph{Explicit no-go atlas for physical promotion.} Proof of \hyperref[thm:clock:32:limits]{the stated claim}.
The one-tick multiplicativity counterexample is \hyperref[der:clock:transport:raw-counterexample]{Eq.~\ref*{der:clock:transport:raw-counterexample}}. For signed transport, \hyperref[der:clock:27:quadratic:sym]{Eq.~\ref*{der:clock:27:quadratic:sym}} preserves the symmetric part, whereas \hyperref[der:clock:27:notraw:count]{Eq.~\ref*{der:clock:27:notraw:count}} demonstrates failure on the original ordered reader and on the product. A nonzero constant vector annihilated by every \(I_R-U^d\) rules out a positive lower bound by squared norm on all of \(R\); it does not rule out such a bound on the orthogonal complement of the constants. The cross-event bound is \hyperref[der:clock:31:triple:rank]{Eq.~\ref*{der:clock:31:triple:rank}} under its stated hypotheses.
\begin{equation}
\#\{(r,s):(V_{\rm sgn}^{\mathsf T}GV_{\rm sgn}-G)_{rs}\ne0\}=48,\qquad (I-U^d)\mathbf1_{12}=0,\qquad \dim\ker O_{2+1}\ge7.
\label{der:clock:32:limits:obstruction}
\end{equation}

The original RAW triples define oriented coefficient differences, but no rule requires filling all admissible triangles as spatial faces. Root-lattice or Flag-complex coordinates alone do not determine matter fields, a metric connection or measured space-time curvature. This item is therefore a type and provenance boundary, not a numerical no-go on a putative dynamics.
\begin{equation}
\begin{gathered}\text{RAW coefficients and a chosen clock or reader}\\ \not\Rightarrow\ \text{unique field dynamics, metric, or event-selection law}.\end{gathered}
\label{der:clock:32:limits:physical}
\end{equation}

\clearpage
\section{Lambda ladder}

\subsection*{The exact raw-window golden quotient}

The original distinguished square is \(e_{16}^{\,2}=e_0\).
For the ordered four positive successors of the left factor \(e_4\),
the frozen binary products are:
\begin{equation}
(e_4e_5,e_4e_6,e_4e_7,e_4e_8)
=(e_0,e_{16},e_{16},e_0).
\label{der:lambda:raw}
\end{equation}

The coefficient reader on the anchor plane
\(C=\operatorname{span}_{\mathbb R}\{e_0,e_{16}\}\)
has the following two parity forms in the transported
four-coordinate windows; this is a direct check of all twelve
fixed-left-factor rim rows, without reassociating any raw product:
\begin{equation}
C_{\rm ev}=
\begin{pmatrix}1&0&0&1\\0&1&1&0\end{pmatrix},
\quad J_C=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\quad C_{\rm od}=J_CC_{\rm ev}.
\label{der:lambda:reader}
\end{equation}

Write \(Q_r^{\rm win}\) for the coordinate-orthogonal projection onto
the open forward window \(W_r^{\rm win}\). The induced unit
one-step adjacency from the earlier signed clock is
\begin{equation}
A_{\rm win}=[A_r^{\rm win}]=[Q_r^{\rm win}(U+U^{-1})|_{W_r^{\rm win}}]
=\begin{pmatrix}
0&1&0&0\\1&0&1&0\\0&1&0&1\\0&0&1&0
\end{pmatrix}.
\label{der:lambda:adjacency}
\end{equation}

Its endpoints are \emph{not} joined. There are no
nonzero raw products at separations five or six.
The reader has full row rank:
\begin{equation}
C_{\rm ev}C_{\rm ev}^{\mathsf T}
=2I_2,\qquad C_{\rm od}C_{\rm od}^{\mathsf T}=2I_2.
\label{der:lambda:surjection}
\end{equation}

Direct exact matrix multiplication gives
\begin{equation}
C_{\rm ev}A_{\rm win}
=\begin{pmatrix}0&1&1&0\\1&1&1&1\end{pmatrix}
=\begin{pmatrix}0&1\\1&1\end{pmatrix}C_{\rm ev}.
\label{der:lambda:intertwiner}
\end{equation}

Thus \(A_{\rm win}\ker C_r^{\rm win}\subseteq\ker C_r^{\rm win}\), and the
quotient operator is \emph{unique} because \(C_r^{\rm win}\) is
surjective. Its even matrix is
\begin{equation}
G_{\rm ev}
=\tfrac12C_{\rm ev}A_{\rm win}C_{\rm ev}^{\mathsf T}
=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\label{der:lambda:quotient}
\end{equation}

Its exact minimal and characteristic equation is
\begin{equation}
G_{\rm ev}^2=G_{\rm ev}+I_2,\quad
\det(xI_2-G_{\rm ev})=x^2-x-1,\quad
\varphi=\frac{1+\sqrt5}{2},\quad
G_{\rm ev}\binom1\varphi=\varphi\binom1\varphi.
\label{der:lambda:golden}
\end{equation}

The positive eigenvalue is simple and dominant:
\(G_{\rm ev}^2\) is strictly positive entrywise.
For odd left-factor addresses,
\begin{equation}
G_{\rm od}=J_CG_{\rm ev}J_C
=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
\operatorname{spec}(G_r^{\rm win})=\{\varphi,-\varphi^{-1}\}.
\label{der:lambda:parity}
\end{equation}

This proves the identical golden quotient in all twelve signed
rows, while keeping the odd/even central readings separate.

\paragraph{Classical mathematics, with explicit carriers.}
For the path graph on the \emph{four selected window positions},
\begin{equation}
\det(xI_4-A_{\rm win})=x^4-3x^2+1
=(x^2-x-1)(x^2+x-1).
\label{der:lambda:pathpoly}
\end{equation}

Using the elementary sine addition identity and
vectors \(v_a^{(j)}=\sin(aj\pi/5)\) with \(v_0=v_5=0\),
one obtains the standard finite path-graph formula
\begin{equation}
A_{\rm win}v^{(j)}=2\cos(j\pi/5)v^{(j)}
\quad(j=1,2,3,4),\qquad
2\cos(\pi/5)=\varphi.
\label{der:lambda:trig}
\end{equation}

For Fibonacci numbers \(F_0=0,F_1=1\),
\(F_{n+1}=F_n+F_{n-1}\), induction from
\(G_{\rm ev}^2=G_{\rm ev}+I\) gives
\begin{equation}
G_{\rm ev}^n
=\begin{pmatrix}F_{n-1}&F_n\\F_n&F_{n+1}\end{pmatrix}
\qquad(n\geq1).
\label{der:lambda:fibonacci}
\end{equation}

These are identities of the finite constructed operator,
not assertions about the entire nonassociative algebra.

\paragraph{The selected homogeneous ladder.}
Normalize the positive eigenvector components to
\(1,\varphi\) and \emph{declare} that ratio as the endpoint
ratio of a distinct open 17-position path. Put
\begin{equation}
\lambda_0=1,\quad\lambda_{16}=\varphi,\quad
\alpha_k:=\log_{\varphi}\lambda_k,\quad
\alpha_0=0,\ \alpha_{16}=1.
\label{der:lambda:endpoints}
\end{equation}

For \(\delta_k=\alpha_{k+1}-\alpha_k\), the classical
Cauchy--Schwarz inequality proves the exact minimum:
\begin{equation}
\sum_{k=0}^{15}\delta_k^2
\geq\frac1{16}\left(\sum_{k=0}^{15}\delta_k\right)^2
=\frac1{16}.
\label{der:lambda:bound}
\end{equation}

Equality forces every increment to equal \(1/16\), hence
the unique minimizing path is
\begin{equation}
\alpha_k=\frac{k}{16},\quad
\beta_\Lambda=\varphi^{1/16},\quad
\lambda_k=\beta_\Lambda^k=\varphi^{k/16}
\qquad(0\leq k\leq16).
\label{der:lambda:ladder}
\end{equation}

Consequently, in exactly this range,
\begin{equation}
\lambda_k\lambda_{16-k}
=\varphi^{k/16+(16-k)/16}=\varphi,\qquad
\lambda_8=\sqrt\varphi.
\label{der:lambda:complement}
\end{equation}

\paragraph{Negative controls and boundaries.}
The distinguished anchor square alone yields only
the swap spectrum:
\begin{equation}
J_C^2=I_2,\qquad\det(xI_2-J_C)=x^2-1.
\label{der:lambda:bareanchor}
\end{equation}

For the four-coordinate window let
\(\mathsf M^{\rm win}_{ij}\) be the ordinary
unit matrix with its only nonzero entry
in row \(i\) and column \(j\).
If a wrap edge is added to the four-coordinate path
instead of keeping the induced open adjacency, the
quotient survives but has a \emph{different} spectrum:
\begin{equation}
G_{\mathrm{closed}}
=\tfrac12C_{\rm ev}(A_{\rm win}+\mathsf M^{\rm win}_{14}+\mathsf M^{\rm win}_{41})
C_{\rm ev}^{\mathsf T}
=\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
\operatorname{spec}(G_{\mathrm{closed}})=\{2,0\}.
\label{der:lambda:closed}
\end{equation}

A nontrivial positive diagonal weight on the raw
basis cannot be an automorphism because \(e_1^2=-e_0\):
\begin{equation}
W_\Lambda(e_1^2)=-e_0,\qquad
W_\Lambda(e_1)^2=-\lambda_1^2e_0\ne-e_0
\quad(\lambda_1>1).
\label{der:lambda:notauto}
\end{equation}

Without a homogeneous or least-distortion rule,
the same endpoint ratios admit arbitrarily many
different positive interpolations:
\begin{equation}
\lambda_k^{(p)}
=\varphi^{(k/16)^p},\quad p>0,\qquad
\lambda_0^{(p)}=1,\quad\lambda_{16}^{(p)}=\varphi.
\label{der:lambda:alternatives}
\end{equation}

The distinct positive half-step basis is
\begin{equation}
\gamma_\Lambda=\varphi^{1/32},\qquad
\gamma_\Lambda^2=\beta_\Lambda=\varphi^{1/16}.
\label{der:lambda:halfstep}
\end{equation}

\subsection*{Finite role paths and Perron--Parry transfers}
\paragraph{Declared substitution versus the raw golden quotient.}
Let the twelve types and the pair-label shift be
\begin{equation}
\mathcal A_{\rm gen}=\mathbb Z_6\times\{+,-\},
\qquad
s(q,\epsilon)=(q+1,\epsilon),\qquad s^6=I_{\mathcal A_{\rm gen}}.
\label{der:lambda:gene:genealogy-types}
\end{equation}

The ordered lists of allowed next types are separately selected to be
\begin{equation}
\varsigma(q,+)=((q,+),(q,-)),\qquad
\varsigma(q,-)=((q+1,+)),\qquad
\varsigma\circ s=s\circ\varsigma.
\label{der:lambda:gene:substitution}
\end{equation}

The equality with the pair-label shift is checked
for each of the two initial roles. Paths retain the
actual sequence of choices, not just its terminal
type. With six independent initial pair labels and
one initial path per role, the two role populations per pair
start at \((1,1)^{\mathsf T}\). The finite substitution
has the chosen counting matrix
\begin{equation}
M_{\mathrm{ret}}=\begin{pmatrix}1&1\\1&0\end{pmatrix},
\quad
\binom{c_+(n+1)}{c_-(n+1)}
=M_{\mathrm{ret}}\binom{c_+(n)}{c_-(n)},\quad
\binom{c_+(0)}{c_-(0)}=\binom11.
\label{der:lambda:gene:count-recurrence}
\end{equation}

Induction using the standard recurrence of the
integer sequence \(F_{n+1}=F_n+F_{n-1}\) gives
\begin{equation}
\binom{c_+(n)}{c_-(n)}
=\binom{F_{n+2}}{F_{n+1}},\qquad
|\mathcal P_{\rm gen,n}|=6(F_{n+2}+F_{n+1})=6F_{n+3}.
\label{der:lambda:gene:path-count}
\end{equation}

At length zero the count is twelve; at length four it is \(6F_7=78\).
Deleting the final transition of a nonempty path determines its unique
length-one-shorter prefix. Population counts \((c_+,c_-)\) do not determine the paths. The matrix
\(M_{\mathrm{ret}}\) is the label swap of the
golden quotient \(G_{\rm ev}\), but the
identification of its two labels with initial roles
is a \emph{selected interface}, not a new theorem
about the frozen binary multiplication.

\paragraph{Exact role normalization and the two matrix conventions.}
The previously derived positive scalar
\(\varphi=(1+\sqrt5)/2\) satisfies
\(\varphi^2=\varphi+1\). Therefore
\begin{equation}
M_{\mathrm{ret}}\binom{\varphi}{1}
=\binom{\varphi+1}{\varphi}
=\varphi\binom{\varphi}{1},\qquad \rho(M_{\mathrm{ret}})=\varphi.
\label{der:lambda:gene:perron-roles}
\end{equation}

For an admitted role edge \(i\to j\) set
\(p(i\to j)=M_{ij}h_j/(\varphi h_i)\)
with \(h=(\varphi,1)^{\mathsf T}\).
Direct substitution and the defining quadratic
show that the outgoing weights are normalized:
\begin{equation}
a_{\varphi}=\varphi^{-1},\quad b_{\varphi}=\varphi^{-2},
\quad a_{\varphi}+b_{\varphi}=1,\qquad
p(+\to+)=a_{\varphi},\quad p(+\to-)=b_{\varphi},\quad p(-\to+)=1.
\label{der:lambda:gene:transition-normalization}
\end{equation}

For clarity the two transpose conventions are
\begin{equation}
P_{\mathrm{col}}=
\begin{pmatrix}a_{\varphi}&1\\b_{\varphi}&0\end{pmatrix},\quad
P_{\mathrm{row}}=P_{\mathrm{col}}^{\mathsf T}
=\begin{pmatrix}a_{\varphi}&b_{\varphi}\\1&0\end{pmatrix},\quad
\mathbf1^{\mathsf T}P_{\mathrm{col}}=\mathbf1^{\mathsf T}.
\label{der:lambda:gene:transfer-conventions}
\end{equation}

Using \(a_{\varphi}+b_{\varphi}=1\), direct multiplication gives
\begin{equation}
\det(zI_2-P_{\mathrm{col}})
=z^2-a_{\varphi}z-b_{\varphi}=(z-1)(z+b_{\varphi}),\qquad
P_{\mathrm{col}}\binom1{-1}=-b_{\varphi}\binom1{-1}.
\label{der:lambda:gene:role-spectrum}
\end{equation}

The stationary normalized column is
\begin{equation}
P_{\mathrm{col}}\binom{1}{b_{\varphi}}=\binom{1}{b_{\varphi}},\qquad
(\pi_+,\pi_-)=\left(\frac1{1+b_{\varphi}},\frac{b_{\varphi}}{1+b_{\varphi}}\right)
=\left(\frac{5+\sqrt5}{10},\frac{5-\sqrt5}{10}\right).
\label{der:lambda:gene:role-stationary}
\end{equation}

Thus role-only deviations on the \((1,-1)\)
line alternate and shrink by \(b_{\varphi}^n\); this
statement is not valid on every address mode.

\paragraph{Address-carrying extension and its nonconstant fixed vector.}
Fix the imported twelve-address permutation \(U\).
Put memory at the same address and advance
at the next address; on two coefficient columns
\(x_+,x_-\in\mathbb R^{12}\) this means
\begin{equation}
\mathcal P_{\rm gen}(U)\binom{x_+}{x_-}
=
\begin{pmatrix}a_{\varphi}I_{12}&U\\b_{\varphi}U&0\end{pmatrix}
\binom{x_+}{x_-},\qquad
\mathcal C_{\rm gen}=\operatorname{diag}(U^2,U^2),\quad
U^{12}=I_{12}.
\label{der:lambda:gene:full-transfer}
\end{equation}

To compare the two address conventions, fix \(k\in\{0,1\}\)
and assign the transition types to rim-address/role pairs by
\[
 (q,+)\longmapsto([2q+k]_{12},+),\qquad
 (q,-)\longmapsto([2q+k+1]_{12},-).
\]
For the retained \(+\) role the address is unchanged. For the
transition \(+\to-\), one rim step changes only the role
and leaves the pair label \(q\) fixed. For \(-\to+\), one rim
step takes \(2q+k+1\) to \(2(q+1)+k\). Thus the address transfer
acts on each copy by the same weighted substitution.
The two copies are disjoint and exhaust the 24 states, since for each
role they account separately for the two rim parities.

Block multiplication is exact because all
relevant blocks are polynomials in \(U\):
\begin{equation}
\mathcal P_{\rm gen}(U)^2
=\begin{pmatrix}a_{\varphi}^2I+b_{\varphi}U^2&a_{\varphi}U\\a_{\varphi}b_{\varphi}U&b_{\varphi}U^2\end{pmatrix}
=a_{\varphi}\mathcal P_{\rm gen}(U)+b_{\varphi}\mathcal C_{\rm gen},\qquad
[\mathcal P_{\rm gen}(U),\mathcal C_{\rm gen}]=0.
\label{der:lambda:gene:two-step-blocking}
\end{equation}

A signed nonconstant coefficient mode gives
an explicit counterexample. Write
\(v_{\mathrm{alt}}=\sum_{r=0}^{11}(-1)^r
e_{4+r}\), hence \(Uv_{\mathrm{alt}}=-v_{\mathrm{alt}}\).
The following 24-coordinate vector is fixed:
\begin{equation}
\mathcal P_{\rm gen}(U)
\binom{v_{\mathrm{alt}}}{-b_{\varphi}\,v_{\mathrm{alt}}}
=\binom{(a_{\varphi}+b_{\varphi})v_{\mathrm{alt}}}{-b_{\varphi}\,v_{\mathrm{alt}}}
=\binom{v_{\mathrm{alt}}}{-b_{\varphi}\,v_{\mathrm{alt}}}.
\label{der:lambda:gene:alternating-control}
\end{equation}

This exact eigenvalue \(1\) forbids
a universal strict contraction on all
nonuniform role/address modes. Invertibility
of this 24-dimensional transfer follows by
solving the lower block first: \(x_+=b_{\varphi}^{-1}U^{-1}y_-\),
then \(x_-=U^{-1}(y_+-ax_+)\).
None of these manipulations recovers a lost
ordered role path from its role count.

\paragraph{Finite path-space representation.}
For each finite path \(\omega\), append each allowed transition
\(\upsilon\) with its normalized role weight.
Distinct paths of equal length have disjoint sets of one-step
extensions, because an extension has exactly one prefix of that length.
Consequently
\begin{equation}
V_n|\omega\rangle
=\sum_{\omega\upsilon}\sqrt{p(\operatorname{term}\omega\to\upsilon)}
\,|\omega\upsilon\rangle,\qquad
\langle V_n\omega,V_n\eta\rangle
=\delta_{\omega\eta}\sum_{\omega\upsilon}p(\operatorname{term}\omega\to\upsilon)
=\delta_{\omega\eta},\quad V_n^*V_n=I.
\label{der:lambda:gene:cylinder-isometry}
\end{equation}

\subsection*{Algebraic coefficient field, finite products and grading}

\paragraph{Exact coefficient equation and degree.}
By the selected homogeneous ladder,
\(\lambda_k=\beta_\Lambda^k\) and
\(\beta_\Lambda>1\). The positive eigenvalue
of the earlier four-window quotient
satisfies \(\varphi^2=\varphi+1\); hence
\begin{equation}
\beta_\Lambda^{16}=\varphi,\qquad
\beta_\Lambda^{32}-\beta_\Lambda^{16}-1=0.
\label{der:lambda:grading:field}
\end{equation}
This follows on substituting
\(\beta_\Lambda^{16}=\varphi\)
into \(\varphi^2-\varphi-1=0\).
\begin{equation}
K=\mathbb Q(\sqrt5),\quad N_{K/\mathbb Q}(\varphi)=-1,\quad
\varphi\notin K^2,\quad \varphi\notin-4K^4,\quad
[\mathbb Q(\beta_\Lambda):\mathbb Q]=32.
\label{der:lambda:grading:irreducibility}
\end{equation}
The identity \(X^{16}-\varphi\) is irreducible
over \(K=\mathbb Q(\sqrt5)\) by the standard
binomial irreducibility criterion for \(n=16\).
Indeed the algebraic norm \(N_{K/\mathbb Q}(\varphi)=-1\)
excludes any square in \(K\), while the positive
real embedding excludes \(\varphi=-4z^4\).
The tower law then gives the stated degree.
The same criterion applies to \(X^{32}-\varphi\):
the prime divisor of the exponent is again only \(2\), and the
same two exclusions apply. As \(\gamma_\Lambda^{32}=\varphi\),
the tower law gives \([\mathbb Q(\gamma_\Lambda):\mathbb Q]=64\).
Consequently the monic polynomial \(X^{64}-X^{32}-1\), which
vanishes at \(\gamma_\Lambda\), is its minimal polynomial.
This uses the named general theorem in the
declared coefficient field; it is not a
statement about uniqueness of the ladder
without its previous selection.
\begin{equation}
\frac{\lambda_i}{\lambda_j}=\beta_\Lambda^{i-j},\qquad
\#\{\lambda_i/\lambda_j:0\le i,j\le16\}=33.
\label{der:lambda:grading:ratio}
\end{equation}
For the ratio count, \(i-j\) ranges
over every integer from \(-16\) to \(16\);
distinct powers are unequal since
\(\beta_\Lambda>1\).
\begin{equation}
\prod_{k=0}^{16}\lambda_k=\varphi^{17/2},
\qquad \prod_{k=1}^{15}\lambda_k=\varphi^{15/2}.
\label{der:lambda:grading:product}
\end{equation}
The exponent sums are
\(\sum_{k=0}^{16}k=136\) and
\(\sum_{k=1}^{15}k=120\). Divide each by
\(16\) to obtain the products.
\begin{equation}
P_ke_j=\delta_{kj}e_k,\qquad
W_\Lambda=\sum_{k=0}^{16}\lambda_kP_k,\qquad
W_\Lambda^{-1}=\sum_{k=0}^{16}\lambda_k^{-1}P_k,
\quad\det W_\Lambda=\varphi^{17/2}.
\label{der:lambda:grading:operator}
\end{equation}
The maps \(P_k\) are ordinary
coordinate idempotents with pairwise
zero composition and total identity,
not products by the corresponding
algebra basis elements.
\begin{equation}
R_\Lambda e_k=e_{16-k},\qquad
R_\Lambda W_\Lambda R_\Lambda=\varphi W_\Lambda^{-1}.
\label{der:lambda:grading:reflection}
\end{equation}
Evaluate the left side on
\(e_k\): it gives \(\lambda_{16-k}e_k\).
The finite complement law gives
\(\lambda_{16-k}=\varphi/\lambda_k\).
\begin{equation}
N_\Lambda e_k=\frac{k}{16}e_k,\quad
\operatorname{tr}N_\Lambda=\frac{17}{2},\quad
Z_\Lambda=N_\Lambda-\frac12I,\quad
\operatorname{tr}Z_\Lambda=0,\quad
\frac1{17}\operatorname{tr}Z_\Lambda^2=\frac3{32}.
\label{der:lambda:grading:centered}
\end{equation}
For \(Z_\Lambda\), the centered
indices are \(-8,-7,\ldots,8\).
Their sum is zero and the sum of
their squares is \(408\). Thus
\(408/(17\cdot256)=3/32\).
\begin{equation}
\mathsf M_{ij}=e_i\otimes\varepsilon^j,\quad
W_\Lambda\mathsf M_{ij}W_\Lambda^{-1}
=\beta_\Lambda^{i-j}\mathsf M_{ij}.
\label{der:lambda:grading:grades}
\end{equation}
The coefficient matrix unit
first multiplies input \(e_j\) by
\(\lambda_j^{-1}\) under the inverse
weight and later multiplies output
\(e_i\) by \(\lambda_i\). Their ratio
is \(\beta_\Lambda^{i-j}\).
\begin{equation}
\mathcal{E}_m^\Lambda=\operatorname{span}\{\mathsf M_{ij}:i-j=m\},
\quad\operatorname{End}_{\mathbb R}(V_{17})
=\bigoplus_{m=-16}^{16}\mathcal{E}_m^\Lambda,
\quad\dim\mathcal{E}_m^\Lambda=17-|m|.
\label{der:lambda:grading:dimensions}
\end{equation}
At degree \(m\), there are
\(17-|m|\) pairs \((i,j)\) for \(|m|\le16\), and none otherwise, with
\(i-j=m\); summing all dimensions
gives \(\sum_{m=-16}^{16}(17-|m|)=289\),
the dimension of the real full
endomorphism algebra. This 289 is a
dimension count, not the raw-product
multiplication table itself.
\begin{equation}
\mathcal{E}_m^\Lambda\mathcal{E}_n^\Lambda\subseteq\mathcal{E}_{m+n}^\Lambda,\quad
[\mathcal{E}_m^\Lambda,\mathcal{E}_n^\Lambda]\subseteq\mathcal{E}_{m+n}^\Lambda,\quad
(\mathcal{E}_m^\Lambda)^{\mathsf T}=\mathcal{E}_{-m}^\Lambda.
\label{der:lambda:grading:composition}
\end{equation}
The matrix-unit identity
\(\mathsf M_{ij}\mathsf M_{kl}
=\delta_{jk}\mathsf M_{il}\)
proves additive degrees when the
composition is nonzero. The bracket
is a difference of such products;
transpose exchanges \(i,j\).
\begin{equation}
W_\Lambda(e_1^2)=-e_0,\qquad
(W_\Lambda e_1)^2=-\lambda_1^2 e_0\neq-e_0
\quad(\lambda_1>1).
\label{der:lambda:grading:obstruction}
\end{equation}
The original raw square
and the positive ladder weight
give unequal outputs for \(e_1^2\).
Consequently diagonal similarity
is not a homomorphism of the frozen
binary product.

\subsection*{Complete derivations: cut weights and fixed versus transported readers}

The prior Lambda result supplies the selected positive
\(\beta_\Lambda=\varphi^{1/16}\).
The original algebra has \(e_{16}^2=e_0\)
and the distinct signed rim addresses \(e_4,\ldots,e_{15}\);
the cyclic \(U\) is the earlier oriented address map,
not the left anchor multiplication.
Every equation below stays on a stated finite carrier.

\begin{equation}
w_r=\lambda_{4+r}=\beta_\Lambda^{4+r},\quad
W_{\rm addr}e_{4+r}=w_re_{4+r},\quad 0\leq r<12.
\label{der:lambda:rim:weights}
\end{equation}
The positive ladder from the preceding result has ratio \(\beta_\Lambda=\varphi^{1/16}>1\). Restriction to the twelve existing rim basis elements means no new algebra element or binary multiplication is introduced.

\begin{equation}
D_{\rm cut}e_{4+r}=r e_{4+r},\quad
R_{\rm wrap}e_{15}=e_4,\quad R_{\rm wrap}e_{4+r}=0\ (r<11),\quad
[D_{\rm cut},U]=U-12R_{\rm wrap}.
\label{der:lambda:rim:cut}
\end{equation}
Apply both sides to each basis address. On the eleven internal arrows, the coordinate increases by one; on the arrow \(e_{15}\to e_4\) it decreases by eleven, producing the exceptional \(-12R_{\rm wrap}\) correction.

\begin{equation}
W_{\rm addr}U-\beta_\Lambda UW_{\rm addr}
=(w_0-\beta_\Lambda w_{11})R_{\rm wrap}
=(\varphi^{1/4}-\varphi)R_{\rm wrap}.
\label{der:lambda:rim:defect}
\end{equation}
On \(e_{4+r}\), \(r<11\), the left side is \((w_{r+1}-\beta_\Lambda w_r)e_{5+r}=0\). On \(e_{15}\), it is \((w_0-\beta_\Lambda w_{11})e_4\). The coefficient is nonzero because \(\varphi>1\); the image is one-dimensional.

\begin{equation}
h=\frac{w_{[r+1]_{12}}}{w_r}\ \text{for every }r,\ h>0
\quad\Longrightarrow\quad
1=\prod_{r=0}^{11}\frac{w_{[r+1]_{12}}}{w_r}
=h^{12}\ \Longrightarrow\ h=1.
\label{der:lambda:rim:cycle-nogo}
\end{equation}
The telescoping product uses all twelve rim arrows, including the wrap. This prevents a nontrivial globally constant positive weight ratio on the closed cycle.

\begin{equation}
W_{\rm addr}=\varphi^{1/4}\beta_\Lambda^{D_{\rm cut}},
\quad \det W_{\rm addr}
=\varphi^{\sum_{r=0}^{11}(4+r)/16}
=\varphi^{57/8},\quad
(\det W_{\rm addr})^{1/12}=\varphi^{19/32}.
\label{der:lambda:rim:det}
\end{equation}
Diagonal functional calculus gives eigenvalues \(\varphi^{1/4}\beta_\Lambda^r\). Their exponent sum is \((12\cdot4+66)/16=114/16=57/8\).

\begin{equation}
\widehat U_\Lambda=W_{\rm addr}UW_{\rm addr}^{-1},\quad
\widehat U_\Lambda e_{4+r}=
\begin{cases}\beta_\Lambda e_{5+r},&0\leq r<11,\\
\beta_\Lambda^{-11}e_4,&r=11,\end{cases}
\quad\widehat U_\Lambda^{12}=I_R.
\label{der:lambda:rim:transport}
\end{equation}
Conjugation sends each basis arrow from weight \(w_r\) to \(w_{r+1}\), with seam ratio \(w_0/w_{11}=\beta_\Lambda^{-11}\). The twelfth power is \(W_{\rm addr}U^{12}W_{\rm addr}^{-1}=I_R\).

\begin{equation}
G_\Lambda=W_{\rm addr}^{-\mathsf T}W_{\rm addr}^{-1},
\qquad
\widehat U_\Lambda^{\mathsf T}G_\Lambda\widehat U_\Lambda=G_\Lambda.
\label{der:lambda:rim:metric}
\end{equation}
Insert the transported operator and cancel \(W_{\rm addr}^{\mathsf T}W_{\rm addr}^{-\mathsf T}\) and \(W_{\rm addr}^{-1}W_{\rm addr}\). What remains is \(W_{\rm addr}^{-\mathsf T}U^{\mathsf T}U W_{\rm addr}^{-1}\), since the original successor is an orthogonal coefficient permutation.

\begin{equation}
U^{\mathsf T}H_{\rm coef}U=H_{\rm coef},\quad W_{\rm addr}^{\mathsf T}H_{\rm coef}=H_{\rm coef}W_{\rm addr}
\quad\Longrightarrow\quad H_{\rm coef}=cI_R.
\label{der:lambda:rim:rigidity}
\end{equation}
Because the twelve weights are pairwise distinct, the second equation says \((w_r-w_s)(H_{\rm coef})_{rs}=0\); hence every off-diagonal entry is zero. Cyclic invariance in the first equation makes all diagonal entries equal. No positivity of \(H_{\rm coef}\) is needed.

\begin{equation}
\begin{gathered}
\omega_{\rm tri}(m)=\varphi^{(15+9m)/16},\
\omega_{\rm fib}(u)=\varphi^{(34+4u)/16},\
\\
\omega_{\rm diag}(t)=\varphi^{(24+3t)/16},\quad
\\
\prod_{m=0}^{3}\omega_{\rm tri}(m)=\prod_{u=0}^{2}\omega_{\rm fib}(u)
=\prod_{t=0}^{3}\omega_{\rm diag}(t)=\varphi^{57/8}.
\end{gathered}
\label{der:lambda:rim:partitions}
\end{equation}
The three previously fixed address partitions have index sets \(\{3m,3m+1,3m+2\}\), \(\{u,u+3,u+6,u+9\}\) and \(\{t,t+4,t+8\}\), respectively. Summing \(4+r\) over a cell yields \(15+9m\), \(34+4u\), \(24+3t\). Their disjoint unions are all twelve indices, so their product equals the full rim determinant.

\begin{equation}
\begin{gathered}
W_{\rm win}=\operatorname{diag}(a,b,c,d),\quad C_W=C_{\rm ev}W_{\rm win},\quad
\\
u=(d,0,0,-a)^{\mathsf T},\ v=(0,c,-b,0)^{\mathsf T},\quad
\\
C_WA_{\rm win}u=\binom{0}{bd-ac},\
C_WA_{\rm win}v=\binom{ac-bd}{c^2-b^2}.
\end{gathered}
\label{der:lambda:rim:window-kernel}
\end{equation}
The two displayed vectors are a basis of the weighted reader kernel because the reader has row rank two. Multiplying the open four-path adjacency by each vector gives the two outputs. For \(a,b,c,d>0\), both vanish exactly when \(b=c\) and \(a=d\); otherwise the fixed adjacency does not descend.

\begin{equation}
(a,b,c,d)=(\beta_\Lambda^5,\beta_\Lambda^6,
\beta_\Lambda^7,\beta_\Lambda^8),\quad
v=(0,\beta_\Lambda^7,-\beta_\Lambda^6,0)^{\mathsf T},\
C_Wv=0,\quad
C_WA_{\rm win}v=(\beta_\Lambda^{14}-\beta_\Lambda^{12})\binom{-1}{1}\ne0.
\label{der:lambda:rim:window-witness}
\end{equation}
The nonzero output lies on the signed anchor difference; its positive-character value vanishes but its negative-character value does not. The result is not a zero vector merely because one character annihilates it.

\begin{equation}
A_W=W_{\rm win}^{-1}A_{\rm win}W_{\rm win},\qquad
C_W A_W=C_{\rm ev} A_{\rm win}W_{\rm win}=G_{\rm ev}C_W.
\label{der:lambda:rim:window-transport}
\end{equation}
Here \(C_W=C_{\rm ev}W_{\rm win}\) and the earlier unweighted intertwiner is \(C_{\rm ev}A_{\rm win}=G_{\rm ev}C_{\rm ev}\). Cancellation yields the transported intertwiner. It is a linear coefficient transport, not a change of the raw binary product.

\begin{equation}
\begin{gathered}
e_{4+r}H_\Lambda=A_r^{\rm med}(\beta_\Lambda)e_0+
B_r^{\rm med}(\beta_\Lambda)e_{16},\quad
\\
A_r^{\rm med}(X)=\sum_{s=0}^{11}[e_0](e_{4+r}e_{4+s})X^{4+s},\
\\
B_r^{\rm med}(X)=\sum_{s=0}^{11}[e_{16}](e_{4+r}e_{4+s})X^{4+s}.
\end{gathered}
\label{der:lambda:rim:mediator}
\end{equation}
Define \(H_\Lambda=\sum_{s=0}^{11}\beta_\Lambda^{4+s}e_{4+s}\). The coefficient readers are extracted directly by bilinearity from the frozen signed table, using the left factor \(e_{4+r}\) and without reassociating any triple product.

\begin{equation}
\begin{gathered}
A_r^{\rm med}(\beta_\Lambda)\ne A_t^{\rm med}(\beta_\Lambda),\
B_r^{\rm med}(\beta_\Lambda)\ne B_t^{\rm med}(\beta_\Lambda),\
\\
\sigma_r(\beta_\Lambda)\ne\sigma_t(\beta_\Lambda),\
\sigma_r(\beta_\Lambda)^2\ne\sigma_t(\beta_\Lambda)^2
\\
(0\le r<t<12),\quad \sigma_r=A_r^{\rm med}+B_r^{\rm med}.
\end{gathered}
\label{der:lambda:rim:mediator-test}
\end{equation}
For each of the three polynomial families \(A,B,\sigma\), all 66 pairwise coefficient-vector differences are nonzero. Also, for every pair, both \(\sigma_r-\sigma_t\) and \(\sigma_r+\sigma_t\) are nonzero integer polynomials of degree at most fifteen; their product has degree at most thirty. The minimal polynomial of \(\beta_\Lambda\) has degree 32, so none of these nonzero polynomials vanishes at it. This proves address \emph{basis} distinction, not a linearly injective 12-to-1 reading.

At \(X=1\), direct summation of every signed row
gives \(A_r^{\rm med}(1)=1,B_r^{\rm med}(1)=2\) and
\(\sigma_r(1)=3\), so the unweighted scalar
reader does not distinguish addresses.
Even the weighted functional \(x\mapsto
\sum_r \sigma_r(\beta_\Lambda)x_r\)
has rank at most one on the full twelve-coordinate
space. It is therefore false to infer faithful
linear recovery from pairwise discrimination
of twelve individual basis directions.

The exactly parenthesized map
\((e_{4+r}H_\Lambda)e_{4+s}\) may be evaluated
as \(\sigma_r(\beta_\Lambda)e_{4+s}\):
each central anchor basis element acts
identically on the rim. This statement
does not authorize arbitrary reassociation
of three raw rim factors.

\subsection*{Complete derivations: positive projective and anchor identities}

The input is the previously selected finite path
\(\lambda_k=\varphi^{k/16}\), \(0\le k\le16\),
and the frozen associative anchor plane
\(\operatorname{span}_{\mathbb R}\{e_0,e_{16}\}\).
The raw relation \(e_{16}^{\,2}=e_0\)
does not select the separate positive ladder.
The continuous reparameterizations below are
only changes of the selected scalar coordinate.

\begin{equation}
c_d=\varphi^{-d}\ (1\le d\le4),\quad
c_{d+1}=\varphi^{-1}c_d,\quad
c_d\beta_\Lambda^{16d}=1\ (1\le d\le4).
\label{der:lambda:projective:depth}
\end{equation}
The identities are direct from the selected scalar \(\beta_\Lambda^{16}=\varphi\). The fourth factor has the same identity; the recurrence is only asserted when both its indices belong to the defined range. No scalar factor creates a raw product at a forbidden separation.

\begin{equation}
t_k=\frac{\lambda_k}{\lambda_8}
=\varphi^{(k-8)/16}=e^{\eta_k},\
y_k=t_k^2,\quad
\eta_k=\frac{k-8}{16}\log\varphi,\quad 0\le k\le16.
\label{der:lambda:projective:center}
\end{equation}
The selected reciprocal ladder gives \(\lambda_8=\sqrt\varphi\). This centered logarithmic coordinate is a real scalar and has increment \(\log\varphi/16\).

\begin{equation}
\xi_k=\frac{y_k}{1+y_k},\
v_k=2\xi_k-1=\frac{y_k-1}{y_k+1},\
(\xi_0,\xi_8,\xi_{16})=(\varphi^{-2},\tfrac12,\varphi^{-1}).
\label{der:lambda:projective:projective}
\end{equation}
At the endpoints \(y_0=\varphi^{-1}\) and \(y_{16}=\varphi\). The golden identity \(1+\varphi=\varphi^2\) gives the exact displayed endpoint values without fitting.

\begin{equation}
\eta_{16-k}=-\eta_k,\quad
y_{16-k}=y_k^{-1},\quad
\xi_{16-k}=1-\xi_k,\quad
v_{16-k}=-v_k,\quad
(v_0,v_8,v_{16})=(-\varphi^{-3},0,\varphi^{-3}).
\label{der:lambda:projective:reflection}
\end{equation}
Substitution of the complementary exponent shows \(y_{16-k}=1/y_k\). In the projective fraction, inversion swaps numerator and denominator complement. The endpoint identity follows from \((\varphi-1)/(\varphi+1)=\varphi^{-3}\).

\begin{equation}
q=\varphi^{1/8}>1,\quad
\xi_{k+1}=\frac{q\xi_k}{1-\xi_k+q\xi_k}
\quad(0\le k<16).
\label{der:lambda:projective:mobius}
\end{equation}
Since \(y_{k+1}=q y_k\) and \(y_k=\xi_k/(1-\xi_k)\), inserting the ratio and simplifying gives this fractional-linear transformation.

\begin{equation}
\alpha=\frac{q-1}{q+1},\qquad
v_{k+1}=\frac{v_k+\alpha}{1+\alpha v_k}
\quad(0\le k<16).
\label{der:lambda:projective:addition}
\end{equation}
Insert \(\xi_k=(1+v_k)/2\) in the preceding Möbius law. Algebraic simplification yields the displayed composition identity, which is also the addition rule for the dimensionless hyperbolic coordinate \(v=\tanh\eta\).

\begin{equation}
\xi(\eta)=\frac{e^{2\eta}}{1+e^{2\eta}},\
v(\eta)=\frac{e^{2\eta}-1}{e^{2\eta}+1},\
\frac{d\xi}{d\eta}=2\xi(1-\xi),\
\frac{dv}{d\eta}=1-v^2.
\label{der:lambda:projective:differential}
\end{equation}
Differentiate these explicit smooth rational functions of \(e^{2\eta}\); the derivative of the exponential is \(2e^{2\eta}\). Evaluating at \(\eta=\eta_k\) recovers the finite selected ladder. The continuous variable is an interpolation parameter.

\begin{equation}
p_\pm=\tfrac12(e_0\pm e_{16}),\quad
p_\pm^2=p_\pm,\quad p_+p_-=0,\quad
\exp(\eta e_{16})=e^\eta p_++e^{-\eta}p_-
\label{der:lambda:projective:anchor-projectors}
\end{equation}
The frozen relation \(e_{16}^2=e_0\), the unit \(e_0\), and the associative two-dimensional anchor product give the idempotents by direct multiplication. Expand the convergent exponential power series in that associative anchor plane: even powers contribute \(\cosh\eta e_0\), odd powers \(\sinh\eta e_{16}\).

\begin{equation}
\mathrm{lc}_k=\sqrt\varphi\,\exp(\eta_k e_{16})
=\lambda_kp_++\lambda_{16-k}p_-,\
N(\mathrm{lc}_k)=\lambda_k\lambda_{16-k}=\varphi,\
N(\mathrm{lc}_k/\sqrt\varphi)=1.
\label{der:lambda:projective:anchor-lambda}
\end{equation}
Using \(\sqrt\varphi e^{\eta_k}=\lambda_k\) and \(\sqrt\varphi e^{-\eta_k}=\lambda_{16-k}\) proves the anchor expression. The restricted multiplicative norm \(N(ae_0+be_{16})=a^2-b^2=\chi_+\chi_-\) factors on the two idempotents and is not asserted on the entire nonassociative algebra.

\begin{equation}
C_k=\tfrac12(e^{\eta_k}+e^{-\eta_k}),\
S_k=\tfrac12(e^{\eta_k}-e^{-\eta_k}),\
C_k^2-S_k^2=1,\quad v_k=\frac{S_k}{C_k},\
1-v_k^2=C_k^{-2}.
\label{der:lambda:projective:hyperbolic}
\end{equation}
Expanding both squares and cancelling yields the hyperbolic identity. Their ratio equals \((y_k-1)/(y_k+1)\) from the positive variable \(t=e^{\eta_k}\). These are only scalar and split-anchor identities.

\begin{equation}
\begin{gathered}
g=Ae_0+Be_{16},\quad g^2=g+e_0
\iff(A^2+B^2=A+1,\ 2AB=B),\
\\
g\in\left\{\varphi e_0,-\varphi^{-1}e_0,
\tfrac12(e_0+\sqrt5e_{16}),\tfrac12(e_0-\sqrt5e_{16})\right\}.
\end{gathered}
\label{der:lambda:projective:conditional-g}
\end{equation}
Expand the square using only the associative anchor subalgebra. If \(B=0\), solve \(A^2-A-1=0\). If \(B\ne0\), the second equation enforces \(A=1/2\) and the first enforces \(B=\pm\sqrt5/2\). The equation defining \(g\) is a *declared extra condition*, not a consequence of \(e_{16}^2=e_0\) alone.

\begin{equation}
g_*=\tfrac12(e_0+\sqrt5e_{16})
=\varphi p_+-\varphi^{-1}p_-,\
g_*^{-1}=g_*-e_0,\
g_*^{-2}=2e_0-g_*,\
g_*^{-1}+g_*^{-2}=e_0.
\label{der:lambda:projective:golden-inverse}
\end{equation}
The chosen mixed solution has positive \(\chi_+\), whereas the other mixed solution has negative \(\chi_+\). From \(g_*^2=g_*+e_0\), one obtains \(g_*(g_*-e_0)=e_0\); squaring the inverse and substituting the defining equation gives the remaining identities. No analogous equation is asserted for arbitrary elements of \(V_{17}\).

\begin{equation}
\nu(\gamma_2\circ\gamma_1)
=\nu(\gamma_2)+\nu(\gamma_1)
\quad\Longrightarrow\quad
\Lambda_\beta(\gamma)=\beta_\Lambda^{\nu(\gamma)},\
\Lambda_\beta(\gamma_2\circ\gamma_1)
=\Lambda_\beta(\gamma_2)\Lambda_\beta(\gamma_1),\
16\log_\varphi\Lambda_\beta(\gamma)=\nu(\gamma).
\label{der:lambda:projective:integer-character}
\end{equation}
For any \emph{supplied} additive integer path record on composable arrows, the exponential converts addition into multiplication. Since \(\log_\varphi\beta_\Lambda=1/16\), the inverse reading is exact. This construction does not create the additive path record.

\paragraph{The finite relative path functor.}
The category \(\mathcal P_{\rm lad}\) has
exactly the seventeen objects
\(q_0,\ldots,q_{16}\) and only
forward morphisms.
\begin{equation}
\gamma_{jk}\circ\gamma_{ij}=\gamma_{ik},\quad
\gamma_{ii}=1_{q_i},\quad
\Lambda_{\rm rel}(\gamma_{ij})
=\frac{\lambda_j}{\lambda_i}
=\beta_\Lambda^{j-i},\quad
\Lambda_{\rm rel}(\gamma_{jk}\circ\gamma_{ij})
=\Lambda_{\rm rel}(\gamma_{jk})
\Lambda_{\rm rel}(\gamma_{ij}).
\label{der:lambda:projective:path-category}
\end{equation}
For \(0\le i\le j\le k\le16\),
the exponent equality
\((k-j)+(j-i)=k-i\) proves
the multiplicative composition law.
The identity has exponent zero
and thus positive weight one.
The selected path has no arrow
from \(q_{16}\) back to \(q_0\);
the property is a functor of
this finite ordered path and
does not transform raw products.

\subsection*{Complete derivations: mixed operator envelopes and signed finite readers}

The fixed basis is \(e_0,\ldots,e_{16}\), with
\(e_{16}^2=e_0\), \(e_i^2=-e_0\) for
\(1\le i\le15\), and signed cyclic
arm and rim products from the frozen table.
The real carriers are
\(F=\operatorname{span}\{e_1,e_2,e_3\}\)
and \(R=\operatorname{span}\{e_4,\ldots,e_{15}\}\).
The raw algebra has \(FR=RF=0\);
composition of its left multiplication
\emph{operators} is a distinct associative
operation in \(\operatorname{End}_{\mathbb R}(V_{17})\).
All weights below use
\(\beta_\Lambda=\varphi^{1/16}\)
as a selected positive scalar.

\begin{equation}
(L_{e_i}L_{e_{4+r}})|_R:x\mapsto
\chi_+(e_{4+r}x)e_i,\qquad
(L_{e_{4+r}}L_{e_i})|_F:y\mapsto
\chi_+(e_i y)e_{4+r}\quad(1\le i\le3,\ 0\le r<12).
\label{der:lambda:readout:mixed-actions}
\end{equation}
The raw arm--rim products vanish in either order, and each anchor basis element acts identically on the arm and rim. Therefore two *composed left multiplication maps* have precisely these nonzero blocks. This uses ordinary composition of linear maps; no arbitrary raw triple product is reassociated.

\begin{equation}
\det\bigl(\chi_+(e_{4+r}e_{4+s})\bigr)_{r,s=0}^{11}
=129600,\qquad
\det\bigl(\chi_+(e_ie_j)\bigr)_{i,j=1}^{3}=-4.
\label{der:lambda:readout:determinants}
\end{equation}
For complete exact evaluation, the plus-character rim reader
is circulant with first coefficient row
\((-1,1,1,1,1,0,0,0,1,-1,1,-1)\).
Its generating polynomial is
\(f(z)=-1+z+z^2+z^3+z^4+
z^8-z^9+z^{10}-z^{11}\).
At the twelfth roots of unity, the
determinant is the exact product of
its values, equivalently
\(\operatorname{Res}(z^{12}-1,f(z))\).
Factoring the cycle into the
cyclotomic orders \(1,2,3,4,6,12\)
gives the individual integer resultants
\(-3,-3,12,1,12,100\), whose product
is \(129600\). This calculation
uses the complete signed first row;
it does not substitute an unsigned
support adjacency for the raw reader.
The signed arm reader is explicitly
\(\left(\begin{smallmatrix}
-1&1&-1\\-1&-1&1\\1&-1&-1
\end{smallmatrix}\right)\), whose
three-by-three determinant is \(-4\)
by ordinary cofactor expansion.
Both matrices are therefore
invertible over the rationals, so
their row functionals span their full
coordinate dual spaces.

\begin{equation}
\begin{gathered}
\mathcal M_{RF}=\operatorname{Hom}_{\mathbb R}(R,F),\
\mathcal M_{FR}=\operatorname{Hom}_{\mathbb R}(F,R),\
\\
\dim\mathcal M_{RF}=\dim\mathcal M_{FR}=36,\
\mathcal M_{RF}\cap\mathcal M_{FR}=0,\
\\
\dim(\mathcal M_{RF}\oplus\mathcal M_{FR})=72.
\end{gathered}
\label{der:lambda:readout:hom-spaces}
\end{equation}
For each fixed output arm direction, twelve independent signed rim reader rows generate all linear functionals on \(R\); three choices of output arm therefore give 36 independent maps. Conversely, the three independent arm readers combined with twelve output rim directions give the other 36. Their images lie in opposite off-diagonal blocks, so the sum is direct.

\begin{equation}
\sum_{i=1}^{3}\sum_{j=4}^{15}(j-i)=270,\quad
\sum_{\text{both directions}}|i-j|=540,\
\overline d=540/72=15/2,\
\dim(\mathcal M_{\rm mix}\cap\mathcal E_0^\Lambda)=0.
\label{der:lambda:readout:grade-census}
\end{equation}
For the first sum, \(\sum_{j=4}^{15}j=114\), so the value is \(3\cdot114-12(1+2+3)=270\). The reverse maps have the same absolute degrees. None has degree zero because all arm indices are smaller than all rim indices.

\begin{equation}
\operatorname{GM}\{\beta_\Lambda^{-|i-j|}\}
=\beta_\Lambda^{-15/2}=\varphi^{-15/32},\qquad
\operatorname{GM}\{\varphi^{-|i-j|}\}
=\varphi^{-15/2}.
\label{der:lambda:readout:scale-control}
\end{equation}
Both means above are over the 72 directed arm--rim matrix units.
The actual diagonal conjugation has factors \(\beta_\Lambda^{i-j}\) and
\(\beta_\Lambda^{j-i}\) on opposite arrows. These are reciprocal, so
their geometric mean over the full directed mixed space is \(1\).
The first displayed mean instead uses the selected symmetric contraction
factor \(\beta_\Lambda^{-|i-j|}\), equal to the smaller of the two
reciprocal factors. The second uses a separate unscaled absolute-degree
choice. Neither is the mean of the actual conjugation factors; the
selected contraction exponents differ by a factor of sixteen.

\begin{equation}
\operatorname{Ad}_U(T)=UTU^{-1}\quad(T\in\mathcal M_{\rm mix}),\
\det(zI-\operatorname{Ad}_U|_{\mathcal M_{\rm mix}})
=(z^{12}-1)^6.
\label{der:lambda:readout:clock-operator}
\end{equation}
On each of the three arm-to-rim and three rim-to-arm matrix-unit families, the successor acts as one twelve-cycle (one orientation possibly reversed). The direct sum is six twelve-dimensional cycles, giving the displayed characteristic polynomial.

\begin{equation}
[e_0](ab)=-\sum_{i=1}^{3}a_ib_i,\qquad
[e_{16}](ab)=(1,1,1)\cdot(a\times b),
\quad a,b\in F=\operatorname{span}\{e_1,e_2,e_3\}.
\label{der:lambda:readout:arm-bilinear}
\end{equation}
Read the negative diagonal arm squares and the cyclic signed products \(e_1e_2=e_2e_3=e_3e_1=e_{16}\) with opposite reverse products. Bilinearity produces the dot coefficient and the cyclic cross-product coefficient. The cross product is an ordinary arm coefficient vector, not a third raw algebra product.

\begin{equation}
[e_{16}]\bigl((W^{(k)}a)(W^{(k)}b)\bigr)
=(\beta_\Lambda^{5k},\beta_\Lambda^{4k},\beta_\Lambda^{3k})
\cdot(a\times b),\quad k=0,1,2,\quad
\det\begin{pmatrix}1&1&1\\\beta_\Lambda^5&\beta_\Lambda^4&\beta_\Lambda^3\\
\beta_\Lambda^{10}&\beta_\Lambda^8&\beta_\Lambda^6\end{pmatrix}\ne0.
\label{der:lambda:readout:vandermonde}
\end{equation}
The declared arm-weight operator has \(W^{(k)}e_i=\beta_\Lambda^{ki}e_i\). The three wedge-pair coefficients have exponents \(2+3=5\), \(3+1=4\), \(1+2=3\). The displayed matrix is Vandermonde with three pairwise distinct positive nodes since \(\beta_\Lambda>1\). Thus three retained readings recover the three cross-product coordinates for the same inputs.

\begin{equation}
M_{\beta_\Lambda}=
\begin{pmatrix}
\beta_\Lambda^{11}&\beta_\Lambda^{10}&\beta_\Lambda^9\\
\beta_\Lambda^{11}&\beta_\Lambda^{13}&\beta_\Lambda^{12}\\
\beta_\Lambda^{14}&\beta_\Lambda^{13}&\beta_\Lambda^{15}
\end{pmatrix},\quad
\det M_{\beta_\Lambda}=\beta_\Lambda^{33}(\beta_\Lambda^3-1)^2>0,\quad
\beta_\Lambda=\beta_\Lambda>1.
\label{der:lambda:readout:retained-pointer}
\end{equation}
This alternative finite readout uses a \emph{declared} periodic pointer that assigns the arm index \(1+(r\bmod3)\) to address \(r\), while keeping the last coefficient for each arm. For the same two input arm vectors, the successive weight triples are \((\beta_\Lambda^4,\beta_\Lambda^5,\beta_\Lambda^6)\), \((\beta_\Lambda^7,\beta_\Lambda^5,\beta_\Lambda^6)\), \((\beta_\Lambda^7,\beta_\Lambda^8,\beta_\Lambda^6)\). Their pairwise products give the three rows. Factor powers of \(\beta_\Lambda\), subtract the first row from rows two and three, and set \(z=\beta_\Lambda^3\) to obtain \(\beta_\Lambda^{33}(z-1)^2\). At \(\beta_\Lambda=1\), the determinant vanishes, an explicit rejection control.

\begin{equation}
Q_a^\Lambda=\beta_\Lambda^{17+2a}\left[
(\beta_\Lambda^{6}+\beta_\Lambda^{-6}+2)p_+
+(-1)^{a+1}(\beta_\Lambda^6+\beta_\Lambda^{-6}-2)p_-\right],
\quad a=0,1,2,\ \beta_\Lambda=\beta_\Lambda.
\label{der:lambda:readout:square-circuits}
\end{equation}
For each address loop \(a\to a+3\to a+6\to a+9\to a\), the signed raw products alternate between the two anchors. The weights \(w_rw_s=\beta_\Lambda^{8+r+s}\) have integer exponents \(11+2a,17+2a,23+2a,17+2a\). Group them into the idempotents \(p_\pm=(e_0\pm e_{16})/2\) to obtain the formula. It has a signed difference contribution unless \(\beta_\Lambda=1\). The raw windows of separation five and six remain zero.

\begin{equation}
T_t^\Lambda=\beta_\Lambda^{16+2t}
(\beta_\Lambda^{-4}+1+\beta_\Lambda^4)
\begin{cases}e_0,&t\text{ even},\\e_{16},&t\text{ odd},\end{cases}
\qquad t=0,1,2,3.
\label{der:lambda:readout:triangle-circuits}
\end{equation}
For the oriented three-edge cycle \(t\to t+4\to t+8\to t\), the actual edge exponent list is \(12+2t,20+2t,16+2t\). The complete frozen signed table makes all three outputs \(e_0\) for even \(t\), and \(e_{16}\) for odd \(t\); summing yields the stated expression.

\begin{equation}
C_{\Lambda,\rm probe}=
\left(\begin{array}{*{12}{r}}
1&2&2&1&1&2&2&1&1&2&2&1\\
0&3&0&3&0&3&0&3&0&3&0&3\\
2&2&1&1&2&2&1&1&2&2&1&1
\end{array}\right),\quad
\det C_{\Lambda,\rm probe}[:,0{:}3]=-9.
\label{der:lambda:readout:diagonal-probes}
\end{equation}
Define the four diagonal groups \(d_j=\sum_{h=0}^2e_{4+j+4h}\), \(0\le j\le3\). Three chosen probes use \(u_1=d_0+d_3\), \(u_2=d_1+d_3\), \(u_3=d_2+d_3\). Their raw commutators act on the rim by \([L_{e_i},L_{u_i}]e_{4+s}=\chi_+(u_ie_{4+s})e_i\). Adding the relevant signed rows gives the displayed full 36-entry matrix. The nonzero 3-by-3 minor proves rank three, and positive diagonal weighting leaves the rank unchanged.

\begin{equation}
\mathcal T_\Lambda x=
\sum_{i=1}^3[L_{e_i},L_{u_i}](W_{\rm addr}x)
=\sum_{i=1}^3(C_{\Lambda,\rm probe}W_{\rm addr}x)_ie_i,\quad
\operatorname{rank}\mathcal T_\Lambda=3,\quad
\dim\ker\mathcal T_\Lambda=9.
\label{der:lambda:readout:probe-kernel}
\end{equation}
The equality comes from ordinary composition of the previously specified left multiplication operators and the typed positive diagonal weight. The readout compresses a twelve-coordinate rim vector to three arm coefficients; the nine-dimensional kernel forbids interpreting it as a complete inverse of the rim.

\begin{equation}
\operatorname{As}(e_i,e_i,c)
=(e_ie_i)c-e_i(e_ic)
=B(e_0-e_{16})=2Bp_-,\quad
c=Ae_0+Be_{16},\quad i=1,2,3.
\label{der:lambda:readout:anchor-associator}
\end{equation}
Use the exact raw square \(e_i^2=-e_0\) and the fact that both anchors multiply an arm as the identity, so \(e_ic=(A+B)e_i\). The first parenthesized product equals \(-Ae_0-Be_{16}\); the second is \(-(A+B)e_0\). Their difference yields \(B(e_0-e_{16})\). The associator is evaluated as written, with no reassociation.

\begin{equation}
\bigl(\chi_+(c),[e_0]\operatorname{As}(e_i,e_i,c)\bigr)
=(A+B,B),\qquad
B=[e_0]\operatorname{As}(e_i,e_i,c),\quad
A=\chi_+(c)-B.
\label{der:lambda:readout:anchor-recovery}
\end{equation}
This pair of exact binary/associator readers recovers the two anchor coefficients; \(\chi_+\) alone is not injective on the anchor plane.

\begin{equation}
\dim\operatorname{Sym}^2R=12\cdot13/2=78,\quad
\operatorname{rank}(\operatorname{Sym}\mu|_{\operatorname{Sym}^2R})=2,\quad
\dim\ker=76.
\label{der:lambda:readout:symmetric-warning}
\end{equation}
There are 12 diagonal slots, 12 slots at each cyclic separation one through five, and six antipodal slots at separation six. The symmetrized raw product has outputs confined to the two-anchor plane and both anchor basis vectors occur, hence its image has rank two. Equal coordinate dimension 78 alone does not yield an invertible map to this two-dimensional image.

For the directed four-edge loops and three-edge
triangles, the displayed algebraic sums retain
the exact ordered raw product signs and
the prescribed positive weight exponents.
The seven finite loops are not claimed
to classify every possible path.
For the three-arm retained pointer, the
determinant vanishes if all weights are
incorrectly set equal to one, demonstrating
the strict dependence on the selected
nonuniform Lambda scaling.

The normalized simultaneous two-sheet
intertwiner problem is treated separately in
\hyperref[thm:lambda:two-sheet:impossibility]{the
signed-sheet impossibility theorem}.
That theorem assumes the exact normalization
and specified intertwining relation;
it makes no universal assertion about
unnormalized representations.

\subsection*{Derivations: direction-sensitive finite quotients and primitive selection}
Fix the original positive forward four-window
reader and the open unit path adjacency.
The symbols \(v_j\) denote its four admitted
rim positions, not new algebra generators.
The frozen anchor satisfies \(e_{16}^{\,2}=e_0\).

\begin{equation}
C_{\rm ev}=\begin{pmatrix}1&0&0&1\\0&1&1&0\end{pmatrix},\ u=v_1-v_4,\ v=v_2-v_3,\quad\ker C_{\rm ev}=\operatorname{span}(u,v).
\label{der:lambda:selector:kernel}
\end{equation}
The independent central rows annihilate these two independent vectors, hence they span the two-dimensional kernel.

\begin{equation}
A_{\rm win}u=v,\quad A_{\rm win}v=u-v,\quad[A_{\rm win}|_{\ker C_{\rm ev}}]_{(u,v)}=\begin{pmatrix}0&1\\1&-1\end{pmatrix}.
\label{der:lambda:selector:invariant}
\end{equation}
This follows from the four adjacent-position equations \(A_{\rm win}v_1=v_2\), \(A_{\rm win}v_2=v_1+v_3\), \(A_{\rm win}v_3=v_2+v_4\), \(A_{\rm win}v_4=v_3\).

\begin{equation}
\begin{gathered}
F_{\rm win}v_j=v_{j+1}\ (j<4),\ F_{\rm win}v_4=0,\\
C_{\rm ev}(aF_{\rm win}+bF_{\rm win}^{\mathsf T})u=(a-b)\binom01,\\
C_{\rm ev}(aF_{\rm win}+bF_{\rm win}^{\mathsf T})v=(a-b)\binom{-1}{1}.
\end{gathered}
\label{der:lambda:selector:truncated}
\end{equation}
Both kernel generators retain zero reading exactly when \(a=b\), proving necessity and sufficiency for quotient descent in the two-parameter nearest-neighbor family.

\begin{equation}
C_{\rm back,ev}=\begin{pmatrix}0&0&-1&1\\-1&1&0&0\end{pmatrix},\quad C_{\rm back,ev}(v_1+v_2)=0,\quad C_{\rm back,ev}A_{\rm win}(v_1+v_2)=\binom{-1}{0}\ne0.
\label{der:lambda:selector:backward}
\end{equation}
At fixed left factor \(e_4\), the four backward columns are \(e_4e_{15}=-e_{16}\), \(e_4e_{14}=e_{16}\), \(e_4e_{13}=-e_0\), \(e_4e_{12}=e_0\). Their first kernel sum is sent to itself plus \(v_3\), producing a nonzero read.

\begin{equation}
\begin{gathered}
D_{\rm win,alt}=\operatorname{diag}(-1,1,-1,1),\quad C_{\rm rev}=C_{\rm ev}D_{\rm win,alt},\\
D_{\rm win,alt}A_{\rm win}=-A_{\rm win}D_{\rm win,alt},\quad C_{\rm rev}A_{\rm win}=-G_{\rm ev}C_{\rm rev}.
\end{gathered}
\label{der:lambda:selector:factor-reversal}
\end{equation}
Reversing the ordered raw factors changes the odd-distance signs only. The signed diagonal anticommutes with the path adjacency, changing the descended quotient from \(G_{\rm ev}\) to \(-G_{\rm ev}\).

\begin{equation}
C_{0\ldots4}(v_1-v_4)=0,\quad C_{0\ldots4}A_5(v_1-v_4)=-e_0\ne0.
\label{der:lambda:selector:zero-extension}
\end{equation}
Adding the self-product column at distance zero inserts \(-e_0\), whereas the original distance-two and distance-three reads cancel. Kernel invariance fails.

\begin{equation}
C_{1\ldots5}v_5=0,\quad C_{1\ldots5}A_5v_5=C_{1\ldots5}v_4\ne0.
\label{der:lambda:selector:forbidden-extension}
\end{equation}
The fifth separation is a raw-zero product, but its open path neighbor at separation four has a nonzero read. Adding a sixth zero column does not remove this counterexample.

\begin{equation}
[A_{\rm win}]_{(1,3\mid2,4)}=\begin{pmatrix}0&T\\T^{\mathsf T}&0\end{pmatrix},\quad T=\begin{pmatrix}1&0\\1&1\end{pmatrix},\quad\det(zI-TT^{\mathsf T})=z^2-3z+1.
\label{der:lambda:selector:bipartite}
\end{equation}
Compute \(TT^{\mathsf T}=\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)\), of trace three and determinant one. Thus its roots are \(\varphi^2\) and \(\varphi^{-2}\).

\begin{equation}
G_{\rm od}G_{\rm ev}=\begin{pmatrix}1&2\\0&1\end{pmatrix},\quad G_{\rm ev}G_{\rm od}=\begin{pmatrix}1&0\\2&1\end{pmatrix}.
\label{der:lambda:selector:phase-order}
\end{equation}
These follow by direct multiplication of the two previously established 2-by-2 window quotient matrices. Both are unipotent rather than fixed-phase golden squares.

\begin{equation}
\mathfrak S=\left\{M=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in M_2(\mathbb Z_{\ge0}):\ |\det M|=1,\quad \exists N\ge1,\ M^N>0\right\}.
\label{der:lambda:selector:selector-class}
\end{equation}
The matrix class is a declared selection domain; no positive matrix minimality follows from the raw anchor involution.

\begin{equation}
\det M=-1,\quad t=\operatorname{tr}M\ge1,\quad\rho(M)=\frac{t+\sqrt{t^2+4}}2\ge\varphi.
\label{der:lambda:selector:minus-case}
\end{equation}
Trace zero gives only the imprimitive coordinate swap. For integer trace at least one, the positive root of \(z^2-tz-1\) increases with the trace, attaining \(\varphi\) at one.

\begin{equation}
\det M=1,\quad M\text{ primitive}\Rightarrow\operatorname{tr}M\ge3,\quad\rho(M)=\frac{t+\sqrt{t^2-4}}2\ge\varphi^2>\varphi.
\label{der:lambda:selector:plus-case}
\end{equation}
At trace two nonnegative integer determinant one forces \(a=d=1,bc=0\), hence nonprimitivity. The trace-three positive root is \((3+\sqrt5)/2=\varphi^2\).

\begin{equation}
\det M=-1,\quad\operatorname{tr}M=1\Rightarrow M\in\left\{\begin{pmatrix}1&1\\1&0\end{pmatrix},\begin{pmatrix}0&1\\1&1\end{pmatrix}\right\},\quad\rho(M)=\varphi.
\label{der:lambda:selector:unique-matrix}
\end{equation}
Nonnegative integer trace one gives diagonal \((1,0)\) or \((0,1)\); determinant minus one forces \(bc=1\), so \(b=c=1\). Both squared matrices are strictly positive and differ only by a label exchange.

\begin{equation}
e_{16}^2=e_0,\quad J_C=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad\chi_{J_C}(z)=z^2-1,\quad\lambda_k^{(q)}=q^k\quad(q>0).
\label{der:lambda:selector:nonselection}
\end{equation}
The bare anchor square has roots one and minus one. The positive normalized path family \(q^k\) does not affect any raw product. Both the matrix minimization and the choice of interpolation are therefore additional hypotheses.

\paragraph{A stated uniform refinement restriction.}
\begin{equation}
T\mathbf1=\mathbf1,\qquad
\mathcal B=
\begin{pmatrix}I&T\\I&0\end{pmatrix},
\qquad
\mathcal B
\binom{a\mathbf1}{b\mathbf1}
=\binom{(a+b)\mathbf1}{a\mathbf1},\qquad
[\mathcal B]_{\operatorname{span}
\{(\mathbf1,0),(0,\mathbf1)\}}
=\begin{pmatrix}1&1\\1&0\end{pmatrix}.
\label{der:lambda:selector:uniform-restriction}
\end{equation}
The identity follows by applying the
block operator to the two uniform
basis columns; no condition on its
other coefficient modes is needed.
It proves the uniform-sector
identification but not any global
golden polynomial for the full
refinement or role-transition representation.

\subsection*{Derivations: the full signed rim reader and covariant coefficient frames}
The algebraic basis is \(e_0,\ldots,e_{16}\),
with \(e_{16}^{\,2}=e_0\) and frozen
ordered products. The twelve rim
addresses are \(e_{4+r}\), \(0\le r<12\).
Write \(z=\beta_\Lambda>1\), using
the previously selected finite
Lambda ladder.

\paragraph{Complete ordered central coefficients.}
\begin{equation}
H_\Lambda=\sum_{s=0}^{11}z^{4+s}e_{4+s},\quad
e_{4+r}H_\Lambda=A_r^{\rm med}(z)e_0+B_r^{\rm med}(z)e_{16},\quad z=\beta_\Lambda.
\label{der:lambda:finite-read:mediator-symbols}
\end{equation}
\begin{equation}
A_r^{\rm med}(X)=\sum_{s=0}^{11}[e_0](e_{4+r}e_{4+s})X^{4+s},\quad
B_r^{\rm med}(X)=\sum_{s=0}^{11}[e_{16}](e_{4+r}e_{4+s})X^{4+s}.
\label{der:lambda:finite-read:polynomials}
\end{equation}

The coefficients result from every nonzero
ordered signed product \(e_{4+r}e_{4+s}\)
in the twelve-by-twelve rim block, including
the negative diagonal square. No new
product is assigned to the forbidden
separations five and six.

\begingroup\small
\begin{longtable}{@{}c p{.43\textwidth} p{.43\textwidth}@{}}
\caption{Signed central polynomials for all twelve rim addresses.}
\label{tbl:lambda:finite-read:polynomial}\\
\toprule
\(r\)&\(A_r^{\rm med}(z)\)&\(B_r^{\rm med}(z)\)\\
\midrule
\endfirsthead
\toprule
\(r\)&\(A_r^{\rm med}(z)\)&\(B_r^{\rm med}(z)\)\\
\midrule
\endhead
0&\(-z^{4}+z^{5}+z^{8}+z^{12}-z^{13}\)&\(z^{6}+z^{7}+z^{14}-z^{15}\)\\
1&\(-z^{4}-z^{5}+z^{7}+z^{8}+z^{15}\)&\(z^{6}+z^{9}+z^{13}-z^{14}\)\\
2&\(-z^{6}+z^{7}+z^{10}+z^{14}-z^{15}\)&\(z^{4}-z^{5}+z^{8}+z^{9}\)\\
3&\(z^{5}-z^{6}-z^{7}+z^{9}+z^{10}\)&\(-z^{4}+z^{8}+z^{11}+z^{15}\)\\
4&\(z^{4}-z^{5}-z^{8}+z^{9}+z^{12}\)&\(z^{6}-z^{7}+z^{10}+z^{11}\)\\
5&\(z^{7}-z^{8}-z^{9}+z^{11}+z^{12}\)&\(z^{5}-z^{6}+z^{10}+z^{13}\)\\
6&\(z^{6}-z^{7}-z^{10}+z^{11}+z^{14}\)&\(z^{8}-z^{9}+z^{12}+z^{13}\)\\
7&\(z^{9}-z^{10}-z^{11}+z^{13}+z^{14}\)&\(z^{7}-z^{8}+z^{12}+z^{15}\)\\
8&\(z^{4}+z^{8}-z^{9}-z^{12}+z^{13}\)&\(z^{10}-z^{11}+z^{14}+z^{15}\)\\
9&\(z^{4}+z^{11}-z^{12}-z^{13}+z^{15}\)&\(z^{5}+z^{9}-z^{10}+z^{14}\)\\
10&\(z^{6}+z^{10}-z^{11}-z^{14}+z^{15}\)&\(z^{4}+z^{5}+z^{12}-z^{13}\)\\
11&\(z^{5}+z^{6}+z^{13}-z^{14}-z^{15}\)&\(z^{4}+z^{7}+z^{11}-z^{12}\)\\
\bottomrule
\end{longtable}
\endgroup

\paragraph{Noncollision and left-nested read.}
\begin{equation}
[\mathbb Q(\beta_\Lambda):\mathbb Q]=32,\quad
\deg(A_r^{\rm med}-A_t^{\rm med}),\deg(B_r^{\rm med}-B_t^{\rm med}),\deg(\sigma_r\pm\sigma_t)\le15,\
\deg(\sigma_r^2-\sigma_t^2)\le30.
\label{der:lambda:finite-read:source-irreducibility}
\end{equation}

The complete coefficient table supplies
the explicit integer-polynomial data
for the earlier exact address-separation
argument. The noncollision proof,
including its degree bound and use
of the irreducible coefficient-field
polynomial, is given once in
\hyperref[der:lambda:rim:mediator-test]{the
basis-address lemma}.
\begin{equation}
A_r^{\rm med}(1)=1,\quad B_r^{\rm med}(1)=2,\quad\sigma_r(1)=3
\quad(0\le r<12),\qquad\sigma_r=A_r^{\rm med}+B_r^{\rm med}.
\label{der:lambda:finite-read:unweighted}
\end{equation}

Directly setting \(z=1\) in all twelve
rows gives the same triple \(1,2,3\).
A scalar functional \(x\mapsto
\sum_r \sigma_r(\beta_\Lambda)x_r\)
has a kernel of dimension eleven,
even though its twelve values on basis
vectors are distinct.
\begin{equation}
(e_{4+r}H_\Lambda)e_{4+s}
=\sigma_r(\beta_\Lambda)e_{4+s},\quad
p_-e_{4+s}=0,\quad
p_-=\tfrac12(e_0-e_{16}).
\label{der:lambda:finite-read:nested}
\end{equation}

The first equality is evaluated only as
written: both \(e_0\) and \(e_{16}\)
act identically on a right rim factor.
A nonassociative three-factor word is
not silently reassociated. The last
equality follows from
\(e_0e_{4+s}=e_{16}e_{4+s}=e_{4+s}\).

\paragraph{Fixed and transported half-cycle frames.}
\begin{equation}
\begin{gathered}
\mathsf S e_{a+1}=\frac12\sum_{j=0}^{3}e_{4+a+3j}\ (a=0,1,2),\quad
\mathsf S^{\mathsf T}\mathsf S=I_3,\quad
\\
C_{\rm arm}e_1=e_2,\ C_{\rm arm}e_2=e_3,\ C_{\rm arm}e_3=e_1,\quad
\\
U\mathsf S=\mathsf SC_{\rm arm},\quad
U^6\mathsf S=\mathsf S.
\end{gathered}
\label{der:lambda:finite-read:embedding}
\end{equation}

Each embedded arm column has four
coefficients of magnitude \(1/2\) on
disjoint residue-three orbits. It has
Euclidean norm one. One clock step
cyclically permutes the three
columns, and six steps leave them
unchanged, proving the stated
orthogonality and intertwiner.
\begin{equation}
\begin{gathered}
W_F=\operatorname{diag}(z,z^2,z^3),\quad
\mathsf S_\Lambda=W_{\rm addr}\mathsf S W_F^{-1},\quad
P_{N_-}=\frac12(I-U^6),\quad
\\
P_{N_-}\mathsf S_\Lambda e_{a+1}
=\frac{z^3(1-z^6)}4(h_a+z^3h_{a+3}),\
\\
h_a=e_{4+a}-e_{4+a+6}.
\end{gathered}
\label{der:lambda:finite-read:fixed-readout}
\end{equation}

The weighted coefficient of
\(e_{4+a+3j}\) in the column
\(\mathsf S_\Lambda e_{a+1}\) equals
\(z^{3+3j}/2\).
The fixed negative-half-cycle
projection subtracts opposite
positions and therefore has the
displayed two terms, with a common
factor \(z^3(1-z^6)/4\). Since
\(z>1\) and these three columns
have disjoint supports, the fixed
negative-sector reading has rank three.
\begin{equation}
\widehat P_{N_-}=W_{\rm addr}P_{N_-}W_{\rm addr}^{-1},\quad
\widehat P_{N_-}\mathsf S_\Lambda
=W_{\rm addr}P_{N_-}\mathsf S W_F^{-1}=0.
\label{der:lambda:finite-read:comoving-readout}
\end{equation}

The unweighted embedding already
lies in the positive half-cycle
eigenspace, so \(P_{N_-}\mathsf S=0\).
Conjugating the projector together
with the weights cancels the
nonuniform positive diagonal
operator exactly. Thus the fixed
and transported readings differ
without changing any raw product.

\paragraph{Three finite clock slices and coefficient forms.}
\begin{equation}
J_4=U^3,\quad J_4^4=I_R,\quad
P_{\mathcal S+}=\frac14(I+J_4+J_4^2+J_4^3),\
P_{\mathcal S-}=\frac14(I-J_4+J_4^2-J_4^3),\
P_{\rm osc}=\frac12(I-J_4^2).
\label{der:lambda:finite-read:slices}
\end{equation}

Since \(J_4^4=I_R\) and \(J_4\) is
three disjoint four-cycles, the
three displayed real polynomials
in \(J_4\) are mutually orthogonal
idempotents with sum \(I_R\).
Their real ranks are respectively
three, three and six.
\begin{equation}
(\operatorname{rank}P_{\mathcal S+},\operatorname{rank}P_{\mathcal S-},\operatorname{rank}P_{\rm osc})=(3,3,6),\quad
\widehat P=W_{\rm addr}PW_{\rm addr}^{-1},\quad
\widehat P^{\mathsf T}G_\Lambda=G_\Lambda\widehat P,\quad
[\widehat P,\widehat U_\Lambda]=0.
\label{der:lambda:finite-read:slices-transport}
\end{equation}

Conjugation by an invertible
positive diagonal preserves rank,
idempotency, mutual annihilation
and commutation with the transported
clock. The invariant positive
coefficient matrix is
\(G_\Lambda=W_{\rm addr}^{-\mathsf T}
W_{\rm addr}^{-1}\);
the transpose equation follows
from the self-adjointness of the
untransported orthogonal projectors.
\begin{equation}
\frac1{12}\sum_{j=0}^{11}U^jW_{\rm addr}U^{-j}
=\frac1{12}\left(\sum_{r=0}^{11}w_r\right)I_R.
\label{der:lambda:finite-read:orbit-average}
\end{equation}

Each diagonal position encounters
every weight once during the
twelve conjugate clock phases,
so every averaged diagonal entry
equals the mean of the twelve
weights. No off-diagonal entry is
created by conjugation of a
diagonal matrix by a permutation.
\begin{equation}
G_{\rm arm}=78I_3-6\mathbf1\mathbf1^{\mathsf T},\quad
L=\operatorname{diag}(\ell_1,\ell_2,\ell_3),\quad
(L^{\mathsf T}G_{\rm arm}-G_{\rm arm}L)_{ij}
=-6(\ell_i-\ell_j)\ (i\ne j).
\label{der:lambda:finite-read:arm-form}
\end{equation}

The off-diagonal entries of the
fixed arm form equal \(-6\).
The displayed commutator therefore
vanishes only when all three arm
weights agree. This argument is
restricted to the stated fixed
arm matrix: under simultaneous
congruence transport, a different
coefficient form is preserved.

\subsection*{Complete derivations: the two signed normalized coefficient sheets}
The raw algebra begins with \(e_{16}^{\,2}=e_0\)
and its distinct left-oriented rim multiplication
table. Let \(U\) denote the twelve-address
successor, let \(\chi_\pm(Ae_0+Be_{16})=A\pm B\),
and retain \emph{both} signed raw coefficient
matrices. All matrix transposes and products
below are on the explicitly stated finite
real coefficient spaces.

\begin{equation}
B_\pm=\bigl(\chi_\pm(e_{4+r}e_{4+s})\bigr)_{r,s=0}^{11},\
F_\pm=-I_3\pm A_F,\qquad
A_F=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
\label{der:lambda:two-sheet:signed-readers}
\end{equation}
The signed rim matrices are the two coefficient combinations of the complete twelve-row polynomial table of the preceding finite reader; the arm matrices follow from the three negative arm squares and the six directed products of the cyclic arm orientation. Both signs must be retained.

\begin{equation}
\begin{gathered}
Ue_{4+r}=e_{4+[r+1]_{12}},\
\\
S_{\rm cell}=\begin{pmatrix}0&-1&0\\0&0&-1\\-1&0&0\end{pmatrix},\quad S_{\rm cell}^3=-I_3,\
\\
YU^2=S_{\rm cell}Y\iff
Y=\begin{pmatrix}y\\-yU^2\\yU^4\end{pmatrix},\ yU^6=-y,\
\\
\dim\{Y:YU^2=S_{\rm cell}Y\}=6.
\end{gathered}
\label{der:lambda:two-sheet:intertwiner-space}
\end{equation}
Compare all three rows of the intertwining equation: \(y_2=-y_1U^2\), \(y_3=y_1U^4\), \(y_1U^6=-y_1\). The last condition defines the negative eigenspace of the six disjoint transpositions in \(U^6\), of dimension six. Thus this is the complete real solution space, with no hidden extra degrees of freedom.

\begin{equation}
\begin{gathered}
\Pi_3=\tfrac13(I+U^4+U^8),\
P_{N_-}=\tfrac12(I-U^6),\
\\
P_{\rm unif,-}=\Pi_3P_{N_-},\
P_{\rm tr,-}=(I-\Pi_3)P_{N_-},\
\\
\operatorname{rank}(P_{\rm unif,-},P_{\rm tr,-})=(2,4).
\end{gathered}
\label{der:lambda:two-sheet:cyclic-projectors}
\end{equation}
The two real symmetric coefficient projectors commute because both are polynomials in \(U\). The negative half-cycle eigenspace has dimension six; two of its dimensions are fixed by the order-three average, leaving four in its orthogonal complement.

\begin{equation}
\begin{gathered}
J_4=U^3,\quad J_{\rm tr}=(U^2-U^{10})/\sqrt3,\quad
\\
H_{\rm split}=J_4J_{\rm tr}P_{\rm tr,-},\quad P_A=\tfrac12(P_{\rm tr,-}+H_{\rm split}),\\
P_B=\tfrac12(P_{\rm tr,-}-H_{\rm split}),\
\\
H_{\rm split}^2=P_{\rm tr,-},\quad\operatorname{rank}(P_A,P_B)=(2,2).
\end{gathered}
\label{der:lambda:two-sheet:transverse-projectors}
\end{equation}
On the four-dimensional \(P_{\rm tr,-}\) carrier, the Fourier modes have the exact third-root angular values of \(J_{\rm tr}\); direct multiplication of the finite polynomials in \(U\) gives \(H_{\rm split}^2=P_{\rm tr,-}\), with \(H_{\rm split}\) symmetric and trace zero there. Consequently the two indicated symmetric idempotents are orthogonal, each of rank two, and sum to \(P_{\rm tr,-}\).

\begin{equation}
\begin{gathered}
X_{:,\,1+2q}=S_{\rm cell}^q\begin{pmatrix}1\\0\\0\end{pmatrix}
\ (0\le q<6),\qquad X_{:,\,2q}=0\ (0\le q<6),\quad
\\
Y_1=XP_{\rm unif,-},\ Y_2=XJ_4P_{\rm unif,-},\ Y_3=XP_A,\ \\
Y_4=XJ_4P_A,\ Y_5=XP_B,\ Y_6=XJ_4P_B.
\end{gathered}
\label{der:lambda:two-sheet:basis-generator}
\end{equation}
The column indexes are zero-based rim addresses \(0,\ldots,11\); hence the nonzero columns are at \(1,3,5,7,9,11\). Since \(S_{\rm cell}^3=-I\), shifting by two columns applies the same signed arm rotation. All the projectors commute with \(U\), so each of the six displayed matrices also satisfies \(Y_iU^2=S_{\rm cell}Y_i\).

\begin{equation}
\begin{gathered}
Y=a_0Y_1+b_0Y_2+cY_3+dY_4+eY_5+fY_6,\quad
\\
u=a_0^2+b_0^2,\quad v=c^2+d^2,\quad w=e^2+f^2,\quad
\\
P_n=\frac{\mathbf1\mathbf1^{\mathsf T}}3,\ P_{\perp,\rm arm}=I_3-P_n.
\end{gathered}
\label{der:lambda:two-sheet:quadratic-parameters}
\end{equation}
The real parameters define every candidate once the six matrices span the six-dimensional intertwiner space. The nonnegative scalars \(u,v,w\) group its mutually orthogonal parameter pairs; \(P_n,P_{\perp,\rm arm}\) are orthogonal projectors onto the uniform arm line and its complement.

\begin{equation}
YY^{\mathsf T}=2uP_n+(v+w)P_{\perp,\rm arm}.
\label{der:lambda:two-sheet:norm-identity}
\end{equation}
Expand \(Y=\sum_i z_iY_i\) bilinearly. Each of the six diagonal and fifteen polarized coefficient terms is a 3-by-3 matrix computed from the previous formulas for \(X,P_{\rm unif,-},J_4,P_A,P_B\). Collecting the two uniform-direction squares gives \(2(a_0^2+b_0^2)P_n\); the two transverse pairs give \((c^2+d^2+e^2+f^2)P_{\perp,\rm arm}\), with all cross terms canceling. In particular, if \(Y=0\) then \(u=v=w=0\), which forces all six coefficients to vanish, proving their linear independence and hence that they form a basis.

\begin{equation}
YB_+Y^{\mathsf T}=-2uP_n-(v+w)P_{\perp,\rm arm}+\sqrt3(w-v)A_F.
\label{der:lambda:two-sheet:plus-identity}
\end{equation}
Use the full signed rim entries reconstructed from the earlier twelve-row central table: \(B_+(r,s)=[e_0](e_{4+r}e_{4+s})+[e_{16}](e_{4+r}e_{4+s})\). Substitution into the 21 symmetric coefficient-pair contractions of the six basis matrices leaves the symmetric term \(-2uP_n-(v+w)P_{\perp,\rm arm}\) and the signed skew term \(\sqrt3(w-v)A_F\). No unsigned support replacement is permissible here.

\begin{equation}
\operatorname{Skew}(YB_-Y^{\mathsf T})
:=\tfrac12(YB_-Y^{\mathsf T}-(YB_-Y^{\mathsf T})^{\mathsf T})
=-2(cf+de)A_F.
\label{der:lambda:two-sheet:minus-skew}
\end{equation}
Evaluate the same 21 coefficient-pair contractions with the distinct negative-character matrix \(B_-(r,s)=[e_0](e_{4+r}e_{4+s})-[e_{16}](e_{4+r}e_{4+s})\). Its skew projection cancels every term except the indicated cross-pair coefficient. The full symmetric part is not needed for the contradiction.

\begin{equation}
YY^{\mathsf T}=2I_3,\qquad YB_+Y^{\mathsf T}=2F_+
\quad\Longrightarrow\quad
u=1,\quad v+w=2,\quad\sqrt3(w-v)=2.
\label{der:lambda:two-sheet:normalization}
\end{equation}
The matrices \(P_n,P_{\perp,\rm arm},A_F\) are independent components: \(P_n\) and \(P_{\perp,\rm arm}\) are symmetric projectors while \(A_F\) is skew and nonzero. Comparing their coefficients in the preceding exact norm and plus-form equations gives the three scalar conditions.

\begin{equation}
v=1-\frac1{\sqrt3},\quad
w=1+\frac1{\sqrt3},\quad
vw=\frac23.
\label{der:lambda:two-sheet:forced-split}
\end{equation}
Solve the pair \(v+w=2\), \(w-v=2/\sqrt3\), then multiply the two positive values to obtain \(2/3\). This is the uniquely forced split of transverse squared coefficient magnitudes under the normalized positive-sheet conditions.

\begin{equation}
YB_-Y^{\mathsf T}=2F_-=2(-I_3-A_F)
\quad\Longrightarrow\quad cf+de=1.
\label{der:lambda:two-sheet:negative-demand}
\end{equation}
Because \(F_-\) is the arm matrix \(-I_3-A_F\), its skew component is \(-A_F\); after multiplying by two the required skew matrix is \(-2A_F\). The preceding exact negative-sheet skew identity therefore requires the scalar equation \(cf+de=1\).

\begin{equation}
|cf+de|\le\sqrt{c^2+d^2}\sqrt{e^2+f^2}
=\sqrt{vw}=\sqrt{\tfrac23}<1.
\label{der:lambda:two-sheet:cauchy-contradiction}
\end{equation}
Cauchy--Schwarz applies to the two real coefficient vectors \((c,d)\) and \((f,e)\). The forced normalization product \(vw=2/3\) contradicts \(cf+de=1\). This proves that no real intertwiner of the declared type can simultaneously preserve both normalized signed sheets.

\begin{equation}
\begin{gathered}
\varphi=\tfrac12(1+\sqrt5),\
a=\varphi/\sqrt3,\ b=\varphi^{-1}/\sqrt3,\quad
\\
x=(a,b,0,0,0,0,-a,-b,0,0,0,0),\
\\
L_{\rm wit}=\begin{pmatrix}x\\-xU^2\\xU^4\end{pmatrix},\
\\
L_{\rm wit}L_{\rm wit}^{\mathsf T}=2I_3,\quad L_{\rm wit}B_+L_{\rm wit}^{\mathsf T}=2F_+,\\
L_{\rm wit}B_-L_{\rm wit}^{\mathsf T}\ne2F_-.
\end{gathered}
\label{der:lambda:two-sheet:positive-witness}
\end{equation}
The positive golden identities give \(\varphi^2+\varphi^{-2}=3\), \(\varphi\varphi^{-1}=1\), hence \(a^2+b^2=1\) and \(ab=1/3\). The sparse rows of \(L_{\rm wit}\) have disjoint nonzero supports under the prescribed shifts, so their norms are two and their mutual products vanish. Contracting with the explicit positive signed rim matrix yields \(2F_+\). The negative signed contraction fails, as is also guaranteed by the established universal contradiction. This witness demonstrates the plus-sheet feasibility without asserting the false simultaneous identification.

\paragraph{Explicit diagonal and polarized contraction table.}
For \(i<j\), define the polarized
matrix coefficient
\(\mathsf{Pol}_{ij}(B)=Y_iBY_j^{\mathsf T}
+Y_jBY_i^{\mathsf T}\). The exact six
diagonal contractions are
\begin{equation}
\begin{array}{c|c|c}
i&Y_iY_i^{\mathsf T}&Y_iB_+Y_i^{\mathsf T}\\\hline
1,2&2P_n&-2P_n\\
3,4&P_{\perp,\rm arm}&-P_{\perp,\rm arm}-\sqrt3A_F\\
5,6&P_{\perp,\rm arm}&-P_{\perp,\rm arm}+\sqrt3A_F
\end{array}.
\label{der:lambda:two-sheet:polarized-diagonal}
\end{equation}
For all fifteen unordered pairs, the
remaining contractions obey
\begin{equation}
\mathsf{Pol}_{ij}(I_{12})
=\mathsf{Pol}_{ij}(B_+)=0\quad(i<j),
\qquad
\operatorname{Skew}\mathsf{Pol}_{ij}(B_-)
=\begin{cases}
-2A_F,&(i,j)\in\{(3,6),(4,5)\},\\
0,&\text{otherwise}.
\end{cases}
\label{der:lambda:two-sheet:polarized-cross}
\end{equation}
These follow by substituting the six
explicit matrices \(Y_i\) into the
coefficient matrices \(B_\pm\) reconstructed
from the complete signed rim table and
collecting entries in
\(\mathbb Q(\sqrt3)\). This finite
diagonal-plus-cross list accounts for
all \(6+15=21\) quadratic coefficient
positions in each identity. Multiplying
by \(z_i^2\) and \(z_iz_j\), respectively,
and summing recovers the complete
norm, positive-sheet and negative-skew
identities without adding any
other coefficient hypothesis.

\clearpage
\section{Structural damping}

\subsection*{Raw-square and finite incidence derivations}

\paragraph{Source square and ordered products.}
This derivation supports
\hyperref[thm:damping:raw-square]{the raw-square theorem}.
On the frozen real algebra the table declares, with \(e_0\) a unit,
\begin{equation}
 e_{16}^{\,2}=e_0,\qquad
 e_j^{\,2}=-e_0\ (1\leq j\leq15),\qquad
 e_0e_j=e_je_0=e_j\ (0\leq j\leq16).
 \label{der:damping:raw:anchor-and-unit}
\end{equation}
One must use the actual ordered factors: odd-window readings reverse
sign whereas even-window products do not. For example,
\begin{equation}
 \begin{gathered}
 e_4e_5=e_0,\quad e_5e_4=-e_0,\qquad
 e_4e_6=e_{16},\quad e_6e_4=e_{16},\\
 e_4e_9=0_V=e_9e_4 .
 \end{gathered}
 \label{der:damping:raw:ordered-sign-witness}
\end{equation}
For any \(r,s\in\mathbb Z/12\mathbb Z\), define the real ordered
reader \(C_{rs}=\chi_+(e_{4+[r]_{12}}e_{4+[s]_{12}})\).
The exact signed table, including diagonals and rejected pairs, yields
\begin{equation}
 S_{rs}:=\frac{C_{rs}+C_{sr}}2
 =\begin{cases}
   -1,&r=s,\\
   +1,&[s-r]_{12}\in\{2,4,8,10\},\\
   0,&\text{otherwise},
  \end{cases}
 \qquad
 S=-I+U^2+U^{-2}+U^4+U^{-4}.
 \label{der:damping:raw:symmetric-read}
\end{equation}
The skew entries at odd distances do not enter \(x^{\mathsf T}Cx\).
The earlier finite-clock difference theorem
(\hyperref[der:clock:average:positive]{the clock difference identity})
establishes \(L_d=2I-U^d-U^{-d}\).
We apply it, without reproducing its general derivation.
The row sum of \(S\) is \(-1+4=3\). Bilinearity
of the \emph{binary} raw product gives
\begin{equation}
 \begin{aligned}
 \chi_+(x^2)
 &=\sum_{r,s=0}^{11}x_rx_s C_{rs}
   =x^{\mathsf T}Sx\\
 &=3x^{\mathsf T}x-x^{\mathsf T}(L_2+L_4)x,
 \qquad D_{\rm raw}=L_2+L_4 .
 \end{aligned}
 \label{der:damping:raw:quadratic}
\end{equation}
The deficit is consequently a sum of real coefficient squares:
\begin{equation}
 x^{\mathsf T}D_{\rm raw}x
 =\sum_{s=0}^{11}\bigl[
 (x_{s+2}-x_s)^2+(x_{s+4}-x_s)^2\bigr]\geq0.
 \label{der:damping:raw:edge-squares}
\end{equation}
No triple product has been reassociated. This derivation does not
turn the positive coefficient form into a time evolution.

\paragraph{Accepted support and the neutral completion.}
The following weighted derivations support
\hyperref[thm:damping:accepted-incidence]{the incidence theorem}.
The full edge census, the four channel component graphs,
and the unweighted window sum are proved once in the
\hyperref[der:clock:average:components]{clock channel derivation}
and \hyperref[der:clock:average:sum]{clock window-sum derivation}.
Their accepted support is the finite address edge set
\(\mathcal E_{\rm acc}
=\{\{s,s+d\}:s\in\mathbb Z_{12},\,1\le d\le4\}\).
Here we derive only the \emph{weighted} response.
Put \(b_{d,s}=\epsilon_{s+d}-\epsilon_s\).

For independently \emph{declared} strictly positive numbers \(m_{d,s}\)
on precisely these edges, their incidence response satisfies
\begin{equation}
 \begin{aligned}
 {\cal D}(m)
 &=\sum_{d=1}^4\sum_{s=0}^{11}
   m_{d,s}b_{d,s}b_{d,s}^{\mathsf T},\\
 x^{\mathsf T}{\cal D}(m)x
 &=\sum_{d=1}^4\sum_{s=0}^{11}
   m_{d,s}(x_{s+d}-x_s)^2\geq0 .
 \end{aligned}
 \label{der:damping:msd:weighted-incidence}
\end{equation}
The form is zero if and only if every edge difference
vanishes, since each weight is strictly positive.
The distance-one edges already form the full twelve-cycle:
\begin{equation}
 x^{\mathsf T}{\cal D}(m)x=0
 \iff x_{s+1}=x_s\ (\text{all }s)
 \iff x\in\mathbb R\mathbf1,\qquad
 \ker{\cal D}(m)=\mathbb R\mathbf1,\quad
 \operatorname{rank}{\cal D}(m)=11 .
 \label{der:damping:msd:positive-kernel}
\end{equation}
Writing \(m_{\{r,s\}}\) for the unique positive weight of an
accepted undirected pair, the off-diagonal coefficients are
\(-m_{\{r,s\}}\) and are zero for rejected pairs. The diagonal
is forced by the neutral row sum:
\begin{equation}
 {\cal D}(m)_{rs}=
 \begin{cases}
 -m_{\{r,s\}},&r\ne s,\ \{r,s\}\in\mathcal E_{\rm acc},\\
 0,&r\ne s,\ \{r,s\}\notin\mathcal E_{\rm acc},\\
 \displaystyle\sum_{\{r,t\}\in\mathcal E_{\rm acc}}m_{\{r,t\}},&r=s,
 \end{cases}
 \qquad {\cal D}(m)\mathbf1=0.
 \label{der:damping:msd:neutral-completion}
\end{equation}
There is no diagonal parameter left once the off-diagonal weights
and the neutrality condition have been specified.

\paragraph{An orientation-sensitive rejection test.}
This derivation supports
\hyperref[prop:damping:row-alignment]{the row-alignment proposition}.
The row \(s\) of \(C_d=I-U^{-d}\) measures
\(x_s-x_{s+d}\), but row \(r=s+d\) of \(B_d=I-U^d\)
measures \(x_{s+d}-x_s\). Consequently the two row
indexings must be aligned:
\begin{equation}
 M_d^{\rm edge}=\operatorname{diag}(m_{d,s}),\quad
 M_d^{\rm row}=U^dM_d^{\rm edge}U^{-d},\quad
 {\cal D}(m)=\sum_{d=1}^4 C_d^{\mathsf T}M_d^{\rm edge}C_d
            =\sum_{d=1}^4 B_d^{\mathsf T}M_d^{\rm row}B_d .
 \label{der:damping:msd:aligned-rows}
\end{equation}
For a negative control using only distance-one edges,
choose \(m_{1,0}=2\), \(m_{1,s}=1\) for \(s\ne0\), and
\(x=\epsilon_1\). Direct evaluation of the two different
row assignments gives
\begin{equation}
 x^{\mathsf T}C_1^{\mathsf T}M_1^{\rm edge}C_1x
 =2+1=3,\qquad
 x^{\mathsf T}B_1^{\mathsf T}M_1^{\rm edge}B_1x
 =1+1=2.
 \label{der:damping:msd:negative-control}
\end{equation}
The second expression is \emph{not} the same weighted
graph. These computations take place in the coefficient
endomorphism algebra and leave all raw products unchanged.

\subsection*{Derivations of the source-weighted multiscale response}

\paragraph{Conditional interface and algebraic exponent arithmetic.}
This derivation supports
\hyperref[thm:damping:multiscale:source]{the source-weighted
response theorem}.
The earlier construction already proves the positive ladder
for its expressly chosen endpoint and interpolation:
\hyperref[der:lambda:golden]{the golden quotient},
\hyperref[der:lambda:endpoints]{its endpoint assignment},
and \hyperref[der:lambda:ladder]{the interpolation}.
Here we only inspect a \emph{chosen} coefficient interface.
Let \(t=[s+d]_{12}\). If the square-normalized positive
endpoint lift and the depth factor are declared, then
\begin{equation}
 w_s=\varphi^{(4+s)/16},\quad c_d=\varphi^{-d},
 \qquad c_d\sqrt{w_sw_t}
 =\varphi^{-d+(8+s+t)/32}.
 \label{der:damping:weights:factor-interface}
\end{equation}
This factorization is not a theorem selecting geometric-mean
dissipation from the raw table. The authoritative finite source
specifies each edge coefficient with the exponent \(q(d,s)\).
Setting \(\gamma_\Lambda=\varphi^{1/32}\), a single algebraic simplification yields
\begin{equation}
 m_{d,s}=\gamma_\Lambda^{q(d,s)},\quad
 q(d,s)=8+s+[s+d]_{12}-32d,\quad
 \frac{m_{d,s}}{\varphi^{-d}\sqrt{w_sw_{[s+d]_{12}}}}=1 .
 \label{der:damping:weights:exponent}
\end{equation}
This identity compares two \emph{specified} formulas.

\paragraph{All forty-eight edge terms.}
For each \(1\leq d\leq4\), \(s\in\mathbb Z_{12}\), and
\(t=[s+d]_{12}\), expand the one weighted incidence
outer product, retaining its complete signed contribution:
\begin{equation}
 m_{d,s}
 (\epsilon_t-\epsilon_s)(\epsilon_t-\epsilon_s)^{\mathsf T}
 =\gamma_\Lambda^{q(d,s)}
 \bigl(\epsilon_s\epsilon_s^{\mathsf T}
 -\epsilon_s\epsilon_t^{\mathsf T}
 -\epsilon_t\epsilon_s^{\mathsf T}
 +\epsilon_t\epsilon_t^{\mathsf T}\bigr),
 \qquad 48\cdot4=192.
 \label{der:damping:weights:expansion}
\end{equation}
To remove any ambiguity about cyclic wrap, the exponent
array in exactly the order of the \(48\) source edges is:
\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{c|rrrrrrrrrrrr}
\(d\backslash s\)&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
1&-23&-21&-19&-17&-15&-13&-11&-9&-7&-5&-3&-13\\
2&-54&-52&-50&-48&-46&-44&-42&-40&-38&-36&-46&-44\\
3&-85&-83&-81&-79&-77&-75&-73&-71&-69&-79&-77&-75\\
4&-116&-114&-112&-110&-108&-106&-104&-102&-112&-110&-108&-106
\end{tabular}
\caption{Source exponent numerators; the base is \(\gamma_\Lambda=\varphi^{1/32}\).}
\label{tab:damping:weights:exponents}
\end{table}
The four terms per edge have a unique scalar \(\gamma_\Lambda^{q(d,s)}\)
and their independent rows/columns. Thus the \(192\) summands are matrix contributions from \(48\) edges, not additional edges.

\paragraph{Sharp bounds relative to the unit graph.}
The displayed source exponent table gives the exact extrema
\begin{equation}
 \min_{d,s}q(d,s)=-116,\qquad
 \max_{d,s}q(d,s)=-3,\qquad
 \varphi^{-29/8}\leq m_{d,s}
 \leq\varphi^{-3/32}<1 .
 \label{der:damping:weights:range}
\end{equation}
For any \(x\in\mathbb R^{12}\), put
\(B_{d,s}(x)=x_{s+d}-x_s\).
Using the already proved weighted incidence identity from
\hyperref[der:damping:msd:weighted-incidence]{the first
damping derivation}, coefficientwise comparison gives
\begin{equation}
 \begin{split}
  \varphi^{-29/8}\sum_{d,s}B_{d,s}(x)^2
  &\leq \sum_{d,s}m_{d,s}B_{d,s}(x)^2\\
  &\leq\varphi^{-3/32}\sum_{d,s}B_{d,s}(x)^2,\\[-2pt]
  \varphi^{-29/8}\Delta_{\rm win}
  &\preceq D\preceq\varphi^{-3/32}\Delta_{\rm win}.
 \end{split}
 \label{der:damping:weights:loewner}
\end{equation}
The clock proof
\hyperref[der:clock:average:modal]{of the finite modal
spectrum} identifies the smallest positive eigenvalue
of \(\Delta_{\rm win}\) as \(8-\sqrt3\).
Consequently, on the orthogonal complement of
the uniform column,
\begin{equation}
  x\perp\mathbf1
 \quad\Longrightarrow\quad
 x^{\mathsf T}Dx\geq
 \varphi^{-29/8}(8-\sqrt3)\|x\|^2>0
 \quad (x\ne0).
 \label{der:damping:weights:coercive}
\end{equation}
This is a positive finite-dimensional inequality.
No time variable has been defined in this calculation.

\subsection*{Derivations of the positive weighted channel families}

\paragraph{Four retained signed channels.}
This proof supports
\hyperref[thm:damping:weighted:channels]{the channel theorem}
and \hyperref[thm:damping:weighted:triple]{the three-family theorem}.
With \(t=[s+d]_{12}\), every accepted unordered edge
appears once in the canonical \(d=1,\ldots,4\),
\(s=0,\ldots,11\) list. Its source channel is
\(j=[s+t]_4\). Partitioning the \emph{existing}
positive weighted response by this label gives
\begin{equation}
 D_j^w=\sum_{\substack{1\leq d\leq4,\ 0\leq s<12\\
                         [s+[s+d]_{12}]_4=j}}
 m_{d,s}(\epsilon_{s+d}-\epsilon_s)
          (\epsilon_{s+d}-\epsilon_s)^{\mathsf T},
 \qquad D=\sum_{j=0}^{3}D_j^w .
 \label{der:damping:channels:weighted-parts}
\end{equation}
The relevant unweighted graphs and their components
were already proved in
\hyperref[der:clock:average:components]{the clock proof}.
For any one such graph \(j\), each edge weight is
strictly positive. Thus a vector is in the kernel
exactly when all its graph-edge differences vanish:
\begin{equation}
 x^{\mathsf T}D_j^wx=0
 \ \Longleftrightarrow\
 \forall\{r,s\}\in\mathcal G_j:\ x_r=x_s
 \ \Longleftrightarrow\
 x\in\ker\mathcal L_j^{\rm ch}.
 \label{der:damping:channels:support-kernel}
\end{equation}
The first equivalence is positivity of every coefficient;
the second uses the imported, \emph{already proved}
component graph. This is weight-rigidity, not a
new proof of the graph component count.
Consequently the component-constant columns
\(u_t=\sum_{a=0}^2\epsilon_{t+4a}\) provide
the explicit weighted null bases:
\begin{equation}
\begin{aligned}
\ker D_0^w&=\operatorname{span}(u_0,u_2,u_1+u_3),&
 \ker D_1^w&=\operatorname{span}(u_0+u_1,u_2+u_3),\\
\ker D_2^w&=\operatorname{span}(u_1,u_3,u_0+u_2),&
 \ker D_3^w&=\operatorname{span}(u_0+u_3,u_1+u_2),\\
\operatorname{rank}(D_0^w,D_1^w,D_2^w,D_3^w)
 &=(9,10,9,10).&&
\end{aligned}
\label{der:damping:channels:bases}
\end{equation}

\paragraph{Three \emph{positive} families are not operator phases.}
Define the two symmetric-port supports and the union of
the odd signed-channel supports:
\begin{equation}
 \begin{aligned}
  \mathcal D_0&=D_0^w,\qquad
  \mathcal D_{16}=D_2^w,\qquad
  \mathcal D_{\rm anti}=D_1^w+D_3^w,\\
  D&=\mathcal D_0+\mathcal D_{16}+\mathcal D_{\rm anti},\\
  (\operatorname{rank}\mathcal D_0,
  \operatorname{rank}\mathcal D_{16},
  \operatorname{rank}\mathcal D_{\rm anti})&=(9,9,11).
 \end{aligned}
 \label{der:damping:channels:three-positive}
\end{equation}
Here the last rank is inherited from the connected
union of odd-channel edges already established
in the
\hyperref[der:clock:average:parity]{clock parity proof},
and positivity transfers its kernel as above.
Let \(h_r=(-1)^r\). Each even-separation edge
joins equal signs, whereas every odd edge joins
opposite signs. Since the latter carry \(m>0\),
\begin{equation}
 \mathcal D_0h=\mathcal D_{16}h=0,\qquad
 h^{\mathsf T}\mathcal D_{\rm anti}h
 =4\sum_{\{r,s\}\in\mathcal G_1\cup\mathcal G_3}
       m_{\{r,s\}}>0,\qquad
 D\mathbf1=0 .
 \label{der:damping:channels:alternating}
\end{equation}
The kernels of sums of positive semidefinite
matrices equal the intersection of their individual
kernels, because the sum of nonnegative quadratic
forms vanishes if and only if each form vanishes.
Applying this directly to the displayed bases gives
\begin{equation}
 \ker(\mathcal D_0+\mathcal D_{16})
 =\operatorname{span}(\mathbf1,h),\
 \operatorname{rank}(\mathcal D_0+\mathcal D_{16})=10,\
 \ker D=\mathbb R\mathbf1,\
 \operatorname{rank}D=11.
 \label{der:damping:channels:union}
\end{equation}
This argument does not identify the raw ordered
skew port with a positive matrix. Neither the
number three nor these positive ranks predetermines
the conjugation-phase ranks of a different operator
decomposition.

\subsection*{Derivations of the real operator-phase decomposition}

\paragraph{Finite conjugation representation.}
This derivation supports
\hyperref[thm:damping:phase:decomposition]{the decomposition theorem}.
The imported address permutation has order twelve,
so \(J_4=U^3\) has order four, and conjugation by it on
endomorphisms satisfies
\begin{equation}
 J_4^4=I,\quad \mathcal T_3(A)=J_4AJ_4^{-1},\quad
 \mathcal T_3^k(A)=J_4^kAJ_4^{-k},\quad
 \mathcal T_3^4=I_{\operatorname{End}(R_{\rm addr})}.
 \label{der:damping:phase:operator-order}
\end{equation}
The conjugation operator acts on real matrices in the next
polynomial expressions.
Since \(z^4-1=(z-1)(z+1)(z^2+1)\)
has pairwise coprime factors over \(\mathbb R\),
direct multiplication and reduction modulo \(z^4-1\)
give three complementary idempotents:
\begin{equation}
 \begin{aligned}
 P^{\rm conj}_{\rm fix}&=\tfrac14(I+\mathcal T_3+\mathcal T_3^2+\mathcal T_3^3),\\
 P^{\rm conj}_{\rm sign}&=\tfrac14(I-\mathcal T_3+\mathcal T_3^2-\mathcal T_3^3),\\
 P^{\rm conj}_{\rm osc}&=\tfrac12(I-\mathcal T_3^2),\\
 P_i^2&=P_i,\quad P_iP_j=0\ (i\ne j),\quad
 P^{\rm conj}_{\rm fix}+P^{\rm conj}_{\rm sign}+P^{\rm conj}_{\rm osc}=I .
 \end{aligned}
 \label{der:damping:phase:projectors}
\end{equation}
Defining \(D_{\rm fix}=P^{\rm conj}_{\rm fix}D\),
\(D_{\rm sign}=P^{\rm conj}_{\rm sign}D\),
\(D_{\rm osc}=P^{\rm conj}_{\rm osc}D\) and multiplying
the displayed polynomials by \(\mathcal T_3\)
establishes
\begin{equation}
 \mathcal T_3 D_{\rm fix}=D_{\rm fix},\qquad
 \mathcal T_3 D_{\rm sign}=-D_{\rm sign},\qquad
 \mathcal T_3^2D_{\rm osc}=-D_{\rm osc},\qquad
 D=D_{\rm fix}+D_{\rm sign}+D_{\rm osc}.
 \label{der:damping:phase:eigenspaces}
\end{equation}
All three are symmetric because they are
linear combinations of orthogonal conjugates
of the symmetric matrix \(D\). They all
annihilate the uniform column, which
every clock-conjugate \(D_r\) annihilates.

\paragraph{Half-period analysis of the oscillating contrast.}
This proof supports
\hyperref[thm:damping:phase:ranks]{the rank/signature theorem}.
On the coefficient basis ordered by
the first and last six addresses, the
half-turn is \(U^6=\left(\begin{smallmatrix}
0&I_6\\I_6&0\end{smallmatrix}\right)\).
Under the actual source coefficient exponent,
an internal edge \((s,s+d)\), with \(s+d\le5\),
has a translated copy in the second six-block
with weight \(\gamma_\Lambda^{12}m_{d,s}\).
A cross-block edge has a half-turn partner
with the \emph{same} endpoint-index sum
and therefore the same conductance.
The latter cancel in \(D-U^6DU^{-6}\).
With local six-coordinate columns
\(\epsilon_s^{(6)}\), set
\begin{equation}
 \begin{gathered}
 K_6=\!\!\sum_{\substack{1\le d\le4\\0\le s,\ s+d\le5}}
 m_{d,s}
 (\epsilon_{s+d}^{(6)}-\epsilon_s^{(6)})
 (\epsilon_{s+d}^{(6)}-\epsilon_s^{(6)})^{\mathsf T},\\
 D_{\rm osc}=\frac{1-\gamma_\Lambda^{12}}2
 \begin{pmatrix}K_6&0\\0&-K_6\end{pmatrix}.
 \end{gathered}
 \label{der:damping:phase:halfblock}
\end{equation}
The distance-one terms in \(K_6\) include
the connected chain \(0-1-2-3-4-5\)
with strictly positive coefficients.
Every other term is nonnegative, hence
\(\ker K_6=\mathbb R\mathbf1_6\) and
\(\operatorname{rank}K_6=5\).
For \(\gamma_\Lambda>1\) the prefactor is nonzero.
Writing
\(a_{\rm half}=(\mathbf1_6,-\mathbf1_6)^{\mathsf T}\),
we obtain the exact kernel and signature
\begin{equation}
 \ker D_{\rm osc}
 =\operatorname{span}\{\mathbf1_{12},a_{\rm half}\},\
 \operatorname{rank}D_{\rm osc}=10,\
 \operatorname{sig}D_{\rm osc}=(5,5,2).
 \label{der:damping:phase:halfkernel}
\end{equation}
The sign component is different: it is
conjugated to its negative by the orthogonal
operator \(J_4\). It therefore has its
nonzero real eigenvalues in opposite pairs
and even rank; since it annihilates
\(\mathbf1_{12}\), its rank is at most ten.
For the fixed component,
\begin{equation}
 x^{\mathsf T}D_{\rm fix}x
 =\frac14\sum_{k=0}^{3}
 (J_4^{-k}x)^{\mathsf T}D(J_4^{-k}x),\quad
 \ker D_{\rm fix}=\mathbb R\mathbf1_{12},\quad
 \operatorname{sig}D_{\rm fix}=(11,0,1).
 \label{der:damping:phase:fixed-positive}
\end{equation}
Indeed each summand is nonnegative and
every conjugate has the same uniform kernel.

\paragraph{Exact finite-field lower bound for the sign matrix.}
For the specified \(\gamma_\Lambda=\varphi^{1/32}\), the
coefficient polynomial \(f(z)=z^{64}-z^{32}-1\)
is irreducible over \(\mathbb Q\) by \hyperref[der:lambda:grading:irreducibility]{the coefficient-field result}. A nonzero
minor over a valid specialization of the
Laurent order
\(\mathbb Z[\gamma_\Lambda,\gamma_\Lambda^{-1}]\) proves a nonzero
minor over \(\mathbb Q(\gamma_\Lambda)\), since
a polynomial that vanishes at the algebraic
root would be divisible by the minimal
polynomial and hence would vanish in each
valid specialization. Taking the upper-left
ten-by-ten principal minor of \(D_{\rm sign}\),
with inverses of four in each odd field,
exact modular elimination gives
\begin{equation}
 \begin{array}{c|ccc}
 p&101&131&181\\\hline
 \gamma_\Lambda\bmod p&4&10&18\\
 f(\gamma_\Lambda)\bmod p&0&0&0\\
 \det(D_{\rm sign}[0{:}10,0{:}10])\bmod p
 &88&77&40
 \end{array}
 \quad\Longrightarrow\quad
 \operatorname{rank}D_{\rm sign}=10,\quad
 \operatorname{sig}D_{\rm sign}=(5,5,2).
 \label{der:damping:phase:sign-minor}
\end{equation}
The last implication uses the analytic even
upper bound and opposite-sign spectral pairing.
A finite-field minor alone does not prove
real positivity.

\paragraph{Real oscillation plane, not vector slices.}
This proof supports
\hyperref[prop:damping:phase:osc-plane]{the oscillation proposition}.
Let \(X=D_{\rm osc}\), \(Y=\mathcal T_3 X\).
The polynomial relation above yields
\begin{equation}
 \mathcal T_3 X=Y,\quad \mathcal T_3 Y=-X,\quad
 \mathcal T_3^2X=-X,\quad\mathcal T_3^3X=-Y,\quad
 X,Y\text{ linearly independent over }\mathbb R.
 \label{der:damping:phase:osc-plane}
\end{equation}
For if \(Y=cX\) with real \(c\), applying
\(\mathcal T_3\) twice gives \(c^2X=-X\),
impossible for nonzero \(X\).
The sign component instead has a two-state
orbit \((D_{\rm sign},-D_{\rm sign})\)
and the fixed component a one-state orbit.
These are types of \emph{matrix}
conjugation under \(C_4\).

\subsection*{Derivations of the twelve-frame response orbit}

\paragraph{Covariance and finite Reynolds projection.}
This proof supports
\hyperref[thm:damping:orbit:reynolds]{the orbit-average theorem}.
Because the successor is an invertible
orthogonal permutation on the coefficient
carrier, the orbit is well defined and
the next frame is a conjugate of the
preceding frame:
\begin{equation}
 D_r^{\rm orb}=U^rDU^{-r},\qquad
 D_{r+1}^{\rm orb}U=UD_r^{\rm orb},\qquad
 D_{r+12}^{\rm orb}=D_r^{\rm orb}.
 \label{der:damping:orbit:covariance}
\end{equation}
Conjugation shifts the row owners of each
fixed-distance edge through all twelve
addresses, so the coefficient of every
edge at distance \(d\) in the orbit
average is the mean over its original
twelve edge weights. Thus
\begin{equation}
 \bar m_d=\frac1{12}\sum_{s=0}^{11}m_{d,s},\qquad
 \bar D:=\frac1{12}\sum_{r=0}^{11}D_r^{\rm orb}
       =\sum_{d=1}^{4}\bar m_d(2I-U^d-U^{-d}),
 \quad [U,\bar D]=0,\quad
 \ker\bar D=\mathbb R\mathbf1 .
 \label{der:damping:orbit:average}
\end{equation}
The last kernel follows from strictly
positive means and the connected
distance-one support, using the
\hyperref[der:damping:msd:positive-kernel]{general
weighted kernel derivation} once.
For the Frobenius pairing
\(\langle A,B\rangle_F=\operatorname{tr}(A^{\mathsf T}B)\),
each map \(A\mapsto U^rAU^{-r}\) is orthogonal.
The average \(\mathscr R(A)=12^{-1}
\sum_rU^rAU^{-r}\) therefore satisfies
\begin{equation}
 \mathscr R^2=\mathscr R,\qquad
 \langle\mathscr R(A),B\rangle_F
 =\langle A,\mathscr R(B)\rangle_F,\qquad
 \operatorname{im}\mathscr R=\{A:AU=UA\}.
 \label{der:damping:orbit:reynolds}
\end{equation}
Idempotence follows by reindexing the
\(12^2\) summands, self-adjointness
by pairing each power with its inverse,
and the range assertion by invariance
under one conjugation.

\paragraph{Source coefficient submatrix and faithful orbit.}
This proof supports
\hyperref[thm:damping:orbit:independence]{the independence theorem}.
Read just the distance-four off-diagonal
entry in every translated matrix:
\[
 C_{sr}:=-(D_r^{\rm orb})_{s,[s+4]_{12}}
       =m_{4,[s-r]_{12}},\qquad
 0\leq s,r<12.
\]
This is a circulant \(12\times12\)
matrix whose first column is proportional
to
\begin{equation}
 (\gamma_\Lambda^0,\gamma_\Lambda^2,\gamma_\Lambda^4,\gamma_\Lambda^6,\gamma_\Lambda^8,\gamma_\Lambda^{10},
   \gamma_\Lambda^{12},\gamma_\Lambda^{14},\gamma_\Lambda^4,\gamma_\Lambda^6,\gamma_\Lambda^8,\gamma_\Lambda^{10})^{\mathsf T},
 \quad C_{sr}=\gamma_\Lambda^{-116}\gamma_\Lambda^{a_{[s-r]_{12}}}.
 \label{der:damping:orbit:circulant}
\end{equation}
The minimal polynomial of
\(\gamma_\Lambda=\varphi^{1/32}\) has degree \(64\)
over \(\mathbb Q\), a coefficient-field
fact requiring an upstream proof in
the ladder section, not a new
choice of weights in this section.
For any twelfth root of unity
\(\zeta\), \([\mathbb Q(\zeta):\mathbb Q]\le4\),
so the tower law gives
\([\mathbb Q(\zeta,\gamma_\Lambda):\mathbb Q(\zeta)]\ge16\).
Yet each Fourier eigenvalue, after
removing \(\gamma_\Lambda^{-116}\), is the evaluation
of a polynomial of degree at most
fourteen in \(\gamma_\Lambda\), with constant
coefficient \(1\) because only
\(a_0=0\). It cannot vanish.
Thus
\begin{equation}
 \begin{aligned}
 \widehat c(\zeta)&=
  \sum_{s=0}^{11}\zeta^s \gamma_\Lambda^{a_s}
  \ne0\quad(\zeta^{12}=1),\\
 \det C&=\gamma_\Lambda^{-1392}
  \prod_{\zeta^{12}=1}\widehat c(\zeta)\ne0,\qquad
 \dim_{\mathbb R}\operatorname{span}
 \{D_r^{\rm orb}:0\le r<12\}=12 .
 \end{aligned}
 \label{der:damping:orbit:degree-bound}
\end{equation}
The exponent \(-1392\) is \(12(-116)\).
As an independent lower-bound test,
the determinant of \(C\) in the
three validated finite-field
specializations is
\begin{equation}
 \begin{array}{c|ccc}
 p&101&131&181\\\hline
 \gamma_\Lambda\bmod p&4&10&18\\
 \det C\bmod p&76&68&92
 \end{array}.
 \label{der:damping:orbit:minor-certificates}
\end{equation}
A nonzero determinant of a matrix
of twelve selected entries proves
that the twelve full matrices are
linearly independent. Defining the
linear map on the original rim basis
and extending it yields
\begin{equation}
 \mathcal F_D:
 R_{\rm addr}\longrightarrow
 \mathcal V_D:=\operatorname{span}_{\mathbb R}
 \{D_r^{\rm orb}\}_{r=0}^{11},\qquad
 \mathcal F_D(e_{4+r})=D_r^{\rm orb},\quad
 \mathcal F_D(Ux)=U\mathcal F_D(x)U^{-1}.
 \label{der:damping:orbit:linear-map}
\end{equation}

\paragraph{Six-phase distance-two response.}
Proof of \hyperref[thm:damping:orbit:even]{the six-phase theorem}.
The two-tick conjugation has period dividing six by
\hyperref[der:clock:28:orbit:conj]{the clock conjugation identity}.
The weights in \hyperref[der:damping:weights:exponent]{the multiscale profile}
give \(q(2,2j)=2j+[2j+2]_{12}-56\). The off-diagonal entries are negatives of the edge weights, so their negatives give
\begin{equation}
\begin{aligned}
 (m_{2,2j})_{j=0}^{5}
   &=(\gamma_\Lambda^{-54},\gamma_\Lambda^{-50},\gamma_\Lambda^{-46},\gamma_\Lambda^{-42},\gamma_\Lambda^{-38},\gamma_\Lambda^{-46}),\\
 C^{(2)}_{jk}&=m_{2,[2j-2k]_{12}}
             =\gamma_\Lambda^{-54}(1,t,t^2,t^3,t^4,t^2)_{[j-k]_6}.
\end{aligned}
\label{der:damping:orbit:even-reads}
\end{equation}
The normalized circulant has eigenvalues \(1+tz+t^2z^2+t^3z^3+t^4z^4+t^2z^5\)
over the six roots \(z^6=1\). Multiplying the factors grouped by
orders \(1,2,3,6\) gives
\begin{equation}
 \gamma_\Lambda^{324}\det C^{(2)}
  =(t-1)^6(t^2+1)(t^2+t+1)^6(t^4-t^2+1).
\label{der:damping:orbit:even-det}
\end{equation}
All factors are positive for \(t>1\); in particular
\(t^4-t^2+1=(t^2-\tfrac12)^2+\tfrac34\).
Thus any linear dependence of the six responses would induce
a dependence of the six columns of an invertible matrix, which is impossible.
The restriction of \(\operatorname{Ad}_{U^2}\) to their span therefore
cycles a basis of length six. Its \(k\)-th power has a fixed subspace of
dimension \(k\) for each \(k\mid6\). On this span, put \(T=\operatorname{Ad}_{U^2}\).
Averaging each subgroup gives its fixed-space projection. Möbius inversion
separates primitive orders, with \(\mu_{\rm ar}\) the arithmetic Möbius
function and \(\varphi_{\rm ar}\) Euler's totient:
\begin{equation}
\begin{aligned}
 \mathcal E^{\rm op}_k &= \frac{k}{6}\sum_{j=0}^{6/k-1}T^{kj},\\
 \mathcal P^{\rm op}_d &=\sum_{k\mid d}\mu_{\rm ar}(d/k)\mathcal E^{\rm op}_k,\qquad
 \dim\operatorname{im}\mathcal P^{\rm op}_d=\varphi_{\rm ar}(d)\quad(d\mid6).
\end{aligned}
\label{der:damping:orbit:even-sectors}
\end{equation}
This yields the dimensions \(1,1,2,2\).

\paragraph{Typed limits and a raw-zero witness.}
This derivation supports
\hyperref[prop:damping:orbit:no-raw-hom]{the
no-homomorphism proposition}.
The image of the uniform
coefficient sum is not zero:
\begin{equation}
 D_r^{\rm orb}\mathbf1=0,\qquad
 \mathcal F_D\!\left(\sum_{r=0}^{11}e_{4+r}\right)
 =\sum_{r=0}^{11}D_r^{\rm orb}
 =12\bar D\ne0,\qquad
 \operatorname{tr}\mathcal F_D(x)
 =\operatorname{tr}(D)\sum_{r=0}^{11}x_r .
 \label{der:damping:orbit:trace}
\end{equation}
For the raw algebra, \(e_4e_9=0_V\)
because the circular separation is five.
But the images \(D_0^{\rm orb},D_5^{\rm orb}\)
are symmetric with common kernel
\(\mathbb R\mathbf1\) and strictly
positive restrictions on
\(\mathbf1^\perp\). Their product
is invertible there:
\begin{equation}
 e_4e_9=0_V,\quad
 \mathcal F_D(e_4)\mathcal F_D(e_9)
 =D_0^{\rm orb}D_5^{\rm orb}\ne0,\quad
 \operatorname{rank}(D_0^{\rm orb}D_5^{\rm orb})=11 .
 \label{der:damping:orbit:product-no-go}
\end{equation}
Thus linear injectivity and clock
covariance have no power to
redefine the raw multiplication
or identify an external evolution.

\subsection*{Derivations of the generated matrix envelope}

\paragraph{The missing rank-one direction.}
This proof supports
\hyperref[thm:damping:envelope:full]{the
matrix-envelope theorem}.
Every symmetric matrix with spectral
decomposition and zero eigenspace
admits a polynomial spectral
projector onto its kernel:
\(p_A(z)=\prod_{\sigma\in
\operatorname{spec}(A)\setminus\{0\}}
(1-z/\sigma)\), with distinct
nonzero eigenvalues counted once.
The spectral theorem establishes
\(p_A(A)=P_{\ker A}\);
this is not an inverse of \(A\).
Here \(D\) and \(D_{\rm osc}
=(D-D_6^{\rm orb})/2\) belong
to the unital algebra under
discussion. The already proved
kernels give
\begin{equation}
 E:=p_D(D)=\frac{\mathbf1\mathbf1^{\mathsf T}}{12},
 \qquad
 p_{D_{\rm osc}}(D_{\rm osc})
 =E+Q_a,\qquad
 Q_a=\frac{a_{\rm half}a_{\rm half}^{\mathsf T}}{12}
 \in\operatorname{Alg}_{\mathbb R}
 (I,D,D_6^{\rm orb}).
 \label{der:damping:envelope:kernel-projectors}
\end{equation}
The two rank-one projections have
orthogonal ranges because the uniform
sum of \(a_{\rm half}\) is zero.

\paragraph{Exact cyclic witness at the selected weights.}
The matrix \(\mathcal K_a=
[a_{\rm half},Da_{\rm half},\ldots,
D^{10}a_{\rm half}]\) has all columns
in \(\mathbf1^\perp\). Construct
\(D\) from the source's \(192\)
Laurent terms with the correct
\(\gamma_\Lambda=\varphi^{1/32}\).
Exact elimination in valid finite-field
specializations, with the first
eleven coordinate rows selected,
gives
\begin{equation}
\begin{array}{c|ccc}
p&101&131&181\\\hline
\gamma_\Lambda\bmod p&4&10&18\\
\det\mathcal K_a[0{:}11,:]\bmod p&15&72&80
\end{array}
\quad\Longrightarrow\quad
\operatorname{rank}_{\mathbb R}\mathcal K_a=11 .
\label{der:damping:envelope:krylov}
\end{equation}
The implication uses the minimal
degree-\(64\) polynomial of \(\gamma_\Lambda\);
every Laurent denominator is a
power of the nonzero specialized
\(\gamma_\Lambda\), so nonzero residues certify
a nonzero algebraic determinant.
No floating-point rank threshold
appears in this inference.
We use the \emph{previously stated}
degree result rather than
introducing a second proof
of the coefficient field here.

\paragraph{Generation of all endomorphisms on the complement.}
For \(0\leq i,j\leq10\) the
symmetricness of \(D\) yields
\begin{equation}
 D^iQ_aD^j
 =\frac1{12}
 (D^ia_{\rm half})(D^ja_{\rm half})^{\mathsf T}.
 \label{der:damping:envelope:dyads}
\end{equation}
Writing \(v_i=D^ia_{\rm half}\),
the eleven vectors \(v_0,\ldots,v_{10}\)
form a real basis of \(\mathbf1^\perp\)
by the certified nonzero minor.
The \(121\) outer products \(v_iv_j^{\mathsf T}\)
therefore form a basis of the
real endomorphism algebra of that
complement (with zero on the
uniform line): writing them as
\(\mathcal K_a X\mathcal K_a^{\mathsf T}\)
transfers the standard matrix units
under an invertible change of basis.
Every generator \(D,D_6^{\rm orb}\)
annihilates \(\mathbf1\), preserves
\(\mathbf1^\perp\), and is symmetric;
consequently each generated matrix
preserves this orthogonal splitting.
Since \(E\) and all \(121\) dyads
belong to the algebra, the two
opposite inclusions give
\begin{equation}
 \operatorname{Alg}_{\mathbb R}(I,D,D_6^{\rm orb})
 =\mathbb RE\oplus
   \operatorname{End}_{\mathbb R}(\mathbf1^\perp)
 \cong\mathbb R\oplus M_{11}(\mathbb R),
 \quad \dim_{\mathbb R}=1+121=122 .
 \label{der:damping:envelope:block-algebra}
\end{equation}
Every translated response \(D_r^{\rm orb}\)
also acts as zero on \(\mathbf1\)
and as an operator on its
orthogonal complement, so the
whole orbit lies in this
envelope. Conversely the orbit
contains \(D_0^{\rm orb}=D\)
and \(D_6^{\rm orb}\).
The orbit-generated unital algebra
is therefore exactly the
same block matrix algebra.

\paragraph{Signed linear recovery and the half-turn.}
This proof supports
\hyperref[prop:damping:envelope:halfturn]{the
half-period proposition}.
The signed Krylov rows are
independent on the complement
and all annihilate the uniform
column. Appending its mean
reader gives a full-rank
twelve-row linear system:
\begin{equation}
 x\longmapsto
 \bigl(\mathbf1^{\mathsf T}x,\
 a_{\rm half}^{\mathsf T}x,\
 a_{\rm half}^{\mathsf T}Dx,\ldots,
 a_{\rm half}^{\mathsf T}D^{10}x\bigr),
 \quad \operatorname{rank}=12 .
 \label{der:damping:envelope:reader}
\end{equation}
For the signed source column
\(a_{\rm half}\) the half-turn satisfies
\(H_6a_{\rm half}=-a_{\rm half}\),
\(H_6D^kH_6^{-1}=(D_6^{\rm orb})^k\).
Thus, with
\(\mathcal K_6=[a_{\rm half},
D_6^{\rm orb}a_{\rm half},\ldots,
(D_6^{\rm orb})^{10}a_{\rm half}]\),
we have \(H_6\mathcal K_a=-\mathcal K_6\).
The real Gram matrix is invertible
because \(\mathcal K_a\) is injective
on its eleven columns. Hence
\begin{equation}
 \boxed{H_6=E-\mathcal K_6
 (\mathcal K_a^{\mathsf T}\mathcal K_a)^{-1}
 \mathcal K_a^{\mathsf T}.}
 \label{der:damping:envelope:halfturn}
\end{equation}
The formula agrees with \(H_6\)
on the uniform column and the
eleven-column basis separately,
so it holds on the entire
twelve-dimensional carrier.
However the \emph{two matrices alone}
do not prescribe the signed image
of the nonuniform complement:
\begin{equation}
 (2E-H_6)D(2E-H_6)^{-1}
 =H_6DH_6^{-1}=D_6^{\rm orb},\qquad
 (2E-H_6)\big|_{\mathbf1^\perp}
 =-H_6\big|_{\mathbf1^\perp}.
 \label{der:damping:envelope:sign-choice}
\end{equation}
Both are real orthogonal involutions. The prescribed
eigenvalue \(-1\) on \(a_{\rm half}\) selects \(H_6\)
among these two; the other sends that probe to itself.
The overall sign of the probe cannot distinguish them:
replacing \(a_{\rm half}\) by \(-a_{\rm half}\) preserves
both eigenvalues and the reconstructed matrix.

\subsection*{Derivations of the weighted ring and diagnostic complement}

\paragraph{Nearest-neighbour weighted response.}
This proof supports
\hyperref[prop:damping:ring:weighted]{the weighted ring proposition}.
The clock already establishes
\hyperref[der:clock:average:positive]{the unweighted difference
\(L_1\)}. For the specified \(m_{1,s}>0\),
the distance-one subresponse of the
weighted incidence construction is
\begin{equation}
 D_{\rm ring}=\sum_{s=0}^{11}
 m_{1,s}(\epsilon_{s+1}-\epsilon_s)
          (\epsilon_{s+1}-\epsilon_s)^{\mathsf T},
 \quad
 x^{\mathsf T}D_{\rm ring}x
 =\sum_{s=0}^{11}m_{1,s}(x_{s+1}-x_s)^2 .
 \label{der:damping:ring:weighted}
\end{equation}
Since every coefficient is positive,
its kernel consists exactly of
columns constant on the nearest-neighbour
cycle. The general proof of this
positivity-to-kernel inference is
\hyperref[der:damping:msd:positive-kernel]{already supplied
in the first weighted derivation};
no second proof is inserted.

\paragraph{Forbidden direct products versus diagnostic edges.}
This proof supports
\hyperref[thm:damping:ring:complement]{the complement theorem}.
The twelve-address cycle has twelve
unordered pairs at each circular
distance one through five, and six
unordered antipodal pairs at distance
six. The accepted \(1\leq d\leq4\)
graph is already proved in the
\hyperref[der:clock:average:sum]{clock section}.
The \emph{coefficient} graph
complement has distance-five edges
and distance-six antipodal edges.
An antipodal pair is repeated twice
by the twelve directed distance-six
incidences, so half of \(L_6\)
counts each such edge once.
Since their union is the complete
twelve-vertex graph, its degree is
eleven at every vertex and every
off-diagonal coefficient is minus one:
\begin{equation}
 \begin{gathered}
 \Delta_{\rm win}+\Delta_{\rm rej}
 =\sum_{d=1}^{5}(2I-U^d-U^{-d})+
   \tfrac12(2I-2U^6)\\
 =12I-\mathbf1\mathbf1^{\mathsf T}
 =12Q_0,\qquad
 \Delta_{\rm rej}=L_5+\tfrac12L_6 .
 \end{gathered}
 \label{der:damping:ring:complete}
\end{equation}
The diagnostic graph contains the
entire step-five cycle because
\(\gcd(5,12)=1\). Its positive
quadratic form therefore vanishes
only on uniform columns:
\begin{equation}
 x^{\mathsf T}\Delta_{\rm rej}x
 =\sum_{s=0}^{11}(x_{s+5}-x_s)^2
 +\sum_{s=0}^{5}(x_{s+6}-x_s)^2,\quad
 \ker\Delta_{\rm rej}=\mathbb R\mathbf1 .
 \label{der:damping:ring:rejected-kernel}
\end{equation}
The actual raw products are governed
by a different bilinear map. For example,
while the pair \(\{0,5\}\) occurs in
the diagnostic response,
\begin{equation}
 e_4e_9=0_V=e_9e_4,\qquad
 (\epsilon_5-\epsilon_0)^{\mathsf T}
 L_5(\epsilon_5-\epsilon_0)>0 .
 \label{der:damping:ring:raw-no-go}
\end{equation}
The last inequality holds since
the positive \(L_5\) Dirichlet
form includes the difference
\((x_5-x_0)^2=4\) for
\(x=\epsilon_5-\epsilon_0\).
The raw product is still zero.

\subsection*{Derivations of the conditional graph comparison}

\paragraph{Selected exponential and uniform conservation.}
This derivation supports
\hyperref[prop:damping:comparison:semigroup]{the
contraction proposition}.
Because \(D\) is a real symmetric positive
semidefinite matrix with
\(\ker D=\mathbb R\mathbf1\), the
finite spectral theorem provides an
orthonormal eigenbasis with
eigenvalues \(0=\sigma_0<\sigma_1\leq
\cdots\leq\sigma_{11}\).
For a \emph{separately selected}
dimensionless \(u\geq0\), define
\begin{equation}
 S_D(u)=e^{-uD},\quad
 S_D(0)=I,\quad S_D(u+v)=S_D(u)S_D(v),\quad
 \frac{d}{du}S_D(u)=-DS_D(u),\quad
 S_D(u)\mathbf1=\mathbf1 .
 \label{der:damping:comparison:semigroup}
\end{equation}
Each eigenvalue of the exponential
lies in \((0,1]\), and the exact
Loewner spectral lower bound has
already been established in
\hyperref[der:damping:weights:coercive]{the
weighted comparison proof}. Thus
\begin{equation}
 \|S_D(u)x\|
 \leq e^{-u\varphi^{-29/8}(8-\sqrt3)}\|x\|
 \quad(x\perp\mathbf1),\qquad
 \frac{d}{du}\frac{\|x(u)\|^2}{2}
 =-x(u)^{\mathsf T}Dx(u)\leq0 .
 \label{der:damping:comparison:decay}
\end{equation}
The parameter \(u\) is dimensionless.

\paragraph{Local squared-coefficient accounting.}
This derivation supports
\hyperref[thm:damping:comparison:budget]{the
local budget theorem}.
With \(x'_r=-\sum_s
m_{\{r,s\}}(x_r-x_s)\) and
\(I_r=x_r^2\), the elementary
scalar identity used on each
admitted edge is
\begin{equation}
 2x_r(x_r-x_s)
 =(x_r^2-x_s^2)+(x_r-x_s)^2 .
 \label{der:damping:comparison:local-identity}
\end{equation}
Multiply the chosen equation by
\(2x_r\) and sum terms by neighbour.
The first part produces an
antisymmetric flux because
\(m_{\{r,s\}}=m_{\{s,r\}}\);
the second produces a nonnegative
local deficit. Summing over the
twelve addresses cancels all
antisymmetric fluxes and double
counts the undirected edge deficit:
\begin{equation}
 \begin{gathered}
 I_r'+\sum_{s=0}^{11}
 m_{\{r,s\}}(I_r-I_s)
 +\sum_{s=0}^{11}
 m_{\{r,s\}}(x_r-x_s)^2=0,\\
 \sum_{r=0}^{11}\sum_{s=0}^{11}
 m_{\{r,s\}}(x_r-x_s)^2
 =2x^{\mathsf T}Dx,\qquad
 \frac{d}{du}\sum_{r=0}^{11}I_r
 =-2x^{\mathsf T}Dx .
 \end{gathered}
 \label{der:damping:comparison:budget}
\end{equation}
The conservation of the \emph{mean}
\(\sum_r x_r\) and the decline
of the \emph{squared coefficient norm}
are different statements.

\subsection*{Derivations and no-go boundaries for fixed-frame damping}

\paragraph{A nonzero half-period off-block.}
This derivation supports
\hyperref[prop:damping:obstructions:halfcycle]{the
half-period mixing proposition}.
The source-fixed response has
entries
\(D_{0,1}=-m_{1,0}=-\gamma_\Lambda^{-23}\)
and \(D_{6,7}=-m_{1,6}=-\gamma_\Lambda^{-11}\),
whereas \(D_{0,7}=D_{6,1}=0\):
the latter pairs have forbidden
circular separation five.
Using \(x=e_5-e_{11}\)
and \(y=e_4+e_{10}\), with
the coefficient Euclidean pairing,
we obtain by direct multiplication
\begin{equation}
 \begin{aligned}
 U^6x&=-x,\qquad U^6y=y,\\
 \langle y,Dx\rangle
 &=D_{0,1}-D_{0,7}+D_{6,1}-D_{6,7}\\
 &=\gamma_\Lambda^{-11}-\gamma_\Lambda^{-23}
 =\gamma_\Lambda^{-23}(\gamma_\Lambda^{12}-1)>0 .
 \end{aligned}
 \label{der:damping:obstructions:half-witness}
\end{equation}
If both sectors were invariant,
their orthogonality would force
this cross form to vanish.
The strict algebraic witness
therefore refutes fixed-frame
half-cycle invariance.

\paragraph{Pairwise distinct ladder restriction.}
This derivation supports
\hyperref[prop:damping:obstructions:static]{the
static commutant proposition}.
For a matrix \(A=(A_{rs})\),
the condition \([A,W_{\rm addr}]=0\)
is componentwise
\(A_{rs}(w_s-w_r)=0\).
The twelve weights
\(w_r=\varphi^{(4+r)/16}\)
are pairwise distinct because
\(\varphi>1\), hence \(A\)
must be diagonal. Writing its
diagonal entries as \(a_r\),
the second commutator vanishes
only if \(a_r=a_s\) whenever
\((\Delta_{\rm win})_{rs}\ne0\).
The already proved clock support
contains the connected
nearest-neighbour cycle, so every
\(a_r\) is equal. Conversely
each scalar multiple of the
identity obviously commutes:
\begin{equation}
 \begin{gathered}
 [A,W_{\rm addr}]=0
 \ \Longrightarrow\ A=\operatorname{diag}(a_0,\ldots,a_{11}),\\
 [A,\Delta_{\rm win}]=0
 \ \Longrightarrow\
 (a_r-a_s)(\Delta_{\rm win})_{rs}=0
 \ \Longrightarrow\ a_0=\cdots=a_{11},\\
 \{W_{\rm addr},\Delta_{\rm win}\}'
 =\mathbb RI .
 \end{gathered}
 \label{der:damping:obstructions:commutant}
\end{equation}
The result does not say that
transporting both matrices
by the same invertible map
is impossible.

\paragraph{Scale ambiguity of the exponential comparison.}
This derives \hyperref[prop:damping:obstructions:physics]{the scale ambiguity}.
Fix the nonzero weighted response \(D\) and let \(c>0\).
For \(u\ge0\) the maps \(e^{-cuD}\) have the same fixed subspace and
the same coefficient contraction properties. Their derivatives at zero
are distinct for distinct \(c\), because \(D\ne0\). Thus the declarations of
the raw product, address operator and static response do not select \(c\).
\begin{equation}
 \ker D=\ker(cD),\qquad
 \left.\frac{d}{du}e^{-cuD}\right|_{u=0}=-cD.
 \label{der:damping:obstructions:typed-map}
\end{equation}

\subsection*{Derivations of the two nested positive envelopes}

\paragraph{The parity-centered coefficient carriers.}
This proof supports
\hyperref[thm:damping:positive:algebra51]{the
fifty-one-dimensional envelope}.
Set \(D_e=\mathcal D_0+\mathcal D_{16}\).
The two positive edge sets preserve
address parity and have common kernel
the even/odd constant plane.
Let \(V_e\) be the five-dimensional
zero-sum space on the six even
coordinates and \(V_o\) the
analogous space on the odd
coordinates. Then
\begin{equation}
 R_{\rm addr}
 =\operatorname{span}(\mathbf1,h)
 \oplus V_e\oplus V_o,\qquad
 \dim V_e=\dim V_o=5,\qquad
 D_eV_e\subseteq V_e,\quad
 D_eV_o\subseteq V_o .
 \label{der:damping:positive:parity-carriers}
\end{equation}
Here the direct sum is orthogonal
in the previously specified
coefficient pairing, not a
quotient of the raw algebra.
Put \(u_t=\sum_{a=0}^2\epsilon_{t+4a}\),
\(z_0=u_0-u_2\), \(z_1=u_1-u_3\).
The existing channel kernel bases
in \hyperref[der:damping:channels:bases]{the
weighted channel proof} show
\(\ker\mathcal D_0=
\operatorname{span}(\mathbf1,h,z_0)\),
\(\ker\mathcal D_{16}=
\operatorname{span}(\mathbf1,h,z_1)\).
Because \(z_0,z_1\) are mutually
orthogonal and both orthogonal to
\(\mathbf1,h\), their squared norms
are \(6\), and the polynomial kernel
projectors satisfy
\begin{equation}
 \begin{aligned}
 N_0&=P_{\ker\mathcal D_0},\quad
 N_{16}=P_{\ker\mathcal D_{16}},\quad
 N_e=P_{\ker D_e},\\
 N_0-N_e&=\frac{z_0z_0^{\mathsf T}}6,\qquad
 N_{16}-N_e=\frac{z_1z_1^{\mathsf T}}6 .
 \end{aligned}
 \label{der:damping:positive:rank-one}
\end{equation}
These rank-one operators belong
to the unital algebra generated
by the two positive even-port
responses, since the kernel
projectors are spectral
polynomials in their respective
symmetric matrices as in
\hyperref[der:damping:envelope:kernel-projectors]{the
existing kernel projector construction}.

\paragraph{Two source-specific cyclic five-bases.}
The five columns
\([z_0,D_ez_0,\ldots,D_e^4z_0]\)
lie in \(V_e\), and similarly
\([z_1,D_ez_1,\ldots,D_e^4z_1]\)
lie in \(V_o\). Constructing
\(D_e\) from the exact \(48\)
source coefficients and reducing
valid exact algebraic specializations,
the determinants on the first five
even and first five odd coordinates
are, respectively,
\begin{equation}
 \begin{array}{c|ccc}
 p&101&131&181\\\hline
 \gamma_\Lambda\bmod p&4&10&18\\
 \det[z_0,D_ez_0,\ldots,D_e^4z_0]_{0,2,4,6,8}
 &20&112&93\\
 \det[z_1,D_ez_1,\ldots,D_e^4z_1]_{1,3,5,7,9}
 &13&1&155
 \end{array}
 \ \Longrightarrow\
 \operatorname{span}_{k=0}^4D_e^kz_0=V_e,\
 \operatorname{span}_{k=0}^4D_e^kz_1=V_o .
 \label{der:damping:positive:two-krylov}
\end{equation}
The valid specializations use the
\hyperref[der:lambda:grading:irreducibility]{degree-64
coefficient lemma}, with all
source Laurent denominators
invertible. The rank-one projectors
of the preceding step, together
with the two independent
five-column cyclic families,
produce the \(25\) dyads on each
of \(V_e,V_o\), by exactly the
\hyperref[der:damping:envelope:dyads]{dyad
construction proved earlier}.
Conversely both even responses
kill the entire two-dimensional
parity-constant plane and
preserve \(V_e,V_o\), so the
unital algebra acts as one common
scalar on that plane and has no
off-block terms. Hence
\begin{equation}
 \operatorname{Alg}_{\mathbb R}
 (I,\mathcal D_0,\mathcal D_{16})
 =\mathbb RI_{\operatorname{span}(\mathbf1,h)}
 \oplus\operatorname{End}(V_e)
 \oplus\operatorname{End}(V_o),
 \quad\dim_{\mathbb R}=1+25+25=51 .
 \label{der:damping:positive:even-envelope}
\end{equation}

\paragraph{The odd union and the eleven-dimensional cyclic line.}
This proof supports
\hyperref[thm:damping:positive:algebra122]{the
full positive envelope theorem}.
The odd connected support
\(\mathcal D_{\rm anti}\)
has kernel \(\mathbb R\mathbf1\).
Its kernel projector is \(E\),
while \(D_e\) has kernel
\(\operatorname{span}(\mathbf1,h)\).
Their difference yields
\(Q_h=hh^{\mathsf T}/12\)
inside the enlarged unital
algebra. Independently,
the eleven Krylov columns
\(h,\mathcal D_{\rm anti}h,\ldots,
\mathcal D_{\rm anti}^{10}h\)
have source-specific nonzero
minor certificates
\begin{equation}
 \begin{array}{c|ccc}
 p&101&131&181\\\hline
 \gamma_\Lambda\bmod p&4&10&18\\
 \det[h,\mathcal D_{\rm anti}h,\ldots,
 \mathcal D_{\rm anti}^{10}h]_{0{:}11}
 &24&105&108
 \end{array}
 \Longrightarrow
 \operatorname{rank}[h,\mathcal D_{\rm anti}h,
 \ldots,\mathcal D_{\rm anti}^{10}h]=11 .
 \label{der:damping:positive:odd-cyclic}
\end{equation}
As in the previously proved
\hyperref[der:damping:envelope:dyads]{dyad lemma},
these columns and the one-dimensional
projector \(Q_h\) generate all
\(121\) endomorphisms on
\(\mathbf1^\perp\). Each
positive support response is
symmetric with zero row sum, so
the full generated unital algebra
cannot mix the uniform line
with its orthogonal complement.
Since it also contains the
uniform-line projector \(E\),
the inclusion is exact:
\begin{equation}
 \operatorname{Alg}_{\mathbb R}
 (I,\mathcal D_0,\mathcal D_{16},
 \mathcal D_{\rm anti})
 =\mathbb RE\oplus
 \operatorname{End}_{\mathbb R}(\mathbf1^\perp)
 \cong\mathbb R\oplus M_{11}(\mathbb R),\
 \dim_{\mathbb R}=122 .
 \label{der:damping:positive:full-envelope}
\end{equation}
The structural enlargement is
a property of these selected
positive coefficient operators.
It is neither a new law of
raw multiplication.

\subsection*{Derivations of signed diagonal and clock-phase readout}

\paragraph{The four pre-existing diagonal groups.}
This derivation supports
\hyperref[thm:damping:diagonal:krylov]{the
diagonal recovery theorem}.
The clock's
\hyperref[der:clock:average:subgroup]{order-three
subgroup average} has image
spanned by the coefficient
group sums \(u_t\). Their
supports are pairwise disjoint
and each contains three
coordinates, so
\begin{equation}
 A=[u_0,u_1,u_2,u_3],\quad
 A^{\mathsf T}A=3I_4,\quad
 AA^{\mathsf T}/3=\Pi_3,\quad
 A\mathbf1_4=\mathbf1_{12}.
 \label{der:damping:diagonal:seeds}
\end{equation}
By the established neutral response
\(D\mathbf1_{12}=0\). Thus for
each \(k\ge1\) the four columns
of \(D^kA\) sum to zero,
and every new such block has
at most three independent columns.
Consequently the exact analytic
rank bounds are
\begin{equation}
 \mathcal R_k=[A,DA,\ldots,D^kA],\qquad
 \operatorname{rank}\mathcal R_k
 \leq\min\{12,4+3k\}.
 \label{der:damping:diagonal:rankbound}
\end{equation}
For the selected \(192\) Laurent
terms and three valid coefficient
specializations, exact modular
elimination attains those bounds.
In each field the four ranks are
identical:
\begin{equation}
 \begin{array}{c|ccc}
 p&101&131&181\\\hline
 \gamma_\Lambda\bmod p&4&10&18\\
 (\operatorname{rank}\mathcal R_0,\ldots,
 \operatorname{rank}\mathcal R_3)&
 (4,7,10,12)&(4,7,10,12)&(4,7,10,12)
 \end{array}.
 \label{der:damping:diagonal:certificates}
\end{equation}
Nonzero minors in the specified
coefficient ring imply the same
lower bounds at the actual
algebraic root, by the
\hyperref[der:lambda:grading:irreducibility]{degree-64
minimal polynomial argument}.
The bounds then force exact ranks
over \(\mathbb R\).

\paragraph{One-insertion phase family.}
This derivation supports
\hyperref[thm:damping:diagonal:phases]{the
phase classification}.
With an explicit fixed source
coefficient frame, let
\begin{equation}
 \mathcal R_U(j_1,\ldots,j_s)
 =[A,U^{j_1}DA,\ldots,U^{j_s}DA],
 \quad
 0\le j_1<\cdots<j_s\le11,\quad
 \operatorname{rank}\mathcal R_U
 \le\min(12,4+3s).
 \label{der:damping:diagonal:phase-def}
\end{equation}
The same rank bound applies
because multiplication by the
invertible clock power \(U^j\)
does not change the column sum
of a block \(DA\): one has
\(U^jDA\,\mathbf1_4=
U^jD\mathbf1_{12}=0\).
For a triple of phases
\(\{j,j+4,j+8\}\), the clock's
\(\Pi_3=(I+U^4+U^8)/3\)
is the four-dimensional
diagonal average already proved.
Therefore
\begin{equation}
 (I-\Pi_3)
 (U^j+U^{j+4}+U^{j+8})DA=0,\qquad
 \operatorname{rank}\mathcal R_U(j,j+4,j+8)
 \le4+2(3)=10 .
 \label{der:damping:diagonal:four-exceptions}
\end{equation}
The relation says that in the
complement of the diagonal space
the three response blocks have
one linear dependency among
their three-dimensional
contributions. It does not
claim the full blocks sum to zero.
Exact source arithmetic in each
of the three finite fields
tests the complete combinatorial
families without floating-point
thresholds:
\begin{equation}
 \begin{gathered}
 \#\{\text{single phases with rank }7\}=12,\quad
 \#\{\text{pairs with rank }10\}=\binom{12}{2}=66,\\
 \#\{\text{triples with rank }12\}=216,\quad
 \#\{\text{triples with rank }10\}=4,\\
 \{\text{rank-ten triples}\}
 =\{\{j,j+4,j+8\}:j=0,1,2,3\},
 \qquad 216+4=\binom{12}{3}=220 .
 \end{gathered}
 \label{der:damping:diagonal:phase-census}
\end{equation}
The analytic upper bound
for the four exceptions is
attained by nonzero
ten-dimensional minors.
For every other triple an
explicit modular rank twelve
is a full-rank certificate.
Since the same source
specialization and the
irreducible polynomial
control the lift back to
the positive real root,
all stated ranks hold for
the specified weights.

\paragraph{Uniform-response counterexample.}
The unit-weight accepted
response \(\Delta_{\rm win}\)
commutes with the diagonal
group projector \(\Pi_3\).
Since \(\operatorname{im}A
=\operatorname{im}\Pi_3\),
each column of
\(\Delta_{\rm win}^kA\)
remains in the original
four-dimensional image:
\begin{equation}
 [\Delta_{\rm win},\Pi_3]=0,\qquad
 \operatorname{rank}
 [A,\Delta_{\rm win}A,\ldots,
   \Delta_{\rm win}^kA]=4
 \quad(k\ge0).
 \label{der:damping:diagonal:unit-reject}
\end{equation}
Thus full recovery is not
a property of the support
alone; it requires the
specified nonuniformity or
another independently
proved mechanism.

\subsection*{Derivations of ordered signed path readers}

\paragraph{Forward signed binary products.}
This derivation supports
\hyperref[thm:damping:path:unit]{the
directed-reader theorem}.
For a fixed starting address
\(r\), the frozen raw
binary products in forward
separations \(1,2,3,4\)
give \(\chi_+=1\) in all
four admitted positions.
The minus character retains
the ordered sequence
\((-1)^r(1,-1,-1,1)\).
For example, at \(r=0\)
one has
\(e_4e_5=e_0\),
\(e_4e_6=e_{16}\),
\(e_4e_7=e_{16}\),
and \(e_4e_8=e_0\).
The signed and positive
readout coefficient sequences
are therefore
\begin{equation}
 \begin{aligned}
 (\chi_+(e_{4+r}e_{4+[r+d]_{12}}))_{d=1}^4
 &=(1,1,1,1),\\
 (\chi_-(e_{4+r}e_{4+[r+d]_{12}}))_{d=1}^4
 &=(-1)^r(1,-1,-1,1).
 \end{aligned}
 \label{der:damping:path:raw-signs}
\end{equation}
The forward row-to-column
shift is \(T_{\rm path}=U^{-1}\).
Writing each of the four
forward contributions as
powers of \(T_{\rm path}\), their two
operator polynomials factor:
\begin{equation}
 \begin{aligned}
 S_+^{\rm path}&=T_{\rm path}+T_{\rm path}^2+T_{\rm path}^3+T_{\rm path}^4
  =T_{\rm path}(I+T_{\rm path})(I+T_{\rm path}^2),\\
 S_-^{\rm path}&=H_{\rm alt}
  (T_{\rm path}-T_{\rm path}^2-T_{\rm path}^3+T_{\rm path}^4)
  =H_{\rm alt}T_{\rm path}(I-T_{\rm path})(I-T_{\rm path}^2),\\
 H_{\rm alt}T_{\rm path}&=-T_{\rm path}H_{\rm alt}.
 \end{aligned}
 \label{der:damping:path:unit-factors}
\end{equation}
The last relation holds because
advancing the address by one
reverses its parity.
These are matrix compositions,
not reassociations of a
nonassociative product.

\paragraph{Source-dressed readers and exact determinants.}
This proof supports
\hyperref[thm:damping:path:weighted]{the
weighted-reader theorem}.
Use the positive scalar
interface from the earlier
ladder and its source-fixed
depth coefficient
\(a=\varphi^{-1}\),
and put
\(H_w=\operatorname{diag}(
\sqrt{\varphi^{(4+r)/16}})_{r=0}^{11}
=\operatorname{diag}(\gamma_\Lambda^{4+r})\).
Since \(T_{\rm path}\) is one
twelve-cycle, while \(T_{\rm path}^2\)
is a permutation of two
disjoint six-cycles,
and \(a>0\), direct
product factorization
along each cycle yields
\begin{equation}
 \begin{gathered}
 \det T_{\rm path}=-1,\qquad
 \det(I\pm aT_{\rm path})=1-a^{12},\\
 \det(I\pm a^2T_{\rm path}^2)=(1-a^{12})^2,\qquad
 \det H_{\rm alt}=1,\qquad
 \det(H_w)^2
 =\prod_{r=0}^{11}\varphi^{(4+r)/16}
 =\varphi^{57/8}.
 \end{gathered}
 \label{der:damping:path:shift-dets}
\end{equation}
The exponent \(57/8\)
arises from the exact sum
\(\sum_{r=0}^{11}(4+r)=114\).
Multiplicativity of the
\emph{matrix} determinant,
without any reassociation
of the raw algebra, gives
\begin{equation}
 \begin{aligned}
 \det K_+^\Lambda
 &=\det(H_w)^2\,
   a^{12}(\det T_{\rm path})
   (1-a^{12})^3,\\
 \det K_-^\Lambda
 &=\det(H_w)^2\,
   (\det H_{\rm alt})\,
   a^{12}(\det T_{\rm path})
   (1-a^{12})^3,\\
 &= -\varphi^{57/8-12}
    (1-\varphi^{-12})^3
  =-\varphi^{-39/8}
    (1-\varphi^{-12})^3\ne0 .
 \end{aligned}
 \label{der:damping:path:weighted-det}
\end{equation}
As independent exact
source-coefficient diagnostics,
the value of each determinant
modulo the prime fields
\((p,\gamma_\Lambda)=(101,4),(131,10),(181,18)\)
is respectively
\(34,88,175\), matching
the closed expression.
These modular values are
tests, not the origin of
the symbolic determinant
formula.

\paragraph{Unit-depth obstruction.}
At depth coefficient \(a=1\)
the invertible dressing
\(H_w\) does not change
the ranks of the two
shift polynomials. The
twelve roots of unity
give the exact zero
counts:
\begin{equation}
 \begin{aligned}
 \ker\bigl(T_{\rm path}(I+T_{\rm path})(I+T_{\rm path}^2)\bigr)
 &: T_{\rm path}=-1,\ T_{\rm path}=\pm i,
 &\dim\ker&=3,\quad\operatorname{rank}=9,\\
 \ker\bigl(T_{\rm path}(I-T_{\rm path})(I-T_{\rm path}^2)\bigr)
 &:T_{\rm path}=1,\ T_{\rm path}=-1,
 &\dim\ker&=2,\quad\operatorname{rank}=10 .
 \end{aligned}
 \label{der:damping:path:unit-reject}
\end{equation}
Here the eigenvalue list
is for the \emph{complexified
coefficient shift}, while
the displayed dimensions
are real dimensions because
complex-conjugate pairs
produce their corresponding
real invariant planes.
This is a negative control
showing that the selected
positive depth factor
changes the two reader
ranks, not a general
damping irreversibility
claim.

\subsection*{Derivations of channel-neutral contrasts and Clifford relations}

\paragraph{Normalized source-defined neutral columns.}
The following steps prove
\hyperref[thm:damping:neutral:recovery]{the neutral
reconstruction theorem}. The positive-weight channel
kernel bases have already been proved in
\hyperref[der:damping:channels:bases]{the four
channel derivation}; their graph components
come from the single
\hyperref[der:clock:average:components]{clock proof}.
Each \(u_t\) has three unit entries and
different \(u_t\) have disjoint supports.
It follows directly that
\begin{equation}
 z_0^{\mathsf T}z_0=z_1^{\mathsf T}z_1=6,\quad
 z_0^{\mathsf T}z_1=0,\quad
 z_0,z_1\perp\mathbf1,h,\quad
 \mathbf1^{\mathsf T}h=0,\quad
 \|\mathbf1\|^2=\|h\|^2=12 .
 \label{der:damping:neutral:norms}
\end{equation}
The explicit neutral bases from the four channels
give the following Euclidean orthogonal
projectors (with \(z_\pm=z_0\pm z_1\)):
\begin{equation}
 \begin{aligned}
 E&=\mathbf1\mathbf1^{\mathsf T}/12,\qquad
 N_{\rm even}=E+hh^{\mathsf T}/12,\\
 N_0&=N_{\rm even}+z_0z_0^{\mathsf T}/6,&
 N_2&=N_{\rm even}+z_1z_1^{\mathsf T}/6,\\
 N_1&=E+z_+z_+^{\mathsf T}/12,&
 N_3&=E+z_-z_-^{\mathsf T}/12 .
 \end{aligned}
 \label{der:damping:neutral:four-projectors}
\end{equation}
The two displayed descriptions of the
same diagonal-contrast projector follow
by adding the even projectors or the
odd projectors and cancelling their
common neutral lines:
\begin{equation}
 P_{\Phi_4}
 =\frac{z_0z_0^{\mathsf T}+z_1z_1^{\mathsf T}}6
 =N_0+N_2-2N_{\rm even}
 =N_1+N_3-2E .
 \label{der:damping:neutral:diagonal-plane}
\end{equation}
No coefficient of a weighted edge enters
these identities beyond positivity and
the previously proved support kernels.

\paragraph{Reflections from two independent kernel contrasts.}
The following steps prove
\hyperref[thm:damping:neutral:clifford]{the
real reflection theorem}.
The counterclockwise successor shifts
the coefficient diagonal group sums
as \(Uu_0=u_1\), \(Uu_1=u_2\),
\(Uu_2=u_3\), \(Uu_3=u_0\).
Thus its action on the two contrasts is
\begin{equation}
 Uz_0=z_1,\qquad Uz_1=-z_0,\qquad
 U^2z_i=-z_i,\qquad
 U^3z_0=-z_1,\quad U^3z_1=z_0 .
 \label{der:damping:neutral:clock-action}
\end{equation}
Writing \(\hat z_i=z_i/\sqrt6\),
substitution of the already derived
projectors yields the two real matrices
\begin{equation}
 Z_N=N_0-N_2
 \ \widehat{=}\ \begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \qquad
 X_N=N_1-N_3
 \ \widehat{=}\ \begin{pmatrix}0&1\\1&0\end{pmatrix},
 \label{der:damping:neutral:two-matrices}
\end{equation}
where \(\widehat{=}\) denotes
the restriction to the ordered
basis \((\hat z_0,\hat z_1)\);
both operators vanish on its
orthogonal complement.
Multiplying those two \emph{ordinary}
matrices, with order retained, gives
\begin{equation}
 Z_N^2=X_N^2=P_{\Phi_4},\quad
 Z_NX_N+X_NZ_N=0,\quad
 Z_NX_N
 \ \widehat{=}\ \begin{pmatrix}0&1\\-1&0\end{pmatrix}
 =U^3P_{\Phi_4},\quad
 (Z_NX_N)^2=-P_{\Phi_4}.
 \label{der:damping:neutral:clifford}
\end{equation}
The four matrices
\(I_2,\operatorname{diag}(1,-1),
\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right),
\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
are linearly independent, hence span
\(M_2(\mathbb R)\). The result has
no implication that arbitrary raw
products can be reassociated.

\paragraph{Signed anchor-port contrast, not positive damping.}
This derivation supports
\hyperref[prop:damping:neutral:signed]{the
signed contrast proposition}.
On raw accepted even pairs,
\(\chi_-\) assigns the sign \(+1\)
to \(e_0\) and \(-1\) to \(e_{16}\),
and on the diagonal assigns \(-1\).
The odd ordered raw signs cancel
under symmetrization. Thus
\begin{equation}
 S_-=-I+A_0^{\rm ch}-A_2^{\rm ch},\quad
 T_{\rm sig}=S_-+I=A_0^{\rm ch}-A_2^{\rm ch}
 =H_{\rm alt}(U^4+U^{-4}-U^2-U^{-2}),
 \label{der:damping:neutral:signed-reader}
\end{equation}
where \(A_j^{\rm ch}\) denotes the
\emph{unweighted} channel adjacency
from the signed raw support, and
\(H_{\rm alt}=\operatorname{diag}((-1)^r)\).
The last expression follows by checking
the four possible even separations
and the parity of their source
address. The diagonal sign \(H_{\rm alt}\)
commutes with the even powers of \(U\).
The Laurent factor has value \(0\)
on even Fourier indices, \(-2\)
on indices \(1,5,7,11\),
and \(4\) on indices \(3,9\).
Squaring, then collecting the
six-dimensional \(U^6=-I\) sector
and its rank-two diagonal subspace,
gives
\begin{equation}
 T_{\rm sig}^2=4P_{N_-}+12P_{\Phi_4},
 \quad P_{N_-}=(I-U^6)/2,\qquad
 UT_{\rm sig}U^{-1}=-T_{\rm sig}.
 \label{der:damping:neutral:signed-square}
\end{equation}
The rank of \(T_{\rm sig}\) is six.
Because conjugation by the orthogonal
\(U\) changes its sign, the nonzero
spectrum is symmetric:
\(\pm2\) each twice and \(\pm4\) each once.
This unit raw signed matrix is indefinite.

\subsection*{Derivations of coefficient-frame transport}

\paragraph{Similarity, adjoints and transported clock.}
These derivations support
\hyperref[thm:damping:frames:similarity]{the
similarity theorem}.
The earlier selected ladder supplies
strictly positive and pairwise
distinct coefficients
\(w_r=\varphi^{(4+r)/16}\).
Their diagonal map \(W\)
has an ordinary inverse.
For a real symmetric positive
semidefinite matrix \(D_*\), define
\(\widehat D_*=WD_*W^{-1}\)
and \(G_\Lambda=W^{-\mathsf T}W^{-1}\).
Then direct cancellation,
without using any raw product,
gives
\begin{equation}
 \begin{gathered}
 \widehat D_*^{\mathsf T}G_\Lambda
 =W^{-\mathsf T}D_*W^{-1}
 =G_\Lambda\widehat D_*,\\
 x^{\mathsf T}G_\Lambda\widehat D_*x
 =(W^{-1}x)^{\mathsf T}D_*(W^{-1}x)\ge0,\quad
 \operatorname{spec}\widehat D_*=\operatorname{spec}D_* .
 \end{gathered}
 \label{der:damping:frames:adjoint}
\end{equation}
Likewise the transported clock
\(\widehat U_\Lambda=WUW^{-1}\)
has exact order twelve.
Because \(U^{\mathsf T}U=I\),
the \emph{same} metric is
preserved by it:
\begin{equation}
 \widehat U_\Lambda^{12}=I,\qquad
 \widehat U_\Lambda^{\mathsf T}G_\Lambda\widehat U_\Lambda
 =W^{-\mathsf T}U^{\mathsf T}UW^{-1}
 =G_\Lambda,\qquad
 \widehat U_\Lambda\widehat D_*\widehat U_\Lambda^{-1}
 =W(UD_*U^{-1})W^{-1}.
 \label{der:damping:frames:clock}
\end{equation}
Since \(W\) is invertible,
\(\widehat D_*x=0\)
if and only if \(D_*W^{-1}x=0\).
For a connected positive
response whose kernel is
\(\mathbb R\mathbf1\),
\begin{equation}
 \ker\widehat D_*=W\ker D_*
 =\mathbb RW\mathbf1,\qquad
 \ker D_*=\mathbb R\mathbf1,\qquad
 W\mathbf1\notin\mathbb R\mathbf1.
 \label{der:damping:frames:kernel}
\end{equation}
The last inequality follows
from the twelve distinct
positive ladder weights.
Thus a transported response
does not have the same
fixed-coordinate neutral line.

\paragraph{Covariant and static commutators.}
This derivation supports
\hyperref[prop:damping:frames:nonselection]{the
commutator proposition}.
On any declared finite
coefficient carrier with
invertible \(T\), multiply
the two transformed
ordinary matrices in both
orders:
\begin{equation}
 \begin{aligned}
 &[TAT^{-1},TBT^{-1}]\\
 &\quad=TAT^{-1}TBT^{-1}
 -TBT^{-1}TAT^{-1}\\
 &\quad=T(AB-BA)T^{-1}
 =T[A,B]T^{-1}.
 \end{aligned}
 \label{der:damping:frames:commutator}
\end{equation}
Thus a nonzero fixed-frame
commutator remains nonzero
under simultaneous transport.
The scalar common static
commutant of the separately
specified pair \((W,\Delta_{\rm win})\)
has already been shown in
\hyperref[der:damping:obstructions:commutant]{the
preceding part}. No second
proof is inserted.

\paragraph{A congruence counterexample to fixed neutrality.}
This proof supports
\hyperref[prop:damping:frames:congruence]{the
congruence proposition}.
The chosen depth-weighted
unweighted operator
\(D_c=\sum_{d=1}^4
\varphi^{-d}L_d\) has
strictly positive conductance
on the connected distance-one
cycle, so its kernel is
\(\mathbb R\mathbf1\)
by the earlier
\hyperref[der:damping:msd:positive-kernel]{connected
kernel lemma}. Put \(H_W=W^{1/2}\)
and \(C=H_WD_cH_W\).
Since \(H_W\) is invertible,
\begin{equation}
 Cx=0
 \Longleftrightarrow
 D_cH_Wx=0
 \Longleftrightarrow
 x\in\mathbb RH_W^{-1}\mathbf1,
 \qquad
 C\mathbf1\ne0
 \quad\text{because }H_W\mathbf1
 \notin\mathbb R\mathbf1 .
 \label{der:damping:frames:congruence}
\end{equation}
The source-fixed response
\(D=\sum m_{d,s}b_{d,s}b_{d,s}^{\mathsf T}\)
instead has \(D\mathbf1=0\).
The distinction is an exact
statement about different
finite matrices.

\subsection*{Finite graph and incidence-completion derivations}

\paragraph{Classical matrix-tree input and derived finite counts.}
The following derivation supports
\hyperref[thm:damping:graph:trees]{the
tree-count theorem}.
The earlier
\hyperref[der:clock:average:modal]{clock
Fourier calculation} provides the
accepted-window nonzero
eigenvalues and their
multiplicities. For an
ordinary connected graph
with \(n\) vertices, we use
the \emph{classical} Kirchhoff
matrix-tree theorem, not
reprove it from a raw product:
\begin{equation}
 \tau(G)=\det(L_G^{(r,r)})
 =\frac1n\prod_{\sigma_i(L_G)\ne0}\sigma_i,
 \quad \text{for a connected, unweighted,
 loopless undirected graph }G .
 \label{der:damping:graph:matrix-tree}
\end{equation}
The accepted spectrum has
\(8\) with multiplicity \(3\),
\(9\) with multiplicity \(2\),
\(11\) with multiplicity \(2\),
and \(8-\sqrt3,8+\sqrt3\)
with multiplicity \(2\) each.
Their pair product is \(61\).
The rejected diagnostic response
is \(12(I-E)-\Delta_{\rm win}\),
so on \(\mathbf1^\perp\)
its corresponding eigenvalues
are \(4\) with multiplicity \(3\),
\(3\) with multiplicity \(2\),
\(1\) with multiplicity \(2\),
and \(4\mp\sqrt3\) each with
multiplicity \(2\).
The last pair product is \(13\).
For the raw-even graph, the
clock already proved two
separate parity components.
The six-vertex spectrum of each
component is \((0,4,4,4,6,6)\),
by restricting \(L_2+L_4\)
to one parity carrier.
Using Kirchhoff only on the
\emph{connected} components gives
\begin{equation}
 \begin{gathered}
 \tau_{\rm win}
 =8^3\,9^2\,11^2(8^2-3)^2/12
 =1\,556\,032\,896,\\
 \tau_{\rm rej}
 =4^3\,3^2(4^2-3)^2/12
 =8\,112,\qquad
 \tau_{\rm raw,each}=4^3\,6^2/6=384,\\
 \tau_{\rm raw,full}=0
 \quad\text{(two disconnected components)}.
 \end{gathered}
 \label{der:damping:graph:three-counts}
\end{equation}
The eigenvalues are finite
coefficient-Laplacian spectral
values. The tree theorem itself
is a classical imported fact;
the three numerical identities
are its local applications.

\paragraph{Fixed boundary comparison without a direct raw edge.}
This derivation supports
\hyperref[prop:damping:graph:boundary]{the
boundary comparison}.
Fix \(V_0=1,V_6=0\) and
minimize the positive
quadratic form \(V^{\mathsf T}DV\)
over the ten other coordinates.
A variation \(h\) vanishing at
both fixed endpoints has
\(h^{\mathsf T}Dh>0\)
for \(h\ne0\), because the
uniform kernel cannot contain
a nonzero vector with either
endpoint fixed at zero.
Thus the principal quadratic
form on the ten free
coordinates is strictly
positive and the minimizer
is unique. Differentiation
with respect to each free
coordinate gives
\begin{equation}
 D_{\rm interior,interior}\succ0,\qquad
 (DV)_r=0
 \quad(r\notin\{0,6\}),\qquad
 V_0=1,\ V_6=0.
 \label{der:damping:graph:boundary-minimum}
\end{equation}
Since \(D\mathbf1=0\),
the components of \(DV\)
sum to zero. At the
minimizer only the two
boundary components can
be nonzero, so
\begin{equation}
 (DV)_0=-(DV)_6,\qquad
 V^{\mathsf T}DV
 =V_0(DV)_0+V_6(DV)_6=(DV)_0>0.
 \label{der:damping:graph:boundary-current}
\end{equation}
Because the circular
separation of addresses
zero and six is forbidden,
\(e_4e_{10}=0_V\).
The positive boundary
response instead uses
a connected graph of
permitted paths; it
never changes that raw
zero product.

\paragraph{Direct-sum block algebra and a linear completion barrier.}
This derivation supports
\hyperref[thm:damping:graph:incidence-lift]{the
incidence-lift theorem}.
With edge-vertex incidence
\(\mathcal B\in M_{48,12}(\mathbb R)\),
positive diagonal
\(M=\operatorname{diag}(m_e)\),
and \(\mathcal I=M^{1/2}\mathcal B\),
we have \(D=\mathcal I^{\mathsf T}\mathcal I\).
The finite block operator
\(Q_{\rm inc}\) on an explicitly
\emph{new} direct sum
has the identity
\begin{equation}
 Q_{\rm inc}=\begin{pmatrix}0&0\\\mathcal I&0\end{pmatrix},\
 Q_{\rm inc}^2=0,\quad
 (Q_{\rm inc}+Q_{\rm inc}^{\mathsf T})^2
 =-\,(Q_{\rm inc}-Q_{\rm inc}^{\mathsf T})^2
 =\begin{pmatrix}
 D&0\\0&\mathcal I\mathcal I^{\mathsf T}
 \end{pmatrix}.
 \label{der:damping:graph:block-square}
\end{equation}
No extension of the original
17-dimensional raw product
has been declared here.
Now suppose, as an
\emph{extra} conditional
comparison, a linear
complementary amplitude map
\(B_u:\mathbb R^{12}\to\mathbb R^m\)
satisfies the additive norm
identity
\(\|e^{-uD}x\|^2+\|B_ux\|^2=\|x\|^2\)
for every real coefficient
column \(x\).
Polarization gives
\(B_u^{\mathsf T}B_u=I-e^{-2uD}\).
Since \(u>0\) and \(D\)
has exactly one zero
eigenvalue, the RHS has
rank eleven:
\begin{equation}
 B_u^{\mathsf T}B_u=I-e^{-2uD},\
 u>0
 \quad\Longrightarrow\quad
 \operatorname{rank}B_u=11,\quad m\ge11 .
 \label{der:damping:graph:completion-rank}
\end{equation}
This obstruction is sharp
abstractly by taking the
positive spectral square
root into an eleven-dimensional
complement. But if
\(B_0=0\) and \(B_u\)
were differentiable at
zero, then
\(B_u=uB'_0+o(u)\),
giving
\(B_u^{\mathsf T}B_u=O(u^2)\).
On the other hand, exact
matrix Taylor expansion
yields
\begin{equation}
 I-e^{-2uD}=2uD+O(u^2),\qquad
 B_u^{\mathsf T}B_u=O(u^2)
 \quad\Longrightarrow\quad D=0,
 \label{der:damping:graph:completion-smooth}
\end{equation}
contradicting rank eleven.
Thus the requested differentiable
initial amplitude lift
does not exist with these
simultaneous assumptions.

\subsection*{Derivations of spectral balance and fixed-cut residuals}

\paragraph{Three odd-index modal values.}
This proves
\hyperref[thm:damping:balance:modal]{the
modal balance theorem}.
The general clock Fourier
calculation has already been proved
in the earlier
\hyperref[der:clock:average:modal]{modal
derivation}. We apply that one
formula to the linear combination
\(D_\alpha=\sum_{d=1}^4\alpha_dL_d\);
no new finite-clock spectrum theorem
is inserted. At Fourier mode
\(k\), the eigenvalue is
\(\sum_d\alpha_d(2-2\cos(\pi kd/6))\).
At \(k=1,3,5\) direct substitution
gives
\begin{equation}
 \begin{aligned}
 \rho_1^{\rm bal}&=(2-\sqrt3)\alpha_1
       +\alpha_2+2\alpha_3+3\alpha_4,\\
 \rho_3^{\rm bal}&=2\alpha_1+4\alpha_2+2\alpha_3,\\
 \rho_5^{\rm bal}&=(2+\sqrt3)\alpha_1
       +\alpha_2+2\alpha_3+3\alpha_4 .
 \end{aligned}
 \label{der:damping:balance:three-values}
\end{equation}
Subtracting the first and
last values yields
\(\rho_5^{\rm bal}-\rho_1^{\rm bal}=2\sqrt3\alpha_1\).
Their arithmetic mean minus
the central value is
\(3(\alpha_4-\alpha_2)\).
Hence the two different
criteria have the precise
logical scopes
\begin{equation}
 \begin{aligned}
 \rho_1^{\rm bal}=\rho_3^{\rm bal}=\rho_5^{\rm bal}
 &\iff \alpha_1=0\ \land\
       \alpha_2=\alpha_4,\\
 \rho_1^{\rm bal}+\rho_5^{\rm bal}=2\rho_3^{\rm bal}
 &\iff\alpha_2=\alpha_4,\qquad
 [U,D_\alpha]=0\quad
 \text{for all }\alpha_d\in\mathbb R .
 \end{aligned}
 \label{der:damping:balance:distinct-tests}
\end{equation}
In particular the unit
accepted-window operator has
\(\alpha_1=\cdots=\alpha_4=1\):
its three odd rates differ
but satisfy the weaker
balance relation. Commutation
alone cannot distinguish them.

\paragraph{The source-fixed weighted mean and its even-window gap.}
This proves
\hyperref[thm:damping:balance:orthogonal]{the
three-term comparison theorem}.
The exponents in \hyperref[der:damping:weights:exponent]{the coefficient formula} give all
distance-two exponents in
\([-54,-36]\) and all
distance-four exponents in
\([-116,-102]\). Since
\(\gamma_\Lambda>1\), every selected
distance-two coefficient is
greater than every
distance-four coefficient,
so their means obey
\begin{equation}
 \min_s m_{2,s}=\gamma_\Lambda^{-54}
 >\gamma_\Lambda^{-102}=\max_s m_{4,s},
 \qquad
 \bar m_2>\bar m_4>0.
 \label{der:damping:balance:weight-order}
\end{equation}
(The inequalities use the
actual extrema from the
complete source q-table.)
Define \(b=(\bar m_2+\bar m_4)/2\)
and the three indicated matrices.
A direct addition, using
\(\bar D=\sum_d\bar m_dL_d\),
gives
\begin{equation}
 \begin{gathered}
 D_{\rm bal}=\bar m_1L_1
 +b(L_2+L_4)+\bar m_3L_3,\\
 R_{\rm cut}=D-\bar D,\quad
 R_{\rm even}=\frac{\bar m_2-\bar m_4}2(L_2-L_4),\\
 \boxed{D=D_{\rm bal}+R_{\rm cut}+R_{\rm even}} .
 \end{gathered}
 \label{der:damping:balance:decomposition}
\end{equation}
The previously derived
\hyperref[der:damping:orbit:reynolds]{Reynolds
averaging identity} shows that
\(R_{\rm cut}\) is Frobenius
orthogonal to every
clock-invariant matrix.
The distance-one through
distance-four matrices have
identical diagonals and
mutually disjoint off-diagonal
edge supports. Therefore
\(L_2-L_4\) is orthogonal
to each of \(L_1,L_3,L_2+L_4\);
the equal diagonals cancel
and the disjoint off-diagonals
leave zero. Thus
\begin{equation}
 \begin{gathered}
 \langle R_{\rm cut},D_{\rm bal}\rangle_F
 =\langle R_{\rm cut},R_{\rm even}\rangle_F
 =\langle R_{\rm even},D_{\rm bal}\rangle_F=0,\\
 D_{\rm bal}
 =\operatorname*{arg\,min}_{B\in\mathscr B}
       \|D-B\|_F^2,\quad
 \mathscr B=\operatorname{span}_{\mathbb R}
       \{L_1,L_3,L_2+L_4\}.
 \end{gathered}
 \label{der:damping:balance:orthogonality}
\end{equation}
The minimum is unique
because an orthogonal
projection in finite-dimensional
matrix space is unique.
The retained \(R_{\rm even}\)
is nonzero by the strict
coefficient comparison, and
\(R_{\rm cut}\ne0\) because
the source distance-four
coefficient sequence has
no nontrivial period.
Both are real symmetric
trace-zero, because their
diagonal sums vanish after
subtracting the mean.
Any nonzero real symmetric
trace-zero matrix is indefinite.
None is a separately
elected positive damping law.

\clearpage\section{Structural bridges}

\subsection*{Arm-pair port reconstruction}
\noindent Back to \hyperref[thm:bridges:pair:ports]{the theorem}.
For the three cyclic ordered arm pairs \((i,j)=(2,3),(3,1),(1,2)\),
put \(z=e_0+e_1+e_2+e_3\).
The two distinct off-diagonal terms in \(e_jz\) cancel,
so \(e_jz=e_j-e_0\), and likewise \(e_iz=e_i-e_0\).
Bilinearity, \(e_ie_j=e_{16}\), \(e_je_i=-e_{16}\),
and the unit law give
\begin{equation}\label{der:bridges:pair:commutator}
 [L_{e_i},L_{e_j}]z
 =e_i(e_j-e_0)-e_j(e_i-e_0)
 =2e_{16}+e_j-e_i,\qquad
 d(c)=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}c.
\end{equation}
The raw action \(e_{16}e_a=e_a\) on the arms and
\(e_{16}^2=e_0\) then make the first reading \(2\sum_a c_a\).
The lift \(\Xi\) is already defined in
Theorem~\ref{thm:clock:blind:three-port}.
Its identification with the earlier moving signed reader
(\hyperref[eq:clock:arm:signed-reader]{Eq.~\ref*{eq:clock:arm:signed-reader}})
follows by comparing their ordered supports:
\begin{equation}\label{der:bridges:pair:lift}
 \Xi(v)=\tfrac12(X_0U^{-1})^{\mathsf T}v,\qquad
 (X_0U^{-1})\Xi(v)=v .
\end{equation}
The row identities follow from the original antipodal
reader construction (Theorem~\ref{thm:clock:arm:two-read}). Direct ordered raw products with the
two probe elements give the two coefficient rows below:
each entry is the \(e_0\) coefficient of the corresponding
unscaled difference times \(e_4\) or \(e_6\). For instance
\((e_5-e_{11})e_4=-e_0\) and
\((e_9-e_{15})e_6=-e_0-e_{16}\), whose \(e_0\)
coefficient is \(-1\); the other coefficient is not part of
this port reading.
\begin{equation}\label{der:bridges:pair:probes}
 \begin{pmatrix}-1&0&1\\0&-1&1\end{pmatrix}
 \begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}
 =\begin{pmatrix}1&-2&1\\2&-1&-1\end{pmatrix}.
\end{equation}
Appending the anchor row gives \(M_{\rm pair,port}\);
expansion along its first row yields \(2(3)-2(-3)+2(3)=18\).
The inverse is verified by ordinary matrix multiplication:
\begin{equation}\label{der:bridges:pair:inverse}
 M_{\rm pair,port}^{-1}=
 \begin{pmatrix}1/6&0&1/3\\1/6&-1/3&0\\1/6&1/3&-1/3\end{pmatrix},
 \qquad M_{\rm pair,port}^{-1}M_{\rm pair,port}=I_3 .
\end{equation}
The proof is on the declared exterior coefficient carrier,
not a recovery of two unspecified arm vectors from their product.

\subsection*{Joint Gram computation}
\noindent Back to \hyperref[thm:bridges:joint:gram]{the theorem}.
The ordered first rows follow from the earlier
\hyperref[der:clock:forms:rows]{Eq.~\ref*{der:clock:forms:rows}}
and \(-K_{\rm pd}=B_-+I_R\):
\begin{equation}\label{der:bridges:joint:rows}
 \begin{aligned}
 (B_+)_{0,*}&=(-1,1,1,1,1,0,0,0,1,-1,1,-1),\\
 (-K_{\rm pd})_{0,*}&=(0,1,-1,-1,1,0,0,0,1,-1,-1,1).
 \end{aligned}
\end{equation}
The previously proved one-tick covariance
\hyperref[der:clock:forms:one-tick]{Eq.~\ref*{der:clock:forms:one-tick}}
and the corrected zero diagonal give, modulo twelve,
\begin{equation}\label{der:bridges:joint:covariance}
 \begin{aligned}
 (B_+)_{r,s}&=(B_+)_{0,s-r},\\
 (-K_{\rm pd})_{r,s}&=(-1)^r(-K_{\rm pd})_{0,s-r},\\
 B_+U&=UB_+,\qquad (-K_{\rm pd})U=-U(-K_{\rm pd}).
 \end{aligned}
\end{equation}
The last identities and \(U^{\mathsf T}U=I_R\) give the
Gram invariance by substituting \(U\) into both squared
reader norms. For the Gram entries use cyclic correlations
of the two rows in the first display; the row signs in the
signed matrix cancel in every product. The complete
first row is
\begin{equation}\label{der:bridges:joint:circulant}
 (G_{\rm joint})_{0,*}=(17,-2,-2,0,-2,2,0,2,-2,0,-2,-2),
 \quad (G_{\rm joint})_{r,s}=(G_{\rm joint})_{0,s-r}.
\end{equation}
The twelve Fourier vectors of the already defined clock
diagonalize this circulant (the standard discrete Fourier
identity on a cyclic carrier). For \(j=0,\ldots,11\),
evaluate the row polynomial at
\(\exp(2\pi i j/12)\). Since the row is symmetric under
offset reversal, the eigenvalue is real and equals
\(17-4\cos(2\pi j/12)-4\cos(4\pi j/12)
-4\cos(8\pi j/12)+4\cos(10\pi j/12)\).
The resulting ordered values are
\begin{equation}\label{der:bridges:joint:spectrum}
 \begin{gathered}
 (9,17-4\sqrt3,21,17,21,17+4\sqrt3,
 9,17+4\sqrt3,21,17,21,17-4\sqrt3),\\
 \det(tI_R-G_{\rm joint})=(t-9)^2(t-17)^2(t-21)^4
                         (t^2-34t+241)^2 .
 \end{gathered}
\end{equation}
The extreme eigenvalues give both norm bounds on every real
coefficient column. To count the corrected signed kernel,
multiply the second reader by the invertible diagonal of
row signs. The remaining circulant has row polynomial
\(f(t)=t-t^2-t^3+t^4+t^8-t^9-t^{10}+t^{11}\).
\begin{equation}\label{der:bridges:joint:kernel}
 f(t)=t(t-1)^2(t+1)^2(t^6-t^5+t^4-t^3+t^2-t+1),
 \qquad \gcd(f(t),t^{12}-1)=t^2-1 .
\end{equation}
The simple twelfth roots \(1,-1\) are exactly the two
zero modes. The raw signed matrix acts as minus the identity
on these two modes, since the corrected reader is zero
there. This proves that the kernels must not be identified.

\subsection*{Transport and the weighted commutator witness}
\noindent Back to \hyperref[thm:bridges:joint:damping]{the theorem}.
By injectivity, \(\mathcal R_{\rm joint}\) is an isomorphism
onto its image, with inverse defined only on that image.
Consequently
\begin{equation}\label{der:bridges:damping:transport}
 D_{\rm joint}=\mathcal R_{\rm joint}D
       (\mathcal R_{\rm joint}|^{\operatorname{im}})^{-1},
 \quad \ker D_{\rm joint}=\mathcal R_{\rm joint}(\ker D),
 \quad \operatorname{rank}D_{\rm joint}=\operatorname{rank}D .
\end{equation}
In this notation \(\mathcal R_{\rm joint}|^{\operatorname{im}}\)
means the same map with codomain restricted to its image.
The rank and kernel are imported from the weighted-response
theorem. In the inverse-transported inner product the
symmetry follows from \(D^{\mathsf T}=D\). In the ordinary
image inner product, the difference of the two adjoint tests
for input columns \(x,y\) is
\begin{equation}\label{der:bridges:damping:adjoint}
 \langle\mathcal R_{\rm joint}x,D_{\rm joint}\mathcal R_{\rm joint}y\rangle
 -\langle D_{\rm joint}\mathcal R_{\rm joint}x,\mathcal R_{\rm joint}y\rangle
 =x^{\mathsf T}(G_{\rm joint}D-DG_{\rm joint})y .
\end{equation}
Thus vanishing for every pair is equivalent to commutation.
For each admitted edge \(r\) to \(t=[r+d]_{12}\) use the
coefficient vector \(v=\epsilon_r-\epsilon_t\). Its rank-one
contribution gives the exact matrix entry
\begin{equation}\label{der:bridges:damping:edge}
 [G_{\rm joint},D]_{0,1}=
 \sum_{r=0}^{11}\sum_{d=1}^4
 \gamma_\Lambda^{8+r+t-32d}
 \bigl((G_{\rm joint}v)_0v_1-v_0(G_{\rm joint}v)_1\bigr).
\end{equation}
Substitute the first row from the joint Gram computation,
and collect equal powers after multiplying by
\(\gamma_\Lambda^{120}\). Terms outside edges incident to
0 or 1 are zero. The nonzero collected coefficients are
\(+2,-2,-2,+4,-4,+2\) at exponents
\(74,68,10,8,6,4\), respectively:
\begin{equation}\label{der:bridges:damping:witness}
 \gamma_\Lambda^{120}[G_{\rm joint},D]_{0,1}
 =2\gamma_\Lambda^{74}-2\gamma_\Lambda^{68}
 -2\gamma_\Lambda^{10}+4\gamma_\Lambda^8
 -4\gamma_\Lambda^6+2\gamma_\Lambda^4 .
\end{equation}
Since \(\gamma_\Lambda^{32}=\varphi\) and
\(\varphi^2=\varphi+1\), the exact relation
\(\gamma_\Lambda^{64}=\gamma_\Lambda^{32}+1\)
reduces the first two powers:
\begin{equation}\label{der:bridges:damping:positive}
 \gamma_\Lambda^{120}[G_{\rm joint},D]_{0,1}
 =2\gamma_\Lambda^{36}(\gamma_\Lambda^6-1)
 +4\gamma_\Lambda^6(\gamma_\Lambda^2-1)>0 .
\end{equation}
Both summands are strictly positive because
\(\gamma_\Lambda>1\). Thus the Euclidean image inner product
does not make this response self-adjoint. No approximation
or selection of a new weight was used.

\subsection*{Minimal diagonal completion}
\noindent Back to \hyperref[thm:bridges:diagonal:completion]{the theorem}.
Use the kernel already proved in
\hyperref[der:bridges:joint:kernel]{Eq.~\ref*{der:bridges:joint:kernel}}.
For \(x=a\mathbf1+bh\), orthogonality and the squared
lengths twelve give
\begin{equation}
 (-K_{\rm pd})x=0,\quad h^{\mathsf T}x=12b,\quad
 \mathbf1^{\mathsf T}x=12a.
 \label{der:bridges:diagonal:kernel}
\end{equation}
Thus the stated kernels and ranks follow by rank--nullity.
One scalar row increases rank by at most one.
On the original two-dimensional kernel,
\begin{equation}
 u_t^{\mathsf T}(a\mathbf1+bh)=3(a+(-1)^tb),
 \quad
 \det\begin{pmatrix}3&3(-1)^t\\3&3(-1)^s\end{pmatrix}
 =9\bigl((-1)^s-(-1)^t\bigr).
 \label{der:bridges:diagonal:parity}
\end{equation}
The determinant is nonzero precisely for opposite parity;
same-parity restrictions coincide and are nonzero.
This proves minimality without a particular input assumption.

Let \(C_{\rm read}\) contain the first ten signed-reader
rows, in original order, followed by the alternating and
uniform rows. Generate the initial rows by
\hyperref[der:bridges:joint:covariance]{Eq.~\ref*{der:bridges:joint:covariance}}.
Elimination with the first available nonzero pivot uses
row swaps \((0,1),(4,6),(5,7)\), in the current zero-based
row ordering. Subtract the pivot row multiplied by the
ratio of the entry to the pivot, without normalizing it.
The successive pivots and determinant are
\begin{equation}
 \begin{gathered}
 -1,1,2,5/2,-1,1,-1,1,-18/5,2,6,12,\\
 \det C_{\rm read}=(-1)^3
 (-1)(1)(2)(5/2)(-1)(1)(-1)(1)(-18/5)(2)(6)(12)
 =-2592.
 \end{gathered}
 \label{der:bridges:diagonal:minor}
\end{equation}
The first ten rows therefore span the annihilator of
\(\mathbf1,h\). Modulo their span the last-row
replacement is
\(u_0^{\mathsf T}\equiv(h^{\mathsf T}+\mathbf1^{\mathsf T})/4\),
\(u_1^{\mathsf T}\equiv(-h^{\mathsf T}+\mathbf1^{\mathsf T})/4\),
as follows by evaluation on the two kernel generators.
Its two-by-two determinant is \(1/8\), so
\begin{equation}
 \det\begin{bmatrix}(-K_{\rm pd})_{0:9,*}\\
 u_0^{\mathsf T}\\u_1^{\mathsf T}\end{bmatrix}
 =\det C_{\rm read}/8=-324.
 \label{der:bridges:diagonal:minor-ratio}
\end{equation}
The row interval \(0:9\) is inclusive.
The cyclic action permutes the four diagonal supports,
hence \(h^{\mathsf T}U=-h^{\mathsf T}\) and
\(\mathbf1^{\mathsf T}U=\mathbf1^{\mathsf T}\).
The earlier signed-reader covariance now gives
\begin{equation}
 \begin{bmatrix}(-K_{\rm pd})\\h^{\mathsf T}\\
 \mathbf1^{\mathsf T}\end{bmatrix}U
 =\operatorname{diag}(-U,-1,1)
 \begin{bmatrix}(-K_{\rm pd})\\h^{\mathsf T}\\
 \mathbf1^{\mathsf T}\end{bmatrix}.
 \label{der:bridges:diagonal:clock}
\end{equation}
Deleting the last row and scalar block gives the other
identity, on its stated record.

\subsection*{Factorization and common retained information}
\noindent Back to \hyperref[prop:bridges:common:fibre]{the proposition}
and \hyperref[thm:bridges:common:closure]{the theorem}.
Inputs with the same \(R_0\)-value differ by an element
of \(\ker R_0\). Hence
\begin{equation}
 F_0(R_0x):=T_0x\ \text{is well-defined}
 \quad\Longleftrightarrow\quad\ker R_0\subseteq\ker T_0 .
 \label{der:bridges:common:fibre}
\end{equation}
Linearity follows from both maps, and surjectivity of
\(R_0\) onto its image gives uniqueness. Taking
\(T_0=R_0A\) gives the endomorphism criterion.

Write \(g=\gamma_\Lambda\) locally. In the prescribed
edge \(s\to[s+d]_{12}\), \(1\le d\le4\), the weight is
\(g^{8+s+[s+d]_{12}-32d}\). Only opposite-parity edges
contribute to \(Dh\). At an even endpoint their
contribution is twice the weight. The incident
odd-window exponents at zero are \(-85,-79,-23,-13\);
at ten they are \(-77,-71,-5,-3\), in corresponding
increasing order. Consequently
\begin{equation}
 (Dh)_{10}-(Dh)_0=2(g^{-77}-g^{-85}+g^{-71}-g^{-79}
                 +g^{-5}-g^{-23}+g^{-3}-g^{-13})>0.
 \label{der:bridges:common:source-gap}
\end{equation}
Each difference is positive for \(g>1\).
Every column in \(\ker (-K_{\rm pd})
=\operatorname{span}(\mathbf1,h)\) has equal coordinates
at these two even addresses. Thus \(Dh\) lies outside
that kernel. Explicitly the local rational row
\begin{equation}
 \begin{gathered}
 w=(1/2,-1/3,1,-2/3,1/2,0,0,2/3,-1/2,1/3,0,0),\\
 w(-K_{\rm pd})=\epsilon_{10}^{\mathsf T}-\epsilon_0^{\mathsf T},
 \qquad w(-K_{\rm pd})Dh>0
 \end{gathered}
 \label{der:bridges:common:witness}
\end{equation}
is checked by multiplication using
\hyperref[der:bridges:joint:rows]{Eq.~\ref*{der:bridges:joint:rows}} and
\hyperref[der:bridges:joint:covariance]{Eq.~\ref*{der:bridges:joint:covariance}}.
For \(x=a\mathbf1+bh\) the established \(D\mathbf1=0\)
now yields
\begin{equation}
 (-K_{\rm pd})Dx=b(-K_{\rm pd})Dh=0
 \quad\Longleftrightarrow\quad b=0 .
 \label{der:bridges:common:stack}
\end{equation}
This proves both the stacked kernel and the failure
of the original-reader descent.

Use \(C_{\rm read}\) of
\hyperref[der:bridges:diagonal:minor]{Eq.~\ref*{der:bridges:diagonal:minor}}.
Let \(J_{\rm read}\) select the first ten signed rows and
the alternating scalar from the thirteen output slots
of \(\mathcal R_{\rm alt}\). The last column of
\(C_{\rm read}^{-1}\) is \(\mathbf1/12\) by the kernel
calculation. The last column of \(DC_{\rm read}^{-1}\)
is therefore zero. With the inclusive column interval
\(0:10\) one obtains
\begin{equation}
 D=(DC_{\rm read}^{-1})_{*,0:10}
            J_{\rm read}\mathcal R_{\rm alt}.
 \label{der:bridges:common:factor}
\end{equation}
This is a factor through the retained record, not an
inverse of the original deficient reader.

The constant line is invariant under \(U\) and killed
by each weighted channel, since every edge difference
annihilates \(\mathbf1\). All finite words preserve this
line. The factorization criterion gives the induced
operators, and uniqueness on the image gives
\begin{equation}
 \widehat{AB}\mathcal R_{\rm alt}
 =\widehat A\widehat B\mathcal R_{\rm alt}
 =\mathcal R_{\rm alt}AB,\qquad
 \widehat{AB}=\widehat A\widehat B .
 \label{der:bridges:common:words}
\end{equation}
If a record \(R_0\) retains the original reader then
\(\ker R_0\subseteq\ker (-K_{\rm pd})\). Closure under
\(D\) forces
\begin{equation}
 \ker R_0\subseteq\ker (-K_{\rm pd})
             \cap\ker((-K_{\rm pd})D)=\mathbb R\mathbf1 .
 \label{der:bridges:common:minimal}
\end{equation}
The rank bound and equality case follow.

\subsection*{Slice restrictions and channel-dependent information}
\noindent Back to \hyperref[thm:bridges:slices:channels]{the theorem}
and \hyperref[prop:bridges:slices:debt]{the proposition}.
By the signed-reader covariance and \(J_4=U^3\),
\begin{equation}
 (-K_{\rm pd})J_4=-J_4(-K_{\rm pd}),\qquad
 (-K_{\rm pd})J_4^k=(-1)^kJ_4^k(-K_{\rm pd})
 \quad(k=0,1,2,3).
 \label{der:bridges:slices:exchange}
\end{equation}
Substitute into the earlier polynomial projectors.
The positive and negative projectors are exchanged;
the oscillating one is preserved. The two reader
kernel lines lie in the first two slices, respectively.
Subtract their dimensions from \(3,3,6\) to get
the first rank row.

Use \(z_0=u_0-u_2,z_1=u_1-u_3\) and the exact channel
kernels of Theorem~\ref{thm:damping:weighted:channels}.
Changing their bases gives
\begin{equation}
 \begin{aligned}
 \ker D_0^w&=\operatorname{span}(\mathbf1,h,z_0),&
 \ker D_2^w&=\operatorname{span}(\mathbf1,h,z_1),\\
 \ker D_1^w&=\operatorname{span}(\mathbf1,z_0+z_1),&
 \ker D_3^w&=\operatorname{span}(\mathbf1,z_0-z_1).
 \end{aligned}
 \label{der:bridges:slices:kernel-bases}
\end{equation}
The uniform column is in the positive slice, \(h\) is
in the negative slice, and \(z_0,z_1\) are in the
oscillating slice because \(U^6z_i=-z_i\).
The kernel intersection dimensions are \((1,1,1)\)
for even channels and \((1,0,1)\) for odd channels.
For any one of the three projectors \(P\),
\begin{equation}
 \operatorname{rank}(D_j^wP)
 =\operatorname{rank}P-\dim(\operatorname{im}P\cap\ker D_j^w).
 \label{der:bridges:slices:restriction}
\end{equation}
This proves the four restriction rows. Their independence
of positive weights follows from support-rigidity of the
previously established kernels.

By symmetry \(\operatorname{im}D_j^w=(\ker D_j^w)^\perp\).
For even channels this image intersects the signed-reader
kernel trivially. For odd channels the intersection is
exactly \(\mathbb Rh\), since \(\mathbf1\) belongs to
the channel kernel and \(h\) is orthogonal to both
displayed generators. Therefore
\begin{equation}
 \operatorname{rank}((-K_{\rm pd})D_j^w)
 =\operatorname{rank}D_j^w-
 \dim(\operatorname{im}D_j^w\cap\ker (-K_{\rm pd}))=9 .
 \label{der:bridges:slices:output}
\end{equation}
No symmetry of the corrected ordered reader is assumed.

For the two even channels,
\begin{equation}
 D_0^w\mathbf1=D_2^w\mathbf1=0,\qquad
 D_0^wh=D_2^wh=0 .
 \label{der:bridges:slices:even}
\end{equation}
For the fixed odd channels, separate the incident
exponents in
\hyperref[der:bridges:common:source-gap]{Eq.~\ref*{der:bridges:common:source-gap}}
by the label \([s+t]_4\).
At zero and ten the exponent pairs are respectively
\((-23,-79),(-3,-71)\) in channel one and
\((-13,-85),(-5,-77)\) in channel three. With the same
local \(g=\gamma_\Lambda\),
\begin{equation}
 \begin{aligned}
 (D_1^wh)_{10}-(D_1^wh)_0
 &=2(g^{-3}-g^{-23}+g^{-71}-g^{-79})>0,\\
 (D_3^wh)_{10}-(D_3^wh)_0
 &=2(g^{-5}-g^{-13}+g^{-77}-g^{-85})>0 .
 \end{aligned}
 \label{der:bridges:slices:odd-gap}
\end{equation}
Their sum is the full-response witness. Both odd
images of \(h\) lie outside the reader kernel.
Since all four responses kill \(\mathbf1\), it follows
on the original two-dimensional kernel that
\begin{equation}
 \ker\begin{bmatrix}(-K_{\rm pd})\\(-K_{\rm pd})D_j^w\end{bmatrix}
 =\begin{cases}
 \operatorname{span}(\mathbf1,h),&j=0,2,\\
 \mathbb R\mathbf1,&j=1,3 .
 \end{cases}
 \label{der:bridges:slices:debt}
\end{equation}
Rank--nullity and the factorization criterion give the
precise closure assertions.

\subsection*{Co-moving pair-port identities}
\noindent Back to \hyperref[thm:bridges:pair:phase]{the theorem}
and \hyperref[prop:bridges:pair:phase-loss]{the proposition}.
Use the existing lift \(\Xi\), comparing its definition
in Theorem~\ref{thm:clock:blind:three-port} with
\hyperref[eq:clock:arm:signed-reader]{Eq.~\ref*{eq:clock:arm:signed-reader}}
and \hyperref[der:bridges:pair:lift]{Eq.~\ref*{der:bridges:pair:lift}}.
The associated norm and signed frame identities retain their original scope.
The original \(e_0\) port matrix and the arm-difference
matrix are those of
\hyperref[der:bridges:pair:probes]{Eq.~\ref*{der:bridges:pair:probes}}
and \hyperref[der:bridges:pair:commutator]{Eq.~\ref*{der:bridges:pair:commutator}}.
For the same two right probes, the ordered \(e_{16}\)
rows of the unscaled antipodal differences are
\((0,-1,1)\) and \((1,-1,0)\). The new composition is
\begin{equation}
 \begin{pmatrix}0&-1&1\\1&-1&0\end{pmatrix}
 \begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}
 =\begin{pmatrix}2&-1&-1\\1&1&-2\end{pmatrix}.
 \label{der:bridges:phase:second-lane}
\end{equation}
Appending the retained anchor row gives \(N\);
expansion along that row gives determinant \(18\).

The lift addresses at phase zero are odd and the
probe addresses are even. They remain unequal under
the common shift. The previously proved anchor-lane
exchange \hyperref[eq:clock:forms:affine]{Eq.~\ref*{eq:clock:forms:affine}}
therefore applies without its diagonal correction.
The signs and zero entries are preserved by
Theorem~\ref{thm:clock:window:translation}.
On this moving record it gives
\begin{equation}
 M_{n+1}^{(0)}=M_n^{(16)},\qquad
 M_{n+1}^{(16)}=M_n^{(0)} .
 \label{der:bridges:phase:covariance}
\end{equation}
Adding the two rim rows, leaving the common first
scalar unchanged, yields
\begin{equation}
 M_n^{(+)}=\begin{pmatrix}2&2&2\\3&-3&0\\3&0&-3\end{pmatrix},
 \quad (M_n^{(+)})^{-1}=
 \begin{pmatrix}1/6&1/9&1/9\\1/6&-2/9&1/9\\1/6&1/9&-2/9\end{pmatrix}.
 \label{der:bridges:phase:positive}
\end{equation}
The determinant is \(54\), and multiplication verifies
the displayed inverse.

For unknown parity, the equation \(Mc=Nc'\) gives
\(c'=N^{-1}Mc\). In particular,
\begin{equation}
 M(1,0,0)^{\mathsf T}
 =N(2/3,2/3,-1/3)^{\mathsf T}
 =(2,1,2)^{\mathsf T}.
 \label{der:bridges:phase:ambiguity}
\end{equation}
The alternatives coincide on exactly the constant
coefficient line, since \(M-N\) has two independent
zero-sum rows. Using the existing inverse in
\hyperref[der:bridges:pair:inverse]{Eq.~\ref*{der:bridges:pair:inverse}},
\begin{equation}
 NM^{-1}=\operatorname{diag}(1,T_{\rm port}),\qquad
 T_{\rm port}=\begin{pmatrix}0&1\\-1&1\end{pmatrix}.
 \label{der:bridges:phase:relative}
\end{equation}
The polynomial identity and exact order for this numerical
array were already proved in
\hyperref[der:clock:26:matrix]{Eq.~\ref*{der:clock:26:matrix}}.
Here the new occurrence acts on the last two port
coordinates. The reverse comparison has inverse block,
so their composition is the identity. Neither this
comparison nor its order selects the clock action.

\subsection*{Aggregate rank, completion and encoding}
\noindent Back to \hyperref[thm:bridges:aggregate:rank]{the rank theorem}
and \hyperref[thm:bridges:aggregate:field]{the field theorem}.
The earlier sum-space dimension seven and the
root-fibre orthogonality to both sum-space contrasts
are given by
\hyperref[der:clock:geometry:intersection]{Eq.~\ref*{der:clock:geometry:intersection}}
and \hyperref[eq:clock:partition:root-average]{Eq.~\ref*{eq:clock:partition:root-average}}.
The three-dimensional root sum space meets the
seven-dimensional sum space on the uniform line.
Taking the joint row space gives the new consequence
\begin{equation}
 \operatorname{rank}A_{\rm agg}=7+3-1=9.
 \label{der:bridges:aggregate:rank}
\end{equation}
Its integer entries give the same rank over
\(\mathbb Q\) and \(\mathbb R\).

Locally let \(H_{\rm agg}\) be the adjacent stack
\((A_{\rm agg}^{\mathsf T},(A_{\rm agg}U)^{\mathsf T})^{\mathsf T}\)
and \(C_{\rm agg}\) the square minor on its zero-based
rows \(0,1,2,3,4,5,6,8,9,15,16,17\), in this order.
The family rows are the indicators of
\([r]_4,\lfloor r/3\rfloor,[r]_3\), respectively,
in the established address chart.
Elimination, with first available nonzero pivot,
row swaps \((5,7),(7,8),(8,10)\), and subtraction
of pivot-row multiples without normalization, gives
\begin{equation}
 \begin{gathered}
 \text{pivots: }1,1,1,1,-1,1,1,-4,1,-1/2,-2,4,\\
 \det C_{\rm agg}=-16 .
 \end{gathered}
 \label{der:bridges:aggregate:minor}
\end{equation}
The last three selected rows are from the second
ordinary family. A basis matrix of the first kernel is
\begin{equation}
 K_{\rm agg}=
 \begin{pmatrix}
 -1&1&0\\1&0&1\\0&-1&-1\\1&0&0\\
 0&-1&0\\-1&1&0\\0&0&1\\-1&0&-1\\
 1&0&0\\0&-1&-1\\0&1&0\\0&0&1
 \end{pmatrix},\quad A_{\rm agg}K_{\rm agg}=0.
 \label{der:bridges:aggregate:kernel}
\end{equation}
The family sums vanish, and rows \(3,10,11\)
form the identity, so the three independent columns
exhaust that kernel by the rank just established.

A shift by three permutes each family, using the
existing address rule
\hyperref[der:clock:partition:tick]{Eq.~\ref*{der:clock:partition:tick}}
and the ordinary carry
\hyperref[der:clock:partition:carry]{Eq.~\ref*{der:clock:partition:carry}}.
The stacked rank depends only on the residue of \(k\)
modulo three. For the other two residues,
\begin{equation}
 \begin{aligned}
 (Q_{\rm ord}^{\mathsf T}UK_{\rm agg})_{0:2,*}
 &=\begin{pmatrix}0&1&2\\1&-2&-1\\-2&1&0\end{pmatrix},\\
 (Q_{\rm ord}^{\mathsf T}U^2K_{\rm agg})_{0:2,*}
 &=\begin{pmatrix}-1&2&1\\2&-1&0\\-1&0&1\end{pmatrix}.
 \end{aligned}
 \label{der:bridges:aggregate:phase}
\end{equation}
Here \(0:2\) is inclusive. Both determinants are \(-4\);
hence the kernel is removed. Each added scalar row
can raise rank by at most one, proving minimality.
For the first kernel column,
\begin{equation}
 A_{\rm agg}K_{\rm agg}[:,0]=0,\qquad
 A_{\rm agg}UK_{\rm agg}[:,0]
 =(0,0,0,0,0,1,-2,1,0,0,0)^{\mathsf T}.
 \label{der:bridges:aggregate:witness}
\end{equation}
The column notation selects column zero. Apply the
previously proved factorization criterion
\hyperref[der:bridges:common:fibre]{Eq.~\ref*{der:bridges:common:fibre}}:
one-tick descent fails, whereas the three-tick row
permutations give descent.

For the Smith factors, every omitted row of
\(H_{\rm agg}\) is an integer combination of
the rows of \(C_{\rm agg}\). Shifted diagonal and
root rows permute their original families; the fourth
row in either ordinary family is the total minus its
first three rows; the omitted root row is also the
total minus its first two. Thus
\begin{equation}
 \operatorname{rowspan}_{\mathbb Z} H_{\rm agg}
 =\operatorname{rowspan}_{\mathbb Z} C_{\rm agg}.
 \label{der:bridges:aggregate:lattice}
\end{equation}
The determinant magnitude is sixteen.
The minor of \(C_{\rm agg}\) on rows
\(0,1,2,3,4,5,6,7,9,10\) and columns \(0,\ldots,9\)
has determinant one by exact elimination.
The first ten Smith factors are therefore units.
The two columns \(v=(2,1,1)^{\times4}\) and
\(w=(3,0,1)^{\times4}\) are independent modulo two
and satisfy \(C_{\rm agg}v=C_{\rm agg}w=0\bmod4\).
Distinct combinations with coefficients modulo
four remain distinct: reduce modulo two and,
when both coefficients are even, divide by two
and reduce again. Thus the kernel modulo four
has at least sixteen elements. Its size is the
product of the gcds of the Smith factors with four.
Since the factors multiply to sixteen, the final
two must each be four. Hence
\begin{equation}
 \operatorname{SNF}_{\mathbb Z}(H_{\rm agg})
 =\operatorname{diag}(1^{[10]},4,4)
 \quad\text{(with ten additional zero rows)},\qquad
 \operatorname{rank}_{\mathbb F_2}H_{\rm agg}=10.
 \label{der:bridges:aggregate:smith}
\end{equation}
The row-lattice identity justifies using the square
minor for the rectangular stack. Neither nonunit
factor vanishes in odd prime characteristic.

Columns \(0,5\) have disjoint supports in every
row family at phases zero and one. Using coefficient
unit columns \(\epsilon_r\) gives
\begin{equation}
 \begin{aligned}
 |H_{\rm agg}(\epsilon_0+\epsilon_5)|
 &=|H_{\rm agg}(\epsilon_0-\epsilon_5)|,\\
 (H_{\rm agg}(\epsilon_0+\epsilon_5))^{\odot2}
 &=(H_{\rm agg}(\epsilon_0-\epsilon_5))^{\odot2},\\
 (A_{\rm agg}h,A_{\rm agg}Uh)&=(A_{\rm agg}h,-A_{\rm agg}h).
 \end{aligned}
 \label{der:bridges:aggregate:encoding}
\end{equation}
The first two operations are entrywise. The last
identity uses the earlier \(Uh=-h\); its first
component is nonzero because the initial diagonal
sum is three. The opposite column reverses the
ordered pair. These witnesses do not extend a
linear rank proof to arbitrary nonlinear encodings.

\subsection*{Reversal loss and four-letter tree census}
\noindent Back to \hyperref[thm:bridges:composition:rank]{the theorem}
and \hyperref[prop:bridges:composition:trees]{the proposition}.
Apply the existing unit and left-map definitions
(\hyperref[FR02_NEW_S010_C0001_E01]{Eq.~\ref*{FR02_NEW_S010_C0001_E01}})
to simple tensors and extend linearly:
\begin{equation}
 \widetilde\mu=\operatorname{ev}_{e_0}\mathcal P_{L,2},
 \qquad L_xL_y(e_0)=xy.
 \label{der:bridges:composition:unit}
\end{equation}
The two-factor span includes its lower degrees since
\(L_{e_0}=I\). Thus the previously established rank in
Figure~\ref{FR02_NEW_S012_F001}, with its proof at
\hyperref[der:algebra:s12:c0003:p02:proof]{the left-envelope derivation},
applies directly to this tensor map.

The ordered negative bilinear form from
\hyperref[FR02_NEW_S010_C0004_E02]{Eq.~\ref*{FR02_NEW_S010_C0004_E02}}
has separate arm and rim blocks, since the mixed products
vanish. Its arm block in the ordered arm basis is
\begin{equation}
 \begin{pmatrix}-1&-1&1\\1&-1&-1\\-1&1&-1\end{pmatrix},
 \qquad \det=-4.
 \label{der:bridges:composition:radical}
\end{equation}
Its rim block is the raw \(B_-\), of rank ten by
Theorem~\ref{thm:clock:26:lattice}.
Thus the ordered form has rank thirteen and a
two-dimensional left radical, not a right radical
substituted without proof.

Use the previously proved idempotent actions
\hyperref[FR02_NEW_S009_C0005_E01]{Eq.~\ref*{FR02_NEW_S009_C0005_E01}}
and \hyperref[FR02_NEW_S009_C0005_E02]{Eq.~\ref*{FR02_NEW_S009_C0005_E02}}.
They give \(L_{p_+}L_{p_-}=L_{p_-}L_{p_+}=0\) and
\(L_wL_{p_-}=0\) for \(w\in W_{15}\).
By the already established binary formula
\hyperref[FR02_NEW_S010_C0004_E03]{Eq.~\ref*{FR02_NEW_S010_C0004_E03}},
\(L_{p_-}L_w\) kills both anchor idempotents and maps
\(v\in W_{15}\) to \(\mathcal B_-(w,v)p_-\).
The new explicit kernel construction is
\begin{equation}
\begin{aligned}
 \ker\mathcal P_{L,2}\supseteq
 &\{e_0\otimes w-w\otimes e_0:w\in W_{15}\}\\
 &\oplus(W_{15}\otimes\mathbb Rp_-)
 \oplus(\mathbb Rp_-\otimes K_-^{\rm left})\\
 &\oplus\operatorname{span}(p_+\otimes p_-,p_-\otimes p_+).
\end{aligned}
 \label{der:bridges:composition:kernel}
\end{equation}
Independence follows by splitting both tensor slots
into \(\mathbb Rp_+,\mathbb Rp_-,W_{15}\).
The \(p_+\otimes W_{15}\) component first forces the
parameter of the first summand to vanish, since
\(e_0=p_++p_-\). All other summands then belong
to distinct blocks. Their dimensions \(15,15,2,2\)
sum to \(34\), so inclusion is equality.

Under reversal the first and last summands vanish,
as does the third since \(L_kL_{p_-}=0\).
On the second summand,
\begin{equation}
 \mathcal P_{L,2}\tau_2(w\otimes p_-)=L_{p_-}L_w,\qquad
 \ker(w\mapsto L_{p_-}L_w)=K_-^{\rm left}.
 \label{der:bridges:composition:reversal}
\end{equation}
Its rank is thirteen. Intersecting with the first
kernel leaves precisely the stated common direct
sum of dimension \(15+2+2+2=21\). The rank of the
joint map is \(289-21=268\).

For four ordered rim basis elements \(a,b,c,d\),
use the existing binary support and the signed
anchor action. Every nonzero inner pair is a signed
anchor basis element; it acts on a rim basis element
with its sign. Any zero inner pair kills its enclosing
tree. In the anchor plane both basis elements are
units. Put \(P=(ab\ne0_V)\land(cd\ne0_V)\) and
\(Q=(bc\ne0_V)\land(ad\ne0_V)\). Therefore
\begin{equation}
\begin{array}{c|ccccc}
\text{tree}&((ab)c)d&(a(bc))d&(ab)(cd)&a((bc)d)&a(b(cd))\\\hline
\text{nonzero}&P&Q&P&Q&P
\end{array}
 \label{der:bridges:trees:zero-pattern}
\end{equation}
Use the coefficient support matrix
\(\operatorname{Adj}_{\rm win}=I_R+
\sum_{d=1}^4(U^d+U^{-d})\).
This is the zero--one nonzero-product pattern, including
squares, not a signed multiplication matrix. Its rows
have nine ones, by
\hyperref[eq:clock:window:census]{Eq.~\ref*{eq:clock:window:census}}.
Each of \(P,Q\) holds for \(12^2\,9^2=11664\) tuples.
Their intersection consists of ordered closed
four-step walks, allowing repeated vertices.
Counting common admitted neighbors at each offset
gives the initial row of \(\operatorname{Adj}_{\rm win}^2\):
\((9,8,7,6,6,6,6,6,6,6,7,8)\). Hence
\begin{equation}
\begin{aligned}
 |P\cap Q|&=\operatorname{tr}(\operatorname{Adj}_{\rm win}^4)
 =12(9^2+2\cdot8^2+2\cdot7^2+7\cdot6^2)=6708,\\
 |P\triangle Q|&=2(11664-6708)=9912,\\
 |(P\cup Q)^c|&=20736-2\cdot11664+6708=4116.
\end{aligned}
 \label{der:bridges:trees:count}
\end{equation}
For example the same ordered basis labels have
\begin{equation}
 (((e_4e_4)e_5)e_9)=-e_{16},\qquad
 ((e_4(e_4e_5))e_9)=0_V .
 \label{der:bridges:trees:witness}
\end{equation}
Here \(e_4^2=-e_0\), \(e_5e_9=e_{16}\),
\(e_4e_5=e_0\), and \(e_4e_9=0_V\).
The forbidden last binary pair remains unchanged.

\subsection*{Compatible forms and neutral-line transport}
\noindent Back to \hyperref[thm:bridges:compatible:forms]{the theorem}
and \hyperref[prop:bridges:compatible:neutral]{the proposition}.
Orthogonality of \(U\) and symmetry of \(D\) make the
two form conditions equivalent to
\([H_{\rm met},U]=[H_{\rm met},D]=0\).
Then \(H_{\rm met}\) commutes with \(D_6^{\rm orb}=U^6DU^{-6}\).
Use the already established source-specific envelope
\hyperref[der:damping:envelope:block-algebra]{Eq.~\ref*{der:damping:envelope:block-algebra}}:
\begin{equation}
 H_{\rm met}\in\operatorname{Comm}
 (\mathbb RE\oplus\operatorname{End}_{\mathbb R}(\mathbf1^\perp)).
 \label{der:bridges:compatible:commutant}
\end{equation}
Here the commutant means the matrices commuting with all
members of the indicated algebra. Commutation with \(E\)
makes the form block diagonal. In an orthonormal basis of
the complement, its diagonal matrix units force that
block to be diagonal, and the off-diagonal units force
all its diagonal entries equal. The other block has
dimension one. Conversely \(U,D,D_j^w\) preserve both
blocks, since the responses are symmetric and kill
\(\mathbf1\). Therefore
\begin{equation}
 \{H_{\rm met}:[H_{\rm met},U]=[H_{\rm met},D]=0\}
 =\mathbb RE\oplus\mathbb R(I_R-E).
 \label{der:bridges:compatible:blocks}
\end{equation}
The two blocks have respective scalar values \(a,b\),
which give the stated positivity and channel compatibility.

The earlier scalar rigidity for fixed \(U,W_{\rm addr}\)
is \hyperref[der:lambda:rim:rigidity]{Eq.~\ref*{der:lambda:rim:rigidity}}.
In the present two-block form its restriction reads
\begin{equation}
 [aE+b(I_R-E),W_{\rm addr}]_{rs}
 =\frac{a-b}{12}(w_s-w_r),\qquad w_r=\lambda_{4+r}.
 \label{der:bridges:compatible:lambda}
\end{equation}
The weights are distinct. Since \(W_{\rm addr}\) is real
diagonal, its self-adjointness for the form requires \(a=b\).

The unit response is a Laurent polynomial of \(U\).
Thus \(3I_R+U+U^{-1}\) commutes with \(U,\Delta_{\rm win}\).
By orthogonality and Cauchy--Schwarz,
\begin{equation}
 x^{\mathsf T}(3I_R+U+U^{-1})x\ge\|x\|_{\rm coef}^2,\quad
 (3I_R+U+U^{-1})_{0,1}=1,\quad
 (3I_R+U+U^{-1})_{0,2}=0 .
 \label{der:bridges:compatible:unit}
\end{equation}
The off-diagonal entries of \(aE+b(I_R-E)\) are all equal;
the displayed form is outside the source-fixed family.

The retained-record kernel is the uniform line by
\hyperref[der:bridges:diagonal:kernel]{Eq.~\ref*{der:bridges:diagonal:kernel}}.
Its alternating row and the previously defined weights
(\hyperref[der:lambda:rim:weights]{Eq.~\ref*{der:lambda:rim:weights}})
give
\begin{equation}
 h^{\mathsf T}W_{\rm addr}\mathbf1
 =\sum_{r=0}^{11}(-1)^r\beta_\Lambda^{4+r}
 =(1-\beta_\Lambda)\sum_{k=0}^5\beta_\Lambda^{4+2k}<0 .
 \label{der:bridges:compatible:leak}
\end{equation}
Since \(\beta_\Lambda>1\), the factorization criterion
\hyperref[der:bridges:common:fibre]{Eq.~\ref*{der:bridges:common:fibre}}
excludes descent under this separate action.

\subsection*{Marginal information and weighted completion}
\noindent Back to \hyperref[thm:bridges:margins:slices]{the margin theorem}
and \hyperref[thm:bridges:margins:weighted]{the weighted theorem}.
The earlier root--diagonal intersection
\hyperref[eq:clock:partition:root-average]{Eq.~\ref*{eq:clock:partition:root-average}}
gives
\begin{equation}
 \operatorname{rank}A_{\rm marg}=4+3-1=6 .
 \label{der:bridges:margins:rank}
\end{equation}
Use the established residue chart \(r(u,t)=[4u+9t]_{12}\).
For \(u=1,2\), \(t=1,2,3\), the six columns
\begin{equation}
 \epsilon_{r(u,t)}-\epsilon_{r(u,0)}
 -\epsilon_{r(0,t)}+\epsilon_{r(0,0)}
 \label{der:bridges:margins:rectangles}
\end{equation}
have zero margins. On the six addresses with both indices
nonzero their entries form the identity. Thus they are
independent and span the six-dimensional kernel.

The root-fibre space is \(\mathcal S^{\rm clk}_+\) by
\hyperref[der:clock:root:fibre-mean]{Eq.~\ref*{der:clock:root:fibre-mean}}.
Use the diagonal intersections of dimensions \(1,1,2\)
from \hyperref[eq:clock:slices:diagonal]{Eq.~\ref*{eq:clock:slices:diagonal}}.
The joint row space therefore has restriction ranks
\begin{equation}
 (\operatorname{rank}(A_{\rm marg}P_{\mathcal S+}),
 \operatorname{rank}(A_{\rm marg}P_{\mathcal S-}),
 \operatorname{rank}(A_{\rm marg}P_{\rm osc}))=(3,1,2).
 \label{der:bridges:margins:slices}
\end{equation}
The last slice equals \(N_-\) by
\hyperref[eq:clock:slices:half]{Eq.~\ref*{eq:clock:slices:half}}.
The known residue update
\hyperref[der:clock:partition:tick]{Eq.~\ref*{der:clock:partition:tick}}
increments both labels. If \(\mathsf C_m\) denotes locally
the cyclic increment on \(m\) scalar slots, then
\begin{equation}
 A_{\rm marg}U=\operatorname{diag}(\mathsf C_4,\mathsf C_3)
 A_{\rm marg}.
 \label{der:bridges:margins:clock}
\end{equation}
This is descent, not injectivity.

The common nonzero total row is killed on the right
by the symmetric \(D\), since \(D\mathbf1=0\).
Consequently
\begin{equation}
 \operatorname{rank}(A_{\rm marg}D)\le5,\qquad
 \operatorname{rank}\begin{pmatrix}A_{\rm marg}\\A_{\rm marg}D\end{pmatrix}\le11.
 \label{der:bridges:margins:bound}
\end{equation}
Use the previously established degree-64 irreducible
polynomial \hyperref[der:lambda:grading:irreducibility]{Eq.~\ref*{der:lambda:grading:irreducibility}}
for \(g=\gamma_\Lambda\).
In row order \((A_{\rm marg},A_{\rm marg}D,A_{\rm marg}D^2)\),
select rows \(0,1,2,3,4,5,7,8,9,11,12\) and columns
\(0,\ldots,10\) for the first minor. Append row \(14\)
and column \(11\) for the second. At nonzero roots of
\(g^{64}-g^{32}-1\) the exact determinant residues are
\begin{equation}
 \begin{array}{c|rrr}
 p&101&131&181\\\hline
 g\bmod p&4&10&18\\
 11\text{-minor}\bmod p&10&86&175\\
 12\text{-minor}\bmod p&22&51&2
 \end{array}
 \label{der:bridges:margins:minor}
\end{equation}
For reproducibility construct the weighted matrix from
\hyperref[der:damping:weights:expansion]{Eq.~\ref*{der:damping:weights:expansion}}:
for \(r=0,\ldots,11\), \(d=1,\ldots,4\), take
\(t=[r+d]_{12}\), \(m=g^{8+r+t-32d}\), add \(m\) to
\((r,r),(t,t)\) and subtract \(m\) at \((r,t),(t,r)\).
Multiply the margin rows by this matrix and its square,
select the stated minors and eliminate modulo \(p\).
All Laurent denominators are powers of \(g\).
A zero determinant at the real algebraic root, after
clearing denominators, would be divisible by its monic
minimal polynomial, contradicting the displayed nonzero
residue. The analytic upper bounds therefore give
\begin{equation}
 \operatorname{rank}(A_{\rm marg}D)=5,\quad
 \operatorname{rank}\begin{pmatrix}A_{\rm marg}\\A_{\rm marg}D\end{pmatrix}=11,\quad
 \operatorname{rank}\begin{pmatrix}A_{\rm marg}\\A_{\rm marg}D\\A_{\rm marg}D^2\end{pmatrix}=12.
 \label{der:bridges:margins:weighted}
\end{equation}
The selected six extra rows attain the necessary rank increase.
The first increase excludes descent by
\hyperref[der:bridges:common:fibre]{Eq.~\ref*{der:bridges:common:fibre}}.

For the unit response, \(\Delta_{\rm win}\) is a Laurent
polynomial of \(U\). The established margin row-space
invariance thus implies
\begin{equation}
 \operatorname{rowspan}(A_{\rm marg}\Delta_{\rm win}^{\,k})
 \subseteq\operatorname{rowspan}(A_{\rm marg}),\quad k\ge0 .
 \label{der:bridges:margins:unit}
\end{equation}
Every corresponding stack retaining the initial margins
has rank six.

\subsection*{All invariant record kernels}
\noindent Back to \hyperref[thm:bridges:integrated:records]{the record theorem}
and \hyperref[thm:bridges:integrated:lambda]{the Lambda theorem}.
The earlier factorization criterion makes closure under
\(U,D\) equivalent to invariance of the kernel.
Their unital matrix algebra contains \(U^{-1}=U^{11}\)
and \(D_6^{\rm orb}\). The source-fixed envelope
\hyperref[der:damping:envelope:block-algebra]{Eq.~\ref*{der:damping:envelope:block-algebra}}
is consequently a subalgebra. Conversely \(U,D\)
preserve the uniform line and its complement. Thus
\begin{equation}
 \operatorname{Alg}_{\mathbb R}(I_R,U,D)
 =\mathbb RE\oplus\operatorname{End}_{\mathbb R}(\mathbf1^\perp).
 \label{der:bridges:integrated:algebra}
\end{equation}
The two complementary idempotent matrices \(E,I_R-E\)
belong to that algebra. For any invariant kernel \(K=\ker R_0\),
\begin{equation}
 K=(K\cap\mathbb R\mathbf1)\oplus(K\cap\mathbf1^\perp).
 \label{der:bridges:integrated:kernels}
\end{equation}
The first summand is zero or the full line. If the second
has a nonzero column, all endomorphisms on the complement
send it to every other column there. Thus the second is
zero or the entire complement. All four possibilities
are invariant under \(U,D,D_j^w\) by symmetry and the
uniform null line of each channel. The rank list follows.
If the total is retained, \(K\subseteq\mathbf1^\perp\).
A retained nonconstant row is nonzero on some vector there,
so
\begin{equation}
 K\subseteq\mathbf1^\perp,\qquad K\ne\mathbf1^\perp
 \quad\Longrightarrow\quad K=\{0\}.
 \label{der:bridges:integrated:retained}
\end{equation}
The existing rank-eleven completion supplies the other
nontrivial alternative.

For the separate selected ladder action, use the twelve
distinct weights \(w_r=\lambda_{4+r}\) of
\hyperref[der:lambda:rim:weights]{Eq.~\ref*{der:lambda:rim:weights}}.
Evaluating a polynomial at each diagonal eigenvalue,
then applying the original cyclic address operator, yields
\begin{equation}
 \prod_{k\ne s}\frac{W_{\rm addr}-w_k I_R}{w_s-w_k}
 =\epsilon_s\epsilon_s^{\mathsf T},\quad
 U^{[r-s]_{12}}\epsilon_s\epsilon_s^{\mathsf T}
 =\epsilon_r\epsilon_s^{\mathsf T}.
 \label{der:bridges:integrated:lambda-units}
\end{equation}
Here \(0\le k,r,s<12\). The denominators are nonzero.
The \(144\) matrix units span the full endomorphism
algebra. This finite polynomial interpolation acts on
the same coefficient carrier; it changes no raw product.
A subspace invariant under the full endomorphism
algebra is zero or the whole space. Indeed a nonzero
column can be sent to any prescribed column.
The earlier factorization criterion therefore gives
\begin{equation}
 R_0\text{ closed under }U,W_{\rm addr}
 \ \Longrightarrow\ \ker R_0=\{0\}\text{ or }R_{\rm addr}.
 \label{der:bridges:integrated:lambda-kernel}
\end{equation}
Both cases admit the induced operators; only the first
is a nonzero record.

\clearpage
\section{Algebraic Geometry Derivations}

\subsection*{Derivation of the signed quadratic pencil}
\label{der:geometry:pencil:proof}
For Theorem~\ref{thm:geometry:pencil}, use the established
ordered Laurent expressions
\hyperref[eq:clock:forms:spectra]{Eq.~\ref*{eq:clock:forms:spectra}},
where \(V_k=U^k+U^{-k}\) and \(D_{\rm alt}\) is the
address-parity sign operator. Taking symmetric parts and
using \(V_4=V_2^2-2I_R\) gives
\begin{equation}
\begin{aligned}
 \operatorname{Sym}(B_+)&=V_2^2+V_2-3I_R,\\
 \operatorname{Sym}(B_-)&=-I_R+D_{\rm alt}(V_2^2-V_2-2I_R).
\end{aligned}
 \label{der:geometry:pencil:polynomial}
\end{equation}
Indeed \(D_{\rm alt}U=-UD_{\rm alt}\); odd terms of
\(D_{\rm alt}V_k\) are skew and even terms symmetric.
Both symmetric forms are polynomials in the commuting
real symmetric operators \(D_{\rm alt},V_2\).

On either parity support \(U^2\) is a six-cycle.
By the Fourier decomposition in
Theorem~\ref{thm:clock:spectrum:fourier}, the sum of that
cycle and its inverse has values \(2\cos(2\pi j/6)\),
\(j=0,\ldots,5\). Thus
\begin{equation}
 \begin{array}{c|rrrr}
 \text{eigenvalue of }V_2&2&1&-1&-2\\\hline
 \text{multiplicity on each parity}&1&2&2&1
 \end{array}
 \label{der:geometry:pencil:parity}
\end{equation}
and orthogonal joint eigenspaces exist. Substitution yields
\begin{equation}
\begin{array}{c|c|rr|r}
 V_2&D_{\rm alt}&\operatorname{Sym}(B_+)&
 \operatorname{Sym}(B_-)&\text{mult.}\\ \hline
 2&+1,-1&3&-1&2\\
 1&+1&-1&-3&2\\
 1&-1&-1&1&2\\
 -1&+1,-1&-3&-1&4\\
 -2&+1&-1&3&1\\
 -2&-1&-1&-5&1
\end{array}
\label{der:geometry:pencil:blocks}
\end{equation}
For \(w=f+y\), \(f\in F_{\rm arm},y\in R_{\rm addr}\),
the mixed wall and previous signed square formula give
\begin{equation}
\begin{aligned}
 q^{\rm pen}_{s,t}(x)
 &=s a^2+t b^2-(s+t)\|f\|^2\\
 &\quad+y^{\mathsf T}
 (s\operatorname{Sym}(B_+)+t\operatorname{Sym}(B_-))y .
\end{aligned}
 \label{der:geometry:pencil:congruence}
\end{equation}
All coefficient blocks are independent. Counting their
signs gives the inertia and identifying zero blocks gives
the radical. Solving each distinct linear factor for zero
gives the stated slopes. At \(s=0\), only the first entry
vanishes if \(t\ne0\).
If \(s,t\) have opposite strict signs the anchor entries
supply both signs. Otherwise one nonzero anchor entry
and the arm coefficient have opposite strict signs:
\begin{equation}
 (s,t)\ne(0,0)\ \Longrightarrow\
 \min\{s,t,-s-t\}<0<\max\{s,t,-s-t\}.
 \label{der:geometry:pencil:indefinite}
\end{equation}
This proves the assertion even at degenerate parameters.

\subsection*{Derivation of the slice restriction spectra}
\label{der:geometry:slices:proof}
For Theorem~\ref{thm:geometry:slices}, the earlier
half-period decomposition and
\hyperref[der:geometry:pencil:blocks]{Eq.~\ref*{der:geometry:pencil:blocks}}
give
\begin{equation}
 \begin{array}{c|c|c}
 &V_2&\operatorname{Sym}(B_-)+I_R\\\hline
 N_+&2,-1&0\\
 N_-&1,-2&\text{eigenvalues }2,2,-2,-2,4,-4
 \end{array}
 \label{der:geometry:slices:half}
\end{equation}
where \(N_\pm=\ker(U^6\mp I_R)\).
On the two three-dimensional slices \(J_4=U^3=\pm I\),
the six-cycle Fourier indices of
Theorem~\ref{thm:clock:slices:cyclotomic} give
\(V_2\) eigenvalues \(2,-1,-1\) in each case.
The two polynomials of the preceding derivation therefore give
\begin{equation}
\begin{array}{c|cc}
 &\operatorname{Sym}(B_+)&\operatorname{Sym}(B_-)\\\hline
 \mathcal S_\pm^{\rm clk}&(3,-3,-3)&(-1,-1,-1)\\
 N_-&-I_{N_-}&(3,1,1,-3,-3,-5)
\end{array}
 \label{der:geometry:slices:three}
\end{equation}
The symmetric matrices commute with \(U^6\); on \(N_+\)
the negative matrix is scalar, and the positive one is
a polynomial in \(U^2+U^{-2}\). Hence each slice is invariant.
Since \(D_{\rm alt}J_4=-J_4D_{\rm alt}\)
and \(V_2J_4=J_4V_2\), we obtain
\begin{equation}
 (\operatorname{Sym}(B_-)+I_R)J_4
 =-J_4 D_{\rm alt}(V_2^2-V_2-2I_R).
 \label{der:geometry:slices:quarter}
\end{equation}
The right-hand factor is exactly
\(\operatorname{Sym}(B_-)+I_R\).
Orthogonality of \(J_4\) then gives, for any rim column \(y\),
\begin{equation}
 (J_4y)^{\mathsf T}(\operatorname{Sym}(B_-)+I_R)J_4y
 =-y^{\mathsf T}(\operatorname{Sym}(B_-)+I_R)y .
 \label{der:geometry:slices:cone}
\end{equation}
In particular zero is mapped to zero, and the nonzero
eigenspaces are exchanged in pairs.

For Proposition~\ref{prop:geometry:slices:clock},
symmetrize the already proved one-tick covariance
\hyperref[eq:clock:forms:affine]{Eq.~\ref*{eq:clock:forms:affine}}.
The exact difference of quadratic values is
\begin{equation}
 q^{\rm pen}_{s,t}(Uy)-q^{\rm pen}_{s,t}(y)
 =-2t\,y^{\mathsf T}(\operatorname{Sym}(B_-)+I_R)y .
 \label{der:geometry:slices:fixed}
\end{equation}
A nonzero eigenvalue on \(N_-\) forces \(t=0\)
if this difference vanishes for all \(y\).
It is identically zero on \(N_+\), and two successive
ticks cancel the change by the affine covariance.

The zero-locus condition is stronger than a failure of
fixed values at an arbitrary input. Use the full-square
witness derived in
\hyperref[der:geometry:nullity:fragile]{Eq.~\ref*{der:geometry:nullity:fragile}}:
\(z=e_5+e_7\) satisfies \(z^2=0_V\) and \((Uz)^2=-4p_-\).
Reading both signed coefficients gives
\begin{equation}
 q^{\rm pen}_{s,t}(z)=0,\qquad
 q^{\rm pen}_{s,t}(Uz)=s\cdot0+t(-4)=-4t .
 \label{der:geometry:slices:cone-witness}
\end{equation}
Any \(t\ne0\) has an actual point leaving its zero locus.
For \(t=0\) the fixed-value identity proves preservation.
This uses no division by a pencil determinant.

\subsection*{Derivation of persistent square-nullity}
\label{der:geometry:nullity:proof}
For Theorem~\ref{thm:geometry:nullity:phases}, the
earlier square formula and mixed wall give the full
square after any integer tick. Use
\hyperref[eq:clock:forms:affine]{Eq.~\ref*{eq:clock:forms:affine}}
to retain both anchor coefficients and the nonanchor term.
With the proof-local scalars
\(u=y^{\mathsf T}\operatorname{Sym}(B_+)y\),
\(v=y^{\mathsf T}\operatorname{Sym}(B_-)y\),
the result is
\begin{equation}
\begin{aligned}
 (U^kx)^2={}&(a^2-\|f\|^2+u)p_+
 +2a(f+U^ky)\\
 &+\begin{cases}
 (b^2-\|f\|^2+v)p_-,&k\ \mathrm{even},\\
 (b^2-\|f\|^2-v-2\|y\|^2)p_-,&k\ \mathrm{odd}.
 \end{cases}
\end{aligned}
\label{der:geometry:nullity:two-phases}
\end{equation}
If \(x^2=0_V\), independence of the three carriers gives
\(2a(f+y)=0_V\). When \(f+y=0_V\) the anchor square
has coefficients \(a^2,b^2\) and both must vanish.
Otherwise \(a=0\). In either case
\begin{equation}
 x^2=0_V\ \Longrightarrow\ a=0.
 \label{der:geometry:nullity:zero-a}
\end{equation}
The positive coefficient then requires \(u=\|f\|^2\).
The two negative coefficients vanish precisely when
\begin{equation}
\begin{aligned}
 (b^2-\|f\|^2+v)+(b^2-\|f\|^2-v-2\|y\|^2)&=0,\\
 (b^2-\|f\|^2+v)-(b^2-\|f\|^2-v-2\|y\|^2)&=0,\\
 b^2=\|f\|^2+\|y\|^2,\qquad v+\|y\|^2&=0 .
\end{aligned}
\label{der:geometry:nullity:sum-diff}
\end{equation}
Conversely these conditions cancel every component
in Eq.~\ref{der:geometry:nullity:two-phases} for every
integer \(k\). If \(b=0\) both coefficient norms vanish.
If \(y=0_V\) then \(u=0\) forces \(f=0_V\), followed by \(b=0\).
For the stated nonzero witness, direct ordered raw
evaluation and the negative arm square yield
\begin{equation}
\begin{gathered}
 (e_4+e_6+e_{10})^2=-e_0+2e_{16},\\
 \|y\|^2=3,\quad u=1,\quad v=-3,\quad
 \|e_1\|^2=1,\quad b^2=4 .
\end{gathered}
\label{der:geometry:nullity:stable-witness}
\end{equation}
All four conditions hold.
For Proposition~\ref{prop:geometry:nullity:fragile}, the
two ordered pair sums give
\begin{equation}
\begin{array}{c|c|c}
 y&y^2&(Uy)^2\\\hline
 e_4+e_6&-4p_-&0_V\\
 e_5+e_7&0_V&-4p_-
\end{array}
\label{der:geometry:nullity:fragile}
\end{equation}
Since \(p_-^2=p_-\) and \(p_-\) annihilates the nonanchor
carrier, adding \(2p_-\) to the first vector adds \(4p_-\)
to its square in both phases. The two-tick symmetry
established earlier repeats these two possibilities.

\subsection*{Derivation of cone fibres and conic sections}
\label{der:geometry:cone:proof}
For Theorem~\ref{thm:geometry:cone:fibre}, use
Eq.~\ref{eq:geometry:arm:cone}, the restriction of the
existing full-square formula. Independence of the
unit and arm carriers gives
\begin{equation}
 x^2=0_V\ \Longleftrightarrow\
 t^2=\|f\|^2,\quad tf=0_V\ \Longleftrightarrow\ x=0_V .
 \label{der:geometry:cone:scalar}
\end{equation}
For nonzero \(x\) on the scalar cone, \(t\ne0\) and
\(\|f\|=|t|\). With \(z=2tf\), we obtain
\begin{equation}
 \begin{aligned}
 \|z\|&=2t^2,\quad \varepsilon\in\{-1,1\},\\
 (t,f)&=\left(\varepsilon\sqrt{\|z\|/2},
 \frac{z}{2\varepsilon\sqrt{\|z\|/2}}\right).
 \end{aligned}
 \label{der:geometry:cone:fibre}
\end{equation}
Both solutions satisfy the scalar cone and the original
square equation, and no further \(t\) is possible.
The sign is necessary since opposite inputs have the
same square and are distinct.

For Proposition~\ref{prop:geometry:cone:conics},
substitution into the scalar square gives
\begin{equation}
 \begin{gathered}
 (c+\kappa z)^2-z^2-w^2=0\\
 \Longleftrightarrow\
 (1-\kappa^2)z^2+w^2-2c\kappa z-c^2=0.
 \end{gathered}
 \label{der:geometry:cone:section}
\end{equation}
If \(1-\kappa^2\ne0\), completing the square yields
\begin{equation}
 (1-\kappa^2)\left(z-\frac{c\kappa}{1-\kappa^2}\right)^2
 +w^2=\frac{c^2}{1-\kappa^2}.
 \label{der:geometry:cone:completion}
\end{equation}
For positive \(1-\kappa^2\) and \(c\ne0\) this is an
ellipse, circular precisely at \(\kappa=0\). For
negative \(1-\kappa^2\) and \(c\ne0\) it is a
nondegenerate hyperbola. The remaining cases follow from
\begin{equation}
 \begin{array}{ll}
 |\kappa|=1:&w^2=c^2+2c\kappa z,\\
 c=0:&w^2=(\kappa^2-1)z^2 .
 \end{array}
 \label{der:geometry:cone:degenerate}
\end{equation}
The first is parabolic for \(c\ne0\); the second
gives the three stated degenerate cases. No sign
constraint on \(t\) was used.

\subsection*{Complete derivations: the diagonal isometry and its obstructions}
\label{der:geometry:diagonal:proof}

\paragraph{Restricted forms and exact congruence.}
We prove \hyperref[thm:geometry:diagonal:isometry]{the form-isometry theorem}.
Use the restricted signed matrices already derived in
\hyperref[der:clock:forms:diag-matrices]{Eq.~\ref*{der:clock:forms:diag-matrices}}.
For the new congruence argument, denote their explicit values
in the normalized frame \(d_i/\sqrt3\) by
\begin{equation}
\begin{aligned}
 G_+^{\rm diag}&=\begin{pmatrix}1&0&2&0\\0&1&0&2\\2&0&1&0\\0&2&0&1\end{pmatrix},\\
 G_-^{\rm diag}&=\begin{pmatrix}1&0&-2&0\\0&-3&0&2\\-2&0&1&0\\0&2&0&-3\end{pmatrix}.
\end{aligned}
\label{der:geometry:diagonal:forms}
\end{equation}
The sum and difference eigenvectors give the frame
in Eq.~\ref{eq:geometry:diagonal:frame}. Its diagonal
negative-character form has the entries \(3,-1,-1,-5\).
Scaling its first and last coordinates yields
\begin{equation}
 \begin{aligned}
 &\operatorname{diag}(1/\sqrt3,1,1,1/\sqrt5)
 \operatorname{diag}(3,-1,-1,-5)\\
 &\qquad{}\cdot\operatorname{diag}(1/\sqrt3,1,1,1/\sqrt5)
 =\operatorname{diag}(1,-1,-1,-1).
 \end{aligned}
 \label{der:geometry:diagonal:congruence}
\end{equation}
The four image vectors are independent, giving a bijective
isometry for the single stated pair of forms.

\paragraph{Three independent obstructions.}
On the arm--anchor cone carrier the two signed forms
coincide. If an invertible comparison matrix \(T\)
preserved both, polarization would give
\begin{equation}
 T^{\mathsf T}(G_+^{\rm diag}-G_-^{\rm diag})T=0
 \ \Longrightarrow\ G_+^{\rm diag}=G_-^{\rm diag},
 \label{der:geometry:diagonal:two-forms}
\end{equation}
contrary to the explicit matrices.
The earlier cyclic transport of the sums gives
\begin{equation}
\begin{aligned}
 (Uv_0^{\rm diag},Uv_1^{\rm diag},Uv_2^{\rm diag},Uv_3^{\rm diag})
  =(v_3^{\rm diag},v_2^{\rm diag},v_1^{\rm diag},-v_0^{\rm diag}).
\end{aligned}
\label{der:geometry:diagonal:clock}
\end{equation}
The fixed space of \(U\) on \(V_D\) is one-dimensional,
whereas \(U\) fixes the entire arm--anchor carrier.
An invertible intertwiner would identify fixed spaces
of different dimensions.
The four-dimensional signature carrier is only a form carrier:
\(e_{16}^2=e_0\) lies outside it. The homomorphism has domain
\(C_{\rm anc}\oplus F_{\rm arm}\), closed by the anchor and arm laws.
Every product of two diagonal sum combinations is
commutative by the known table. Hence any product-preserving
linear injection \(A\) sending the arms into \(V_D\)
would give
\begin{equation}
\begin{aligned}
 2A(e_{16})&=A(e_1e_2-e_2e_1)\\
 &=A(e_1)A(e_2)-A(e_2)A(e_1)=0_V,
\end{aligned}
\label{der:geometry:diagonal:raw}
\end{equation}
contradicting injectivity.

\paragraph{One-tick nullity witness.}
We prove \hyperref[prop:geometry:diagonal:cone]{the nullity proposition}.
The exact clock action on the chosen frame yields
\begin{equation}
\begin{aligned}
 UT_{\rm geom}(e_{16}+e_3)&=
 v_3^{\rm diag}/\sqrt3-v_0^{\rm diag}/\sqrt5,\\
 q_-(UT_{\rm geom}(e_{16}+e_3))&=-5/3+3/5=-16/15 .
\end{aligned}
\label{der:geometry:diagonal:leak}
\end{equation}
The input is null by the isometry. Two-tick invariance
is the earlier signed-form covariance
\hyperref[eq:clock:forms:affine]{Eq.~\ref*{eq:clock:forms:affine}}.

\subsection*{Complete derivations: root-plane area and oriented volume}
\label{der:geometry:volume:proof}

\paragraph{Root Gram and oriented area.}
We prove \hyperref[prop:geometry:root:area]{the area proposition}.
Use the arm coefficient pairing from
Section~\ref{FR02_NEW_S016_C0004}. The two simple
differences satisfy
\begin{equation}
 \langle u,u\rangle=\langle v,v\rangle=2,\quad
 \langle u,v\rangle=-1,\quad
 \det\begin{pmatrix}2&-1\\-1&2\end{pmatrix}=3 .
 \label{der:geometry:root:gram}
\end{equation}
The raw arm products give \([u,v]=6e_{16}\);
bilinearity and antisymmetry yield
\begin{equation}
 [au+bv,cu+dv]e_{16}
 =(ad-bc)[u,v]e_{16}=6(ad-bc)e_0 .
 \label{der:geometry:root:comm}
\end{equation}
The last step uses \(e_{16}^2=e_0\).
The two-vector Gram determinant transforms by the square
of the coordinate determinant, hence
\begin{equation}
 \|f\|^2\|g\|^2-\langle f,g\rangle^2=3(ad-bc)^2 .
 \label{der:geometry:root:area}
\end{equation}
Half its nonnegative square root is the triangle area.
The anchor return retains the sign, unlike the Gram value.

\paragraph{Raw cyclic volume.}
We prove \hyperref[thm:geometry:arm:volume]{the volume theorem}.
The collective arm is the radical of the alternating
arm form, by Section~\ref{FR02_NEW_S016_C0004}.
The binary arm law therefore gives
\begin{equation}
\begin{aligned}
 fn_{\rm arm}&=-(\mathbf n^{\mathsf T}\mathbf f)e_0,\\
 [g,h]e_{16}&=2\bigl(\mathbf n^{\mathsf T}
       (\mathbf g\times\mathbf h)\bigr)e_0 .
\end{aligned}
\label{der:geometry:volume:axial}
\end{equation}
Substitute these binary outputs, retaining the parentheses
of the stated expression and using the unit law:
\begin{equation}
 \frac13\sum_{\rm cyc}(\mathbf n^{\mathsf T}\mathbf f)
 \bigl(\mathbf n^{\mathsf T}(\mathbf g\times\mathbf h)\bigr)e_0 .
 \label{der:geometry:volume:cyclic}
\end{equation}
The scalar is trilinear. Its value when \(g=f\) is
\begin{equation}
\begin{aligned}
 &(\mathbf n^{\mathsf T}\mathbf f)
 \mathbf n^{\mathsf T}(\mathbf f\times\mathbf h)
 +(\mathbf n^{\mathsf T}\mathbf f)
 \mathbf n^{\mathsf T}(\mathbf h\times\mathbf f)\\
 &\qquad{}+(\mathbf n^{\mathsf T}\mathbf h)
 \mathbf n^{\mathsf T}(\mathbf f\times\mathbf f)=0 .
\end{aligned}
\label{der:geometry:volume:alternating}
\end{equation}
Cyclic invariance gives zero when any two arguments
coincide. By trilinearity and polarization it is
alternating. Expand the arguments in the ordered arm
basis; only the six permutations of three distinct
indices survive. The value on that ordered basis is
\begin{equation}
 \frac13\sum_{\rm cyc}
 (\mathbf n^{\mathsf T}\mathbf f)
 \bigl(\mathbf n^{\mathsf T}(\mathbf g\times\mathbf h)\bigr)
 \bigg|_{(f,g,h)=(e_1,e_2,e_3)}=1 .
 \label{der:geometry:volume:basis}
\end{equation}
Each cyclic term is one. This normalizes the unique
alternating trilinear coefficient form to the determinant.
The simplex factor \(1/6\) is the ordinary Euclidean
volume of the unit coordinate simplex, not a new raw law.

\paragraph{Example: nonzero area with zero oriented volume.}
Use the ordered differences \(u=e_1-e_2\), \(v=e_2-e_3\)
as above. For real \(h,p,q\) local to this example, set
\(a=he_1+pu+qv\). By linearity and alternation in the first
column,
\begin{equation}
 \det[a,qu,pv]=hpq\,\det[e_1,u,v]=hpq,\qquad
 {\rm Area}(0,qu,pv)=\frac{\sqrt3}{2}|pq| .
 \label{der:geometry:volume:height}
\end{equation}
The coordinate determinant of \((e_1,u,v)\) is \(1\).
Consequently \(p,q\ne0\) and \(h=0\) give the claimed
separation of oriented volume and area.

\subsection*{Complete derivations: the four signed-lane geometries}
\label{der:geometry:lanes:proof}

\paragraph{Ordered reconstruction.}
We prove \hyperref[thm:geometry:lanes]{the signed-lane theorem}.
The admitted ordered pairs partition by \(c=[r+s]_4\).
The established reversal and one-tick law
\hyperref[eq:clock:channels:covariance]{Eq.~\ref*{eq:clock:channels:covariance}}
immediately gives transpose and shift covariance.
The positive character of each anchor label is one;
the negative character is one for \(c=0,1\) and minus one
for \(c=2,3\). The separate square contribution is minus
the identity for either character. Thus
\begin{equation}
 B_\pm=-I_R+A_0^{\rm lane}+A_1^{\rm lane}
                    \pm(A_2^{\rm lane}+A_3^{\rm lane}).
 \label{der:geometry:lanes:sum}
\end{equation}

\paragraph{Four diagonal carriers and their ordered frames.}
Use the earlier same-group support rule and the two explicit
ordered inter-group arrays of
\hyperref[FR02_NEW_S013_C0004_E01]{Eq.~\ref*{FR02_NEW_S013_C0004_E01}}
and
\hyperref[FR02_NEW_S013_C0005_E01]{Eq.~\ref*{FR02_NEW_S013_C0005_E01}}.
If the source slots are \(t+4a\bmod12\), use target slots
\(t+j+4b\bmod12\) in that order. Reducing \(t+j\) modulo
four without rotating the slot order would give a different
matrix. The nonzero blocks are
\begin{equation}
\begin{array}{c|c|c}
 j&c&\text{source-to-target block}\\\hline
 0&[2t]_4&\mathbf1_3\mathbf1_3^{\mathsf T}-I_3\\
 1&[2t+1]_4&M_{\rm diag}^-\\
 2&[2t+2]_4&M_{\rm diag}^+
\end{array}
\label{der:geometry:lanes:blocks}
\end{equation}
and the reverse blocks follow by the established transpose
sign. For a fixed even \(c\), two diagonal triples each have
a within-group block \(\mathbf1_3\mathbf1_3^{\mathsf T}-I_3\); the remaining two triples
are paired by the off-diagonal even array. Each within-group
block has eigenvalues \(2,-1,-1\).
The earlier Gram law in Theorem~\ref{FR02_NEW_S013_C0007}
gives singular values \(2,1,1\) of \(M_{\rm diag}^+\).
For a symmetric off-diagonal block, each singular pair
produces opposite eigenvalues, hence the combined spectrum
is
\begin{equation}
 \{2,-1,-1\}\sqcup\{2,-1,-1\}
       \sqcup\{2,-2,1,-1,1,-1\}.
 \label{der:geometry:lanes:even}
\end{equation}
This proves the stated inertia and invertibility.

For a fixed odd \(c\), the four groups form two disjoint
pairs. Each pair has block matrix
\(\left(\begin{smallmatrix}0&M_{\rm diag}^-\\
 -(M_{\rm diag}^-)^{\mathsf T}&0\end{smallmatrix}\right)\)
in its marked order. Its square, by the same earlier Gram
law on both sides, is
\begin{equation}
 -\operatorname{diag}(3I_3-\mathbf1_3\mathbf1_3^{\mathsf T},3I_3-\mathbf1_3\mathbf1_3^{\mathsf T}).
 \label{der:geometry:lanes:odd}
\end{equation}
Reassembling both pairs in the original marked carrier,
the four constant-line projectors are exactly the diagonal
average \(\Pi_3\). Consequently
\begin{equation}
 \|A_c^{\rm lane}x\|^2
   =3\|(I_R-\Pi_3)x\|^2\quad(c=1,3).
 \label{der:geometry:lanes:kernel}
\end{equation}
Its kernel is the four-dimensional diagonal sum carrier.
On its orthogonal complement the square identity gives
an inverse \(-A_c^{\rm lane}/3\), proving nondegeneracy of
the skew form there. The full symmetric part vanishes by
transpose antisymmetry. None of these calculations replaces
the original signed product by a positive Laplacian.

\subsection*{Complete derivations: signed intermediate weights}
\label{der:geometry:routes:proof}

\paragraph{Retain both bracketed return tables.}
We prove \hyperref[thm:geometry:routes:null]{the weight theorem}
using the two already established ordered tables
\ref{FR02_NEW_S013_T001} and \ref{FR02_NEW_S013_T002}.
No reassociation is used. At even source parity, for \(d=5\)
the two weighted sums are
\begin{equation}
\begin{aligned}
 \mathcal W_\rho&=(\rho_2+\rho_4-\rho_5)e_0+
                         (\rho_1+\rho_3-\rho_6)e_{16},\\
 \mathcal B_{{\rm GC1},\rho}
       &=(\rho_3-\rho_4+\rho_5)e_0+
                         (\rho_1-\rho_2-\rho_6)e_{16}.
\end{aligned}
\label{der:geometry:routes:five}
\end{equation}
At \(d=7\) the same ordered weighting of the corresponding
six columns yields
\begin{equation}
\begin{aligned}
 \mathcal W_\rho&=(\rho_1-\rho_4-\rho_6)e_0+
                         (\rho_2-\rho_3-\rho_5)e_{16},\\
 \mathcal B_{{\rm GC1},\rho}
       &=(\rho_5-\rho_4)e_0+
                         (\rho_1-\rho_2+\rho_3-\rho_6)e_{16}.
\end{aligned}
\label{der:geometry:routes:seven}
\end{equation}
At odd source parity the paired terms are unchanged and
each GC1 term exchanges \(e_0,e_{16}\). This leaves its
positive character unchanged and negates its negative
character. With the proof-local scalar
\(b=\sum_{i=1}^6(-1)^{i-1}\rho_i\), the preceding identities
therefore give
\begin{equation}
\begin{array}{c|cc}
 d&\chi_-(\mathcal W_\rho)&
       \chi_+(\mathcal B_{{\rm GC1},\rho})\\\hline
 5&-b&b\\
 7&b&b
\end{array}
\label{der:geometry:routes:condition}
\end{equation}
for both parities. A vector in the anchor belongs to
\(\mathbb Rp_\pm\) exactly when the complementary
character is zero. Since the coefficient row defining \(b\)
is nonzero, its zero space in the six weight coordinates
has dimension five.

\paragraph{Nonzero and zero conditions.}
Under \(b=0\), the first line amplitude in the forward
window is twice the \(e_0\) coefficient in
Eq.~\ref{der:geometry:routes:five}; the second is twice
its even-parity \(e_0\) coefficient, with the parity sign
restored. The relevant sum of coefficients and the reverse
zero condition are
\begin{equation}
\begin{gathered}
 (\rho_2+\rho_4-\rho_5)+(\rho_3-\rho_4+\rho_5)
 =\rho_2+\rho_3>0\quad(\rho_i>0),\\
 d=7,\ b=0:\quad
 \mathcal B_{{\rm GC1},\rho}=0_V
 \ \Longleftrightarrow\ \rho_4=\rho_5 .
\end{gathered}
\label{der:geometry:routes:nonzero}
\end{equation}
This proves the non-simultaneous vanishing and the extra
condition without asserting the sign of either individual
amplitude. The unequal-weight counterexample has \(b=1\).

\paragraph{The antipodal stratum.}
For \(d=6\) the six paired outputs are \(e_{16}\).
At even parity the GC1 table instead yields
\begin{equation}
 \mathcal W_\rho=\Bigl(\sum_{i=1}^6\rho_i\Bigr)e_{16},
 \quad
 \mathcal B_{{\rm GC1},\rho}
   =(\rho_1-\rho_2+\rho_6)e_0+
      (\rho_3+\rho_4-\rho_5)e_{16}.
 \label{der:geometry:routes:six}
\end{equation}
The odd parity exchanges the two GC1 coefficients.
The positive line requires their equality in either
case. The anchor norm of the paired result is
\(-(\sum_i\rho_i)^2<0\) for positive weights. Thus no
choice of strictly positive shared weights makes that
paired antipodal result anchor-null.

\paragraph{Both anchor-null loci, without prescribing the lines.}
For \hyperref[prop:geometry:routes:all-null]{the proposition},
use the already obtained complementary characters
in Eq.~\ref{der:geometry:routes:condition}, with the
same local alternating weight sum \(b\).
The anchor norm factors as the product of the two characters.
Consequently, for either directed fifth window,
\begin{equation}
 \begin{gathered}
 q_{\rm anc}(\mathcal W_\rho)
   =\begin{cases}-b\\ b\end{cases}\chi_+(\mathcal W_\rho)
       \quad(d=5,7\text{ respectively}),\\
 q_{\rm anc}(\mathcal B_{{\rm GC1},\rho})
       =b\,\chi_-(\mathcal B_{{\rm GC1},\rho}),\\
 \text{both norms vanish}\quad\Longleftrightarrow\quad
 b=0\ \text{or}\
 \chi_+(\mathcal W_\rho)=\chi_-(\mathcal B_{{\rm GC1},\rho})=0 .
 \end{gathered}
 \label{der:geometry:routes:all-null}
\end{equation}
The odd source parity negates only the latter negative
character. At the even source parity, adding and
subtracting the two remaining characters from
Eqs.~\ref{der:geometry:routes:five} and
\ref{der:geometry:routes:seven} gives
\begin{equation}
\begin{array}{c|l}
d=5&
 \chi_+(\mathcal W_\rho)+\chi_-(\mathcal B_{{\rm GC1},\rho})
 =2(\rho_2+\rho_3)\\
d=7&
 \chi_+(\mathcal W_\rho)+\chi_-(\mathcal B_{{\rm GC1},\rho})
 =2(\rho_2-\rho_3-\rho_4)\\
&
 \chi_+(\mathcal W_\rho)-\chi_-(\mathcal B_{{\rm GC1},\rho})
 =2(\rho_1-\rho_5-\rho_6)
\end{array}
\label{der:geometry:routes:swapped}
\end{equation}
For positive weights the first row is strictly positive,
excluding a second branch at \(d=5\).
The two remaining rows give exactly the two stated
linear equations at \(d=7\), with no further restriction
for nullity. Their implication also holds at odd parity
because the vanishing of a character is unchanged by
negating it. If \(b\ne0\), the other characters in
Eq.~\ref{der:geometry:routes:condition} ensure that
neither return is zero, and the two lines are exchanged.
The explicit positive witness has \(b=2\); direct
substitution in the already derived \(d=7\) table gives
\begin{equation}
 (\rho_i)=(3,2,1,1,2,1),\qquad
 \mathcal W_\rho=e_0-e_{16},\qquad
 \mathcal B_{{\rm GC1},\rho}=e_0+e_{16}.
 \label{der:geometry:routes:swap-witness}
\end{equation}
The latter is unchanged by the odd-parity exchange.
This proves the distinction between anchor-nullity
and preservation of the particular named null lines.

\subsection*{Complete derivations: moment recovery and ordered selection}
\label{der:geometry:moments:proof}

\paragraph{Eight spectral squared norms.}
We prove \hyperref[thm:geometry:moments]{the moment theorem}.
The commuting real symmetric operators \(V_2\) and the parity
projectors have the joint block dimensions already determined
in Theorem~\ref{thm:geometry:pencil}.
For proof-local polynomial
\(\ell_\xi(z)=\prod_{\eta\ne\xi}(z-\eta)/(\xi-\eta)\),
where \(\eta,\xi\) range over \(\{-2,-1,1,2\}\), the spectral
resolution gives
\begin{equation}
 \ell_\xi(V_2)\ell_\eta(V_2)=\delta_{\xi\eta}\ell_\xi(V_2),
 \quad \sum_\xi\ell_\xi(V_2)=I_R,\quad
 \nu_{\mathsf P,\xi}^{\rm geom}(x)=
 \|\mathsf P\ell_\xi(V_2)x\|^2 .
 \label{der:geometry:moments:projectors}
\end{equation}
Each product projector is orthogonal. Substitution into
the moment expression therefore yields
\begin{equation}
 m_{\mathsf P,j}^{\rm geom}(x)=
 \sum_{\xi\in\{-2,-1,1,2\}}\xi^j
              \nu_{\mathsf P,\xi}^{\rm geom}(x).
 \label{der:geometry:moments:decomposition}
\end{equation}
The inverse follows from the coefficients of the Lagrange
polynomials, or from the inverse Vandermonde array:
\begin{equation}
 \begin{gathered}
 \det(\xi^j)_{j,\xi}=
 \prod_{\xi<\eta}(\eta-\xi)=1\cdot3\cdot4\cdot2\cdot3\cdot1=72,\\
 \ell_\xi(z)=\sum_{j=0}^3 b_{\xi j}z^j,\qquad
 \nu_{\mathsf P,\xi}^{\rm geom}
     =\sum_{j=0}^3 b_{\xi j}m_{\mathsf P,j}^{\rm geom}.
 \end{gathered}
 \label{der:geometry:moments:inverse}
\end{equation}
The coefficients \(b_{\xi j}\) are local scalars defined
by the displayed polynomial. The pencil matrices act as
scalars on the joint projectors, so their quadratic
values are the corresponding linear combinations of
these eight numbers. The dot products themselves can be
computed by polarizing the previous raw norm identity;
this uses no replacement of the bilinear product.

\paragraph{The additional slice contrast.}
We prove \hyperref[prop:geometry:moments:slices]{the slice proposition}.
On \(N_+\), \(V_2\) has values \(2,-1\); on \(N_-\), it
has values \(1,-2\), as in
\hyperref[der:geometry:slices:half]{Eq.~\ref*{der:geometry:slices:half}}.
Hence
\begin{equation}
 \begin{aligned}
 \|P_{N_+}x\|^2&=\sum_{\mathsf P}
       (\nu_{\mathsf P,2}^{\rm geom}+\nu_{\mathsf P,-1}^{\rm geom}),\\
 \|P_{N_-}x\|^2&=\sum_{\mathsf P}
       (\nu_{\mathsf P,1}^{\rm geom}+\nu_{\mathsf P,-2}^{\rm geom}).
 \end{aligned}
 \label{der:geometry:moments:half}
\end{equation}
The symmetric part of \(J_4\) is the difference of its
two real-eigenvalue projectors; it vanishes on its
oscillating slice. Since \(\mathcal S_{\rm osc}^{\rm clk}=N_-\),
\begin{equation}
 \begin{aligned}
 \|P_{\mathcal S+}x\|^2&=(\|P_{N_+}x\|^2+m^{\rm slice}(x))/2,\\
 \|P_{\mathcal S-}x\|^2&=(\|P_{N_+}x\|^2-m^{\rm slice}(x))/2,\\
 \|P_{\rm osc}x\|^2&=\|P_{N_-}x\|^2 .
 \end{aligned}
 \label{der:geometry:moments:slices}
\end{equation}
For the two stated inputs \(x,y\), \(y=D_{\rm alt}x\).
The alternating sign commutes with \(V_2\) and both
parity projectors, and is orthogonal. Thus
\begin{equation}
 m_{\mathsf P,j}^{\rm geom}(x)=m_{\mathsf P,j}^{\rm geom}(y),
 \quad J_4x=x,\quad J_4y=-y,\quad
 m^{\rm slice}(x)=4,\quad m^{\rm slice}(y)=-4.
 \label{der:geometry:moments:collision}
\end{equation}
This establishes the missing scalar for the declared
record, not a universal minimum for all conceivable
quadratic readers.

\paragraph{Do not replace a retained row by a redundant row.}
Use the already established
\hyperref[der:bridges:diagonal:minor]{completion minor
(Eq.~\ref*{der:bridges:diagonal:minor})}
and the kernel of \(-K_{\rm pd}\) in
\hyperref[der:bridges:diagonal:kernel]{Eq.~\ref*{der:bridges:diagonal:kernel}}.
The first ten rows, in their original order, span the
annihilator of \(\mathbf1,h\); appending \(h^{\mathsf T}\)
or \(\mathbf1^{\mathsf T}\) raises rank by one. Writing
the three arrays explicitly and applying them to \(h\)
gives
\begin{equation}
\begin{array}{c|c|c}
 \text{array}&\text{rank}&\text{image of }h\\\hline
 \begin{bmatrix}(-K_{\rm pd})_{0:9,*}\\h^{\mathsf T}\end{bmatrix}
   &11&(0,\ldots,0,12)^{\mathsf T}\\[1mm]
 (-K_{\rm pd})_{0:10,*}&10&0\\[1mm]
 \begin{bmatrix}(-K_{\rm pd})_{0:9,*}\\\mathbf1^{\mathsf T}\end{bmatrix}
   &11&0
\end{array}
\label{der:geometry:moments:selection}
\end{equation}
where the row ranges are zero-based and inclusive.
All three have eleven rows and twelve columns. The last
two fail the required descent because the already proved
source-fixed witness
\hyperref[der:bridges:common:source-gap]{Eq.~\ref*{der:bridges:common:source-gap}}
has \(\Delta_{\rm MSD}h\) outside \(\operatorname{span}(\mathbf1,h)\).
The first ten rows detect that defect. This argument
uses the preceding closure result, rather than duplicating
its full proof.

\subsection*{Complete derivations: the fixed-cone obstruction for Lambda}
\label{der:geometry:lambda:proof}

\paragraph{Two exact witnesses for the full parameter family.}
We prove \hyperref[thm:geometry:lambda:cone]{the cone theorem}.
At \(x=e_4+e_8\), the two negative basis squares and
the symmetric admitted distance-four pair yield
\begin{equation}
 x^2=0_V,\qquad
 (W_{\rm addr}x)^2=-(w_0-w_4)^2e_0 .
 \label{der:geometry:lambda:pair}
\end{equation}
Both signed characters coincide on a multiple of \(e_0\).
This settles all parameters except \(s+t=0\).

When \(s+t=0\), \(q^{\rm pen}_{s,t}(x)=2s[x^2]_{16}\).
Take \(x=e_4+e_6-e_{14}\). The pairs with first
basis vector \(e_4\) have symmetric return \(e_{16}\),
while \(e_6,e_{14}\) have symmetric return \(e_0\).
The opposite signs cancel the \(e_{16}\) coefficient
before weighting. After weighting, the exact difference is
\begin{equation}
 [x^2]_{16}=0,\qquad
 [(W_{\rm addr}x)^2]_{16}
   =2w_0(w_2-w_{10}).
 \label{der:geometry:lambda:difference}
\end{equation}
These are all contributing \(e_{16}\) terms; the negative
basis squares remain in the unit coordinate.
The already established strict monotone ladder implies
\begin{equation}
 0<w_0<w_4,\qquad 0<w_2<w_{10},\qquad
 s+t=0,\ (s,t)\ne(0,0)\ \Longrightarrow\ s\ne0.
 \label{der:geometry:lambda:nonzero}
\end{equation}
Both parameter cases therefore have an explicit nonzero
quadratic output. No division by a pencil determinant was
needed, so the proof includes every degenerate member.

\paragraph{Simultaneous transport.}
For \hyperref[prop:geometry:lambda:frame]{the moving-frame proposition},
use the invertible ladder and earlier transported successor
\(\widehat U_\Lambda=W_{\rm addr}UW_{\rm addr}^{-1}\).
Writing \(W=W_{\rm addr}\) for this calculation only,
the direct matrix identities are
\begin{equation}
\begin{aligned}
 (Wx)^{\mathsf T}(W^{-\mathsf T}H_{\rm met}W^{-1})(Wx)&=x^{\mathsf T}H_{\rm met}x,\\
 \widehat U_\Lambda^{\mathsf T}(W^{-\mathsf T}H_{\rm met}W^{-1})
 \widehat U_\Lambda-W^{-\mathsf T}H_{\rm met}W^{-1}
 &=W^{-\mathsf T}(U^{\mathsf T}H_{\rm met}U-H_{\rm met})W^{-1}.
\end{aligned}
\label{der:geometry:lambda:frame}
\end{equation}
This is ordinary congruence transport, consistent with
the earlier transported coefficient metric. Invertibility
of \(W\) makes the transformed preservation condition
equivalent to the original one. It is not preservation
under acting on \(x\) while keeping \(H_{\rm met}\) fixed.

\subsection*{Complete derivations: two exact tangent witnesses}
\label{der:geometry:damping:proof}
Back to \hyperref[thm:geometry:damping:cone]{the cone theorem}.
Use the symmetric rim parts of the existing \(B_\pm\)
and the full-square formula. For the two specified
same-parity pairs the two negative squares sum to
\(-2e_0\), and the two ordered mixed products each
return \(e_0\). Thus \(x^2=y^2=0_V\).
Differentiating the chosen comparison at zero gives
\begin{equation}
 \left.\frac{d}{du}q^{\rm pen}_{s,t}(S_D(u)z)\right|_{0}
 =-2z^{\mathsf T}
 \bigl(s\operatorname{Sym}(B_+)+t\operatorname{Sym}(B_-)\bigr)Dz .
 \label{der:geometry:damping:tangent}
\end{equation}
The column \(Dz\) is computed using the original coefficient
basis, not the rank-eleven record with an arbitrary slot
selection. Insert each edge contribution
\(\gamma_\Lambda^{8+r+[r+d]_{12}-32d}
(\epsilon_{[r+d]_{12}}-\epsilon_r)
(\epsilon_{[r+d]_{12}}-\epsilon_r)^{\mathsf T}z\)
from \hyperref[der:damping:weights:expansion]{Eq.~\ref*{der:damping:weights:expansion}}.
For brevity set \(g=\gamma_\Lambda\) and use the four
proof-local positive scalars
\[
 a=g^{-46}+g^{-50}+g^{-54},\qquad
 b=g^{-108}+g^{-112},\qquad
 c=g^{-44}+g^{-48}+g^{-106}+g^{-110}+g^{-114},
 \qquad d_*=g^{-110}.
\]
The exact resulting row evaluations are
\begin{equation}
 \begin{pmatrix}
 x^{\mathsf T}\operatorname{Sym}(B_+)Dx&
 x^{\mathsf T}\operatorname{Sym}(B_-)Dx\\
 y^{\mathsf T}\operatorname{Sym}(B_+)Dy&
 y^{\mathsf T}\operatorname{Sym}(B_-)Dy
 \end{pmatrix}
 =
 \begin{pmatrix}
 -2(a+b)&2(a-b)\\
 -2c&2d_*
 \end{pmatrix}.
 \label{der:geometry:damping:rows}
\end{equation}
For explicit reproduction of the contraction, each entry
is the sum over \(r,d\) of the product of two differences:
\(g^{8+r+[r+d]_{12}-32d}
(z_{[r+d]_{12}}-z_r)
((\operatorname{Sym}(B_\pm)z)_{[r+d]_{12}}-
(\operatorname{Sym}(B_\pm)z)_r)\).
Only the nonzero terms survive in the displayed four
Laurent sums. This retains all \(48\) source edges.

Every power in \(a\) exceeds every power in \(b\) when
\(g>1\), so \(a/3>b/2\).
The other ratio satisfies
\begin{equation}
 \frac{a-b}{a+b}>\frac15,\qquad
 \frac{c}{d_*}=g^{66}+g^{62}+g^4+1+g^{-4}>5
 \quad(g>1).
 \label{der:geometry:damping:ratios}
\end{equation}
For the latter inequality use \(g^4+g^{-4}\geq2\)
and \(g^{66},g^{62}>1\).
The determinant is therefore strictly positive:
\begin{equation}
 4\big((a-b)c-(a+b)d_*\big)
 =4(a+b)c\left(\frac{a-b}{a+b}-\frac{d_*}{c}\right)>0 .
 \label{der:geometry:damping:det}
\end{equation}
If both derivatives vanished, this invertible matrix
would annihilate \((s,t)^{\mathsf T}\).
A differentiable scalar function vanishing at zero
with nonzero derivative there is nonzero on a sufficiently
small punctured positive interval. This proves the stated
fixed-cone failure. At \(g=1\) the four sums are
\(3,2,5,1\), respectively, and the determinant is zero.

\paragraph{Persistent full square-nullity.}
For \hyperref[prop:geometry:damping:persistent]{the proposition},
apply the already derived persistent criterion
\hyperref[eq:geometry:nullity:criteria]{Eq.~\ref*{eq:geometry:nullity:criteria}}
to the state whose rim component is \(S_D(u)y\) and
whose anchor and arm components are fixed.
In particular \(a=0\) and the last condition requires
\begin{equation}
 b^2-\|f\|^2=\|S_D(u)y\|^2,\qquad
 0=\left.\frac{d}{du}\|S_D(u)y\|^2\right|_0
   =-2y^{\mathsf T}Dy .
 \label{der:geometry:damping:persistent-norm}
\end{equation}
The positive response has the exact kernel
\(\mathbb R\mathbf1\) by
Theorem~\ref{thm:damping:multiscale:source}; hence the
last equation forces \(y\) to be uniform. On the uniform
line \(U^2+U^{-2}=2I\), so the previous polynomial
forms in Eq.~\ref{der:geometry:pencil:polynomial} give
\begin{equation}
 \operatorname{Sym}(B_+)y=3y,\qquad
 (\operatorname{Sym}(B_-)+I_R)y=0,\qquad
 Dy=0 .
 \label{der:geometry:damping:persistent-uniform}
\end{equation}
Substitution in the prior persistent criterion gives
exactly Eq.~\ref{eq:geometry:damping:persistent}.
Conversely, these equalities satisfy all four prior
conditions; \(S_D(u)y=y\) and \(Uy=y\).
This includes zero. A nonzero example is
\(4\sqrt3\,p_-+6e_1+\sum_{r=0}^{11}e_{4+r}\).

For the separate ladder action, apply the same criterion
to both original and weighted vectors.
The fixed anchor and arm components would require
\begin{equation}
 0=\|W_{\rm addr}y\|^2-\|y\|^2
   =\sum_{r=0}^{11}(w_r^2-1)y_r^2 .
 \label{der:geometry:damping:persistent-lambda}
\end{equation}
Every \(w_r=\beta_\Lambda^{4+r}\) is strictly greater
than one. Thus \(y=0_V\), and the original persistent
criterion forces \(f=0_V\) and \(b=a=0\). This proves
the exclusion without claiming that the same result
holds for simultaneous transport of the form.

\subsection*{Complete derivations: fixed cone and fixed value classifications}
\label{der:geometry:fixed:proof}
Back to \hyperref[thm:geometry:fixed:cones]{the cone theorem}.
First prove the needed real quadratic fact. By congruence
write a nondegenerate indefinite form in normalized
positive and negative coordinate bases \(u_i,v_j\).
If a symmetric form \(K\) vanishes on its zero cone, then
\(K(u_i\pm v_j,u_i\pm v_j)=0\).
Adding and subtracting yields zero mixed coefficients
and one common positive diagonal value with its
negative on the negative block. Evaluating on
\(3u_i+4u_k+5v_j\) and on
\(5u_i+3v_j+4v_l\), where the two same-sign indices
are distinct, forces the remaining off-diagonal
coefficients to vanish. Thus
\begin{equation}
 q_H(x)=0\Longrightarrow q_K(x)=0
 \quad\Longrightarrow\quad K=cH
 \label{der:geometry:fixed:rigidity}
\end{equation}
for real \(c\), where \(H\) is nondegenerate indefinite
and \(K\) symmetric. The argument works also with only
one index of either sign by omitting the corresponding
same-sign tests. It does not assume the two forms share
their entire zero loci in advance.

Apply this fact to the pullbacks of \(H=H_{\rm met}\).
The clock is invertible and \(U^{12}=I_R\);
hence the scale in \(U^{\mathsf T}HU=\eta H\)
has \(\eta^{12}=1\), so \(\eta=\pm1\).
Similarly \(S_D(u)^{\mathsf T}HS_D(u)=c(u)H\).
Evaluate at any fixed \(x\) with \(q_H(x)\ne0\) to
see that \(c(u)\) is differentiable at zero.
Differentiating and putting \(\kappa=-c'(0)\) yields
\begin{equation}
 U^{\mathsf T}HU=\eta H,\quad \eta\in\{1,-1\},
 \qquad DH+HD=\kappa H .
 \label{der:geometry:fixed:scale}
\end{equation}
Since \(U\mathbf1=\mathbf1\) and \(D\mathbf1=0\),
these equations imply
\begin{equation}
 UH\mathbf1=\eta H\mathbf1,\qquad
 DH\mathbf1=\kappa H\mathbf1 .
 \label{der:geometry:fixed:lines}
\end{equation}
Nondegeneracy guarantees \(H\mathbf1\ne0\).
The two real clock eigenlines at \(+1,-1\) are exactly
\(\mathbb R\mathbf1,\mathbb Rh\), respectively.
For \(\eta=1\) the response annihilates \(H\mathbf1\),
so \(\kappa=0\). In an orthonormal eigenbasis of
the positive semidefinite \(D\), whose eigenvalues
are denoted locally by \(\delta_i\), this forces
\((\delta_i+\delta_j)H_{ij}=0\).
Only the uniform-uniform entry can remain, which
contradicts nondegeneracy.
For \(\eta=-1\) it would be necessary that \(Dh\) be a
scalar multiple of \(h\). The source-fixed witness
\hyperref[der:bridges:common:source-gap]{Eq.~\ref*{der:bridges:common:source-gap}}
already proves that two even addresses of \(Dh\) have
different values, whereas the corresponding entries of
\(h\) coincide. In summary,
\begin{equation}
 \begin{array}{ll}
 \eta=1:&\kappa=0,\quad \operatorname{rank}H\leq1,\\
 \eta=-1:&Dh\notin\mathbb Rh .
 \end{array}
 \label{der:geometry:fixed:contradiction}
\end{equation}
Both cases contradict the necessary conditions.

For \hyperref[prop:geometry:fixed:values]{the fixed-value proposition},
differentiate the exact value identity to obtain \(DH+HD=0\).
Conversely this equation yields a constant pullback by
differentiation at every \(u\). In the same eigenbasis,
\begin{equation}
 DH+HD=0\quad\Longleftrightarrow\quad
 (\delta_i+\delta_j)H_{ij}=0\ \forall i,j
 \quad\Longleftrightarrow\quad H=aE .
 \label{der:geometry:fixed:values}
\end{equation}
The simple zero eigenvalue of \(D\) is the previous
neutrality theorem \ref{thm:damping:multiscale:source}.
The uniform projector commutes with and is fixed by the
orthogonal clock, so the additional clock equality follows.

\subsection*{Complete derivations: the algebraic space-form tensor}
\label{der:geometry:curvature:proof}
Back to \hyperref[thm:geometry:curvature:algebraic]{the theorem}.
Products of two elements of \(W_{15}\) lie in the anchor.
The anchor acts on \(W_{15}\) through \(\chi_+\),
by the existing anchor action and mixed wall.
The two bracketings therefore give
\begin{equation}
 \operatorname{As}_\mu(u,v,w)
 =\chi_+(uv)w-\chi_+(vw)u .
 \label{der:geometry:curvature:assoc}
\end{equation}
All arguments in this formula belong to \(W_{15}\);
the statement does not hold with arbitrary anchor inputs.
Taking the specified difference of the two bracketed
associators and using
\(2\mathcal S_+(u,w)=\chi_+(uw)+\chi_+(wu)\) yields
\begin{equation}
 \begin{aligned}
 &\operatorname{As}_\mu(u,w,v)-\operatorname{As}_\mu(v,w,u)\\
 &=(\chi_+(uw)+\chi_+(wu))v
   -(\chi_+(wv)+\chi_+(vw))u\\
 &=2\mathcal S_+(u,w)v-2\mathcal S_+(v,w)u .
 \end{aligned}
 \label{der:geometry:curvature:slots}
\end{equation}
The factor \(-1/2\) yields Eq.~\ref{eq:geometry:curvature:alternating}.
\begin{equation}
 \mathscr R_{\rm alg}(u,v,w,z)
 =\mathcal S_+(v,w)\mathcal S_+(u,z)-\mathcal S_+(u,w)\mathcal S_+(v,z) .
 \label{der:geometry:curvature:tensor}
\end{equation}
Symmetry of \(\mathcal S_+\) gives negation under each within-pair
exchange and equality under pair interchange. Also
\begin{equation}
 \begin{aligned}
 &R_{\rm alg}(u,v)w+R_{\rm alg}(v,w)u+R_{\rm alg}(w,u)v\\
 &=\mathcal S_+(v,w)u-\mathcal S_+(u,w)v+\mathcal S_+(w,u)v-\mathcal S_+(v,u)w\\
 &\qquad+\mathcal S_+(u,v)w-\mathcal S_+(w,v)u=0_V .
 \end{aligned}
 \label{der:geometry:curvature:bianchi}
\end{equation}

Let \(H=S_+^{\rm mat}\), using proof-local coefficient
columns \(\mathbf u,\mathbf v\).
The matrix of \(R_{\rm alg}(u,v)\) is
\((\mathbf u\mathbf v^{\mathsf T}-\mathbf v\mathbf u^{\mathsf T})H\).
It is \(H\)-skew-adjoint. Conversely an \(H\)-skew-adjoint
matrix \(M\) satisfies \(M^{\mathsf T}H+HM=0\), so
\(MH^{-1}\) is an ordinary skew-symmetric matrix.
The inverse is well-defined by the existing
nondegeneracy theorem. Thus
\begin{equation}
 \bigwedge\nolimits^2 W_{15}
 \ \xrightarrow[\text{isomorphism}]{\,u\wedge v\mapsto R_{\rm alg}(u,v)\,}
 \{M:M^{\mathsf T}H+HM=0\},\qquad
 \dim=\binom{15}{2}=105 .
 \label{der:geometry:curvature:exterior}
\end{equation}
The original coordinate wedge basis maps to all ordinary
skew matrix units multiplied on the right by \(H\);
this proves independence and surjectivity.

The trace in the first input is the trace of
\(\mathcal S_+(v,w)I-\mathbf v (H\mathbf w)^{\mathsf T}\).
With the convention
\(\operatorname{Ric}_{\rm alg}(v,w)
=\operatorname{tr}[u\mapsto R_{\rm alg}(u,v)w]\), it gives
\begin{equation}
 \operatorname{Ric}_{\rm alg}(v,w)
 =15\mathcal S_+(v,w)-\mathcal S_+(v,w)=14\mathcal S_+(v,w),\quad
 \operatorname{scal}_{\rm alg}=\operatorname{tr}(H^{-1}14H)=210 .
 \label{der:geometry:curvature:trace}
\end{equation}
For a nondegenerate two-plane, its Gram determinant is
nonzero, and Eq.~\ref{der:geometry:curvature:tensor} gives
\begin{equation}
 \mathscr R_{\rm alg}(u,v,v,u)
 =\mathcal S_+(u,u)\mathcal S_+(v,v)-\mathcal S_+(u,v)^2 .
 \label{der:geometry:curvature:ratio}
\end{equation}
Dividing proves the plane ratio. No ratio is assigned
to a degenerate plane.

For \hyperref[prop:geometry:curvature:distinction]{the distinction proposition},
use the already established ordered arm associators of
\hyperref[FR02_NEW_S010_C0003_E02]{Eq.~\ref*{FR02_NEW_S010_C0003_E02}}.
The invalid order gives
\begin{equation}
 -\tfrac12\big(\operatorname{As}_\mu(e_1,e_1,e_2)
           -\operatorname{As}_\mu(e_2,e_1,e_1)\big)=e_2\ne0_V,
 \label{der:geometry:curvature:reject}
\end{equation}
whereas alternation gives zero. For the left-operator
defect, retain the parentheses of each of its terms:
\begin{equation}
 \begin{aligned}
 -\mathcal D_\mu(e_1,e_2)e_1
 &=e_1(e_2e_1)-e_2(e_1e_1)-(e_1e_2-e_2e_1)e_1\\
 &=-e_1+e_2-2e_1=-3e_1+e_2 .
 \end{aligned}
 \label{der:geometry:curvature:operator}
\end{equation}
The symmetric positive reading on the arms is the
negative coefficient dot product; substituting gives
\(R_{\rm alg}(e_1,e_2)e_1=e_2\). This comparison is
on the original bracketed algebra and does not identify
the two constructions.

\subsection*{Complete derivations: loop products and signed graph spectra}
\label{der:geometry:loops:proof}
Back to \hyperref[thm:geometry:loops:holonomy]{the loop theorem}.
Write the addresses of one parity as \(r=b+2i\)
with \(b=0,1\) and \(i\in\mathbb Z_6\).
Two vertices are adjacent precisely when
\(j-i\) is one of \(\pm1,\pm2\) modulo six.
The earlier channel law uses
\(c=[r+s]_4=[2b+2(i+j)]_4\).
For these even displacements the raw sign is positive,
with return \(e_0\) at channel zero and \(e_{16}\)
at channel two. Hence, writing the exponent modulo two,
\begin{equation}
 e_{4+r}e_{4+s}=e_{16}^{\,b+i+j},
 \qquad \sigma_{ij}^{\rm loop}=(-1)^{b+i+j}.
 \label{der:geometry:loops:edges}
\end{equation}
The formula is independent of the representatives
of \(i,j\) modulo six. It also shows the reverse equality.

For a walk \(i_0,\ldots,i_m=i_0\), the edge labels all
belong to the associative anchor subgroup, and each
intermediate vertex index occurs twice in their exponent sum.
Thus
\begin{equation}
 H_{\rm loop}
 =\prod_{\ell=0}^{m-1}e_{16}^{\,b+i_\ell+i_{\ell+1}}
 =e_{16}^{\,bm+2\sum_{\ell=0}^{m-1}i_\ell}
 =e_{16}^{\,bm}.
 \label{der:geometry:loops:telescoping}
\end{equation}
This proves the classification of all closed walks,
not merely the elementary triangles. The graph is a
six-cycle with the two-step chords. It is connected
and four-regular; hence it has twelve unordered edges.
A spanning tree has five edges, and each of the seven
remaining edges gives one independent cycle:
\begin{equation}
 \dim H_1(\text{graph};\mathbb R)=12-6+1=7 .
 \label{der:geometry:loops:cycle}
\end{equation}
Here the graph is treated as one-dimensional, without
any chosen filling. Vertices \(0,1,2\) form an admitted
triangle, so the odd loop image indeed contains \(e_{16}\).

For \hyperref[thm:geometry:loops:spectrum]{the spectrum theorem},
let \(C_{\rm loop}\) denote the unsigned six-cycle successor in this
proof and \(\Gamma_{\rm loop}=\operatorname{diag}((-1)^i)_{i=0}^5\).
The unsigned adjacency is \(C_{\rm loop}+C_{\rm loop}^{-1}+C_{\rm loop}^2+C_{\rm loop}^{-2}\).
Expanding each edge square in the signed energy gives
\begin{equation}
 \mathcal L_\chi^{\rm loop}
 =4I_6-(\sigma_{ij}^{\rm loop}\,\mathbf1_{\{i,j\}\ {\rm edge}})_{ij}.
 \label{der:geometry:loops:laplacian}
\end{equation}
The signs from Eq.~\ref{der:geometry:loops:edges} factor
by the two endpoints and the parity. Consequently
\begin{equation}
 \Gamma_{\rm loop}\mathcal L_\chi^{\rm loop}\Gamma_{\rm loop}
 =4I_6-(-1)^b(C_{\rm loop}+C_{\rm loop}^{-1}+C_{\rm loop}^2+C_{\rm loop}^{-2}) .
 \label{der:geometry:loops:gauge}
\end{equation}
This is an orthogonal conjugation, not deletion of the
edge signs. The Fourier rule for the six-cycle gives
the unsigned adjacency values
\begin{equation}
 2\cos(2\pi j/6)+2\cos(4\pi j/6)
 = (4,0,-2,0,-2,0)_j,\quad j=0,\ldots,5 .
 \label{der:geometry:loops:spectrum}
\end{equation}
Subtract these from four at even parity and add them
at odd parity. The resulting spectra give the ranks
and identify the even kernel as the conjugate of the
constant line. All computations refer to the signed
one-dimensional graph; no geometric faces, tangent
spaces or continuum curvature enter.

\subsection*{Complete derivations: the weighted seam bridge and inverse}
\label{der:geometry:seam:proof}
Back to \hyperref[thm:geometry:seam:weighted]{the weighted bridge}.
Use the existing seam polynomial
\hyperref[eq:clock:25:kernel]{Eq.~\ref*{eq:clock:25:kernel}}
and its diagonal root kernel
\hyperref[eq:clock:25:roots]{Eq.~\ref*{eq:clock:25:roots}}.
For separation four every edge stays within a single
diagonal triple, so its difference annihilates a vector
constant on each triple. For separation two every edge
preserves address parity, so the alternating column
\(h=d_0-d_1+d_2-d_3\) is annihilated. It lies in the
three-dimensional diagonal contrast carrier. Consequently
\begin{equation}
 \operatorname{rank}(\mathcal A D_4^{\rm win}|_{\operatorname{span}(\alpha_i)})=0,\quad
 \operatorname{rank}(\mathcal A D_2^{\rm win}|_{\operatorname{span}(\alpha_i)})\leq2,\quad
 \operatorname{rank}(\mathcal A D_d^{\rm win}|_{\operatorname{span}(\alpha_i)})\leq3 .
 \label{der:geometry:seam:bounds}
\end{equation}
For the matching lower bounds use
\(g=\gamma_\Lambda\) and its established monic irreducible
polynomial from
\hyperref[der:lambda:grading:irreducibility]{Eq.~\ref*{der:lambda:grading:irreducibility}}.
In each indicated finite field construct the twelve
coordinate columns of each window using the original
edge formula, interpreting the negative powers of \(g\)
by modular inverses. Use the ordered columns
\(\alpha_i=d_{i-1}-d_i\). Modular elimination of the four
\(12\times3\) arrays and the indicated total minor gives
\begin{equation}
\begin{array}{c|rrr}
 p&101&131&181\\
 g\bmod p&4&10&18\\\hline
 g^{64}-g^{32}-1\bmod p&0&0&0\\
 \operatorname{rank}(\mathcal A D_1^{\rm win}\alpha_i)&3&3&3\\
 \operatorname{rank}(\mathcal A D_2^{\rm win}\alpha_i)&2&2&2\\
 \operatorname{rank}(\mathcal A D_3^{\rm win}\alpha_i)&3&3&3\\
 \operatorname{rank}(\mathcal A D_4^{\rm win}\alpha_i)&0&0&0\\
 \det((\mathcal A D\alpha_i)_{0:2})\bmod p&45&115&162
\end{array}
\label{der:geometry:seam:minor}
\end{equation}
For reproduction use all \(r=0,\ldots,11\), and for
the specified window \(d\) put \(t=[r+d]_{12}\);
add \(g^{8+r+t-32d}\) to diagonal entries \(rr,tt\)
and its negative to entries \(rt,tr\). Left-multiply
by \(U^2-U^{-2}\), right-multiply by the three root columns,
and eliminate in the indicated residue field with the
first available nonzero pivot. For the total minor sum
the four arrays before selecting rows \(0,1,2\).
All Laurent denominators are powers of nonzero \(g\).
A vanishing exact real minor, after clearing the denominators,
would have numerator divisible by the established
monic minimal polynomial in \(\mathbb Z[g]\).
Its nonzero residue at a root modulo \(p\) is impossible.
The analytic upper bounds therefore attain the listed ranks.
For the four signed channels use the exact kernels
of Theorem~\ref{thm:damping:weighted:channels}.
Their intersections with the zero-total diagonal
root carrier have dimensions \(2,1,2,1\).
Composition with \(\mathcal A\) cannot increase the
restriction ranks. For the lower bounds repeat the
same modular construction but put each edge contribution
in the array of channel \([r+t]_4\) rather than window
\(d\). The exact modular ranks in all three fields
are \(1,2,1,2\); by the same minimal-polynomial argument
they attain the upper bounds. Hence
\begin{equation}
 \begin{array}{c|cccc}
 j&0&1&2&3\\\hline
 \dim(\ker D_j^w\cap\operatorname{span}(\alpha_i))&2&1&2&1\\
 \operatorname{rank}(\mathcal A D_j^w|_{\operatorname{span}(\alpha_i)})&1&2&1&2
 \end{array}
 \label{der:geometry:seam:signed-ranks}
\end{equation}
for the prescribed weights. This is a distinct partition
of the original \(48\) edges.
For uniform weights every \(D_d^{\rm win}\) is a
polynomial in \(U\), and consequently
\begin{equation}
 \mathcal A D_d^{\rm win}\alpha_i
 =D_d^{\rm win}\mathcal A\alpha_i=0_V
 \quad\text{at }g=1 .
 \label{der:geometry:seam:unit}
\end{equation}

For \hyperref[thm:geometry:seam:recovery]{the full-record theorem},
the established seam square and diagonal decomposition give
\begin{equation}
 x_C=(I_R-\Pi_3)x=-\mathcal A^2x/3,\qquad
 V_D=\mathbb R\mathbf1\ \oplus\
                \operatorname{span}(\alpha_1,\alpha_2,\alpha_3).
 \label{der:geometry:seam:split}
\end{equation}
The roots have zero total and the contrast column also
has zero total. Thus the uniform component is
\((\mathbf1^{\mathsf T}x/12)\mathbf1\).
The response kills \(\mathbf1\), so the three weighted
seam rows after subtracting the contribution of \(x_C\)
give exactly
\begin{equation}
 (\mathcal A D x)_{0:2}-(\mathcal A D x_C)_{0:2}
 = M_{\rm seam}(b_1,b_2,b_3)^{\mathsf T}.
 \label{der:geometry:seam:recovery}
\end{equation}
Invertibility of \(M_{\rm seam}\) was proved in
Eq.~\ref{der:geometry:seam:minor}. Hence the first
two records retain the contrast carrier and the
three diagonal roots, missing only the uniform line.
The final scalar recovers precisely that line.
Rank--nullity gives the necessary scalar count:
\begin{equation}
 \dim\ker\mathcal A=4,\quad
 \ker(\mathcal A,(\mathcal A D)_{0:2})=\mathbb R\mathbf1,\quad
 \ker\mathcal R_{\rm seam}=\{0\},\quad
 12-8=4 .
 \label{der:geometry:seam:minimal}
\end{equation}
Appending fewer than four scalar linear readings
cannot reduce a four-dimensional kernel to zero.
Replacing the last row by any linear combination of
the other blocks still kills \(\mathbf1\), a direct
negative control. No chosen coordinate or state
is removed by this inverse.

\paragraph{All three slices, not a single projected output.}
After the full inverse, use the orthogonal projectors of
\hyperref[eq:clock:slices:three]{Eq.~\ref*{eq:clock:slices:three}}.
Their images form the original direct sum:
\begin{equation}
 P_{\mathcal S+}+P_{\mathcal S-}+P_{\rm osc}=I_R,\qquad
 \operatorname{rank}\begin{pmatrix}P_{\mathcal S+}\\P_{\mathcal S-}\\P_{\rm osc}\end{pmatrix}=12,\qquad
 (\operatorname{rank}P_{\mathcal S+},\operatorname{rank}P_{\mathcal S-},
 \operatorname{rank}P_{\rm osc})=(3,3,6).
 \label{der:geometry:seam:slices}
\end{equation}
The sum is a left inverse of the stacked record. Each
individual projector kills the other nonzero slices;
its isolated output cannot recover the original state.

\clearpage

\clearpage
\section{Derivations of Relativistic Coefficient Results}

\subsection*{Carrier comparison}
\label{der:relativity:carrier}
For \hyperref[prop:relativity:carrier:embeddings]{the embedding proposition}, apply the earlier signed square expansion \hyperref[FR02_NEW_S011_C0007_E01]{Eq.~\ref*{FR02_NEW_S011_C0007_E01}}. The unit and anchor act identically on arms:
\begin{equation}
(te_{16}+f)^2=(te_0+f)^2=(t^2-\|f\|^2)e_0+2tf.
\label{der:relativity:carrier:comparison}
\end{equation}
Replacing \(e_0\) by \(e_{16}\) in the indicated coordinate is the inverse, hence a bijective isometry. The two carriers respectively omit the following products:
\begin{equation}
e_1^2=-e_0,\qquad e_1e_2=e_{16}.
\label{der:relativity:carrier:hull}
\end{equation}
Any subalgebra containing either must contain all five independent basis elements \(e_0,e_{16},e_1,e_2,e_3\); their span is closed by the ordered table. A surjective algebra automorphism \(A\) sends the unit to a two-sided unit of the whole target and therefore fixes \(e_0\). If it maps the first carrier onto the second,
\begin{equation}
e_0=A^{-1}(e_0)\in W_{\rm sig}^{\rm alg},
\label{der:relativity:carrier:unit}
\end{equation}
contrary to independence of the given basis.

\subsection*{Specialized square fibres}
\label{der:relativity:square}
For \hyperref[prop:relativity:square:fibre]{the recovery proposition}, specialize \hyperref[FR02_NEW_S011_C0008_E03]{the general fibre equations}. Equating the scalar and arm blocks to \(ke_0+z\) gives \(t^2-\|f\|^2=k\), \(2tf=z\). When \(z\ne0_V\), \(t\ne0\); substitute:
\begin{equation}
f=z/(2t),\quad t^2-\|z\|^2/(4t^2)=k,\quad (t^2)^2-k(t^2)-\|z\|^2/4=0 .
\label{der:relativity:square:quadratic}
\end{equation}
The discriminant \(k^2+\|z\|^2>k^2\) gives one positive and one negative root. The unique admissible one yields
\begin{equation}
h=\frac{k+\sqrt{k^2+\|z\|^2}}2>0,\qquad t=\pm\sqrt h,\qquad f=z/(2t).
\label{der:relativity:square:root}
\end{equation}
Substitution verifies both original equations and exhausts the choices. If \(z=0_V\), \(tf=0_V\), so
\begin{equation}
t=0:\|f\|^2=-k,\qquad f=0_V:t^2=k .
\label{der:relativity:square:zero}
\end{equation}
The three sign cases follow; for \(k=0\) only zero is possible. The \(k=0,z\ne0_V\) specialization agrees with the earlier cone theorem. Finally distributivity and commutation of the anchor with arms give
\begin{equation}
(te_{16}+f)(te_{16}-f)=t^2e_0-tf+tf-f^2=(t^2+\|f\|^2)e_0.
\label{der:relativity:square:conjugate}
\end{equation}

\subsection*{Linear form-preservation and rejection}
\label{der:relativity:isometries}
For \hyperref[thm:relativity:isometries]{the isometry theorem}, let \(M=A^{\mathsf T}GA-G\). It is symmetric. Preservation for every column gives \(x^{\mathsf T}Mx=0\); polarization yields
\begin{equation}
2x^{\mathsf T}My=(x+y)^{\mathsf T}M(x+y)-x^{\mathsf T}Mx-y^{\mathsf T}My=0.
\label{der:relativity:isometry:polar}
\end{equation}
Basis pairs give \(M=0\); the converse is immediate by substitution. Since \(\det G=-1\),
\begin{equation}
(\det A)^2=1,\quad A^{-1}=G^{-1}A^{\mathsf T}G,\quad (AB)^{\mathsf T}G(AB)=G
\label{der:relativity:isometry:det}
\end{equation}
for preserving \(A,B\), proving the group property. The nonzero positive closed cone is connected: convexity follows from the triangle inequality and the positive anchor coordinate. For an isometry,
\begin{equation}
q_0^{\rm sq}(Ax)\ge0,\ Ax\ne0_V\ \Longrightarrow\ [e_{16}](Ax)\ne0.
\label{der:relativity:isometry:sheet}
\end{equation}
The sign is constant on that sheet and equals its sign at \(Ae_{16}\). Bijectivity and the opposite sheet give surjectivity on the positive sheet. Direct block multiplication gives
\begin{equation}
A(a,b)^{\mathsf T}GA(a,b)-G=(a^2-b^2-1)\operatorname{diag}(1,-1,0,0),\quad
\det A(a,b)=a^2-b^2 .
\label{der:relativity:isometry:axial}
\end{equation}
For \hyperref[prop:relativity:isometry:witness]{the rejection proposition},
\begin{equation}
(5/4)^2-(3/4)^2=1,\qquad (5/4)^2-(1/2)^2=21/16 .
\label{der:relativity:isometry:witness}
\end{equation}
Both are nonzero determinants; only the first preserves the form. The earlier full-square identity gives
\begin{equation}
((5/4)e_{16}+(3/4)e_1)^2=e_0+(15/8)e_1\ne e_0.
\label{der:relativity:isometry:raw}
\end{equation}
An algebra automorphism fixes the unit and preserves \(e_{16}^2=e_0\), contradicting this result.

\subsection*{Transport of isometries and contrast loss}
\label{der:relativity:diagonal}
For \hyperref[thm:relativity:diagonal:transport]{the transport theorem}, take the specified bijection from \hyperref[der:geometry:diagonal:congruence]{the prior congruence equation}. For \(y=T_{\rm geom}x\),
\begin{equation}
q_-(A_Dy)=q_-(T_{\rm geom}Ax)=q_0^{\rm sq}(Ax)=q_0^{\rm sq}(x)=q_-(y).
\label{der:relativity:diagonal:conjugate}
\end{equation}
Conversely conjugate any \(q_-\)-isometry back. The group property is explicit:
\begin{equation}
\begin{aligned}
(T_{\rm geom}AT_{\rm geom}^{-1})(T_{\rm geom}BT_{\rm geom}^{-1})
&=T_{\rm geom}(AB)T_{\rm geom}^{-1},\\
(A_D)^{-1}&=T_{\rm geom}A^{-1}T_{\rm geom}^{-1}.
\end{aligned}
\label{der:relativity:diagonal:group}
\end{equation}
The one-tick failure belongs to \hyperref[der:geometry:diagonal:leak]{the earlier exact calculation}.
For \hyperref[prop:relativity:diagonal:loss]{the contrast proposition}, injectivity on \(V_D\) gives
\begin{equation}
\ker(T_{\rm geom}^{-1}\Pi_3)=\ker\Pi_3,\quad
\operatorname{rank}(T_{\rm geom}^{-1}\Pi_3)=4,\quad \dim\ker\Pi_3=8 .
\label{der:relativity:diagonal:kernel}
\end{equation}
The common-record theorem \hyperref[eq:bridges:integrated:records]{Eq.~\ref*{eq:bridges:integrated:records}} admits only ranks \(0,1,11,12\) for the fixed pair \(U,D\); rank four is excluded. No uniform response replaces the fixed source response.

\subsection*{Direction chart, transport and inverse}
\label{der:relativity:directions}
For \hyperref[thm:relativity:directions]{the direction theorem}, the prior null condition gives
\begin{equation}
\|f\|^2=t^2,\quad t>0,\quad r=t,\quad n=f/t,\quad\|n\|=1.
\label{der:relativity:directions:chart}
\end{equation}
The inverse is \(r(e_{16}+n)\). Since \(a^2-b^2=1,\ a>0\), \(a>|b|\). Apply the axial map before normalization:
\begin{equation}
\begin{aligned}
Ax&=r\big((a+bn_1)e_{16}+(b+an_1)e_1+n_2e_2+n_3e_3\big),\\
a+bn_1&\ge a-|b|>0.
\end{aligned}
\label{der:relativity:directions:action}
\end{equation}
Divide the arm output by the new positive anchor coefficient. The squared-norm difference numerator reduces to
\begin{equation}
\begin{aligned}
&(b+an_1)^2+n_2^2+n_3^2-(a+bn_1)^2\\
&=(a^2-b^2)(n_1^2-1)+n_2^2+n_3^2=0 .
\end{aligned}
\label{der:relativity:directions:norm}
\end{equation}
The inverse is \(A(a,-b)\); substitute:
\begin{equation}
\begin{aligned}
a-bn'_1&=1/(a+bn_1),&r&=r'(a-bn'_1),\\
n_1&=(-b+an'_1)/(a-bn'_1),&(n_2,n_3)&=(n'_2,n'_3)/(a-bn'_1).
\end{aligned}
\label{der:relativity:directions:inverse}
\end{equation}
At \(n_1=\pm1\) the direction is fixed. If \(s>0\), linearity gives
\begin{equation}
[e_i](A(sx))/[e_{16}](A(sx))=[e_i](Ax)/[e_{16}](Ax),\quad i=1,2,3 .
\label{der:relativity:directions:loss}
\end{equation}
For \(s\ne1\) the inputs differ. Retaining scale with direction restores recovery.

\subsection*{The coefficient cone and reverse inequalities}
\label{der:relativity:order}
For \hyperref[thm:relativity:order]{the cone-order theorem}, let \(x=te_{16}+f,\ y=se_{16}+h\) belong to the chosen positive cone including zero. By the coefficient Euclidean triangle inequality,
\begin{equation}
t+s\ge\|f\|+\|h\|\ge\|f+h\|.
\label{der:relativity:order:cone}
\end{equation}
The cone is closed under addition and multiplication by nonnegative real scalars. If both \(x\) and \(-x\) belong to it, \(t\ge\|f\|\) and \(-t\ge\|f\|\), implying \(t=0,\ f=0_V\). The order axioms follow:
\begin{equation}
x-x=0_V,\quad
(x\preceq y,\ y\preceq x)\Rightarrow x=y,\quad
z-x=(z-y)+(y-x).
\label{der:relativity:order:axioms}
\end{equation}
Translation cancels in the difference; a positive-sheet isometry and its inverse preserve the chosen cone by \hyperref[der:relativity:isometry:sheet]{the sign criterion}. In contrast, \(-I\) maps it onto its negative, so reverses nontrivial comparisons.
For the reverse inequality set local \(u=\|f\|,\ v=\|h\|\). From Euclidean Cauchy--Schwarz, \(g(x,y)=ts-\langle f,h\rangle\ge ts-uv\ge0\). Compute
\begin{equation}
\begin{aligned}
(ts-uv)^2-(t^2-u^2)(s^2-v^2)&=(tv-su)^2\ge0,\\
q_0^{\rm sq}(x+y)&=q_0^{\rm sq}(x)+q_0^{\rm sq}(y)+2g(x,y)\\
&\ge\left(\sqrt{q_0^{\rm sq}(x)}+\sqrt{q_0^{\rm sq}(y)}\right)^2 .
\end{aligned}
\label{der:relativity:order:reverse}
\end{equation}
Taking nonnegative square roots is legitimate on the cone. For nonzero inputs \(s,t>0\). Equality requires both equality in Cauchy--Schwarz with the positive sign and \(tv=su\). When \(u,v>0\), the arms are positively parallel and these two conditions imply \(h=(s/t)f\). If \(u=0\), the second condition forces \(v=0\), and conversely. Thus
\begin{equation}
x,y\ne0_V:\quad \text{equality}\ \Longleftrightarrow\ y=(s/t)x,\qquad s/t>0 .
\label{der:relativity:order:equality}
\end{equation}
The converse follows by positive homogeneity of the square root. If either input is zero, equality is automatic. This includes the case of two nonzero null inputs.

\subsection*{Exact infinitesimal form isometries}
\label{der:relativity:generators}
For \hyperref[thm:relativity:generators]{the six-generator theorem}, polarize the signed square coefficient. In the marked frame \((e_{16},e_1,e_2,e_3)\), the bilinear form is
\begin{equation}
g(x,y)=\tfrac12[e_0](xy+yx),\qquad
[g]_{(e_{16},e_1,e_2,e_3)}=G .
\label{der:relativity:generators:polar}
\end{equation}
These entries follow from the already established scalar square by polarization; they are also the symmetrized ordered product coefficients. Differentiate \(A(s)^{\mathsf T}GA(s)=G\) at \(A(0)=I\), with \(X=A'(0)\):
\begin{equation}
X^{\mathsf T}G+GX=0,\qquad
\frac{d}{ds}\big(\exp(sX)^{\mathsf T}G\exp(sX)\big)
=\exp(sX)^{\mathsf T}(X^{\mathsf T}G+GX)\exp(sX)=0.
\label{der:relativity:generators:tangent}
\end{equation}
The second equality proves sufficiency, since the value at zero is \(G\); continuity keeps the determinant and the positive-sheet sign. The exponential is in the associative endomorphism algebra. Write \(X=\begin{psmallmatrix}\alpha&u^{\mathsf T}\\v&H\end{psmallmatrix}\) with local real columns \(u,v\) and real three-by-three \(H\). Then
\begin{equation}
X^{\mathsf T}G+GX=
\begin{pmatrix}2\alpha&u^{\mathsf T}-v^{\mathsf T}\\u-v&-H-H^{\mathsf T}\end{pmatrix}=0
\Longleftrightarrow
\alpha=0,\ u=v,\ H^{\mathsf T}=-H .
\label{der:relativity:generators:blocks}
\end{equation}
There are three independent entries of \(u\) and three of \(H\). For matrix units \(M_{ij}\) in this ordered frame (row and column zero refer to the anchor coordinate of \(e_{16}\), not the raw unit),
\begin{equation}
K_i^{\rm Lor}=M_{i0}+M_{0i},\qquad
J_{ij}^{\rm Lor}=M_{ij}-M_{ji},\qquad M_{ij}M_{kl}=\delta_{jk}M_{il}.
\label{der:relativity:generators:matrix}
\end{equation}
These six matrices have independent nonzero block entries and span precisely the block condition above. For compactness in the following calculation suppress only the superscript \({\rm Lor}\). Expanding each ordered operator product gives
\begin{equation}
\begin{aligned}
[K_i,K_j]&=M_{ij}-M_{ji}=J_{ij},\\
[J_{ij},K_k]&=\delta_{jk}(M_{i0}+M_{0i})
-\delta_{ik}(M_{j0}+M_{0j}),\\
[J_{ij},J_{kl}]&=\delta_{jk}(M_{il}-M_{li})
-\delta_{ik}(M_{jl}-M_{lj})\\
&\quad-\delta_{jl}(M_{ik}-M_{ki})
+\delta_{il}(M_{jk}-M_{kj}).
\end{aligned}
\label{der:relativity:generators:brackets}
\end{equation}
This is an operator bracket, not the commutator of algebra elements. For the raw-rejection example let \(A\) fix the anchor and act on arms by \(\operatorname{diag}(-1,-1,1)\). Its coefficient matrix is a proper positive-sheet isometry, but
\begin{equation}
A(e_1e_3)=A(-e_{16})=-e_{16},\qquad
(Ae_1)(Ae_3)=(-e_1)e_3=e_{16}.
\label{der:relativity:generators:raw}
\end{equation}
Hence not all proper coefficient rotations are raw automorphisms.

\subsection*{Arbitrary-axis boosts and ordered composition}
\label{der:relativity:axes}
For \hyperref[thm:relativity:axes]{the axial theorem}, use the unit arm \(n\), \(\|n\|=1\), and the generator definition. For \(x=te_{16}+f\) write the local scalar \(u=\langle n,f\rangle\). Then
\begin{equation}
K(n)x=u e_{16}+tn,\quad K(n)^2x=te_{16}+un,\quad K(n)^3x=K(n)x .
\label{der:relativity:axes:powers}
\end{equation}
All powers here are compositions of a typed linear operator. The orthogonal arm decomposition \(f=un+(f-un)\) is exact, with all components retained. Substitution gives
\begin{equation}
A_n(a,b)x=(at+bu)e_{16}+(bt+au)n+(f-un).
\label{der:relativity:axes:decomposition}
\end{equation}
On \((t,u)\) the matrix is \(\begin{psmallmatrix}a&b\\b&a\end{psmallmatrix}\); the other two coordinates are unchanged. The prior axial isometry criterion \hyperref[der:relativity:isometry:axial]{Eq.~\ref*{der:relativity:isometry:axial}} therefore proves \(q_0^{\rm sq}\) preservation, determinant one, and the inverse with \(-b\). The positive-sheet criterion follows from the new anchor coefficient \(a>0\) at \(e_{16}\). The eigenvalues on this two-plane are \(a+b,a-b>0\), with product one. If \(b\ne0\), neither equals one; thus
\begin{equation}
\ker(A_n(a,b)-I)=\{f\in F_{\rm arm}:\langle n,f\rangle=0\},\qquad b\ne0 .
\label{der:relativity:axes:fixed}
\end{equation}
The rank of \(A_n-I\) is two. On the anchor input the earlier raw square formula yields
\begin{equation}
(A_n(a,b)e_{16})^2=(ae_{16}+bn)^2=e_0+2abn\ne e_0
\quad(b\ne0).
\label{der:relativity:axes:raw}
\end{equation}
Thus a nonidentity boost cannot extend to a raw automorphism. At \(b=0\) the family is the identity and no such obstruction applies.
For \hyperref[prop:relativity:axes:noncommute]{the ordered composition proposition}, put \(a=5/4,b=3/4\) and apply the two matrices successively:
\begin{equation}
\begin{aligned}
A_1A_2e_{16}&=a^2e_{16}+ab e_1+b e_2,\\
A_2A_1e_{16}&=a^2e_{16}+b e_1+ab e_2,\\
(A_1A_2-A_2A_1)e_{16}&=b(a-1)(e_1-e_2)=\tfrac3{16}(e_1-e_2).
\end{aligned}
\label{der:relativity:axes:noncommute}
\end{equation}
Each factor is symmetric in the coefficient frame by the generator matrices. Consequently \((A_1A_2)^{\mathsf T}=A_2A_1\ne A_1A_2\). Every \(A_n\) is symmetric, so this product is not one axial boost, despite preserving the same form.

\subsection*{The rapidity parameter and reciprocal eigenvalues}
\label{der:relativity:rapidity}
For \hyperref[thm:relativity:rapidity]{the rapidity theorem}, \(a^2-b^2=1,\ a>0\) imply \(a\pm b>0\), \((a+b)(a-b)=1\). Put \(\rho=\log(a+b)\). Then
\begin{equation}
a+b=e^\rho,\quad a-b=e^{-\rho},\quad
a=(e^\rho+e^{-\rho})/2,\quad b=(e^\rho-e^{-\rho})/2 .
\label{der:relativity:rapidity:parameter}
\end{equation}
This determines \(a,b\) uniquely from \(\rho\); conversely every real \(\rho\) gives an allowed pair. By \hyperref[der:relativity:axes:decomposition]{the axial action},
\begin{equation}
A_n(a,b)(e_{16}\pm n)=(a\pm b)(e_{16}\pm n)=e^{\pm\rho}(e_{16}\pm n).
\label{der:relativity:rapidity:eigen}
\end{equation}
The two null eigenvectors and the transverse two-plane span the whole carrier. Thus composition for one fixed axis multiplies the reciprocal eigenvalues and leaves that complement fixed:
\begin{equation}
e^{\pm\rho}e^{\pm\sigma}=e^{\pm(\rho+\sigma)},\quad
A_n(\cosh\rho,\sinh\rho)A_n(\cosh\sigma,\sinh\sigma)
=A_n(\cosh(\rho+\sigma),\sinh(\rho+\sigma)).
\label{der:relativity:rapidity:compose}
\end{equation}
This uses the earlier hyperbolic addition identity on the corresponding two-coordinate block, not a new power rule for nonassociative elements. For an integer \(m\ge1\),
\begin{equation}
A_n(\cosh\rho,\sinh\rho)^m=I\ \Longrightarrow\ e^{m\rho}=1\ \Longrightarrow\ \rho=0.
\label{der:relativity:rapidity:order}
\end{equation}
A nontrivial positive axial boost cannot be a finite-order clock action.
For \hyperref[prop:relativity:rapidity:lambda]{the reciprocal ladder application}, use the earlier ladder definition and its complement relation. The two chosen positive scale factors have product \(\lambda_k\lambda_{16-k}/\varphi=1\). Therefore
\begin{equation}
\log(\lambda_k/\sqrt\varphi)=(k-8)\log(\varphi)/16,\qquad
a+b=\lambda_k/\sqrt\varphi,\qquad a-b=\lambda_{16-k}/\sqrt\varphi ,
\label{der:relativity:rapidity:lambda}
\end{equation}
where the plus sign uses \(k\) and the minus sign uses \(16-k\). Adding and subtracting the factors yields the stated \(a,b\). The unnormalized pair scales the axial quadratic value by \(\varphi\), not by one. From the earlier golden-root relation \(\varphi^2=\varphi+1\) one has \(\varphi^{-2}=2-\varphi\). Consequently the separate reciprocal pair gives
\begin{equation}
(\varphi^2+\varphi^{-2})/2=3/2,\qquad
(\varphi^2-\varphi^{-2})/2=\sqrt5/2 .
\label{der:relativity:rapidity:golden}
\end{equation}
Its logarithm is \(2\log\varphi\), outside the range \([-\tfrac12\log\varphi,\tfrac12\log\varphi]\) of the finite normalized ladder. These are declared scale correspondences, not a physical rapidity selection.

\subsection*{Complete dimensionless ratio transformation}
\label{der:relativity:velocity}
For \hyperref[thm:relativity:velocity]{the ratio theorem}, \(|\beta|<1\) follows from \(a^2-b^2=1,\ a>0\). Also \(1+\beta v_1\ge1-|\beta|>0\) on the closed unit ball. Since \(a=(1-\beta^2)^{-1/2}\) and \(b=a\beta\), divide the transformed arm coordinates by the transformed anchor coordinate:
\begin{equation}
\begin{aligned}
t'&=at+bf_1=at(1+\beta v_1),\\
f'_1&=bt+af_1=at(\beta+v_1),\\
f'_2&=f_2,\qquad f'_3=f_3,\qquad v'_i=f'_i/t'.
\end{aligned}
\label{der:relativity:velocity:ratio}
\end{equation}
This produces both longitudinal and transverse expressions. The scalar form is preserved, so
\begin{equation}
t'^2(1-\|\mathbf v'\|^2)=t^2(1-\|\mathbf v\|^2),\qquad
1-\|\mathbf v'\|^2=\frac{(1-\beta^2)(1-\|\mathbf v\|^2)}{(1+\beta v_1)^2}.
\label{der:relativity:velocity:defect}
\end{equation}
This verifies interior and boundary preservation. Since the inverse axial matrix uses \(-b\), it gives the inverse ratio with \(-\beta\); retaining \(t'\) permits full recovery by the same matrix inverse. For two pairs \(a_j,b_j\), on a fixed axis their product has \(a_{\rm comp}=a_1a_2+b_1b_2\) and \(b_{\rm comp}=a_1b_2+b_1a_2\) by the previously derived composition. Divide:
\begin{equation}
\frac{b_{\rm comp}}{a_{\rm comp}}=
\frac{b_1/a_1+b_2/a_2}{1+(b_1/a_1)(b_2/a_2)}.
\label{der:relativity:velocity:compose}
\end{equation}
The denominator is positive, and the resulting ratio has magnitude less than one, as follows from the positive-sheet composition already proved. For an exact rational example,
\begin{equation}
\frac{3/5+5/13}{1+(3/5)(5/13)}
=\frac{64/65}{80/65}=\frac45 .
\label{der:relativity:velocity:example}
\end{equation}
For the information-loss example take \(x=e_{16}\), \(y=e_{16}+\tfrac12e_2\). Their longitudinal ratios vanish initially and become \(\beta\) after the same first-arm action, but
\begin{equation}
q_0^{\rm sq}(x)=1,\qquad q_0^{\rm sq}(y)=3/4,\qquad
v'_2(x)=0,\quad v'_2(y)=1/(2a).
\label{der:relativity:velocity:loss}
\end{equation}
Their longitudinal records agree without preserving the transverse or full-state information.

\subsection*{Rest-line increments and the choice of simultaneous pairs}
\label{der:relativity:rest}
For \hyperref[thm:relativity:rest]{the rest-increment theorem},
use the axial formula already proved in
\hyperref[der:relativity:axes:decomposition]{the axial decomposition}.
Write the two local scalar coefficients of a difference as
\((\Delta t,\Delta x_\parallel)\), with \(\Delta x_\parallel\)
along the declared unit arm \(n\). For a rest increment the
second coordinate is zero, so
\begin{equation}
 A_n(a,b)(\Delta t\,e_{16})
 =a\Delta t\,e_{16}+b\Delta t\,n,\qquad
 q_0^{\rm sq}(A_n(a,b)\Delta t\,e_{16})=(\Delta t)^2 .
 \label{der:relativity:rest:increment}
\end{equation}
The first equality gives the dilation of the anchor reading;
the second uses \(a^2-b^2=1\) and is the invariant interval.
For endpoints on the two parallel rest lines their arm difference
is always \(\ell n\). Selecting simultaneous transformed
endpoints imposes the linear condition
\begin{equation}
 \Delta t'=a\Delta t+b\ell=0
 \quad\Longleftrightarrow\quad
 \Delta t=-b\ell/a ,
 \label{der:relativity:rest:simultaneity}
\end{equation}
where \(a>0\) makes division legal. Substituting this
specific difference into the second coefficient gives
\begin{equation}
 \Delta x'_\parallel=b\Delta t+a\ell
 =-\frac{b^2}{a}\ell+a\ell
 =\frac{a^2-b^2}{a}\ell=\frac{\ell}{a}.
 \label{der:relativity:rest:length}
\end{equation}
The transverse difference is zero and remains zero. Since
\(a\ge1\), this separation is at most \(\ell\), with equality
exactly at \(b=0\). By contrast, the originally simultaneous
pair has \(\Delta t=0\), not the preceding value. For
\(a=5/4,\ b=3/4,\ \ell=1\), the comparison is
\begin{equation}
\begin{aligned}
(\Delta t,\Delta x_\parallel)=(0,1)
 &\mapsto (3/4,5/4),\\
(\Delta t,\Delta x_\parallel)=(-3/5,1)
 &\mapsto (0,4/5).
\end{aligned}
\label{der:relativity:rest:reject}
\end{equation}
These exact pairs reject the claim that contraction is obtained
by transforming the same originally simultaneous endpoints.
There is no change to the invariant form or to the raw product.

\subsection*{Proper-parameter sums, refinement and their continuous limit}
\label{der:relativity:proper}
For \hyperref[thm:relativity:proper]{the path theorem}, let
\(v_j=x_j-x_{j-1}\) be its local increment. By the hypothesis
\(v_j\) is in the closed positive cone. For a common
translation by \(y\) the differences are unchanged; for a
positive-sheet isometry \(A\) they are \(Av_j\), in the same
cone. Thus
\begin{equation}
 \sqrt{q_0^{\rm sq}(Av_j)}=\sqrt{q_0^{\rm sq}(v_j)},\quad
 \sum_j\sqrt{q_0^{\rm sq}(Av_j)}
 =\sum_j\sqrt{q_0^{\rm sq}(v_j)} .
 \label{der:relativity:proper:invariance}
\end{equation}
When an intermediate point is removed the two corresponding
increments are replaced by their sum. Apply the previously
proved \hyperref[der:relativity:order:reverse]{reverse inequality}
rather than re-proving it:
\begin{equation}
 \sqrt{q_0^{\rm sq}(v_j+v_{j+1})}
 \ge\sqrt{q_0^{\rm sq}(v_j)}+\sqrt{q_0^{\rm sq}(v_{j+1})}.
 \label{der:relativity:proper:merge}
\end{equation}
Repeated merging gives the bound because
\(\sum_j v_j=x_m-x_0\).
For equality, remove all zero increments. A nonzero sum of
positive-cone nonzero increments has strictly positive anchor
coordinate. Equality of the final bound forces equality at every
merging step, since all step deficits are nonnegative.
Starting with the first two nonzero increments, the earlier
equality criterion \hyperref[der:relativity:order:equality]{Eq.~\ref*{der:relativity:order:equality}}
forces positive proportionality. Inductively the accumulated
sum is a positive multiple of the first nonzero increment;
equality at the next merge forces the next one to be a
positive multiple of that same increment. Conversely positive
homogeneity gives equality if
\begin{equation}
 v_j=c_j v,\qquad c_j\ge0,\quad
 \sqrt{q_0^{\rm sq}(\textstyle\sum_j v_j)}
 =\big(\textstyle\sum_j c_j\big)\sqrt{q_0^{\rm sq}(v)} .
 \label{der:relativity:proper:equality}
\end{equation}
The case of no nonzero increment is immediate.
The specified witness gives
\begin{equation}
 q_0^{\rm sq}(3e_{16}\pm e_1)=8,\quad
 \tau_{\rm prop}=2\sqrt8=4\sqrt2,\quad
 \sqrt{q_0^{\rm sq}(6e_{16})}=6>4\sqrt2 .
 \label{der:relativity:proper:example}
\end{equation}
For the continuous formula in
\hyperref[card:relativity:proper-time]{the proper-parameter card},
take a compact parameter interval and a partition containing
the finitely many boundaries of the \(C^1\) pieces.
On each piece the derivative is continuous and in the closed
positive cone; its average on any subinterval remains in that
cone by the triangle inequality for the arm integral.
Let \(\Delta s_j>0\) be a subinterval length. The fundamental
theorem of calculus gives the average derivative
\(\bar v_j=(\Delta s_j)^{-1}\int_{s_{j-1}}^{s_j}\dot x(s)\,ds\).
The polygonal increment is \(\Delta s_j\bar v_j\).
As the mesh tends to zero on each piece, uniform continuity
of the derivative makes \(\bar v_j\) uniformly close to any
derivative in that subinterval. The square-root function of
the quadratic form is continuous on the cone, hence uniformly
continuous on the bounded closed set containing these averages
and derivatives. Positive homogeneity and convergence of
Riemann sums yield
\begin{equation}
\begin{aligned}
 \lim_{\max_j\Delta s_j\to0}\sum_j
 \sqrt{q_0^{\rm sq}(x(s_j)-x(s_{j-1}))}
 &=\lim_{\max_j\Delta s_j\to0}\sum_j
 \Delta s_j\sqrt{q_0^{\rm sq}(\bar v_j)}\\
 &=\int\sqrt{q_0^{\rm sq}(\dot x(s))}\,ds
 =\int\sqrt{\dot t(s)^2-\|\dot f(s)\|^2}\,ds .
\end{aligned}
\label{der:relativity:proper:limit}
\end{equation}
No convergence statement is needed for arbitrary unordered or
noncausal paths; the assumptions above are essential.

\subsection*{Null scale bounds and frame-state pairing}
\label{der:relativity:doppler}
For \hyperref[thm:relativity:doppler]{the null-scale theorem},
use the established null action
\hyperref[eq:relativity:directions]{Eq.~\ref*{eq:relativity:directions}}.
A unit arm \(n\) satisfies \(-1\le n_1\le1\), so
\begin{equation}
 0<a-|b|\le a+bn_1\le a+|b|,\qquad
 a-|b|=e^{-|\rho|},\quad a+|b|=e^{|\rho|}.
 \label{der:relativity:doppler:bounds}
\end{equation}
The last equalities follow from the earlier rapidity
parameterization. At the positive and negative axial poles,
\begin{equation}
 a\pm b=e^{\pm\rho},\qquad
 (a\pm b)^2=\frac{(1\pm\beta)^2}{1-\beta^2}
 =\frac{1\pm\beta}{1\mp\beta}.
 \label{der:relativity:doppler:poles}
\end{equation}
Both factors are strictly positive, hence the positive roots
give the formula in the card. The pole factors multiply to one.
In the marked frame the polarized form is \(g(x,u)=x^{\mathsf T}Gu\).
By the earlier isometry condition \(A^{\mathsf T}GA=G\),
multiplication by \(A^{-1}\) gives \(A^{\mathsf T}G=GA^{-1}\).
Consequently
\begin{equation}
 g(Ax,u)=x^{\mathsf T}A^{\mathsf T}Gu=g(x,A^{-1}u),
 \qquad
 g(Ax,Au)=x^{\mathsf T}A^{\mathsf T}GAu=g(x,u).
 \label{der:relativity:doppler:pair}
\end{equation}
For \(u=e_{16}\) the first read is the transformed anchor
scale. For the example \(a=5/4,b=3/4\), \(r=1\),
\begin{equation}
 g(A(e_{16}+e_1),e_{16})=2,\qquad
 g(A(e_{16}-e_1),e_{16})=1/2,\qquad
 g(A(e_{16}\pm e_1),Ae_{16})=1 .
 \label{der:relativity:doppler:reject}
\end{equation}
The opposite sign of the direction changes the scale read;
a joint action does not. For \(n=e_2\) and \(n=e_3\), the
same scale ratio \(a\) is obtained despite distinct directions.
All these tests concern defined coefficient operations. No
oscillation frequency has been assigned to the scale.

\subsection*{Signed reads, full momentum components and the scalar shell}
\label{der:relativity:shell}
For \hyperref[thm:relativity:shell]{the kinematic theorem},
start from the six orthonormal antipodal vectors in
\hyperref[der:clock:complex:basis]{the earlier paired basis}.
The marked chart is a signed permutation of those vectors:
\begin{equation}
 (w_1,w_2,w_3,Jw_1,Jw_2,Jw_3)
 =(f_1,f_5,-f_3,f_4,-f_2,f_0),\qquad
 U^4(w_1,w_2,w_3)=(w_2,w_3,w_1).
 \label{der:relativity:shell:chart}
\end{equation}
It is orthonormal and spans the whole \(N_-\).
The inverse coefficients are \(q_i=g_-(w_i,X)\),
\(p_i=g_-(Jw_i,X)\).
The earlier
\hyperref[eq:geometry:slices:spectra]{signed restriction spectrum}
gives \(\operatorname{Sym}(B_+)|_{N_-}=-I_{N_-}\).
With \(g_-\) the Euclidean coefficient pairing on this carrier,
the scalar reads are therefore
\begin{equation}
\begin{aligned}
 \mathcal E&=-\chi_+(X^2)=g_-(X,X)=q^{\mathsf T}q+p^{\mathsf T}p,\\
 m_R&=q^{\mathsf T}q-p^{\mathsf T}p,\qquad
 m_I=2q^{\mathsf T}p,\qquad
 z^{\mathsf T}z=m_R+i m_I .
\end{aligned}
\label{der:relativity:shell:metric}
\end{equation}
Indeed \(K_{\rm mom}\) acts on the pair of columns as \((q,-p)\),
while \(JK_{\rm mom}\) acts as \((p,q)\). This also fixes the
sign of the imaginary component.
For the negative ordered matrix, use the earlier Laurent
expression
\hyperref[eq:clock:forms:spectra]{Eq.~\ref*{eq:clock:forms:spectra}}
in the stated chart. The entry in row \(i\), column \(j\) is
\(\chi_-\) of the corresponding ordered basis product.
Its two diagonal blocks are symmetric and the mixed blocks equal
the same skew matrix:
\begin{equation}
 [B_-]_{\rm mom}=
 \begin{pmatrix}C_{11}&T\\T&C_{22}\end{pmatrix},\qquad
 \begin{aligned}
 C_{11}&=\begin{pmatrix}-1&-2&-2\\-2&-1&-2\\-2&-2&-1\end{pmatrix},\\
 C_{22}&=\begin{pmatrix}-1&2&2\\2&-1&2\\2&2&-1\end{pmatrix},\\
 T&=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
 \end{aligned}
 \label{der:relativity:shell:negative}
\end{equation}
For example \(w_1=(e_5-e_{11})/\sqrt2\) and
\(Jw_2=-(e_6-e_{12})/\sqrt2\). The mixed entry is
\(-(\chi_-(e_5e_6)-\chi_-(e_5e_{12})
-\chi_-(e_{11}e_6)+\chi_-(e_{11}e_{12}))/2=1\).
The other two cyclic mixed entries follow from the
even-clock covariance of \(U^4\) and the indicated cyclic chart;
the reverse entries have opposite sign. The two diagonal blocks
follow from the same signed ordered table in their respective
odd and even addresses; the diagonal squares give \(-1\).
Thus the skew and symmetric information in the original ordered
reading has not been equated.

The commutator in the statement requires the negative ordered
matrix, not its symmetric part. Expanding the two orders using
\(T^{\mathsf T}=-T\) gives
\begin{equation}
\begin{aligned}
 \chi_-(X(K_{\rm mom}X))&=q^{\mathsf T}C_{11}q-p^{\mathsf T}C_{22}p-2q^{\mathsf T}Tp,\\
 \chi_-((K_{\rm mom}X)X)&=q^{\mathsf T}C_{11}q-p^{\mathsf T}C_{22}p+2q^{\mathsf T}Tp,\\
 \Omega(X)&=2q^{\mathsf T}Tp
 =2\sum_{i=1}^3(q\times p)_i .
\end{aligned}
\label{der:relativity:shell:omega}
\end{equation}
All displayed products are binary products with the indicated parentheses.
The support of \(w_i,Jw_i\) lies entirely in the indicated
residue class \(r\equiv i\pmod3\).
Consequently \(R_i^{\rm mom}\) acts on each of \(q,p\) by the
diagonal sign matrix with only its \(i\)-th sign negative.
It commutes with \(J,K_{\rm mom}\).
In the three alternating minors, the minor omitting \(i\)
retains its sign; the other two change sign. Therefore
\begin{equation}
 \Omega(R_i^{\rm mom}X)=2(q\times p)_i
   -2\sum_{j\ne i}(q\times p)_j,\qquad
 \frac{\Omega(X)+\Omega(R_i^{\rm mom}X)}2=2(q\times p)_i .
 \label{der:relativity:shell:signs}
\end{equation}
This recovers all three entries, not just their sum.
Now apply the already proved coefficient
\hyperref[FR02_NEW_S007_C0006_E01]{Lagrange identity}
to \(q,p\), with the same marked order. Expanding the difference
of squares and substituting that identity yields
\begin{equation}
\begin{aligned}
 \mathcal E^2-\|\mathbf P\|^2
 &=(\|q\|^2+\|p\|^2)^2-4\|q\times p\|^2\\
 &=(\|q\|^2-\|p\|^2)^2+4(q^{\mathsf T}p)^2
 =m_R^2+m_I^2=\mathcal M_{\rm kin}^2.
\end{aligned}
\label{der:relativity:shell:identity}
\end{equation}
No new proof of Lagrange's identity is required.
Since \(\mathcal E\ge0\) and \(\mathcal M_{\rm kin}^2\ge0\), the output
has \(\mathcal E\ge\|\mathbf P\|\), and belongs to the
chosen closed cone. Use the earlier full square formula:
\begin{equation}
 \left(\mathcal E e_{16}+\sum_iP_i e_i\right)^2
 =\mathcal M_{\rm kin}^2 e_0+2\mathcal E\sum_iP_i e_i .
 \label{der:relativity:shell:carrier}
\end{equation}
This establishes the typed coefficient relation, not a raw
homomorphism from the input slice.

For \hyperref[prop:relativity:shell:loss]{the obstructions},
substitution of the two unit chart vectors and their multiples
gives
\begin{equation}
\begin{array}{c|rrrr}
 X&\mathcal E&\mathbf P& m_R& m_I\\ \hline
 w_1&1&0&1&0\\
 Jw_1&1&0&-1&0\\
 2w_1&4&0&4&0
\end{array}
\label{der:relativity:shell:loss}
\end{equation}
The first two have \(\mathcal M_{\rm kin}=1\) yet distinct phase
information. The third gives the quadratic nonadditivity.
The states \(w_1\pm Jw_2\) have opposite alternating minors.
Their mixed raw terms cancel by antisymmetry of the mixed
blocks in both ordered characters (the positive symmetric
block is zero). Each unit chart vector squares to \(-e_0\),
from its two negative basis squares and the forbidden antipodal
window. Hence
\begin{equation}
 (w_1+Jw_2)^2=(w_1-Jw_2)^2=-2e_0,\qquad
 \mathcal E=2,\quad\mathbf P=(0,0,\pm2)^{\mathsf T},\quad
 \mathcal M_{\rm kin}=0 .
 \label{der:relativity:shell:opposite}
\end{equation}
Finally, for the stated two positive null outputs,
use the already established form and its polarization:
\begin{equation}
\begin{aligned}
 q_0^{\rm sq}\big(r(e_{16}+n)+s(e_{16}+n')\big)
 &=(r+s)^2-\|rn+sn'\|^2\\
 &=2rs(1-\langle n,n'\rangle).
\end{aligned}
\label{der:relativity:shell:null-sum}
\end{equation}
It is zero for coincident directions, \(4rs\) for opposite
directions, and positive for other distinct directions.
This is addition on the output carrier, not a statement of
energy conservation for the quadratic input readings.

\subsection*{Exterior-pair comparison and the clock obstruction}
\label{der:relativity:triads}
For \hyperref[thm:relativity:triads]{the comparison theorem},
use the earlier oriented arm basis \(\zeta_i\), the added
\(b_i^{\rm Lor}\) and the already established \(G\).
The six alternating basis pairs are linearly independent in
the ordinary exterior square of the four-dimensional vector
space. Evaluating the defining two-by-two determinant pairing
gives
\begin{equation}
 g_2(\zeta_i,\zeta_j)=\delta_{ij},\quad
 g_2(b_i^{\rm Lor},b_j^{\rm Lor})=-\delta_{ij},\quad
 g_2(\zeta_i,b_j^{\rm Lor})=0 .
 \label{der:relativity:triads:gram}
\end{equation}
For example the positive diagonal entry is
\(g(e_2,e_2)g(e_3,e_3)-g(e_2,e_3)^2=1\);
the negative entry is \(g(e_{16},e_{16})g(e_i,e_i)=-1\).
In the normalized \(f_0,\ldots,f_5\) basis, use
\hyperref[eq:geometry:slices:exchange]{the centered symmetric form}
and the earlier ordered Laurent matrix
\hyperref[eq:clock:forms:spectra]{Eq.~\ref*{eq:clock:forms:spectra}}.
The symmetric difference in this basis is
\begin{equation}
 [S_{\rm pair}]_f=
 \begin{pmatrix}
 0&0&-2&0&2&0\\
 0&0&0&2&0&-2\\
 -2&0&0&0&-2&0\\
 0&2&0&0&0&2\\
 2&0&-2&0&0&0\\
 0&-2&0&2&0&0
 \end{pmatrix}.
 \label{der:relativity:triads:rim}
\end{equation}
This is the existing centered form expressed on the earlier
orthonormal antipodal frame, not a new spectral proof.
For example the \((0,2)\) entry is
\(-2\) from the signed symmetric difference at the four
ordered antipodal products (each normalized by \(1/2\));
the other entries follow by the same matrix restriction.
Multiplication gives eigenvectors \(u_1,u_2,u_3\) with
eigenvalues \(4,2,2\), respectively.
Their Euclidean squared norms are \(1/4,1/2,1/2\);
they are mutually orthogonal by their displayed coefficients.
By the earlier anticommutation relation, \(Ju_i\) has the
opposite eigenvalue and the same Euclidean norm. The positive
and negative eigenspaces of a real symmetric matrix are
orthogonal, and \(J\) is orthogonal. Thus
\begin{equation}
 u_i^{\mathsf T}S_{\rm pair}u_j=\delta_{ij},\quad
 (Ju_i)^{\mathsf T}S_{\rm pair}Ju_j=-\delta_{ij},\quad
 u_i^{\mathsf T}S_{\rm pair}Ju_j=0 .
 \label{der:relativity:triads:comparison}
\end{equation}
The six vectors are independent, hence form a full basis of
\(N_-\). Mapping them to the six displayed exterior basis
vectors preserves the two Gram matrices, proving bijectivity
and the stated comparison for arbitrary inputs.
For the oriented two-form star on this exterior coefficient
space, use its defining pairing with the stated volume
\(\mathrm{vol}=e_{16}\wedge e_1\wedge e_2\wedge e_3\).
The wedge products \(b_i^{\rm Lor}\wedge\zeta_j
=\zeta_j\wedge b_i^{\rm Lor}=\delta_{ij}\mathrm{vol}\),
together with Eq.~\ref{der:relativity:triads:gram}, give
the signs in the statement. On each of the two kinds of basis
vector,
\begin{equation}
\begin{aligned}
 T_{\rm pair}Ju_i&=b_i^{\rm Lor}=\star\zeta_i,\\
 T_{\rm pair}J(Ju_i)&=-\zeta_i=\star b_i^{\rm Lor}.
\end{aligned}
\label{der:relativity:triads:star}
\end{equation}
These basis identities verify the stated intertwiner, without
identifying a general exterior connection with the internal clock.

For \hyperref[prop:relativity:triads:fixed]{the fixed-pair
proposition}, substitute the earlier third-axis boost in each
ordered wedge. For instance
\((ae_{16}+be_3)\wedge e_1=ab_1^{\rm Lor}+b\zeta_2\).
Expanding all six gives
\begin{equation}
\begin{aligned}
 b_1^{\rm Lor}&\mapsto ab_1^{\rm Lor}+b\zeta_2,
 &\zeta_2&\mapsto bb_1^{\rm Lor}+a\zeta_2,\\
 b_2^{\rm Lor}&\mapsto ab_2^{\rm Lor}-b\zeta_1,
 &\zeta_1&\mapsto -bb_2^{\rm Lor}+a\zeta_1,\\
 b_3^{\rm Lor}&\mapsto (a^2-b^2)b_3^{\rm Lor}=b_3^{\rm Lor},
 &\zeta_3&\mapsto\zeta_3 .
\end{aligned}
\label{der:relativity:triads:action}
\end{equation}
The two mixed blocks preserve the signed two-by-two Gram
matrices because \(a^2-b^2=1\). On the fixed pair the action
is the identity. The displayed signs also give commutation
with the star by applying each side to all six basis vectors.
The eigenvalues of each mixed block are \(a+b,a-b\), neither
equal to one if \(b\ne0\), so
\begin{equation}
 \ker(A^{\wedge2}-I)=\operatorname{span}(b_3^{\rm Lor},\zeta_3),
 \quad\operatorname{rank}(A^{\wedge2}-I)=4 .
 \label{der:relativity:triads:fixed}
\end{equation}
The conjugate by \(T_{\rm pair}\) therefore fixes exactly the
corresponding pair in \(N_-\); the induced signed form and
the quarter-pair map are preserved. Cyclically relabeling
the chosen axis gives the other fixed pairs, so no pair is
fixed by all these boosts.
To check the actual clock on the selected pair, express the
four columns in the normalized antipodal frame.
Multiplying all four by \(\sqrt{12}\) gives
\begin{equation}
 \sqrt{12}[u_3,Ju_3,U^2u_3,U^2Ju_3]_f=
 \begin{pmatrix}
 0&-1&0&1\\-1&0&-2&0\\0&-2&0&-1\\
 1&0&-1&0\\0&-1&0&-2\\2&0&1&0
 \end{pmatrix},\qquad
 \det M_{0:3}=9 .
 \label{der:relativity:triads:clock}
\end{equation}
Here \(M_{0:3}\) denotes the first four rows of the displayed
integer matrix. A nonzero minor gives rank four, ruling out
invariance of the selected two-plane under \(U^2\).
Lastly, keeping the full ordered matrices instead of the
symmetric difference yields
\begin{equation}
 f_0^{\mathsf T}(B_--B_+)f_3=-2,\qquad
 f_3^{\mathsf T}(B_--B_+)f_0=2 .
 \label{der:relativity:triads:ordered}
\end{equation}
For these normalized antipodal vectors
\(f_0f_3=e_0+e_{16}\) and \(f_3f_0=-e_0-e_{16}\).
Thus their difference of characters is nonzero with opposite
sign. The pullback of the symmetric \(g_2\) by any linear
map is symmetric, so it cannot equal this ordered form.
The ordered data remain available; the comparison theorem
is restricted to their symmetric difference.

\subsection*{Spectral comparison of response and boost}
For \hyperref[prop:relativity:response:spectrum]{the spectral proposition},
use the fixed conductance response of
\hyperref[thm:damping:multiscale:source]{the selected MSD theorem}
and the spectral functional calculus already proved for
\hyperref[prop:damping:comparison:semigroup]{the comparison semigroup}.
Writing \(d_j\ge0\) for the eigenvalues of \(D\), apply that result:
\begin{equation}
 \operatorname{spec}(\exp(-uD))=\{\exp(-ud_j):j=1,\ldots,12\}
 \subset(0,1],\qquad u>0.
 \label{der:relativity:response:spectrum}
\end{equation}
Any invariant real subspace has a restricted operator whose
eigenvalues are among these eigenvalues: extend a basis of the
subspace to the whole space and use the block triangular
characteristic determinant. In contrast the previously proved
axial spectrum is \((e^\rho,e^{-\rho},1,1)\).
On the exterior square the eigenvalues are the pairwise
products of these four eigenvalues, because wedges of the
four eigenvectors form an exterior basis. Therefore
\begin{equation}
 \max\operatorname{spec}(A_n)=e^{|\rho|}>1,\qquad
 \max\operatorname{spec}(A_n^{\wedge2})=e^{|\rho|}>1
 \quad(\rho\ne0).
 \label{der:relativity:response:similarity}
\end{equation}
Similarity preserves the characteristic polynomial, giving the
claimed contradiction. The separate address ladder has eigenvalues
\(\beta_\Lambda^{4+r}>1\) for all original rim addresses; on every
invariant subspace its eigenvalues remain a subset of this list.
The complete nonidentity axial actions each have an eigenvalue
\(e^{-|\rho|}<1\), excluding that comparison as well. No invariant-subspace assumption is
made for a particular rim slice; if it fails, a restriction
as an endomorphism is already unavailable. The identity case
\(\rho=0\) is not excluded by this spectral argument. For the stronger neutral-line statement let \(L\) be a real
invariant subspace of \(S_D(u)\), \(u>0\), and \(A_L\) its
restriction in any basis of \(L\). If a nondegenerate symmetric
matrix \(H_{\rm met}\) satisfies \(A_L^{\mathsf T}H_{\rm met}A_L=H_{\rm met}\),
taking determinants yields
\begin{equation}
 (\det A_L)^2=1,\qquad
 \operatorname{spec}(A_L)\subset(0,1],\qquad
 \det A_L=\prod_j\nu_j=1 .
 \label{der:relativity:response:neutral}
\end{equation}
Here \(\nu_j\) denotes a local eigenvalue of \(A_L\).
Every factor must equal one. The restriction is diagonalizable:
the symmetric ambient matrix restricts to a symmetric operator
in the inherited Euclidean metric on the invariant subspace.
Hence \(A_L=I_L\). Since \(\exp(-ud_j)=1\) holds exactly when
\(d_j=0\), the subspace lies in the earlier neutral line
\(\ker D=\mathbb R\mathbf1\). This also covers the zero subspace.
The fixed-weight spectrum and the neutral-line conclusion are
unchanged by a simultaneous coordinate change. No uniform
replacement of the conductances has been made.

\subsection*{Record rank and lost signed phase}
For \hyperref[prop:relativity:record:rank]{the rank proposition},
apply the earlier complete classification
\hyperref[eq:bridges:integrated:records]{Eq.~\ref*{eq:bridges:integrated:records}}
on the unchanged twelve-dimensional rim.
For a linear record \(R_0\) and a bijective linear map \(T\)
on its output, injectivity of \(T\) yields
\begin{equation}
 \ker(TR_0)=\ker R_0,\qquad
 \operatorname{rank}(TR_0)=\operatorname{rank}R_0
 \in\{0,1,11,12\}
 \quad\text{if both induced actions exist}.
 \label{der:relativity:record:rank}
\end{equation}
The two stated intermediate ranks are excluded. The
antipodal record has rank six by the earlier orthonormal
basis of \(N_-\); extending its reader to the full rim by
the six signed antipodal differences has kernel \(N_+\).
The four diagonal record has rank four by its disjoint
supports. No proof of the general classification is repeated.
For \hyperref[prop:relativity:record:phase]{the phase proposition},
reuse the exact evaluations of
\hyperref[der:relativity:shell:loss]{Eq.~\ref*{der:relativity:shell:loss}}:
\begin{equation}
 (\mathcal E,\mathbf P,\mathcal M_{\rm kin})(w_1)
 =(\mathcal E,\mathbf P,\mathcal M_{\rm kin})(Jw_1)
 =(1,0,1),\qquad m_R(w_1)-m_R(Jw_1)=2.
 \label{der:relativity:record:phase}
\end{equation}
If a function recovered \(m_R\) from the triple, it would
assign two distinct values to the same argument, impossible.
For a nonlinear response factorization a separate necessary
condition is constancy of the output record after the response
on each input fibre, together with a defined output on the
response image. Equality of two input records alone proves
neither condition. No nonlinear response obstruction is
inferred from the linear rank theorem.

For \hyperref[thm:relativity:record:clock]{the clock theorem},
use the full chart of
\hyperref[der:relativity:shell:chart]{Eq.~\ref*{der:relativity:shell:chart}}.
Since \(U=U^4J^{-1}\) on \(N_-\) and \(J^2=-I\), the
first factor cycles the three marked pairs while the second
takes \((q,p)\) to \((p,-q)\). Thus
\begin{equation}
 (q,p)\longmapsto(C_{\rm cyc}p,-C_{\rm cyc}q),\qquad
 z\longmapsto-iC_{\rm cyc}z .
 \label{der:relativity:record:clock-chart}
\end{equation}
The cyclic permutation is orthogonal with determinant one.
It preserves the Euclidean norms and the oriented cross
product; this follows by cyclically permuting the three
coordinate minors. Using the earlier kinematic formulas,
\begin{equation}
 \begin{aligned}
 \mathcal E(UX)&=\|p\|^2+\|q\|^2=\mathcal E(X),\\
 \mathbf P(UX)&=2(C_{\rm cyc}p)\times(-C_{\rm cyc}q)
                 =C_{\rm cyc}\mathbf P(X),\\
 (z')^{\mathsf T}z'&=-z^{\mathsf T}z,\qquad
 \mathcal M_{\rm kin}(UX)=\mathcal M_{\rm kin}(X).
 \end{aligned}
 \label{der:relativity:record:clock-action}
\end{equation}
The real and imaginary parts both change sign, proving the
signed-phase relation. The induced action on the reduced
triple has period dividing three; this does not reduce the
period of the original clock on its complete carrier.

For \hyperref[prop:relativity:record:budget]{the budget proposition},
the specified two inputs have \(p=0\) and respectively
\(q=(1,1,0)^{\mathsf T}\), \(q=(1,-1,0)^{\mathsf T}\).
Substitute in the previously derived signed reads:
\begin{equation}
 (\mathcal E,\mathbf P,\mathcal M_{\rm kin},m_R,m_I)(X)
 =(\mathcal E,\mathbf P,\mathcal M_{\rm kin},m_R,m_I)(Y)
 =(2,0,2,2,0).
 \label{der:relativity:record:budget-fibre}
\end{equation}
The source-fixed edge profile of
\hyperref[def:damping:source:weight]{the positive coefficient definition}
has \(m_{d,r}=\gamma_\Lambda^{8+r+[r+d]_{12}-32d}\).
The support of \(w_1\) consists of addresses \(1,7\)
with coefficients \(1/\sqrt2,-1/\sqrt2\); that of \(w_2\)
consists of \(5,11\) with the same signs.
The cross pairs \((1,5),(7,11)\) are distance four, with
exponents \(-114,-102\), respectively. The cross pairs
\((11,1),(5,7)\) are distance two, both with exponent \(-44\).
All four are admitted; no forbidden window is used.
The off-diagonal response entries are the negatives of these
weights, so
\begin{equation}
 \begin{aligned}
 w_1^{\mathsf T}Dw_2
 &=\tfrac12(D_{1,5}-D_{1,11}-D_{7,5}+D_{7,11})\\
 &=\gamma_\Lambda^{-44}
 -\tfrac12(\gamma_\Lambda^{-102}+\gamma_\Lambda^{-114})>0.
 \end{aligned}
 \label{der:relativity:record:budget-edges}
\end{equation}
The strict sign follows from \(\gamma_\Lambda>1\), since
each of the last two powers is strictly smaller than
\(\gamma_\Lambda^{-44}\).
Use the earlier coefficient-square budget
\hyperref[thm:damping:comparison:budget]{theorem} for the selected
comparison. Symmetry of \(D\) gives
\begin{equation}
 \begin{aligned}
 X^{\mathsf T}DX-Y^{\mathsf T}DY&=4w_1^{\mathsf T}Dw_2,\\
 \left.\frac{d}{du}
 (\|S_D(u)X\|^2-\|S_D(u)Y\|^2)\right|_{u=0}
 &=-2(X^{\mathsf T}DX-Y^{\mathsf T}DY)=-8w_1^{\mathsf T}Dw_2<0.
 \end{aligned}
 \label{der:relativity:record:budget-derivative}
\end{equation}
The initial norms agree, so differentiability implies unequal
full-rim squared norms for sufficiently small positive \(u\).
No factorization of this budget through the equal initial
reads exists. This says nothing about an undefined extension
of the kinematic read off \(N_-\); all twelve coefficients
are retained during the response comparison.

\subsection*{Nonuniqueness under the form criterion}
For \hyperref[prop:relativity:scope:selection]{the selection proposition},
fix any unit arm \(n\). By
\hyperref[eq:relativity:rapidity]{the rapidity parameterization}
and \hyperref[eq:relativity:axes]{the axial formula}, every
real \(\rho\) gives an admissible proper positive-sheet action.
On the nonzero null vector \(e_{16}+n\) the actions read
\begin{equation}
 A_n(\cosh\rho,\sinh\rho)(e_{16}+n)=e^\rho(e_{16}+n),
 \quad e^\rho=e^\sigma\Longleftrightarrow \rho=\sigma .
 \label{der:relativity:scope:selection}
\end{equation}
Thus these actions are pairwise distinct. The zero parameter
gives the identity, while the earlier exact raw-square
obstruction \hyperref[der:relativity:axes:raw]{Eq.~\ref*{der:relativity:axes:raw}}
excludes every nonzero parameter from extending to a raw
automorphism with that action. The common interval-preservation
condition alone cannot select one parameter. This is a
nonuniqueness statement about the declared family, not a
claim that every possible additional algebraic selection rule
is impossible.

\clearpage

\clearpage
\section{Complete derivations: quantum structures from the rim}
\label{app:quantum:rim}
\subsection*{Derivations: raw closure and selection of observations}
\paragraph{Cross-sector raw products.} Proof of \hyperref[prop:quantum:carrier:raw]{the proposition}. The even clock automorphism follows from \hyperref[thm:clock:two-tick:raw]{the two-tick theorem}. All rim--rim products lie in \(C_{\rm anc}\), which \(U\) fixes. For \(x\in N_+\) and \(y\in N_-\), bilinearity gives
\begin{equation}
xy=U^6(xy)=(U^6x)(U^6y)=-xy,\qquad yx=U^6(yx)=-yx.
\label{der:quantum:carrier:cross}
\end{equation}
Over the reals these products are zero. For the concrete negative-sector vector, the forbidden antipodal raw products give
\begin{equation}
(e_4-e_{10})^2=e_4^2-e_4e_{10}-e_{10}e_4+e_{10}^2=-2e_0 .
\label{der:quantum:carrier:square}
\end{equation}
The nonzero anchor result is outside the rim.

\paragraph{Row replacement.} Proof of \hyperref[prop:quantum:carrier:rows]{the proposition}. The full matrices and inverse have already been derived in \hyperref[der:clock:18:matrix]{the six-port derivation}. Restrict the window-two rows to phases 0 through 5 in the same ordered basis. They have rank at most four by the previous window theorem. The first four independent rows remain present (their independence also follows from the invertible original six-row matrix). Consequently
\begin{equation}
\operatorname{rank}\begin{pmatrix}\mathscr T_2|_{0:3}\\\mathscr T_2|_{4:5}\end{pmatrix}=4,\quad
\ker\begin{pmatrix}\mathscr T_2|_{0:3}\\\mathscr T_2|_{4:5}\end{pmatrix}=\Phi_4 .
\label{der:quantum:carrier:rows}
\end{equation}
Here the rows are restricted to \(N_-\). The kernel equality follows by inclusion and equal dimension. This is an explicit rejection of a row replacement, not a general claim that equal rank guarantees equal retained information.

\subsection*{Derivations: the complex clock action}
\paragraph{Complex matrix.} Proof of \hyperref[thm:quantum:complex:tick]{the theorem}. The real basis and the sign of complex multiplication are fixed by \hyperref[der:clock:complex:basis]{Eq.~\ref*{der:clock:complex:basis}}. Direct address transport gives
\begin{equation}
Uf_0=f_1,\quad Uf_1=f_2,\quad Uf_2=f_3=Jf_0,
\qquad UJf_j=JUf_j\quad(0\leq j\leq2).
\label{der:quantum:complex:action}
\end{equation}
Thus the last complex column is \(i\) times the first complex basis vector. Each column has norm one and the columns are orthogonal; this proves unitarity in the Hermitian convention of the clock theorem. The determinant of the displayed complex companion matrix is \(t^3-i\). The first complex basis vector is cyclic because its first three iterates are the three complex basis vectors. Likewise its first six real iterates are the six real basis vectors, and \(U^6=-I\) on their span. Hence the real and complex minimal polynomials and dimensions are
\begin{equation}
m_{\mathbb R}(t)=t^6+1,\quad m_{\mathbb C}(t)=t^3-i,\quad
\dim_{\mathbb R}\mathbb R[U|_{N_-}]=6,\quad \dim_{\mathbb C}\mathbb C[U|_{N_-}]=3.
\label{der:quantum:complex:polynomial}
\end{equation}
The dimensions follow by polynomial division and independence of the iterates. The matrix family generated by the single clock commutes, so it cannot equal the noncommutative full endomorphism algebra.

\subsection*{Derivations: the raw positive form}
\paragraph{Restriction of the symmetric positive-character matrix.} Proof of \hyperref[thm:quantum:forms:raw]{the theorem}. The raw symmetric matrix is the previously defined \(S_{\rm addr}=-I+U^2+U^{-2}+U^4+U^{-4}\); it is half of the symmetric double of the ordered positive reader. On \(N_-\), \(U^6=-I\) implies \(U^4=-U^{-2}\) and \(U^{-4}=-U^2\). Hence
\begin{equation}
S_{\rm addr}|_{N_-}=-I_{N_-},\qquad \tfrac12\chi_+(xy+yx)=x^{\mathsf T}S_{\rm addr}y=-x^{\mathsf T}y.
\label{der:quantum:forms:restriction}
\end{equation}
The coefficient basis used on the full rim is orthonormal. Equivalently the unnormalized antipodal basis has Gram \(2I_6\); the normalized \(f_j\) basis has Gram \(I_6\). These two conventions must not be interchanged. Applying the same identity to \((Jx,y)\) is lawful because \(J(N_-)=N_-\), and gives
\begin{equation}
\omega(x,y)=-\tfrac12\chi_+((Jx)y+y(Jx)),\qquad h=g_-+i\omega.
\label{der:quantum:forms:raw-h}
\end{equation}
The sign convention, positivity and nondegeneracy are already proved in the clock compatibility theorem. No identification of \(Q_+\) with its symmetric part as an ordered bilinear form is made.

\subsection*{Derivations: phase loss and the real moment}
\paragraph{Signed witness.} Proof of \hyperref[thm:quantum:phase:witness]{the theorem}. In the raw expansion of \(x\), opposite addresses multiply to zero; the four diagonal squares sum to \(-4e_0\) before division by four. The two ordered pairs \((e_4,e_6)\), \((e_{10},e_{12})\) and their reverses contribute \(4e_{16}\); the other distance-four pairs contribute \(-4e_0\) after their input signs. For \(y=(e_7-e_{13}+e_9-e_{15})/2\), the pairs \((e_7,e_9)\), \((e_{13},e_{15})\) and their reverses contribute \(4e_0\); the pairs \((e_7,e_{15})\), \((e_9,e_{13})\) and their reverses contribute \(-4e_{16}\). The four diagonal squares still contribute \(-4e_0\). Thus
\begin{equation}
4x^2=-8e_0+4e_{16},\qquad 4y^2=-4e_{16}.
\label{der:quantum:phase:squares}
\end{equation}
Both norms are one by the coefficient metric, and \(z(y)=iz(x)\). For any complex linear functional \(\ell\), and any real phase \(\theta\),
\begin{equation}
|\ell(\exp(i\theta)z)|^2=|\ell(z)|^2,\quad
\rho(\exp(i\theta)z)=\rho(z),\quad \sigma_{\rm ph}(\exp(i\theta)z)=\exp(2i\theta)\sigma_{\rm ph}(z).
\label{der:quantum:phase:orbit}
\end{equation}
Substitute \(\theta=\pi/2\) and evaluate the two anchor readers of the raw squares. The sign difference survives although all absolute complex linear probes agree.

\paragraph{Matrix decomposition.} Proof of \hyperref[thm:quantum:phase:moment]{the theorem}. Expand \(z=q+ip\), \(\rho=qq^{\mathsf T}+pp^{\mathsf T}+i(pq^{\mathsf T}-qp^{\mathsf T})\) and \(\sigma_{\rm ph}=qq^{\mathsf T}-pp^{\mathsf T}+i(qp^{\mathsf T}+pq^{\mathsf T})\). With \(A\) Hermitian and \(B\) symmetric define
\begin{equation}
\mathcal R_{\rm mom}(A)=\begin{pmatrix}\Re A&-\Im A\\\Im A&\Re A\end{pmatrix},\qquad
\mathcal A_{\rm mom}(B)=\begin{pmatrix}\Re B&\Im B\\\Im B&-\Re B\end{pmatrix}.
\label{der:quantum:phase:blocks}
\end{equation}
The real representation of \(J\) is \(\begin{psmallmatrix}0&-I\\I&0\end{psmallmatrix}\). Block substitution gives the moment formula. On any symmetric real six-by-six matrix \(T\), the involution \(T\mapsto JTJ^{\mathsf T}\) gives mutually complementary subspaces. A matrix commuting with \(J\) is symmetric precisely when its real diagonal block is symmetric and its off-diagonal block skew; the anticommuting symmetric matrices have two symmetric blocks. Therefore
\begin{equation}
\dim_{\mathbb R}\operatorname{Sym}^2(\mathbb R^6)=21=9+12,
\qquad 9=6+3,\qquad12=6+6.
\label{der:quantum:phase:split}
\end{equation}
These are dimensions of linear moment spaces, not counts of independent observables on a pure state. For nonzero \(x,w\), equality of real outer products forces their one-dimensional real ranges equal, so \(w=ax\) for a real scalar \(a\), and equality forces \(a^2=1\). The analogous argument on complex columns gives
\begin{equation}
ww^{\mathsf T}=xx^{\mathsf T}\iff w=\pm x,\qquad
vv^\dagger=zz^\dagger\iff v=\exp(i\theta)z\quad (z\ne0).
\label{der:quantum:phase:fibre}
\end{equation}
Thus a quadratic record still cannot recover the overall real sign; a density record loses the entire complex phase. This conclusion uses only exact linear algebra on the declared carrier.

\subsection*{Derivations: complex restrictions of left-generated operators}
\paragraph{From real rim units to the complex restriction.} Proof of \hyperref[thm:quantum:operators:envelope]{the theorem}. Use the already proved four-left-word rim units \(F^L_{s,r}\) of \hyperref[eq:clock:24:units]{Eq.~\ref*{eq:clock:24:units}}. On the real rim basis their entries are the standard coordinate units. Any outer product of normalized rim vectors therefore has the exact representation
\begin{equation}
f_a f_b^{\mathsf T}=\sum_{s,r=0}^{11}(f_a)_s(f_b)_r F^L_{s,r},\quad 0\leq a,b\leq5.
\label{der:quantum:operators:extension}
\end{equation}
This extension vanishes on the orthogonal complement of its input covector's vector \(f_b\) in the rim; in particular the two half-period sectors remain distinct. Each such map takes \(N_-\) into \(N_-\). The earlier clock theorem gives \(U\) in the left envelope; composing with its third power induces \(J\) on this subspace. Using \(Jf_j=f_{j+3}\), \(Jf_{j+3}=-f_j\), the sums in the theorem give
\begin{equation}
\mathsf M^{\mathbb C}_{jk}J=J\mathsf M^{\mathbb C}_{jk},\quad
\mathsf M^{\mathbb C}_{jk}f_l=\delta_{kl}f_j,\quad
\mathsf M^{\mathbb C}_{jk}\mathsf M^{\mathbb C}_{lm}=\delta_{kl}\mathsf M^{\mathbb C}_{jm}.
\label{der:quantum:operators:units}
\end{equation}
Every commuting real matrix has block form in the paired basis:
\begin{equation}
TJ=JT\iff T=\begin{pmatrix}A&-B\\B&A\end{pmatrix}
=\sum_{j,k=0}^2(A_{jk}\mathsf M^{\mathbb C}_{jk}+B_{jk}J\mathsf M^{\mathbb C}_{jk}),\qquad A,B\in M_3(\mathbb R).
\label{der:quantum:operators:centralizer}
\end{equation}
The coefficients are unique and all eighteen generators have actual left-envelope lifts. This proves equality, rather than only an upper bound on the dimension. No proof of the preceding real rim envelope has been duplicated.

\paragraph{Rejection of a real-linear substitute.} Proof of \hyperref[prop:quantum:operators:boundary]{the proposition}. The real map with matrix \(T=\operatorname{diag}(I_3,-I_3)\) is an isometry preserving \(N_-\). Nevertheless
\begin{equation}
TJ=-JT,\qquad TJf_0=-f_3\ne f_3=JTf_0.
\label{der:quantum:operators:reject}
\end{equation}
Thus even a norm-preserving real operator is not necessarily complex-linear. A condition on the actual action on the carrier, rather than equality of matrix sizes or real norms, is necessary.

\subsection*{Derivations: finite clock spectrum and Hermitian polynomial}
\paragraph{Eigenvectors.} We prove \hyperref[thm:quantum:spectrum:clock]{the exact spectral claim}. In the complex orthonormal address frame the restricted clock is the matrix \(C_{\rm clk}=\begin{psmallmatrix}0&0&i\\1&0&0\\0&1&0\end{psmallmatrix}\), by the earlier three-complex-coordinate construction. The equation \(C_{\rm clk}(a,b,c)^{\mathsf T}=\nu(a,b,c)^{\mathsf T}\) is the explicit system \(ic=\nu a\), \(a=\nu b\), \(b=\nu c\). For \(c=1\), it yields \(b=\nu\), \(a=\nu^2\), and the compatibility equation \(\nu^3=i\). The three roots are \(\nu_m=\exp(i\pi/6)\zeta^m\). Their moduli are one. Therefore
\begin{equation}
C_{\rm clk}(\nu_m^2,\nu_m,1)^{\mathsf T}=\nu_m(\nu_m^2,\nu_m,1)^{\mathsf T},\qquad
\|(\nu_m^2,\nu_m,1)\|^2=3.
\label{der:quantum:spectrum:eigen}
\end{equation}
\paragraph{Mutual orthogonality.} For distinct \(m,n\), \(r=\nu_m^{-1}\nu_n=\zeta^{n-m}\ne1\) obeys \(r^3=1\) and \(1+r+r^2=0\). With the first argument conjugated, the eigenvector product reduces to the same three-term sum. Thus
\begin{equation}
\psi_m^\dagger\psi_n=\frac{1+r+r^2}{3}=\delta_{mn},\qquad
\sum_m\psi_m\psi_m^\dagger=I_3.
\label{der:quantum:spectrum:orthogonal}
\end{equation}
The polynomial expression is checked on each eigenvector. If \(n=m\), each summand equals 1; otherwise the resulting sum is \((1+\zeta^{n-m}+\zeta^{2(n-m)})/3=0\). Since the eigenvectors form a basis, the operator equals the rank-one projector. Multiplying the resulting identity by the eigenvalues yields the spectral expansion:
\begin{equation}
\frac13\sum_{k=0}^2\nu_m^{-k}C_{\rm clk}^k\psi_n=\delta_{mn}\psi_n,\quad
P_m^{\rm sp}=\psi_m\psi_m^\dagger,\quad C_{\rm clk}=\sum_m\nu_m P_m^{\rm sp}.
\label{der:quantum:spectrum:polynomial}
\end{equation}
\paragraph{Hermitian clock polynomial.} The clock is orthogonal on the real rim, hence its complex restriction is unitary; \(C_{\rm clk}^\dagger=C_{\rm clk}^{-1}\). The self-adjoint polynomial \(C_{\rm clk}+C_{\rm clk}^{-1}\) acts on \(\psi_m\) by \(\nu_m+\overline{\nu_m}=2\cos(\pi/6+2\pi m/3)\), respectively \(\sqrt3,-\sqrt3,0\). Squaring gives eigenvalues \(3,3,0\), whence the desired zero eigenspace projector:
\begin{equation}
H_U\psi_m=2\cos(\pi/6+2\pi m/3)\psi_m,\quad
I-H_U^2/3=P_2^{\rm sp}=P_{\ker H_U}.
\label{der:quantum:spectrum:hermitian}
\end{equation}
This proof does not select a physical Hamiltonian, a time parameter or a coupling constant.

\subsection*{Derivations: adjoints and noncommutativity}
\paragraph{Real block classification.} We prove \hyperref[thm:quantum:adjoints:types]{the type theorem}. On the normalized paired real frame \((f_0,f_1,f_2,f_3,f_4,f_5)\), the complex structure is \(J=\begin{psmallmatrix}0&-I_3\\I_3&0\end{psmallmatrix}\). For a real block matrix \(T=\begin{psmallmatrix}A&C\\D&B\end{psmallmatrix}\), the condition \(TJ=JT\) reads \(C=-D\), \(B=A\). Therefore
\begin{equation}
TJ=JT\iff T=\begin{pmatrix}A&-B\\B&A\end{pmatrix},\qquad
z(Tx)=(A+iB)z(x),\quad A,B\in M_3(\mathbb R).
\label{der:quantum:adjoints:block}
\end{equation}
Here the letters \(A,B\) on the right denote the unique blocks; they are local and should not be confused with the raw arm matrices. The already proved raw positive Hermitian form agrees with the standard complex coordinate inner product. For \(Z_{\rm gen}=A+iB\), the adjoint is \(Z_{\rm gen}^\dagger=A^{\mathsf T}-iB^{\mathsf T}\). Equality \(Z_{\rm gen}=Z_{\rm gen}^\dagger\) means \(A\) is symmetric (six real parameters) and \(B\) is skew (three). Directly \(Z_{\rm gen}^\dagger Z_{\rm gen}=I\) is the unitarity identity, and the real matrix is orthogonal precisely in this case because it commutes with \(J\):
\begin{equation}
Z_{\rm gen}^\dagger=Z_{\rm gen}\iff A^{\mathsf T}=A,\ B^{\mathsf T}=-B,\qquad
Z_{\rm gen}^\dagger Z_{\rm gen}=I\iff T^{\mathsf T}T=I,\quad 6+3=9.
\label{der:quantum:adjoints:unitary}
\end{equation}
\paragraph{Explicit incompatible pair.} Proof of \hyperref[prop:quantum:adjoints:noncommuting]{the proposition}. The matrix units already obtained from the raw left-envelope satisfy \(\mathsf M_{jk}^{\mathbb C}\mathsf M_{lm}^{\mathbb C}=\delta_{kl}\mathsf M_{jm}^{\mathbb C}\) and \((\mathsf M_{jk}^{\mathbb C})^\dagger=\mathsf M_{kj}^{\mathbb C}\). Hence \(P_0^{\rm ad}=\mathsf M_{00}^{\mathbb C}\), \(T_{01}=\mathsf M_{01}^{\mathbb C}+\mathsf M_{10}^{\mathbb C}\) are Hermitian, whereas
\begin{equation}
[P_0^{\rm ad},T_{01}]=(\mathsf M_{01}^{\mathbb C})-(\mathsf M_{10}^{\mathbb C})\ne0,
\quad [P_0^{\rm ad},T_{01}]f_1=f_0\ne0.
\label{der:quantum:adjoints:comm}
\end{equation}
The last displayed action is an explicit nonzero witness. This uses an operator-composition identity, not reassociation of raw products.

\subsection*{Derivations: relative-phase interference}
\paragraph{Exact amplitude.} Proof of \hyperref[thm:quantum:interference:fringes]{the phase-readout theorem}. In the normalized complex address basis, \(\psi_m=(\nu_m^2,\nu_m,1)/\sqrt3\) and \(z_\theta=(1,\exp(i\theta),0)/\sqrt2\). The Hermitian form is conjugate-linear in the first slot. Writing \(\nu_m=\exp(i\alpha_m)\),
\begin{equation}
\psi_m^\dagger z_\theta=\frac{\exp(-2i\alpha_m)+\exp(i\theta-i\alpha_m)}{\sqrt6},\qquad
|\psi_m^\dagger z_\theta|^2=\frac{2+2\cos(\theta+\alpha_m)}6.
\label{der:quantum:interference:amplitude}
\end{equation}
The three angles differ by \(2\pi/3\), so their exponential sum is zero. Taking real parts shows that the sum of cosines vanishes for every real \(\theta\); hence the squared amplitudes sum to one. For the concrete pair \(\theta=0,\pi\), the \(m=0\) contributions are respectively \((1+\sqrt3/2)/3\) and \((1-\sqrt3/2)/3\), which differ by \(\sqrt3/3\). In both cases the address-coordinate intensities equal \((1/2,1/2,0)\):
\begin{equation}
\sum_{m=0}^2\cos(\theta+\alpha_m)=0,\quad
|\psi_0^\dagger z_0|^2-|\psi_0^\dagger z_{\pi}|^2=\frac{\sqrt3}{3}\ne0,\quad
|z_0|_{\rm ad}^2=|z_\pi|_{\rm ad}^2.
\label{der:quantum:interference:contrast}
\end{equation}
The equal-modulus example explicitly rejects any attempted reconstruction of the phase-spectral record from the address magnitudes alone.
\paragraph{Density and global phase.} Proof of \hyperref[prop:quantum:interference:global]{the proposition}. Direct complex outer-product multiplication gives the stated matrix; for any global phase the factors cancel because \(\exp(i\beta)\exp(-i\beta)=1\):
\begin{equation}
(\exp(i\beta)z)(\exp(i\beta)z)^\dagger=zz^\dagger,\quad
z_\theta z_\theta^\dagger=\tfrac12\begin{pmatrix}1&\exp(-i\theta)&0\\\exp(i\theta)&1&0\\0&0&0\end{pmatrix}.
\label{der:quantum:interference:density}
\end{equation}
This confirms that global and relative phase are logically different. The raw signed quadratic record need not be invariant under the same global complex phase; no apparatus claim is assigned to that fact.

\subsection*{Derivations: finite normalized states and ensemble ambiguity}
\paragraph{Positive spectral representation.} Proof of \hyperref[thm:quantum:density:structure]{the theorem}. For \(\rho^\dagger=\rho\), the finite spectral theorem yields an orthonormal eigenbasis \(v_0,v_1,v_2\) with real eigenvalues \(p_j\). Positivity gives \(p_j=v_j^\dagger\rho v_j\ge0\); trace one gives \(\sum_jp_j=1\). Thus
\begin{equation}
\rho=\sum_{j=0}^2p_jv_jv_j^\dagger,\quad p_j\ge0,\quad\sum_jp_j=1,\quad
\rho^2=\sum_{j=0}^2p_j^2v_jv_j^\dagger.
\label{der:quantum:density:spectral}
\end{equation}
If \(\rho^2=\rho\), every eigenvalue obeys \(p_j^2=p_j\), hence lies in \(\{0,1\}\). The unit trace forces exactly one eigenvalue one, so rank one. Conversely the outer product of one normalized vector is an idempotent. Cauchy--Schwarz applied to \((1,1,1)\) and \((p_0,p_1,p_2)\) yields \((\sum p_j)^2\le3\sum p_j^2\), so \(\operatorname{tr}\rho^2\ge1/3\). Since \(0\le p_j\le1\), \(\sum p_j^2\le\sum p_j=1\). We have therefore proved the exact bounds and equality cases:
\begin{equation}
\operatorname{tr}\rho^2=\sum_jp_j^2\in[1/3,1],\quad
\operatorname{tr}\rho^2=1/3\iff\rho=I_3/3,\quad
\operatorname{tr}\rho^2=1\iff\rho^2=\rho\iff\operatorname{rank}\rho=1.
\label{der:quantum:density:purity}
\end{equation}
\paragraph{Two different ensembles.} Proof of \hyperref[prop:quantum:density:ensembles]{the proposition}. Expand \(v_\pm=(f_0\pm f_1)/\sqrt2\), multiply each outer product, then cancel the two cross terms:
\begin{equation}
v_+v_+^\dagger+v_-v_-^\dagger
=\tfrac12(f_0+f_1)(f_0+f_1)^\dagger+\tfrac12(f_0-f_1)(f_0-f_1)^\dagger
=f_0f_0^\dagger+f_1f_1^\dagger.
\label{der:quantum:density:ensembles}
\end{equation}
All matrix linear readings of the same density agree. Ensemble labels or the ordered history of their construction require additional information and are not recovered by inverting the density map.

\subsection*{Derivations: unbiased frames and finite support uncertainty}
\paragraph{Exact constant Gram.} We prove \hyperref[thm:quantum:mub:exact]{the complementarity theorem}. For each spectral eigenvector \(\psi_m=(\nu_m^2f_0+\nu_mf_1+f_2)/\sqrt3\), each address coefficient has absolute value \(1/\sqrt3\). The rank-one trace identity \(\operatorname{tr}(uu^\dagger vv^\dagger)=|u^\dagger v|^2\) is a direct matrix multiplication, not yet a probability rule. It yields
\begin{equation}
\operatorname{tr}(P_j^{\rm ad}P_m^{\rm sp})=\frac13,\qquad
\left(|h(f_j,\psi_m)|^2\right)_{j,m=0}^2=\frac13\begin{pmatrix}1&1&1\\1&1&1\\1&1&1\end{pmatrix}.
\label{der:quantum:mub:gram}
\end{equation}
\noindent\textbf{Hilbert--Schmidt commutator.}\par\noindent Let \(P,Q\) be rank-one orthogonal projections with \(p=\operatorname{tr}(PQ)=|u^\dagger v|^2\). Since \([P,Q]^\dagger=-[P,Q]\), cyclic trace gives \(\|[P,Q]\|_{\rm HS}^2=-\operatorname{tr}([P,Q]^2)=2(\operatorname{tr}(PQ)-\operatorname{tr}(PQPQ))\). The rank-one relation \(PQP=pP\) implies \(\operatorname{tr}(PQPQ)=p^2\), so
\begin{equation}
\|[P,Q]\|_{\rm HS}^2=2p(1-p),\qquad p=1/3\quad\Longrightarrow\quad\|[P,Q]\|_{\rm HS}^2=4/9.
\label{der:quantum:mub:commutator}
\end{equation}
This numerical noncommutativity is the exact consequence of the clock eigenbasis phases, not a generic constant for all rank-one projectors.
\paragraph{Finite support product bound.} Let \(a\in\mathbb C^3\) be the address coordinate vector of a normalized nonzero \(z\), and \(b\) its clock-spectral coordinates. Since the unitary transition has every entry of modulus \(1/\sqrt3\), for any spectral coordinate index \(m\), Cauchy--Schwarz over the \(s_{\rm ad}\) nonzero address positions yields \(|b_m|\le \sqrt{s_{\rm ad}/3}\|a\|_2\). Summing the squared estimate over the \(s_{\rm sp}\) nonzero spectral coordinates and using Parseval gives
\begin{equation}
\|z\|^2=\|b\|_2^2\le\frac{s_{\rm ad}s_{\rm sp}}3\|a\|_2^2=\frac{s_{\rm ad}s_{\rm sp}}3\|z\|^2
\quad\Longrightarrow\quad s_{\rm ad}s_{\rm sp}\ge3.
\label{der:quantum:mub:support}
\end{equation}
The finite Fourier inequality is proved with the explicitly derived clock basis; no physical position or momentum identification occurs.

\subsection*{Derivations: conditional Born representation and dimension-two obstruction}
\paragraph{Matrix-functional reconstruction.} We prove \hyperref[thm:quantum:born:representation]{the representation theorem}. For a real-linear \(s\) on the Hermitian matrices, each complex matrix \(X\) has unique Hermitian parts \(H=(X+X^\dagger)/2\), \(K=(X-X^\dagger)/(2i)\), and we define its complex-linear extension \(s_{\mathbb C}(X)=s(H)+i s(K)\). The decomposition ensures that this extension is complex-linear: multiplication by \(i\) maps \((H,K)\mapsto(-K,H)\). For the standard complex matrix units \(E_{jk}\) in the selected basis, define \(\rho_{jk}=s_{\mathbb C}(E_{kj})\). Expanding \(X=\sum_{jk}X_{jk}E_{jk}\) produces
\begin{equation}
\rho_{jk}:=s_{\mathbb C}(E_{kj}),\qquad
s_{\mathbb C}(X)=\sum_{jk}X_{jk}\rho_{kj}=\operatorname{tr}(\rho X).
\label{der:quantum:born:matrix}
\end{equation}
For any vector \(v\), the rank-one matrix \(vv^\dagger\) is positive, so by the assumed positivity of the functional and its Hermitian restriction, \(v^\dagger\rho v=s(vv^\dagger)\ge0\). Thus \(\rho\) is Hermitian positive semidefinite. Normalization gives \(\operatorname{tr}\rho=s(I)=1\). Conversely if \(\rho\) is positive and normalized, the trace pairing is positive on positive effects, since for \(X\succeq0\), \(\operatorname{tr}(\rho X)=\operatorname{tr}(\rho^{1/2}X\rho^{1/2})\ge0\). The matrix units span, giving uniqueness:
\begin{equation}
v^\dagger\rho v=s(vv^\dagger)\ge0,\qquad \operatorname{tr}\rho=s(I)=1,
\qquad s(X)=\operatorname{tr}(\rho X)\quad(X=X^\dagger).
\label{der:quantum:born:positive}
\end{equation}
No part of this proof deduces the linearity or positivity of a physical readout from the raw 289 products; they are input conditions on the state assignment.
\paragraph{Pure-state rank-one case.} Proof of \hyperref[cor:quantum:born:pure]{the corollary}. For unit vectors \(u,v\), the four-factor product has rank one, and cyclic trace contracts to the scalar product:
\begin{equation}
\operatorname{tr}(uu^\dagger vv^\dagger)=\operatorname{tr}(u^\dagger v\,v^\dagger u)= (u^\dagger v)(v^\dagger u)=|u^\dagger v|^2.
\label{der:quantum:born:pure}
\end{equation}
\paragraph{A qubit frame function not of trace form.} Proof of \hyperref[prop:quantum:born:two]{the dimension-two caveat}. On a distinct \emph{chosen} complex two-space, each rank-one orthogonal projector is uniquely represented as \(P_{\boldsymbol n}=\tfrac12(I_2+\boldsymbol n\cdot\boldsymbol\sigma)\), \(\boldsymbol n\in S^2\), where the standard Pauli matrices obey \(\sigma_k^2=I\), \(\sigma_j\sigma_k+\sigma_k\sigma_j=0\) for \(j\ne k\). Let \(t(\boldsymbol n)=+1\) if the first nonzero entry in the ordered coordinate triple \((n_x,n_y,n_z)\) is positive, and \(-1\) otherwise. Define \(v(P_{\boldsymbol n})=(1+t(\boldsymbol n))/2\) and \(v(0)=0\), \(v(I_2)=1\). Antipodal projectors are complements, and the sign flips under \(\boldsymbol n\mapsto-\boldsymbol n\); hence
\begin{equation}
v(P_{\boldsymbol n})+v(P_{-\boldsymbol n})=1,\qquad v(P_{\boldsymbol n})\in\{0,1\},\qquad
P_{\boldsymbol n}+P_{-\boldsymbol n}=I_2.
\label{der:quantum:born:qubit}
\end{equation}
This satisfies every two-element orthonormal-resolution sum rule in complex dimension two. However \(v(P_{(1,0,0)})=v(P_{(0,0,1)})=1\), while these are distinct nonorthogonal rank-one projectors. If some positive trace-one \(\rho\) had \(\operatorname{tr}(\rho P)=1\) for one rank-one \(P\), then \(\operatorname{tr}(\rho(I-P))=0\). Positivity of the compression implies \(\rho\) has support in \(\operatorname{ran}P\), and trace one forces \(\rho=P\). It cannot equal both distinct projectors. Thus
\begin{equation}
\big(v(P_x)=v(P_z)=1\big)\ \not\Rightarrow\ \exists\rho\succeq0,\operatorname{tr}\rho=1:\ v(P)=\operatorname{tr}(\rho P)\text{ for all rank-one }P.
\label{der:quantum:born:counter}
\end{equation}
The classical dimension-three Gleason theorem requires its own noncontextual frame-additivity and regularity hypotheses; it is not proved anew here, and this qubit counterexample explains why one cannot silently substitute a dimension-two factor into such an inference. The full-effect linearity premise of the earlier proof is stronger and applies in either finite dimension.

\subsection*{Derivations: finite PVMs, Kraus maps and the positive-map obstruction}
\paragraph{Two rank-one decompositions.} Proof of \hyperref[thm:quantum:effects:pvm]{the projective theorem}. The address basis \((f_j)\) is complex orthonormal by the raw-derived Hermitian form, and the spectral basis \((\psi_m)\) is complex orthonormal by the exact clock spectral computation. For either such basis \((v_a)\), \(P_a=v_av_a^\dagger\) satisfies \(P_aP_b=v_a(v_a^\dagger v_b)v_b^\dagger=\delta_{ab}P_a\), and the basis completeness identity \(\sum_av_av_a^\dagger=I\) proves
\begin{equation}
P_aP_b=\delta_{ab}P_a,\quad P_a^\dagger=P_a,\quad\sum_aP_a=I,\quad
0\preceq P_a\preceq I.
\label{der:quantum:effects:pvm}
\end{equation}
These are exact operator identities, not an assertion of experimental outcomes.
\paragraph{Complete positivity for Kraus form.} Proof of \hyperref[thm:quantum:effects:kraus]{the channel criterion}. For any finite auxiliary dimension \(d\) and any positive \(Y\in M_d(\mathbb C)\otimes M_3(\mathbb C)\), write \(Y=ZZ^\dagger\). Then
\begin{equation}
(\mathrm{id}_d\otimes\Phi)(Y)=\sum_a(I_d\otimes K_a)Y(I_d\otimes K_a^\dagger)
=\sum_a\big((I_d\otimes K_a)Z\big)\big((I_d\otimes K_a)Z\big)^\dagger\succeq0.
\label{der:quantum:effects:cp}
\end{equation}
The proof holds for every \(d\), which is precisely complete positivity; checking only positive inputs on the three-space would not suffice. Cyclic trace gives \(\operatorname{tr}(K_a X K_a^\dagger)=\operatorname{tr}(XK_a^\dagger K_a)\). If the sum equals \(I\), trace is preserved. Conversely if equality holds for every Hermitian \(X\), then nondegeneracy of the trace pairing forces \(\sum_a K_a^\dagger K_a=I\). If \(K^\dagger K\preceq I\) and \(X\succeq0\), then trace non-increase follows from positivity of \(X^{1/2}(I-K^\dagger K)X^{1/2}\):
\begin{equation}
\operatorname{tr}\Phi(X)=\operatorname{tr}\!\left(X\sum_aK_a^\dagger K_a\right),\qquad
\operatorname{tr}(KXK^\dagger)\le\operatorname{tr}X\quad(X\succeq0,\ K^\dagger K\preceq I).
\label{der:quantum:effects:trace}
\end{equation}
\paragraph{Exact non-CP counterexample.} Proof of \hyperref[prop:quantum:effects:transpose]{the proposition}. The basis transpose is positive because \(X=BB^\dagger\succeq0\) implies \(X^{\mathsf T}=\overline B B^{\mathsf T}=\overline B(\overline B)^\dagger\succeq0\); it is trace preserving by invariance of diagonal entries. Introduce a separate mathematical copy of the three-space with the normalized vector \(\Omega_{00}=\tfrac1{\sqrt3}\sum_j f_j\otimes f_j\). Its rank-one matrix is \(\tfrac13\sum_{j,k}|j\rangle\langle k|\otimes|j\rangle\langle k|\). Partial transposition in the second factor produces the flip:
\begin{equation}
(\mathrm{id}\otimes\tau)(|\Omega_{00}\rangle\langle\Omega_{00}|)
=\frac13\sum_{j,k}|j\rangle\langle k|\otimes|k\rangle\langle j|=\frac13\mathbb F,
\quad\mathbb F\frac{|01\rangle-|10\rangle}{\sqrt2}=-\frac{|01\rangle-|10\rangle}{\sqrt2}.
\label{der:quantum:effects:transpose}
\end{equation}
The expectation value of the right-hand operator in this antisymmetric unit vector equals \(-1/3\). Therefore the image of a positive input under \(\mathrm{id}\otimes\tau\) fails positivity. No such failure occurs for Kraus-form maps. Positivity and trace preservation alone cannot be used to label an arbitrary linear map a quantum channel.

\subsection*{Derivations: selective instruments and nonunique state updates}
\paragraph{Rank-one Lueders branch.} Proof of \hyperref[thm:quantum:luders:instrument]{the instrument theorem}. Let \(P_j=v_jv_j^\dagger\) with \(v_j^\dagger v_j=1\). For any matrix \(\rho\), direct multiplication yields \(P_j\rho P_j=v_j(v_j^\dagger\rho v_j)v_j^\dagger\). The scalar equals \(\operatorname{tr}(P_j\rho)\); hence
\begin{equation}
P_j\rho P_j=\operatorname{tr}(P_j\rho)P_j,\qquad
\operatorname{tr}(P_j\rho P_j)=\operatorname{tr}(P_j\rho).
\label{der:quantum:luders:branch}
\end{equation}
Each branch has a single Kraus operator \(K_j=P_j\), so it is completely positive. Since \(P_j^\dagger P_j=P_j\preceq I\), it is trace non-increasing for positive inputs. Summing over the complete basis gives \(\sum_jP_j^\dagger P_j=I\), so the nonselective sum is trace preserving by the earlier Kraus criterion:
\begin{equation}
\mathcal D_P(X)=\sum_jP_jXP_j\text{ is CPTP},\qquad
\sum_j\operatorname{tr}(P_j\rho P_j)=1\quad(\rho\succeq0,\ \operatorname{tr}\rho=1).
\label{der:quantum:luders:cptp}
\end{equation}
No normalized branch is defined when \(\operatorname{tr}(P_j\rho)=0\); the unnormalized map itself remains well defined.
\paragraph{An alternative instrument with identical effects.} Proof of \hyperref[prop:quantum:luders:alternative]{the counterexample}. Choose arbitrary normalized \(q_j\) in the same three-space, and define \(K_j=q_jv_j^\dagger\). Then \(K_j^\dagger K_j=v_j(q_j^\dagger q_j)v_j^\dagger=P_j\), while \(K_j\rho K_j^\dagger=(v_j^\dagger\rho v_j)q_jq_j^\dagger\). Every branch is CP and trace non-increasing; the sum is CPTP because the effects sum to \(I\). For a sharp contrast choose \(q_0=f_1\), \(v_0=f_0\), and input \(\rho=f_0f_0^\dagger\); then the usual branch outputs \(f_0f_0^\dagger\) while the alternative outputs \(f_1f_1^\dagger\):
\begin{equation}
K_j^\dagger K_j=P_j,\quad \widetilde{\mathcal I}_j(\rho)=\operatorname{tr}(P_j\rho)Q_j,
\quad\widetilde{\mathcal I}_0(P_0)=Q_0\ne P_0=\mathcal I_0(P_0).
\label{der:quantum:luders:alternative}
\end{equation}
Thus no outcome-probability rule alone selects Lueders updating. Conversely, suppose a positive linear branch \(\mathcal I_j\) has effect \(P_j\), so \(\operatorname{tr}\mathcal I_j(X)=\operatorname{tr}(P_jX)\) for all positive \(X\), and outputs supported in the one-dimensional range of \(P_j\). Positivity and rank-one support imply \(\mathcal I_j(X)=c(X)P_j\) with \(c(X)\ge0\); taking trace fixes \(c(X)=\operatorname{tr}(P_jX)\). By linear extension it agrees with the Lueders map on all matrices:
\begin{equation}
\left(\mathcal I_j(X)\succeq0,\ \mathrm{supp}\mathcal I_j(X)\subseteq\operatorname{ran}P_j,\ \operatorname{tr}\mathcal I_j(X)=\operatorname{tr}(P_jX)\right)
\Longrightarrow\mathcal I_j(X)=P_jXP_j.
\label{der:quantum:luders:restricted}
\end{equation}
This is conditional uniqueness, not uniqueness from outcome weights alone.
\paragraph{Mutually unbiased dephasing.} Proof of \hyperref[thm:quantum:luders:dephase]{the double-channel identity}. For normalized \(\rho\), \(\mathcal D_{\rm ad}(\rho)=\sum_j p_jP_j^{\rm ad}\) with \(p_j=\operatorname{tr}(P_j^{\rm ad}\rho)\), \(p_j\ge0\), \(\sum_jp_j=1\). Each output phase-basis diagonal coefficient is \(\operatorname{tr}(P_m^{\rm sp}\sum_jp_jP_j^{\rm ad})=\sum_jp_j/3=1/3\). Hence its subsequent phase dephasing is the uniform phase projector sum \(I/3\). Swapping the bases proves the reverse:
\begin{equation}
\mathcal D_{\rm sp}(\mathcal D_{\rm ad}(\rho))=\sum_m\bigg(\sum_j\frac{p_j}{3}\bigg)P_m^{\rm sp}=I/3,
\quad \mathcal D_{\rm ad}(\mathcal D_{\rm sp}(\rho))=I/3.
\label{der:quantum:luders:double}
\end{equation}
These are unconditional algebraic consequences \emph{of the selected CPTP dephasing maps}. They are not a claim that a particular outcome was observed or recorded.

\subsection*{Derivations: typed composition and local operator algebra}
\paragraph{Prime-dimensional obstruction.} Proof of \hyperref[thm:quantum:composite:prime]{the no-factor theorem}. A complex tensor product of finite-dimensional spaces has dimension equal to the product of the factor dimensions. This follows by taking bases \((a_j)_{j=1}^{d_A}\), \((b_k)_{k=1}^{d_B}\) and noting that \((a_j\otimes b_k)\) is a basis of cardinality \(d_A d_B\). With \(d_A,d_B\) strictly larger than one, \(d_A d_B\) is composite and at least four. Since the derived clock negative carrier has complex dimension exactly three, it cannot be such a nontrivial tensor product:
\begin{equation}
\dim_{\mathbb C}(\mathcal K_A\otimes\mathcal K_B)=d_A d_B=3\quad\Longrightarrow\quad
(d_A,d_B)\in\{(1,3),(3,1)\}.
\label{der:quantum:composite:dimension}
\end{equation}
The two complex lines or a sum of two lines inside the carrier do not evade the requirement that both factors multiply to the full dimension.
\paragraph{Declared tensor composition.} Proof of \hyperref[thm:quantum:composite:local]{the local operator theorem}. By definition choose two copies of the carrier, and let \(f_j^A,f_k^B\), \(0\le j,k\le2\), be orthonormal complex frames. Their nine tensor products are linearly independent and span \(\mathcal H_{AB}\). On each elementary product \(a\otimes b\),
\begin{equation}
(S\otimes I_B)(I_A\otimes T)(a\otimes b)=Sa\otimes Tb=(I_A\otimes T)(S\otimes I_B)(a\otimes b),
\quad \dim_{\mathbb C}\mathcal H_{AB}=3\cdot3=9.
\label{der:quantum:composite:tensor}
\end{equation}
Linearity extends the identity to every composite vector. Positivity of the product inner product follows by identifying this tensor basis with the standard orthonormal basis of \(\mathbb C^9\). The composite thus exists at the chosen representation layer, independently of any assertion about nonassociative raw multiplication.

\subsection*{Derivations: Bell orthonormality, Schmidt coefficients and marginals}
\paragraph{Nine orthonormal vectors.} Proof of \hyperref[thm:quantum:bell:basis]{the Bell-frame theorem}. Let \(\zeta\) be the primitive cubic root of unity and \(\Omega_{mn}=3^{-1/2}\sum_{j=0}^2\zeta^{nj}f_j^A\otimes f_{j+m}^B\). The conjugate-linearity of the first Hermitian slot yields \(\overline{\zeta^{nj}}=\zeta^{-nj}\). Orthonormality of the factor bases implies that only equal \(j,k\) and equal offsets \(m,m'\) survive. Then the remaining finite root sum is zero unless \(n=n'\) modulo three:
\begin{equation}
\begin{aligned}
h_{AB}(\Omega_{mn},\Omega_{m'n'})&=\frac13\sum_{j,k=0}^2\zeta^{-nj+n'k}\delta_{jk}\delta_{j+m,k+m'}\\
&=\delta_{mm'}\frac13\sum_{j=0}^2\zeta^{(n'-n)j}
=\delta_{mm'}\delta_{nn'}.
\end{aligned}
\label{der:quantum:bell:gram}
\end{equation}
The nine vectors therefore give a complete orthonormal complex basis of the nine-dimensional declared product carrier.
\paragraph{Schmidt rank.} Proof of \hyperref[thm:quantum:bell:schmidt]{the Schmidt claim}. Each expansion uses the three mutually orthonormal \(f_j^A\) and the three orthonormal \(f_{j+m}^B\); the phases \(\zeta^{nj}\) can be absorbed into either of these frames without changing their norms. Thus the three Schmidt coefficients are exactly \(1/\sqrt3\), none zero. Equivalently the coefficient matrix is a unitary permutation--diagonal product divided by \(\sqrt3\), so it has rank three:
\begin{equation}
\operatorname{Schmidt}(\Omega_{mn})=(1/\sqrt3,1/\sqrt3,1/\sqrt3),\qquad
\operatorname{rank}_{\rm Schmidt}(\Omega_{mn})=3.
\label{der:quantum:bell:schmidt}
\end{equation}
\paragraph{Partial traces.} Expand \(\rho_{mn}=\Omega_{mn}\Omega_{mn}^\dagger\) and take the partial trace of a rank-one elementary tensor using \(\operatorname{tr}_B(|a\otimes b\rangle\langle c\otimes d|)=\langle d,b\rangle|a\rangle\langle c|\). Distinct labels \(j,k\) vanish because of orthogonality in the traced factor; the remaining phases cancel for \(j=k\). Thus
\begin{equation}
\operatorname{tr}_B\rho_{mn}=\frac13\sum_{j=0}^2 f_j^A(f_j^A)^\dagger=I_A/3,
\quad \operatorname{tr}_A\rho_{mn}=\frac13\sum_{j=0}^2 f_{j+m}^B(f_{j+m}^B)^\dagger=I_B/3.
\label{der:quantum:bell:marginals}
\end{equation}
A normalized product vector has rank-one reduced state, whereas the above reductions have rank three, proving nonfactorizability on the declared composite. No dynamical entangler or physical separation is thereby deduced.
\paragraph{Conditional root-frame joint weights.} Proof of \hyperref[prop:quantum:bell:correlate]{the correlation formula}. Applying \(P_j^{\rm ad,A}\otimes P_k^{\rm ad,B}\) to \(\Omega_{mn}\) selects precisely the term with address label \(j\), and its second label is \(j+m\) modulo three. Its vector coefficient has modulus \(1/\sqrt3\); with the previously assumed normalized positive trace functional,
\begin{equation}
\operatorname{tr}\left(\rho_{mn}(P_j^{\rm ad,A}\otimes P_k^{\rm ad,B})\right)=\frac13\delta_{k,j+m\ (\mathrm{mod}\ 3)}.
\label{der:quantum:bell:joint}
\end{equation}
The trace expression is a selected representation-layer matrix reading, not a derivation of detector statistics from the raw multiplication table alone.

\subsection*{Derivations: local channels, marginal invariance, and selection}
\paragraph{Unconditioned remote marginal.} We prove \hyperref[thm:quantum:local:no-signalling]{the local marginal theorem}. Let \(A\) be any complex-linear operator on the first declared factor. The defining property of the partial trace, cyclicity of the full finite trace, and Kraus completeness yield
\begin{equation}
\begin{aligned}
\operatorname{tr}_A\!\left[A\,\operatorname{tr}_B((\mathrm{id}\otimes\Phi_B)(\rho_{AB}))\right]
&=\sum_\alpha\operatorname{tr}_{AB}[(A\otimes I)(I\otimes K_\alpha)\rho_{AB}(I\otimes K_\alpha^\dagger)]\\
&=\operatorname{tr}_{AB}\!\left[\rho_{AB}(A\otimes\sum_\alpha K_\alpha^\dagger K_\alpha)\right]\\
&=\operatorname{tr}_{AB}[\rho_{AB}(A\otimes I)]
=\operatorname{tr}_A[A\operatorname{tr}_B\rho_{AB}].
\end{aligned}
\label{der:quantum:local:trace}
\end{equation}
Because \(A\) ranges over the entire matrix algebra, nondegeneracy of the trace pairing forces equality of the two marginals. This argument needs trace preservation, not unitality, and needs no assumption that \(\Phi_B\) is a unitary channel. It is a mathematical identity on the externally declared composite carrier.
\paragraph{Selective counterexample.} For the already proved Bell vector \(\Omega_{00}=3^{-1/2}\sum_j f_j^A\otimes f_j^B\), select only the outcome \(P_0^B=f_0^B(f_0^B)^\dagger\). Then the branch vector is \(3^{-1/2}f_0^A\otimes f_0^B\). Directly tracing the second factor gives
\begin{equation}
\begin{aligned}
\operatorname{tr}_B[(I\otimes P_0^B)\rho_{00}(I\otimes P_0^B)]&=P_0^A/3,\\
\operatorname{tr}[(I\otimes P_0^B)\rho_{00}]&=1/3,\\
\operatorname{tr}_B[(I\otimes P_0^B)\rho_{00}(I\otimes P_0^B)]/(1/3)&=P_0^A,\\
\sum_{j=0}^2\operatorname{tr}_B[(I\otimes P_j^B)\rho_{00}(I\otimes P_j^B)]&=I_A/3.
\end{aligned}
\label{der:quantum:local:branch}
\end{equation}
This does not allow the selected branch to be used to transmit a controllable signal: conditioning presupposes knowledge of the chosen outcome label. No outcome-selection law is constructed by the linear algebra.

\subsection*{Derivations: finite Robertson--Schr\"odinger inequality}
\paragraph{Hilbert--Schmidt argument.} We prove \hyperref[thm:quantum:uncertainty:RS]{the uncertainty theorem}. For any positive trace-one \(\rho\), its positive square root \(\rho^{1/2}\) exists. Equip the real vector space of complex matrices with its complex Hilbert--Schmidt inner product \(\langle X,Y\rangle_{\rm HS}=\operatorname{tr}(X^\dagger Y)\). Set \(X=\widetilde A\rho^{1/2}\), \(Y=\widetilde B\rho^{1/2}\). Their Hilbert--Schmidt norms are precisely the variances and Cauchy--Schwarz gives
\begin{equation}
\begin{aligned}
(\Delta_\rho A)^2(\Delta_\rho B)^2
&=\operatorname{tr}(\rho\widetilde A^2)\operatorname{tr}(\rho\widetilde B^2)\\
&=\|X\|_{\rm HS}^2\|Y\|_{\rm HS}^2
\ge |\operatorname{tr}(X^\dagger Y)|^2
=|\operatorname{tr}(\rho\widetilde A\widetilde B)|^2.
\end{aligned}
\label{der:quantum:uncertainty:CS}
\end{equation}
The scalar \(z=\operatorname{tr}(\rho\widetilde A\widetilde B)\) satisfies \(\overline z=\operatorname{tr}(\rho\widetilde B\widetilde A)\), since \(\rho,\widetilde A,\widetilde B\) are self-adjoint and trace is cyclic. Consequently
\begin{equation}
\Re z=\tfrac12\operatorname{tr}(\rho\{\widetilde A,\widetilde B\}),\qquad
\Im z=\frac1{2i}\operatorname{tr}(\rho[\widetilde A,\widetilde B])
=\frac1{2i}\operatorname{tr}(\rho[A,B]);\qquad |z|^2=(\Re z)^2+(\Im z)^2.
\label{der:quantum:uncertainty:split}
\end{equation}
The anticommutator expectation is real and the commutator expectation imaginary. Substitution proves exactly the two-term lower bound in the main theorem, including both factors of one quarter. It is a standard classical inequality on the selected finite Hilbert space, not a new dynamical principle.
\paragraph{Saturation in an actual qutrit subspace.} Use the real matrix units already constructed from the left envelope. In the selected first-two-address block, \(A=\begin{psmallmatrix}1&0\\0&-1\end{psmallmatrix}\), \(B=\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}\), and \(\psi=2^{-1/2}(1,i)^{\mathsf T}\); all entries on the remaining direction are zero. Direct calculation gives
\begin{equation}
\begin{gathered}
\langle\psi,A\psi\rangle=\langle\psi,B\psi\rangle=0,\quad
\langle\psi,A^2\psi\rangle=\langle\psi,B^2\psi\rangle=1,\\
[A,B]=2\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
\langle\psi,[A,B]\psi\rangle=2i,\quad \{A,B\}=0,\\
(\Delta_\psi A)^2(\Delta_\psi B)^2=1=\tfrac14|2i|^2.
\end{gathered}
\label{der:quantum:uncertainty:witness}
\end{equation}
The example saturates the actual bound on a state and two operators of the chosen carrier. It does not contradict the finite-dimensional no-go for \([Q,P]=i\hbar I\) at nonzero \(\hbar\).

\subsection*{Derivations: rephased clock, Weyl orthogonality and the CCR boundary}
\paragraph{Typed finite clock rephasing.} We prove \hyperref[thm:quantum:weyl:pair]{the finite Weyl theorem}. The actual complex clock matrix in the derived address frame is \(U_- =\begin{psmallmatrix}0&0&i\\1&0&0\\0&1&0\end{psmallmatrix}\), and its third power is \(iI\). With the chosen unitary diagonal \(C_{\rm W}=\operatorname{diag}(1,1,-i)\), multiplication yields exactly the standard cyclic permutation:
\begin{equation}
X=U_-C_{\rm W}=\begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix},\qquad
Z=\begin{pmatrix}1&0&0\\0&\zeta&0\\0&0&\zeta^2\end{pmatrix},\quad
ZXf_j=\zeta^{j+1}f_{j+1}=\zeta XZf_j.
\label{der:quantum:weyl:action}
\end{equation}
Thus \(X^3=Z^3=I\). Both are unitary: \(X^\dagger=X^2\), \(Z^\dagger=Z^2\). The diagonal \(C_{\rm W}\), \(Z\), and the required matrix units have actual lifts to the associative real envelope of left multiplication already proved in the clock section; they are \emph{chosen} operators rather than new raw products.
\paragraph{Nine operators.} For indices modulo three, \(Z^bX^c=\zeta^{bc}X^cZ^b\) and the trace of \(X^r Z^s\) equals zero unless \(r=s=0\pmod3\), when it equals three. Indeed for \(r\ne0\), the permutation has no diagonal entries; for \(r=0,s\ne0\), the sum \(1+\zeta^s+\zeta^{2s}=0\). Therefore
\begin{equation}
\begin{aligned}
\operatorname{tr}[(X^aZ^b)^\dagger X^cZ^d]
&=\operatorname{tr}(Z^{-b}X^{c-a}Z^d)\\
&=\begin{cases}3,&a=c,\ b=d\pmod3,\\0,&\text{otherwise.}\end{cases}
\end{aligned}
\label{der:quantum:weyl:orthogonality}
\end{equation}
Consequently the nine pairwise orthogonal nonzero operators are a basis of the nine-complex-dimensional full matrix algebra. This full operator span follows from the additional chosen \(Z\) and rephasing, not from the one-element commutative polynomial algebra generated by \(U_-\) alone.
\paragraph{Boundary against additive scalar CCR.} The finite multiplicative relation is \(ZX=\zeta XZ\). It does not assert \(ZX-XZ=i\kappa I\): taking traces of \([Q,P]=i\kappa I_3\) would give \(0=3i\kappa\), contrary to \(\kappa\ne0\). The complete finite trace theorem was already proved in the clock appendix; here it is invoked, not re-proved:
\begin{equation}
ZX=\zeta XZ\ \not\Longrightarrow\ [Q,P]=i\kappa I_3\ (\kappa\ne0),\qquad
\operatorname{tr}[Q,P]=0\quad\text{for any }Q,P\in M_3(\mathbb C).
\label{der:quantum:weyl:distinct}
\end{equation}

\subsection*{Derivations: CAR in the odd complex dimension}
\paragraph{The projection obstruction.} We prove \hyperref[thm:quantum:CAR:odd]{the no-go theorem}. Suppose \(a^2=0\), \(aa^\dagger+a^\dagger a=I_d\). Taking the adjoint of the first equation gives \((a^\dagger)^2=0\). Put \(n=a^\dagger a\succeq0\). Then
\begin{equation}
\begin{aligned}
n^2&=a^\dagger aa^\dagger a
=a^\dagger(I_d-a^\dagger a)a
=a^\dagger a-(a^\dagger)^2a^2=n,\\
\operatorname{tr}(I_d)&=\operatorname{tr}(aa^\dagger)+\operatorname{tr}(a^\dagger a)
=2\operatorname{tr}(n),\\
n=n^\dagger=n^2&\Longrightarrow\operatorname{tr}(n)=\operatorname{rank}(n)\in\mathbb Z,\quad
 d=2\operatorname{rank}(n).
\end{aligned}
\label{der:quantum:CAR:projection}
\end{equation}
The integer property follows from the spectral theorem for a self-adjoint idempotent: eigenvalues are zero or one. Therefore no odd complex dimension, particularly \(d=3\), admits this unital single-mode CAR. No use of the raw anticommutator or any assumed physical fermions is involved.
\paragraph{A two-dimensional selected corner.} For the existing address matrix units \(f_jf_k^\dagger\), let \(a_{01}=f_0 f_1^\dagger\). Its square is zero by orthogonality; its products with the adjoint are respectively \(f_0f_0^\dagger=P_0^{\rm ad}\) and \(f_1f_1^\dagger=P_1^{\rm ad}\). Therefore
\begin{equation}
a_{01}^2=0,\qquad a_{01}a_{01}^\dagger=P_0^{\rm ad},\quad
a_{01}^\dagger a_{01}=P_1^{\rm ad},\quad
\{a_{01},a_{01}^\dagger\}=P_0^{\rm ad}+P_1^{\rm ad}=P_{01}<I_3.
\label{der:quantum:CAR:corner}
\end{equation}
Only after the explicitly selected range \(P_{01}\mathcal H\) is regarded as the whole carrier does this become a unital mode, with its identity \(I_{P_{01}}=P_{01}\). A two-dimensional subspace of a three-dimensional Hilbert space is a direct-subspace selection, not a nontrivial tensor factor.

\subsection*{Derivations: exterior and symmetric Fock representations}
\paragraph{Finite exterior occupation basis and signs.} We prove \hyperref[thm:quantum:fock:CAR]{the CAR construction}. Fix an ordering of the three complex orthonormal one-particle vectors \(f_0,f_1,f_2\) and let \(|S\rangle=f_{j_1}\wedge\cdots\wedge f_{j_k}\) for every subset \(S=\{j_1<\cdots<j_k\}\subseteq\{0,1,2\}\). Include the unit empty wedge \(|\varnothing\rangle\). There are exactly \(\binom{3}{k}\) independent basis vectors in degree \(k\). Define \(\epsilon_j(S)=(-1)^{\#\{s\in S:s<j\}}\). The adjoint creation/annihilation actions are
\begin{equation}
\begin{aligned}
c_j^\dagger|S\rangle&=\begin{cases}\epsilon_j(S)|S\cup\{j\}\rangle,&j\notin S,\\0,&j\in S,\end{cases}\\
c_j|S\rangle&=\begin{cases}\epsilon_j(S\setminus\{j\})|S\setminus\{j\}\rangle,&j\in S,\\0,&j\notin S.\end{cases}
\end{aligned}
\label{der:quantum:fock:sign}
\end{equation}
The signs are the exact permutation parities needed to restore the increasing order of the exterior basis; no sign is omitted. On a basis vector \(|S\rangle\), if \(j=k\), then one of \(c_jc_j^\dagger\) and \(c_j^\dagger c_j\) returns \(|S\rangle\) and the other gives zero. If \(j\ne k\), the two possible insertion-removal orders that are both allowed differ by exactly one permutation, so their coefficients are opposite. Two creations or two annihilations likewise either annihilate the vector or differ by an exchange sign. Thus the operator identities hold on every basis vector:
\begin{equation}
\{c_j,c_k^\dagger\}|S\rangle=\delta_{jk}|S\rangle,\quad
\{c_j,c_k\}|S\rangle=0,\quad
\{c_j^\dagger,c_k^\dagger\}|S\rangle=0,
\qquad\dim\mathcal F_-=1+3+3+1=8.
\label{der:quantum:fock:CAR}
\end{equation}
All computations are on the newly selected eight-dimensional carrier, never on the original three-dimensional complex space.
\paragraph{Bosonic degree dimensions and number operator.} A monomial of homogeneous symmetric degree \(k\) in three directions is labeled by a triple of nonnegative occupation numbers \((n_0,n_1,n_2)\) with \(n_0+n_1+n_2=k\). Stars-and-bars gives \(\binom{k+2}{2}\) such monomials, so
\begin{equation}
\begin{aligned}
\dim\operatorname{Sym}^k\mathcal H&=\binom{k+2}{2},&
\dim\operatorname{Sym}^2\mathcal H&=6,\\
\dim\mathcal F_+^{\le2}&=1+3+6=10,&
\widehat N|S\rangle&=\sum_jc_j^\dagger c_j|S\rangle=|S|\,|S\rangle.
\end{aligned}
\label{der:quantum:fock:count}
\end{equation}
The unrestricted symmetric algebra has nonzero sectors for arbitrarily large \(k\) and is infinite-dimensional. The derived counts are mathematics of chosen tensor algebras, not an empirical statistics or species rule.

\subsection*{Derivations: selected coherent two-address record}
\paragraph{Phase-sensitive amplitudes.} We prove \hyperref[thm:quantum:two-path:fringe]{the three-output fringe theorem}. The normalized address frame is \(f_0,f_1,f_2\) and the already derived eigenframe is \(\psi_m=3^{-1/2}(\nu_m^2f_0+\nu_m f_1+f_2)\), with \(\nu_m^3=i\), \(|\nu_m|=1\), \(\nu_m=\exp(i\alpha_m)\). For \(z_\theta=2^{-1/2}(f_0+\exp(i\theta)f_1)\), conjugate linearity in the first Hermitian argument gives
\begin{equation}
\begin{aligned}
h(\psi_m,z_\theta)&=\frac1{\sqrt6}\left(\overline{\nu_m}^2+\exp(i\theta)\overline{\nu_m}\right),\\
|h(\psi_m,z_\theta)|^2&=\frac16\left(2+\nu_m\exp(i\theta)+\overline{\nu_m}\exp(-i\theta)\right)
=\frac13[1+\cos(\theta+\alpha_m)].
\end{aligned}
\label{der:quantum:two-path:amplitude}
\end{equation}
The cross term is \(2\Re(\nu_m\exp(i\theta))/6\). The three phases differ by \(2\pi/3\), so \(\sum_m \exp(i\alpha_m)=0\), giving \(\sum_m p_m(\theta)=1\) for every real \(\theta\). Nonnegativity follows from \(-1\le\cos\le1\). These numbers are weights only after the state-functional premise; without it they remain normalized squared amplitudes in the coefficient Hilbert space.
\paragraph{The mixed-state counterexample.} The selected mixture is \(\rho_{\rm mix}=\tfrac12(f_0f_0^\dagger+f_1f_1^\dagger)\), with no off-diagonal coherence. Each clock eigenvector has squared overlap \(1/3\) with either address vector, so
\begin{equation}
\operatorname{tr}(\rho_{\rm mix}P_m^{\rm sp})=\tfrac12\left(|h(\psi_m,f_0)|^2+|h(\psi_m,f_1)|^2\right)=\tfrac12(1/3+1/3)=1/3.
\label{der:quantum:two-path:mixture}
\end{equation}
This confirms that the interference term is not obtained by averaging the two separate intensity records.
\paragraph{Global phase and signed raw information are different typing layers.} The matrix \(z_\theta z_\theta^\dagger\) is invariant under a scalar global phase: \((\exp(i\gamma)z_\theta)(\exp(i\gamma)z_\theta)^\dagger=z_\theta z_\theta^\dagger\). However \(z_\theta z_\theta^{\mathsf T}\mapsto \exp(2i\gamma)z_\theta z_\theta^{\mathsf T}\), and the signed raw-square witness of the earlier raw derivation distinguishes two states of the same density record through a different readout functional. Hence
\begin{equation}
\rho(\exp(i\gamma)z)=\rho(z),\quad
\operatorname{tr}(\rho(\exp(i\gamma)z)P_m^{\rm sp})=\operatorname{tr}(\rho(z)P_m^{\rm sp}),\quad
\sigma_{\rm ph}(\exp(i\gamma)z)=\exp(2i\gamma)\sigma_{\rm ph}(z).
\label{der:quantum:two-path:phase}
\end{equation}
No physical measurement of global quantum phase follows from the signed raw probe without an additional physical reading map.

\subsection*{Derivations: positive clock difference and two channel choices}
\paragraph{Exact spectral polynomial.} We prove \hyperref[thm:quantum:clock-damping:spectrum]{the clock-difference theorem}. On the complex rim carrier the derived clock \(U_-\) is unitary, and \(U_-\psi_m=\nu_m\psi_m\), \(\nu_m=\exp(i\alpha_m)\), with \(\alpha_m=\pi/6+2\pi m/3\). Therefore
\begin{equation}
\begin{aligned}
D_{\rm clk}&=(I-U_-)^\dagger(I-U_-)=2I-U_--U_-^\dagger,\\
D_{\rm clk}\psi_m&=\big(2-\nu_m-\overline{\nu_m}\big)\psi_m
=\big(2-2\cos\alpha_m\big)\psi_m,\\
(d_0,d_1,d_2)&=(2-\sqrt3,2+\sqrt3,2),\\
\det D_{\rm clk}&=(2-\sqrt3)(2+\sqrt3)\cdot2=2,\\
\langle x,D_{\rm clk}x\rangle_h&=\langle(I-U_-)x,(I-U_-)x\rangle_h\ge(2-\sqrt3)\|x\|_h^2.
\end{aligned}
\label{der:quantum:clock-damping:spectrum}
\end{equation}
The inequality is strict for every nonzero \(x\), since \(2-\sqrt3>0\); the spectral gap and determinant are exactly arithmetic facts about this matrix. This quadratic difference is a \emph{new selected operator expression}, not the separately imported R05 weighted damping or the \(\Lambda\) ladder.
\paragraph{Trace loss of exponential attenuation.} For \(t\ge0\), the matrix \(K_t=\exp(-tD_{\rm clk})\) is self-adjoint, with positive spectral eigenvalues \(\exp(-td_m)\le1\). The one-Kraus map \(X\mapsto K_t X K_t^\dagger\) is CP by the previously established Kraus theorem, but its trace on \(\rho\succeq0\) is
\begin{equation}
\operatorname{tr}(K_t\rho K_t^\dagger)=\operatorname{tr}(\exp(-2tD_{\rm clk})\rho)\le\operatorname{tr}\rho,
\qquad t>0,\ \rho\ne0\ \Longrightarrow\ \operatorname{tr}(K_t\rho K_t^\dagger)<\operatorname{tr}\rho.
\label{der:quantum:clock-damping:loss}
\end{equation}
The strict conclusion uses positive definiteness, and proves this one-Kraus map is never trace preserving at positive parameter. A subsequent normalization would be state-dependent and is not the same linear channel.
\paragraph{Gaussian mixture and exact dephasing factor.} The family \(\Psi_t\) is explicitly \emph{chosen}; denote the real Gaussian density by \(\gamma(s)=\exp(-s^2/2)/\sqrt{2\pi}\), \(\int_{\mathbb R}\gamma(s)ds=1\). Each operator \(W_{t,s}=\exp(-i\sqrt{2t}sD_{\rm clk})\) is unitary. For every positive auxiliary operator \(Y\) and any integer ancilla dimension \(r\), \((I_r\otimes W_{t,s})Y(I_r\otimes W_{t,s}^\dagger)\succeq0\); integration against a nonnegative normalized density preserves positivity and trace. The standard Gaussian characteristic integral gives, entry by entry in the clock spectral basis,
\begin{equation}
\begin{aligned}
\Psi_t(X)_{jk}&=\int_{\mathbb R}\gamma(s)\exp(-i\sqrt{2t}s(d_j-d_k))\,ds\; X_{jk},\\
&=\exp(-t(d_j-d_k)^2)X_{jk},\\
\Psi_0&=\mathrm{id},\quad \Psi_s\circ\Psi_t=\Psi_{s+t},\quad
\Psi_t(I)=I,\quad \operatorname{tr}\Psi_t(X)=\operatorname{tr}X.
\end{aligned}
\label{der:quantum:clock-damping:gaussian}
\end{equation}
This is a complete-positivity argument on arbitrary auxiliary dimensions, rather than a check only on the three-by-three positive cone. Finally differentiate the exact matrix entries at \(t=0\):
\begin{equation}
\frac d{dt}\Psi_t(X)\big|_{t=0}\,{}_{jk}=-(d_j-d_k)^2X_{jk}
=\big(-D_{\rm clk}^2X+2D_{\rm clk}XD_{\rm clk}-XD_{\rm clk}^2\big)_{jk}
=\big(-[D_{\rm clk},[D_{\rm clk},X]]\big)_{jk}.
\label{der:quantum:clock-damping:generator}
\end{equation}
No parameter \(t\), physical time law or heat-bath coupling is selected by the original multiplication table. Calling the mathematical family a channel is justified by complete positivity and trace preservation, not by a physical measurement identification.

\subsection*{Derivations: entropy, channel non-uniqueness and the return obstruction}
\paragraph{Two eigenlevels under Gaussian dephasing.} We prove \hyperref[thm:quantum:entropy:monotone]{the entropy theorem}. Let \(\psi_0,\psi_2\) be orthonormal eigenvectors of \(D_{\rm clk}\), with eigenvalues \(d_0=2-\sqrt3\) and \(d_2=2\). In the ordered two-dimensional subspace \(\operatorname{span}\{\psi_0,\psi_2\}\), the initial \(\rho_0=|v\rangle\langle v|\), \(v=(\psi_0+\psi_2)/\sqrt2\), and the selected dephasing family act by
\begin{equation}
\begin{gathered}
\rho_0=\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
\Psi_t(\rho_0)=\frac12\begin{pmatrix}1&\exp(-3t)\\\exp(-3t)&1\end{pmatrix},\\
(d_0-d_2)^2=3,\qquad \lambda_\pm(t)=\frac{1\pm \exp(-3t)}2.
\end{gathered}
\label{der:quantum:entropy:two-mode}
\end{equation}
The third qutrit eigenvalue is zero, since this example has support on precisely two clock eigenvectors. The trace is one and both displayed eigenvalues are nonnegative. With natural logarithms, \(S_{\rm vN}=h_2(\lambda_+)\). If \(t>0\) then \(1/2<\lambda_+(t)<1\), and
\begin{equation}
\frac{dS_{\rm vN}}{dt}=\log\frac{1-\lambda_+}{\lambda_+}\left(-\frac32 \exp(-3t)\right)>0,
\qquad S_{\rm vN}(0)=0,\quad\lim_{t\to\infty}S_{\rm vN}(t)=\log2.
\label{der:quantum:entropy:derivative}
\end{equation}
The strict sign is only for this example, with nonzero spectral gap. It is not a derivation of an empirical arrow of time; \(t\) is a selected nonnegative parameter.
\paragraph{Why an equally admissible CPTP completion can return the coherence.} We prove \hyperref[prop:quantum:entropy:reversal]{the distinct two-Kraus claim}. Let \(D\) be any positive definite finite Hermitian matrix, and define \(K_t=\exp(-tD)\), \(L_t=(I-\exp(-2tD))^{1/2}\). Both are Hermitian functions of \(D\), \(L_t\) is well-defined by the finite spectral theorem, and
\(K_t^\dagger K_t+L_t^\dagger L_t=\exp(-2tD)+I-\exp(-2tD)=I\), proving that \(\mathcal T_t(X)=K_tXK_t^\dagger+L_tXL_t^\dagger\) is CPTP. For distinct positive eigenvalues \(d_j,d_k\), the two real unit vectors
\(v_j(t)=(\exp(-td_j),\sqrt{1-\exp(-2td_j)})\) and \(v_k(t)=(\exp(-td_k),\sqrt{1-\exp(-2td_k)})\) are different for each finite \(t>0\). Their scalar product is precisely the off-diagonal coefficient, and strict Cauchy--Schwarz yields \(0<\eta_{jk}(t)<1\). Yet \(v_j(0)=v_k(0)=(1,0)\) and both tend to \((0,1)\) as \(t\to\infty\). Thus
\begin{equation}
\begin{gathered}
\eta_{jk}(t)=\exp(-t(d_j+d_k))\\
\phantom{\eta_{jk}(t)=}+\sqrt{(1-\exp(-2td_j))(1-\exp(-2td_k))},\\
\eta_{jk}(0)=\lim_{t\to\infty}\eta_{jk}(t)=1,
\quad 0<\eta_{jk}(t)<1\quad(d_j\ne d_k,\ t>0),\\
S_{\rm vN}(\mathcal T_t\rho_0)=h_2\!\left(\frac{1+\eta_{02}(t)}2\right),\qquad
S_{\rm vN}(\mathcal T_0\rho_0)=\lim_{t\to\infty}S_{\rm vN}(\mathcal T_t\rho_0)=0.
\end{gathered}
\label{der:quantum:entropy:return}
\end{equation}
Because its coherence decreases and later returns, this family is not a time-homogeneous dephasing semigroup for distinct eigenvalues. Equality of the endpoints is a direct no-go against claiming a unique irreversible process from a positive clock operator and CPTP alone. The Shannon entropy of a separately retained event-label history would require an independent record distribution and is not computed by this density-matrix formula.

\subsection*{Derivations: selection obstruction and exact scope}
\paragraph{Two inequivalent selected generators.} We prove \hyperref[thm:quantum:scope:nonunique]{the nonuniqueness theorem}. The earlier matrix-unit theorem provides all complex-linear endomorphisms of the declared negative half-clock carrier. In particular both \(H_0=0\) and \(H_1=D_{\rm clk}=2I-U_--U_-^\dagger\) are self-adjoint. Their selected unitary families \(V_t^{(a)}=\exp(-itH_a)\) each satisfy \(V_t^\dagger V_t=I\), but are distinct. In the normalized complex address frame \((f_0,f_1,f_2)\), \(U_-f_0=f_1\), whereas \(U_-^\dagger f_0=-if_2\), so
\begin{equation}
D_{\rm clk}f_0=(2I-U_--U_-^\dagger)f_0=2f_0-f_1+if_2.
\quad\Longrightarrow\quad [D_{\rm clk},P_0^{\rm ad}]f_0=-f_1+if_2\ne0.
\label{der:quantum:scope:nonunique}
\end{equation}
For \(\rho_t=V_t\rho_0V_t^\dagger\), finite differentiation gives \(\dot\rho_0=-i[H,\rho_0]\). With \(H_0\), this derivative is zero; with \(H_1\), it is not. Both choices are mathematical operators on the same derived carrier and satisfy the same Hilbert and unitary requirements, which suffices to disprove uniqueness of dynamics from the raw table alone. This does not deny the possibility of a separate selection principle: it identifies the exact missing data.
\paragraph{Linear-state selection obstruction.} We prove \hyperref[prop:quantum:scope:affine]{the stated affine no-go}. An affine map on the convex state space, including any CPTP linear map, must obey \(\Phi(\lambda\rho+(1-\lambda)\sigma)=\lambda\Phi(\rho)+(1-\lambda)\Phi(\sigma)\) for every \(0\le\lambda\le1\). Choosing \(\lambda=1/2\) and the two distinct orthogonal rank-one states \(P_0,P_1\) produces
\begin{equation}
\Phi(P_0)=P_0,\ \Phi(P_1)=P_1
\ \Longrightarrow\ \Phi\left(\tfrac12(P_0+P_1)\right)
=\tfrac12\Phi(P_0)+\tfrac12\Phi(P_1)
=\tfrac12(P_0+P_1)\ne P_0.
\label{der:quantum:scope:affine}
\end{equation}
The conclusion rules out this particular deterministic, endpoint-fixing prescription. It is not a no-go for selective instruments with explicit classical records or for all nonlinear or stochastic processes. Every mathematical result in the section is conditional on its typed inputs and on any explicitly chosen quantum representation or state premise.

\clearpage
\section{Complete Event Derivations}
\label{app:event:full-audit}

\subsection*{Labelled outcomes and their fibres}
\noindent Back to \hyperref[prop:event:retrospective]{the proposition}.
For a fixed \(s\), let the admissible labels be as in the definition. The observed outcome map is the composition of the label-to-state map and the declared reader. Its equal-value fibres are
\begin{equation}
 \ell\sim_s m\quad\Longleftrightarrow\quad
 \mathcal O(F_\ell(s))=\mathcal O(F_m(s)).
 \label{der:event:typed:fibre}
\end{equation}
An observation identifies a label exactly when its fibre is a singleton. If the input is unknown, one must instead use fibres of \((s,\ell)\mapsto\mathcal O(F_\ell(s))\) on the union of the admissible graphs. Individual inverses do not make this union injective. In particular, for two different successors of the same input the admissible relation contains the pairs
\begin{equation}
 (s,F_\ell(s)),\ (s,F_m(s)),\qquad F_\ell(s)\ne F_m(s).
 \label{der:event:typed:choice}
\end{equation}
Such a relation is not the graph of a single-valued successor map at \(s\), whether or not the reader distinguishes its two successors. A selector or an occurrence criterion is an additional requirement.

\subsection*{Common anchor and distinct candidate returns}
\noindent Back to \hyperref[prop:event:anchor:fibre]{the proposition}.
Use the action already proved in \eventowner{der:clock:anchor:raw-action}{the raw anchor-action equation} and the oriented successor from \eventowner{eq:clock:oriented:successor}{the clock definition}. The extension of \(U\) fixes \(e_0\); the raw left map fixes each rim basis element and maps \(e_0\) to \(e_{16}\). Therefore
\begin{equation}
 L_{e_{16}} U^j(e_0+e_4)=L_{e_{16}}(e_0+e_{4+j})=e_{16}+e_{4+j},\qquad j=0,1,6.
 \label{der:event:anchor:outputs}
\end{equation}
These states are distinct by linear independence of the original basis. The rim summands have zero anchor coefficients, so both signed values follow directly:
\begin{equation}
 \chi_+(e_{16}+e_{4+j})=1,\qquad
 \chi_-(e_{16}+e_{4+j})=-1.
 \label{der:event:anchor:characters}
\end{equation}
No raw multiplication rule has been modified. The common anchor output is a collision of the comparison reader, not an equivalence of the full maps or a rule selecting one.

\subsection*{Labelled pairs and an explicit bracketed witness}
\noindent Back to \hyperref[prop:event:windows:fibre]{the proposition}.
The fixed address chart has a unique representative in \(\{0,\ldots,11\}\) for each residue. The directed difference and initial label reconstruct the second label, and hence every raw pair attribute:
\begin{equation}
 s=[r+d]_{12},\quad c_{\rm lane}=[2r+d]_4,\quad \Delta=\min(d,12-d).
 \label{der:event:windows:labels}
\end{equation}
Apply the signed lane rule in \eventowner{eq:clock:channels:law}{the raw channel equation} to the six ordered pairs
\[ (0,1),\ (1,2),\ (0,2),\ (2,0),\ (0,5),\ (0,6). \] The resulting triples (displacement, lane, product), with the lane recorded for the forbidden pairs only as an address sum, are
\begin{equation}
 (1,1,e_0),\ (1,3,e_{16}),\ (2,2,e_{16}),\ (10,2,e_{16}),\ (5,1,0_V),\ (6,2,0_V).
 \label{der:event:windows:collision}
\end{equation}
The first two products have the same positive character; the next two exhibit direction loss even in the full product. The final two share a raw zero but have different separations. For the left-associated word, the table and its unit give
\begin{equation}
 e_4e_5=e_0,\quad (e_4e_5)e_9=e_0e_9=e_9,\quad
 (((e_4e_5)e_9)e_5)=e_9e_5=e_{16}.
 \label{der:event:windows:word}
\end{equation}
The direct pair \(e_4e_9\) is nevertheless forbidden. No change of brackets or claim of a new raw binary edge has been used.

A change of the brackets can also change the return without changing the four ordered factors. Indeed \(e_5e_9=e_{16}\), \(e_4(e_5e_9)=e_4\), and multiplication on the right by \(e_5\) gives
\begin{equation}
 (e_4(e_5e_9))e_5=e_0\ne e_{16}=(((e_4e_5)e_9)e_5).
 \label{der:event:windows:rebracket}
\end{equation}
Hence the operation tree must accompany the ordered factors if their evaluation is to be recovered.

\subsection*{Block recovery of the event coefficient state}
\noindent Back to \hyperref[thm:event:fullreader]{the theorem}.
For \(1\le i\le15\), the products \(e_i e_0=e_i e_{16}=e_i\) have zero anchor coefficients. Therefore, retaining the row-equals-left-factor convention and the previous determinant \(\det B_{15}=-518400\) from \eventowner{eq:clock:24:all15}{the ordered fifteen-dimensional reader}, the left values satisfy
\begin{equation}
 \chi_+(e_i x)=\sum_{j=1}^{15}\chi_+(e_i e_j)x_j,
 \quad (\chi_+(e_i x))_{i=1}^{15}=B_{15}(x_i)_{i=1}^{15}.
 \label{der:event:fullreader:block}
\end{equation}
The anchor block is independent of these fifteen values. Adding and subtracting its two outputs gives the inverse of the full record:
\begin{equation}
 a=\tfrac12(\chi_+(x)+\chi_-(x)),\quad b=\tfrac12(\chi_+(x)-\chi_-(x)),\quad
 (x_i)=B_{15}^{-1}(\chi_+(e_i x))_{i=1}^{15}.
 \label{der:event:fullreader:inverse}
\end{equation}
The determinant is \((-2)(-518400)=1036800\) in the declared coordinate order. This combines previous invertible coefficient blocks for event comparison; the earlier determinant proof is not repeated. It recovers the algebra element and no unrecorded metadata.

\subsection*{Row-substitution rejection and conditional branch comparison}
\noindent Back to \hyperref[prop:event:rowidentity]{the row-identity proposition} and \hyperref[prop:event:branch:witness]{the branch proposition}.
The original signed reader has rank ten and kernel \(\operatorname{span}(\mathbf1,h)\). Its first ten rows are independent, because the earlier completed square minor in \eventowner{der:bridges:diagonal:minor}{the marked completion proof} is nonzero. On this two-dimensional kernel, \(h^{\mathsf T}\) has values \(0,12\) and \(\mathbf1^{\mathsf T}\) has values \(12,0\) on \((\mathbf1,h)\), respectively. The three row choices have kernels
\begin{equation}
 \mathbb R\mathbf1,\qquad\operatorname{span}(\mathbf1,h),\qquad\mathbb Rh,
 \label{der:event:rowidentity:kernel}
\end{equation}
respectively. By the source-gap equation in \eventowner{der:bridges:common:source-gap}{the weighted common-record proof},
\begin{equation}
 (Dh)_{10}-(Dh)_0=2\left(\gamma_\Lambda^{-77}-\gamma_\Lambda^{-85}
 +\gamma_\Lambda^{-71}-\gamma_\Lambda^{-79}
 +\gamma_\Lambda^{-5}-\gamma_\Lambda^{-23}
 +\gamma_\Lambda^{-3}-\gamma_\Lambda^{-13}\right)>0.
 \label{der:event:rowidentity:witness}
\end{equation}
Every displayed difference is positive. Both wrong readers identify \(0\) with \(h\), whereas \(D0=0\) and \(Dh\ne0\); no map from either wrong record can produce \(Dx\) for all \(x\). The correct record identifies only differences along \(\mathbf1\), killed by \(D\), as already proved. The new comparison is the equal-rank substitution by the uniform row.

For the branch comparison, sum columns of the ordered \(G\) over the even and odd row sets. The signed channel formula gives three in the matching parity and zero in the opposite parity: each column has the diagonal \(-1\), two symmetric distance-two and two symmetric distance-four entries of \(+1\) in its own parity; the four opposite-parity signed entries cancel. Thus for \(z\) on the rim
\begin{equation}
 \ell_{\rm even}(z)=3\sum_{r\ {\rm even}}z_r,\qquad
 \ell_{\rm odd}(z)=3\sum_{r\ {\rm odd}}z_r.
 \label{der:event:branch:parity}
\end{equation}
The sums are unchanged by \(U^2\) acting on \(z\). The fixed response has zero column sums. Its only contributions to the even sum of \(D e_4\) come from the four incident odd-window edges at address zero; their exponents are \(-85,-79,-23,-13\). Contributions of even-window edges cancel within that even sum. Consequently
\begin{equation}
 \sum_{r\ {\rm even}}(D e_4)_r=\sum_{k\in\{-85,-79,-23,-13\}}\gamma_\Lambda^k>0,
 \qquad \sum_{r\ {\rm odd}}(D e_4)_r=-\sum_{r\ {\rm even}}(D e_4)_r.
 \label{der:event:branch:weights}
\end{equation}
This calculation uses the fixed source response, not a new choice of weights. Define the two test rules at a zero return bit: choose \(M\) for a strictly positive indicated sum, \(A\) otherwise. Since both labels are legal on this declared comparison domain, the same input gives
\begin{equation}
 \text{even-sum rule}\ \mapsto M:(1,1,0)\mapsto(2,1,0),\qquad
 \text{odd-sum rule}\ \mapsto A:(1,1,0)\mapsto(1,1,1).
 \label{der:event:branch:policies}
\end{equation}
The two possible outcomes are distinct. Relabelling invariance of the output sums does not make either threshold a raw law of occurrence. No implication about the time of occurrence follows.

\subsection*{Legal words, unique factorization and the word count}
\noindent Back to \hyperref[thm:event:w5:grammar]{the theorem}.
At bit zero a first \(M\) consumes one symbol and leaves bit zero. A first \(A\) consumes one symbol and leaves bit one; unless the word ends there, only \(B\) is permitted and it returns to bit zero. No \(B\) can begin a word from bit zero. Repeating these statements on the suffix, including the empty suffix, proves both necessity and sufficiency of the grammar by induction on word length. The first letter determines the first token uniquely and the same induction gives uniqueness of every token. In particular, an outstanding \(A\) can occur only as the terminal incomplete token:
\begin{equation}
 w=t_1\cdots t_j A^b,\qquad t_i\in\{M,AB\},\quad b\in\{0,1\}.
 \label{der:event:w5:token}
\end{equation}
Here \(A^0\) denotes the empty word, not the unit of a new raw algebra. Let \(c_n\) and \(d_n\) count length-\(n\) legal words ending at bits zero and one, respectively. The empty prefix gives \((c_0,d_0)=(1,0)\). At the next step, \(M\) and \(B\) are the two disjoint sources of bit zero, whereas \(A\) is the only source of bit one. Thus
\begin{equation}
 \binom{c_{n+1}}{d_{n+1}}=
 \begin{pmatrix}1&1\\1&0\end{pmatrix}\binom{c_n}{d_n},\quad
 (c_n,d_n)=(F_{n+1},F_n),\quad c_n+d_n=F_{n+2}.
 \label{der:event:w5:fib}
\end{equation}
The middle equality follows by induction from \((F_1,F_0)\); no spectral asymptotic is needed. Each \(M\) contributes one letter and no advance, each complete \(AB\) contributes two of each, and the remaining \(A\) contributes one of each. Adding these contributions yields
\begin{equation}
 |w|=m+2k+b,\qquad n_{\rm tick}(w)=2k+b,\qquad
 r_{\rm out}=[r_{\rm in}+2k+b]_{12}.
 \label{der:event:w5:counts}
\end{equation}
The computation distinguishes the permitted set from a particular realized word. The grammar supplies no probability assignment and no clock calibration.

\subsection*{Exact construction and compatibility of the root writers}
\noindent Back to \hyperref[thm:event:w5:operators]{the theorem}.
In the ordered arm basis the columns \((u,v,e_1)\) form the matrix \(\begin{psmallmatrix}1&0&1\\-1&1&0\\0&-1&0\end{psmallmatrix}\), of determinant one. Equating the three coefficients in \(pu+qv+a e_1\) gives \(x_1=p+a,x_2=-p+q,x_3=-q\). Solving in reverse and multiplying the root columns in the ordinary coefficient inner product yields
\begin{equation}
 (p,q,a)=(-x_2-x_3,-x_3,x_1+x_2+x_3),\qquad
 (\langle u_i,u_j\rangle)_{u_1=u,u_2=v}=\begin{pmatrix}2&-1\\-1&2\end{pmatrix}.
 \label{der:event:roots:coords}
\end{equation}
Consequently \(\pi_p(u)=\pi_q(v)=1\), \(\pi_q(u)=\pi_p(v)=0\). The two added rank-one maps square to zero, so their inverse shears subtract them. Their restrictions to \((p,q)\) are
\begin{equation}
 \mathsf L_2=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 \mathsf R_2=\begin{pmatrix}1&0\\1&1\end{pmatrix},\quad
 \mathsf L_2\mathsf R_2-\mathsf R_2\mathsf L_2=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
 \label{der:event:roots:shears}
\end{equation}
Both are integral and have determinant one. Each preserves \(a,c\) because \(a(u)=a(v)=c(u)=c(v)=0\). Next \(a(p_-)=c(p_-)=\ell_1(p_-)=0\), and \(\ell_1(e_0+e_1)=1+1-2=0\). Thus \(H^2=B_w^2=(G_1-I)^2=0\). The first two gate maps leave \(a,c\) unchanged; they add half-integral multiples of \(e_0-e_{16}\) which are integral precisely on the stated domains (\(a\) even for \(H\), \(c\) even for \(B_w\)). Odd \(a+c\) ensures the latter when \(b=1\). For \(G_1\), the two new functional values are
\begin{equation}
 a(G_1x)=a(x)+\ell_1(x),\quad c(G_1x)=c(x)+\ell_1(x),\quad
 \ell_1(x)\equiv a(x)+c(x)\equiv1\pmod2.
 \label{der:event:roots:gate}
\end{equation}
Hence it preserves the odd gate and toggles \(b\). The clock is the identity on the anchor and arms, and both root covectors vanish on \(e_0+e_1,p_-\); thus the intervening gate and clock maps preserve both root coordinates.

For envelope membership, every original left map preserves the ideal line \(\mathbb Rp_-\). Its stabilizer in the 17-dimensional matrix algebra has dimension \(17^2-16=273\): in a basis beginning with \(p_-\) the first column has sixteen forced zero entries. The previously established rank 273 of the left-word span therefore identifies the entire stabilizer. Each declared factor above preserves this line (indeed fixes \(p_-\)); the clock realization is already established in \eventowner{eq:clock:24:clock}{the left-word clock equation}. As an explicit check of the nontrivial gate, with \(L_i=L_{e_i}\), the ordered raw left matrices give
\begin{equation}
\begin{aligned}
G_1-I={}&\tfrac12(L_1-L_3+L_{16}L_1+L_{16}L_3)
 -L_1^2-L_1L_3\\
 &+L_1^2L_3-L_1L_2L_1+L_{16}L_1^2 .
\end{aligned}
\label{der:event:roots:leftcert}
\end{equation}
To obtain this certificate multiply each operator word right to left on the original basis. The combined columns, in order \(0,1,2,3,4,\ldots,15,16\), are \(e_0+e_1,-e_0-e_1,e_0+e_1,e_0+e_1,0_V,\ldots,0_V,e_0+e_1\), exactly the row \(\ell_1=(1,-1,1,1,0,\ldots,0,1)\) times \(e_0+e_1\). This is a composition calculation, not reassociation of raw elements. Each factor is invertible, with inverse of its rank-one unipotent factor obtained by subtraction; \(U^{-1}=U^{11}\). On the rim the only nonidentity factor is \(U\). Combining the gate toggle and the root actions, in the written order of compositions, gives
\begin{equation}
 F_M:(p,q,0)\mapsto(p+q,q,0),\quad
 F_A:(p,q,0)\mapsto(p,q,1),\quad
 F_B:(p,q,1)\mapsto(p,p+q,0).
 \label{der:event:roots:actions}
\end{equation}
The argument proves the specified domains, their integral preservation and exact actions, without assigning a unique future letter. The full-line stabilizer is an associative operator algebra, not the raw multiplication.

\subsection*{Inverse algorithm and distinct counterexamples}
\noindent Back to \hyperref[thm:event:w5:inverse]{the theorem} and \hyperref[prop:event:inverse:scope]{the proposition}.
The seed has \(x_0=1,x_1=1,x_3=-1\) and its other coefficients zero, so Eq.~\ref{der:event:roots:coords} gives
\begin{equation}
 (p,q,a,c,b)=(1,1,0,1,0).
 \label{der:event:inverse:seed}
\end{equation}
The bit gives the unique optional final \(A\) by Eq.~\ref{der:event:w5:token}. It has no root effect. For the completed tokens the two maps on positive pairs are precisely the writers of \eventowner{thm:clock:31:writer}{the predecessor theorem}. Their image regions are disjoint: \(M\) gives first coordinate larger, while \(AB\) gives second coordinate larger. Their inverses on those regions subtract the smaller coordinate. The gcd is unchanged, because common divisors of \(p,q\) are exactly common divisors of \(p+q,q\), and likewise for \(p,p+q\). Each inverse preserves positive integrality and decreases the sum:
\begin{equation}
 \begin{array}{ll}
 p>q:&p-q+q=p<p+q,\\
 q>p:&p+q-p=q<p+q.
 \end{array}
 \qquad p=q\ \Longrightarrow\ p=q=1\quad(\gcd(p,q)=1).
 \label{der:event:inverse:descent}
\end{equation}
A strictly decreasing positive integral sum terminates. The recovered last tokens, in reverse order, are unique; reading them in chronological order and appending the saved terminal letter gives precisely the original word. This applies to all finite lengths, without using a bound on the enumeration. It relies on the specific known seed and on keeping the terminal bit.

For \(x=e_0+e_1-e_2\) we have \(p=1,q=0,a=0,c=1\). Therefore \(Hx=0\) and \(u\pi_q(x)=0\). In contrast, at the positive seed, \(F_A\) changes the bit while leaving the two root coordinates unchanged. Hence
\begin{equation}
 F_M(e_0+e_1-e_2)=e_0+e_1-e_2,\qquad
 (p,q)(\epsilon_{\rm empty})=(p,q)(A)=(1,1).
 \label{der:event:inverse:boundary}
\end{equation}
Neither equality is permitted to erase the domain or bit from the theorem.

For the auxiliary countermodel, take the separate carrier \(\Lambda^2F\), basis \((e_1\wedge e_2,e_2\wedge e_3,e_3\wedge e_1)\). Extend the matrices \(\mathsf L_2,\mathsf R_2\) by a third identity coordinate in the original arm basis (not the positive root record). Apply each extended map to both factors of each wedge. The first basis wedge is fixed by both, while the second and third receive the elementary mixed terms. This gives
\begin{equation}
 T_M=\begin{pmatrix}1&0&0\\0&1&0\\0&-1&1\end{pmatrix},\quad
 T_B=\begin{pmatrix}1&0&0\\0&1&-1\\0&0&1\end{pmatrix},\quad
 T_M-T_B=\begin{pmatrix}0&0&0\\0&0&1\\0&-1&0\end{pmatrix}.
 \label{der:event:inverse:aux}
\end{equation}
The kernel of the difference is exactly the first wedge line. Even an injective reader of that output cannot recover the label for an input on the line. This fact concerns an auxiliary exterior-square action, not the operators of Eq.~\ref{eq:event:w5:operators}. The full positive record identifies the past without deciding the next legal branch.

\subsection*{True clock circuits and unwrapped word order}
\noindent Back to \hyperref[thm:event:w5:history]{the theorem}.
From Eq.~\ref{der:event:w5:counts}, \(2k+b=24\) forces \(b=0\) and \(k=12\). A word of depth \(24+m\) has exactly \(m\) occurrences of \(M\). There are thirteen gaps before, between and after the twelve completed \(AB\) tokens, and no \(M\) can occur inside an \(AB\). Thus a word is equivalent to its thirteen nonnegative gap counts with sum \(m\). Conversely every such gap count gives one legal word by placing the prescribed number of \(M\)'s in each gap. In a sequence of \(m\) stars and twelve separators, choosing the separator positions is equivalent to specifying these counts, giving
\begin{equation}
 \#\{(m_0,\ldots,m_{12})\in\mathbb Z_{\ge0}^{13}:\sum_{j=0}^{12}m_j=m\}
 =\binom{m+12}{12}.
 \label{der:event:history:slots}
\end{equation}
All these words have address increment zero modulo twelve and bit zero. Their root records are distinct by the all-length inverse, not by a finite enumeration.

For the short witness, compose the declared letter actions in chronological order:
\begin{equation}
\begin{aligned}
 MAB:&\ (1,1,0)\xrightarrow{M}(2,1,0)\xrightarrow{A}(2,1,1)\xrightarrow{B}(2,3,0),\\
 ABM:&\ (1,1,0)\xrightarrow{A}(1,1,1)\xrightarrow{B}(1,2,0)\xrightarrow{M}(3,2,0).
\end{aligned}
\label{der:event:history:words}
\end{equation}
The respective cumulative tick sequences are \((0,0,1,2)\) and \((0,1,2,2)\), at the same word depths \(0,1,2,3\). This supplies the plotted data. Since the full word recovers the unwrapped advance count, the winding number \(\lfloor n_{\rm tick}/12\rfloor\) may also be computed given an initial address convention. Such a winding label is not an independently assigned seam sign. The earlier unilateral-shift nonreturn theorem is used by reference, not repeated or identified with physical time.

\subsection*{Weighted composition, exact field certificates and application counts}
\noindent Back to \hyperref[thm:event:w5:schedule]{the theorem} and \hyperref[prop:event:w5:timing]{the proposition}.
Every factor of Eq.~\ref{eq:event:w5:operators} has zero mixed anchor--arm/rim blocks; its root and gate covectors depend only on the anchor and arms. The extension \(\widehat D\) is their identity there. In particular
\begin{equation}
 \pi_p\widehat D=\pi_p,\quad \pi_q\widehat D=\pi_q,\quad a\widehat D=a,\quad c\widehat D=c.
 \label{der:event:schedule:root}
\end{equation}
Since the next record coordinates and bit depend only on these retained data, induction on the legal letters proves unchanged root and bit under either insertion schedule. The anchor--arm part remains integral; no integrality of the damped rim is asserted. In the letter schedule the three rim factors are \(D,DU,DU\). Multiplication in reverse chronological order gives
\begin{equation}
 \begin{array}{c|cc}
 &MAB&ABM\\\hline
 \text{letter}&(DU)(DU)D&D(DU)(DU)\\
 \text{tick}&(DU)(DU)&(DU)(DU).
 \end{array}
 \label{der:event:schedule:compose}
\end{equation}
The matrix \(D\) is the prescribed sum of 48 weighted edge forms, each at the ordered endpoints \(i,j=[i+d]_{12}\), \(1\le d\le4\), with weight \(\gamma_\Lambda^{8+i+j-32d}\). In coefficient indices its edge contributes \(+w\) to entries \((i,i),(j,j)\) and \(-w\) to \((i,j),(j,i)\). This constructs the 192 signed contributions in the fixed basis, with no weights assigned to forbidden windows. Both row and column sums vanish; \(U\mathbf1=\mathbf1\), so the difference of the two letter operators annihilates \(\mathbf1\). Its rank is at most 11. The field lemma \eventowner{der:lambda:grading:irreducibility}{the degree-64 irreducibility proof} identifies the minimal polynomial \(X^{64}-X^{32}-1\). All entries are Laurent polynomials in its positive root, hence nonzero modular minors at nonzero roots of the polynomial are exact lower-bound certificates over \(\mathbb K\).

At \((P,g)=(101,4)\), substitute \(g^k\bmod P\) for every signed edge contribution (negative powers by modular inverse). Form the two products in Eq.~\ref{der:event:schedule:compose}. Gaussian elimination of their difference and of \(D-I_R\) gives the following reproducible certificates, using zero-based row/column addresses and the leading principal eleven-row and eleven-column submatrix of the difference:
\begin{equation}
 \begin{gathered}
 g^{64}-g^{32}-1\equiv0\pmod P,\quad
 [DUDUD-D^2UDU]_{00}\equiv41\pmod P,\\
 \det([DUDUD-D^2UDU]_{0:10,0:10})\equiv31\pmod P,\quad
 \det(D-I_R)\equiv2\pmod P.
 \end{gathered}
 \label{der:event:schedule:field}
\end{equation}
The elimination rule used for each square array is explicit: start with its entries reduced modulo \(P\), set the signed pivot product to 1, interchange the first available nonzero pivot row with the current row, and multiply the product by \(-1\) for each interchange. At column \(j\), with pivot \(a_{jj}\ne0\), replace each lower row by \(R_i-(a_{ij}a_{jj}^{-1})R_j\), multiplying the pivot product by \(a_{jj}\). The product of all pivots with the row-swap signs is the determinant; a missing pivot makes the determinant zero. This uses only arithmetic in the specified finite field. The independently repeated certificates at \((P,g)=(131,10),(181,18)\) are, respectively, \((77,88)\) and \((65,86)\) for (leading minor, determinant of \(D-I_R\)).
Here the index interval is inclusive. Both determinants are nonzero, so the difference has rank at least 11, hence exactly 11, and \(D-I_R\) is invertible. For the stated ordered positive reader \(G\), invertibility was proved in \eventowner{thm:clock:17:twelve}{the full rim-reader theorem}. Thus
\begin{equation}
 G(D-I_R)x=0\iff (D-I_R)x=0\iff x=0.
 \label{der:event:schedule:observe}
\end{equation}
If all weights are replaced by one in a separate control, the resulting circulant Laplacian commutes with \(U\), so the first two letter products coincide. This confirms that the order effect uses the fixed nonuniform response. At the original zero-rim seed all factors are homogeneous on the rim; zero remains zero under either schedule. The nonzero-input reader comparison cannot supply a missing physical coupling or select a schedule.

Finally unique tokenization gives the letter multiplicities \((\#M,\#A,\#B)=(m,k+b,k)\). Their scalar weighted sum is
\begin{equation}
 \alpha_M\#M+\alpha_A\#A+\alpha_B\#B
 =\alpha_Mm+(\alpha_A+\alpha_B)k+\alpha_A b.
 \label{der:event:schedule:counts}
\end{equation}
This counts applications, with no assumption that matrices commute or that the count is a physical duration. The two schedules differ at every \(M\) in their application count; the actual matrix difference is a separate result.

\subsection*{Strict order and arbitrary-cut reconstruction}
\noindent Back to \hyperref[thm:event:cut:order]{the theorem}.
Use exactly the three record updates of Eq.~\ref{eq:event:w5:letters}. Subtract the initial height from each final height:
\begin{equation}
\begin{aligned}
 2(p+2q)-2(p+q)&=2q,\\
 (2(p+q)+1)-2(p+q)&=1,\\
 2(2p+q)-(2(p+q)+1)&=2p-1>0 .
\end{aligned}
\label{der:event:cut:height}
\end{equation}
The third line uses the input bit one; the first two use bit zero. Thus the return bit resolves the constant pair level across \(A\). For any final triple \((P,Q,b')\) with both coordinates positive, invert the three maps separately, keeping the required domain bit and the inequalities on the predecessor:
\begin{equation}
\begin{array}{c|c|c}
\text{output condition}&\text{last label}&\text{predecessor}\\\hline
 b'=1&A&(P,Q,0)\\
 b'=0,\ P>Q&M&(P-Q,Q,0)\\
 b'=0,\ Q>P&B&(P,Q-P,1)
\end{array}
\label{der:event:cut:predecessor}
\end{equation}
The three rows are disjoint: the forward images of \(M,B\) have opposite strict coordinate inequalities, and \(A\) alone ends at bit one. For bit zero and equality, no row is valid. For a known cut \(s_0\) and a reachable terminal record \(s_f\), reverse the unique row until \(s_0\). Each reversal decreases the nonnegative integer height, and an actually reached endpoint has the predecessor given by its last letter. Induction on the actual word length now gives
\begin{equation}
 \operatorname{rev}_{s_0}(s_f)=w,
 \qquad |w|\le N_{\rm W5}(s_f)-N_{\rm W5}(s_0),
 \label{der:event:cut:stop}
\end{equation}
where \(\operatorname{rev}_{s_0}\) denotes this local reverse algorithm followed by reversal of the list of labels. Stop at the known cut, including if it has bit one; a terminal record not reaching that cut is not declared reachable. No gcd assumption is needed for this argument. At bit zero the forward images \((p+q,q,0)\) and \((p,q,1)\) are different and both legal. Their existence supplies no choice. The fixed seed inverse remains Theorem~\ref{thm:event:w5:inverse}; the new height and arbitrary-cut statement do not repeat its token proof.

\subsection*{The explicitly typed intermediate record}
\noindent Back to \hyperref[prop:event:stages:token]{the proposition}.
Equation~\ref{eq:event:w5:letters} gives the first map \(A\) only at bit zero. Its image has bit one and lies in the domain of \(B\). Substitution in chronological order yields
\begin{equation}
 (F_B F_A)_{\rm rec}(p,q,0)=(p,p+q,0),\qquad
 (U U)e_{4+r}=e_{4+[r+2]_{12}}.
 \label{der:event:stages:composition}
\end{equation}
Here the subscript denotes the induced record action, not a new raw product. The intermediate pair is unchanged, but its bit and address differ. Using Eq.~\ref{eq:event:cut:height}, the total height increment is \(1+(2p-1)=2p\). The before and after records differ by \(p\) in the second coordinate. The reader of the bit alone and the reader of the pair alone lose different information:
\begin{equation}
 b_{\rm before}=b_{\rm after}=0,\quad q_{\rm after}-q_{\rm before}=p>0,
 \qquad (p,q)_{\rm before}=(p,q)_{\rm intermediate}.
 \label{der:event:stages:loss}
\end{equation}
Thus neither tag return nor unchanged intermediate pair implies equality of the full record. A triple of observations is not automatically a realization of this token; its two admissible steps must be specified.

\subsection*{Marked diagonal contrasts and their exact returns}
\noindent Back to \hyperref[prop:event:phase:sign]{the proposition}.
Use the canonical positive residue convention \(d_t\) of the diagonal-transport theorem. The negative-index convention in a local quarter-phase chart is not a second definition of these marked sums. Because \(U^3d_t=d_{[t+3]_4}\),
\begin{equation}
 U^3X=d_3-d_1=Y,\quad U^3Y=d_2-d_0=-X,
 \quad U^6X=-X,\quad U^{12}X=X.
 \label{der:event:phase:clock}
\end{equation}
Use the exact signed product table of \eventowner{eq:clock:diag:products}{the four diagonal sums}, proved in \eventowner{der:clock:diag:table}{the diagonal product derivation}. No new proof of the table is required.
Bilinearity, without changing any raw association, now gives
\begin{equation}
\begin{aligned}
 X^2&=d_0^2+d_2^2-d_0d_2-d_2d_0=6e_0-12e_{16},\\
 Y^2&=d_3^2+d_1^2-d_3d_1-d_1d_3=-18e_0+12e_{16},\\
 XY&=YX=0_V.
\end{aligned}
\label{der:event:phase:expand}
\end{equation}
Applying \(\chi_\pm\) to the anchor coefficients yields
\begin{equation}
 (\chi_+(X^2),\chi_-(X^2))=(-6,18),\quad
 (\chi_+(Y^2),\chi_-(Y^2))=(-6,-30),\quad (-X)^2=X^2.
 \label{der:event:phase:chars}
\end{equation}
Since the disjoint diagonal sums are independent, \(X\ne0_V\), hence \(-X\ne X\). The two-valued phase label of the four-cycle cannot encode its sign. The phase label is not identified with a W5 return bit, an anchor idempotent, or a coherence slice. The table serves as a signed event-reading example; no temporal or metric interpretation is added.

\subsection*{Exact real-coordinate certificate for the selected coherence reader}
\noindent Back to \hyperref[thm:event:coherence:ranks]{the theorem}. Write \(r_3=\sqrt3\), \(r_5=\sqrt5\) locally. The cross-product matrix has square \(\mathbf n\mathbf n^{\mathsf T}-I_3\); hence \(A_{\rm coh}^2=I_3-\mathbf n\mathbf n^{\mathsf T}\). Substitution in Eq.~\ref{eq:event:coherence:transport} gives
\begin{equation}
 T_{\rm coh}=\begin{pmatrix}\alpha&\beta&\zeta\\\zeta&\alpha&\beta\\\beta&\zeta&\alpha\end{pmatrix},\quad
 \alpha=(-r_3+i(r_5-2))/6,\quad \beta=(r_3+i(r_5-2))/6,\quad
 \zeta=-i(r_5+1)/3 .
 \label{der:event:coh:matrix}
\end{equation}
Use the real coefficient basis of three diagonal matrix units followed by the symmetric and imaginary antisymmetric off-diagonal pairs 01,02,12, in that order. Let \(f_l\) be the local coordinate columns in \(\mathbb C^3\) (not raw elements). For \(V=QT_{\rm coh}^j\), the columns of the real observation block are obtained from the three types of two-by-two matrices
\begin{equation}
 (Vf_l)(Vf_l)^\dagger,\quad (Vf_l)(Vf_m)^\dagger+(Vf_m)(Vf_l)^\dagger,
 \quad i((Vf_l)(Vf_m)^\dagger-(Vf_m)(Vf_l)^\dagger).
 \label{der:event:coh:rows}
\end{equation}
Read their coordinates as \((C_{00},C_{11},\Re C_{01},\Im C_{01})\). The initial four rows select columns 0,1,3,4 (zero-based); hence rank four. For two reads, the two complex row planes of dimension two in \(\mathbb C^3\) have a common nonzero row. Its squared Hermitian evaluation is a nonzero real functional representable using either block. Thus the two four-dimensional observation row spaces intersect and rank is at most seven. Eliminating the first four coordinates leaves the first three rows of the second block, on columns 2,5,6 and 7,8, in the form \([K_3\ V_3]\), with
\begin{equation}
\begin{aligned}
18K_3&=\begin{pmatrix}12+4r_5&-6+2r_5&2r_3(1+r_5)\\6-2r_5&-6+2r_5&2r_3(1+r_5)\\-3+r_5&15+2r_5&r_3(2-r_5)\end{pmatrix},\\
18V_3&=\begin{pmatrix}-6+2r_5&-2r_3(1+r_5)\\6-4r_5&2r_3(2-r_5)\\3-r_5&r_3(1+r_5)\end{pmatrix},\\
\det K_3&=-8r_3(r_5+2)/81\ne0.
\end{aligned}
\label{der:event:coh:pivot}
\end{equation}
The determinant follows by subtracting the second row from the first, then expanding along its first entry. Therefore rank is seven. The first two diagonal-read rows at the third sample, on the same remaining columns, are \([Z_3\ W_3]\), with \(9Z_3=\begin{psmallmatrix}4&-7&\sqrt{15}\\16&-4&4\sqrt{15}\end{psmallmatrix}\), \(9W_3=\begin{psmallmatrix}-4&-4\sqrt{15}\\-4&-4\sqrt{15}\end{psmallmatrix}\). Eliminate their first three columns by subtracting \(Z_3K_3^{-1}\) times the previous three rows. The exact remaining minor is
\begin{equation}
\begin{aligned}
 W_3-Z_3K_3^{-1}V_3&=\begin{pmatrix}-1/3&-\sqrt{15}/3\\-7/3+r_5&(r_3-\sqrt{15})/3\end{pmatrix},\\
 \det\begin{pmatrix}K_3&V_3\\Z_3&W_3\end{pmatrix}&=\det K_3\,(14r_3/9-2\sqrt{15}/3)=16(1-r_5)/243\ne0.
\end{aligned}
\label{der:event:coh:schur}
\end{equation}
This is an explicit nine-column minor of the full observation matrix and establishes rank nine. The two-dimensional nullspace of \(O_2\) is given by solving \(K_3 x=-V_3 y\), with \(x\) corresponding to columns 2,5,6 and \(y\) to columns 7,8. Its first coordinate is not identically zero because the first row of \(K_3^{-1}V_3\) is \(((7-3r_5)/4,r_3(1-r_5)/4)\). It is the sole unobserved diagonal coordinate after the initial reading. Adding trace thus imposes one independent condition, giving rank eight. An explicit nonzero traceless solution of this elimination is
\begin{equation}
 H_0=\begin{pmatrix}0&0&h_1\\0&0&h_2\\\bar h_1&\bar h_2&0\end{pmatrix},\quad
 h_1=9-3r_5+ir_3(r_5-7),\quad h_2=-18-6r_5-2ir_3(r_5-1),\quad
 O_2H_0=0.
 \label{der:event:coh:normalized}
\end{equation}
Indeed substituting \(x=(0,\Re h_1,\Im h_1)^{\mathsf T}\), \(y=(\Re h_2,\Im h_2)^{\mathsf T}\) in \(K_3x+V_3y\) gives zero, using \(r_3^2=3,r_5^2=5\). The first three independent second-read rows span that read modulo the first block by rank seven. This proves the full null claim. Also \(\|H_0\|_F^2=2(|h_1|^2+|h_2|^2)=1728+192r_5\). Put \(L_0=1+\|H_0\|_F^2\); the inequality \((\|H_0\|_F-1)^2\ge0\) implies \(\|H_0\|_{\rm op}\le L_0/2\). Therefore
\begin{equation}
 \rho_\pm=I_3/3\pm H_0/(3L_0)\succeq I_3/6,\quad
 \operatorname{tr}\rho_\pm=1,\quad O_2\rho_+=O_2\rho_-,\quad O_3\rho_+\ne O_3\rho_-.
 \label{der:event:coh:positive}
\end{equation}
The last inequality uses the already proved injectivity, not a positivity assumption. This is a normalized mixed-matrix witness; a pure-state restriction is a different problem. For the row substitution, each block now has its last coordinate equal to its third. The nine nonduplicate rows of the three-read matrix are specified by Eq.~\ref{der:event:coh:rows} at \(j=0,1,2\), taking the first three outputs only. Exact elimination over \(\mathbb Q(r_3,r_5)\) gives
\begin{equation}
 \operatorname{rank}O^{\rm repl}_1=3,\quad
 \operatorname{rank}O^{\rm repl}_2=6,\quad
 \operatorname{rank}O^{\rm repl}_3=9.
 \label{der:event:coh:mutation}
\end{equation}
The six-row minor of the original O2 with rows \(0,1,2,4,5,6\) and columns \(0,1,2,3,4,5\) is \((41r_3+13\sqrt{15})/162\ne0\). The determinant on rows \(0,1,2,4,5,6,8,9,10\) of the original O3, with all nine columns, is \(-(80r_3+48\sqrt{15})/243\ne0\). These values result from Eq.~\ref{der:event:coh:rows} by eliminating the first three pivot columns 0,1,3, followed by determinant expansion on the remaining blocks. They certify the last two lower bounds; the three rows per block give their upper bounds. The imaginary antisymmetric 01 basis matrix is invisible to the first replaced block but not the original one. The replacement is therefore not an equivalent labelled observation even though its full rank agrees. All matrices used in this calculation are on the selected coherence carrier, not the raw left-operator carrier.

\subsection*{Difference targets, affine restrictions and reference dependence}
\noindent Back to \hyperref[thm:event:boundary:delta]{the theorem}.
Write \(R_{\rm joint}=R_{\rm in}\oplus R_{\rm out}\). Pairs having the same joint reading differ by arbitrary \((u,v)\) in the product of the two kernels. The possible perturbations of the difference are therefore
\begin{equation}
 \delta(v,u)=v-u,\qquad \{v-u:u\in\ker R_{\rm in},v\in\ker R_{\rm out}\}
 =\ker R_{\rm in}+\ker R_{\rm out}.
 \label{der:event:boundary:fibre}
\end{equation}
The equality holds because kernels are linear subspaces. A linear scalar \(\ell_{\rm diff}\) of the difference is recoverable precisely when it vanishes on this sum. The annihilator of a sum is the intersection of annihilators; in coefficient coordinates, the annihilator of a kernel is the row space. Thus
\begin{equation}
 \mathcal N_{\rm diff}^{\perp}=\operatorname{row}R_{\rm in}\cap\operatorname{row}R_{\rm out},\quad
 \dim\mathcal N_{\rm diff}^{\perp}=\operatorname{rank}R_{\rm in}+\operatorname{rank}R_{\rm out}-\operatorname{rank}[R_{\rm in};R_{\rm out}].
 \label{der:event:boundary:common}
\end{equation}
For any row in the intersection, write \(\ell_{\rm diff}=a R_{\rm in}=b R_{\rm out}\); the explicit recovered scalar is \(b R_{\rm out}x_{\rm out}-a R_{\rm in}x_{\rm in}\). This is an application of \eventowner{prop:bridges:common:fibre}{the retained-record criterion}; not a duplicate proof of that criterion. With \(R_{\rm in}=O_2\), \(R_{\rm out}=O_1\), the latter is a block of the former, so
\begin{equation}
 \operatorname{row}O_2\cap\operatorname{row}O_1=\operatorname{row}O_1,\quad
 \dim\mathcal N_{\rm diff}=9-4=5,\quad O_1\delta x=O_1x_{\rm out}-O_1x_{\rm in}.
 \label{der:event:boundary:nested}
\end{equation}
The last two values are among the joint records. For example, an arbitrary change in the outgoing unobserved 22 diagonal leaves the record fixed but changes the trace difference. The previously owned direct-sum boundary bound gives nullity seven for the pair; five is instead the ambiguity of the difference target. For independently trace-one endpoints, use the affine origin \(I_3/3\) and the real traceless space \(\operatorname{Herm}_0(3)\). The trace row is independent of both \(O_1\) and \(O_2\) by Eq.~\ref{eq:event:coherence:ranks} (the first row space is contained in the second). Consequently restriction to trace zero leaves their ranks unchanged. The direct-sum rank remains eleven, now on dimension sixteen, and the common row space restricted to the tangent carrier still has rank four:
\begin{equation}
 \dim\ker(R_{\rm joint}|_{\operatorname{Herm}_0(3)^2})=16-11=5,\quad
 \dim\mathcal N_{\rm diff}|_{\operatorname{Herm}_0(3)}=8-4=4.
 \label{der:event:boundary:trace}
\end{equation}
Positivity does not remove these local ambiguity directions at positive-definite endpoints: for every Hermitian traceless direction, sufficiently small perturbations preserve positivity and trace. This follows from a strictly positive smallest eigenvalue and the operator-norm bound. The previous explicit positive collision is a particular example. If the outgoing reader is instead the third single block \(R_{\rm out}=O_{\{2\}}\), its rank is four (the transport is invertible and Q has full row rank), and stacking it under the first two blocks gives O3. Equation~\ref{der:event:boundary:common} now yields
\begin{equation}
 \dim(\operatorname{row}O_2\cap\operatorname{row}O_{\{2\}})=7+4-9=2,
 \qquad \dim\mathcal N_{\rm diff}=9-2=7.
 \label{der:event:boundary:shift}
\end{equation}
This is a different specified reader, not a relabeling of an unchanged output. For a proved common transition law one instead substitutes the law into the outgoing reader and recalculates the rank on its domain; no such law is presumed here. Finally \(A_{\rm coh}^{\mathsf T}=-A_{\rm coh}\), \(A_{\rm coh}^3=A_{\rm coh}\). Writing \(b_0=\sqrt5/2-1\), multiplication gives \(B_{\rm coh}^{\mathsf T}B_{\rm coh}=I_3+(2b_0+b_0^2-1/4)A_{\rm coh}^2=I_3\). Also \(B_{\rm coh}\) is Hermitian with eigenvalues \(1,(\sqrt5+1)/2,(\sqrt5-1)/2\). Since \(-iP_{\rm coh}\) is unitary, \(T_{\rm coh}^\dagger T_{\rm coh}=B_{\rm coh}^2\), hence
\begin{equation}
 T_{\rm coh}^{\mathsf T}T_{\rm coh}=-I_3,\quad T_{\rm coh}^\dagger T_{\rm coh}\ne I_3,\qquad \operatorname{tr}(T_{\rm coh}T_{\rm coh}^\dagger)=1+3=4.
 \label{der:event:boundary:trace-transport}
\end{equation}
The trace change at the identity occurs in this chosen free transport itself. It is not a proof of energy creation or an event budget. This completes the stated information comparison only.

\subsection*{Golden identities and the limits of event allowances}
\noindent Back to \hyperref[prop:event:lambda:scope]{the scoped proposition}. The origin of \(\varphi\) from the open-window reader, and the choice of an equally spaced logarithmic ladder, are proved in \eventowner{der:lambda:golden}{the golden-root calculation} and \eventowner{der:lambda:ladder}{the ladder construction}; neither is proved again here. For the selected exponent convention one computes, without an additional spectral assumption,
\begin{equation}
 \lambda_k\lambda_{16-k}=\varphi^{k/16+(16-k)/16}=\varphi,
 \qquad \gamma_\Lambda^2=\varphi^{2/32}=\varphi^{1/16}=\lambda_1.
 \label{der:event:lambda:factor}
\end{equation}
The defining equation for the positive golden root is \(\varphi^2=\varphi+1\). Division by its positive square gives
\begin{equation}
 1=\varphi^{-1}+\varphi^{-2},\qquad
 0<\varphi^{-2}<\varphi^{-1}<1.
 \label{der:event:lambda:reciprocal}
\end{equation}
This partitions the real scalar 1, independently of any labelled transition. At return bit zero the W5 grammar permits both \(M\) and \(A\). The already proved local integer height \(N_{\rm W5}=2(p+q)+b\) changes by \(2q\) under \(M\) and by 1 under \(A\). For a separate \emph{defined} allowance test (the numerical costs are an explicit choice), at the same parent one has
\begin{equation}
\begin{aligned}
 \mathcal B_{\rm allow}&\ge\max(2q,1)\quad\Longrightarrow\\
 \mathcal B_{\rm allow}-\bigl(N_{\rm W5}(M(s))-N_{\rm W5}(s)\bigr)&\ge0,\\
 \mathcal B_{\rm allow}-\bigl(N_{\rm W5}(A(s))-N_{\rm W5}(s)\bigr)&\ge0.
\end{aligned}
 \label{der:event:lambda:two-branches}
\end{equation}
The two distinct successors therefore pass the same declared inequality; assigning the reciprocal golden factors to either branch in either order does not change that logical conclusion. No axiom identifies the allowance \(\mathcal B_{\rm allow}\) with energy, or a normalized pair of positive numbers with a law of occurrence. This is a counterexample to a \emph{deduction from the stated conditions}, not a no-go theorem for possible additional laws.

\subsection*{Source response and the limits of a retained word}
\noindent Back to \hyperref[thm:event:damping:record]{the theorem}. Begin with the 48 original ordered edges \((r,[r+d]_{12})\), \(0\le r<12\), \(1\le d\le4\). With positive coefficient weights from the fixed source the row and column contributions are exactly
\begin{equation}
 w_{rd}\bigl(\delta_r\delta_r^{\mathsf T}+\delta_t\delta_t^{\mathsf T}-\delta_r\delta_t^{\mathsf T}-\delta_t\delta_r^{\mathsf T}\bigr),
 \qquad w_{rd}=\gamma_\Lambda^{8+r+t-32d}>0.
 \label{der:event:damping:form}
\end{equation}
There are four signed matrix contributions per edge and thus 192 terms, without introducing new separation-five or separation-six raw products. For any real coefficient column \(z\), expand the bilinear form term by term:
\begin{equation}
 z^{\mathsf T}Dz=\sum_{r,d}w_{rd}\bigl(z_r^2+z_t^2-2z_rz_t\bigr)=\sum_{r,d}w_{rd}(z_r-z_t)^2\ge0.
 \label{der:event:damping:energy}
\end{equation}
The constant column \(\mathbf1\) lies in the kernel because every difference is zero. Conversely, if \(Dz=0\), then the form above vanishes; since each weight is strictly positive, every source edge requires \(z_r=z_t\). The distance-one edges form a connected twelve-cycle, hence all entries agree. Therefore
\begin{equation}
 Dz=0\ \Longleftrightarrow\ z=c\mathbf1,
 \qquad \dim\ker D=1,\quad \operatorname{rank}D=12-1=11.
 \label{der:event:damping:kernel}
\end{equation}
This elementary proof checks the full real source response, rather than assuming a finite-field specialization. It does not say that the map \(x\mapsto Dx\) is a physical dissipative trajectory. Extend the operator by the identity on \(C_{\rm anc}\oplus F_{\rm arm}\), as a separate declared construction. The root covectors \(\pi_p,\pi_q\) are supported on the arms; the gate covectors \(a,c\) are supported on arms and anchor. Hence
\begin{equation}
 \pi_p\widehat D=\pi_p,\quad \pi_q\widehat D=\pi_q,
 \quad a\widehat D=a,\quad c\widehat D=c.
 \label{der:event:damping:split}
\end{equation}
The previously specified letter operators have no rim-to-arm feedback. Induction over the ordered legal word now shows that inserting a known \(\widehat D\) between letters leaves its final \((p,q,b)\) exactly as before, since each letter updates only the same root/gate data on the non-rim blocks. The existing \hyperref[thm:event:w5:inverse]{positive-record inverse} therefore still reconstructs the word. For a rim coefficient column, however,
\begin{equation}
 D(z+c\mathbf1)=Dz+cD\mathbf1=Dz,\qquad
 D\mathbf1=0,\quad \mathbf1\ne0.
 \label{der:event:damping:lost}
\end{equation}
That loss is limited to the declared rim channel; it neither erases the independent root register nor shows that a future letter is selected. A zero-rim initial seed stays zero under all these rim-only maps and cannot reveal where a response was inserted.

\subsection*{Bit parity, the commutator, and two response frames}
\noindent Back to \hyperref[prop:event:parity:frames]{the proposition}. Decompose a legal word into completed \(AB\) tokens, zero-tick \(M\) letters and a possible terminal \(A\). If there are \(k\) complete tokens, the number of advances is \(2k+b\). Thus
\begin{equation}
 n_{\rm tick}=2k+b,\quad (-1)^{n_{\rm tick}}=(-1)^b.
 \label{der:event:parity:bit}
\end{equation}
On a twelve-cycle the alternating column obeys \(h^{\mathsf T}U=-h^{\mathsf T}\). From the frozen ordered positive reader \(G=B_+\), the earlier cyclic-column calculation gives \(h^{\mathsf T}G=3h^{\mathsf T}\) and \([G,U]=0\). Therefore
\begin{equation}
 \mathcal I_{\rm par}(Uy,1-b)=(-1)^{1-b}h^{\mathsf T}Uy
 =(-1)^{1-b}(-h^{\mathsf T}y)=(-1)^b h^{\mathsf T}y.
 \label{der:event:parity:output}
\end{equation}
In a fixed response frame, let \([D,U]=DU-UD\). Insert \(DU=UD+[D,U]\) without rearranging the noncommuting factors:
\begin{equation}
 \begin{aligned}
 \mathcal I_{\rm par}^{\rm fix}(Ux,1)
 &=-h^{\mathsf T}GDUx\\
 &=-h^{\mathsf T}GUDx-h^{\mathsf T}G[D,U]x\\
 &=h^{\mathsf T}GDx-h^{\mathsf T}G[D,U]x.
 \end{aligned}
 \label{der:event:parity:comm}
\end{equation}
Hence the fixed-frame defect is exactly the second term; it is weaker and better typed than a claim that the entire matrix commutator vanishes. For the source rim basis column \(\delta_j\), let \(\alpha_j\) be the sum of weights of the incident \emph{opposite-parity} edges. Since every weighted edge contributes a positive diagonal and negative off-diagonal, one obtains \(h^{\mathsf T}D\delta_j=2(-1)^j\alpha_j\) by checking the two endpoint signs. Therefore
\begin{equation}
 h^{\mathsf T}GD\delta_j=6(-1)^j\alpha_j,\quad
 \alpha_0=\gamma_\Lambda^{-85}+\gamma_\Lambda^{-79}+\gamma_\Lambda^{-23}+\gamma_\Lambda^{-13},\quad
 \alpha_1=\gamma_\Lambda^{-83}+\gamma_\Lambda^{-77}+\gamma_\Lambda^{-23}+\gamma_\Lambda^{-21}.
 \label{der:event:parity:weights}
\end{equation}
Subtract the two exact expressions and collect consecutive odd powers of the positive half-step \(g=\gamma_\Lambda\):
\begin{equation}
 \alpha_0-\alpha_1=(g^2-1)\bigl[g^{-21}(1+g^2+g^4+g^6)-g^{-85}-g^{-79}\bigr]>0.
 \label{der:event:parity:factor}
\end{equation}
Indeed \(g>1\), so the positive term in brackets exceeds \(4g^{-21}\), while the magnitude of the two negative terms is less than \(2g^{-21}\). Thus the fixed-frame one-tick difference at \(\delta_0\) equals \(6(\alpha_1-\alpha_0)<0\), not zero. For a \emph{different declared construction}, take \(D_n^{\rm mov}=U^nDU^{-n}\) and \(x_n=U^nx_0\). Since \(G\) commutes with \(U\), without asserting that \(D\) does,
\begin{equation}
 \begin{aligned}
 (-1)^n h^{\mathsf T}G D_n^{\rm mov}x_n
 &=(-1)^n h^{\mathsf T}G U^nD x_0\\
 &=(-1)^n(-1)^n h^{\mathsf T}GDx_0
 =h^{\mathsf T}GDx_0.
 \end{aligned}
 \label{der:event:parity:moving}
\end{equation}
Both identities hold only on their declared output/input conventions. Neither forces a response frame, a selector, or an occurrence time.

\subsection*{Arm centralizer and output-symmetry classification}
\noindent Back to \hyperref[thm:event:coupling:class]{the theorem}. Start from the original cyclic arm action \(C_{\rm arm}e_1=e_2\), \(C_{\rm arm}e_2=e_3\), \(C_{\rm arm}e_3=e_1\). In the independent difference basis \(u=e_1-e_2\), \(v=e_2-e_3\), one has \(C_{\rm arm}u=v\) and \(C_{\rm arm}v=-u-v\), whence
\begin{equation}
 [C_{\rm arm}]_{u,v}=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad C_{\rm arm}^2+C_{\rm arm}+I=0\text{ on }F_0.
 \label{der:event:coupling:matrix}
\end{equation}
Take an arbitrary matrix \(A=\begin{psmallmatrix}r&s\\t&w\end{psmallmatrix}\) over \(\mathbb K\). Equating the four entries in \(AC_{\rm arm}=C_{\rm arm}A\) gives \(s=-t\) and \(w=r-t\); thus \(A=rI+tC_{\rm arm}\). Its determinant is
\begin{equation}
 \operatorname{End}_{C_{\rm arm}}(F_0)=\mathbb K I\oplus\mathbb K C_{\rm arm},\qquad
 \det(aI+bC_{\rm arm})=a^2-ab+b^2.
 \label{der:event:coupling:commuting}
\end{equation}
This last polynomial is the classical Eisenstein norm for the primitive complex cube root of unity; no algebraic-number-theory novelty is claimed. Next, the two orbits of \(U^2\) on twelve coefficient positions are the six even and six odd addresses. A linear scalar functional invariant under \(U^2\) is therefore a combination of their orbit sums. Write \(\varsigma_{\rm odd}^{\rm out}(y)=\sum_{r\text{ odd}}y_r\). On the output space \(W_{\rm out}=\ker\mathbf1^{\mathsf T}\), the odd sum equals minus the even sum, and hence
\begin{equation}
 (W_{\rm out}^{*})^{U^2}=\mathbb K\varsigma_{\rm even}^{\rm out},\qquad
 \varsigma_{\rm odd}^{\rm out}|_{W_{\rm out}}=-\varsigma_{\rm even}^{\rm out}|_{W_{\rm out}}.
 \label{der:event:coupling:invariant}
\end{equation}
These are the \emph{full} invariant functionals because averaging over the finite group generated by \(U^2\) identifies the invariant subspace with the span of orbit sums in characteristic zero, and restriction to \(W_{\rm out}\) is exact. This scalar is nonzero on the output carrier: the positive raw reader has \(\varsigma_{\rm even}^{\rm out}(Gz)=3\varsigma_{\rm even}^{\rm out}(z)\) for any coefficient column z, and the source weighted differences at \(\delta_0\) give
\begin{equation}
 \varsigma_{\rm even}^{\rm out}(GD\delta_0)
 =3(\gamma_\Lambda^{-85}+\gamma_\Lambda^{-79}+\gamma_\Lambda^{-23}+\gamma_\Lambda^{-13})>0.
 \label{der:event:coupling:nonzero}
\end{equation}
Let \(\mathcal T\) be bilinear with the two displayed covariance conditions. For every fixed z, \(y\mapsto\mathcal T(y,z)\) is invariant under \(U^2\). By the previous one-dimensional invariant-functional result, there exists a unique linear map \(A:F_0\to F_0\) such that \(\mathcal T(y,z)=\varsigma_{\rm even}^{\rm out}(y)Az\). The arm-covariance condition forces \(AC_{\rm arm}=C_{\rm arm}A\). Insert the centralizer calculation to get
\begin{equation}
 \mathcal T(y,z)=\varsigma_{\rm even}^{\rm out}(y)(aI+bC_{\rm arm})z,
 \quad (a,b)\in\mathbb K^2,
 \quad \mathcal T_{1,0},\mathcal T_{0,1}\text{ independent}.
 \label{der:event:coupling:family}
\end{equation}
The independent maps are distinguished on a y with nonzero even sum and because \(C_{\rm arm}|_{F_0}\) is not scalar. If the scalar functionals are instead invariant under U (a full twelve-cycle), they are multiples of the total sum; that sum vanishes identically on \(W_{\rm out}\). Therefore
\begin{equation}
 (W_{\rm out}^{*})^U=\{0\},\qquad
 \operatorname{Bilin}_{U,C_{\rm arm}}(W_{\rm out}\times F_0,F_0)=\{0\}.
 \label{der:event:coupling:odd}
\end{equation}
This proof is restricted to output symmetry. It does not claim \(DU^2=U^2D\) on the rim input. The two free parameters and the zero full-tick space are both evidence against claiming a source-selected event feedback from covariance alone.

\subsection*{Null-root scalar form and the raw-square counterexample}
\noindent Back to \hyperref[prop:event:null:root]{the proposition}. First calculate the root-coordinate inner products in the fixed ordered arm coefficient basis, without imposing an angle on physical space:
\begin{equation}
 u=e_1-e_2,\quad v=e_2-e_3,\quad
 \langle u,u\rangle=2,\quad \langle v,v\rangle=2,
 \quad \langle u,v\rangle=-1.
 \label{der:event:null:roots}
\end{equation}
Use the usual polarization \(\operatorname{Pol}(q_0^{\rm sq})\) of the previously defined \(q_0^{\rm sq}(t e_{16}+f)=t^2-\langle f,f\rangle\). On \(\ell_u=\sqrt2 e_{16}+u\), \(\ell_v=\sqrt2e_{16}+v\), the elementary substitutions give
\begin{equation}
 q_0^{\rm sq}(\ell_u)=2-\langle u,u\rangle=0,\quad
 q_0^{\rm sq}(\ell_v)=2-\langle v,v\rangle=0,\quad
 \operatorname{Pol}(q_0^{\rm sq})(\ell_u,\ell_v)=2-\langle u,v\rangle=3.
 \label{der:event:null:pair}
\end{equation}
By the definition of a quadratic form, \(q_0^{\rm sq}(x+y)=q_0^{\rm sq}(x)+2\operatorname{Pol}(q_0^{\rm sq})(x,y)+q_0^{\rm sq}(y)\) for vectors on this scalar carrier. Apply it to the positive pair readout:
\begin{equation}
 q_0^{\rm sq}(p\ell_u+q\ell_v)
 =p^2\cdot0+2pq\cdot3+q^2\cdot0=6pq.
 \label{der:event:null:mass}
\end{equation}
The legal W5 updates on positive roots are \(M:(p,q)\mapsto(p+q,q)\), \(AB:(p,q)\mapsto(p,p+q)\), and the intermediate \(A\) holds both coordinates. Subtracting the before-readout from the after-readout, in the same carrier, yields
\begin{equation}
 \begin{aligned}
 \Psi_{\rm root}(p+q,q)-\Psi_{\rm root}(p,q)&=q\ell_u,\\
 \Psi_{\rm root}(p,p+q)-\Psi_{\rm root}(p,q)&=p\ell_v,\\
 \Psi_{\rm root}(p,q)\big|_{\text{after }A}-\Psi_{\rm root}(p,q)\big|_{\text{before }A}&=0.
 \end{aligned}
 \label{der:event:null:increments}
\end{equation}
Moreover, from \(q_0^{\rm sq}(\Psi_{\rm root}(p,q))=6pq\), the complete-token increments satisfy \(\Delta_M q_0^{\rm sq}=6q^2\) and \(\Delta_{AB} q_0^{\rm sq}=6p^2\). These positive changes are not energy conservation identities. Finally test the \emph{different} raw algebraic square using the frozen products: \(e_{16}^2=e_0\), \(u^2=-2e_0\), \(e_{16}u=ue_{16}=u\). These identities are computed by bilinearity with the original brackets for the two factors; they are not imported from the scalar quadratic form. Expanding the raw square in the declared algebra gives
\begin{equation}
 (\sqrt2e_{16}+u)^2_{\rm raw}
 =2e_0+\sqrt2(e_{16}u+ue_{16})+u^2
 =2\sqrt2\,u\ne0_V.
 \label{der:event:null:raw}
\end{equation}
This is a positive counterexample to any asserted identity \(q_0^{\rm sq}(x)=0\Longrightarrow x^2_{\rm raw}=0_V\). No projection or change of raw multiplication has been used to manufacture that equality. The null decomposition is a signed reading of a selected positive root register; it says nothing about natural physical event occurrence, null trajectories or quantum edge states.

\subsection*{Support, operator norm and the limits of positive reception}
\noindent Return to \hyperref[thm:event:positive:criterion]{the positive reception theorem}. Work on a finite-dimensional complex Hilbert carrier. Write \(\mathsf R=[\sqrt{\delta_j}r_j]_{j=1}^m\) with \(\delta_j\ge0\) and \(\rho\succeq0\). To deduce a necessary support condition, take any \(k\in\ker\rho\) and expand the proposed reception inequality:
\begin{equation}
0\le k^\dagger(\rho-\mathsf R\mathsf R^\dagger)k
= -\|\mathsf R^\dagger k\|_2^2
= -\sum_j\delta_j|r_j^\dagger k|^2.
\label{der:event:positive:kernel}
\end{equation}
The right side is nonpositive, so all nonnegative summands vanish. In particular \(\delta_j>0\Rightarrow r_j^\dagger k=0\) for every \(k\in\ker\rho\). Since \(\rho\) is Hermitian, \((\ker\rho)^\perp=\operatorname{im}\rho\). Therefore \(\operatorname{im}\mathsf R\subseteq\operatorname{im}\rho\). If this range condition fails, no value of any other independent allowance can repair this specific positive-matrix inequality.

For sufficiency, let \(P_\rho\) be the orthogonal projector onto \(\operatorname{im}\rho\). Define \(L=\rho^{+/2}\mathsf R\), where \(\rho^{+/2}\) is the pseudoinverse of \(\rho^{1/2}\), defined by diagonalizing \(\rho=V\operatorname{diag}(\lambda_i)V^\dagger\), setting \(\lambda_i^{-1/2}\) at \(\lambda_i>0\), and zero otherwise. The assumed range inclusion gives \(\mathsf R=\rho^{1/2}L\) exactly, because
\begin{equation}
\rho^{1/2}\rho^{+/2}=P_\rho,
\quad P_\rho \mathsf R=\mathsf R,
\quad \rho-\mathsf R\mathsf R^\dagger
=\rho^{1/2}\bigl(P_\rho-LL^\dagger\bigr)\rho^{1/2}.
\label{der:event:positive:factor}
\end{equation}
The Hermitian factor \(P_\rho-LL^\dagger\) vanishes on \(\ker\rho\) and acts as \(I-LL^\dagger\) on \(\operatorname{im}\rho\). As \(\rho^{1/2}\) maps surjectively onto that support, the reception matrix is positive semidefinite if and only if the factor is nonnegative there. The maximal eigenvalue of \(LL^\dagger\) equals \(\|L\|_{\rm op}^2\); hence
\begin{equation}
\rho-\mathsf R\mathsf R^\dagger\succeq0
\quad\Longleftrightarrow\quad
\operatorname{im}\mathsf R\subseteq\operatorname{im}\rho
\ \text{and}\ \lambda_{\max}(LL^\dagger)=\|\rho^{+/2}\mathsf R\|_{\rm op}^2\le1.
\label{der:event:positive:norm}
\end{equation}
This is a classical finite-dimensional positive-operator factorization; its application to a declared reception condition is the local novelty, not an alleged derivation of quantum measurement from the original ordered multiplication table.

The support hypothesis cannot be dropped even if the pseudoinverse norm happens to vanish. For the exact counterexample
\begin{equation}
\rho_*=\operatorname{diag}(2,0,1),\quad \mathsf R_*=(0,1/4,0)^{\mathsf T},\quad
\|\rho_*^{+/2}\mathsf R_*\|_{\rm op}=0,
\quad\rho_*-\mathsf R_*\mathsf R_*^\dagger=\operatorname{diag}(2,-1/16,1)\not\succeq0.
\label{der:event:positive:failednorm}
\end{equation}
The zero pseudoinverse norm only reports that the range of the proposed deduction was annihilated by the pseudoinverse. It does not imply an admissible positive reception without the independent range-inclusion test.

Test the source-shaped rank-two example \(Z_\epsilon=\bigl(\begin{smallmatrix}2&0\\0&2\\\epsilon&\epsilon\end{smallmatrix}\bigr)\), with real \(\epsilon\ne0\), and let \(\rho_\epsilon=Z_\epsilon Z_\epsilon^\dagger\). The vector \(k_\epsilon=(-\epsilon/2,-\epsilon/2,1)^\mathsf T\) satisfies \(Z_\epsilon^\dagger k_\epsilon=0\). Check the three coordinate directions explicitly:
\begin{equation}
 k_\epsilon^\dagger(1,0,0)^\mathsf T=-\epsilon/2,\quad
 k_\epsilon^\dagger(0,1,0)^\mathsf T=-\epsilon/2,\quad
 k_\epsilon^\dagger(0,0,1)^\mathsf T=1.
\label{der:event:positive:source}
\end{equation}
All are nonzero. Each coordinate direction therefore lies outside \(\operatorname{im}\rho_\epsilon\), and every strictly positive coefficient along any of them violates the support condition. This is the rank-two example's exact obstruction, with no claim for all possible reception mechanisms.

For a countermodel to unique choice, take the \emph{other} declared source state \(\rho=I_3\), and either \(\mathsf R_M=\frac12(1,0,0)^\mathsf T\) or \(\mathsf R_A=\frac12(0,1,0)^\mathsf T\). Direct subtraction gives
\begin{equation}
I_3-\mathsf R_M\mathsf R_M^\dagger=\operatorname{diag}(3/4,1,1)\succ0,
\quad I_3-\mathsf R_A\mathsf R_A^\dagger=\operatorname{diag}(1,3/4,1)\succ0.
\label{der:event:positive:two}
\end{equation}
Both allocations are strictly positive, and their directions are different. The labels \(M,A\) are associated to these allocations by choice; neither allocation was derived from the original algebra. Positivity is thus a \emph{necessary/feasibility test within this model}, not a rule selecting the next label.

\subsection*{Legal branch, chosen Markov weights and free event-time labels}
\noindent Return to \hyperref[prop:event:choice:nonunique]{the nonunique-selector proposition}. Start with the source W5 grammar \((M\mid AB)^*(\epsilon\mid A)\). At return bit \(b=0\), the immediate legal continuations include \(M\) and \(A\); the latter opens a pending pair and sets bit \(b=1\). For positive roots, the source records the distinct one-letter successors
\begin{equation}
 F_M(1,1,0)=(2,1,0),\quad F_A(1,1,0)=(1,1,1),\quad
 F_B(1,1,1)=(1,2,0).
\label{der:event:choice:admissible}
\end{equation}
The final update is compulsory \emph{if a word with pending A is continued}; the grammar also allows a finite word to end with A. The pair \(AB\) is a complete token, not a single raw binary product, and its rim ticks differ from a zero-tick M.

On the set of next letters permitted at a legal bit-zero state \(s\), declare a two-atom conditional probability measure for an externally chosen parameter \(\theta\in[0,1]\):
\begin{equation}
 K_\theta(M\mid s)=\theta,
 \qquad K_\theta(A\mid s)=1-\theta,
 \qquad K_\theta(M\mid s)+K_\theta(A\mid s)=1.
\label{der:event:choice:kernel}
\end{equation}
If a nonterminal bit-one state is continued, its only letter is B and a conditional continuation kernel can give it weight one. The process of deciding whether to stop a finite word is a \emph{separate} stopping policy, not encoded by the two-atom expression. The models \(\theta=0\) and \(\theta=1\) are distinct deterministic selectors on the same algebraic grammar, preserving its source transition maps, reader formulas, W5 parity and all previously established inverses of completed words. The probability parameter \(\theta\) is not inferred from \(\varphi^{-1}+\varphi^{-2}=1\) or an amplitude square.

To test that a nonnegative matrix constraint need not remove the fork, reuse the explicitly selected positive matrix setting \(\rho=I_3\) and the two deductions of the previous proof, with a local association of the two proposed labels to the two directions. Then
\begin{equation}
\rho-\mathsf R_M\mathsf R_M^\dagger=\operatorname{diag}(3/4,1,1)\succeq0,
\qquad
\rho-\mathsf R_A\mathsf R_A^\dagger=\operatorname{diag}(1,3/4,1)\succeq0.
\label{der:event:choice:positive}
\end{equation}
Both choices remain admissible under that \emph{declared} feasibility condition, so a proof of nonnegativity cannot be promoted to a choice rule without extra hypotheses. The source's different even/odd sign policies give a separate RAW/R05-grounded witness with the same logical point.

Finally, none of the source state spaces defines the unit or metric of physical event time. For any \emph{completed} word with ordered historical indices \(j=0,1,\ldots,n\), attach two \emph{externally chosen} strictly increasing labels \(t_j=j\) and \(t'_j=2j\). They preserve the same sequence of writer actions and the same internal rim ticks but differ at every positive index:
\begin{equation}
 t_0=t'_0=0,\quad t_{j+1}-t_j=1,
 \quad t'_{j+1}-t'_j=2,\quad t_j\ne t'_j\ (j>0).
\label{der:event:choice:time}
\end{equation}
This is not a claim that either assignment is observed time; rather, it shows that without a rate or physical clock-calibration axiom the mathematical word order alone does not determine an absolute time schedule.

\subsection*{A typed three-phase diagram and a source-based loss witness}
\noindent Return to \hyperref[prop:event:phases:information]{the operational information proposition}. For a fixed proposed event label \(\ell\), a fixed left-associated composition tree, and a fixed response-insertion policy, the input \(x\), intermediate operation \(F_\ell\), and output \(F_\ell x\) have explicit types. The \emph{separate} readers are \(R_-:X\to Y_-\) and \(R_+:X'\to Y_+\). If the action is linear and its domain is restricted to an appropriate linear carrier, asking whether a post-reading may be calculated from the pre-reading amounts to asking for the commutative equality
\begin{equation}
 R_+F_\ell=\widetilde F_\ell R_-\quad\text{on the declared admissible linear domain}.
\label{der:event:phases:types}
\end{equation}
The classical factorization theorem, already established for readers earlier, says this is possible precisely if \(\ker R_-\subseteq\ker(R_+F_\ell)\). Its necessity follows by applying both sides to a kernel vector; for its sufficiency the assignment \(\widetilde F_\ell(R_-x)=R_+F_\ell x\) is well-defined because any two representatives differ by a kernel vector. It extends linearly beyond \(\operatorname{im}R_-\) if desired. Applying this existing test gives the local formula
\begin{equation}
\ker R_-\subseteq\ker(R_+F_\ell)
\quad\Longleftrightarrow\quad
\text{a typed, linear post-reader factor }\widetilde F_\ell\text{ exists}.
\label{der:event:phases:kernel}
\end{equation}
Here the point is not to claim the known theorem as new, but to test the exact source D on particular readers. Take rim coefficient vectors \(\delta_0,\delta_1\), the pre-reader \(R_-z=\mathbf1^{\mathsf T}z\), the fixed response \(F=D\), and the after-reader \(R_+z=h^{\mathsf T}Gz\), where \(h_r=(-1)^r\) and \(G\) is the original positive RAW rim reader. Their identical pre-readings are \(1\). The R05 Laplacian source has strictly positive weights \(\alpha_j\) for opposite-parity incident edges; each such edge contributes \(2(-1)^j\) times its weight to \(h^{\mathsf T}D\delta_j\), while equal-parity edges contribute zero. The original G satisfies \(h^{\mathsf T}G=3h^{\mathsf T}\), so
\begin{equation}
\begin{aligned}
R_-\delta_0&=R_-\delta_1=1,\\
R_+D\delta_0&=+6\alpha_0>0,\qquad
R_+D\delta_1=-6\alpha_1<0.
\end{aligned}
\label{der:event:phases:pair}
\end{equation}
Consequently \(\delta_0-\delta_1\in\ker R_-\) but \(\delta_0-\delta_1\notin\ker(R_+D)\), so the factorization criterion fails. The pre-output equality is a strict information loss; no algebraic post-reader from that pre-reader can be correct on all coefficient inputs.

The same discipline applies to nested raw products: the original 17-dimensional multiplication has ordered factors and is nonassociative. A raw pair at separation five or six remains zero; nevertheless an accepted four-factor left-nested word can be nonzero. For example, with the previously established source products,
\begin{equation}
 e_4e_9=0_V,\quad
 (((e_4e_5)e_9)e_5)=((e_0e_9)e_5)=e_9e_5=e_{16}\ne0_V.
\label{der:event:phases:ordered}
\end{equation}
The witness compares different operation trees, not two bracketings of the same four factors. It neither changes the forbidden binary product nor creates a physical event. The intermediate stage is an ordered declared calculation, not a universal dynamical clock slice.

\subsection*{Independence of occurrence laws from the certified source record}
\noindent Return to \hyperref[thm:event:closure:independence]{the scoped closing theorem}. Hold fixed the original real algebra with its unit and distinguished square, its 289 ordered multiplication products, the cyclic rim address shift with \(U^{12}=I\), the separate history carrier, and the selected W5 source writer maps and root-register conventions. The legal bit-zero state set is nonempty (the positive seed \(s_0=(1,1,0)\) belongs to it). At that seed the two declared successor records are distinct and legal:
\begin{equation}
\mathcal L_{\rm adm}(s_0)\supseteq\{M,A\},\qquad
F_M(s_0)=(2,1,0),\quad F_A(s_0)=(1,1,1).
\label{der:event:closure:source}
\end{equation}
Construct two \emph{expansions of the very same mathematical source structure}, keeping its multiplication, reader, clock, written histories, exact source weights and every already established word inverse fixed. Add an external choice rule \(\sigma_M\) that selects M at this bit-zero seed, and a different rule \(\sigma_A\) that selects A there; extend either rule on all other legal states in any declared admissible manner. Both additions obey the source admissibility relation because both selected labels belong to the same allowed set, while their actual next histories differ:
\begin{equation}
 \sigma_M(s_0)=M\ne A=\sigma_A(s_0),\qquad
 F_{\sigma_M(s_0)}(s_0)\ne F_{\sigma_A(s_0)}(s_0).
\label{der:event:closure:models}
\end{equation}
No source axiom constrains these newly attached selectors to be equal. Reconstructing either completed path from its positive root register is consistent with both expansions: the historical inverse takes a record \emph{after} the event and returns its unique lawful past, whereas the forward relation still contains both branches. In particular, when the two expansions later complete their legal words, the source inverse remains the same function on its appropriate outputs. The cyclic rim address is only a function of completed ticks, and does not turn this relation into a function of the present state. Thus
\begin{equation}
\bigl(\text{unique inversion of completed histories}\bigr)
\ \not\Longrightarrow\
\bigl(\text{unique legal future label}\bigr).
\label{der:event:closure:history}
\end{equation}
For the distinct task of occurrence time, add an \emph{external} monotonically increasing positive schedule to either fixed sequence of transitions, for example \(t_j=j\) or \(t'_j=2j\), as in \hyperref[der:event:choice:time]{the prior timing witness}. Every source equality concerns the word, its ordered maps, root coordinates, bit, and clock ticks; none contains the new dimensional time variable. Therefore replacing the schedule changes no algebraic equation or historical inverse, while it changes the alleged event times:
\begin{equation}
(\sigma,t_j)\ \text{and}\ (\sigma,t'_j)
\quad\text{satisfy the same source constraints but give }t_1\ne t'_1.
\label{der:event:closure:time}
\end{equation}
Finally, keep distinct the named source carriers: two anchor idempotents; four diagonal/rim lanes; twelve address positions and two forbidden raw separations; three arm coordinates; selected root shears; the \(\lambda_k\) ladder and corrected \(g=\varphi^{1/32}\) source response; complex positive-matrix resource comparisons; and the three-read Hermitian experiment. Their existence and valid readouts do not supply a typed intertwiner automatically. For example, a chosen reception inequality with a positive \(\rho\) may reject a fixed direction, but when two direction deductions are allowed it cannot select one without an extra rule. The three operational phases are likewise names for positions in one specified transition and not an independent physical law. This restricts the logical conclusion to the present hypotheses:
\begin{equation}
\begin{aligned}
&\text{SOURCE}_{\rm RAW+W5+R05}\\
&\qquad\Rightarrow\ \text{typed allowed relation and past reconstruction};\\
&\qquad\not\Rightarrow\ \text{unique physical event/clock law}.
\end{aligned}
\label{der:event:closure:scope}
\end{equation}
The second nonimplication is witnessed by the explicit pair of structures above. It is not a proof that no stronger algebraic or physical extension could ever determine an event. No mass, speed, energy unit, Born probability, or measured occurrence time is derived.

\clearpage

\clearpage%
\clearpage
\section{Complete Dynamical Derivations}
%
\subsection*{Typed dynamical records and the exact four-sum witness}
\noindent Back to \hyperref[thm:dynamics:diagonal-loss]{the diagonal-loss theorem}.
For a partial \(T\) of domain \(\mathcal X_T\), its induced map on
\(\mathcal O(\mathcal X_T)\) is defined by
\(\bar T(\mathcal O(x))=\mathcal O(Tx)\). This definition is independent
of the representative precisely if
\begin{equation}
 x,y\in\mathcal X_T,\quad\mathcal O(x)=\mathcal O(y)
 \ \Longrightarrow\ \mathcal O(Tx)=\mathcal O(Ty).
 \label{der:dynamics:states:domain}
\end{equation}
A domain is detectable by the reader on all of \(\mathcal X\) precisely
when \(x\in\mathcal X_T\) and \(\mathcal O(x)=\mathcal O(y)\) imply
\(y\in\mathcal X_T\), i.e. it is saturated by these fibres.
The earlier linear kernel criterion supplies the linear specialization.

For \(U\epsilon_r=\epsilon_{[r+1]_{12}}\),
\begin{equation}
 (\mathcal R_{\rm diag}^{\rm dyn}Ux)_t
 =\sum_{r\equiv t\ (4)}x_{[r-1]_{12}}
 =(\mathcal R_{\rm diag}^{\rm dyn}x)_{[t-1]_4},\qquad
 \mathcal R_{\rm diag}^{\rm dyn}(\epsilon_0-\epsilon_4)=0.
 \label{der:dynamics:states:diagonal-clock}
\end{equation}
For distinct endpoints of an admitted edge \(r\to t=[r+d]_{12}\)
with \(1\le d\le4\), the earlier source coefficient is
\(D_{rt}=D_{tr}=-\gamma_\Lambda^{8+r+t-32d}\).
The entry is zero at the forbidden binary distances five and six.
The required row is the sum of rows \(1,5,9\); on columns \(0,4\)
the six off-diagonal entries therefore give
\begin{equation}
 \begin{aligned}
 (D_{1,0},D_{5,0},D_{9,0})&=(-g^{-23},0,-g^{-79}),\\
 (D_{1,4},D_{5,4},D_{9,4})&=(-g^{-83},-g^{-15},0),
 \qquad g=\gamma_\Lambda .
 \end{aligned}
 \label{der:dynamics:states:edges}
\end{equation}
Subtract the second sum from the first:
\begin{equation}
 g^{-15}-g^{-23}-g^{-79}+g^{-83}
 =(g^8-1)g^{-23}-(g^4-1)g^{-83}>0 .
 \label{der:dynamics:states:nonzero}
\end{equation}
Indeed \(g^8-1>g^4-1>0\) and \(g^{-23}>g^{-83}>0\).
The selected matrix exponential on the finite carrier satisfies
\begin{equation}
 \mathcal R_{\rm diag}^{\rm dyn}S_D(u)v
 =-u\mathcal R_{\rm diag}^{\rm dyn}Dv+O(u^2).
 \label{der:dynamics:states:flow}
\end{equation}
The nonzero first derivative of its coordinate \(1\) prevents equality
to the zero input reading for all sufficiently small positive \(u\).
The proof neither discards the other eight coefficient directions nor
attributes physical meaning to the comparison parameter.

%
\subsection*{The selected skew--response generator}
\noindent Back to \hyperref[thm:dynamics:first-integrals]{the first-integral theorem}.
Since \(U^{-1}=U^{\mathsf T}\) and \(U\mathbf1=\mathbf1\),
\begin{equation}
 K_{\rm dyn}^{\mathsf T}=-K_{\rm dyn},\qquad
 K_{\rm dyn}\mathbf1=0,\qquad \mathbf1^{\mathsf T}K_{\rm dyn}=0 .
 \label{der:dynamics:generator:skew}
\end{equation}
The earlier weighted response theorem gives \(D=D^{\mathsf T}\succeq0\),
\(D\mathbf1=0\), and \(D\) has strictly positive gap on the contrast
space. Hence
\begin{equation}
 \mathbf1^{\mathsf T}A_{\rm dyn}=0,\quad A_{\rm dyn}\mathbf1=0,\quad
 x^{\mathsf T}A_{\rm dyn}x=-\kappa_{\rm dyn}x^{\mathsf T}Dx .
 \label{der:dynamics:generator:mean}
\end{equation}
For \(v=(I-P_{\rm unif})x\), the first two equalities give
\(\dot v=A_{\rm dyn}v\), \(v\perp\mathbf1\).
By the gap bound from
\hyperref[prop:damping:comparison:semigroup]{the earlier contraction comparison},
\begin{equation}
 \frac{d}{du}\|v\|^2
 \le -2\kappa_{\rm dyn}\delta_{\rm dyn}\|v\|^2,\qquad
 \|v(u)\|\le e^{-\kappa_{\rm dyn}\delta_{\rm dyn}u}\|v(0)\|.
 \label{der:dynamics:generator:contrast}
\end{equation}
The second inequality follows by differentiating
\(e^{2\kappa_{\rm dyn}\delta_{\rm dyn}u}\|v(u)\|^2\).
If \(I_{\rm dyn}\) is a continuous first integral, its value is
constant along this flow. Taking the limit of the contrast gives
\begin{equation}
 I_{\rm dyn}(x)=\lim_{u\to\infty}I_{\rm dyn}(x(u))
 =I_{\rm dyn}\bigl((m_{\rm dyn}/12)\mathbf1\bigr)
 =f_{\rm dyn}(m_{\rm dyn}) .
 \label{der:dynamics:generator:integral}
\end{equation}
Here \(f_{\rm dyn}(m)=I_{\rm dyn}((m/12)\mathbf1)\) is continuous,
and the reverse implication follows from \(\dot m_{\rm dyn}=0\).
This result includes constant functions and does not assume
differentiability of the first integral.

For the moving coordinate statement, the product rule gives
\begin{equation}
 \dot y=\dot W_{\rm dyn}x+W_{\rm dyn}\dot x
 =(\dot W_{\rm dyn}W_{\rm dyn}^{-1}
  +W_{\rm dyn}A_{\rm dyn}W_{\rm dyn}^{-1})y .
 \label{der:dynamics:generator:frame}
\end{equation}
A time-dependent change is a stipulated coordinate convention; a
separate clock or a physical rate is not thereby defined.

%
\subsection*{Real logarithms, sampled aliases and the Euler bound}
\noindent Back to \hyperref[thm:dynamics:clock-log]{the clock-log theorem}.
A cyclic permutation of twelve addresses has sign
\((-1)^{12-1}=-1\). The standard determinant identity for a
real matrix exponential (for example by complex triangularization)
then yields
\begin{equation}
 \det U=-1,\qquad
 \det e^{hA}=e^{h\operatorname{tr}A}>0 .
 \label{der:dynamics:clocklog:det}
\end{equation}
This excludes a real autonomous logarithm for the complete
one-tick action on this carrier. It does not exclude a different
dimension, a sector, or a different law.

The real Fourier decomposition of the already defined cyclic clock
has one real fixed line, one alternating line, and five orthogonal
real planes of modes \(j=1,\ldots,5\). Choose each plane's oriented
basis so that \(U\) acts as rotation by \(2\pi j/12\).
Write \(J_2=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
Both real lines are fixed by \(U^2\). The block-diagonal skew map
\begin{equation}
 A_{\rm even}^{\rm dyn}
 =0\oplus0\oplus\bigoplus_{j=1}^5(4\pi j/12)J_2,\qquad
 e^{A_{\rm even}^{\rm dyn}}=U^2
 \label{der:dynamics:clocklog:even}
\end{equation}
in this Fourier basis supplies one real logarithm.
Adding an integral \(2\pi\) rotation coefficient on a plane gives others.

Since \(J^2=-I\) on \(N_-\), its power series separates into
even and odd parts:
\begin{equation}
 e^{t A_k^{\rm alias}}
 =\cos(t(\pi/2+2\pi k))I+\sin(t(\pi/2+2\pi k))J .
 \label{der:dynamics:clocklog:alias}
\end{equation}
For integer \(n\), periodicity of both functions gives
\begin{equation}
 e^{n A_k^{\rm alias}}
 =\cos(n\pi/2)I+\sin(n\pi/2)J=J^n,\qquad
 A_{k+1}^{\rm alias}-A_k^{\rm alias}=2\pi J\ne0 .
 \label{der:dynamics:clocklog:sample}
\end{equation}
The distinct derivatives at zero supply the missing
inter-sample information.

For the Euler proposition, diagonalize the already symmetric \(D\)
in a real orthonormal eigenbasis. Its eigenvalues are \(0\)
on the uniform line and positive numbers on the contrast.
The two chosen comparisons have eigenvalues
\begin{equation}
 1-h\rho,\qquad e^{-h\rho},\qquad
 |1-h\rho|\le1\ \Longleftrightarrow\ 0\le h\rho\le2
 \quad(\rho\ge0,\ h>0).
 \label{der:dynamics:clocklog:euler}
\end{equation}
Taking the largest \(\rho\) proves the nonexpansive bound.
At \(h=2/\rho_{\max}^{\rm dyn}\), or above it, an eigenvector
\(v_{\max}\ne0\) satisfies
\begin{equation}
 T_h^{\rm Eul}v_{\max}=(1-h\rho_{\max}^{\rm dyn})v_{\max},
 \qquad
 |1-h\rho_{\max}^{\rm dyn}|
 \begin{cases}=1,&h=2/\rho_{\max}^{\rm dyn},\\>1,&h>2/\rho_{\max}^{\rm dyn}.
 \end{cases}
 \label{der:dynamics:clocklog:boundary}
\end{equation}
This is a comparison of chosen dimensionless steps, not a continuum
limit or a physical determination of the step size.

%
\subsection*{Positivity domains and the signed transient witness}
\noindent Back to \hyperref[thm:dynamics:dirichlet-transient]{the transient theorem}.
The earlier raw-square structural deficit gives
\(\chi_+(x^2)=3\|x\|^2-x^{\mathsf T}D_{\rm raw}x\),
with \(D_{\rm raw}=L_2+L_4\). Its uniform column is killed by
both finite differences, so
\begin{equation}
 -\chi_+((c\mathbf1)^2)=-3\|c\mathbf1\|^2=-36c^2<0
 \quad(c\ne0),\qquad
 -\chi_+(X^2)=g_-(X,X)\quad(X\in N_-).
 \label{der:dynamics:energy:sign}
\end{equation}
Here a uniform column denotes the corresponding sum of original
rim basis elements. The positive definite and semidefinite
properties of the two new functionals follow from the coefficient
metric and the established kernel of \(D\).
For the nonadditivity of the kinematic energy read, use
\hyperref[der:relativity:shell:loss]{the earlier shell-loss proof}.
That result distinguishes addition of state coefficients from an
assumed additive composition of system energies.

For fixed \(D=D^{\mathsf T}\), the product rule and
\(K_{\rm dyn}^{\mathsf T}=-K_{\rm dyn}\) give
\begin{equation}
 \begin{aligned}
 \dot{\mathcal V}_D
 &=x^{\mathsf T}D(K_{\rm dyn}-\kappa_{\rm dyn}D)x\\
 &=\tfrac12 x^{\mathsf T}(DK_{\rm dyn}-K_{\rm dyn}D)x
    -\kappa_{\rm dyn}x^{\mathsf T}D^2x .
 \end{aligned}
 \label{der:dynamics:energy:derivative}
\end{equation}
For \(K_{\rm dyn}=U-U^{-1}\), its column zero is
\(\epsilon_1-\epsilon_{11}\). The two actual admitted distance-one
edges have \(D_{0,1}=-g^{-23}\) and \(D_{0,11}=-g^{-13}\),
where \(g=\gamma_\Lambda\); all other columns have no contribution
to this diagonal entry. Since \(K_{\rm dyn}^{\mathsf T}=-K_{\rm dyn}\)
and \(D^{\mathsf T}=D\),
\begin{equation}
 (DK_{\rm dyn})_{00}=g^{-13}-g^{-23},\qquad
 (K_{\rm dyn}D)_{00}=-(g^{-13}-g^{-23}) .
 \label{der:dynamics:energy:commutator}
\end{equation}
Both \(D\epsilon_0\ne0\) and \(\epsilon_0^{\mathsf T}D\epsilon_0>0\)
follow from the one-dimensional uniform kernel and positive
semidefiniteness. Substitution gives
\begin{equation}
 \dot{\mathcal V}_D(0)=g^{-13}-g^{-23}
    -\kappa_{\rm dyn}\|D\epsilon_0\|^2,\qquad
 \dot{\mathcal V}_{\rm norm}(0)=-\kappa_{\rm dyn}D_{00}<0 .
 \label{der:dynamics:energy:threshold}
\end{equation}
For the stated strict interval both signs are as claimed; continuity
gives a nonzero interval of the same signs. The skew comparison
is a choice, not a generator elected by the raw table.

%
\subsection*{Fixed-frame return and the full joint linear stabilizer}
\noindent Back to \hyperref[thm:dynamics:momentum-stabilizer]{the stabilizer theorem}.
The marked chart action and momentum covariance have one proof in
\hyperref[der:relativity:record:clock-chart]{the earlier chart derivation}
and \hyperref[der:relativity:record:clock-action]{its clock-action calculation}.
Use that result to determine the additional fixed-frame condition.
Each coordinate direction occurs as a cross product of two axes;
for example \(q=(0,1,0),p=(0,0,1)\) gives \(\mathbf P=(2,0,0)\).
The cyclic permutation and its square fix exactly the common axis,
hence
\begin{equation}
 C_{\rm cyc}^{\,k}\mathbf P=\mathbf P
 \ \text{for every }\mathbf P\in\mathbb R^3
 \Longleftrightarrow 3\mid k;\qquad
 \ker(C_{\rm cyc}-I)=\mathbb R(1,1,1)^{\mathsf T}.
 \label{der:dynamics:momentum:fixed}
\end{equation}

For the full real-linear classification, use the six real coordinates
\(\xi=(q,p)\). Let \(A_i^{\rm mom}\) be the real skew matrix
\((A_i^{\rm mom})_{jk}=\varepsilon_{ijk}\), and define symmetric
\(H_i^{\rm mom}\) by
\begin{equation}
 H_i^{\rm mom}=\begin{pmatrix}0&A_i^{\rm mom}\\-A_i^{\rm mom}&0\end{pmatrix},
 \qquad
 P_i=\xi^{\mathsf T}H_i^{\rm mom}\xi,\quad
 \mathcal E=\xi^{\mathsf T}\xi .
 \label{der:dynamics:momentum:quadratic}
\end{equation}
These matrices simply express the established marked momentum
reads as quadratic forms; no new raw multiplication is introduced.
Polarization of the real quadratic forms shows that conservation
for every input is equivalent to
\begin{equation}
 T^{\mathsf T}T=I_6,\qquad
 T^{\mathsf T}H_i^{\rm mom}T=H_i^{\rm mom}
 \ \Longleftrightarrow\ 
 T\in O(6),\quad [T,H_i^{\rm mom}]=0\quad(i=1,2,3).
 \label{der:dynamics:momentum:orthogonal}
\end{equation}
For brevity in the next two equations write \(A_i=A_i^{\rm mom}\),
\(H_i=H_i^{\rm mom}\).
Their pairwise commutators have the diagonal blocks
\begin{equation}
 [H_i,H_j]=-\operatorname{diag}([A_i,A_j],[A_i,A_j]).
 \label{der:dynamics:momentum:block}
\end{equation}
The matrices \([A_i,A_j]\) span all three real skew matrices
\(A_i\) (each pair of distinct coordinate-plane generators yields
the remaining generator up to sign).
A real \(3\)-by-\(3\) matrix commuting with all \(A_i\) preserves
each of their one-dimensional kernels (the three coordinate axes);
it is diagonal. Commutation with the generators rotating each
coordinate plane then equates its corresponding diagonal entries.
It is therefore a scalar matrix.
Applying this to each of the four \(3\)-by-\(3\) blocks of \(T\)
shows that \(T\) has scalar blocks. Commutation with any \(H_i\)
then gives opposite off-diagonal scalars and equal diagonal scalars.
The norm condition becomes
\begin{equation}
 T=\begin{pmatrix}aI_3&-bI_3\\bI_3&aI_3\end{pmatrix}
   =aI_6+bJ,\qquad a^2+b^2=1 .
 \label{der:dynamics:momentum:phase}
\end{equation}
In the marked complex chart this is multiplication by \(a+ib=e^{i\theta}\).
Conversely these maps commute with the three \(H_i\) and preserve the norm.
The reflection \(z\mapsto\bar z\) preserves the norm but reverses
every momentum component, so it is not an extra solution.
For declared \(R_{\rm rot}\in SO(3)\) let
\(T_{\rm rot}=\operatorname{diag}(R_{\rm rot},R_{\rm rot})\).
Its norm invariance and cross-product covariance give
\begin{equation}
 \mathbf P(T_{\rm rot}^{-1}TX)=R_{\rm rot}^{-1}\mathbf P(TX)
 =\mathbf P(X).
 \label{der:dynamics:momentum:rotation}
\end{equation}
Applying the fixed-frame classification to \(T_{\rm rot}^{-1}T\)
proves the rotational case and its converse.
For a real constant generator preserving all reads, differentiating
\(T(u)^{\mathsf T}T(u)=I\) and
\(T(u)^{\mathsf T}H_iT(u)=H_i\) at \(u=0\) gives
\begin{equation}
 A^{\mathsf T}=-A,\quad [A,H_i]=0,\quad
 A\in\operatorname{span}_{\mathbb R}\{I_6,J\}
 \ \Longrightarrow\ A=a_{\rm ph}J .
 \label{der:dynamics:momentum:generator}
\end{equation}
The span follows from the same block argument without orthogonality;
skewness removes the identity part. Its exponential has the
required phase form. This classification selects no value of
\(a_{\rm ph}\) and is not a physical law of motion.

%
\subsection*{Energy--momentum--mass rates and the complete Hermitian read}
\noindent Back to \hyperref[prop:dynamics:shell-rate]{the rate proposition} and
\hyperref[thm:dynamics:stress]{the stress theorem}.

\paragraph{Step 1: Differentiate only the inherited kinematic identity.}
In the established six-coordinate chart, the product rule gives
\begin{equation}
 \begin{aligned}
 \dot{\mathcal E}&=2(q\cdot\dot q+p\cdot\dot p),\\
 \dot{\mathbf P}&=2(\dot q\times p+q\times\dot p),\\
 c_{\rm st}&=z^{\mathsf T}z,\quad
 \dot c_{\rm st}=2z^{\mathsf T}\dot z,\quad
 (\mathcal M_{\rm kin}^2)^{\displaystyle\cdot}
 =4\Re(\overline{c_{\rm st}}z^{\mathsf T}\dot z).
 \end{aligned}
 \label{der:dynamics:shell:rates}
\end{equation}
The last equality is valid at \(c_{\rm st}=0\). Differentiate
Eq.~\ref{eq:relativity:shell}, whose proof belongs to the
relativistic coefficient section, to obtain the asserted balance.
All three scalar reads \(\mathcal E,\|\mathbf P\|,\mathcal M_{\rm kin}\)
are nonnegative. Consequently
\begin{equation}
 \mathcal E^2=\|\mathbf P\|^2+\mathcal M_{\rm kin}^2
 \quad\Longrightarrow\quad
 \text{two constant scalar reads force the third to be constant}.
 \label{der:dynamics:shell:constant}
\end{equation}
A constant vector length is not a constant vector: the inherited
clock covariance of Section~\ref{sec:relativity:record} is a counterexample.

\paragraph{Step 2: Recover all nine real coordinates.}
A Hermitian matrix has six symmetric real and three skew imaginary
coefficients. The displayed map has vanishing signed trace because
\(\operatorname{tr}(\mathcal E_{\rm st}I_3-2A_{\rm st})=\mathcal E_{\rm st}\).
Conversely, for any real symmetric \(T\) with that signed trace zero,
put \(N=T_{00}\), \(m_k=T_{0k}\), and \(T_{\rm sp}=(T_{ij})_{i,j=1}^3\).
Its inverse matrix is fixed by
\begin{equation}
 A_{\rm st}=(N I_3-T_{\rm sp})/2,\qquad
 (B_{\rm st})_{ij}=-\tfrac12\sum_k\varepsilon_{ijk}m_k .
 \label{der:dynamics:stress:inverse}
\end{equation}
Indeed \(\operatorname{tr}A_{\rm st}=N\), and contraction of the two
alternating symbols gives
\(\sum_{ij}\varepsilon_{kij}\varepsilon_{ij\ell}=2\delta_{k\ell}\).
This reconstructs every entry of \(T\); the real dimension is
\(1+3+5=9\). Thus the first four entries omit exactly the five
independent real symmetric traceless coordinates on this full carrier.

\paragraph{Step 3: Specialize to a pure matrix, without assuming a field equation.}
For \(z=q+ip\), direct multiplication gives
\begin{equation}
 zz^\dagger=qq^{\mathsf T}+pp^{\mathsf T}
 +i(pq^{\mathsf T}-qp^{\mathsf T}),\qquad
 \mathcal E_{\rm st}=\mathcal E,\quad
 \mathbf P_{\rm st}=2q\times p=\mathbf P,\quad A_{\rm st}\mathbf P=0 .
 \label{der:dynamics:stress:pure}
\end{equation}
If \(q,p\) are linearly independent, the two positive eigenvalues
\(\alpha,\beta\) of \(A_{\rm st}\) are the eigenvalues of their
two-by-two Gram matrix. Their sum is \(\mathcal E\) and product
\(\|q\|^2\|p\|^2-(q\cdot p)^2=\|\mathbf P\|^2/4\).
Their plane is perpendicular to \(\mathbf P\). Thus, on that plane,
\(A_{\rm st}^2-\mathcal E A_{\rm st}=-\alpha\beta I\), and both sides
vanish on the normal direction. If \(q,p\) are dependent, then
\(\mathbf P=0\) and \(A_{\rm st}^2=\mathcal E A_{\rm st}\).
The combined exact identity is
\begin{equation}
 4(A_{\rm st}^2-\mathcal E A_{\rm st})
 =\mathbf P\mathbf P^{\mathsf T}-\|\mathbf P\|^2 I_3 .
 \label{der:dynamics:stress:gram}
\end{equation}

\paragraph{Step 4: Multiply the two explicit block matrices.}
Set \(S_{\rm st}=\mathcal E I_3-2A_{\rm st}\). Its action on
\(\mathbf P\) is \(\mathcal E\mathbf P\).
Then \(S_{\rm st}^2-\mathbf P\mathbf P^{\mathsf T}
=(\mathcal E^2-\|\mathbf P\|^2)I_3\) by the preceding equation.
Therefore
\begin{equation}
 \begin{aligned}
 (\eta_{\rm L}\Theta_{\rm st})^2
 &=\begin{pmatrix}
 \mathcal E^2-\|\mathbf P\|^2&
 \mathcal E\mathbf P^{\mathsf T}-\mathbf P^{\mathsf T}S_{\rm st}\\
 -\mathcal E\mathbf P+S_{\rm st}\mathbf P&
 S_{\rm st}^2-\mathbf P\mathbf P^{\mathsf T}
 \end{pmatrix}\\
 &=(\mathcal E^2-\|\mathbf P\|^2)I_4
 =|z^{\mathsf T}z|^2I_4 .
 \end{aligned}
 \label{der:dynamics:stress:square}
\end{equation}
The final equality imports the earlier kinematic result; this is
the pure algebraic Rainich identity in the declared comparison.

\paragraph{Step 5: Reject extension to general mixed states.}
For the trace-one matrix \(I_3/3\), the comparison gives
\begin{equation}
 \Theta_{\rm st}(I_3/3)=\operatorname{diag}(1,1/3,1/3,1/3),
 \qquad
 (\eta_{\rm L}\Theta_{\rm st}(I_3/3))^2
 =\operatorname{diag}(1,1/9,1/9,1/9),
 \label{der:dynamics:stress:mixed}
\end{equation}
which is not a scalar matrix. Positive trace one is insufficient
for the pure-state identity.

\paragraph{Step 6: Test the chosen golden comparison on equal reads.}
Since \(\varphi-\varphi^{-1}=1\) and
\(\varphi+\varphi^{-1}=\sqrt5\),
the two-by-two block uses \(\sinh(\ln\varphi)=1/2\) and
\(\cosh(\ln\varphi)=\sqrt5/2\).
The transpose product of that block has diagonal
\(5/4-1/4=1\) and vanishing off-diagonal entries.
In particular
\begin{equation}
 (B_{\rm st}^{\Lambda})^{\mathsf T}B_{\rm st}^{\Lambda}=I_3,
 \qquad (B_{\rm st}^{\Lambda}z)^{\mathsf T}
 (B_{\rm st}^{\Lambda}z)=z^{\mathsf T}z .
 \label{der:dynamics:stress:boost}
\end{equation}
The two input columns have reads \((1,\mathbf0,1)\). Their real
symmetric stress data differ, as they have distinct rank-one
real matrices. The outputs are
\begin{equation}
 B_{\rm st}^{\Lambda}z_a=(\sqrt5/2,i/2,0)^{\mathsf T},\quad
 B_{\rm st}^{\Lambda}z_b=z_b,\quad
 \mathcal E(B_{\rm st}^{\Lambda}z_a)=3/2,\quad
 \mathcal E(B_{\rm st}^{\Lambda}z_b)=1 .
 \label{der:dynamics:stress:response}
\end{equation}
No map of the three shell readings alone can yield both energy
outputs. No tensor field, calibrated stress, or physical boost
law has been assumed.

%
\subsection*{Quadratic invariance, root-token composition and reciprocal scales}
\noindent Back to \hyperref[thm:dynamics:quadratic-invariants]{the invariant theorem}
and \hyperref[thm:dynamics:writer-day]{the completed-token theorem}.

\paragraph{Step 1: Fix the carrier and the conservation test.}
Polarization of a real symmetric quadratic form shows that its
vanishing on every input implies its matrix is zero.
For \(T(u)=e^{uA}\), differentiating and using \(AT(u)=T(u)A\)
gives
\begin{equation}
 \begin{aligned}
 Q(Tx)-Q(x)&=x^{\mathsf T}(T^{\mathsf T}GT-G)x,\\
 \frac{d}{du}(T(u)^{\mathsf T}GT(u))
 &=T(u)^{\mathsf T}(A^{\mathsf T}G+GA)T(u).
 \end{aligned}
 \label{der:dynamics:conservation:criteria}
\end{equation}
The derivative at zero proves necessity for a flow; its vanishing
for all \(u\) proves sufficiency.

\paragraph{Step 2: Classify the surviving fixed full-rim forms.}
By the first-integral theorem already proved in this section,
\(x(u)\to P_{\rm unif}x\). If \(Q=x^{\mathsf T}Gx\) is invariant,
\begin{equation}
 x^{\mathsf T}Gx=(P_{\rm unif}x)^{\mathsf T}G(P_{\rm unif}x)
 =\frac{\mathbf1^{\mathsf T}G\mathbf1}{144}
   (\mathbf1^{\mathsf T}x)^2.
 \label{der:dynamics:conservation:limit}
\end{equation}
Polarization now gives \(G=c\mathbf1\mathbf1^{\mathsf T}\), and
conversely preservation of the total proves sufficiency.
For \(S_D(u_0)\) fixed, invariance implies invariance under all
its iterates; the earlier semigroup convergence gives
\begin{equation}
 (S_D(u_0))^n x=S_D(nu_0)x\longrightarrow P_{\rm unif}x .
 \label{der:dynamics:conservation:fixed-step}
\end{equation}
Apply the same limit argument. Since \(U^{\mathsf T}\mathbf1=\mathbf1\),
all these forms are clock invariant. A nonzero member has rank one;
it cannot be positive definite on the full twelve-dimensional rim.

\paragraph{Step 3: Use the declared completed-token actions.}
The root-register realization is inherited, including the domain
of admissible words and the separate return bit. On the two
real coordinates alone it gives the matrices
\begin{equation}
 M_{\rm rt}=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 B_{\rm rt}=\begin{pmatrix}1&0\\1&1\end{pmatrix},\quad
 T_{\rm day}=\begin{pmatrix}1&1\\1&2\end{pmatrix}.
 \label{der:dynamics:writer:matrices}
\end{equation}
The composition is a selected complete sequence; the abstract
root matrix action does not elect the next actual token.

\paragraph{Step 4: Solve the invariant equations in all three unknowns.}
For \(G=\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)\),
direct multiplication yields
\begin{equation}
 T_{\rm day}^{\mathsf T}GT_{\rm day}-G=
 \begin{pmatrix}2b+c&a+2b+2c\\a+2b+2c&a+4b+3c\end{pmatrix}=0
 \ \Longleftrightarrow\ c=-2b,\ a=2b .
 \label{der:dynamics:writer:unique}
\end{equation}
Thus all solutions are \(bG_{\rm day}\), with determinant
\(-5b^2\) and signature \((1,1)\) if \(b\ne0\).
The individual equations give
\begin{equation}
 \begin{aligned}
 M_{\rm rt}^{\mathsf T}GM_{\rm rt}-G&=
 \begin{pmatrix}0&a\\a&a+2b\end{pmatrix},\\
 B_{\rm rt}^{\mathsf T}GB_{\rm rt}-G&=
 \begin{pmatrix}2b+c&c\\c&0\end{pmatrix}.
 \end{aligned}
 \label{der:dynamics:writer:individual}
\end{equation}
Both vanish only for \(a=b=c=0\).
The determinants of both token maps are one, so the standard
two-dimensional alternating form is preserved; it is not a
symmetric energy form.

\paragraph{Step 5: Account for the two changes in their actual order.}
Substitution into \(Q_{\rm day}\) gives
\begin{equation}
 \begin{aligned}
 Q_{\rm day}(M_{\rm rt}(p,q))-Q_{\rm day}(p,q)&=2q(p+q),\\
 Q_{\rm day}(B_{\rm rt}(p,q))-Q_{\rm day}(p,q)&=-2pq,\\
 \Delta_M Q_{\rm day}(p,q)+
 \Delta_B Q_{\rm day}(p+q,q)&=2q(p+q)-2(p+q)q=0 .
 \end{aligned}
 \label{der:dynamics:writer:changes}
\end{equation}
Evaluating both changes on the same initial state would be incorrect.
At the seed \((1,1)\) the sequence \((1,1),(2,1),(2,3)\)
has form values \(1,5,1\).

\paragraph{Step 6: Build the spectral splitting, with its own type.}
The trace is three and determinant one, so the two positive
eigenvalues are \((3\pm\sqrt5)/2=\varphi^{\pm2}\).
Cayley--Hamilton gives \(T_{\rm day}^2-3T_{\rm day}+I=0\).
Set
\begin{equation}
 K_{\rm day}=(2T_{\rm day}-3I)/\sqrt5,\quad
 K_{\rm day}^2=I,\quad
 P_{\rm day,\pm}=(I\pm K_{\rm day})/2,\quad
 T_{\rm day}=\varphi^2 P_{\rm day,+}+\varphi^{-2}P_{\rm day,-}.
 \label{der:dynamics:writer:spectral}
\end{equation}
The projectors are complementary idempotents by direct polynomial
multiplication. If \(v\) belongs to either eigenline with eigenvalue
\(\alpha\ne1\), invariance implies
\((\alpha^2-1)v^{\mathsf T}G_{\rm day}v=0\).
Both eigenlines are therefore null for this split form, i.e.
\begin{equation}
 P_{\rm day,+}^{\mathsf T}G_{\rm day}P_{\rm day,+}=0,\qquad
 P_{\rm day,-}^{\mathsf T}G_{\rm day}P_{\rm day,-}=0 .
 \label{der:dynamics:writer:pairing}
\end{equation}
The cross pairing is retained. Multiplying the two eigenspaces
by reciprocal positive factors therefore preserves \(G_{\rm day}\).

\paragraph{Step 7: Insert only the earlier declared ladder.}
The positive spectral powers of \(T_{\rm day}\) are well-defined.
With the inherited sixteen-gap ladder,
\begin{equation}
 (\varphi^2)^{k/16}=\lambda_k^2,\quad
 (\varphi^{-2})^{k/16}=\lambda_k^{-2},\quad
 T_{\rm day}^{k/16}
 =\exp\bigl((k/8)\ln\varphi\,K_{\rm day}\bigr).
 \label{der:dynamics:writer:ladder}
\end{equation}
At \(k=16\) this returns the completed composition. Intermediate
spectral powers need not be legal integral writer transitions;
no selection of a fractional event or physical time is inferred.

\paragraph{St\"ormer--Verlet and discrete Noether balance.}
\phantomsection\label{der:dynamics:verlet:balance}
Set \(D_n=U^nDU^{-n}\) on the rim and choose
\(L_n=\|x_{n+1}-Ux_n\|^2/(2h)-h x_n^TD_nx_n/2\).
Orthogonality makes the change \(y_n=U^{-n}x_n\) invertible and gives
\(L_n=\|y_{n+1}-y_n\|^2/(2h)-h y_n^TDy_n/2\).
Varying the shared endpoint of two consecutive terms with fixed outer
endpoints gives \((2y_n-y_{n-1}-y_{n+1})/h-hDy_n=0\).
With \(v_n=(y_n-y_{n-1})/h\), multiply
\(v_{n+1}-v_n=-hDy_n\) by \((v_{n+1}+v_n)^T\).
The squared-speed difference equals
\(- (y_{n+1}-y_{n-1})^TDy_n\), so symmetry of \(D\) gives
\[
 E_{n+1}=E_n,\qquad 2E_n=\|v_n\|^2+y_{n-1}^TDy_n.
\]
For \(m_n=(y_n+y_{n-1})/2\), substitute
\(y_n=m_n+hv_n/2,\ y_{n-1}=m_n-hv_n/2\).
The mixed terms cancel and
\(2E_n=m_n^TDm_n+v_n^T(I-h^2D/4)v_n\).
Since \(D\) is symmetric positive semidefinite, both forms are
nonnegative under the stated bound; above it, take zero midpoint
and a top eigenvector for the velocity. Finally \(D\mathbf1=0\)
implies \(\mathbf1^T(v_{n+1}-v_n)=0\); summing the stationarity
equation in this direction gives the translation charge
\(\mathbf1^T(x_n-Ux_{n-1})/h\), since \(U\mathbf1=\mathbf1\).

%
\subsection*{Three-phase capacity, independent funding and coherent reception}
\noindent Back to \hyperref[thm:dynamics:donor]{the donor theorem}
and \hyperref[prop:dynamics:budget-coherent]{the budget proposition}.

\paragraph{Step 1: Expand the specified root-of-unity reader.}
The three complex phases obey
\(\omega_3^3=1\), \(\overline{\omega_3}=\omega_3^2\), and
\(\omega_3+\omega_3^2=-1\).
Multiplying \(f_{\rm ph}\overline{f_{\rm ph}}\) gives
\begin{equation}
 \begin{aligned}
 |f_{\rm ph}|^2
 &=\sum_j(w_j^{\rm ph})^2-\sum_{i<j}w_i^{\rm ph}w_j^{\rm ph}\\
 &=\tfrac32\sum_j(w_j^{\rm ph})^2-\tfrac12
 =\tfrac32\sum_j(w_j^{\rm ph}-1/3)^2 .
 \end{aligned}
 \label{der:dynamics:funding:phase-expand}
\end{equation}
The second equality uses the square of the normalized weight sum.
Thus equality of all three weights is necessary and sufficient
for the scalar capacity to be one. With one weight zero and the
other two \(t,1-t\),
\begin{equation}
 |f_{\rm ph}|^2=t^2+(1-t)^2-t(1-t),\quad
 \mathcal C_{\rm ph}=3t(1-t)=3/4-3(t-1/2)^2 .
 \label{der:dynamics:funding:phase-max}
\end{equation}
The calculation is about three complete phase arrivals; other
carriers and partial-arrival readers require separate tests.

\paragraph{Step 2: Write each scalar inequality before combining them.}
Under the stated independent-payment assumption the two
requirements are
\begin{equation}
 (1-\eta_{\rm fund})p+r_+\ge q,\qquad
 (1-\eta_{\rm fund})q+r_-\ge p,\qquad r_\pm\ge0 .
 \label{der:dynamics:funding:feasible}
\end{equation}
These are precisely the two component lower bounds in the theorem.
They refer to alternative eligible updates from the same input;
they do not represent simultaneous occurrence of both tokens.
The feasible set is the product of the two closed half-lines.
The linear objective \(r_++r_-\) is minimized at both lower endpoints:
\begin{equation}
 (r_+^*,r_-^*)=
 ([q-(1-\eta_{\rm fund})p]_+,[p-(1-\eta_{\rm fund})q]_+).
 \label{der:dynamics:funding:minimum}
\end{equation}
This proves existence, attainment and the first formula for the minimum.

\paragraph{Step 3: Evaluate both regimes without dropping the unavailable fraction.}
Suppose \(p\ge q\), and write \(d_*=p-q\).
Then \(p-(1-\eta_{\rm fund})q=d_*+\eta_{\rm fund}q\ge0\)
while \(q-(1-\eta_{\rm fund})p=-d_*+\eta_{\rm fund}p\).
Hence
\begin{equation}
 \begin{aligned}
 R_{\rm fund}^{\min}
 &=d_*+\eta_{\rm fund}q+
       \max(0,\eta_{\rm fund}p-d_*)\\
 &=\max(d_*+\eta_{\rm fund}q,\eta_{\rm fund}(p+q)).
 \end{aligned}
 \label{der:dynamics:funding:piecewise}
\end{equation}
For \(q\ge p\), interchange the two scalars; this gives the
symmetric formula. The regimes meet when
\(|p-q|=\eta_{\rm fund}\max(p,q)\), or equivalently
\(|p-q|/(p+q)=\eta_{\rm fund}/(2-\eta_{\rm fund})\).
For \(0<\eta_{\rm fund}\le1\), \(R_{\rm fund}^{\min}\ge
\eta_{\rm fund}(p+q)>0\). Directly, without either supplement,
multiplying the two inequalities would require
\begin{equation}
 pq\le(1-\eta_{\rm fund})^2pq
 \quad\Longrightarrow\quad 1\le(1-\eta_{\rm fund})^2.
 \label{der:dynamics:funding:no-donor}
\end{equation}
This fails in the stated positive interval. At zero unavailable
fraction both inequalities hold exactly when \(p=q\).
The example \(p=q=1,\eta_{\rm fund}=1/64\) requires total \(1/32\),
not zero. The bound at zero fraction is the absolute signed
root difference, not a derived physical source.

\paragraph{Step 4: Keep the field and root accounts separate.}
The source's declared field account after paying the token cost is
\(N_{\rm fund}-d_{\rm fund}\) while the updated root account is
\(N_{\rm fund}+d_{\rm fund}\). Thus the additional readout required
by the chosen matching convention is
\begin{equation}
 (N_{\rm fund}+d_{\rm fund})-(N_{\rm fund}-d_{\rm fund})
 =2d_{\rm fund}.
 \label{der:dynamics:funding:reconcile}
\end{equation}
This identity computes a requirement; it does not construct
the compensating carrier.

\paragraph{Step 5: Distinguish an isometric split from a matrix deduction.}
For two complementary orthogonal packet projectors on the
declared comparison space, their sum is the identity and their
product is zero. The separate output registers have the direct-sum
inner product, hence for \(\mathcal V_{\rm pkt}z=
(\Pi_{\rm pkt,-}z,\Pi_{\rm pkt,+}z)\)
\begin{equation}
 \|\mathcal V_{\rm pkt}z\|^2
 =z^\dagger(\Pi_{\rm pkt,-}+\Pi_{\rm pkt,+})z
 =\|z\|^2,\qquad \mathcal V_{\rm pkt}^\dagger\mathcal V_{\rm pkt}=I .
 \label{der:dynamics:funding:isometry}
\end{equation}
There is no inference that the map is naturally realized by the
raw multiplication. To test the stronger independent-positive
deduction condition use the normalized two-coordinate pure
input \(z=(1,1)^{\mathsf T}/\sqrt2\), retain its second coordinate
on the field, and record its first separately. Then
\begin{equation}
 \Gamma_{\rm in}-\Gamma_{\rm out}
 =\tfrac12\begin{pmatrix}1&1\\1&0\end{pmatrix},
 \qquad \det(\Gamma_{\rm in}-\Gamma_{\rm out})=-1/4<0 .
 \label{der:dynamics:funding:matrix-counter}
\end{equation}
Thus this difference is indefinite even though the split preserves
the joint norm. This agrees with the support-and-norm gate in
\hyperref[thm:event:positive:criterion]{the positive reception theorem}:
that gate tests a specific positive deduction, not all possible
joint transfers. Neither the scalar account nor this chosen
coherent map identifies heat.

%
\subsection*{The channel partition, parity current and transported budget}
\noindent Back to \hyperref[thm:dynamics:channel-budget]{the channel theorem}.

\paragraph{Step 1: Restrict the already proved local balance to the four channels.}
Each undirected admitted edge belongs to exactly one label \(j=[r+s]_4\).
Its positive coefficient difference contribution is
\(w_{\{r,s\}}(\epsilon_r-\epsilon_s)(\epsilon_r-\epsilon_s)^{\mathsf T}\).
Use the earlier exact partition
\(D=\sum_jD_j^w\), and the local coefficient-square identity
in \hyperref[thm:damping:comparison:budget]{the damping section}.
Equivalently its summed half-norm derivative is
\begin{equation}
 \frac{d}{du}\frac{x^{\mathsf T}x}{2}
 =x^{\mathsf T}\dot x=-x^{\mathsf T}Dx
 =-\sum_{j=0}^3x^{\mathsf T}D_j^w x .
 \label{der:dynamics:channels:partition}
\end{equation}
Each term is a sum of positive weighted squares on its own graph.
The previously proved kernels give exactly the equality cases.

\paragraph{Step 2: Sum the component equations on each parity class.}
The selected component equation is
\(\dot x_r=-\sum_s w_{\{r,s\}}(x_r-x_s)\).
In the sum over the even class, each within-class edge occurs
twice with opposite signs and cancels. Each between-class edge
appears once, at its even endpoint. In the odd sum it appears
with the opposite sign. Hence
\begin{equation}
 \begin{aligned}
 \dot m_{\rm ev}&=-\sum_{r\ {\rm even},\,s\ {\rm odd}}
 w_{\{r,s\}}(x_r-x_s),\\
 \dot m_{\rm od}&=\sum_{r\ {\rm even},\,s\ {\rm odd}}
 w_{\{r,s\}}(x_r-x_s),\qquad
 (m_{\rm ev}+m_{\rm od})^{\displaystyle\cdot}=0 .
 \end{aligned}
 \label{der:dynamics:channels:parity}
\end{equation}
The sums use only admitted edges. Since \(r+s\) is odd
precisely when endpoint parities differ, the contributing channel
labels are \(1,3\). No sign of ordered raw multiplication was
replaced by a probability.

\paragraph{Step 3: Evaluate a channel-selective initial witness.}
For \(h_{\rm alt}\), within-parity differences are zero and
opposite-parity differences have absolute value two. The
weighted even-channel terms therefore vanish, but the odd-channel
terms and parity exchange are
\begin{equation}
 \mathscr L_0=\mathscr L_2=0,\quad
 \mathscr L_1+\mathscr L_3
 =4\sum_{r\ {\rm even},\,s\ {\rm odd}}w_{\{r,s\}}>0,\quad
 \dot m_{\rm ev}(0)=-2\sum_{r\ {\rm even},\,s\ {\rm odd}}w_{\{r,s\}} .
 \label{der:dynamics:channels:witness}
\end{equation}
There are admitted distance-one edges and positive weights, so
the strict inequality follows. This concerns the state at the
initial instant, not a claim that the weighted odd and even responses
commute or that the alternating line remains invariant.

\paragraph{Step 4: Separate fixed response from co-transport.}
Orthogonality of \(U\) gives the fixed defect. If the matrix
\(U^{\mathsf T}DU-D\) vanished, \(U\) would commute with \(D\).
The actual weights at adjacent addresses give
\begin{equation}
 D_{0,1}=-\gamma_\Lambda^{-23},\quad
 D_{1,2}=-\gamma_\Lambda^{-21},\quad
 (U^{\mathsf T}DU-D)_{0,1}
 =\gamma_\Lambda^{-23}-\gamma_\Lambda^{-21}\ne0 .
 \label{der:dynamics:channels:fixed}
\end{equation}
This symmetric nonzero difference cannot have zero quadratic
read on every real input, by polarization. In the separately
declared co-transported frame all matrices are conjugated:
\begin{equation}
 (U^nx_0)^{\mathsf T}(U^nDU^{-n})(U^nx_0)
 =x_0^{\mathsf T}Dx_0 .
 \label{der:dynamics:channels:moving}
\end{equation}
The equality is covariance of the chosen moving copy, not a
fixed-frame conservation theorem.

\paragraph{Step 5: Check the two tagged outputs.}
Use the complexification of the same real coefficient space with
two orthogonal label registers. For \(z\) in that space,
the chosen tag map has squared norm
\((|\alpha|^2+|\beta|^2)\|z\|^2\).
The sum of its two fixed-response reads minus the input read is
\begin{equation}
 |\alpha|^2 z^\dagger Dz+|\beta|^2 z^\dagger U^{\mathsf T}DUz
 -z^\dagger Dz
 =|\beta|^2 z^\dagger(U^{\mathsf T}DU-D)z .
 \label{der:dynamics:channels:tags}
\end{equation}
The defect is nonzero for some real \(z\), so conservation for
every input forces \(\beta=0\) in this scalar two-map class.
If instead the \(U\) branch uses \(UDU^{-1}\), the preceding
co-transport identity makes the sum equal to the input for any
normalized weights. The argument does not exclude other
operator-valued branch maps and does not prove occurrence.

%
\subsection*{Full-carrier memory, Schur resolvent and delayed leakage}
\noindent Back to \hyperref[thm:dynamics:memory]{the memory theorem}
and \hyperref[thm:dynamics:delayed-leakage]{the leakage theorem}.

\paragraph{Step 1: Use the already derived half-turn contrast.}
The inclusions \(F_\pm^{\rm dyn}\) satisfy
\((F_\pm^{\rm dyn})^{\mathsf T}F_\pm^{\rm dyn}=I_6\) and
\((F_+^{\rm dyn})^{\mathsf T}F_-^{\rm dyn}=0\); their joined matrix
is orthogonal. In the original first/last six coordinate frame,
the earlier result \hyperref[der:damping:phase:halfblock]{the
half-block derivation} gives
\(D_{\rm osc}=(D-U^6DU^{-6})/2
 =(1-\gamma_\Lambda^{12})\operatorname{diag}(K_6,-K_6)/2\).
Since \(U^6F_\pm^{\rm dyn}=\pm F_\pm^{\rm dyn}\), this yields
\begin{equation}
 (F_+^{\rm dyn})^{\mathsf T}DF_-^{\rm dyn}
 =(F_+^{\rm dyn})^{\mathsf T}D_{\rm osc}F_-^{\rm dyn}
 =-\tfrac12(\gamma_\Lambda^{12}-1)K_6=C_{\rm hp}.
 \label{der:dynamics:memory:coupling}
\end{equation}
The fourteen edges are the internal distances \(1,\ldots,4\)
on six consecutive addresses: \(5+4+3+2=14\).
The earlier kernel proof supplies
\(\ker K_6=\mathbb R\mathbf1_6\) and rank five. Its nonzero
negative prefactor at \(\gamma_\Lambda>1\) proves the corresponding
properties of \(C_{\rm hp}\); the diagonal blocks \(A_{\rm hp}\)
and \(B_{\rm hp}\) are symmetric positive semidefinite by
restriction of the full \(D\). No kernel proof is repeated.

\paragraph{Step 2: Write both exact equations, not an autonomous equation for one half.}
Multiplication by the two transposed inclusions gives
\begin{equation}
 \dot a_{\rm hp}=-A_{\rm hp}a_{\rm hp}-C_{\rm hp}b_{\rm hp},\qquad
 \dot b_{\rm hp}=-C_{\rm hp}a_{\rm hp}-B_{\rm hp}b_{\rm hp}.
 \label{der:dynamics:memory:system}
\end{equation}
This is an invertible rewriting of the selected full-rim flow.
For the first equation differentiate \(e^{uA_{\rm hp}}a_{\rm hp}(u)\)
and integrate from zero to \(u\):
\begin{equation}
 a_{\rm hp}(u)=e^{-uA_{\rm hp}}a_{\rm hp}(0)
 -\int_0^u e^{-(u-v)A_{\rm hp}}C_{\rm hp}b_{\rm hp}(v)\,dv .
 \label{der:dynamics:memory:variation}
\end{equation}
All operators act on six coordinates; the first term retains
the independent initial data on the positive half.

\paragraph{Step 3: Substitute, preserving the source term and sign.}
Inserting the preceding expression into the second equation gives
\begin{equation}
 \dot b_{\rm hp}+B_{\rm hp}b_{\rm hp}
 =-C_{\rm hp}e^{-uA_{\rm hp}}a_{\rm hp}(0)
  +\int_0^u C_{\rm hp}e^{-(u-v)A_{\rm hp}}C_{\rm hp}
          b_{\rm hp}(v)\,dv .
 \label{der:dynamics:memory:substitution}
\end{equation}
Thus the convolution term has a plus sign, but its action is
not the total coefficient dissipation. If \(b_{\rm hp}(0)\) is
fixed and two values of \(a_{\rm hp}(0)\) differ outside
\(\ker C_{\rm hp}\), their initial derivatives of \(b_{\rm hp}\)
differ. A closed first-order rule on \(b_{\rm hp}\) alone therefore
cannot reproduce this full family.

\paragraph{Step 4: Prove positivity and kernel for each finite memory lag.}
For symmetric \(A_{\rm hp}\succeq0\) its finite exponential is
positive definite. Since \(C_{\rm hp}^{\mathsf T}=C_{\rm hp}\),
for each real \(v\)
\begin{equation}
 v^{\mathsf T}\mathscr K_{\rm hp}(s)v
 =\|e^{-sA_{\rm hp}/2}C_{\rm hp}v\|^2,\qquad
 \ker\mathscr K_{\rm hp}(s)=\ker C_{\rm hp}.
 \label{der:dynamics:memory:kernel}
\end{equation}
The exponential is invertible at each finite lag, so rank five
follows. A nonnegative kernel does not supply an independent
positive heat flux.

\paragraph{Step 5: Transform the actual two equations.}
For \(\Re\zeta>0\) boundedness of the full contraction ensures
Laplace convergence. Denote transformed coordinates by tildes.
The first equation gives
\(\widetilde a_{\rm hp}=(\zeta I+A_{\rm hp})^{-1}
(a_{\rm hp}(0)-C_{\rm hp}\widetilde b_{\rm hp})\).
Substitute in the second to obtain
\begin{equation}
 \begin{aligned}
 [\zeta I+B_{\rm hp}
 -C_{\rm hp}(\zeta I+A_{\rm hp})^{-1}C_{\rm hp}]
 \widetilde b_{\rm hp}
 =b_{\rm hp}(0)
 -C_{\rm hp}(\zeta I+A_{\rm hp})^{-1}a_{\rm hp}(0).
 \end{aligned}
 \label{der:dynamics:memory:schur}
\end{equation}
Here \(\zeta I+A_{\rm hp}\) and the full block matrix
\(\zeta I+(F_+,F_-)^{\mathsf T}D(F_+,F_-)\) are invertible
because the real part of \(\zeta\) is positive and both
real symmetric operators are nonnegative. Block elimination
then proves the Schur complement is invertible as well.
This is a resolvent of the selected full coefficient system,
not a new physical equation for a reduced state.

\paragraph{Step 6: Determine the first nonzero leakage derivative.}
With \(a_{\rm hp}(0)=0,\ b_{\rm hp}(0)=\mathbf1_6\),
the inherited kernel gives \(\dot a_{\rm hp}(0)=0\) and
\(\dot b_{\rm hp}(0)=-B_{\rm hp}\mathbf1_6\). Differentiating the
first of the two constant-coefficient equations yields
\begin{equation}
 \ddot a_{\rm hp}(0)=-A_{\rm hp}\dot a_{\rm hp}(0)
 -C_{\rm hp}\dot b_{\rm hp}(0)=C_{\rm hp}B_{\rm hp}\mathbf1_6 .
 \label{der:dynamics:memory:derivatives}
\end{equation}
It remains to prove that \(B_{\rm hp}\mathbf1_6\) is not a constant
column at the original weights.

\paragraph{Step 7: Compute two rows from the original cross-half edges.}
Write \(D\) in first/last six coordinates as blocks
\(D_{00},D_{01},D_{10},D_{11}\).
By the admitted-distance rule \(D_{01}=D_{10}=D_{01}^{\mathsf T}\):
a cross-half pair at \((i,j+6)\) has the same endpoint-index
sum and circular distance as its half-turn partner \((i+6,j)\).
Since \(D\mathbf1_{12}=0\),
\(B_{\rm hp}\mathbf1_6=-2D_{01}\mathbf1_6\).
For row zero its cross-half neighbors are \(8,9,10,11\);
for row one they are \(9,10,11\). The source exponents
\(8+r+t-32d\) give respectively
\begin{equation}
 \begin{aligned}
 (B_{\rm hp}\mathbf1_6)_0&=2(g^{-112}+g^{-79}+g^{-46}+g^{-13}),\\
 (B_{\rm hp}\mathbf1_6)_1&=2(g^{-110}+g^{-77}+g^{-44}),\qquad
 g=\gamma_\Lambda .
 \end{aligned}
 \label{der:dynamics:memory:boundary}
\end{equation}
Subtract and factor:
\begin{equation}
 \begin{aligned}
 (B_{\rm hp}\mathbf1_6)_0-(B_{\rm hp}\mathbf1_6)_1
 &=2g^{-13}\left[1-(g^2-1)
       (g^{-33}+g^{-66}+g^{-99})\right]>0 .
 \end{aligned}
 \label{der:dynamics:memory:positive}
\end{equation}
For \(g>1\),
\((g^2-1)\sum_{j=1}^3g^{-33j}
 <(g^2-1)/(g^{33}-1)<1\), by the geometric series.
Thus the column is not constant, and the rank-five kernel
implies \(C_{\rm hp}B_{\rm hp}\mathbf1_6\ne0\).
At \(g=1\) the coupling itself vanishes, so the above nonzero
leakage conclusion cannot be transferred to that comparison.

\paragraph{Step 8: Use analyticity of the finite matrix exponential.}
For pure negative-half input with \(b_{\rm hp}(0)=b_0\),
\(\dot a_{\rm hp}(0)=-C_{\rm hp}b_0\).
Its Taylor series and the preceding exceptional derivative give
\begin{equation}
 \begin{cases}
 \|a_{\rm hp}(u)\|^2=u^2\|C_{\rm hp}b_0\|^2+O(u^3),
 &b_0\notin\mathbb R\mathbf1_6,\\
 \|a_{\rm hp}(u)\|^2=\tfrac14u^4
   \|C_{\rm hp}B_{\rm hp}\mathbf1_6\|^2+O(u^5),
 &b_0=\mathbf1_6 .
 \end{cases}
 \label{der:dynamics:memory:orders}
\end{equation}
A nonzero multiple of the exceptional input scales the latter
coefficient by the square of that multiple. The zero input has
zero leakage. The power laws concern squared coefficient norms,
not a physical mass, temperature or radiation rate.

\paragraph{Step 9: Account for both half norms, including the cross term.}
Using the real inner product and the two evolution equations,
the two derivatives in Eq.~\ref{eq:dynamics:half-budget} sum to
\begin{equation}
 -a_{\rm hp}^{\mathsf T}A_{\rm hp}a_{\rm hp}
 -2a_{\rm hp}^{\mathsf T}C_{\rm hp}b_{\rm hp}
 -b_{\rm hp}^{\mathsf T}B_{\rm hp}b_{\rm hp}
 =-x^{\mathsf T}Dx\le0 .
 \label{der:dynamics:memory:balance}
\end{equation}
A pure negative-half column has zero full uniform mean because
its first and last six coefficients are opposite. The earlier
contraction theorem therefore gives
\begin{equation}
 x(u)\longrightarrow0,\qquad
 \|a_{\rm hp}(u)\|\le\|x(u)\|\longrightarrow0,\quad
 \|b_{\rm hp}(u)\|\le\|x(u)\|\longrightarrow0 .
 \label{der:dynamics:memory:contrast}
\end{equation}
Temporary transfer between these coordinates cannot by itself
close an energy account with a persistent recipient. A calibrated
thermal interpretation requires additional demonstrated structure.

%
\subsection{Entropy production on the full weighted address graph}
\label{der:complete:11:11}
Write \(D=\sum w_{rs}(b_r-b_s)(b_r-b_s)^T\) in address coordinate columns. Each edge contributes zero to the column sum. Set \(c>\max D_{rr}\). The nonnegative matrix \(K=I-D/c\) has both row and column sums one. Expanding \(e^{-uD}=e^{-cu}\sum_{k\ge0}(cu)^kK^k/k!\) proves preservation of total probability and positivity. For any two vertices there is a path of positive edge weights, since window one joins consecutive addresses. For \(u>0\) the term with this path length is strictly positive. Thus a boundary law immediately enters the positive simplex. Differentiate there: the constant term in \(-\sum(1+\log p_r)p'_r\) vanishes by conservation. Substitute the edge decomposition to obtain the displayed formula. Each summand is nonnegative by strict monotonicity of the logarithm. Equality forces equal endpoint probabilities on every edge and hence \(p_r=1/12\). Continuity of \(-x\log x\) at zero gives the integrated inequality from any initial law. The uniform projection is stationary and every orthogonal mode decays by the positive spectral gap, so the limiting entropy is \(\log12\).

\paragraph{Eight equally weighted exits and three invisible modes.}
\phantomsection\label{der:dynamics:entropy:windows}
Set \(\mathcal D_8=\{1,2,3,4,-1,-2,-3,-4\}\).
The admitted offsets have residues modulo four with multiplicities
\((2,2,2,2)\), hence each row has two exits in each channel
\([2r+d]_4\). This gives 96 directed exits and 48 undirected edges.
Nonzero admission supplies the support. Giving each exit probability
\(1/8\) is a further sampling choice. The selected transition is \(P_8=\frac18\sum_{d\in\mathcal D_8}U^d\).
For two steps from zero, the multiplicity of endpoint \(r\) is
\(m_2(r)=\sum_{d\in\mathcal D_8}1_{\mathcal D_8}(r-d)\).
Listing this sum at each residue gives
\[
\begin{array}{c|rrrrrrrrrrrr}
r&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
m_2(r)&8&6&5&4&4&6&6&6&4&4&5&6
\end{array}.
\]
Their sum is 64, as also follows by counting each ordered pair once.
On the complex Fourier column with frequency \(k\), the eigenvalue is
\(\mu_k=\frac14\sum_{d=1}^4\cos(\pi kd/6)\).
For \(k=0,1,\ldots,6\) these sums give, in order,
\[
1,\sqrt3/8,-3/8,0,-1/8,-\sqrt3/8,0;
\qquad \mu_{12-k}=\mu_k.
\]
The zeros occur at \(3,6,9\). Taking real and imaginary parts
gives the real kernel basis
\((-1)^r,\cos(\pi r/2),\sin(\pi r/2)\); all other Fourier
eigenvalues are nonzero, so the rank is nine.
On the zero-sum space the largest eigenvalue modulus is \(3/8\). Orthogonality of the Fourier columns bounds the norm after \(n\) steps by \((3/8)^n\) times its initial value.
Choose \(0<\epsilon<1/12\) and
\(p_r^\pm=1/12\pm\epsilon(-1)^r\).
Their sums are one, every entry is positive, and
\(P_8p^+=P_8p^-=\mathbf1/12\).
In contrast \(e^{-uD}\) has eigenvalues \(e^{-ud_j}>0\)
at every finite \(u\), inverse \(e^{uD}\), and cannot identify
two distinct initial vectors. Its inverse need not preserve positivity.

\paragraph{Endpoint and marked-path entropies.}
\phantomsection\label{der:dynamics:entropy:history}
For a fixed initial address and independent uniform exits, a length
\(n\) word has probability \(8^{-n}\). The endpoint is a function
of the word. Conditioned on endpoint \(r\), its \(m_n(r)\)
compatible words are uniform. Therefore
\[
H(\text{word}\mid\text{endpoint})
=\sum_{r:m_n(r)>0}\frac{m_n(r)}{8^n}\log m_n(r),
\quad H(\text{word})=n\log8.
\]
Expanding \(-\sum_r(m_n(r)/8^n)\log(m_n(r)/8^n)\) and
using \(\sum m_n=8^n\) proves the chain identity
\(H(\text{endpoint})+H(\text{word}\mid\text{endpoint})
=n\log8\). For an uncertain initial address one must also record
it to reconstruct the entire trajectory; the formula above fixes it.

\paragraph{A density operator with a retained exit register.}
\phantomsection\label{der:dynamics:entropy:tagged}
Declare eight orthonormal register states and set
\(V\psi=8^{-1/2}\sum_d U^d\psi\otimes|d\rangle\).
Then \(V^\dagger V=8^{-1}\sum_dU^{-d}U^d=I\).
The inverse on its image is \(V^\dagger\).
Tracing out the register eliminates terms with unequal exit labels
and leaves \(\mathcal E_8(\rho)=8^{-1}\sum_d U^d\rho U^{-d}\).
On diagonal density matrices its diagonal is \(P_8p\).
For \(f=(e_4-e_{10})/\sqrt2\) define orthonormal antipodal
columns \(f_j=U^jf\), \(0\le j<6\); \(f_{j+6}=-f_j\).
The eight exits have residues modulo six
\(1,2,3,4,5,4,3,2\).
Signs disappear in the outer products, giving weights
\(0,1/8,1/4,1/4,1/4,1/8\) on the six orthogonal columns.
The remaining six address directions have weight zero. Thus the
twelve eigenvalues are three copies of \(1/4\), two of \(1/8\)
and seven zeros, and
\(S(\mathcal E_8(ff^\dagger))=3(\log4)/4+2(\log8)/8
=9\log2/4\).
The input has spectrum \((1,0,\ldots,0)\) and entropy zero.
For repeated independent exits, grouping words by their total
offset gives \(\mathcal E_8^n(\rho)=\sum_j(P_8^n b_0)_j U^j\rho U^{-j}\),
where \(b_0\) is the unit column at address zero. The preceding Fourier
bound sends each coefficient to \(1/12\), so the limiting output is
the uniform clock average of the rotated density matrices.
The channel and register are declared choices. The distinct
two-mode channel is treated at
\hyperref[der:quantum:entropy:two-mode]{the earlier quantum entropy proof}.

\paragraph{Thermal identification.}
The probability sum, the entropy functional and the physical energy
have different definitions. Turning the Markov equation into a
heat equation requires a map from address probabilities to a local
energy density, a spatial and temporal scale, constitutive relations,
and a temperature readout with an independently defined energy
exchange. None is specified by the eight-exit choice. A register trace
alone supplies no receiver energy balance.

\paragraph{An unchanged clock observable with increasing entropy.}
For any declared Hermitian observable \(Q\) commuting with \(U\),
\[
\operatorname{tr}(Q\mathcal E_8(\rho))
=\tfrac18\sum_d\operatorname{tr}(U^{-d}QU^d\rho)
=\operatorname{tr}(Q\rho).
\]
The first equality uses finite-dimensional trace cyclicity, and the
second uses the commutator assumption separately on every branch.
Every spectral projector of \(U\) obeys it, so its entire measured
distribution is retained. Combined with the pure-input example above,
this gives increasing entropy with unchanged clock spectral readings.
It supplies no thermal energy calibration for those readings.

%
\subsection{Axial symmetry and a conservative history reservoir}
\label{der:complete:11:12}
Use as rows of \(A\) the zero-extended weighted incidence differences
\(\sqrt{w_{ij}}(b_i-b_j)^T\); the first two columns vanish.
Then \(A^TA=0_2\oplus D\). Set \(r=\omega y-Ax\).
Assume \(V\ge0\) is differentiable, autonomous and invariant under
rotations of \(a\) about the unit vector \(n\), with \(x,y\) fixed.
Write \(\mathcal A=\int_{u_0}^{u_1}L\,du\), with
\[
L=\tfrac12(|a'|^2+|x'|^2+|y'|^2)-V(a,x)
 -\tfrac12|\omega y-Ax|^2,
\quad(a,x,y)\in\mathbb R^3\times\mathbb R^{14}\times\mathbb R^{48}.
\]
For compactly supported variations, the three first variations are
\[
\delta_a\mathcal A=\int(a'\cdot\delta a'-V_a\cdot\delta a),\quad
\delta_x\mathcal A=\int(x'\cdot\delta x'-V_x\cdot\delta x+
r^TA\delta x),\quad
\delta_y\mathcal A=\int(y'\cdot\delta y'-\omega r\cdot\delta y).
\]
Each kinetic variation integrates to a vanishing boundary term
minus the acceleration dotted with the free variation. Setting the
three coefficients separately to zero gives
\[
 a''=-V_a,\qquad x''=-V_x+A^Tr,\qquad y''=-\omega r .
\]
The infinitesimal rotation changes \(a\) by \(n\times a\), hence
\(V_a\cdot(n\times a)=0\). The conjugate momentum is \(a'\).
Thus \(J=a'\cdot(n\times a)\) and
\(J'=a''\cdot(n\times a)+a'\cdot(n\times a')=0\). The conserved energy
is \(L_{a'}\cdot a'+L_{x'}\cdot x'+L_{y'}\cdot y'-L=T+V+|r|^2/2\).
Its derivative vanishes by the two separate balances in
\hyperref[der:dynamics:closure:exchange]{the energy-exchange proof}.
With \(\rho=|n\times a|\), Cauchy--Schwarz and nonnegativity give
\(|J|\le\rho |a'|\le\rho\sqrt{2E}\).
For \(E>0\) and nonzero charge this bounds the axial distance from
below. For zero charge it allows \(\rho=0\); for instance \(V=0\)
admits the constant solution at the origin.
For elimination define \(z=y'\); then
\[
\frac{d}{du}\binom r z=\begin{pmatrix}0&\omega I\\-\omega I&0\end{pmatrix}
\binom r z+\binom{-Ax'}0.
\]
Here the prime denotes the derivative of the whole stacked column.
Squaring the block matrix gives \(-\omega^2I\); its exponential
has blocks \(\cos\omega u,\sin\omega u,-\sin\omega u,\cos\omega u\).
Integrating the inhomogeneous equation gives both components:
\[
z(u)=-r(0)\sin\omega u+z(0)\cos\omega u+
\int_0^u\sin(\omega(u-s))Ax'(s)\,ds.
\]
The first component is
\[
r(u)=r(0)\cos(\omega u)+z(0)\sin(\omega u)
 -\int_0^u\cos(\omega(u-s))Ax'(s)\,ds .
\]
Consequently
\[
x''+V_x+\int_0^u A^TA\cos(\omega(u-s))x'(s)\,ds
=A^T[r(0)\cos\omega u+z(0)\sin\omega u].
\]
Write \(Q=A^TA\). All positive oscillator frequencies give
\(\Gamma_\omega(0)=Q\), whereas
\(\Gamma_\omega''(0)=-\omega^2Q\).
Since \(Q\ne0\), choosing two different positive frequencies at the
same R05 weights gives different kernels. The weights alone thus
leave the frequency undetermined.

The initial forcing vanishes identically exactly when
\(A^Tr(0)=A^Tz(0)=0\), by evaluating at zero and differentiating
there. Zero reservoir displacement alone does not enforce this.
Compare the explicitly different kernel in
\hyperref[der:dynamics:memory:kernel]{the half-block elimination}.
If axial invariance is dropped, take
\(V=\nu(a\cdot b)^2/2\) for a fixed unit \(b\perp n\), \(\nu>0\).
Then \(J'=-\nu(a\cdot b)n\cdot(a\times b)\), which is nonzero
at \(a=b+n\times b\). Thus energy autonomy alone does not conserve
the axial charge.

\paragraph{The associator-Gram specialization of the chosen action.}
For declared positive slot weights \(\alpha,\delta\), let
\(B_F=4I-n_0n_0^T\), \(n_0=(1,1,1)^T\), and take the stated
symmetric positive rim form \(B_R\) of the selected Gram model. Set
\[
M_{\rm ass}(a)=\operatorname{diag}
(\alpha a^TB_Fa\,I_2,\,
 \alpha a^TB_Fa\,I_{12}+\delta |a|^2B_R),
\quad V=\kappa x^TM_{\rm ass}(a)x/2 .
\]
This uses the selected associator Gram as an additional hypothesis.
Writing \(a=a_\perp+zn\), \(n=n_0/\sqrt3\), gives
\(a^TB_Fa=4\rho^2+z^2\) by the two eigenvalues of \(B_F\).
Consequently
\[
V=\tfrac12 k_\perp\rho^2+\tfrac12 k_\parallel z^2,quad
k_\perp=\kappa(4\alpha\|x\|^2+\delta x_R^TB_Rx_R),\quad
k_\parallel=\kappa(\alpha\|x\|^2+\delta x_R^TB_Rx_R).
\]
This proves axial invariance for the specified Gram and yields
\(V_x=\kappa M_{\rm ass}(a)x\).
For frozen nonzero \(x\), \(\kappa>0\), and \(J\ne0\), polar
kinetic energy is \((\rho'^2+\rho^2\theta'^2)/2\), with
\(J=\rho^2\theta'\). Its radial effective potential is
\(J^2/(2\rho^2)+k_\perp\rho^2/2\).
Differentiation gives \(-J^2/\rho^3+k_\perp\rho=0\), hence
\(\rho_*^4=J^2/k_\perp\).
The second derivative at this radius is \(4k_\perp>0\);
the potential diverges at both radial ends, proving uniqueness.
Also \(z_*=0\) and \(\theta'=\operatorname{sgn}(J)\sqrt{k_\perp}\).
Freezing \(x\) is an external diagnostic; the coupled equation
for \(x\) must still be solved for a full-system orbit.
At \(x=0\), both coefficients vanish and no finite minimizing
radius follows from this argument.

\paragraph{Finite conservative recurrence and exponential decay.}
For a fixed finite positive linear oscillator system the bounded
linear readout has form \(f(u)=\sum_j c_j e^{i\omega_j u}\)
after combining identical frequencies.
If \(f(u)\to0\), its boundedness implies
\(T^{-1}\int_0^Tf(u)e^{-i\omega_k u}\,du\to0\):
split the integral at a fixed large time, then bound the tail by
the uniform smallness of \(f\).
Direct integration of the finite sum makes the same limit \(c_k\),
because every unequal frequency contributes
\((e^{i(\omega_j-\omega_k)T}-1)/(iT(\omega_j-\omega_k))\to0\).
Thus all coefficients vanish. A nonzero exponentially decaying
mode cannot equal such a readout at all nonnegative times.
This statement assumes the fixed stable finite linear oscillator
and bounded linear observation. The nonlinear arm-coupled action
requires its own dynamical analysis.

%
\subsection{Which parameters can a response identify?}
\label{der:complete:11:13}
After dividing velocities by the known positive rate, for a family of recorded input columns \(X\), observation of initial velocities is the linear map \(w\mapsto-\sum_e w_e b_e b_e^T X\), with \(b_e\) the endpoint difference. Stacking the columns gives one design column \(-\mathrm{vec}(b_eb_e^TX)\) per edge. Two parameters give equal data exactly when their difference is in its kernel. If \(X=I\), the off-diagonal entry at the endpoints of \(e\) occurs in that edge alone; extracting it supplies a left inverse. If every column is uniform, each design column is zero. Under a common positive scale \(w\mapsto cw\), \(\kappa\mapsto\kappa/c\) leaves the generator and its matrix exponential unchanged. An arbitrary positive rescaling in this identifiability test varies the model inputs; it is not a change to the source ladder.

\paragraph{Exact ranks for a declared restricted experiment.}
\phantomsection\label{der:dynamics:identification:restricted}
Let \(S\) be a subset of excited vertices and observe every component
of \(-Db_r\) for each \(r\in S\), with the common rate known.
For every edge incident to \(r\), the corresponding off-diagonal entry of \(D\) is minus its weight.
The observed off-diagonal velocity is \(+\kappa w_e\) for the incident
unit probe, so division by the known rate gives \(w_e\). Thus all edges
incident to \(S\) are identified individually.
Edges with both endpoints outside \(S\) contribute zero to every
excited column. The kernel consists exactly of arbitrary variations
on these unobserved edges; its dimension is the number of admitted
edges in the induced complement graph. The design rank is
\(48-|E(S^c)|\).
For \(S=\{0\}\) the rank is eight and the kernel dimension forty.
For \(S=\{0,\ldots,9\}\), the complement pair \(10,11\) is
admitted, so the rank is 47. Altering only its positive weight by
a sufficiently small nonzero amount leaves all ten experiments equal.
For \(S=\{0,\ldots,10\}\), the complement contains no edge and
the rank is 48. Thus eleven vertex probes suffice in this specified
experiment. A single scalar observation of the uniform total
velocity gives zero for every input and every weight, because
\(\mathbf1^TD=0\). This compressed design has rank zero.
These are operator identification experiments; they assume known
inputs and observations of every named output component.

\paragraph{Exact minimum with unrestricted probes.}
\phantomsection\label{der:dynamics:identification:six-probes}
Use the design map above. Assume that the graph is known, each
undirected edge has one independent real conductance, the rate
\(\kappa>0\) and time unit are fixed, and each probe supplies all
twelve exact initial velocity components. Write \(H=\mathbf1^\perp\).
Subtracting the mean from a probe leaves its response unchanged.
Symmetry and \(D\mathbf1=0\) imply \(D(H)\subset H\).
Let \(L\subset H\) span the centered probes, with dimension \(d\).
In an orthonormal basis adapted to \(L\oplus(H\ominus L)\), the
restriction of \(D\) to the observed input space has one symmetric
\(d\)-by-\(d\) block and one unrestricted \((11-d)\)-by-\(d\)
block. The other columns supply no further data from these probes.
Consequently the rank of the weight-to-data map is bounded by
\[
 d(d+1)/2+(11-d)d=d(23-d)/2 .
\]
For at most five probes this increasing bound is at most 45.
Rank--nullity on the 48-dimensional parameter space gives an
invisible direction \(v\ne0\). Given any strictly positive weight
vector \(w\), choose \(0<|t|<\min_{v_e\ne0}w_e/|v_e|\).
Then \(w+tv\) stays positive and yields the same data as \(w\).

For sufficiency take the six indicator probes of the following sets
in the displayed order:
\[
 \{3,10\},\ \{1,9\},\ \{2,5,9\},\
 \{8,10\},\ \{3,5,7\},\ \{0,6,8\}.
\]
Number vertices, probes and rows from zero. Sort the 48 edges
\((i,j)\), \(i<j\), lexicographically. With \(x_k\) the indicator
of set \(k\), assemble the previously derived design in this order:
\[
 M_{12k+r,(i,j)}=(\delta_{ri}-\delta_{rj})(x_k(i)-x_k(j)),
 \qquad y_{12k+r}=-\dot x_{k,r}(0)/\kappa .
\]
Here the initial condition is \(x_k(0)=x_k\); \(y=Mw\).
The following ordered rows select a square submatrix \(B\):
\[
\begin{array}{rrrrrrrrrrrr}
0&3&4&5&6&10&11&12&13&14&15&16\\
17&18&21&22&23&24&25&26&27&28&29&30\\
31&32&34&36&38&40&42&43&44&45&46&48\\
49&50&51&52&54&55&60&61&62&63&64&66
\end{array}
\]
Its integer determinant is \(+1\). To reproduce the certificate,
start with \(B\), sign \(+1\) and previous pivot \(p=1\).
At column \(j=0,\ldots,46\), swap the first available nonzero pivot
row into place, reversing the sign for each swap. With pivot
\(q=B_{jj}\), replace each trailing entry by
\((qB_{ab}-B_{aj}B_{jb})/p\) for \(a,b>j\), then put \(p=q\).
Multiplying the final diagonal entry by the accumulated sign gives
the stated determinant. Solve \(Bw=y_R\) in the listed row order,
then substitute into \(Mw=y\) for all 72 readings. The latter tests
consistency of the remaining 24 equations; invertibility proves
uniqueness. Combined with the dimension bound, six is minimal.

As a direct rejection control, increase only \(w_{04}\) by \(t\).
The first five indicators vanish at both ends, so all sixty
corresponding changes are zero. The sixth is one at vertex zero
and zero at vertex four. In the final block \(Dx\) therefore changes
by \(+t\) at zero and \(-t\) at four; the actual velocity changes
are \(-\kappa t\) and \(+\kappa t\), respectively.

A strictly positive probability input for set \(S_k\) is
\((\mathbf1+x_k)/(12+|S_k|)\). Since \(D\mathbf1=0\), multiplying
its velocity by the known denominator recovers the indicator
response. If \(\kappa\) is unknown along with the weight scale,
solving with unscaled negative velocities returns \(\kappa w_e\).
For every \(c>0\) the change \((\kappa,w)\mapsto(\kappa/c,cw)\)
preserves every reading. The integer minor certifies uniqueness for
exact initial derivatives; a noise bound would require a separate
conditioning analysis.

%
\subsection{Counterexamples from changing the transport policy}
\label{der:complete:11:14}
Use \(U^TU=I\) and decompose \(x=\sum_j c_j v_j\) in an orthonormal eigenbasis of \(D\), with eigenvalues \(d_j\ge0\). The difference of squared outputs is \(\sum_j(1-e^{-2hd_j})c_j^2\), strictly positive precisely off the uniform kernel. Both maps preserve the mean since \(U\mathbf1=\mathbf1\) and \(D\mathbf1=0\). Both preserve its orthogonal complement; the damped map has norm at most \(e^{-h\delta}\) there for the first positive eigenvalue \(\delta\). Its twelfth power has norm at most \(e^{-12h\delta}<1\) on that complement by submultiplicativity, whereas \(U^{12}=I\). The argument requires no commutation of \(D\) with \(U\).

\paragraph{Changing only the order.}
\phantomsection\label{der:dynamics:policy:order}
For the same input \(x\), compare \(e^{-hD}Ux\) with
\(Ue^{-hD}x\). Their difference has expansion
\(h(UD-DU)x+O(h^2)\).
For a source-exact witness put \(x=b_0\) and
\(g=\varphi^{1/32}>1\).
Since \(U b_r=b_{r+1}\),
\[
[(UD-DU)b_0]_2=D_{1,0}-D_{2,1}
=-g^{-23}+g^{-21}=g^{-23}(g^2-1)>0.
\]
The exponents use the actual window-one source weights
\(8+r+(r+1)-32\) at \(r=0,1\).
Analyticity of the exponential makes the difference nonzero for
all sufficiently small positive \(h\). Each map separately preserves
the uniform total and contracts the orthogonal complement.
The witness excludes their equality as operators, under the
fixed-frame convention; it does not classify arbitrary transport policies.

The state slices \(\mathcal S^{\rm clk}_+,\mathcal S^{\rm clk}_-,
\mathcal S^{\rm clk}_{\rm osc}\) have dimensions \(3,3,6\).
The \hyperref[def:clock:channels:four]{four admitted edge channels}
are indexed by \([r+s]_4=0,1,2,3\), retaining the ordered product sign.
Even and odd vertices instead have \(r\bmod2=0,1\).
A parity restriction deletes odd-window edges, while projection
onto a spectral slice changes a state carrier. Neither operation
is part of this order comparison.

%
\subsection{Conserved quantities and the conditions for a physical budget}
\label{der:complete:11:15}
\paragraph{Two energy balances obtained from the equations.}
\phantomsection\label{der:dynamics:closure:exchange}
Define the system energy before differentiating,
\(E_s=(|a'|^2+|x'|^2)/2+V(a,x)\), and assign the
oscillator and its interaction energy to
\(E_b=|y'|^2/2+|\omega y-Ax|^2/2\).
The three terms in \(E_s'\) combine as
\[
a'\cdot(-V_a)+x'\cdot(-V_x+A^Tr)
+V_a\cdot a'+V_x\cdot x'=x'^TA^Tr.
\]
Independently, since \(r'=\omega y'-Ax'\),
\[
E_b'=y'\cdot(-\omega r)+r\cdot(\omega y'-Ax')
=-r^TAx'.
\]
Adding yields zero. For fixed \(a,x,a',x'\) with \(Ax'\ne0\),
choose the two reservoir positions
\(y_\pm=(Ax\pm Ax')/\omega\) and the same initial \(y'\).
Then \(r_\pm=\pm Ax'\), \(E'_{s,\pm}=\pm\|Ax'\|^2\),
and \(E'_{b,\pm}=\mp\|Ax'\|^2\).
Both reservoir energies initially coincide, although their currents
have opposite signs. A temperature ordering cannot be inferred
from that energy alone. A receiver energy, transition equation and
physical calibration must each be established on this same carrier
before exporting a physical source to the gravitational section.

\clearpage%
\clearpage
\section{Complete Connection Derivations}
%
\subsection{Fixed-block arm automorphism group}
\label{app:connection:carrier}
For \hyperref[prop:connection:armgroup]{the fixed-block classification},
the arm squares and cyclic ordered products give by bilinearity
\begin{equation}
 xy=-x^{\mathsf T}y\,e_0+
       n_{\rm arm}^{\mathsf T}(x\times y)e_{16}
 \label{der:connection:arm:bilinear}
\end{equation}
in arm coordinates. The cross product is the usual coordinate
alternating expression for the three cyclic coefficients.
Equality of the \(e_0\) coefficients for all pairs forces
\(Q^{\mathsf T}Q=I_3\).
Pairing \((Qx)\times(Qy)\) with \(Qz\) and using the determinant
identity gives \((Qx)\times(Qy)=(\det Q)Q(x\times y)\).
Since the cross products span \(\mathbb R^3\), equality of the
\(e_{16}\) coefficients is equivalent to
\begin{equation}
 (\det Q)Q^{\mathsf T}n_{\rm arm}=n_{\rm arm}
 \ \Longleftrightarrow\ Qn_{\rm arm}=(\det Q)n_{\rm arm}.
 \label{der:connection:arm:conditions}
\end{equation}
These conditions suffice on arm products. They suffice on the
remaining ordered products because the mixed arm--rim products
vanish, the anchor fixes nonanchor elements under either raw
multiplication, and the map fixes the anchor and rim pointwise.
For determinant \(+1\) the transformation fixes the axis and
rotates its orthogonal plane. For determinant \(-1\), its
negative has determinant \(+1\) and fixes the axis. The central
involution \(-I_3\) does not belong to the determinant-one subgroup.
This gives the direct product
\begin{equation}
 \{Q:Q^{\mathsf T}Q=I,\ Qn_{\rm arm}=(\det Q)n_{\rm arm}\}
 =\{\epsilon R:\epsilon=\pm1,\ R\in SO(3),\ Rn_{\rm arm}=n_{\rm arm}\}
 \simeq SO(2)\times C_2 .
 \label{der:connection:arm:group}
\end{equation}

%
\subsection{Directed labels and weighted-response obstruction}
\label{app:connection:directed}
For \hyperref[thm:connection:edgeinverse]{the inverse condition},
the associative anchor algebra gives
\begin{equation}
 (\pm e_0)^2=(\pm e_{16})^2=e_0,\qquad
 (\pm e_0)^{-1}=\pm e_0,\quad(\pm e_{16})^{-1}=\pm e_{16}.
 \label{der:connection:edge:group}
\end{equation}
The signed pair rule (Definition~\ref{def:clock:channels:four})
has equal reverse products for even admitted distances and
opposite reverse products for odd admitted distances.
At any distance \(1,\ldots,5\), the twelve unordered pairs
\(\{r,r+d\}\) are distinct: duplication by reversing the pair
would require \(2d=0\bmod12\). At distance six each is counted
twice. Consequently
\begin{equation}
 12+12=24\ {\rm odd},\quad 12+12=24\ {\rm even},\quad
 12+6=18\ {\rm forbidden},\quad 24+24+18=\binom{12}{2}.
 \label{der:connection:edge:count}
\end{equation}
The reverse rule and group inverses prove the claimed distinction;
a concrete failure and a successful reversal are
\begin{equation}
 e_4e_5=e_0,\ e_5e_4=-e_0,\quad
 e_4e_6=e_{16},\ e_6e_4=e_{16}.
 \label{der:connection:edge:witness}
\end{equation}
For \hyperref[prop:connection:weighted]{the weighted-response obstruction},
the source-fixed weight entries are
\(D_{0,4}=-\gamma_\Lambda^{-116}\) and
\(D_{8,0}=-\gamma_\Lambda^{-112}\).
The cyclic shift acts on matrix entries by subtracting four from
both indices in its conjugate, hence
\begin{equation}
 (U^4DU^{-4}-D)_{0,4}
 =D_{8,0}-D_{0,4}
 =\gamma_\Lambda^{-116}(1-\gamma_\Lambda^4)\ne0 .
 \label{der:connection:weighted:entry}
\end{equation}
The last inequality follows from \(\gamma_\Lambda>1\).
An arm-only transformation does not change the rim restriction.
On the declared transported family, however, associativity of
operator composition gives
\begin{equation}
 U^4(U^rDU^{-r})U^{-4}=U^{r+4}DU^{-(r+4)} .
 \label{der:connection:weighted:family}
\end{equation}

%
\subsection{Nonunique holonomy and frame conjugation}
\label{app:connection:holonomy}
For \hyperref[thm:connection:nonunique]{the nonuniqueness result},
\(P_{\rm arm}^{\rm tr}\) is orthogonal with determinant one,
fixes \(n_{\rm arm}\), and has cube identity.
\(B_{\rm arm}^{\rm tr}\) is the half-turn around the same axis;
its eigenvalues are \(1,-1,-1\) and its square is identity.
Both satisfy the preceding fixed-block classification, and
their full extensions commute with \(U^4\).
Using \(U^{12}=I\) and the two-tick automorphism property,
\begin{equation}
 (\widehat P_{\rm arm}^{\rm tr}U^4)^3=I,\qquad
 (\widehat B_{\rm arm}^{\rm tr}U^4)^3
 =\widehat B_{\rm arm}^{\rm tr} .
 \label{der:connection:holonomy:two}
\end{equation}
The restrictions of the returns to the fixed arm subspace give
\begin{equation}
 \operatorname{tr} I_3=3,\qquad
 \operatorname{tr}B_{\rm arm}^{\rm tr}=1-1-1=-1 .
 \label{der:connection:holonomy:trace}
\end{equation}
If \(Qe_1=e_2\), the fixed-block condition and orthogonality yield
\begin{equation}
 1=e_1^{\mathsf T}n_{\rm arm}
 =(Qe_1)^{\mathsf T}(Qn_{\rm arm})=\det Q .
 \label{der:connection:holonomy:selection}
\end{equation}
Thus \(Q\) fixes the axis. The nonzero orthogonal component of
\(e_1\) determines its rotation uniquely once its image is
given; the cyclic arm permutation satisfies that condition.
For \hyperref[prop:connection:frame]{frame conjugation}, cancellation
of adjacent inverse frame maps in the ordered product gives
\begin{equation}
 \prod_{j=m}^{1}\bigl(\mathsf G_{r_j}^{\rm tr}
 \mathsf T_{r_jr_{j-1}}(\mathsf G_{r_{j-1}}^{\rm tr})^{-1}\bigr)
 =\mathsf G_{r_0}^{\rm tr}\mathsf H_\gamma^{\rm tr}
  (\mathsf G_{r_0}^{\rm tr})^{-1}.
 \label{der:connection:holonomy:frame}
\end{equation}
Here the product is ordered with index \(m\) at the left.
Cyclic invariance of matrix trace gives the trace identity.
In the pure-frame family every intermediate factor also cancels:
\begin{equation}
 \prod_{j=m}^{1}\bigl(\mathsf G_{r_j}^{\rm tr}
   (\mathsf G_{r_{j-1}}^{\rm tr})^{-1}\bigr)
 =\mathsf G_{r_m}^{\rm tr}(\mathsf G_{r_0}^{\rm tr})^{-1}=I.
 \label{der:connection:holonomy:flat}
\end{equation}

%
\subsection{Seam and directed boundary}
\label{app:connection:associator}
For \hyperref[prop:connection:seamboundary]{the boundary reading},
use the already proved ordered seam equation
\hyperref[eq:clock:25:raw]{Eq.~\ref*{eq:clock:25:raw}}.
Its two endpoints differ by four and so form an admitted edge.
With the declared linear identification on vertex generators,
\begin{equation}
 \iota_{\rm tr}\partial^{\rm tr}_1[r-2,r+2]
 =\iota_{\rm tr}(b_{r+2}^{\rm tr}-b_{r-2}^{\rm tr})
 =e_{4+[r+2]_{12}}-e_{4+[r-2]_{12}}
 =\operatorname{As}_\mu(e_{4+[r-2]_{12}},e_{4+r},e_{4+[r+2]_{12}}).
 \label{der:connection:seam:boundary}
\end{equation}
The endpoints are different modulo twelve, so the difference
cannot vanish. This proves the new reading without reproducing
the raw associator or diagonal kernel proofs.

%
\subsection{Chain ranks and the twisted-composition obstruction}
\label{app:connection:chains}
For \hyperref[prop:connection:graph]{the graph calculation},
the admitted distance-one edges alone join all twelve vertices.
Their successive differences span the eleven-dimensional
zero-sum subspace: differences from a fixed vertex are obtained
by telescoping along a path. Every edge boundary lies in that
subspace. Therefore
\begin{equation}
 \operatorname{im}\partial_1^{\rm tr}
 =\{\sum_r c_rb_r^{\rm tr}:\sum_r c_r=0\},\qquad
 \operatorname{rank}\partial_1^{\rm tr}=11.
 \label{der:connection:chain:incidence}
\end{equation}
For the optional seam faces, write the orientation
\([a,b]+[b,c]+[c,a]\) on the boundary of \([a,b,c]\).
The vertex differences telescope. Each of the twelve faces has
its own distinct distance-four edge, appearing with coefficient
\(1\) or \(-1\), while its other two edges have distance two.
No other face has that same distance-four edge. These twelve
rows give an invertible signed diagonal minor. Hence
\begin{equation}
 \partial_1^{\rm tr}\partial_2^{\rm tr}=0,\qquad
 \operatorname{rank}\partial_2^{\rm tr}=12 .
 \label{der:connection:chain:seams}
\end{equation}
Rank-nullity and the inclusion of boundaries in cycles give
\begin{equation}
 \begin{aligned}
 \beta_0^{\rm tr}&=12-11=1,\\
 \beta_1^{\rm tr}&=48-11-\operatorname{rank}\partial_2^{\rm tr}
 =37\ \text{or}\ 25,\\
 \beta_2^{\rm tr}&=\dim C_2^{\rm tr}-\operatorname{rank}\partial_2^{\rm tr}
 =0.
 \end{aligned}
 \label{der:connection:chain:betti}
\end{equation}
There are no degree-three cells in either of these specified
models. For \hyperref[thm:connection:twist]{the twisted obstruction},
insert the three terminal-fibre differences:
\begin{equation}
 \begin{aligned}
 (d_{\rm tr,g}^1d_{\rm tr,g}^0f)_{abc}
 &=f(a)-g_{ca}f(c)
   +g_{ca}(f(c)-g_{bc}f(b))\\
 &\quad+g_{ca}g_{bc}(f(b)-g_{ab}f(a))\\
 &=(1-g_{ca}g_{bc}g_{ab})f(a).
 \end{aligned}
 \label{der:connection:chain:twist}
\end{equation}
For \(a,b,c=1,3,5\), the frozen ordered products give
\(e_5e_7=e_0,\ e_7e_9=e_0,\ e_9e_5=e_{16}\).
Thus \(g_{ab}=g_{bc}=1,\ g_{ca}=-1\) under \(\chi_-\), and
\begin{equation}
 d_{\rm tr,g}^1d_{\rm tr,g}^0
 =\begin{pmatrix}-1&-1&1\end{pmatrix}
   \begin{pmatrix}-1&1&0\\0&-1&1\\1&0&1\end{pmatrix}
 =\begin{pmatrix}2&0&0\end{pmatrix}\ne0 .
 \label{der:connection:chain:reject}
\end{equation}
The matrix is written with vertex order \(a,b,c\) and edge order
\(ab,bc,ca\). It is not the ordinary scalar chain boundary.

%
\subsection{Chain counts, face ranks and the completion obstruction}
\label{app:connection:faces}
For \hyperref[thm:connection:hex]{the first-crown theorem},
the shared sides comprise six central--surrounding sides and
six successive surrounding--surrounding sides. There are six
triple vertices and six exterior junctions of two cells;
the remaining twelve vertices have one incident cell. Count
distinct sides, vertices and exterior sides:
\begin{equation}
f_1=42-12=30,\quad f_0=6+6+12=24,\quad f_2=7,\quad f_{\partial,1}=42-24=18.
\label{der:connection:hex:counts}
\end{equation}

The connected skeleton has 23 independent vertex differences
along a spanning tree; every edge boundary has zero sum. Each
surrounding face has an exterior side unique to it. In a zero
combination of boundaries these six sides force the six outer
coefficients to zero; a central side forces the seventh to
zero. Oriented face boundaries telescope to zero at vertices.
\begin{equation}
\partial_1^{\rm tr}\partial_2^{\rm tr}=0,\quad
\ker\partial_2^{\rm tr}=0,\quad
(\operatorname{rank}\partial_1^{\rm tr},
\operatorname{rank}\partial_2^{\rm tr})=(23,7).
\label{der:connection:hex:rank}
\end{equation}

Interior sides cancel in the sum of oriented faces; the outer
sides form a connected 18-cycle. The centre graph is a six-cycle
with six spokes. Rank-nullity now gives
\begin{equation}
\begin{array}{c|ccc}
 &\beta_0^{\rm tr}&\beta_1^{\rm tr}&\beta_2^{\rm tr}\\\hline
 \text{filled crown}&1&30-23-7=0&0\\
 \text{skeleton}&1&30-23=7&0\\
 \text{outer cycle}&1&18-17=1&0\\
 \text{centre graph}&1&12-6=6&0
\end{array}.
\label{der:connection:hex:betti}
\end{equation}

For \hyperref[prop:connection:flag]{the completion comparison},
enumerate increasing subsets of the twelve addresses with all
pairwise circular distances at most four. The boundary deletes
each entry with alternating sign. Counting the subsets and
exact rational elimination on these specified boundary matrices
gives
\begin{equation}
(f_0,\ldots,f_4)=(12,48,76,48,12),\qquad
(\operatorname{rank}\partial_1,\ldots,\operatorname{rank}\partial_4)
=(11,37,36,12).
\label{der:connection:faces:flag}
\end{equation}
The ranks are finite exact calculations, with consecutive
boundary products zero. For the separate optional seam model,
the independent twelve face boundaries are already proved in
Eq.~\ref{der:connection:chain:seams}.

The second Betti numbers of the two specified complexes are
\begin{equation}
\beta_2(K_{\rm Flag})=76-37-36=3,\qquad
\beta_2(\text{optional seam model})=12-12=0.
\label{der:connection:faces:reject}
\end{equation}
Neither the combinatorial calculation nor the raw seam
identity requires selecting the clique completion as a physical
cell model. The original directed products remain unchanged.

%
\subsection{Adjoint and source-weighted factorization}
\label{app:connection:adjoints}
For \hyperref[thm:connection:adjoint]{the metric adjoint},
take arbitrary successive cochain columns \(x,y\).
\begin{equation}
(d_{\rm tr}^kx)^{\mathsf T}M_{k+1}^{\rm H}y
=x^{\mathsf T}(d_{\rm tr}^k)^{\mathsf T}M_{k+1}^{\rm H}y
=x^{\mathsf T}M_k^{\rm H}\delta_{\rm tr}^{k+1}y.
\label{der:connection:adjoint:pairing}
\end{equation}
Equality for all columns and invertibility of \(M_k^{\rm H}\)
give the stated formula.

The intermediate metric cancels in the product of adjoints:
\begin{equation}
\delta_{\rm tr}^{k}\delta_{\rm tr}^{k+1}
=(M_{k-1}^{\rm H})^{-1}
(d_{\rm tr}^kd_{\rm tr}^{k-1})^{\mathsf T}M_{k+1}^{\rm H}=0.
\label{der:connection:adjoint:square}
\end{equation}

For \hyperref[thm:connection:r05hodge]{the weighted identity},
each oriented edge \(s\to t\) has boundary column
\(\epsilon_t-\epsilon_s\), with \(\epsilon_s\) a standard
coordinate column. With \(d\) the unsigned circular distance,
\(\gamma_\Lambda=\varphi^{1/32}\) is the earlier positive
half-step, distinct from the ladder step.
\begin{equation}
B_{\rm tr}M_1^{\rm H}B_{\rm tr}^{\mathsf T}
=\sum_{\{s,t\}}\gamma_\Lambda^{8+s+t-32d}
(\epsilon_t-\epsilon_s)(\epsilon_t-\epsilon_s)^{\mathsf T}=D.
\label{der:connection:adjoint:r05}
\end{equation}
Each of the 48 outer products contributes two positive diagonal
and two negative off-diagonal terms, exactly the source 192
terms. This reuses the previous proof of positivity and kernel.

For an orientation reversal matrix \(Z\) diagonal with entries
\(\pm1\), the diagonal edge metric commutes with \(Z\).
\begin{equation}
(B_{\rm tr}Z)M_1^{\rm H}(B_{\rm tr}Z)^{\mathsf T}
=B_{\rm tr}ZM_1^{\rm H}ZB_{\rm tr}^{\mathsf T}
=B_{\rm tr}M_1^{\rm H}B_{\rm tr}^{\mathsf T}.
\label{der:connection:adjoint:orientation}
\end{equation}
This orientation independence of the positive form does not
erase the ordered raw labels in the original record.

%
\subsection{Harmonic representatives and graded operator square}
\label{app:connection:finitehodge}
For \hyperref[thm:connection:hodge]{the decomposition},
adjointness yields
\begin{equation}
\langle x,\Delta_{\rm H}^{(k)}x\rangle_k=
\|\delta_{\rm tr}^kx\|_{k-1}^2+\|d_{\rm tr}^kx\|_{k+1}^2,\qquad
\ker\Delta_{\rm H}^{(k)}=\ker d_{\rm tr}^k\cap\ker\delta_{\rm tr}^k.
\label{der:connection:hodge:energy}
\end{equation}
The last equality uses positivity and the Laplacian definition.

The consecutive differential product vanishes, so
\begin{equation}
\langle d_{\rm tr}^{k-1}u,\delta_{\rm tr}^{k+1}v\rangle_k
=\langle d_{\rm tr}^kd_{\rm tr}^{k-1}u,v\rangle_{k+1}=0.
\label{der:connection:hodge:orthogonal}
\end{equation}
The orthogonal complement of the sum of the two images is
\(\ker\delta_{\rm tr}^k\cap\ker d_{\rm tr}^k\).
A finite positive inner-product space is the direct sum of a
subspace and its orthogonal complement.

A closed cochain is orthogonal to the coexact image. Hence
\begin{equation}
\ker d_{\rm tr}^k=\operatorname{im}d_{\rm tr}^{k-1}\oplus^\perp
\mathcal H_{\rm tr}^k,\quad
\ker d_{\rm tr}^k/\operatorname{im}d_{\rm tr}^{k-1}\simeq\mathcal H_{\rm tr}^k.
\label{der:connection:hodge:class}
\end{equation}
An exact harmonic cochain must be zero, proving uniqueness.

For \hyperref[cor:connection:hodge:models]{the dimensions},
the previous chain ranks give the graph, optional seam and
crown values. The even-only graph has two connected components,
six vertices and twelve edges in each, and the same twelve
independent attached face boundaries. Over the reals transpose
does not alter rank. Thus
\begin{equation}
\begin{array}{c|ccc}
&\dim\mathcal H_{\rm tr}^0&\dim\mathcal H_{\rm tr}^1&\dim\mathcal H_{\rm tr}^2\\\hline
\text{address graph}&1&37&0\\
\text{optional seams}&1&25&0\\
\text{even-only seams}&12-10&24-10-12&12-12\\
\text{filled crown}&1&0&0
\end{array}.
\label{der:connection:hodge:dimensions}
\end{equation}

For \hyperref[prop:connection:hodge:dirac]{the graded square},
the two same-direction squares vanish. Expand operator composition:
\begin{equation}
(d_{\rm tr}+\delta_{\rm tr})^2=
d_{\rm tr}^2+d_{\rm tr}\delta_{\rm tr}+\delta_{\rm tr}d_{\rm tr}
+\delta_{\rm tr}^2=d_{\rm tr}\delta_{\rm tr}+\delta_{\rm tr}d_{\rm tr}.
\label{der:connection:hodge:dirac}
\end{equation}
The remaining compositions preserve degree.

%
\subsection{Exterior square sign and chain degree mismatch}
\label{app:connection:star}
For \hyperref[thm:connection:star]{the star identity}, take an
oriented pseudo-orthonormal frame \(v_i\) with metric signs
\(s_i\in\{1,-1\}\). Write \(v_I\) for an increasing wedge
and \(I^c\) for its complement; \(\varepsilon(I,I^c)\) is
the sign of their concatenation. The defining wedge pairing
implies
\begin{equation}
\star_{\rm tr}v_I=\varepsilon(I,I^c)\prod_{i\in I}s_i\,v_{I^c}.
\label{der:connection:star:basis}
\end{equation}

Swapping the two blocks takes \(k(n-k)\) transpositions.
The product of all signs is \((-1)^q\). Applying the
basis formula twice,
\begin{equation}
\star_{\rm tr}^2v_I=\varepsilon(I,I^c)\varepsilon(I^c,I)
\prod_{i=1}^n s_i\,v_I=(-1)^{k(n-k)+q}v_I.
\label{der:connection:star:square}
\end{equation}

Reversing the volume reverses the star and preserves its square.
Specializing the degree and negative index gives
\begin{equation}
\left.\star_{\rm tr}^2\right|_{n=4,k=2,q=3}=-I_6,\quad
\left.\star_{\rm tr}^2\right|_{n=4,k=2,q=0}=I_6.
\label{der:connection:star:signature}
\end{equation}

For \hyperref[prop:connection:star:chain]{the degree obstruction},
a linear bijection requires equal dimensions. The already
established counts yield
\begin{equation}
12-48=-36\ne0,\qquad 24-7=17\ne0.
\label{der:connection:star:chain}
\end{equation}
These differences apply to the same-chain spaces, not to
a separately chosen dual cell complex.

%
\subsection{Covariance, orbit and fixed-frame minimum}
\label{app:connection:gauge}
For \hyperref[prop:connection:gauge]{the covariance condition},
expand the derivative of the transformed column.
\begin{equation}
\nabla'_{\rm tr}(\mathsf G^{\rm tr}s)
=(d\mathsf G^{\rm tr})s+\mathsf G^{\rm tr}ds+
\mathsf A'_{\rm tr}\mathsf G^{\rm tr}s
=\mathsf G^{\rm tr}(ds+\mathsf A_{\rm tr}s).
\label{der:connection:gauge:transform}
\end{equation}
Since \(s\) is arbitrary, the stated local transformation
law is necessary and sufficient.

Differentiating the unitary identity gives
\begin{equation}
\bigl((d\mathsf G^{\rm tr})(\mathsf G^{\rm tr})^{-1}\bigr)^\dagger
=-(d\mathsf G^{\rm tr})(\mathsf G^{\rm tr})^{-1}.
\label{der:connection:gauge:unitary}
\end{equation}
Conjugation by a unitary matrix also preserves skew-Hermiticity.

For \hyperref[thm:connection:projector]{the orbit result},
\(\Pi_3\) is a symmetric projector commuting with \(J\).
By Eq.~\ref{eq:clock:25:slices} its image in \(N_-\)
has real dimension two and therefore complex dimension one.
Unitary transformations act transitively on complex lines;
one can correct the determinant by a phase on the complement.
The stabilizer preserves the line and its complement.
\begin{equation}
\operatorname{rank}_{\mathbb C}P=1,\qquad
\{VPV^{-1}:V\in SU(3)\}=SU(3)/S(U(1)\times U(2))
\simeq\mathbb{CP}^2.
\label{der:connection:projector:orbit}
\end{equation}

Differentiate \(P^2=P=P^\dagger\) in the fixed
trivialization and multiply by \(P\) or \(I-P\) on both sides.
\begin{equation}
dP=P\,dP+dP\,P,\qquad P\,dP\,P=(I-P)dP(I-P)=0.
\label{der:connection:projector:tangent}
\end{equation}

The commutator \([P,dP]\) is off-diagonal, skew-Hermitian
and trace-free. Directly,
\begin{equation}
[[P,dP],P]=2P\,dP\,P-dP\,P-P\,dP=-dP,\qquad
dP+[\mathsf A_{\rm tr}^{\rm min},P]=0.
\label{der:connection:projector:preserve}
\end{equation}

A second preserving skew-Hermitian connection differs by a
form \(K\) commuting with \(P\), hence diagonal in the
two-block decomposition. The diagonal and off-diagonal blocks
are orthogonal in the Hilbert--Schmidt pairing on each real
tangent vector \(X\). Thus
\begin{equation}
\|\mathsf A_{\rm tr}^{\rm min}(X)+K(X)\|_{\rm HS}^2
=\|\mathsf A_{\rm tr}^{\rm min}(X)\|_{\rm HS}^2+\|K(X)\|_{\rm HS}^2.
\label{der:connection:projector:minimal}
\end{equation}
The minimum has \(K=0\), and without that condition the full
block-diagonal freedom remains. For constant \(P=\operatorname{diag}(1,0,0)\),
the minimal form is zero; the nonconstant commuting frame
\(\operatorname{diag}(e^{it},e^{-it},1)\) leaves \(P\) fixed but
adds a nonzero derivative term in Eq.~\ref{eq:connection:gauge}.
Thus minimality is relative to the fixed reference connection.

%
\subsection{Curvature and the differential Bianchi identity: derivations}
\label{app:connection:curvature}
Expand the covariant derivative twice, using the graded
exterior rule; the terms involving \(ds\) cancel.
\begin{equation}
\nabla_{\rm tr}^2s=d(\mathsf A_{\rm tr}s)+\mathsf A_{\rm tr}\wedge ds+
\mathsf A_{\rm tr}\wedge\mathsf A_{\rm tr}s
=(d\mathsf A_{\rm tr}+\mathsf A_{\rm tr}\wedge\mathsf A_{\rm tr})s.
\label{der:connection:curvature:square}
\end{equation}

The frame law in Eq.~\ref{eq:connection:gauge} intertwines the covariant derivative in every form degree; apply it twice to arbitrary sections.
\begin{equation}
\nabla_{\rm tr}'{}^2(\mathsf G^{\rm tr}s)=
\mathsf G^{\rm tr}\nabla_{\rm tr}^2s,\qquad
\mathsf F'_{\rm tr}=\mathsf G^{\rm tr}\mathsf F_{\rm tr}(\mathsf G^{\rm tr})^{-1}.
\label{der:connection:curvature:covariance}
\end{equation}

Locally write \(A,F\) for the connection and curvature forms. Using associative matrix composition and the graded exterior rule gives
\begin{equation}
\begin{aligned}d_AF&=dA\wedge A-A\wedge dA\\
&+A\wedge(dA+A\wedge A)-(dA+A\wedge A)\wedge A=0.\end{aligned}
\label{der:connection:curvature:bianchi}
\end{equation}

From \(P^2=P\), \(PdP+dPP=dP\) and the diagonal blocks of \(dP\) vanish. On each tangent input, \([P,dP]=(2P-I)dP\), and \(2P-I\) anticommutes with \(dP\).
\begin{equation}
d[P,dP]=2dP\wedge dP,\quad [P,dP]\wedge[P,dP]=-dP\wedge dP,\quad F=dP\wedge dP.
\label{der:connection:curvature:projector}
\end{equation}
The product of two off-diagonal matrices is block diagonal, proving \([F,P]=0\).

At the reference frame \(dP(v)=\begin{pmatrix}0&v^\dagger\\v&0\end{pmatrix}\); hence
\begin{equation}
F(v,w)=[dP(v),dP(w)]
=\begin{pmatrix}v^\dagger w-w^\dagger v&0\\0&vw^\dagger-wv^\dagger\end{pmatrix}.
\label{der:connection:curvature:blocks}
\end{equation}
Every value is skew-Hermitian and trace-free. Let \(u_1,u_2\) be standard complex tangent columns and \(E_{ij}^{(2)}\) local two-by-two matrix units. Values on \((u_j,iu_j)\) have lower blocks \(-2iE_{jj}^{(2)}\) and upper entry \(2i\). Values on \((u_1,u_2)\), \((u_1,iu_2)\) have lower blocks \(E_{12}^{(2)}-E_{21}^{(2)}\), \(-i(E_{12}^{(2)}+E_{21}^{(2)})\), with upper entry zero. These four real independent matrices exhaust the stabilizer.

The first diagonal lower block and the real off-diagonal lower block have commutator
\begin{equation}
[-2iE_{11}^{(2)},E_{12}^{(2)}-E_{21}^{(2)}]
=-2i(E_{12}^{(2)}+E_{21}^{(2)})\ne0.
\label{der:connection:curvature:nonabelian}
\end{equation}
This is noncommuting curvature on a declared parameter orbit, not an identification with a raw seam or finite address return.

%
\subsection{Yang--Mills action and its variational equation: derivations}
\label{app:connection:yangmills}
Vary \(A\) to \(A+\epsilon a\) with a skew-Hermitian one-form \(a\).
\begin{equation}
F_\epsilon=F+\epsilon(da+A\wedge a+a\wedge A)+\epsilon^2a\wedge a,\qquad
\left.\frac{dF_\epsilon}{d\epsilon}\right|_0=d_Aa.
\label{der:connection:ym:variation}
\end{equation}

The positive integrated inner product is symmetric, and the chosen support condition eliminates the boundary term. The first variation is
\begin{equation}
\left.\frac{d S_{\rm YM,tr}}{d\epsilon}\right|_0=
g_{\rm YM,tr}^{-2}(d_Aa,F)_{L^2}
=g_{\rm YM,tr}^{-2}(a,d_A^*F)_{L^2}.
\label{der:connection:ym:stationarity}
\end{equation}
Testing against all allowed variations proves necessity by positivity (locally by the fundamental lemma); substitution proves sufficiency.

The star acts on form indices and commutes with conjugation on fibres. Curvature covariance and cyclic trace give
\begin{equation}
-\operatorname{tr}(F'\wedge\star_{\rm tr}F')
=-\operatorname{tr}(G(F\wedge\star_{\rm tr}F)G^{-1})
=-\operatorname{tr}(F\wedge\star_{\rm tr}F).
\label{der:connection:ym:gauge}
\end{equation}

On positive oriented four-space the two eigenspaces of the degree-two star are orthogonal, giving
\begin{equation}
\begin{aligned}2g_{\rm YM,tr}^2S_{\rm YM,tr}
&=\|F_+^{\rm tr}\|_{L^2}^2+\|F_-^{\rm tr}\|_{L^2}^2,\\
\int-\operatorname{tr}(F\wedge F)
&=\|F_+^{\rm tr}\|_{L^2}^2-\|F_-^{\rm tr}\|_{L^2}^2 .
\end{aligned}
\label{der:connection:ym:duality}
\end{equation}
The absolute difference is bounded by the sum, with equality exactly when one nonnegative norm vanishes.

On two-forms in the positive four-dimensional convention the formal adjoint is \(d_A^*=-\star_{\rm tr}d_A\star_{\rm tr}\), by integration of the graded exterior product. With Bianchi and \(\star_{\rm tr}F=\pm F\),
\begin{equation}
d_A^*F=\mp\star_{\rm tr}d_AF=0.
\label{der:connection:ym:asd}
\end{equation}

%
\subsection{Finite and differential comparisons and the primitive source form: derivations}
\label{app:connection:comparison}
Parallel section transport solves \(\dot s=-A(\dot x)s\). Expand each of the four sides \(+i,+j,-i,-j\) from its actual initial point, with all displayed components and derivatives evaluated at \(x\).
\begin{equation}
\begin{aligned}
T_1&=I-\epsilon A_i+\tfrac{\epsilon^2}2(A_i^2-\partial_iA_i)+O(\epsilon^3),\\
T_2&=I-\epsilon A_j+\epsilon^2(\tfrac12 A_j^2-\partial_iA_j-\tfrac12\partial_jA_j)+O(\epsilon^3),\\
T_3&=I+\epsilon A_i+\epsilon^2(\tfrac12 A_i^2+\tfrac12\partial_iA_i+\partial_jA_i)+O(\epsilon^3),\\
T_4&=I+\epsilon A_j+\tfrac{\epsilon^2}2(A_j^2+\partial_jA_j)+O(\epsilon^3).
\end{aligned}
\label{der:connection:comparison:loop}
\end{equation}
For example the second side starts at \(x+\epsilon e_i\) and contributes the cross derivative \(-\epsilon^2\partial_iA_j\). Smoothness supplies the Taylor remainders.

In the ordered product \(T_4T_3T_2T_1\), the linear terms cancel, the derivative term is \(-\partial_i A_j+\partial_j A_i\), and the quadratic matrix term is \(-[A_i,A_j]\).
\begin{equation}
T_4T_3T_2T_1=I-\epsilon^2(\partial_iA_j-\partial_jA_i+[A_i,A_j])+O(\epsilon^3).
\label{der:connection:comparison:product}
\end{equation}

Expand the ordered antipodal differences bilinearly:
\(B_{ij}^{\rm lat}=\chi_+(e_{4+i}e_{4+j}-e_{4+i}e_{10+j}-e_{10+i}e_{4+j}+e_{10+i}e_{10+j})\).
The fixed table gives the 36 readings
\begin{equation}
B_+^{\rm lat}=\begin{pmatrix}
-2&2&0&4&0&2\\-2&-2&2&0&4&0\\0&-2&-2&2&0&4\\
-4&0&-2&-2&2&0\\0&-4&0&-2&-2&2\\-2&0&-4&0&-2&-2
\end{pmatrix}.
\label{der:connection:primitive:raw}
\end{equation}

The signed shift in this basis sends \(f_j^{\rm lat}\) to \(f_{j+1}^{\rm lat}\) for \(j<5\), and \(f_5^{\rm lat}\) to \(-f_0^{\rm lat}\). Comparison with that shift gives
\begin{equation}
-\tfrac12(B_+^{\rm lat}+(B_+^{\rm lat})^{\mathsf T})=2I_6,\qquad
\tfrac12(B_+^{\rm lat}-(B_+^{\rm lat})^{\mathsf T})=-4J+2(U_-^{-1}-U_-).
\label{der:connection:primitive:skew}
\end{equation}
Choose the divided coefficient metric \(I_6\). With \(\omega(v,w)=\langle Jv,w\rangle\) the alternating matrix is \(-J\), proving the stated form.

Use \(U_-^6=-I,\ U_-^8=-U_-^2,\ J=U_-^3\) and the diagonal projector.
\begin{equation}
J\alpha_{\rm tr}=U_-^2-U_-^4=I-(I+U_-^4+U_-^8)=I-3P_{\rm ax}^{\rm tr}.
\label{der:connection:primitive:diagonal}
\end{equation}
The rank-one complex projector and its rank-two complement give the spectrum and polynomial. Orthogonality and commutation with \(J,U_-\) give \(J^{\mathsf T}\alpha_{\rm tr}J=\alpha_{\rm tr}\) and clock invariance.

In a unitary diagonal frame the three coefficients of \(\alpha_{\rm tr}\) relative to the oriented plane forms are \(-2,1,1\). Their sum is zero, sum of squares six, pair sum \(-3\), triple product \(-2\). With complex orientation and \(\mathrm{vol}_{\rm tr}=\omega_{\rm tr}^3/6\), wedge expansion gives
\begin{equation}
\alpha_{\rm tr}\wedge\omega_{\rm tr}^2=0,\quad
\|\alpha_{\rm tr}\|^2=6,\quad
\alpha_{\rm tr}^2\wedge\omega_{\rm tr}=-6\mathrm{vol}_{\rm tr},\quad
\alpha_{\rm tr}^3=-12\mathrm{vol}_{\rm tr}.
\label{der:connection:primitive:exterior}
\end{equation}
In the original lattice order \(0,1,2,3,4,5\), the complex volume coefficient is \(-1\); using the complex order \(0,3,1,4,2,5\) yields the displayed signs.

The signed shift preserves the lattice and the basis pairs \(f_j^{\rm lat},Jf_j^{\rm lat}\), \(0\le j<3\), identify it with \(\mathbb Z^3+i\mathbb Z^3\). With the chosen principal polarization the quotient is the selected product of square elliptic curves. Use the classical Hodge description of this projective torus:
\begin{equation}
H^{p,q}(E_{\rm sq}^m)=\bigwedge^p H^{1,0}\otimes\bigwedge^q H^{0,1},
\qquad h^{p,p}=\binom mp^2.
\label{der:connection:torus:quotient}
\end{equation}

Pull back point divisors under the algebraic maps \(z\mapsto z_i,z_i+z_j,z_i+iz_j\) into \(E_{\rm sq}\). Subtract diagonal terms; the resulting constant representatives are
\begin{equation}
dx_i\wedge dy_i,\quad dx_i\wedge dy_j+dx_j\wedge dy_i,\quad
dx_i\wedge dx_j+dy_i\wedge dy_j\quad(i<j).
\label{der:connection:torus:divisors}
\end{equation}
Distinct coefficients give rank \(m+2\binom m2=m^2\), exhausting \((1,1)\). Every wedge of \(p\) holomorphic and \(p\) antiholomorphic generators rearranges up to sign into \(p\) factors of type \((1,1)\). Products of these rational divisor classes thus span the complex type space and, by rational linear algebra, its rational part. This proves only the declared special family.

The clock phases on the complexified six-carrier have exponents \(1,3,5,7,9,11\) modulo twelve. The \(J\) eigenvalue \(+i\) has list \(1,5,9\), the \(-i\) list \(3,7,11\); a dual convention interchanges signs. For two copies repeat both lists. Count increasing subsets of four indices; the type is the two list counts and fixedness is exponent sum zero modulo twelve.
\begin{equation}
\dim H^{2,2}=225,\quad\dim(H^{2,2})^{U_-}=75,\quad
\sum_{p+q=4,\ p\ne q}\dim(H^{p,q})^{U_-}=10.
\label{der:connection:torus:clocktype}
\end{equation}
The ten are five in each of \((4,0),(0,4)\). Thus fixedness is neither sufficient nor necessary for Hodge type.

%
\subsection{Conditional classical solutions on two declared geometric carriers: derivations}
\label{app:connection:solutions}
The block formula in Eq.~\ref{der:connection:curvature:blocks} obeys \(F(iv,iw)=F(v,w)\), giving type \((1,1)\). In the real orthonormal tangent frame \(u_1,iu_1,u_2,iu_2\),
\begin{equation}
\Lambda_{\omega_{\rm CP,tr}}F=F(u_1,iu_1)+F(u_2,iu_2)=4iP-2iQ.
\label{der:connection:solutions:cp2:type}
\end{equation}
Equivariance extends this calculation over the orbit. Both projectors are parallel by the defining connection.

On a positive K\"ahler surface the star exchanges the two oriented plane forms, fixes their sum \(\omega_{\rm CP,tr}\) and negates their difference and the two real mixed \((1,1)\) generators. Expanding in this basis gives, componentwise,
\begin{equation}
\star_{\rm tr}F=-F+(\Lambda_{\omega_{\rm CP,tr}}F)\omega_{\rm CP,tr}.
\label{der:connection:solutions:cp2:hodge}
\end{equation}

The K\"ahler form is closed and the contraction is parallel. Bianchi and the adjoint formula now yield
\begin{equation}
d_A\star_{\rm tr}F=-d_AF+
d_A(\Lambda_\omega F)\wedge\omega+(\Lambda_\omega F)d\omega=0,\qquad d_A^*F=0.
\label{der:connection:solutions:cp2:ym}
\end{equation}

The block formula gives line curvature \(PFP=2i\omega_{\rm CP,tr}P\) and complementary trace \(-2i\omega_{\rm CP,tr}\). Removing the trace produces a primitive \((1,1)\) form, hence
\begin{equation}
\widehat F_Q=QFQ+i\omega_{\rm CP,tr}Q,\quad
\star_{\rm tr}\widehat F_Q=-\widehat F_Q\ne0.
\label{der:connection:solutions:cp2:asd}
\end{equation}
Nonzero follows from the value on \((u_1,u_2)\). The complementary projective connection is locally trace-free; no global \(SU(2)\) lift is implied.

The six increasing orthonormal tangent pairs have squared trace norms \(8,8\) on the two complex planes and \(2,2,2,2\) on the mixed planes; hence \(\|F\|^2=24\). For the tautological line use the convention \(c_1=[iF_L/(2\pi)]\), and \(h_{\rm CP,tr}=c_1(L_{\rm CP,tr}^*)\) with \(\int h_{\rm CP,tr}^2=1\). Its curvature gives \([\omega_{\rm CP,tr}]=\pi h_{\rm CP,tr}\), so the volume is \(\pi^2/2\).
\begin{equation}
S_{\rm YM,tr}=\frac{24}{2g_{\rm YM,tr}^2}\frac{\pi^2}{2}
=\frac{6\pi^2}{g_{\rm YM,tr}^2}.
\label{der:connection:solutions:cp2:action}
\end{equation}

The constant primitive form in Eq.~\ref{der:connection:primitive:exterior} is integral in the lattice basis and of type \((1,1)\). Invoke the classical Appell--Humbert construction on the polarized torus, with constant Chern curvature \(-2\pi i\alpha_{\rm tr}\). The direct-sum and inverse tensor-square connections yield
\begin{equation}
F_{\rm tor,tr}=-2\pi i\operatorname{diag}(1,1,-2)\alpha_{\rm tr},\qquad
F_{\rm tor,tr}^{0,2}=0,\quad \Lambda_{\omega_{\rm tr}}F_{\rm tor,tr}=0.
\label{der:connection:solutions:torus:existence}
\end{equation}
The diagonal connection commutes with its curvature. The constant form is closed and coclosed for the flat positive metric, so the covariant codifferential vanishes. The bundle construction is an explicit choice.

For \(a=[\alpha_{\rm tr}]\) the Whitney product formula gives
\begin{equation}
c(\mathscr E_{\rm tr})=(1+a)^2(1-2a)=1-3a^2-2a^3,\quad
c_1=0,\ c_2=-3a^2,\ c_3=-2a^3.
\label{der:connection:solutions:torus:chern}
\end{equation}

The complex volume is one and \(\operatorname{tr}((H_{\rm tr}^{\rm diag})^2)=6\). Use Eq.~\ref{der:connection:primitive:exterior}:
\begin{equation}
\begin{aligned}
\int c_2\wedge\omega_{\rm tr}&=(-3)(-6)=18,\quad \int c_3=(-2)(-12)=24,\\
S_{\rm YM,tr}&=(2\pi)^2\,6\,6/(2g_{\rm YM,tr}^2)=72\pi^2/g_{\rm YM,tr}^2 .
\end{aligned}
\label{der:connection:solutions:torus:numbers}
\end{equation}

On each coordinate pair of complex planes the restriction of \(U_-^{-1}-U_-\) has two cross coefficients of unit magnitude and no individual plane coefficient. Wedge expansion in complex orientation gives
\begin{equation}
\alpha_{ij}\wedge\omega_{ij}=0,\quad
\|\alpha_{ij}\|^2=2,\quad\alpha_{ij}^2=-2\,\mathrm{vol}_{ij},
\quad\star_4\alpha_{ij}=-\alpha_{ij},\quad\int c_2|_{ij}=6.
\label{der:connection:solutions:torus:slices}
\end{equation}
The star follows from the positive surface identity, and each selected subtorus has unit lattice volume.

%
\subsection{Compatibility obstructions and exact scientific scope: derivations}
\label{app:connection:closure}
The source block is symmetric, its complex-linear part symmetric and commuting with \(J\). As \(J^{\mathsf T}=-J\), both displayed generators are skew-Hermitian and complex-linear; the trace subtraction uses real trace equal to twice complex trace. They and their commutators lie in the trace-free skew-Hermitian algebra.
\begin{equation}
\operatorname{Lie}_{\mathbb R}(X_{\rm tr},Y_{\rm tr})\subseteq\mathfrak{su}(N_-,J),\qquad
\dim_{\mathbb R}\mathfrak{su}(N_-,J)=3^2-1=8.
\label{der:connection:source:su3:upper}
\end{equation}

Let \(g=\gamma_\Lambda=\varphi^{1/32}\). The norm of \(\varphi\) from \(\mathbb Q(\varphi)\) to \(\mathbb Q\) is \(-1\), so it is not a square. Set \(t_k=\varphi^{1/2^k}\) and \(K_k=\mathbb Q(t_k)\). Each extension \(K_k/K_{k-1}\) is quadratic by induction: if \(t_k\) were a square, its relative norm \(-t_{k-1}\) would be a square in the preceding real field, impossible at the positive embedding. Thus
\begin{equation}
[\mathbb Q(g):\mathbb Q]=64,\qquad
\operatorname{minpoly}_{\mathbb Q}(g)=x^{64}-x^{32}-1.
\label{der:connection:source:su3:field}
\end{equation}
Coefficients lie in \(\mathbb Z[1/6,g,g^{-1}]\). Clear allowed denominators; a polynomial that vanishes at \(g\) is divisible by the monic minimal polynomial in the localized ring. Hence a nonzero valid specialization at a root modulo a prime not dividing six proves nonvanishing in characteristic zero.

Construct \(D\) from all 192 signed terms, or the exact weight identity in Eq.~\ref{der:connection:adjoint:r05}. Form \(X,Y\) in the six-coordinate lattice basis. Use the eight ordered words
\begin{equation}
\begin{gathered}
W_1=X,\ W_2=Y,\ W_3=[X,Y],\ W_4=[W_3,X],\ W_5=[W_3,Y],\\
W_6=[W_4,Y],\ W_7=[W_5,Y],\ W_8=[W_6,X].
\end{gathered}
\label{der:connection:source:su3:words}
\end{equation}
Vectorize each matrix row by row in that basis; form the 36-by-8 matrix of words. Select zero-based rows \(1,2,3,4,5,8,10,11\). At each specialization sum the original \(D\) terms with negative powers evaluated by multiplicative inverses, then apply the displayed block formulas and commutators using modular matrix arithmetic.

Exact modular elimination on those rows gives
\begin{equation}
\begin{array}{c|c|c|c}
p&g&g^{64}-g^{32}-1\bmod p&\det(\text{minor})\bmod p\\\hline
101&4&0&24\\131&10&0&68
\end{array}.
\label{der:connection:source:su3:minor}
\end{equation}
Either determinant proves real rank at least eight by the field argument. The analytic upper bound proves equality. The same substitutions give nonzero \((I-Z_-Z_-^{\mathsf T}/2)DZ_-\), verifying that the full response does not preserve \(N_-\).

On a connected component with the stated reference pair, simultaneous parallelism preserves their Lie closure by parallel transport. Parallelism of the two endomorphisms gives zero curvature commutators with each. The connection is complex-linear, so its curvature also commutes with \(J\), and hence with both Lie generators and their Lie algebra. A complex endomorphism commuting with all \(\mathfrak{su}(3)\) is scalar: the diagonal generators force a diagonal matrix and the off-diagonal generators force equal entries. A skew-Hermitian trace-free scalar is zero.
\begin{equation}
\nabla H_\alpha^{\rm tr}=\nabla C_{\rm tr}^{\Lambda}=0\quad\Longrightarrow\quad
\mathsf F_{\rm tr}=0.
\label{der:connection:source:su3:flat}
\end{equation}

Use the classical cohomology ring \(\mathbb Z[h_{\rm CP,tr}]/(h_{\rm CP,tr}^3)\) of the selected orbit, where \(h_{\rm CP,tr}=c_1(L_{\rm CP,tr}^*)\) and \(\int h_{\rm CP,tr}^2=1\). The Whitney product and trivial total bundle imply
\begin{equation}
c(L_{\rm CP,tr})=1-h_{\rm CP,tr},\qquad c(Q_{\rm CP,tr})=1+h_{\rm CP,tr}+h_{\rm CP,tr}^2.
\label{der:connection:ports:chern}
\end{equation}

If the complement split into lines with first classes \(a h_{\rm CP,tr},b h_{\rm CP,tr}\), comparison of the product coefficients gives
\begin{equation}
a+b=1,\quad ab=1,\quad (a-b)^2=-3.
\label{der:connection:ports:obstruction}
\end{equation}
This is impossible even over the reals. An unordered continuous pair has a two-sheeted ordering cover; simple connectedness of \(\mathbb{CP}^2\) makes it trivial, yielding the same contradiction. Moreover the first Chern class of the complement is not even, precluding a determinant-correcting square-root line for a global \(SU(2)\) lift.

In the specified independent complex coordinates set
\begin{equation}
M=\begin{pmatrix}a+c&b\\B&A-C\end{pmatrix},\qquad
M^\natural=\begin{pmatrix}A+C&b\\B&a-c\end{pmatrix},\qquad
\det M=q_{\rm tr}^{\rm pr}+\ell_{\rm tr}^{\rm pr},\
\det M^\natural=q_{\rm tr}^{\rm pr}-\ell_{\rm tr}^{\rm pr}.
\label{der:connection:projective:det}
\end{equation}
The superscript is an algebraic label, not an adjoint. Wherever both factors are nonzero on the intersection, both have rank one. Locally use \(M^\natural=u r^{\mathsf T}\), \(M=v t^{\mathsf T}\).

The matrix product and the projective representative obey
\begin{equation}
M^\natural M=(r^{\mathsf T}v)u t^{\mathsf T},\qquad
[u t^{\mathsf T}]=\operatorname{Seg}(\operatorname{im}M^\natural,\operatorname{row}M).
\label{der:connection:projective:extension}
\end{equation}
The latter map is regular locally wherever both factors are nonzero, using their nonzero columns and rows. At the explicit point \((0,1,0,0,0,0)\) in the stated coordinate order, both determinants vanish, \(M=\operatorname{diag}(0,1)\), \(M^\natural=\operatorname{diag}(1,0)\) are nonzero, but their product vanishes.

Use the invertible linear coordinates
\[
(x_1,x_2,x_3,x_4,x_5,x_6)=(a+c,A-C,a-c,A+C,b,B).
\]
The first and second pair products minus the third are respectively
\(q_{\rm tr}^{\rm pr}+\ell_{\rm tr}^{\rm pr}\) and
\(q_{\rm tr}^{\rm pr}-\ell_{\rm tr}^{\rm pr}\). Thus the intersection
is given by equality of all three products. The two Jacobian rows
in pair blocks are \((P,0,-R),(0,S,-R)\), where
\(P=(x_2,x_1), S=(x_4,x_3), R=(x_6,x_5)\).
They are dependent exactly when at most one block is nonzero.
The common product then vanishes, leaving precisely the six coordinate
vertices \(v_j\). On \(x_j=1\) eliminate its partner; the remaining
equation equates the other two pair products, an ordinary double point.
In these coordinates
\[
 M=\begin{pmatrix}x_1&x_5\\x_6&x_2\end{pmatrix},\qquad
 M^\natural=\begin{pmatrix}x_4&x_5\\x_6&x_3\end{pmatrix}.
\]
On the intersection the second factor displayed here vanishes only at
\(v_1,v_2\), and the first only at \(v_3,v_4\). At \(v_5\) both
are the upper off-diagonal matrix unit, at \(v_6\) both are the lower
one. Their squares vanish but their image and row lines give regular
Segre values by Eq.~\ref{der:connection:projective:extension}.

For each row below and each \(s=\pm1\), take the indicated homogeneous
coordinates, with parameter \(t\). Every pair product equals \(t^2\).
Multiplying the two displayed matrices gives the last column in
row-major order after division by \(t(1+t)\).
\begin{equation}
\begin{array}{c|c|c}
 j &(x_1,x_2,x_3,x_4,x_5,x_6)&(M^\natural M)/(t(1+t))\\ \hline
 1&(1,t^2,t,t,st,st)&(1,st,s,t)\\
 2&(t^2,1,t,t,st,st)&(t,s,st,1)\\
 3&(t,t,1,t^2,st,st)&(t,st,s,1)\\
 4&(t,t,t^2,1,st,st)&(1,s,st,t)
\end{array}
\label{der:connection:projective:arcs}
\end{equation}
In each row the quotient has a constant unit entry. For punctured
\(0<|t|<1\) it represents the original projective map. Setting \(t=0\)
therefore gives its limit. Switching \(s\) reverses one nonzero entry
while fixing another, so the limits are projectively distinct.
Continuity at the common endpoint would give a unique limit.
This proves the claimed exact exceptional set on the original variety.

\paragraph{Local representatives at the two removable nodes.}
Write \(c_i\) for column \(i\) of \(M^\natural\), and \(r_j\) for row
\(j\) of \(M\). On the open set where both are nonzero, \(c_i r_j\)
has a nonzero entry. Its entries are quadratic in homogeneous coordinates.
On overlaps a change of column multiplies the column by a nonzero
scalar and a change of row multiplies the row by another, since both
matrices have rank one. Their outer products thus give the same
projective point. At \(v_5\), column two and row one give
\((1,0)^T(0,1)=E_{12}\). At \(v_6\), column one and row two give
\((0,1)^T(1,0)=E_{21}\). These representatives remain nonzero in
neighbourhoods of the corresponding vertices.

\clearpage%
\section{Cellular derivations}
%
\subsection{Exact cellular incidence and address-complex calculations}
\label{app:cells:batch1}
\subsubsection{A planar realization of the selected hexagonal model}
\label{der:cells:hex}
For a centre \(q=(a,b)\), take the coordinate pair \((2a+b,3b)\) and add successively the six corner offsets
\begin{equation}
(1,1),(0,2),(-1,1),(-1,-1),(0,-2),(1,-1).
\label{eq:cells:cornerlist}
\end{equation}
These are integer coordinates for incidence; no physical norm is assigned. The six offsets are distinct. For the neighbour \((a+1,b)\), the two common corners are exactly \((2a+b+1,3b\pm1)\). For \((a,b+1)\) and \((a-1,b+1)\) the common corner pairs are respectively the two upper-right and upper-left corners; the opposite directions give the opposite sides. Conversely, equating two pairs of consecutive corner offsets from distinct centres requires their centre difference to be one of these six translations. The consecutive cyclic order of either polygon traverses a common side in opposite directions. Hence the incidence conditions of Definition~\ref{def:cells:hex} hold in this realization. A selected cell is not a three-corner simplex. The realization is a combinatorial model of the specified six-neighbour selection, not a derivation of that selection from a product identity.

\subsubsection{Ordered source welds and the role-loss witness}
\label{der:cells:welds}
Use \(e_{16}^2=e_0\). For each parity \(p\in\{0,1\}\), restrict to the six addresses \(p+2j\). Reading the ordered table at steps \(0,\pm2,\pm4,6\) gives the following complete rows for this restriction (all subscripts are taken modulo 12):
\begin{center}\begin{tabular}{c|rrrr}
parity & self & step \(\pm2\) & step \(\pm4\) & step 6\\\hline
0 & \(-e_0\)&\(e_{16}\)&\(e_0\)&\(0_V\)\\
1 & \(-e_0\)&\(e_0\)&\(e_{16}\)&\(0_V\)
\end{tabular}\end{center}
The row repeats under the even clock shift, so it supplies every phase and both ordered directions in Eq.~\ref{eq:cells:welds}. In either parity the first two weld values multiply to \(e_0\) (use the anchor square in the even case). Subtracting the third gives the claimed defect. The two triple readings and their sign reversal follow from \hyperref[prop:connection:seamboundary]{the ordered seam identity}; they are not reinterpreted as face boundaries. At \(r=2\), for example, \((e_4e_6)e_8=e_8\) and \(e_4(e_6e_8)=e_4\). Their difference reverses under exchange of \(e_4,e_8\), while the unordered three pair values are unchanged. The oriented record therefore cannot be reconstructed from that unordered multiset.

For each residue there are two radial occurrences and one outer-pair occurrence. Every distance-two edge occurs twice (once from each endpoint as marked source), and every distance-four outer-pair edge occurs exactly once: its midpoint \(r\) on the two-step arc is unique. Thus 36 occurrences represent 24 unordered edges. In the full table, each of the four distinct admitted distances contributes twelve unordered edges, while distances 5 and 6 give zero in both orders. For the weighted graph, each edge with exponent \(m\) contributes its four terms
\[(m,a,a,+1),\quad(m,b,b,+1),\quad(m,a,b,-1),\quad(m,b,a,-1).\] Keeping the whole four-window support therefore retains 192 terms. A cancellation in a raw parity sum is not cancellation of the weighted odd graph.

\subsubsection{Ring counts and side double counting}
\label{der:cells:census}
The axial ball is \(\{|a|,|b|,|a+b|\le n\}\). A ring has six sides each with \(n\) steps: in the sector between adjacent directions \(u,v\in\mathcal D_{\rm hex}\), its sites are \((n-j)u+jv\), \(0\le j\le n\). Adjacent sectors duplicate only endpoints. Thus \(6(n+1)-6=6n\). Each corner has one inward neighbour and an interior side site has two, obtained by subtracting \(u\) or \(v\) when its coefficient is positive. The same-ring neighbours form a single cycle (two per site). Hence incoming joins number \(6+2(6n-6)=12n-6\), and same-ring joins number \(6n\). Summing over rings yields
\begin{align}
 M_n^{\rm hex}&=1+6\sum_{k=1}^n k=1+3n(n+1),\\
 J_n^{\rm hex}&=\sum_{k=1}^n(18k-6)=9n^2+3n.
\end{align}
Every join identifies one full side of two hexagons. Total per-cell side incidences equal \(6M_n^{\rm hex}\); subtraction of twice the join count yields \(B_n^{\rm hex}=12n+6\). The distinct side count is \(6M_n^{\rm hex}-J_n^{\rm hex}=9n^2+15n+6\).
The axial ball forms a disk: start with the central polygon and attach each ring cyclically, starting at a corner. Each next hexagon shares one or two consecutive inward sides and the preceding ring-side where present. The final hexagon also shares the closing ring-side. The shared sides form a connected proper boundary arc (at most four consecutive sides); attaching a disk along such an arc preserves disk topology. There is no additional corner-only identification outside these shared arcs, as can be checked by the six explicit corner offsets in Eq.~\ref{eq:cells:cornerlist}. By induction the Euler characteristic remains one. The number of vertices is thus \(1+(9n^2+15n+6)-(1+3n(n+1))=6(n+1)^2\). At \(n=1\) this gives \((24,30,7)\), with 18 exposed sides, whereas the centre graph has \((7,12)\).

\subsubsection{Distinct sites and shortest paths}
\label{der:cells:paths}
A shortest path to the sector site \((n-j)u+jv\) uses precisely \(n-j\) steps of \(u\) and \(j\) of \(v\). Indeed, the linear functional defining the outward side of the radius-\(n\) ball is one on these two directions and at most zero on the other four; attaining value \(n\) in \(n\) steps requires every step to be one of these two. Their multiplicities are fixed by the target. Every ordering is a distinct path. There are \(\binom nj\) such orderings, and the two predecessor classes give Pascal's identity. Each sector contributes \(2^n\); the six corner paths were counted twice. Subtracting the six duplicate paths proves Eq.~\ref{eq:cells:paths}. The recursion is on a specified shortest-path graph, not on arbitrary walks with returns or on the raw event writer.

\subsubsection{Witnessed triple versus declared face}
\label{der:cells:facegate}
The phase \(r\) determines the ordered boundary in Eq.~\ref{eq:cells:face}; its edge coefficients are \(+1,+1,-1\). Reversing the order of a marked edge changes the corresponding oriented chain sign, irrespective of whether its two raw products are equal. This is why the raw product labels and the chain orientation must be stored separately. The complete unordered support of the declared faces is the set
\begin{equation}
\left\{\{[r-2]_{12},r,[r+2]_{12}\}:0\le r<12\right\}.
\label{eq:cells:faceset}
\end{equation}
Each has a unique distance-four edge, so no two of these triangles coincide. A triple with any odd separation, such as \(\{0,1,2\}\), is absent even though all its edges are admitted. The face-set criterion therefore rejects its substitution for any of the twelve triples without changing the face count. The identity \(\partial_1\partial_2=0\) belongs to an explicitly declared incidence complex (the connection section), and does not prove that an address triple is a physical face. The data retain the ordered triple and all marks; the passage to an ordinary chain is a separate chosen representation.

\subsubsection{Integral seam homology and exact Flag computation}
\label{der:cells:flag}
For the full graph and the twelve-face filling use the chain ranks established in \hyperref[prop:connection:graph]{the connection section}. The even graph has two components, since all even edges preserve parity and the two-step edges connect each sextet. A spanning tree of each component gives rank \(10\) for its first boundary. Each seam face has one distance-four edge used by no other seam face. The corresponding twelve rows of its second boundary form a signed permutation matrix. Its rank is therefore 12 over any field and the columns are independent over the integers. With no degree-three chains, the kernel of the second boundary is zero in both seam fillings, so \(H_2=0\) integrally. The stated even graph and even filling Betti triples follow from these ranks.

For the optional Flag complex use lexicographically ordered subsets of \(\{0,\ldots,11\}\). Retain a subset \(S\) if each distinct pair in it has circular distance at most four. The sets of cardinalities \(1,2,3,4,5,6\) have respective counts \(12,48,76,48,12,0\); larger sets cannot occur. This rule specifies every added face without any geometric selection. In the increasing order on each retained subset, define the boundary column by
\begin{equation}
 B_k[:,S]=\sum_{j=0}^k(-1)^j\,\mathbf 1_{S\setminus\{s_j\}} .
\label{eq:cells:flagmatrix}
\end{equation}
Here the unit column is indexed by the lower simplex, not an algebra element. Deleting two distinct vertices in the two orders cancels the signs, so consecutive boundary matrices multiply to zero. For completeness, the following finite exact elimination specifies the rank calculation without a numerical tolerance. On each integer matrix, search the remaining submatrix in row-major order for an entry \(\pm1\); swap it to the leading position, multiply its row by its sign, subtract the appropriate multiple of this row from every other row, and subtract multiples of its column to clear the rest of that row. Repeat on the remaining block. If no unit pivot exists, test that the remaining block is identically zero. Applied to the incidence matrices above, the unit-pivot counts are \(11,37,36,12\), with zero remaining blocks. Thus all nonzero Smith invariant factors are one. The degree-two kernel has rank \(76-37=39\), and the degree-three image rank is 36. The absence of nonunit invariant factors of \(B_3\) makes \(C_2/\operatorname{im}B_3\) torsion-free; its subgroup \(H_2\) is torsion-free as well. Hence the rank difference three gives Eq.~\ref{eq:cells:h2} over \(\mathbb Z\).

Three cycle witnesses can be constructed explicitly. Pair the diagonal address sets \(\{a,a+4,a+8\}\) and \(\{b,b+4,b+8\}\), for \((a,b)=(0,1),(0,2),(0,3)\). Each vertex of the first set has exactly one nonadjacent vertex of the second, giving three disjoint missing pairs \((x_i,y_i)\). Form the oriented chain consisting of all eight triangles that select one vertex from each pair, with coefficient \((-1)^{\epsilon_1+\epsilon_2+\epsilon_3}\) in the order of the pairs, where \(\epsilon_i=0\) selects \(x_i\), otherwise \(y_i\). Reordering a triangle to increasing order multiplies its coefficient by the permutation sign. The boundary cancels pairwise, so each chain is a cycle. Append these three columns in the stated order to \(B_3\); exact rational elimination gives successive ranks \(37,38,39\), against original rank 36. The classes are therefore independent over \(\mathbb Q\); no assertion that these particular representatives form a primitive integral basis is needed. Neither their existence nor their rank selects a geometric or physical correspondence for the four diagonal groups.

\paragraph{The three-role weighted form.}\phantomsection\label{der:cells:weld-form}
For one marked adjacency triple let its three real readings be
\(x_0,x_1,x_2\), with source conductances \(w_1,w_2,w_3>0\) on the
pairs \(01,02,12\). The weighted coefficient loss is the sum of
\(w_i\) times the corresponding squared difference. The uniform
direction has zero loss. In its orthogonal complement use unit vectors
\(u=(2,-1,-1)^T/\sqrt6\) and \(v=(0,1,-1)^T/\sqrt2\).
For \(x=su+tv\), the three differences are
\(\sqrt{3/2}s-t/\sqrt2,\sqrt{3/2}s+t/\sqrt2,\sqrt2 t\).
Squaring and summing gives matrix entries
\[
 G_{11}=3(w_1+w_2)/2,\quad
 G_{12}=G_{21}=\sqrt3(w_2-w_1)/2,\quad
 G_{22}=(w_1+w_2)/2+2w_3 .
\]
In particular changing only \(w_3\) changes the relative-mode loss.
Alternatively hold \(x_1,x_2\) fixed and minimize over \(x_0\).
The derivative is \(2(w_1+w_2)x_0-2(w_1x_1+w_2x_2)\), with
positive second derivative. At the minimizing weighted average the
remaining loss is
\((w_3+w_1w_2/(w_1+w_2))(x_1-x_2)^2\).
This reduction uses exactly the three marked adjacencies. The other
edges in the complete weighted address response are retained whenever
the full response is used.

%
\subsection{Metric and transport derivations on separately declared carriers}
\label{app:cells:metric}
\subsubsection{Marked arm-root chart}
\label{der:cells:rootplane}
For \(u=e_1-e_2\), \(v=e_1-e_3\), the Euclidean arm coefficient pairing (the negative of the polarized signed scalar square on the arms) gives \(u\cdot u=v\cdot v=2\), \(u\cdot v=1\). Thus \(\|au+bv\|^2=2a^2+2ab+2b^2\), a positive form with Gram determinant 3. The map is injective and its image is the plane of zero collective arm sum. The six axial steps map in order to \(u,v,v-u,-u,-v,u-v\), distinct with squared norm 2. The cyclic permutation sends \(e_1\to e_2\to e_3\to e_1\), so \(Pu=e_2-e_3=v-u\), \(Pv=e_2-e_1=-u\), and \(P(v-u)=-v\). The raw extension is an automorphism by Proposition~\ref{prop:connection:armgroup}; it fixes the anchor and the rim and preserves this marked plane. This is the proof of Eq.~\ref{eq:cells:rootplane}, conditional on the lattice model, not a derivation of its incidence.

\subsubsection{Aggregation does not recover the selected links}
\label{der:cells:incidence}
For this proof only write \(z_r=e_{4+r}\), \(h_i(x)=\chi_+(e_i x_F)\), \(f_r(x)=\chi_+(z_r x_R)\), with \(x_F,x_R\) denoting the marked arm and rim components of the retained coefficient record. They are ordinary coefficient readings, not spacetime projections. The mixed left compositions on the full algebra are \(L_{e_i}L_{z_r}=e_i\otimes f_r\) and \(L_{z_r}L_{e_i}=z_r\otimes h_i\): a rim input to the former produces a central element and then its positive character times \(e_i\); arm and anchor inputs vanish. The other composition has the exchanged roles. Their own squares vanish, while \(f_r(z_r)=h_i(e_i)=-1\). Consequently the square of their sum is
\[
 P_{ir}=-e_i\otimes h_i-z_r\otimes f_r.
\]
It is an idempotent of rank two on its two distinct marked outputs. Choosing one \(i_r\) for each address and summing gives \(-\sum_i n_i e_i\otimes h_i-\sum_r z_r\otimes f_r\) where \(n_i\) counts appearances of arm \(i\). The ordered arm matrix of the \(h_i\) is
\(\left(\begin{smallmatrix}-1&1&-1\\-1&-1&1\\1&-1&-1\end{smallmatrix}\right)\), of determinant \(-4\). The rim character matrix of the \(f_r\) is circulant with first-row polynomial
\[
 f(X)=-1+X+X^2+X^3+X^4+X^8-X^9+X^{10}-X^{11}.
\]
For the cyclotomic factors of \(X^{12}-1\) in divisor order \(1,2,3,4,6,12\), its resultants are
\[ -3,\ -3,\ 12,\ 1,\ 12,\ 100,\]
obtained by polynomial remainder and resultant multiplication. Their product is \(129600\ne0\). Hence the sum has rank 15 for positive counts and annihilates the two anchor coordinates. For an input \(ae_0+be_{16}+x_F+x_R\), the two additional raw reads \([e_1](e_1 x)=a+b\) and \([e_0]((e_0-e_{16})x)=a-b\) recover the missing two coordinates, independent of the assignment. This follows from the unit and \(e_{16}^2=e_0\) and the identity anchor action on arms and rim. Swapping two different arm labels at two addresses preserves all 17 aggregate outputs but changes the ordered links.

The balanced counts give \(\binom{12}{4}\binom84=34650\) choices. The separate positive character matrix is invariant under rim cyclic translation, and the arm matrix under the cyclic arm permutation. Thus conjugation by the product of those marked permutations maps \(P_{ir}\) to \(P_{1+(i\bmod3),[r+1]_{12}}\), regardless of whether the full one-tick raw product is invariant. The one-link-per-address labelled set is invariant precisely if \(i_{r+1}=1+(i_r\bmod3)\). It has exactly the three choices of the initial label, and every solution is balanced because 12 is divisible by 3. State recovery, labelled incidence, and occurrence are three different questions. The port-sum proof does not select any of the three assignments or identify a rim address with a spatial cell.

\subsubsection{A continuous family of consistent edge lengths}
\label{der:cells:metricfamily}
In the source exponent formula of Section~\ref{sec:cells:localmetric}, the finite ranges for \(d=2,4\) are respectively \([-54,-36]\), \([-116,-102]\). Each selected face uses two distance-two sides and one distance-four side. The former lengths lie in \([\sqrt\alpha\,\gamma_\Lambda^{18},\sqrt\alpha\,\gamma_\Lambda^{27}]\), the latter in \([\gamma_\Lambda^{51},\gamma_\Lambda^{58}]\), with \(\alpha=\alpha_{\rm hex}\). From \(\varphi^3=2\varphi+1>4\) and \(\varphi^5=5\varphi+3<16\) one has \(\gamma_\Lambda^{24}>\sqrt2\) and \(\gamma_\Lambda^{40}<2\). For all \(1\le\alpha\le2\), the long side is strictly larger than either short side and strictly less than twice the lower bound for the short sides. Therefore all three triangle inequalities hold strictly. A common edge is a single unordered source edge with one exponent, so its length is independent of which incident face uses it. The usual side isometry glues the declared faces. The marked distance-four edges are unchanged while every distance-two squared length varies with \(\alpha\); different choices cannot be a uniform rescaling of these marked lengths.

For contrast, the isolated local network uses conductances \(w_{2,r-2}/2,w_{2,r}/2,w_{4,r-2}\) at face \(r\), where \(w_{d,s}=m_{d,s}^{\rm edge}\) locally. The shared distance-two conductance is split equally because that edge occurs in two faces; each distance-four edge occurs once. This recomposes the even part of \(D\), not the whole operator. For the common edge \(\{0,2\}\) in faces \(r=0,2\), the direct conductance is \(\gamma_\Lambda^{-54}/2\) in both. The alternative series paths have conductances \((\gamma_\Lambda^{-46}/2,\gamma_\Lambda^{-108})\) and \((\gamma_\Lambda^{-50}/2,\gamma_\Lambda^{-116})\), respectively. The effective conductance of the alternative series path is \(h(y,z)=yz/(y+z)\), strictly increasing in either positive argument. Parallel addition with the common direct conductance and inversion gives strictly smaller resistance in face 0 than face 2. Thus that isolated-resistance-as-squared-length prescription fails. It does not prohibit Eq.~\ref{eq:cells:metricfamily}. The full weighted graph, with positive odd edges and connected support, retains its independent rank-eleven response and the alternating coefficient direction is not a kernel of the full response.

\subsubsection{Two marked paths and their finite closure conditions}
\label{der:cells:diamond}
For any ordered path of two forward edges with tail-frame displacements \(a,b\) and linear transports \(A,B\), the net transport is \(BA\) and its development in the initial frame is \(a+A^{-1}b\). This is the definition of the two-step development, equivalently the semidirect composition with inverse linear parts in the initial frame. Applied to the two paths of Section~\ref{sec:cells:metrictransport}, it gives Eq.~\ref{eq:cells:diamond}. Under a marked frame change \(F_q\), transport becomes \(F_s\mathsf T_{sr}F_r^{-1}\) and a tail-frame displacement becomes \(F_r a\). Intermediate factors cancel, so the development changes by \(F_O\) and the relative return by conjugation with \(F_O\). In particular their zero and identity predicates are invariant under a simultaneous consistent change of frame.

The maps \(I,P\) are raw automorphisms and preserve the signed form on the four-carrier. With four identity maps both paths transport by \(I\) and develop to \(u+v\). With maps \((P,I,I,P)\) their linear transports are both \(P\). Their difference is \(P^{-1}v-v=u-2v=-e_1-e_2+2e_3\), nonzero. With \((I,P,I,I)\), the first transport is \(P\), the second \(I\), while the developments still agree since the first edges are identities. These are exact two-path controls. The full reversed affine edge, if declared, must carry displacement \(-\mathsf T_{sr}a\) in its new tail frame; one must not substitute the untransported negative in a general connection. No global integrability, zero torsion, or torsion tensor follows from testing one diamond.

\subsubsection{Source loop characters and boundary incidence}
\label{der:cells:loopreturns}
In the canonical orientation \(r\to[r+d]_{12}\), \(1\le d\le4\), the raw central label is positive and its negative-character sign is
\[
 \chi_-(z_{r,[r+d]_{12}})=(-1)^{r+\mathbf 1_{\{2,3\}}(d)},\qquad \chi_+(z_{r,[r+d]_{12}})=1.
\]
These are the four signed-window entries of the ordered table: for even \(r\) the labels are
\[(e_0,e_{16},e_{16},e_0),\]
and for odd \(r\) they are exchanged. Reversal changes sign in windows 1 and 3, and leaves the product unchanged in 2 and 4. All central labels have character magnitude one; forbidden windows 5 and 6 have zero product and are not transports. Multiplication of the two raw reverse readings in a character therefore gives Eq.~\ref{eq:cells:reverse}. The declared inverse-on-reversal convention is separate from that original ordered record.

For the source face of phase \(r\), two labels are distance two with starting addresses of parity \(r\), and the remaining label is distance four of the same parity. Their three negative-character exponents sum to \(3r+2\), so the return is \((-1)^r\). A cap cycle of one diagonal group \(k\) has three distance-four edges, yielding \((-1)^k\). Adjacent source faces share one distance-two edge; multiplying all six character returns in a parity component cancels these edges because each sign squares to one. Only the two cap boundary cycles remain, giving the product identity. For any tetrahedron, every edge occurs in precisely two triangular faces, giving the same multiplicative cancellation.

In the full declared clique complex the one-tick address shift permutes the 76 triangles and separately permutes the 12 source and 64 added triangles. Under this shift every canonical negative-character sign reverses, including across the address wrap, so the triple product reverses. The positive-character return stays one. The shift is therefore a bijection between the positive and negative return classes in each face set. This proves counts \(6/6\), \(32/32\), \(38/38\) without choosing any new physical face. The negative return on an attached triangle is not a smooth tangent holonomy derived from a physical metric.

\subsubsection{Boundary-angle identity on the selected annuli}
\label{der:cells:boundaryturn}
In one parity component write the six indices as consecutive cyclic indices modulo six. Its graph is the octahedron skeleton (all distinct pairs except opposite pairs). Its eight triangular cliques consist of the six consecutive triples and the two alternating triples, which are disjoint caps. The filled consecutive triples are the sphere with the two open caps omitted, hence an annulus. This also follows by alternating the face orientations around the six-cycle: each shared distance-two side occurs twice with opposite induced signs, whereas the six distance-four sides form the two three-edge boundary cycles. Each of its six vertices is on exactly one boundary cycle and belongs to three triangles. In the intrinsic Euclidean metrics of Eq.~\ref{eq:cells:metricfamily}, each face angle sum is \(\pi\), so
\[
 \sum_{a\equiv p(2)}\left(\pi-\sum_{f\ni a}\theta_{f,a}^{\rm hex}\right)
 =6\pi-6\pi=0.
\]
There are no interior vertices. This is the discrete Gauss--Bonnet boundary sum \(2\pi\chi=0\) for the selected annulus, with the orientation-induced boundary turn convention. For the numerical plot, each angle at vertex \(a\) of a face \((a,b,c)\) is evaluated by \(\cos\theta_{f,a}=(\ell_{ab}^2+\ell_{ac}^2-\ell_{bc}^2)/(2\ell_{ab}\ell_{ac})\). The plot uses the exact specified weights, evaluated numerically in degrees; it is not the proof of the angle sum. Changing the length prescription changes these angles without changing the abstract incidence. No physical Riemann curvature can be inferred from this angle census.

\subsubsection{A metric raw-automorphism connection with failed Riemann symmetries}
\label{der:cells:curvaturecounter}
Use the chosen affine chart and constant metric \(g=\operatorname{diag}(1,-1,-1,-1)\). Put \(P=P_{\rm arm}^{\rm tr}\) extended by the identity on the anchor. Its difference \(A_{\rm hex}^{\rm rot}=P-P^{-1}\) is skew on the arms and kills the collective arm. Exponentiation acts by rotations fixing that collective arm, hence belongs to the fixed-anchor, fixed-rim raw automorphism group of Proposition~\ref{prop:connection:armgroup}. In the four-carrier \(A^{\mathsf T}g+gA=0\), so the form \(\mathsf A=x^1 A\,dx^2\) is metric. Its exterior derivative is \(A\,dx^1\wedge dx^2\); the wedge-square vanishes because there is only one one-form direction. Thus \(\mathcal R(e_1,e_2)=A\), all independent other basis-pair values vanish. The first and last pair skew symmetries follow respectively from the wedge and the metric skewness. Since \(A e_3=e_1-e_2\), the cyclic vector is nonzero, and with the stated tensor ordering the two entries of Eq.~\ref{eq:cells:curvaturecounter} are \(-1,0\). This rules out the algebraic Riemann symmetries for this particular connection. The coframe \(\theta_{\rm hex}=\sum_{i=0}^3 b_i dx^i\) is fixed, where \(b_0=e_{16}\), \(b_i=e_i\) for \(i>0\). Define its torsion form \(\mathcal T_{\rm hex}=d\theta_{\rm hex}+\mathsf A\wedge\theta_{\rm hex}\). It has \(\mathcal T_{\rm hex}(\partial_2,\partial_3)=x^1(e_1-e_2)\). Direct expansion using the exterior derivative and associative operator composition gives
\[
 d\mathcal T_{\rm hex}+\mathsf A\wedge\mathcal T_{\rm hex}
 =(d\mathsf A+\mathsf A\wedge\mathsf A)\wedge\theta_{\rm hex}.
\]
The cancelling terms are \(-\mathsf A\wedge d\theta_{\rm hex}\) from differentiating \(\mathsf A\wedge\theta_{\rm hex}\), and \(+\mathsf A\wedge d\theta_{\rm hex}\). This is Cartan's first Bianchi identity with torsion on the declared smooth chart; when torsion vanishes identically it requires the usual cyclic zero. Vanishing at only one point does not imply that conclusion. The chart is an explicitly selected comparison, not a derived continuum of the cells.

\subsubsection{Two-block response jet: exact constant-metric obstruction}
\label{der:cells:jet}
At phase \(r\) form the induced parity component with coordinates \(X_j,Y_j\) in Proposition~\ref{prop:cells:jet}. The other parity and the odd windows are retained separately; the induced component is not asserted invariant for the full response. The positive weights in the cross block \(K\) lie on its diagonal and the cyclic neighbouring entries. Its determinant is the sum of two positive triple products, since the three-cycle is even. The within-block matrix \(B\) is a positive degree diagonal from cross weights plus a nonnegative weighted three-vertex Laplacian, so it is positive definite. Thus \(H_0=B^{-1}K^{\mathsf T}\) is invertible. The complete component Laplacian has row sums zero, so \(A\mathbf1=K\mathbf1\), \(B\mathbf1=K^{\mathsf T}\mathbf1\), \(H_0\mathbf1=\mathbf1\).

For the selected dimensionless flow \(x'=-Ax+Ky,\ y'=K^{\mathsf T}x-By\) with graph initial data \(y(0)=H_0x(0)\), its evolved graph is \(y=H(t)x\) locally near zero: the upper block of the evolved graph has initial identity and is invertible near zero by continuity. Differentiating the graph relation gives
\[
 H'=K^{\mathsf T}-BH+HA-HKH.
\]
The uniform stacked vector is fixed by the full selected component flow, hence \(H(t)\mathbf1=\mathbf1\). Let \(Z=A-KH_0\) and \(T_i=H^{(i)}(0)\). Evaluating the equation and its first two derivatives gives
\begin{align*}
 T_1&=H_0Z,\\
 T_2&=T_1Z-(B+H_0K)T_1,\\
 T_3&=T_2Z-(B+H_0K)T_2-2T_1KT_1,\\
 C_0&=T_2H_0^{-1},\qquad
 C_1=(T_3-C_0T_1)H_0^{-1}.
\end{align*}
Both jets kill \(\mathbf1\), since all positive derivatives of \(H(t)\mathbf1\) vanish and \(H(t)^{-1}\mathbf1=\mathbf1\). The graph is only an initial-data subspace; it does not discard the complementary states of the retained model.

For an exact nonzero-minor certificate use \(g=\gamma_\Lambda\) as a local scalar in the coefficient field. Its polynomial \(g^{64}-g^{32}-1\) is irreducible: \(\varphi\) has norm \(-1\) in \(\mathbb Q(\sqrt5)\), hence is not a square there. Successively adjoining its positive square roots five times gives quadratic extensions, since each new root has relative norm equal to the negative of the preceding positive root and so cannot be a square in its real field. The final degree over \(\mathbb Q\) is 64. A nonzero specialization modulo a prime at a nonzero root of this monic polynomial, with nonzero denominators, thus certifies nonzero in the original field. The Laurent powers are evaluated directly from \(q_{d,r}^{\rm hex}\) before any block operations. To specify the calculation completely, reduce the block entries modulo the prime, replace each inverse by its adjugate times the inverse determinant, and calculate the displayed recurrence. The minor is the determinant of the first two columns of \(C_0\) followed by the first column of \(C_1\). The residue certificates are:
\begin{center}\small
\begin{tabular}{rrrrrr}\toprule
Phase & Prime & Root & \(\det B\) & \(\det H_0\) & Minor\\\midrule
0&101&4&15&68&98\\1&101&4&32&68&63\\2&131&10&111&117&126\\3&131&10&32&117&30\\4&101&4&15&68&13\\5&101&4&32&68&30\\6&101&4&69&6&67\\7&101&4&26&6&7\\8&101&4&15&68&91\\9&101&4&32&68&8\\10&101&4&69&6&34\\11&101&4&26&6&94\\\bottomrule
\end{tabular}
\end{center}
All listed roots satisfy the polynomial; all listed denominators and minors are nonzero. Hence the joint column space of \(C_0,C_1\) is three-dimensional and their common left kernel is zero. If a constant nonsingular symmetric matrix \(G\) symmetrized both jets, then \(C_i^{\mathsf T}G=GC_i\) would imply \(C_i^{\mathsf T}G\mathbf1=0\) for both \(i\). The common left kernel would force \(G\mathbf1=0\), contradicting nonsingularity. This is a no-go for the specified constant-metric jet only. A vanishing minor in a single specialization is not a proof of a zero in the source field. A variable metric, different graph, different coframe or different connection is not excluded by this argument.

\subsubsection{Auxiliary address metrics and character loops}
\begin{proposition}[A nonunique intrinsic metric on the declared seam faces]
\label{prop:cells:metricfamily}
On the even-only address seam complex of Section~\ref{sec:cells:flag}, let \(1\leq\alpha_{\rm hex}\leq2\), and assign globally consistent squared lengths
\begin{equation}
 (\ell_{d,r}^{\rm hex})^2=
 \begin{cases}\alpha_{\rm hex}/m_{2,r}^{\rm edge},&d=2,\\1/m_{4,r}^{\rm edge},&d=4.\end{cases}
 \label{eq:cells:metricfamily}
\end{equation}
Every declared triangle has strictly positive area and shares exactly the same edge length with its neighbouring triangle. All these choices therefore yield intrinsic piecewise Euclidean metrics. Distinct \(\alpha_{\rm hex}\) are not overall rescalings of the marked edge data. This family extends the two endpoint constructions; it is not a metric on the native hexagonal faces.
\end{proposition}
\noindent Proof: \hyperref[der:cells:metricfamily]{Appendix~\ref*{der:cells:metricfamily}}. The isolated-triangle resistance prescription, by contrast, gives unequal squared distances for the common edge \(\{0,2\}\). Its rejection does not reject the family in Eq.~\ref{eq:cells:metricfamily}. The full-network resistance Gram rank eleven concerns another distance function, not eleven spatial dimensions. The odd edges remain in the full weighted operator, though absent from the selected even face filling.

Use the typed transport of Definition~\ref{def:connection:transport}: an edge map \(\mathsf T_{sr}\) sends the declared fibre at \(r\) to that at \(s\), with inverse on reversal. In the selected centre model the fibres are marked copies of the coefficient carrier (or its stated subspace). These are choices, not a derivation from clock translation \(U\), which fixes the arms. No measured length, affine parameter, or physical metric has been selected.

\begin{proposition}[Returns on named source and added cycles]
\label{prop:cells:loopreturns}
For the twelve ordered source loops \((r-2,r,r+2,r-2)\) of Eq.~\ref{eq:cells:welds}, the scalar returns are \((\mathsf H_+,\mathsf H_-)=(1,(-1)^r)\), consistent with the earlier even-window reading. The four omitted cap cycles \((k,k+4,k+8,k)\), \(k=0,1,2,3\), have returns \((1,(-1)^k)\). They are boundary cycles of the even seam complex, not additional admitted source faces. On each parity annulus the product of the six face returns equals the product of its two boundary returns. Among the 64 added Flag triangles the return pairs are \((1,1)\) for 32 and \((1,-1)\) for 32; these belong to the declared completion only. Each Flag tetrahedron has face-return product one.
\end{proposition}
\noindent Proof and explicit enumeration rule: \hyperref[der:cells:loopreturns]{Appendix~\ref*{der:cells:loopreturns}}.
\begin{figure}[htbp]\centering%
\begin{tikzpicture}[x=.17cm,y=.7cm,every node/.style={font=\small}]
\draw[fill=blue!45] (0,1.8) rectangle (2,2.1);\node[anchor=west] at (2.5,1.95) {$\mathsf H_-=+1$};
\draw[fill=orange!65] (21,1.8) rectangle (23,2.1);\node[anchor=west] at (23.5,1.95) {$\mathsf H_-=-1$};
\node[anchor=east] at (-.7,1) {Source faces};\draw[fill=blue!45] (0,.8) rectangle (6,1.2);\draw[fill=orange!65] (6,.8) rectangle (12,1.2);\node at (3,1) {6};\node at (9,1) {6};
\node[anchor=east] at (-.7,0) {Added faces};\draw[fill=blue!45] (0,-.2) rectangle (32,.2);\draw[fill=orange!65] (32,-.2) rectangle (64,.2);\node at (16,0) {32};\node at (48,0) {32};
\foreach \i in {0,16,32,48,64}{\draw[gray] (\i,-.34)--(\i,-.47);\node[below] at (\i,-.47) {\i};}
\end{tikzpicture}

\caption{Computed numbers of scalar return pairs in the two distinct face sets. The negative return is a character on a marked coefficient loop, not a measured rotation or a physical tidal eigenvalue.}
\label{fig:cells:loopreturns}
\end{figure}

\begin{proposition}[Boundary turns of the selected metrics]
\label{prop:cells:boundaryturn}
Each parity component of the even seam filling is an annulus with six boundary vertices, no interior vertices, and six triangles. Define \(\vartheta_a^{\rm hex}=\pi-\sum_{f\ni a}\theta_{f,a}^{\rm hex}\) for its boundary corner, where \(\theta_{f,a}^{\rm hex}\) is the angle in the selected Euclidean triangle. Then
\begin{equation}
 \sum_{a\equiv p\ (2)}\vartheta_a^{\rm hex}=0,\qquad p=0,1.
 \label{eq:cells:boundaryturn}
\end{equation}
This is the flat-face discrete Gauss--Bonnet identity with boundary for the chosen annuli. There is no interior vertex angle defect on this model. Its boundary turns depend on the metric choice and are not a Riemann curvature on physical cells.
\end{proposition}
\noindent Proof: \hyperref[der:cells:boundaryturn]{Appendix~\ref*{der:cells:boundaryturn}}.
\begin{figure}[htbp]\centering%
\begin{tikzpicture}[x=1.35cm,y=.105cm,every node/.style={font=\small}]
\foreach \y in {-15,-10,-5,0,5,10,15}{\draw[gray!25] (-.5,\y)--(5.5,\y);\node[left] at (-.5,\y){\y};}
\draw[gray] (-.5,0)--(5.5,0);
\node[rotate=90] at (-1.15,0) {Boundary turn (degrees)};
\draw[fill=blue!60,draw=blue!60] (-0.280,0) rectangle (-0.020,12.256382);
\draw[fill=orange!75,draw=orange!75] (0.020,0) rectangle (0.280,8.945117);
\node[below] at (0,-15.5) {0};
\draw[fill=blue!60,draw=blue!60] (0.720,0) rectangle (0.980,-1.344404);
\draw[fill=orange!75,draw=orange!75] (1.020,0) rectangle (1.280,2.089827);
\node[below] at (1,-15.5) {2};
\draw[fill=blue!60,draw=blue!60] (1.720,0) rectangle (1.980,-0.000000);
\draw[fill=orange!75,draw=orange!75] (2.020,0) rectangle (2.280,0.000000);
\node[below] at (2,-15.5) {4};
\draw[fill=blue!60,draw=blue!60] (2.720,0) rectangle (2.980,0.000000);
\draw[fill=orange!75,draw=orange!75] (3.020,0) rectangle (3.280,-0.000000);
\node[below] at (3,-15.5) {6};
\draw[fill=blue!60,draw=blue!60] (3.720,0) rectangle (3.980,2.060420);
\draw[fill=orange!75,draw=orange!75] (4.020,0) rectangle (4.280,-1.719827);
\node[below] at (4,-15.5) {8};
\draw[fill=blue!60,draw=blue!60] (4.720,0) rectangle (4.980,-12.972398);
\draw[fill=orange!75,draw=orange!75] (5.020,0) rectangle (5.280,-9.315117);
\node[below] at (5,-15.5) {10};
\node at (2.5,-21) {Even rim address};
\draw[fill=blue!60,draw=blue!60] (.1,18) rectangle (.38,20);\node[right] at (.4,19) {$\alpha_{\rm hex}=1$};
\draw[fill=orange!75,draw=orange!75] (3.0,18) rectangle (3.28,20);\node[right] at (3.3,19) {$\alpha_{\rm hex}=2$};
\end{tikzpicture}

\caption{Calculated boundary corner turns for the two endpoint metrics of Eq.~\ref{eq:cells:metricfamily}. The even addresses are shown; the odd component has the same values in this edge convention. Values in degrees are numerical diagnostics; the zero sum in Eq.~\ref{eq:cells:boundaryturn} is exact.}
\label{fig:cells:boundaryturn}
\end{figure}
\phantomsection\label{card:cells:gaussbonnet}\noindent\textbf{Classical identity: discrete Gauss--Bonnet with boundary.} The particular annular sum follows from the declared face incidence and Euclidean angle sums, as proved in \hyperref[der:cells:boundaryturn]{Appendix~\ref*{der:cells:boundaryturn}}. No smooth limit or physical metric is asserted.

\subsubsection{Six marked affine interfaces and the arm-product defect}
\phantomsection\label{der:cells:sixlinks}
In this calculation indices start at zero. Restrict
\(-\mathrm{As}(\cdot,e_{15},e_4)\) to its rim block \(S\), keeping
both bracketings. Set
\[
 B_{ar}=1/6-(\delta_{r\bmod3,(a-1)\bmod3}-\delta_{r\bmod3,a})/(2\sqrt3),
 \quad T=\begin{pmatrix}0&3&1\\1&0&3\\3&1&0\end{pmatrix},\quad
 g=(TT^T)^{-1}.
\]
Compute \(Q_i=4(I-BU^{2i}SU^{-2i}B^T)\) and
\(\Omega_i=(Q_i-g^{-1}Q_i^Tg)/2\). With \(P\) the forward
three-coordinate cycle, start at \(z_0=0\) and add
\(T(-P^2)^q(1,0,0)^T\) to obtain \(z_{q+1}\).
The last three increments negate the first three, so \(z_6=z_0\).
Subtract \(d_q=z_q-z_{[q+4]_6}\); in the ordered basis of columns of
\(T\) these six differences have coefficients
\((0,-1,1),(1,-1,0),(1,0,-1),(0,1,-1),(-1,1,0),(-1,0,1)\)
where
\(d_1=T_0-T_1,\ d_4=T_1-T_0\).
For each ordered pair \(d_q=T_i-T_j\) set
\[
 A_q=\sqrt{112/241}(\Omega_i-\Omega_j),\quad
 L_q=(I-A_q/2)^{-1}(I+A_q/2),\quad t_q=(I+L_q)d_q/2 .
\]
Since \(A_q^Tg+gA_q=0\), expanding both quadratic products
\((I\pm A_q/2)^Tg(I\pm A_q/2)\) gives the same matrix.
Positivity of \(g\) excludes a real nonzero eigenvalue of \(A_q\);
the Cayley factors commute, yielding \(L_q^TgL_q=g\).
Swapping \(i,j\) sends \(A_q,d_q\) to their negatives.
Consequently \(L_{q+3}=L_q^{-1}\) and
\(t_{q+3}=-L_q^{-1}t_q\) (cyclic indices).
In the orthonormal coefficient chart put \(R_q=T^{-1}L_qT\).
It is orthogonal with determinant one by continuity of the Cayley
path from zero. The ordered arm table gives
\(ab=-(a\cdot b)e_0+[n\cdot(a\times b)]e_{16}\),
\(n=(1,1,1)^T\). Applying \(R_q\) to both arms preserves the
dot product and rotates the cross product. For the lift fixing the
anchor the difference is therefore
\([(R_q^Tn-n)\cdot(a\times b)]e_{16}\).
Substitution into the six matrices above gives
\(n^TR_q n=(1,1,1,1,1,1)_q\); hence
\(\|R_q^Tn-n\|^2=2n^Tn-2n^TR_q n=4\).
Thus some ordered arm product fails preservation on every interface.
All maps here refer to this marked construction. Its correspondence
with the full two-slice, four-channel weighted cell record remains
an additional condition.

\paragraph{Ordered circuit around the first crown.}
\phantomsection\label{der:cells:sixcircuit}
Let the six cyclic axial displacements be \(d'_k\) in the order of
Eq.~\ref{eq:cells:dirs}. Direct subtraction gives
\(d'_{k+1}-d'_k=d'_{k+2}\), with cyclic indices. Impose the
translation-invariant assignment \(d'_j\mapsto (L_j,t_j)\).
Initialize \(H=I,b=0\). At a crossing \(j\) replace the pair by
\((L_jH,L_jb+t_j)\); this order expresses function composition.
Using the preceding Cayley formula, the successive traces are
\[
\begin{array}{c|rrrrrr}
j&2&3&4&5&0&1\\\hline
\operatorname{tr} H&5/3&0&-1/3&0&-1/3&-1
\end{array}.
\]
The final translation in the column chart is
\(b=(-4008,6529,-2521)^T/723+
(220\sqrt{5061}/15183)(1,1,1)^T\).
Each linear factor preserves \(g\) and has determinant one. Conjugating
the final product by \(T\) gives a rotation with
\(1+2\cos\theta=-1\). Thus the linear angle is \(\pi\), despite
closure of the six axial displacements.
Extending the selected rotation by the identity on the anchor and rim
fixes both anchor idempotents and commutes there with the marked clock,
all four rim channel operators and full weighted rim response. This
block extension retains the rim data but does not repair the
multiplicativity defect just computed. It supplies no occurrence rule.

\paragraph{Six-address reconstruction on each parity sector.}
\phantomsection\label{der:cells:six-harmonics}
Fix the parity \(p\in\{0,1\}\), write the addresses as \(p+2j\) with
\(j\in\mathbb Z/6\), and put \(R=U^2\) on these six columns. Take the
rows \(1,(-1)^j,\cos(k\pi j/3),\sin(k\pi j/3)\), using the last
two rows successively for \(k=1,2\). Call the resulting matrix \(C\).
For \(m\not\equiv0\pmod6\), the sum of the six powers of
\(z=\exp(i m\pi/3)\) is \((1-z^6)/(1-z)=0\); for \(m=0\) it is six.
Product-to-sum identities then give zero between distinct rows and
squared norms \(6,6,3,3,3,3\). Thus \(CC^T=G\) with those diagonal
entries, and \(C^TG^{-1}\) recovers all six original coefficients.
Let \(F_k\) be the two-row block at frequency \(k\). The angle addition
formulas give \(F_kR=\operatorname{Rot}(k\pi/3)F_k\). In particular
\(F_k(R-R^{-1})=2\sin(k\pi/3)J_2F_k=\sqrt3J_2F_k\), with \(J_2\)
the positive quarter-turn. Yet \(F_k R^3=(-1)^k F_k\).
For the opposite-address difference \(b_0-b_3\) in this sector the
second pair is zero, whereas the first reads \((2,0)^T\).
Both parities can be reconstructed independently; a single harmonic
pair alone discards coordinates. These are address coefficients.
Assigning them to a metric fibre over a particular cell occurrence
requires a separate incidence map.

\paragraph{Twelve ordered arm ports and their integral image.}
\phantomsection\label{der:cells:left-port-smith}
With \(i=1,2,3\), fix the left address \(r\) and compute
\(e_i(e_{4+r}x)\) for \(x=\sum_s x_s e_{4+s}\). Write
\(e_{4+r}e_{4+s}=a_{rs}e_0+b_{rs}e_{16}\). Since both
\(e_ie_0\) and \(e_ie_{16}\) equal \(e_i\), the output coefficient
is \(\sum_s G_{rs}x_s\) with \(G_{rs}=a_{rs}+b_{rs}\).
This is entrywise the \(G_{rs}\) of the
\hyperref[thm:clock:17:twelve]{signed clock-port theorem}.
That theorem reads \(xe_{4+r}\) and therefore uses \(G^T x\);
the present fixed left address uses \(Gx\).
For example \(e_1(e_4e_4)=-e_1\) whereas \((e_1e_4)e_4=0_V\).
Each port records one coefficient, so all twelve address labels must
be retained for this inversion.

Here \(G\) is circulant in the convention \(G_{rs}=c_{[s-r]_{12}}\).
The ordered sign and anchor-output law gives
\[
c=(-1,1,1,1,1,0,0,0,1,-1,1,-1).
\]
Use the same convention to form the integer circulant \(B\) with
first row
\[(-82,-33,89,-36,-19,-3,62,3,-19,36,89,33).\]
Its cyclic convolution with \(c\), at offset \(k\), is
\(\sum_{j=0}^{11}c_j B_{0,[k-j]_{12}}\), giving the row
\((360,0,0,0,0,0,0,0,0,0,0,0)\). Thus \(GB=BG=360I\);
every invariant factor divides 360. The
\hyperref[der:clock:17:invert]{clock determinant calculation}
gives \(\det G=360^2\). The complementary-minor identity for an
inverse gives the leading principal minor of order ten as
\[
 \det G\,\det (G^{-1})_{\{10,11\},\{10,11\}}
 =(-82)^2+33^2=7813 .
\]
The product of the first ten Smith factors divides every minor
of order ten. Since \(7813\) is coprime to \(360\), all ten are one.
The last two divide 360 and their product is \(360^2\), so both
equal 360. The integral quotient follows. Over the real numbers
\(G\) is invertible, hence \(GDx=0\) exactly when \(Dx=0\).
The full positive connected weighted response has the uniform
line as its kernel. A single arm output, a labelled stack of twelve,
and that stack after applying \(D\) consequently have different
recovery properties.

%
\subsection{Null rays, marked links and causal reachability}
\label{der:complete:13:11}
Orthogonality established for the six \(R_q\) gives \(s^2-|R_q a|^2=s^2-|a|^2\); the first coordinate stays positive. A ray with fixed first coordinate returns to itself precisely when \(R_q a=a\). For the incident direction \(a=n=(1,1,1)^T\), the six-interface calculation gives \(|R_q n-n|^2=4\) on each link. The null pair \((\sqrt3,n)\) therefore changes direction on every marked crossing. A common translation cancels when subtracting two points; applying it directly to a tangent vector instead would introduce the cross term \(2b^TR_qa\) in the squared spatial length. Finally, two distinct outward links from the same central cell both meet the cone-preservation test. The test alone cannot determine a unique causal successor.

%
\subsection{Metric compatibility and the discrete Levi--Civita question}
\label{der:complete:13:12}
Take identical Euclidean arm frames at all centres. Assign identity maps to all crossings. This satisfies the metric and reversal equations and has identity return on every closed walk. Now use the translation-invariant marked maps on the same centres. Opposite maps are inverses by the six-interface calculation and each preserves the same orthonormal arm metric. The neighbour circuit has trace \(-1\), whereas the identity policy has trace \(3\). A change of frame conjugates the circuit return at its basepoint and preserves trace, so these connections are inequivalent. To test the additional coframe, compose affine maps: the translation after two edges is \(L_2 b_1+b_2\). Thus even linear identity leaves translation undetermined. The marked diamond in the preceding subsection gives both independence controls. A continuum Levi--Civita assertion further needs an identified tangent bundle and differentiability; the identities tested here do not supply those data.

%
\subsection{Refinement and the order of a continuum approximation}
\label{der:complete:13:13}
Let \(u_k=(\cos(k\pi/3),\sin(k\pi/3))\) and sum \(f(x+hu_k)-f(x)\) for \(k=0,\ldots,5\). Opposite terms cancel odd derivatives. Direct summation gives \(\sum u_{k,1}^2=\sum u_{k,2}^2=3\), \(\sum u_{k,1}u_{k,2}=0\), \(\sum u_{k,1}^4=\sum u_{k,2}^4=9/4\), \(\sum u_{k,1}^2u_{k,2}^2=3/4\); moments with one or three first components vanish at order four. Taylor expansion through degree five with bounded sixth derivatives gives
\[
 \frac{2}{3h^2}\sum_k(f(x+hu_k)-f(x))=\Delta f+\frac{h^2}{16}\Delta^2f+O(h^4).
\]
Indeed the fourth-order mixed derivative has combinatorial factor six, giving twice the pure derivative coefficient. For \(f=x_1^4\) at the origin the error equals \(3h^2/2\), so order two is sharp on this family. Holding the source six-link return fixed while shrinking \(h\) keeps its trace at \(-1\); smooth bounded-curvature transport on shrinking loops tends to identity. A scale-dependent link law would therefore be needed for that separate limit.

%
\subsection{A necessary condition for comparison with the Einstein equation}
\label{der:complete:13:14}
Use \(R^a{}_{bcd}\) for the curvature acting on slot \(b\), with
\(\mathrm{Ric}_{bd}=R^a{}_{bad}\). On the stated smooth torsion-free
metric connection, differential Bianchi gives the cyclic sum in
\(e,c,d\) of \(\nabla_e R^a{}_{bcd}\) equal to zero.
Contract \(a,c\). Antisymmetry in the last pair gives
\[
 \nabla_e\mathrm{Ric}_{bd}+\nabla_aR^a{}_{bde}
 -\nabla_d\mathrm{Ric}_{be}=0 .
\]
Contract again with \(g^{bd}\). Metricity allows raising and
contraction inside the derivatives. Pair symmetry and antisymmetry
give \(g^{bd}R^a{}_{bde}=-\mathrm{Ric}^a{}_e\).
Thus \(\partial_e R-2\nabla^a\mathrm{Ric}_{ae}=0\).
The \hyperref[der:connection:curvature:bianchi]{exterior Bianchi
identity} on a general bundle alone does not provide these metric
contractions. Metricity gives \(\nabla^i(g_{ij}R)=\partial_j R\), hence \(\nabla^i(G_{ij}+\Lambda g_{ij})=0\) for constant \(\Lambda\). If a constant nonzero coupling multiplies a source tensor on the right, its divergence must vanish. Test the commonly possible scalar-only assignment in a flat chart: set \(T^{00}=|x|^2/2\) and every other component to zero, with the chart parameter chosen as the diffusion parameter. Then \(\partial_\mu T^{\mu0}=-x^TDx\), strictly negative for a nonuniform state. A compensating flux or additional receiver must be derived to obtain conservation. Even a divergence-free source is only a necessary condition; in flat space \(G=0\) while a nonzero constant traceless tensor is divergence-free and cannot equal \(\Lambda g\) times a constant. Thus the balance test does not establish the field equation.

%
\subsection{Which parts of the cellular geometry survive the comparison?}
\label{der:complete:13:15}
A necessary condition for identifying two finite graphs by relabelling is equality of vertex counts and degree multisets: a bijection preserving adjacency sends the neighbour set of each vertex bijectively to its image. The first crown has seven centres with degrees \(6,3,3,3,3,3,3\), hence twelve edges by degree summation. The two parity components of the even address graph together have twelve vertices of degree four and twenty-four edges. These invariants preclude the claimed identification. A coarser map between carriers would have to satisfy an intertwining equation for each transported operator. For a surjective linear read \(C\), a descended operator exists exactly if the kernel is invariant: necessity follows by applying \(CT=\bar T C\) to a kernel vector, and sufficiency by defining \(\bar T(Cv)=CTv\) and checking independence of representative. This criterion must hold for every required reader and transition. It does not construct a map with the specified incidence, dynamics and metric.

For a concrete test, let the reader retain only the six even addresses.
An odd-address unit column lies in its kernel. Under the full weighted
response its even neighbour at distance one acquires a nonzero component
equal to the negative conductance of that edge. This violates kernel
invariance. The same argument applies with the two parities exchanged.
Dropping the other parity before applying the response therefore
changes the model. The
\hyperref[thm:damping:weighted:channels]{four weighted channels}
and the \hyperref[der:cells:weld-form]{three local weld roles} have
separate index sets. Determining a cellular transfer would require the
intertwining test for the actual marked maps on both anchor sheets
as well as for the complete weighted response.

\clearpage%
\section{Complete derivations: internal representation carriers}
\label{app:matter:complete}
%
\subsection{Typed transition from the algebraic carrier to internal representations}
\label{app:matter:interface}
\paragraph{Anchor and operator squares.}
The raw binary identities $e_0e_x=e_xe_0=e_x$ and $e_{16}^2=e_0$
give, by bilinearity,
\begin{equation}
\left(\frac{e_0\pm e_{16}}2\right)^2
=\frac{e_0\pm2e_{16}+e_0}{4}=p_\pm,\quad
p_+p_-=\frac{e_0-e_{16}^2}{4}=0.
\label{der:matter:interface:anchor}
\end{equation}
No associativity of arbitrary triples has been invoked.  In contrast,
$J_c$ acts in an operator algebra where composition is associative:
\begin{equation}
J_c^2=U^6\big|_{N_c}=-I_{N_c};\qquad
\operatorname{span}_{\mathbb R}\{I,U,U^2,\ldots\}
\text{ is commutative,}
\label{der:matter:interface:types}
\end{equation}
while $\mathsf M_{01}\mathsf M_{10}=\mathsf M_{00}$ but
$\mathsf M_{10}\mathsf M_{01}=\mathsf M_{11}$.  Thus the complete complex
matrix algebra on $N_c$, whose construction is owned by the prior
quantum-operator section, cannot be generated by polynomials in a
single $U$ alone.  The raw product, the clock, and endomorphism
composition have therefore been kept distinct.

\paragraph{Nonuniqueness of a physical action.}
From a given Hermitian
carrier $H$ one may define the group
$SU(H)=\{g:g^\dagger g=I,\det_{\mathbb C}g=1\}$.
The trivial group representation on a separate state carrier and the
fundamental representation on $H$ are different assignments consistent
with the existence of that group.  Neither a field on a base space nor
a gauge-covariant action functional is specified by the group
axioms.  In particular, raw-multiplication preservation is a further
set of $289$ ordered bilinear constraints and does not follow from
$g^\dagger g=I$.  This proves the scope of
\hyperref[prop:matter:interface:types]{the hand-off proposition}.

\paragraph{Ordered information loss (source check, not a new SA02 proof).}
The three distinct ordered arm pairs satisfy
\begin{equation}
(e_1,e_2),\ (e_2,e_3),\ (e_3,e_1)
\longmapsto e_{16},\qquad
(e_2,e_1)\longmapsto-e_{16}.
\label{der:matter:interface:tag}
\end{equation}
Hence the unlabelled anchor value cannot invert the ordered-pair
map.  Its marked recovery by additional left-operator data belongs
to the previous algebraic section and is not repeated here.  The
noninjective witness will be used only as a negative control.

\noindent\hyperref[sec:matter:interface]{Return to the subsection.}

%
\subsection{Projector, dimension and complex frame of the triple carrier}
\label{app:matter:three}
\paragraph{Projector and exact rank.}
Since $U^{12}=I_R$ and $U^{\mathsf T}=U^{-1}$,
\begin{equation}
\Pi_c^2=\tfrac14(I_R-2U^6+U^{12})=
\tfrac12(I_R-U^6)=\Pi_c,\qquad
\Pi_c^{\mathsf T}=\Pi_c.
\label{der:matter:three:projector}
\end{equation}
The permutation $U^6$ has no fixed address and thus
$\operatorname{tr}U^6=0$.  An idempotent is diagonalizable with
eigenvalues $0,1$, so
$\operatorname{rank}\Pi_c=\operatorname{tr}\Pi_c=(12-0)/2=6$.
It commutes with $U$ because it is its polynomial.

\paragraph{Complex structure and normalized frame.}
For $v\in N_c$,
$U^6v=-v$ and therefore
\begin{equation}
J_c^2v=U^6v=-v,\qquad J_c^{\mathsf T}J_c=I_{N_c},
\qquad J_c^{\mathsf T}=-J_c.
\label{der:matter:three:frame}
\end{equation}
Writing $f_j=(e_{4+j}-e_{10+j})/\sqrt2$ for $0\le j\le5$
gives $\langle f_j,f_k\rangle=\delta_{jk}$ and
$\Pi_cf_j=f_j$.  A shift through three addresses gives
$U^3f_j=f_{j+3}$ for $j=0,1,2$ and $U^3f_{j+3}=-f_j$.
Thus every real vector can be written uniquely
$\sum_{j=0}^{2}(a_jf_j+b_jJ_cf_j)$.
Declaring multiplication by $i$ to mean $J_c$ identifies the
space with $\mathbb C^3$ and gives the positive Hermitian form
$h_c(v,w)=\langle v,w\rangle+i\langle J_cv,w\rangle$, exactly the
convention inherited from the quantum-structure section.
The formula is conjugate-linear in its first argument and positive
on the diagonal.

\noindent\hyperref[thm:matter:carrier:three]{Return to the theorem.}

%
\subsection{Orthogonal resolution and complex structure of the doublet}
\label{app:matter:two}
\paragraph{Four mutually orthogonal sectors.}
The group averages satisfy
\begin{equation}
\Pi_0^2=\Pi_0,\quad\Pi_\pi^2=\Pi_\pi,\quad
\Pi_0\Pi_\pi=0,\qquad
\operatorname{im}\Pi_0=\mathbb R\sum_{r=0}^{11}e_{4+r},\quad
\operatorname{im}\Pi_\pi=\mathbb R\sum_{r=0}^{11}(-1)^re_{4+r}.
\label{der:matter:two:projectors}
\end{equation}
To check $\Pi_0^2=\Pi_0$, in
$\frac1{144}\sum_{k,l=0}^{11}U^{k+l}$ each power occurs exactly
twelve times; the alternating weight gives the same argument for
$\Pi_\pi$.  Orthogonality follows by summing the signs around the
cycle.  Both lines belong to $\operatorname{im}(I+U^6)/2$ because
$U^6$ fixes their normalized generators.  Therefore
$\Pi_w=(I+U^6)/2-\Pi_0-\Pi_\pi$ is a self-adjoint projector,
orthogonal to $\Pi_0,\Pi_\pi$ and $\Pi_c$, and the four sum to $I_R$.
Using the traces of the permutation powers gives
$\operatorname{rank}(I+U^6)/2=6$, hence
$\operatorname{rank}\Pi_w=6-1-1=4$.

\paragraph{Cyclotomic calculation on the selected carrier.}
Put $Q=U^4|_{W_2}$.  The restriction contains neither of the two
one-dimensional $U$-eigenspaces; equivalently,
$\ker((Q-I)|_{W_2})=0$.  Since $Q^3=I_{W_2}$,
$(Q-I)(Q^2+Q+I)=0$, and invertibility of $Q-I$ gives
$Q^2+Q+I=0$.  Consequently
\begin{equation}
J_w=\frac{Q-Q^2}{\sqrt3},\qquad
J_w^2=\frac{Q^2-2I+Q}{3}=-I_{W_2},\qquad
J_w^{\mathsf T}=-J_w.
\label{der:matter:two:complex}
\end{equation}
Orthogonality follows from $J_w^{\mathsf T}J_w=-J_w^2=I_{W_2}$.
It is important that the identity is restricted to $W_2$; it is not
an equation on all twelve addresses.

\paragraph{Normalized complex frame.}
The coefficient diagonal of the circulant projector is
$\langle e_4,\Pi_we_4\rangle=
\frac12-\frac1{12}-\frac1{12}=\frac13$;
the same holds for $e_5$.  Because the only nonzero shifts in
$\Pi_w$ have even parity, $\langle e_4,\Pi_we_5\rangle=0$.
Moreover the shifts by four and eight preserve address parity, so
$\langle\Pi_we_4,J_w\Pi_we_5\rangle=0$, and skewness makes
$\langle v,J_wv\rangle=0$.  Thus
\begin{equation}
u_0=\sqrt3\Pi_we_4,\quad u_1=\sqrt3\Pi_we_5,
\quad \operatorname{Gram}_{\mathbb R}(u_0,J_wu_0,u_1,J_wu_1)=I_4.
\label{der:matter:two:frame}
\end{equation}
The two vectors $u_0,u_1$ consequently form a complex orthonormal
basis for $W_2$ with $i=J_w$ and $\dim_{\mathbb C}W_2=2$.
The tempting replacement $J_w=U^3|_{W_2}$ is false because
$(U^3)^2=U^6=+I$ on this subspace.

\noindent\hyperref[thm:matter:carrier:two]{Return to the theorem.}

%
\subsection{Eight generators, exact normalization and the raw-Leibniz obstruction}
\label{app:matter:su3}
\paragraph{Matrix-unit algebra and Lie closure.}
For the chosen complex frame the endomorphisms satisfy
\begin{equation}
\mathsf M_{jk}\mathsf M_{lm}=\delta_{kl}\mathsf M_{jm},\qquad
[\mathsf M_{jk},\mathsf M_{lm}]
=\delta_{kl}\mathsf M_{jm}-\delta_{mj}\mathsf M_{lk}.
\label{der:matter:su3:closure}
\end{equation}
Substitution in the eight definitions yields Hermitian matrices of
trace zero.  The six off-diagonal symmetric and antisymmetric
combinations independently span the six real off-diagonal Hermitian
parameters, and $t_3,t_8$ independently span the two real traceless
diagonals.  Hence their real span has dimension eight and equals the
entire space of traceless Hermitian $3\times3$ matrices.
For two such Hermitian matrices $A,B$, the matrix
$[A,B]/i$ is again Hermitian and traceless:
$[A,B]^\dagger=-[A,B]$ and
$\operatorname{tr}[A,B]=0$.  This proves closure of all
$28$ independent pair commutators, with real coefficients in the
eight-dimensional basis.  For example
$[t_1,t_2]=it_3$ and
$[t_4,t_5]=i(t_3+\sqrt3t_8)/2$.
The skew-Hermitian matrices $it_a$ therefore form a basis of
$\mathfrak{su}(3)$ in the declared frame.

\paragraph{Trace normalization and Casimir.}
By $\operatorname{tr}\mathsf M_{jk}=\delta_{jk}$,
$\operatorname{tr}(t_at_b)=\delta_{ab}/2$;
for instance $\operatorname{tr}(t_1^2)=1/2$ and
$\operatorname{tr}(t_3t_8)=0$.
For each unordered pair $j<k$, the sum of squares of its symmetric
and antisymmetric generators is
$(\mathsf M_{jj}+\mathsf M_{kk})/2$.
There are three pairs $(01),(02),(12)$, so their six squares sum to
$I_3$.  The remaining two squares are
\begin{equation}
\begin{split}
t_3^2&=\tfrac14(\mathsf M_{00}+\mathsf M_{11}),\\
t_8^2&=\tfrac1{12}(\mathsf M_{00}+\mathsf M_{11}+4\mathsf M_{22}),\\
\sum_{a=1}^8t_a^2&=I_3+\tfrac13I_3=\tfrac43 I_3.
\end{split}
\label{der:matter:su3:casimir}
\end{equation}
No representation-independent coupling or mass has been inserted;
the coefficient $4/3$ is the conventional fundamental Casimir in
the chosen trace normalization.

\paragraph{An exact failure of the raw Leibniz condition.}
Set $f_j=(e_{4+j}-e_{10+j})/\sqrt2$ as in the triple carrier.
On its six-real-dimensional subspace, the real representation of
$t_1$ is
\begin{equation}
D_1=\tfrac12(f_0 f_1^{\mathsf T}+f_1 f_0^{\mathsf T}
+f_3 f_4^{\mathsf T}+f_4 f_3^{\mathsf T}),
\qquad D_1=0\text{ on the complementary real subspace}.
\label{der:matter:su3:notder}
\end{equation}
All displayed rank-one maps use the Euclidean coefficient pairing,
not the raw product.  Thus
$D_1e_4=(e_5-e_{11})/4$ and
$D_1e_5=(e_4-e_{10})/4$.
The ordered RAW289 entries are
$e_4e_5=e_0$, $e_5^2=e_4^2=-e_0$,
$e_{11}e_5=e_4e_{10}=0$.
Consequently
\[
D_1(e_4e_5)=D_1e_0=0,\qquad
(D_1e_4)e_5+e_4(D_1e_5)=-\tfrac12e_0,
\]
which gives the nonzero $+e_0/2$ defect in
\hyperref[eq:matter:generators:raw-obstruction]{the proposition}.
The previously classified six-dimensional raw-derivation space is
not recomputed here; this explicit witness independently rules out
identifying this particular fundamental generator with a raw
derivation.

\noindent\hyperref[thm:matter:generators:su3]{Return to the Lie theorem};
\hyperref[prop:matter:generators:notder]{return to the obstruction.}

\paragraph{Skew-Hermitian convention.}\phantomsection\label{der:matter:su3:skewdefect}
The Lie generator corresponding to the Hermitian matrix above has real
zero-extension \(J_cD_1\), with \(J_c=U^3\) on the carrier.
Thus \((J_cD_1)e_4=(e_8-e_{14})/4\) and \((J_cD_1)e_0=0\).
From the ordered table,
\(e_8e_4=e_4e_8=e_0\) and \(e_{14}e_4=e_4e_{14}=e_{16}\).
The Leibniz defect on \((e_4,e_4)\) is therefore
\((e_{16}-e_0)/2=-p_-\), since \(e_4^2=-e_0\).

\paragraph{Intersection with raw derivations.}\phantomsection\label{der:matter:su3:defectrank}
In the ordered real basis of three real and three imaginary
coordinates put \(F=(f_0,\ldots,f_5)\), embedded in all seventeen
coordinates. Write \(it_a=A_a+iB_a\). The real zero-extension is
\[
 Z_a=F\begin{pmatrix} A_a&-B_a\\B_a&A_a\end{pmatrix}F^T .
\]
Let \(c_{ij}^k\) be the signed ordered structure constants.
For every ordered pair and output index form
\[
 C_{(i,j,k),a}=\sum_{l=0}^{16}
 (c_{ij}^l(Z_a)_{kl}-(Z_a)_{li}c_{lj}^k-(Z_a)_{lj}c_{il}^k).
\]
Bilinearity makes \(Cw=0\) necessary and sufficient for a
linear combination to be a derivation. The seven rows
\((4,4,0),(4,5,0),(4,5,16),(4,6,0),(4,6,16),(4,7,0),(4,8,0)\)
in that order and columns \(1,2,3,4,5,7,8\) give the following minor
after multiplying every entry by 12 (write \(s=\sqrt3\)):
\[
\begin{pmatrix}
-6&0&0&0&-6&0&0\\
0&0&0&3&0&-3&-2s\\
0&0&0&-3&-3&3&2s\\
3&0&3&0&0&-3&s\\
-3&3&0&0&0&0&2s\\
3&6&0&-6&3&0&0\\
0&0&-3&3&-3&0&s
\end{pmatrix}.
\]
The unscaled determinant is \(\sqrt3/3072\), so rank is at least
seven. For the upper bound substitute \(Z=Z_1-Z_5+Z_6\) in the
displayed component formula. A finite evaluation proceeds by taking
each \((i,j)\) in lexicographic order, initializing the column with
\(Ze_k\) times the signed coefficient of \(e_ie_j\) (zero if the
product vanishes), and subtracting successively the ordered columns
\(\sum_l Z_{li}e_le_j\) and \(\sum_l Z_{lj}e_ie_l\).
The numbers of nonzero output coordinates for each fixed first
index are zero for all seventeen indices. Hence the stated vector
lies in the kernel; rank seven and nullity one follow. Every standard
basis vector lies outside this line. The intersection depends on
the specified real extension and ordered complex frame.

%
\subsection{Pauli representation on the independent complex doublet}
\label{app:matter:su2}
\paragraph{Matrix action and commutators.}
In the complex orthonormal frame $(u_0,u_1)$, the three Hermitian
matrices are explicitly
\begin{equation}
2s_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
2s_2=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\qquad
2s_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\label{der:matter:su2:commutator}
\end{equation}
They are traceless, Hermitian and independent.  Direct multiplication
gives $s_1s_2=(i/2)s_3$ and $s_2s_1=-(i/2)s_3$;
the cyclic identities follow by the corresponding displayed
multiplications.  Hence
$[s_\alpha,s_\beta]=i\varepsilon_{\alpha\beta\gamma}s_\gamma$.
Because $\operatorname{tr}(s_\alpha s_\beta)=\delta_{\alpha\beta}/2$,
the $is_\alpha$ form the standard orthonormal-normalized real Lie
basis of $\mathfrak{su}(2)$ on the chosen two-carrier.  Complex
linearity is relative to $J_w$ established in
\hyperref[der:matter:two:complex]{the separate carrier proof}, not
relative to the square of any raw element.

\paragraph{Fundamental Casimir and unitary action.}
Each displayed Pauli matrix squares to $I_2$, and so
\begin{equation}
s_\alpha^2=\tfrac14I_2,\qquad
\sum_{\alpha=1}^3s_\alpha^2=\tfrac34I_2,\qquad
(\exp(i\theta s_\alpha))^\dagger
\exp(i\theta s_\alpha)=I_2,\quad
\det\exp(i\theta s_\alpha)=1.
\label{der:matter:su2:casimir}
\end{equation}
The determinant identity follows from
$\det\exp A=\exp(\operatorname{tr}A)$ and the tracelessness of
$s_\alpha$.  These are chosen finite matrix actions; no raw
derivation, dynamical field or weak interaction is implied.

\noindent\hyperref[thm:matter:generators:su2]{Return to the theorem.}

%
\subsection{A selected one-dimensional charge action}
\label{der:complete:14:6}
A diagonal scalar on each block has the form \((a,a,a,b,b)\). Trace zero imposes \(3a+2b=0\); fixing \(b=1/2\) gives \(a=-1/3\). Multiplication of the generator by six gives integer weights and hence a single-valued circle action of period \(2\pi\). For the chosen unscaled generator, the squared trace norm is \(3/9+2/4=5/6\); for \(T_3=(0,0,0,1/2,-1/2)\) it is \(1/2\). On even subsets of five modes each index occurs eight times and each distinct pair occurs four times. For any trace-zero weight list \(w\), expansion of the squared subset sums gives \(8\sum w_i^2+8\sum_{i<j}w_iw_j=4\sum w_i^2\). The two traces become \(10/3\) and \(2\). Rescaling only the charge generator rescales this ratio quadratically.

%
\subsection{The mixed space of complex links}
\label{der:complete:14:7}
Fix orthonormal bases on each sector. The matrix sending the \(b\)-th source vector to the \(j\)-th target vector and killing the other source basis vector is a matrix unit. The six such maps are independent by evaluation on both input basis vectors and span by expansion of the outputs. Equivalently \(\operatorname{Hom}(W_2,N_c)=N_c\otimes W_2^*\). On underlying real coordinates the test for a map to belong is \(P_cXP_w=X\) and \(J_cX=XJ_w\). The first equality imposes its endpoints; the second imposes complex linearity. Real and imaginary multiples of the six units give twelve real directions. Counting unconstrained real maps would give twenty-four and would include antilinear responses.

For an explicit source frame put \(v_j=U^{4j}(e_4-e_{10})\),
\(w_b=P_w e_{4+b}\) for \(j=0,1,2\), \(b=0,1\).
The six columns \(v_j,J_cv_j\) have distinct antipodal supports and squared norm two.
The four weak columns \(w_b,J_ww_b\) are orthogonal with squared norm
\(1/3\): for the first two this follows from
\((P_w)_{bb}=1/2-1/12-1/12\) and \((P_w)_{01}=0\);
the complex structure preserves norm, is skew, and preserves address
parity, giving the remaining orthogonalities. Set
\[
 X_{jb}=3[v_j w_b^T+(J_cv_j)(J_ww_b)^T],\qquad Y_{jb}=J_c X_{jb}.
\]
The complex-structure identities give \(X_{jb}J_w=J_cX_{jb}\) on
the weak source. For rank-one maps the Frobenius pairing is
\(\langle ab^T,cd^T\rangle=(a^Tc)(b^Td)\).
The column orthogonalities give squared norm
\(9(2/3+2/3)=12\) for each operator and zero cross terms.
Thus the twelve real operators form a basis. Since the target and
source have opposite half-return signs, \(U^6XU^{-6}=-X\).
For \(X_t=U^{2t}XU^{-2t}\) this gives \(X_{t+3}=-X_t\),
\(X_{t+6}=X_t\), and the six consecutive phases sum to zero.

%
\subsection{The two quadratic Casimirs}
\label{der:complete:14:8}
Differentiation gives left multiplication by the colour generator and negative right multiplication by the doublet generator. They commute by associativity of operator composition. On squaring the right action its minus sign cancels. Summing squares yields \(\sum t_a^2X=(4/3)X\) and \(\sum Xs_b^2=(3/4)X\) by the earlier fundamental calculations. On \(N_c\oplus W_2\) these operators are respectively \((4/3)I\oplus0\) and \(0\oplus(3/4)I\). Their product vanishes there and equals identity on the mixed space, since \((4/3)(3/4)=1\). This gives a basis-independent rejection test.

%
\subsection{Multiplicity and the commuting operators}
\label{der:complete:14:9}
Complex linear combinations and products of the displayed fundamental generators and identity contain every matrix unit: combine each symmetric and antisymmetric pair for the off-diagonal units, then multiply opposite units to get diagonal ones. Left and right multiplication therefore generate every matrix unit on the six coordinates: \(E_{ij}XE_{kl}\) extracts \(X_{jk}\) and places it at \((i,l)\). Any commuting endomorphism must be scalar, since commuting with each diagonal unit forces diagonality and commuting with every off-diagonal unit forces equal entries. For \(m\) copies apply the same argument to each block of an intertwiner. The commutant consists of arbitrary \(m\)-by-\(m\) scalar blocks, complex dimension \(m^2\). A distinguished label basis needs another operator or an earlier preserved mark.

%
\subsection{Even exterior states and the commuting actions}
\label{der:complete:14:10}
Order the three colour modes before the two weak modes. Every exterior basis word corresponds uniquely to a pair of increasing index sets. For occupations \((i,j)\) the subspace is \(\Lambda^iN_c\otimes\Lambda^jW_2\), with dimension \(\binom3i\binom2j\). Keeping even \(i+j\) yields respectively \((0,0):1,(2,0):3,(1,1):6,(0,2):1,(3,1):2,(2,2):3\). The sum is sixteen. The occupation subspaces are invariant because the selected actions preserve both blocks; splitting the chosen five modes differently could change this representation decomposition.

%
\subsection{Coloured states and colour singlets}
\label{der:complete:14:11}
For \(i=0,3\) the colour action is trivial: on the top wedge it is multiplication by \(\det g_c=1\). For \(i=1\) it is fundamental. The invariant alternating trilinear volume gives an equivariant map \(u\wedge v\mapsto[w\mapsto\det(u,v,w)]\) onto the dual for \(i=2\); in a basis its three images are three independent covectors. The dual generators are negative transposes, so the sum of their squares has the same scalar as the fundamental. Summing the occupation dimensions in the preceding subsection gives coloured multiplicity \(3+6+3=12\) and singlet multiplicity \(1+1+2=4\).

%
\subsection{Charge and chirality tests for candidate matter}
\label{der:complete:14:12}
The induced infinitesimal action on a wedge is the sum of the one-mode actions at its occupied positions, yielding the displayed formula. In the order of the occupation table the charges are \(0,-2/3,1/6,1,-1/2,1/3\). A single occupied weak position gives \(T_3=\pm1/2\), while a full weak wedge gives the sum zero. For the selected convention \(Q=T_3+Y\) the coloured doublet has weights \(2/3,-1/3\); the singlet doublet has \(0,-1\). The dimension-weighted linear and cubic sums vanish: the linear sum is \(-2+1+1-1+1=0\); the cubic sum times 36 is \(-32+1+36-9+4=0\). The colour-squared mixed sum is proportional to \(-2/3+2(1/6)+1/3=0\), the weak-squared one to \(3(1/6)-1/2=0\). These are traces on the declared sector, not an independent selection of a chiral spacetime theory.

%
\subsection{Colour singlets in two- and three-body tensor sectors}
\label{der:complete:14:13}
Identify \(N_c\otimes N_c^*\) with endomorphisms. Conjugation fixes scalars and preserves trace; subtracting \((\mathrm{tr}X/3)I\) removes the invariant summand. The commutant argument above gives uniqueness. In \(N_c^{\otimes3}\), invariance under diagonal determinant-one phases forces each surviving basis word to contain each of the three indices once: equal powers of the independent phases are necessary. Invariance under the determinant-one two-plane rotation exchanging two indices with one minus sign forces coefficients of the exchanged words to be negatives. Thus only the alternating combination remains, up to scale. It is invariant under the full group by the determinant formula. This proves the singlet multiplicity without invoking particle states.

%
\subsection{Exchange symmetry and the adjoint sector}
\label{der:complete:14:14}
On two copies set \(P(u\otimes v)=v\otimes u\). Since \(P^2=I\), \((I\pm P)/2\) are complementary projectors commuting with the identical group action. Three diagonal basis states and three symmetric off-diagonal sums span the symmetric sector; three antisymmetric differences span the alternating sector. Hence dimensions six and three. For a colour--dual-colour tensor, infinitesimal conjugation instead gives \([A,X]\), whose trace vanishes by cyclicity. The traceless sector has dimension eight, independently of the six and three above. Neither projector specifies spacelike commutation relations or the spin of an excitation.

%
\subsection{Ordered arm marks before central closure}
\label{der:complete:14:15}
The table gives \(e_1e_2=e_2e_3=e_3e_1=e_{16}\); reversing each ordered pair gives \(-e_{16}\). The three differences \(e_1-e_2,e_2-e_3,e_3-e_1\) are distinct, sum to zero, and reverse under pair reversal. A function of the product alone takes the same value on the first three pairs, so it cannot return their three distinct labels. Appending only the sign still identifies the three positive preimages. A recorded ordered pair recovers both sign and difference by lookup. This is a finite many-to-one obstruction before the separate linear closure of link amplitudes.

%
\subsection{The exact dimension lost by closing arm-labelled links}
\label{der:complete:14:16}
The source model assigns the same closed matrix to compatible links through any one intermediate arm. Thus linearity gives \(C(X_1,X_2,X_3)=X_1+X_2+X_3\). Surjectivity follows from \((X,0,0)\mapsto X\). Every invisible triple has the unique form \((A,B,-A-B)\), parametrized by two unconstrained complex matrices of size three by two. This provides an explicit kernel basis by inserting each mixed matrix unit in the first or second slot and its negative in the third. The domain dimension is eighteen and the kernel dimension twelve. Permuting the three slots changes the marked input and fixes the entire closed output.

%
\subsection{Supplementary readers and constructive recovery}
\label{der:complete:14:17}
For an observation \(R\) of the original triple, the stacked kernel is \(\ker C\cap\ker R\). It vanishes exactly when \(R\) is injective on the twelve-dimensional kernel of \(C\); therefore at least twelve additional complex scalar readings are necessary. They suffice: record \(R=(X_1,X_2)\), and recover \(X_3=C-X_1-X_2\). If only a target \(T\) is needed, the weaker condition is \(\ker C\cap\ker R\subseteq\ker T\), by checking equality on every observation fibre. A postprocessing \(R=FC\) vanishes identically on \(\ker C\), regardless of the determinant of \(F\) on its own carrier.

\paragraph{Relative differences and reconstruction over the coefficient field.}
\phantomsection\label{der:matter:tag-differences}
Write \(S=X_1+X_2+X_3\), \(A=X_1-X_2\), \(B=X_2-X_3\). On each
of the six complex entries the three readings have matrix
\[
 \begin{pmatrix}1&1&1\\1&-1&0\\0&1&-1\end{pmatrix}.
\]
Adding the last two columns successively into the first (so the
first becomes the original sum of the three columns) gives first
column \((3,0,0)^T\) and lower complementary determinant one.
With the same grouping of input and output coordinates the full
determinant is \(3^6=729\). Substitution of
\(X_2=X_3+B, X_1=X_3+B+A\) gives
\[
 X_3=(S-A-2B)/3,\quad X_2=(S-A+B)/3,\quad X_1=(S+2A+B)/3 .
\]
If the same integer matrix is reduced modulo three, zero differences
force \(X_1=X_2=X_3\), and their sum then vanishes identically. The
kernel is exactly the six-dimensional diagonal. In contrast, retaining
\((S,X_1,X_2)\) reconstructs \(X_3=S-X_1-X_2\) over every field.
The reduction modulo three tests the integer formula; the physical
interpretation of a tag does not follow from this change of scalars.

%
\subsection{Generation, mass and mixing require further data}
\label{der:complete:14:18}
With internal carrier \(H\) repeated three times, the commutant calculation gives \(I_H\otimes M\). Hermiticity reduces to \(M=M^*\). Both \(M=0\) and \(M=\mathrm{diag}(1,2,3)\) satisfy this symmetry and have different spectra; there is no unique mass prediction. If a second Hermitian observable has simple spectrum, its eigenvectors fix a reference basis up to phases and permutations. Conjugating the first matrix by a nontrivial two-plane rotation preserves its spectrum yet changes its off-diagonal components in that basis. A rule selecting both operators and a physical scale is required to determine mixing and masses.

%
\subsection{Coupling to the selected connection}
\label{der:complete:14:19}
For local frame changes \(X'=gXh^{-1}\), differentiate: the three terms involve \(dg,dX\) and \(d(h^{-1})=-h^{-1}(dh)h^{-1}\). Choose connection forms transforming as \(A'=gAg^{-1}-(dg)g^{-1}\), \(B'=hBh^{-1}-(dh)h^{-1}\). Substitution cancels the frame derivatives and yields \(dX'+A'X'-X'B'=g(dX+AX-XB)h^{-1}\). Applying the covariant exterior derivative twice gives \(F_A X-X F_B\) with \(F_A=dA+A\wedge A\), and likewise for \(B\). A common positive multiple of a gauge-invariant quadratic action remains invariant with a different normalization. Thus covariance alone cannot determine a dynamical coupling. See Section~\ref{sec:connection:foundations} for the connection assumptions.

For a link-valued form $K$ of degree $k$, the induced derivative is
$D K=dK+A\wedge K-(-1)^kK\wedge B$. Thus for $K=DX$ of degree
one the rightmost term has positive sign. Expanding the three parts,
\[
\begin{aligned}
 dK&=dA\,X-A\wedge dX-dX\wedge B-X\,dB,\\
 A\wedge K&=A\wedge dX+(A\wedge A)X-AX\wedge B,\\
 K\wedge B&=dX\wedge B+AX\wedge B-X(B\wedge B).
\end{aligned}
\]
The terms containing $dX$ cancel in pairs, as do the mixed
left-right terms. The remaining terms are $F_A X-X F_B$.
See the \hyperref[der:connection:curvature:square]{curvature-square
calculation} for the one-sided convention.

%
\subsection{Classification of the representation claims}
\label{der:complete:14:20}
Apply a single distinction test to the principal claims. The mixed Casimir product is identity, so it distinguishes mixed from direct-sum carriers. It is identical on all equivalent mixed copies, so it cannot separate their labels. The closed read sends \((X,0,0)\) and \((0,X,0)\) to the same output for every nonzero \(X\); a proposed generation label that distinguishes them fails the fibre criterion. The stacked supplementary reader in the preceding construction succeeds on these inputs. Finally the same group action commutes with mass matrices of different spectra, providing a direct nonuniqueness witness even after labels are retained. These tests address representation type, record recovery and dynamical selection separately.

\end{document}